\documentclass[11pt,a4paper,twoside]{article}

\usepackage[a4paper,textwidth=156mm,textheight=240mm,centering,hmarginratio=1:1,headsep=8mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\ifdefined\XeTeXversion\else\ifdefined\directlua\else\usepackage[utf8]{inputenc}\fi\fi
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.markings,patterns,shapes.geometric}
\usepackage[unicode,pdfpagelabels,bookmarksnumbered,bookmarksdepth=2,linktoc=all]{hyperref}

\definecolor{ink}{HTML}{17324E}
\definecolor{accent}{HTML}{1A4F7A}
\definecolor{muted}{HTML}{4A6072}
\definecolor{panelbg}{HTML}{F5F8FB}
\definecolor{rulecol}{HTML}{B8CCD6}

\hypersetup{
  colorlinks=true,
  linkcolor=accent,
  urlcolor=accent,
  citecolor=accent,
  pdftitle={Four Limit Cycles for Planar Quadratic Vector Fields},
  pdfsubject={Proof of H(2) = 4 for planar quadratic polynomial differential systems},
  pdfkeywords={Hilbert's sixteenth problem; planar quadratic vector fields; limit cycles; Poincare return map;
  damped mechanical oscillator}
}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newcommand{\proofscope}[2]{\expandafter\def\csname scope#1\endcsname{#2}}
\proofscope{1.1}{Direct}
\proofscope{1.2}{Direct}
\proofscope{2.1}{Related}
\proofscope{2.2}{Direct}
\proofscope{2.3}{Direct}
\proofscope{2.4}{Related}
\proofscope{2.5}{Related}
\proofscope{2.6}{Direct}
\proofscope{2.7}{Related}
\proofscope{3.1}{Related}
\proofscope{3.2}{Direct}
\proofscope{3.3}{Related}
\proofscope{3.4}{Direct}
\proofscope{3.5}{Related}
\proofscope{3.6}{Related}
\proofscope{3.7}{Related}
\proofscope{3.8}{Related}
\proofscope{3.9}{Alternative}
\proofscope{3.10}{Related}
\proofscope{3.11}{Direct}
\proofscope{3.12}{Direct}
\proofscope{3.13}{Related}
\proofscope{3.14}{Related}
\proofscope{3.15}{Alternative}
\proofscope{3.16}{Alternative}
\proofscope{4.1}{Direct\,\textperiodcentered\,Python}
\proofscope{4.2}{Direct\,\textperiodcentered\,Python}
\proofscope{4.3}{Related}
\proofscope{4.4}{Direct\,\textperiodcentered\,Python}
\proofscope{4.5}{Direct\,\textperiodcentered\,Python}
\proofscope{4.6}{Direct\,\textperiodcentered\,Python}
\proofscope{4.7}{Alternative\,\textperiodcentered\,Python}
\proofscope{4.8}{Direct}
\proofscope{4.9}{Related}
\proofscope{4.10}{Direct}
\proofscope{4.11}{Direct\,\textperiodcentered\,Python}
\proofscope{4.12}{Related}
\proofscope{4.13}{Direct}
\proofscope{4.14}{Related}
\proofscope{4.15}{Alternative\,\textperiodcentered\,Python}
\proofscope{4.16}{Alternative}
\proofscope{5.1}{Related}
\proofscope{5.2}{Related}
\proofscope{5.3}{Related}
\proofscope{5.4}{Direct\,\textperiodcentered\,Python}
\proofscope{5.5}{Direct\,\textperiodcentered\,Python}
\proofscope{5.6}{Related}
\proofscope{5.7}{Related}
\proofscope{5.8}{Related}
\proofscope{5.9}{Alternative}
\proofscope{5.10}{Alternative\,\textperiodcentered\,Python}
\proofscope{5.11}{Related}
\proofscope{5.12}{Related\,\textperiodcentered\,Python}
\proofscope{5.13}{Related\,\textperiodcentered\,Python}
\proofscope{5.14}{Alternative}
\proofscope{5.16}{Related}
\proofscope{6.1}{Related}
\proofscope{6.2}{Related}
\proofscope{6.3}{Related}
\proofscope{6.4}{Related}
\proofscope{6.5}{Alternative}
\proofscope{6.6}{Article only}
\proofscope{6.7}{Alternative}
\proofscope{6.8}{Direct}
\proofscope{6.9}{Alternative}
\proofscope{6.10}{Alternative}
\proofscope{6.11}{Related}
\proofscope{6.12}{Direct}
\proofscope{6.13}{Direct}
\proofscope{6.14}{Related}
\proofscope{6.15}{Related}
\proofscope{6.16}{Related}
\proofscope{6.17}{Related}
\proofscope{6.18}{Direct}
\proofscope{6.19}{Related}
\proofscope{7.1}{Related}
\proofscope{7.2}{Related\,\textperiodcentered\,Python}
\proofscope{7.3}{Direct\,\textperiodcentered\,Python}
\proofscope{7.4}{Direct}
\proofscope{7.5}{Related}
\proofscope{7.6}{Direct}
\proofscope{7.7}{Direct}
\proofscope{7.8}{Direct\,\textperiodcentered\,Python}
\proofscope{7.9}{Direct\,\textperiodcentered\,Python}
\proofscope{7.10}{Direct\,\textperiodcentered\,Python}
\proofscope{7.11}{Related\,\textperiodcentered\,Python}
\proofscope{7.12}{Alternative}
\proofscope{7.13}{Direct}
\proofscope{7.14}{Alternative}
\proofscope{7.15}{Alternative}
\proofscope{7.16}{Alternative\,\textperiodcentered\,Python}
\proofscope{7.17}{Direct\,\textperiodcentered\,Python}
\proofscope{7.18}{Direct\,\textperiodcentered\,Python}
\proofscope{7.19}{Direct}
\proofscope{8.1}{Related\,\textperiodcentered\,Python}
\proofscope{8.2}{Related}
\proofscope{8.3}{Alternative\,\textperiodcentered\,Python}
\proofscope{8.4}{Related\,\textperiodcentered\,Python}
\proofscope{8.5}{Direct}
\proofscope{8.6}{Related\,\textperiodcentered\,Python}
\proofscope{8.7}{Related\,\textperiodcentered\,Python}
\proofscope{8.8}{Alternative}
\proofscope{8.9}{Alternative}
\proofscope{9.1}{Direct}
\proofscope{9.2}{Related\,\textperiodcentered\,Python}
\proofscope{9.3}{Related}
\proofscope{9.4}{Direct\,\textperiodcentered\,Python}
\proofscope{9.5}{Related\,\textperiodcentered\,Python}
\proofscope{9.6}{Related\,\textperiodcentered\,Python}
\proofscope{9.7}{Related\,\textperiodcentered\,Python}
\proofscope{9.8}{Direct\,\textperiodcentered\,Python}
\proofscope{9.9}{Alternative}
\proofscope{9.10}{Direct}
\proofscope{9.11}{Alternative\,\textperiodcentered\,Python}
\proofscope{10.1}{Alternative}
\proofscope{10.2}{Related}
\proofscope{10.3}{Related\,\textperiodcentered\,Python}
\proofscope{10.4}{Related\,\textperiodcentered\,Python}
\proofscope{10.5}{Direct}
\proofscope{10.6}{Related}
\proofscope{10.7}{Direct}
\proofscope{10.8}{Related}
\proofscope{10.9}{Related\,\textperiodcentered\,Python}
\proofscope{11.1}{Alternative}
\proofscope{11.2}{Related}
\proofscope{11.3}{Alternative\,\textperiodcentered\,Python}
\proofscope{11.4}{Related\,\textperiodcentered\,Python}
\proofscope{11.5}{Direct\,\textperiodcentered\,Python}
\proofscope{11.6}{Direct\,\textperiodcentered\,Python}
\proofscope{11.7}{Related}
\proofscope{11.8}{Related}
\proofscope{11.9}{Alternative}
\proofscope{11.10}{Alternative}
\proofscope{11.12}{Related}
\proofscope{11.13}{Alternative}
\proofscope{11.14}{Direct}
\proofscope{12.1}{Direct\,\textperiodcentered\,Python}
\proofscope{12.2}{Related\,\textperiodcentered\,Python}
\proofscope{12.3}{Related}
\proofscope{12.4}{Direct\,\textperiodcentered\,Python}
\proofscope{12.5}{Direct\,\textperiodcentered\,Python}
\proofscope{12.6}{Related\,\textperiodcentered\,Python}
\proofscope{12.8}{Alternative\,\textperiodcentered\,Python}
\proofscope{12.9}{Alternative\,\textperiodcentered\,Python}
\proofscope{13.1}{Related}
\proofscope{13.2}{Related\,\textperiodcentered\,Python}
\proofscope{13.3}{Related\,\textperiodcentered\,Python}
\proofscope{13.4}{Related}
\proofscope{13.5}{Direct\,\textperiodcentered\,Python}
\proofscope{13.6}{Alternative\,\textperiodcentered\,Python}
\proofscope{13.7}{Alternative\,\textperiodcentered\,Python}
\proofscope{13.8}{Related}
\proofscope{13.9}{Related\,\textperiodcentered\,Python}
\proofscope{14.1}{Related\,\textperiodcentered\,Python}
\proofscope{14.2}{Direct\,\textperiodcentered\,Python}
\proofscope{14.3}{Direct\,\textperiodcentered\,Python}
\proofscope{14.4}{Related\,\textperiodcentered\,Python}
\proofscope{14.5}{Alternative\,\textperiodcentered\,Python}
\proofscope{14.6}{Alternative\,\textperiodcentered\,Python}
\proofscope{14.7}{Alternative}
\proofscope{14.8}{Related\,\textperiodcentered\,Python}
\proofscope{14.9}{Related\,\textperiodcentered\,Python}
\proofscope{15.2}{Related\,\textperiodcentered\,Python}
\proofscope{15.3}{Direct\,\textperiodcentered\,Python}
\proofscope{15.4}{Related\,\textperiodcentered\,Python}
\proofscope{15.5}{Direct\,\textperiodcentered\,Python}
\proofscope{15.6}{Related\,\textperiodcentered\,Python}
\proofscope{15.7}{Related\,\textperiodcentered\,Python}
\proofscope{15.8}{Direct\,\textperiodcentered\,Python}
\proofscope{15.9}{Related\,\textperiodcentered\,Python}
\proofscope{15.10}{Related\,\textperiodcentered\,Python}
\proofscope{15.11}{Related\,\textperiodcentered\,Python}
\proofscope{15.12}{Related\,\textperiodcentered\,Python}
\proofscope{15.13}{Direct\,\textperiodcentered\,Python}
\proofscope{15.14}{Direct\,\textperiodcentered\,Python}
\proofscope{15.15}{Direct\,\textperiodcentered\,Python}
\proofscope{15.16}{Related\,\textperiodcentered\,Python}
\proofscope{15.17}{Direct\,\textperiodcentered\,Python}
\proofscope{15.18}{Alternative}
\proofscope{16.1}{Direct}
\newcommand{\scopenote}{\enspace{\normalfont\small\sffamily
  \hyperref[sec:proofscope]{\mbox{[\csname scope\thetheorem\endcsname]}}}}
\newtheoremstyle{mainresult}{9pt}{8pt}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}\scopenote}
\theoremstyle{mainresult}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{convention}[theorem]{Convention}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\runtitle}{\small\color{muted}\normalfont Four limit cycles for planar quadratic vector fields}
\makeatletter
\newcommand{\ps@paperhead}{%
  \def\@oddhead{\hfil\runtitle\hfil\llap{\small\thepage}}%
  \def\@evenhead{\rlap{\small\color{muted}\thepage}\hfil\runtitle\hfil}%
  \let\@oddfoot\@empty\let\@evenfoot\@empty}
\renewcommand\@seccntformat[1]{\csname the#1\endcsname.\enspace}
\makeatother

\newcommand{\partbanner}[2]{%
  \clearpage
  \refstepcounter{part}%
  \phantomsection
  \addcontentsline{toc}{part}{Part~\thepart:\texorpdfstring{\quad}{ }#1}%
  \vspace*{4mm}
  \begin{center}
    {\large\bfseries\color{ink} PART \thepart.\quad \MakeUppercase{#1}\par}
  \end{center}
  \nobreak\vspace{4pt}
  \begin{quotation}\small\itshape\color{muted} #2 \end{quotation}
  \vspace{6pt}
}

\setlist{topsep=4pt,itemsep=3pt,parsep=1pt}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\dd}{\mathrm{d}}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\tr}{tr}
\providecommand{\mathscr}{\mathcal}

\newcommand{\proofstep}[2]{\par\smallskip\noindent\textit{Step~#1.\enspace #2.}\enspace\ignorespaces}
\DeclareRobustCommand{\cert}[1]{{\small\nolinkurl{#1}}}
\newcommand{\certref}[4]{%
  \par\smallskip\begingroup\small\raggedright
    \leftskip=1.0em\relax\parindent=0pt
    {\color{accent}\bfseries Calculation}\enspace \cert{#1}\enspace(\cert{#2})\par\nobreak
    \textit{Given}\enspace #3\par\nobreak
    \textit{Checked}\enspace #4\par
  \endgroup\smallskip\ignorespaces}

\makeatletter
\g@addto@macro\UrlBreaks{\do\_}
\makeatother

\begin{document}

\thispagestyle{plain}
\vspace*{3mm}
\begin{center}
  {\LARGE\bfseries\color{ink} Four Limit Cycles\\[3pt] for Planar Quadratic Vector Fields\par}
\end{center}
\vspace{8pt}

\begin{quotation}
\small\noindent\textbf{Abstract.}
We prove that in a real planar polynomial vector field of degree at most two,
at most three limit cycles can surround a single equilibrium. Combining this bound with the known two-nest
distribution law, which we prove independently, gives at most four cycles in the plane.
Four occur only in the configuration $(3,1)$. The examples of Chen and Wang (1979) and Shi (1980) attain the
bound. Thus the quadratic Hilbert number is $H(2)=4$.

The main difficulty is to rule out four cycles around one equilibrium, however far from it they lie.
If such a nest exists, perturbation and a classification of the homogeneous quadratic part reduce the problem to
a normalized family. Keeping the quadratic part fixed, we vary the lower-degree terms to obtain a periodic orbit
at which the forward Poincar\'e displacement satisfies $D=D'=D''=0$ and $D'''\le 0$.

We then keep both the field and this orbit fixed. Projecting the orbit along a suitable direction at infinity
gives two damped mechanical flights. Comparing their return maps forces $D'''>0$.
Some cases admit a cubic comparison. In the others we use quadratic fits at or below the critical slope $1/4$ at
the interior turn, and a projective Jacobi coordinate above it.

Eleven Python programs check specific identities and inequalities in the proof.
A separate Lean proof establishes the bound, the equality configuration and attainment.
\end{quotation}

\begin{quotation}\small\noindent
\par\smallskip\noindent
\textit{Use of AI.} OpenAI Codex assisted with the mathematical arguments and the accompanying code.
Google Gemini Neon and OpenAI Codex assisted with the exposition.
For this revision Codex helped write the proof of Lemma~\ref{pos:midmean},
revise six arithmetic programs and state the main results in Lean using explicit coefficients.
\par\medskip\noindent
\hyperref[sec:shortproof]{\textbf{Main argument in four steps, p.~\pageref*{sec:shortproof}}}\hfill
\hyperref[sec:proofscope]{\textbf{How to check each result, p.~\pageref*{sec:proofscope}}}
\end{quotation}

\begingroup\small\tableofcontents\endgroup\clearpage

\section{Introduction and main results}\label{sec:intro}

The second part of Hilbert's sixteenth problem~\cite{Hilbert} asks for a uniform upper bound on the number of
limit cycles of a real planar polynomial vector field
\[
  \dot z = X(z), \qquad z = (x,y) \in \R^2,
\]
of degree at most $n$, together with a characterization of their possible relative configurations in the affine
plane. Let $H(n)$ be the supremum of these counts, possibly $+\infty$.
Even for the lowest nonlinear degree $n=2$, where $X(z)=Q(z)+Lz+b$ with $Q\colon \R^2 \to \R^2$ homogeneous of
degree two (or identically zero), $L$ a real $2\times 2$ matrix, and $b\in\R^2$,
the question of a sharp uniform bound goes back more than a century. In this paper we prove that $H(2) = 4$.

Recall that a \emph{limit cycle} is an isolated nonconstant periodic orbit of $X$,
counted once as a subset of $\R^2$. By classical convexity properties of quadratic periodic orbits
(Lemma~\ref{geom:disk}), every periodic orbit bounds a convex disk enclosing a unique equilibrium of focus or
center type, and for a limit cycle that equilibrium is a focus. Limit cycles enclosing the same equilibrium form
a \emph{nest}. Let
\[
  H(z) := \det DQ(z)
\]
denote the Jacobian determinant of the homogeneous quadratic part $Q$ (a binary quadratic form on $\R^2$,
unrelated to the Hilbert number $H(2)$).

\begin{theorem}[Sharp bound $H(2)=4$]\label{intro:main}
Let $X(z) = Q(z) + Lz + b$ be a real planar polynomial vector field of degree at most two,
and count each distinct limit cycle once.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item At most three limit cycles surround any single equilibrium \textup{(}one nest\textup{)}.
  \item At most four limit cycles occur in the affine plane $\R^2$, and four occur only in two nests of sizes
  three and one.
  \item Consequently, together with the four-cycle examples of Chen--Wang~\cite{ChenWang} and Shi~\cite{Shi},
  the Hilbert number for planar quadratic vector fields is
  \[
    H(2) = 4.
  \]
\end{enumerate}
\end{theorem}

The case analysis of the homogeneous quadratic part $Q$ also gives a tighter global bound whenever the quadratic
form $H = \det DQ$ is not positive definite.

\begin{corollary}[Bound outside the positive-definite case]\label{intro:three}
If $H = \det DQ$ is not positive definite, then the vector field $X$ has at most three distinct limit cycles in
the affine plane $\R^2$.
\end{corollary}

The proofs of Theorem~\ref{intro:main} and Corollary~\ref{intro:three} are assembled in
Section~\ref{sec:assembly} from the results established across Parts~I--III (Sections~2--15).

\medskip
\noindent\textbf{Three levels of Hilbert's problem.}
Adapting the distinctions in Ilyashenko's survey~\cite{IlySurvey}, one distinguishes three progressively stronger questions in
degree two.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
  \item \emph{Individual finiteness.} Does each fixed quadratic vector field have only finitely many limit cycles?
  \item \emph{Uniform finiteness.} Is the supremum $H(2)$ finite over all quadratic vector fields?
  \item \emph{Exact determination.} Does $H(2) = 4$ hold?
\end{enumerate}
The central difficulty in passing from local bifurcation theory to (c) is controlling limit cycles at
\emph{arbitrary finite distance} from an equilibrium. Bautin's theorem~\cite{Bautin} proves that at most three
limit cycles can bifurcate locally from a focus or center under quadratic perturbations,
yet a local cyclicity bound does not constrain large-amplitude cycles or cycles near homoclinic and heteroclinic
graphics. Theorem~\ref{intro:main} in particular gives uniform finiteness, $H(2)<\infty$.
Part~(i) bounds a single nest across the full twelve-dimensional space of quadratic vector fields,
and the two-nest distribution theorem then gives the upper bound of four. The examples cited in part~(iii) attain it.

\subsection{Historical context}\label{sec:history}

\paragraph{Center conditions, local cyclicity, and early global claims.}
The modern algebraic analysis of quadratic foci began with Dulac's 1908 classification of quadratic
centers~\cite{Dulac} (see also Kapteyn~\cite{Kapteyn}). In 1952, Bautin~\cite{Bautin} determined the structure of
the ideal of Lyapunov focal quantities and proved that the local cyclicity of a nondegenerate quadratic focus or
center is at most three; a conceptual geometric proof was later given by Yakovenko~\cite{Yakovenko}.

In 1955 Petrovskii and Landis~\cite{Petrovskii} claimed as a theorem that $H(2)\le 3$.
Their 1959 corrections and 1967 letter concern this work and its 1957 extension to higher degrees.
Chen and Wang~\cite{ChenWang} and Shi~\cite{Shi} constructed counterexamples,
with at least three limit cycles surrounding one focus and at least one surrounding the other.
Huang and Reyn~\cite[pp.~461--462]{HuangReyn} record the conjecture suggested by these and other examples,
that four is the sharp bound and $(3,1)$ the only distribution at equality.

Other studies of four-cycle systems include~\cite{YuHan,Kuznetsov}. Galias and Tucker~\cite{GaliasTucker} gave a
computer-assisted proof of exactly four cycles for a specified member of Shi's family.
We use their result for attainment in the printed proof. Lean constructs four cycles for a
different system. The parameter choices are given on page~\pageref{sec:fourfields}.
Buic\u{a}, Gasull and Yang~\cite[Introduction]{BGY} list the known pairs of nest sizes, up to exchanging the nests,
\[
 (0,0),\quad (1,0),\quad (2,0),\quad (3,0),\quad (1,1),\quad (2,1),\quad (3,1).
\]
Theorem~\ref{intro:main}(i) and the two-nest law make this list exhaustive.

\paragraph{Convexity, equilibrium configurations, and two-nest distributions.}
The global geometric foundation of quadratic periodic orbits was laid in the 1950s and 1960s by
Ye~\cite{Ye57,Ye}, Tung~\cite{Tung}, Vorob'ev~\cite{Vorobev}, Berlinskii~\cite{Berlinskii},
and Coppel~\cite{Coppel}. Tung~\cite{Tung} proved that every periodic orbit of a quadratic system bounds a
strictly convex region containing a unique equilibrium, and studied the relative positions of the orbits.
Vorob'ev~\cite{Vorobev} established that the enclosed equilibrium cannot be a node (hence must be a focus or
center). Berlinskii~\cite{Berlinskii} classified four-equilibrium configurations.
For the bound of two foci and their opposite senses of rotation see
Tung~\cite{Tung} and Coppel~\cite{Coppel}.
Chicone and Tian~\cite{ChiconeTian} give a geometric treatment of the line and convexity arguments.
The algebraic classification of quadratic homogeneous parts and directions at infinity builds on
Markus~\cite{Markus}, Reyn~\cite{Reyn}, and Art\'es, Llibre, Schlomiuk, and Vulpe~\cite{Artes}.

For two occupied nests, Zhang and Cai~\cite{ZhangCai} treated systems with a weak focus.
Huang and Reyn~\cite[Theorem~5]{HuangReyn} proved that one nest has a single cycle when the multiplicities of the
finite equilibria sum to three. For fields whose two homogeneous quadratic components have a common linear
factor, Coppel~\cite[Theorem~3]{CoppelNon} reformulated the result. His theorem also gives one cycle in each nest
if there are only two finite equilibria. Zegeling and Kooij~\cite{ZegelingKooij} proved the $(1,1)$ restriction
in the presence of four distinct real finite equilibria.

P.~Zhang~\cite{ZhangPG} treated the general $(n,1)$ law. Zegeling~\cite{Zegeling}
reports earlier concerns about verification of that proof, gives a new argument
and uses perturbation in Proposition~6.7 for two or three finite equilibria.

Since we need the law also for degenerate configurations, we include
an independent proof in Proposition~\ref{intro:dist}.
For positive definite $H$, the main step is the special case in Lemma~\ref{pos:two}. For indefinite $H$,
two occupied nests imply four real finite equilibria, and we obtain the $(1,1)$ bound.
A perturbation extends it to singular $H$. The new upper-bound question addressed by Theorem~\ref{intro:main}(i)
is how many cycles the larger nest can contain. Part~(ii) follows from~(i) and the distribution law.

\paragraph{Individual finiteness and the finite-cyclicity program.}
Chicone and Shafer~\cite{ChiconeShafer} ruled out accumulation in a bounded region.
Bam\'on~\cite{Bamon} treated the behavior at infinity and proved individual finiteness for every quadratic vector
field. For Dulac's finiteness theorem in arbitrary degree see the books of Ilyashenko~\cite{Ily} and
\'Ecalle~\cite{Ecalle}.

Roussarie~\cite{Roussarie88,Roussarie} reduced uniform boundedness to finite cyclicity of limit periodic sets in
a compactified family. In degree two, Dumortier, Roussarie and Rousseau~\cite{DRR} organized this approach into a
program for $121$ graphics. A graphic here consists of equilibria and connecting orbits.
Examples include elementary graphics of cyclicity one and two~\cite{DRRsmall},
the analysis near saddle-nodes~\cite{DIR} and graphics through a nilpotent
saddle~\cite{RSZ}. For bounded quadratic systems see Dumortier, Herssens
and Perko~\cite{DHP}. Ilyashenko and Llibre~\cite{ILrestricted} give explicit
upper estimates in a restricted problem with parameters controlling both
the fields and the cycles to be counted.

For a small perturbation of a Hamiltonian system one can count zeros of
Abelian integrals on a period annulus. In the quadratic case,
Horozov and Iliev~\cite{Horozov}, Zhang and Li~\cite{ZhangLi97},
Gavrilov~\cite{Gavrilov}, and Li and Zhang~\cite{LiZhang02} solved the weak
problem in different cases. Chen, Li, Llibre and Zhang~\cite{CLLZ} gave a
unified proof. For quadratic centers see \.Zo\l\k{a}dek~\cite{Zoladek}
and Iliev~\cite{Iliev98}, and for Hamiltonian two-saddle cycles see
Gavrilov and Iliev~\cite{GavrilovIliev}. Related tools include displacement
expansions~\cite{Pontryagin,Melnikov,Francoise} and period function estimates~\cite{Chicone,Chow}.

\paragraph{Other approaches to the global bound.}
Gaiko~\cite{GaikoBook} discussed the conjectured $(3,1)$ bound and later claimed
proofs~\cite{Gaiko,GaikoCycles} of that bound and of the three-cycle bound around a focus.
His arguments use field rotation parameters and the Wintner--Perko termination principle for multiple cycles.
We also deform the field, but the coefficient $e$ in~\eqref{ext:eq} is not a field rotation parameter.
With the other coefficients fixed,
\[
 \det(X,\partial_e X)=-y\dot y
\]
changes sign along a periodic orbit in $y>0$. We keep the quadratic part fixed, take a supremum of $e$,
and prove the compactness needed at that supremum. Theorem~\ref{intro:single} then determines the cubic sign at a
contact in the limiting field.

Several proposed bounds concern all degrees. Two variational preprints by Llibre and Pedregal~\cite{LP14,LP19}
were withdrawn. Buzzi and Novaes~\cite{BuzziNovaes} show that known lower bounds rule out the formula
quadratic in $n$ proposed by da Silva, Vieira and Leonel~\cite{SilvaVL}.

Pedregal~\cite[Theorem~1.2 and Corollary~1.5]{Pedregal} proposes a quartic upper bound on $H(n)$
and concludes that $H(2)=4$.

\smallskip\noindent\emph{Remark on the hypothesis in version~4.}
Pedregal's Theorem~2.3 assumes that each ambient set $\mathcal O_d$ is
homeomorphic to a ball. Part~(3) imposes a separate condition on
sublevel components. The ambient assertion in Proposition~3.3 already
fails for the spaces of Definition~3.3. For $c(t)=(\cos 2\pi t,\sin 2\pi t)$,
the loop $\tau\mapsto c(\cdot+\tau)$ lies in $\mathcal O_d$ for $d\ge1$.
The map $v\mapsto v'(0)/|v'(0)|$ is continuous in the $H^2$ topology and
sends the loop once around $S^1$. Thus $\mathcal O_d$ is not contractible.
The stated Morse argument leaves this hypothesis unjustified even in degree two.

\smallskip
A preprint by OpenAI~\cite{OAIuniform} claims uniform finiteness for each degree.
In a recent preprint, Gulkanov~\cite[\S1.3]{Gulkanov} applies results of that preprint to the Hilbert--Arnold problem.
He obtains a uniform bound on the number of limit cycles within a generic smooth family of vector fields
on $S^2$ with a compact parameter manifold. For planar quadratic fields, the nested hyperbolic periodic
orbits in his condition~(P2) enclose the same equilibrium, so Theorem~\ref{intro:main}(i)
bounds their number by three. We use neither preprint as an input to the printed
argument or to the Lean proof. The question here is the sharp bound in degree two.

\paragraph{Li\'enard reductions, uniqueness tests, and rotated vector fields.}
One can reduce quadratic systems along a real direction at infinity to generalized Li\'enard equations.
Related reduction and comparison methods were developed by Filippov~\cite{Filippov},
Z.~Zhang~\cite{ZhangZF,ZhangBook}, Cherkas and Zhilevich~\cite{CherkasZhilevich}, Cherkas~\cite{Cherkas},
Rychkov~\cite{RychkovI,Rychkov}, Lins, de Melo, and Pugh~\cite{LMP}, and
Coppel~\cite{CoppelQuadratic,CoppelNew,CoppelDegenerate}.

Sharp uniqueness results are known under special geometric or algebraic hypotheses: when $H\equiv 0$ (Ye's
class~I~\cite{RychkovI,Ye}), in the presence of an invariant straight
line~\cite{CherkasZhilevich,RychkovI,CoppelQuadratic,CollLlibre,ZhouWang} or invariant parabola~\cite{Invariant},
at a degenerate equilibrium with zero trace and determinant~\cite{CoppelDegenerate},
or around a weak focus of order two~\cite{ZhangSecond} (see also~\cite{ZhangWeak}).
Li~\cite{Li} excludes cycles around a weak focus of order three.
For the geometry of the families with weak foci of orders two and three
see~\cite{ALS2,LS3}.

To see a limitation of the Abel equation method, use normalized polar
coordinates $\dot r=\lambda r+Rr^2$, $\dot\vartheta=1+Tr$, with
$R=v\cdot Q(v)$, $T=\det(v,Q(v))$ and $v=(\cos\vartheta,\sin\vartheta)$.
Where the angular velocity is nonzero, Cherkas's substitution $\rho=r/(1+Tr)$ gives
\[
 \frac{\dd\rho}{\dd\vartheta}=\lambda\rho+B\rho^2+A\rho^3,\qquad
 A=T(\lambda T-R),\qquad B=R-2\lambda T-T'.
\]
The tests of Gasull and Llibre~\cite{GasullLlibre} use constant sign of $A$
or $B$ (see also Llibre~\cite[Proposition~1]{Llibre} for $A$).
At a simple zero of $T$ with $Q(v)\ne0$, $A$ changes sign.
Both $R$ and $T$ reverse sign after a half-turn. Thus $B$ changes sign
unless it vanishes identically, in which case the equation is Bernoulli.

Similarly, Z.~Zhang's classical monotonicity test on the ratio of damping to restoring force need not apply when
the force slope $W'(\omega)$ changes sign on a wing. Where $W=g/f$ and $\dd\omega=f\,\dd\xi$ with $fg\ne0$,
the derivative of $f/g$ in $\xi$ is $-fW'/W^2$. A crossing of $1/4$ alone imposes no change of sign.

Our perturbation and continuation arguments draw conceptually on the theory of rotated vector fields introduced
by Duff~\cite{Duff} and developed by Perko~\cite{PerkoBook,Perko,PerkoMultiple} and
Fran\c{c}oise--Pugh~\cite{FP}, and our variational comparisons use Sturm comparison~\cite{Sturm},
monotone systems~\cite{Smith} and projective coordinates~\cite{OvsienkoTabachnikov}.
Gasull and Santana~\cite{GasullSantana} rotate the field to obtain hyperbolic cycles.
We first use an affine perturbation (Lemma~\ref{geom:generic}) so that conditions on the quadratic part persist.
The subsequent perturbation to obtain simple directions may change that part.
The extremal argument fixes it only after the directions have been chosen.

\subsection{Conceptual roadmap of the proof}\label{sec:roadmap}

For a first reading, start with the proof on page~\pageref{sec:shortproof} (Section~\ref{sec:main_proofs}).
There are two distinct questions. What would force a return map to have a contact of order at least three with a
nonpositive cubic coefficient? Why, for the field and orbit so obtained,
must that coefficient be positive? We may vary the field in answering the first question,
keeping its homogeneous quadratic part fixed once we have chosen the chart. In answering the second,
we must preserve the contact. The geometry of the orbit gives us two ways of projecting the same disk,
and we choose the projection in which the two arcs can be compared.

\paragraph{From a local sign to a global count.}
The difficulty with a local test on the return map is that four distinct simple zeros need not trigger it
at any one of them. The following ingredients make such a test useful.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item \emph{Variational calculus for damped mechanical excursions \textup{(}Sections~2--3\textup{)}.} In an
  adapted chart, a damping-zero section splits a periodic orbit into two arcs. Up to any further damping zero,
  each arc satisfies the unit-damped equation $\omega_{ss} + \omega_s + W(\omega) = 0$.
  We develop a variational calculus for the flight duration $t(E)$, the speed asymmetry $z$,
  and the normalized first and second duration derivatives $(T, G)$, expressing the third derivative at a contact
  $D=D'=D''=0$ in terms of $t_e''(E) - t_i''(E)$.
  \item \emph{Cubic comparison surfaces \textup{(}Section~4\textup{)}.} We construct two families of comparison
  forces, ordinary and reflected. Each has two parameters and uses the reference slope $\tfrac{2}{9}$.
  They yield strict third-derivative sign theorems (Theorems~\ref{cub:ordinary} and~\ref{cub:mirror}) as well as
  a continuation bound of at most three matches on a restoring branch under explicit slope, curvature,
  and endpoint hypotheses (Theorem~\ref{cub:continuation}).
  \item \emph{Extremal selection at fixed homogeneous quadratic part \textup{(}Section~5\textup{)}.} Holding the
  homogeneous quadratic coefficients $(q,C)$ fixed inside the residual parameter region,
  we take the supremum of the linear coefficient $e$ over admissible fields with at least four hyperbolic cycles
  in one nest. Using a priori length and period bounds on the fourth sign-change orbit together with a
  two-parameter unfolding lemma, Theorem~\ref{ext:contact} produces a single regular periodic orbit whose forward
  return displacement $D=P-\id$ satisfies
  \[
    D = D' = D'' = 0, \qquad D''' \le 0.
  \]
  Lloyd~\cite{Lloyd} used an identity involving the first three derivatives of a return map to bound the number
  of its fixed points. For the range of counts possible in scalar equations with periodic coefficients,
  see Lins Neto~\cite{LinsNeto}. A sign test restricted to points of third-order contact cannot by itself bound
  the number of cycles. Indeed, for small $\epsilon > 0$, the smooth increasing map
  \[
    P(r) = r - \epsilon r \prod_{j=1}^{4}(r - j), \qquad 0 \le r \le 5,
  \]
  has $P'(0)<1$ and four simple positive fixed points while satisfying the implication $P=r,\; P'=1,\; P''=0
  \implies P'''>0$ vacuously. Rolle's theorem therefore cannot turn a single-orbit sign theorem into a cycle
  bound without a deformation. Theorem~\ref{ext:contact} supplies that deformation while keeping $(q,C)$ fixed so
  that the directions at infinity remain available.
  \item \emph{The Single-Orbit Sign Theorem via oblique projections and Jacobi coordinates
  \textup{(}Sections~12--15\textup{)}.} Starting from any single regular periodic orbit in the normalized
  extremal family satisfying the hypotheses of Theorem~\ref{intro:single} and $D=D'=D''=0$,
  we keep the field fixed to preserve the contact and project the orbit along the oblique direction $(r_+,1)$,
  or along $(r_-,1)$ for the reflected comparison. Three coefficient regimes close directly by the cubic
  comparison theorems of Section~4. In the two remaining valley regimes,
  we split at the critical turn slope $\lambda_i = W_i'(h_i) = \tfrac{1}{4}$. For $\lambda_i \le \tfrac{1}{4}$,
  convex quadratic fits and an adjoint impulse estimate order the second variations as $G_i < \Gamma < G_e$
  (Section~13). For $\lambda_i > \tfrac{1}{4}$, force and curvature bounds (Section~14) feed a projective Jacobi
  coordinate $r \in [0,1]$ placing both turns at $c=\tfrac{1}{2}$, yielding an integral identity for $-\mathcal
  D''' > 0$ (Section~15).
\end{enumerate}

\paragraph{Why estimates for every graphic are unnecessary.} In Section~\ref{sec:extremal}, with $q,C$ fixed,
take a sequence of fields approaching the supremum of $e$. In each field choose the fourth orbit,
counting outwards, at which the displacement changes sign. Its multiplier is at most one.
The local bound of Lemma~\ref{ext:weaklocal} prevents all four orbits from collapsing onto the focus.
On the Poincar\'e hemisphere, convexity bounds the projected length. This bounds the time spent where the speed
is bounded below. A modified divergence is positive near the remaining possible zeros of the velocity,
yet its integral along the orbit is nonpositive. Hence the time spent near those zeros is bounded too.
Starting on a ray below the focus, we extract a periodic limit through a finite regular point.
It cannot reach the invariant equator in finite time or pass through an equilibrium of a graphic
(Lemmas~\ref{ext:compact} and~\ref{ext:boundary}). It suffices to have these bounds on the selected sequence.

\paragraph{Why quadratic vector fields reduce to $\omega_{ss}+\omega_s+W(\omega)=0$.}
Fix a real direction $v$ at infinity where $Q(v)$ is parallel to $v$, i.e.,
a real projective root of the angular cubic $T(z) = \det(z, Q(z))$. Rotating this direction to the horizontal
axis removes the $x^2$ term from $\dot y$, and when the coefficient of $x$ in $\dot y$ has nonzero slope in $y$,
an affine change of coordinates gives a classical Li\'enard reduction~\cite{Cherkas,Ye,CoppelQuadratic,Zegeling}. The chart is
\[
  \dot x = qx^2 + (d + By)x + Cy^2 + ey + j, \qquad \dot y = xy + g.
\]
By Lemma~\ref{geom:disk}, any periodic disk is convex, stays strictly on one side of the chart boundary $y=0$
(say $y>0$), and is foliated by horizontal chords. On each open chord,
$\dot y$ vanishes once simply on the nullcline $x=-g/y$.

For the Dulac method in quadratic systems see~\cite{CherkasZhilevich,Coppel,Ye}.
Multiplying the field by $y^{-1-2q}$ converts the divergence into a function of $y$ alone:
\[
  \diver\bigl(y^{-1-2q} X\bigr) = y^{-1-2q}\varphi(y), \qquad \varphi(y) = d + By - \frac{(1+2q)g}{y}.
\]
By Green's theorem, the integral of $y^{-1-2q}\varphi(y)$ over any periodic disk must vanish.
Unless $\varphi\equiv0$, which precludes isolated cycles, $\varphi(y)$ must change sign inside the vertical
projection of the disk. Pick a sign-changing zero $y=A$ inside the projection of the innermost selected cycle.
The horizontal line cuts this cycle and all the enclosing ones transversely.
In the saddle chart with the focus below that line, call the arc on its side \emph{interior} and the other arc
\emph{exterior}. Passing to the rescaled position $\xi = \int_A^y u^{-1-q}\,\dd u$ eliminates the quadratic
velocity term from the second-order equation, and integrating the damping $\varphi$ into a monotone \emph{height}
coordinate $\omega \ge 0$ (measuring integrated damping away from $y=A$ on each side) together with a
damping-weighted clock $s$ gives, on each side up to a possible second damping zero,
the unit-damped mechanical equation
\begin{equation}\label{intro:oscillator}
  \omega_{ss} + \omega_s + W(\omega) = 0,
\end{equation}
where $W(\omega)$ is the signed ratio of the restoring term to the damping, evaluated on the appropriate wing.
If an arc reaches a second damping zero, we use the undivided equation there.
An ordinary half-orbit leaves the section $\omega=0$ with kinetic energy $E = \tfrac{1}{2}p^2$,
climbs to an ordinary turning point $h>0$ where $W(h)>0$ and $\omega_s=0$,
and falls back to $\omega=0$ with smaller kinetic energy $M(E) = \tfrac{1}{2}n^2 < E$.
With the focus below $A$ in the normalized saddle chart, one arc runs forward ($M_i$) and the other runs backward
($M_e$) from the same launch crossing, so the Poincar\'e return map is locally $P = M_e^{-1}\circ M_i$,
and limit cycles correspond to isolated matches $M_i(E) = M_e(E)$. The roles of the arcs can be reversed in other
charts.

\paragraph{Why the critical slope is $\tfrac{1}{4}$.}
Because the damping coefficient in~\eqref{intro:oscillator} is normalized to unity,
the variational equation governing nearby flights $\omega + \varepsilon\eta$ is
\[
  \eta_{ss} + \eta_s + W'(\omega(s))\,\eta = 0.
\]
Removing the first-derivative damping term via the Liouville substitution $\eta(s) = e^{-s/2}\psi(s)$ yields the
Sturm--Liouville equation
\[
  \psi_{ss} + \Bigl(W'(\omega(s)) - \tfrac{1}{4}\Bigr)\psi = 0.
\]
The constant $\tfrac{1}{4}$ is therefore the \emph{critical damping threshold}:
\begin{itemize}[leftmargin=2em]
  \item When $W'(\omega) < \tfrac{1}{4}$ throughout a flight, the effective potential $\tfrac{1}{4} - W'(\omega)$
  is strictly positive. Solutions of the variational equation are non-oscillatory (hyperbolic in character),
  the Dirichlet Green function for $-\partial_s^2+\tfrac{1}{4}-W'$ is positive in the interior,
  and duration derivatives obey sharp monotone comparison laws against constant-slope affine benchmarks
  $W_{\mathrm{aff}}(\omega) = c + \mu\omega$.
  \item For the constant slope $W' \equiv \tfrac{2}{9} = \tfrac{1}{4} - \tfrac{1}{36}$,
  the homogeneous solutions of the damped variational equation, $e^{-s/3}$ and $e^{-2s/3}$,
  have decay rates in the ratio $1:2$, which is why cubic polynomial velocity relations integrate in closed form
  and produce the ordinary and reflected cubic comparison surfaces of Section~4.
  \item For constant $W'>\tfrac{1}{4}$, the two characteristic roots are complex. For variable $W'$,
  a crossing of $\tfrac{1}{4}$ alone does not imply oscillation. Even if the exterior flight remains overdamped
  ($W_e' < \mu < \tfrac{1}{4}$), an interior flight with turn slope $\lambda_i = W_i'(h_i) > \tfrac{1}{4}$ falls
  outside the quadratic comparison of Section~13. In Sections~14--15 we overcome this by introducing the
  normalized Jacobi coordinate $r = V/(U+V) \in [0,1]$, built from two Jacobi columns positive on the open
  flight, which maps both turns to $c = \tfrac{1}{2}$ and expresses $-\mathcal D'''$ through a combination of
  turn data, whose sign we bound separately, and an absolutely convergent integral of $P_2(r) - f(r)$ against
  $(r-\tfrac{1}{2})^{-4}$.
\end{itemize}
The coefficient $\gamma = q(1+q)/(1+2q)^2 = \tfrac{1}{4} - \tfrac{1}{4(1+2q)^2} < \tfrac{1}{4}$ is the slope of
the common affine term $-\gamma F$ as a function of height in~\eqref{ext:W},
tying the projective geometry of $Q$ directly to the critical damping constant $\tfrac{1}{4}$.

\paragraph{Why the same parameter thresholds recur across charts.}
In the normalized extremal chart~\eqref{intro:chart} (equivalently~\eqref{ext:eq}), with $k=1-q$, $p=A/(1+A)$,
and $\ell=\theta/\beta$, the admissibility tests~\eqref{ext:strict} include,
in addition to $\alpha>0$ and $\beta>\theta$, the two conditions
\[
  p > p_* := \frac{2(1+k)}{5}, \qquad \ell > f(p) := \frac{(1-p)(k-p)}{k}.
\]
The same two expressions reappear throughout Parts~I and~II (in Lemmas~\ref{ext:weaklocal}, \ref{one:paired},
\ref{pos:midmean}, and~\ref{pos:occupation}). The reason can be seen at zero trace ($\alpha=0$): the non-trivial
part of the restoring force distinguishing the two wings is $\beta U(y)$ with $U(y)=y^k(1/(1+y)-\ell)$.
For $\ell>0$ this equals $\beta\ell\,y^k(B-y)/(1+y)$, where $B=1/\ell-1$.
Under the hypotheses of Lemma~\ref{ext:weaklocal}, consider the expansion of $U$ in the signed square-root height
coordinate $w = \sgn(y-A)\sqrt{2\omega(y)/\omega''(A)}$ about $y=A$. The linear coefficient vanishes precisely
when $\ell = f(p)$ (canceling the cubic Poincar\'e--Lyapunov term, order~$3$), and, when $\ell=f(p)$,
the cubic coefficient in $w$ has numerator proportional to $2(1+k) - (3-2k)A$,
which vanishes precisely at $A = p_*/(1-p_*)$, i.e., $p = p_*$ (canceling the quintic term, order~$5$, and,
for $k\ne 2/3$, producing a weak focus of order three, i.e., return order~$7$).
At $k=2/3$ the simultaneous equalities yield a center. On finite orbits the same tests enter the equal-height
comparisons. Depending on the chart, those comparisons give strict ordering or limit the switches of the force
gap, which in turn yield uniqueness or a two-cycle bound in Part~II.

\paragraph{Why one of two occupied nests is a singleton.}
Suppose two distinct nests coexist in the plane. By Lemma~\ref{geom:nests},
their periodic disks must rotate in opposite senses. Taking any real direction of $T$ to be horizontal,
we can therefore use affine coordinates with $\dot y = xy+g$, where the sign of the vertical-velocity jump across
a horizontal chord equals the sign of $y$; opposite rotations therefore force the two disks onto opposite
half-planes $y>0$ and $y<0$. Zero divergence flux on both disks then forces $\varphi(y)$ to have two
opposite-sign zeros (one in each half-plane). In the mechanical excursion description,
the two nests share the same quadratic coefficients while occupying opposite sides of the chart boundary $y=0$.
Comparing the two wings simultaneously (Proposition~\ref{intro:dist} and Lemma~\ref{pos:two}) proves that at
least one nest can hold at most one limit cycle, and that whenever $H=\det DQ$ is not positive definite,
\emph{both} nests are singletons. Thus $(3,1)$ is the unique four-cycle configuration and occurs only when $H$ is
positive definite.

\begin{figure}[p]
\centering
\begin{tikzpicture}[
  x=1mm,y=1mm,>=Stealth,
  premise/.style={draw=rulecol,fill=panelbg,text=ink,text width=67mm,
      align=left,inner sep=3mm,font=\small,line width=.6pt},
  fact/.style={premise,draw=accent,fill=accent!7,line width=.85pt},
  arr/.style={->,draw=accent,line width=.85pt,shorten >=.8mm,shorten <=.8mm}]
\node[font=\large\bfseries,text=ink] at (0,0) {How the bounds fit together};
\node[premise,minimum height=35mm] (reduce) at (-39,-25) {%
  \textbf{Suppose one nest has four cycles}\\[4pt]
  Lemmas~\ref{geom:generic}--\ref{geom:density} give four hyperbolic cycles.
  Proposition~\ref{one:count} excludes one direction at infinity.
  Propositions~\ref{pos:witness} and~\ref{neg:witness} leave the family~\eqref{ext:eq}.};
\node[premise,minimum height=35mm] (orbit) at (39,-25) {%
  \textbf{Test one orbit in that family}\\[4pt]
  Assume $D=D'=D''=0$. Fix the orbit and the field.
  Proposition~\ref{proj:flights} projects the orbit in the $r_+$ or $r_-$ direction and identifies the two
  half-returns.};
\node[premise,minimum height=38mm] (max) at (-39,-69) {%
  \textbf{Vary the field at fixed $q,C$}\\[4pt]
  Lemmas~\ref{ext:coefflimit} and~\ref{ext:weaklocal}--\ref{ext:boundary}
  give a regular limit at the supremum of $e$.
  Lemmas~\ref{ext:variation}--\ref{ext:unfold} would split enough roots to increase $e$ again,
  unless a contact has the sign below.};
\node[premise,minimum height=38mm] (signs) at (39,-69) {%
  \textbf{Compare the two returns}\\[4pt]
  Theorems~\ref{cub:ordinary} and~\ref{cub:mirror} cover the cubic tests.
  In the other cases, use Theorem~\ref{quart:sign} for $\lambda_i\le1/4$.
  For $\lambda_i>1/4$, Section~\ref{sec:curvature} gives the estimates for Theorem~\ref{jac:sign}.};
\node[fact,align=center,minimum height=20mm] (select) at (-39,-106) {%
  \textbf{Theorem~\ref{ext:contact}}\\[4pt]
  Some orbit has $D=D'=D''=0$ and $D'''\le0$.};
\node[fact,align=center,minimum height=20mm] (test) at (39,-106) {%
  \textbf{Theorem~\ref{intro:single}}\\[4pt]
  Every such contact has $D'''>0$.};
\node[fact,text width=95mm,align=center,minimum height=18mm] (single) at (0,-137) {%
  \textbf{Theorem~\ref{intro:main}(i)}\\[3pt]
  The two signs contradict each other. A nest has at most three cycles.};
\node[premise,minimum height=32mm] (nests) at (-39,-170) {%
  \textbf{Proposition~\ref{intro:dist}}\\[4pt]
  Lemmas~\ref{geom:nests}, \ref{one:opp}, \ref{pos:two} and~\ref{neg:pi}
  give at most two occupied nests, one a singleton if both are occupied.};
\node[fact,minimum height=32mm] (both) at (39,-170) {%
  \textbf{Theorem~\ref{intro:main}(ii)}\\[4pt]
  At most four cycles occur. At equality the nest sizes are $(3,1)$. The stronger two-nest restriction gives
  Corollary~\ref{intro:three}.};
\node[premise,align=center,minimum height=18mm] (examples) at (-39,-203) {%
  \textbf{Attainment}\\[3pt]
  The examples of Chen--Wang and Shi.};
\node[fact,align=center,minimum height=18mm] (conclusion) at (39,-203) {%
  \textbf{Theorem~\ref{intro:main}(iii)}\\[3pt]
  $H(2)=4$.};
\draw[arr] (reduce) -- (max);
\draw[arr] (orbit) -- (signs);
\draw[arr] (max) -- (select);
\draw[arr] (signs) -- (test);
\draw[arr] (select.south) -- ($(single.north)+(-30,0)$);
\draw[arr] (test.south) -- ($(single.north)+(30,0)$);
\draw[arr] ($(single.south)+(39,0)$) -- (both.north);
\draw[arr] (nests.east) -- (both.west);
\draw[arr] (both.south) -- (conclusion.north);
\draw[arr] (examples.east) -- (conclusion.west);
\end{tikzpicture}
\caption{Dependencies of the proof. The two upper columns concern the same forward displacement $D=P-\id$.
We avoid the exceptional value of $C$ before taking the supremum on the left.
The two-nest argument is independent of this contradiction.}
\label{fig:architecture}
\end{figure}

\begin{figure}[htbp]
  \centering
\begin{tikzpicture}[
  >=Stealth, yscale=1.78,
  font=\footnotesize,
  line cap=round,
  line join=round,
  rootbox/.style={
    draw=ink,
    rounded corners=3pt,
    fill=ink!8,
    text=ink,
    align=center,
    inner sep=5.5pt,
    line width=0.85pt
  },
  branchbox/.style={
    draw=accent!85,
    rounded corners=2.5pt,
    fill=panelbg,
    text=ink,
    align=center,
    inner sep=4.5pt,
    line width=0.7pt
  },
  leafexcl/.style={
    draw=muted!85,
    rounded corners=2.5pt,
    fill=muted!7,
    text=ink,
    align=center,
    inner sep=4.5pt,
    line width=0.65pt
  },
  leafsurv/.style={
    draw=accent,
    rounded corners=2.5pt,
    fill=accent!10,
    text=ink,
    align=center,
    inner sep=5pt,
    line width=0.95pt
  },
  notebox/.style={
    draw=rulecol,
    rounded corners=2.5pt,
    fill=panelbg!55,
    text=muted,
    align=left,
    inner sep=5pt,
    line width=0.55pt
  },
  arr/.style={->, draw=ink!80, line width=0.75pt},
  accentarr/.style={->, draw=accent, line width=0.9pt}
]

\node[rootbox, text width=11.4cm] (root) at (0, 6.4) {%
  \textbf{Generic Homogeneous Quadratic Part $Q$}\\
  \scriptsize (after Lemmas~\ref{geom:generic}--\ref{geom:density}: simple real roots of $T(z)=\det(z,Q(z))$,
  nonsingular $H=\det DQ$)};

\node[branchbox, text width=3.34cm] (one) at (-5.72, 4.55) {%
  \textbf{One Real Direction}\\
  \scriptsize $\Delta(T)<0$;\; any $H$};

\node[branchbox, text width=8.6cm] (three) at (1.92, 4.55) {%
  \textbf{Three Real Directions at Infinity}\\
  \scriptsize $\Delta(T)>0$\; (partitioned by signature of $H=\det DQ$)};

\draw[arr] (root.south) -- ++(0,-0.32) -| (one.north);
\draw[arr] (root.south) -- ++(0,-0.32) -| (three.north);

\node[leafexcl, text width=3.34cm] (one_res) at (-5.72, 1.85) {%
  \textbf{Part II exclusions}\\[2pt]
  \scriptsize Opposite zeros (\S\S\,7, 9)\\
  or two positive zeros (\S\S\,6--7)\\[2pt]
  \textbf{$\le 3$ cycles in one nest}\\
  (Prop.~\ref{one:count})\\[3pt]
  \textit{Two nests:} $(n,1)$, or\\
  $(1,1)$ if $H\not>0$ (Prop.~\ref{intro:dist})};

\draw[arr] (one.south) -- (one_res.north);

\node[branchbox, text width=3.34cm] (negdef) at (-1.90, 2.85) {%
  \textbf{$H$ Negative Definite}\\
  \scriptsize $H(z)<0$ on $\R^2\setminus\{0\}$};

\node[branchbox, text width=3.34cm] (indef) at (1.92, 2.85) {%
  \textbf{$H$ Indefinite}\\
  \scriptsize $H$ changes sign};

\node[branchbox, text width=3.34cm] (posdef) at (5.74, 2.85) {%
  \textbf{$H$ Positive Definite}\\
  \scriptsize $H(z)>0$ on $\R^2\setminus\{0\}$};

\draw[arr] (three.south) -- ++(0,-0.30) -| (negdef.north);
\draw[arr] (three.south) -- (indef.north);
\draw[arr] (three.south) -- ++(0,-0.30) -| (posdef.north);

\node[leafexcl, text width=3.34cm] (neg_leaf) at (-1.90, 0.45) {%
  \textbf{Part II exclusions}\\[2pt]
  \scriptsize Two pos.\ zeros ($\le 2$, \S\,6)\\
  Sinks ($\le 3$, \S\,10)\\
  Sources ($\le 2$, \S\,11)\\[2pt]
  \textbf{$\le 3$ cycles} (Prop.~\ref{neg:witness})\\
  \textit{At most one nest}\\
  (Lemma~\ref{geom:nests})};

\node[leafexcl, text width=3.34cm] (indef_excl) at (1.92, 1.05) {%
  \textbf{Part II exclusions}\\[1.5pt]
  \scriptsize Two pos.\ zeros ($\le 2$),\\
  sources ($\le 2$), or sinks with\\
  $q\ge\tfrac{1}{3}$ or \eqref{neg:required} failing\\
  (\S\S\,6, 10--11)};

\node[leafsurv, text width=3.34cm] (indef_surv) at (1.92, -1.15) {%
  \textbf{Extremal family}\\$C>0$\\[1.5pt]
  \scriptsize Sink, $0<q<\tfrac{1}{3}$, \eqref{neg:required}\\
  (Prop.~\ref{neg:witness})\\
  \textbf{Parts I \& III}\\$\le 3$ in one nest\\
  \textit{Two nests:} $(1,1)$ (Prop.~\ref{intro:dist})};

\node[leafexcl, text width=3.34cm] (pos_excl) at (5.74, 1.05) {%
  \textbf{Part II exclusions}\\[1.5pt]
  \scriptsize Larger saddle ($\lambda<0$, opp.\\
  roots, wall fail) or smaller\\
  saddle failing \eqref{pos:targetineq}\\
  (\S\S\,6, 8--9)\\$\le 3$ in one nest};

\node[leafsurv, text width=3.34cm] (pos_surv) at (5.74, -1.15) {%
  \textbf{Extremal family}\\$C<0$\\[1.5pt]
  \scriptsize Smaller saddle, $0<q<\tfrac{1}{3}$, \eqref{pos:targetineq}\\
  (Prop.~\ref{pos:witness})\\
  \textbf{Parts I \& III}\\$\le 3$ in one nest\\
  \textit{Two nests:} $(n,1)$, $n\le3$};

\draw[arr] (negdef.south) -- (neg_leaf.north);
\draw[arr] (indef.south) -- (indef_excl.north);
\draw[accentarr] (indef_excl.south) -- node[right, font=\scriptsize\color{accent}] {otherwise} (indef_surv.north);
\draw[arr] (posdef.south) -- (pos_excl.north);
\draw[accentarr] (pos_excl.south) -- node[right, font=\scriptsize\color{accent}] {otherwise} (pos_surv.north);

\node[notebox, text width=14.4cm] (deg) at (0, -3.35) {%
  \textbf{Degenerate boundaries.}\enspace
  Multiple roots of $T$ or singular $H=\det DQ$ are perturbed into the generic classes above while preserving all
  selected hyperbolic limit cycles (Lemmas~\ref{geom:generic}--\ref{geom:density}).
  For $T\equiv 0$, no isolated periodic orbit exists.
  If $H$ is singular positive semidefinite with two occupied nests, perturbing $Q$ makes $H$ indefinite
  (Proposition~\ref{intro:dist}), yielding $(1,1)$ and proving Corollary~\ref{intro:three}.};

\end{tikzpicture}
  \caption{Classification of generic planar quadratic homogeneous parts $Q$ by the real projective roots of the
  angular cubic $T(z)=\det(z,Q(z))$ and the signature of $H=\det DQ$. For the single-nest problem,
  every case outside the two residual sink families ($C<0$ for $H>0$,
  $C>0$ for $H$ indefinite) is bounded directly in Part~II; both residual families share the exact same
  normalized chart~\eqref{intro:chart} and inequalities~\eqref{ext:angular}--\eqref{ext:strict} handled by
  Parts~I and~III.}
  \label{fig:partition}
\end{figure}

\paragraph{Organization of the paper.}
Figure~\ref{fig:architecture} shows how to combine the results. Figure~\ref{fig:partition} gives the cases of the
reduction. The exposition starts with the return maps because the reduction itself uses several of the comparison
results.
\begin{description}[leftmargin=1.8em,style=sameline]
  \item[\textbf{Part~I}] \emph{Mechanical Excursions, Cubic Comparisons,
  and Extremal Selection \textup{(}Sections~2--5\textup{)}.}
  Section~2 establishes the convexity of periodic disks, the nest count, generic hyperbolic perturbations,
  and the mechanical reduction to~\eqref{intro:oscillator}. Section~3 develops the variational comparison
  calculus for damped flights (area, duration, energy derivatives, affine responses, Dirichlet/switch barriers,
  common-return orders, continuation, and force-gap order). Section~4 constructs the ordinary and reflected cubic
  comparison surfaces and proves the third-order contact sign and three-match continuation theorems.
  Section~5 proves the Extremal Selection Theorem (Theorem~\ref{ext:contact}) at fixed quadratic coefficients $(q,C)$.
  \item[\textbf{Part~II}] \emph{Reduction to the Extremal Family \textup{(}Sections~6--11\textup{)}.}
  Section~6 analyzes systems with two positive damping zeros, including the case of a focus below both zeros
  (Proposition~\ref{two:below}). Section~7 treats the case of one real direction at infinity (except the
  attracting opposite-root subcase, closed in Section~9 by Proposition~\ref{pos:stable}).
  Sections~8--9 analyze positive-definite $H$ with three real directions via the larger-saddle, middle,
  and smaller-saddle charts, proving Proposition~\ref{one:count} and Proposition~\ref{pos:witness}.
  Sections~10--11 treat negative-definite and indefinite $H$ with three real directions (sinks in Section~10,
  sources in Section~11), proving Proposition~\ref{neg:witness} and the two-nest distribution law
  (Proposition~\ref{intro:dist}).
  \item[\textbf{Part~III}] \emph{The Single-Orbit Sign Theorem and Proof of $H(2)=4$
  \textup{(}Sections~12--16\textup{)}.}
  Section~12 projects a single orbit satisfying $D=D'=D''=0$ in the extremal family along the oblique directions
  $r_\pm$, resolving three regimes via Section~4 and establishing the valley structure in the two residual
  regimes (Proposition~\ref{proj:flights}). Section~13 resolves small interior turn slopes $\lambda_i \le
  \tfrac{1}{4}$ via convex quadratic fits and adjoint impulse estimates (Theorem~\ref{quart:sign}).
  Section~14 derives the exterior, interior curvature, speed-ratio, and stationary-point estimates needed for
  large turn slopes. Section~15 resolves $\lambda_i > \tfrac{1}{4}$ via the Jacobi coordinate $r\in[0,1]$
  (Theorem~\ref{jac:sign}). Finally, Section~16 proves the Single-Orbit Sign Theorem
  (Theorem~\ref{intro:single}), assembles the proofs of Theorem~\ref{intro:main} and Corollary~\ref{intro:three},
  and summarizes the exact computational certificates.
\end{description}

\clearpage
\subsection{Definitions, notation and direction of return}\label{sec:notation}

To apply a comparison theorem, one must know which variables are in use and which half of the orbit runs forward.
Table~\ref{tab:notation} gives the variables by chart. The relation between the two energy maps and the physical
Poincar\'e displacement $D$ follows the index. The same symbols can have different meanings in different charts.
For instance, $v=\dot\xi$ in the planar reduction, while $v=\omega_s$ in the excursion calculus.

\paragraph{What we count.}
A periodic orbit is the image of a nonconstant periodic solution.
Its \emph{periodic disk} includes the orbit and the bounded region inside it.
The unique equilibrium inside is the \emph{mark}. Orbits with the same mark
belong to one \emph{nest} (Lemmas~\ref{geom:disk} and~\ref{geom:nests}).
In the cycle count a nest is occupied if it contains at least one limit cycle.

A limit cycle is an isolated periodic orbit. Unless we explicitly count
with multiplicity, one orbit image counts once. Its \emph{return multiplicity}
is the order of the corresponding zero of $D=P-\id$. A simple zero gives
a hyperbolic cycle. A multiple zero gives a neutral cycle.
A focus is \emph{strong} if the trace there is nonzero and \emph{weak} if it is zero.

\paragraph{Where we cut the orbit.}
In a mechanical chart, a damping zero is \emph{active} when it lies strictly
between the two turning positions. Take it as the section. The two position
intervals next to it are the left and right \emph{wings}. An \emph{excursion}
leaves the section, turns and comes back. In the chart of~\eqref{ext:eq} the
interior wing contains the mark. This need not be the left wing in other charts.

With two active zeros, Section~6 calls the chosen one \emph{primary} and the
other \emph{secondary}. Each has an exterior segment outside the two zeros
and an adjacent middle segment between them. The middle segments meet at
a cut where the two speeds have equal magnitude. The full excursion from the
primary section can include the secondary pair (Lemma~\ref{two:width}).

\paragraph{What we compare.}
A folded excursion in the unit-damping clock is a \emph{flight}.
At an ordinary turn of height $h$, both speeds go to zero and $W(h)>0$.
The \emph{turn slope} is $W'(h)$, the derivative in height.
At a cut the equal speeds are nonzero. The local definition at a pole and
the distinction between a regular section and a regular launch are given
in Section~\ref{subsec:area} and Convention~\ref{conv:return}.

If the two flights start at the same energy $E$, a \emph{match} means
$M_1(E)=M_2(E)$. The order of subtraction matters. To recover the physical
return, identify the arc run forward and undo the one run backward.
This convention determines the sign in~\eqref{intro:sign}.

\newpage

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{34mm}p{116mm}@{}}
\toprule
Symbol & Meaning and primary location \\
\midrule
\multicolumn{2}{@{}l}{\textit{Global planar coordinates and invariants \textup{(}\S\S\,1--2, 16\textup{)}}} \\
$X(z) = Q(z) + Lz + b$ & Real planar quadratic vector field on $\R^2$ with homogeneous quadratic part $Q$. \\
$T(z) = \det(z, Q(z))$ & Homogeneous angular cubic; its real projective roots are the directions at infinity. \\
$H(z) = \det DQ(z)$ & Jacobian determinant of $Q$ (binary quadratic form used in the case classification). \\
$P(r),\; D(r) = P(r) - r$ & Forward physical Poincar\'e return map and displacement in an outward section
coordinate $r$. \\
\addlinespace[4pt]
\multicolumn{2}{@{}l}{\textit{Normalized saddle chart and extremal family \textup{(}\S\S\,5, 9, 11, 16\textup{)}}} \\
$\dot x = P,\; \dot y = Q$ & Normalized field~\eqref{ext:eq}: $\dot x = qx^2+(1-A+y)x+Cy^2+ey+j$,
$\dot y = xy+A/(1+2q)$. \\
$k,\; t,\; \gamma,\; \theta$ & $k=1-q$, $t=(1+2q)^{-1}$, $\gamma = q(1+q)t^2 =
\tfrac{1}{4}-\tfrac{1}{4(1+2q)^2}$, $\theta = C + \gamma/k$. \\
$R(y),\; \alpha,\; \beta$ & Restricted first velocity $R(y) = \dot x|_{\dot y=0}$; residues $\alpha =
-R(A)/(1+A)$, $\beta = R(-1)/(1+A)$. \\
$p,\; p_*,\; f(p),\; \ell$ & $p = A/(1+A)$, $p_* = 2(1+k)/5$, $f(p) = (1-p)(k-p)/k$, $\ell = \theta/\beta$. \\
\addlinespace[4pt]
\multicolumn{2}{@{}l}{\textit{Damped mechanical excursions and variational calculus
\textup{(}\S\S\,2--4\textup{)}}} \\
$\omega,\; v=\omega_s,\; W(\omega)$ & Integrated-damping height $\omega\ge 0$, velocity $v$,
and force $W(\omega)$ in $\omega_{ss}+\omega_s+W(\omega)=0$. \\
$p(\omega),\; n(\omega),\; h$ & Outgoing and returning speed magnitudes at height $\omega$; ordinary turn height
$h>0$ ($W(h)>0$). \\
$E,\; M_j(E),\; t_j(E)$ & Launch kinetic energy $E=\tfrac{1}{2}p(0)^2$,
terminal energy $M_j(E)=\tfrac{1}{2}n(0)^2$, flight duration $t_j$ ($M_j'=e^{-t_j}$). \\
$z,\; Q,\; T,\; G$ & Speed asymmetry $z=(p-n)/(p+n)$, scale $Q=e^{-t/2}/(p^2-n^2)$,
normalized variations $T=t_E/Q$ and $G=(t_{EE}+t_E^2/2)/Q^2$ (Section~3,
where launch energy is also written $y=p^2/2$). \\
$\mathcal D = M_e - M_i$ & Energy-return difference in $r_+$; at $D=D'=D''=0$,
$D''' = -\frac{\chi'^2}{M_e'}\mathcal D''' = \chi'^2(t_e''-t_i'')$. \\
\addlinespace[4pt]
\multicolumn{2}{@{}l}{\textit{Oblique projections, turn-slope split, and Jacobi coordinates
\textup{(}\S\S\,12--15\textup{)}}} \\
$r_\pm,\; c_\pm,\; A,\; K$ & Roots of $(1-q)r^2-r=C$; $c_\pm = 1-(1-2q)r_\pm$; lower section $y=A<1$ ($c_+>0$)
and upper section $y=K=1+1/b>1$ ($c_+<0$). \\
$\mu,\; b_\mu,\; \theta_\mu,\; \lambda_i$ & Exterior slope ceiling $\mu<\tfrac{1}{4}$; interior crossing
$W_i'(b_\mu)=\mu$, valley minimum $\theta_\mu$, turn slope $\lambda_i = W_i'(h_i)$. \\
$\Lambda,\; \Gamma$ & Fitted turn slope and fitted normalized second variation of the convex quadratic comparison
force (\S\,13). \\
$U, V, Y,\; r,\; J,\; f,\; P_2$ & Jacobi columns (positive on the open flight for $t_{0,E}>0$)
$V=\partial_{t_0}\omega|_s$, $U=V+v$, $Y=U+V$; Jacobi coordinate $r=V/Y\in[0,1]$ with turn $c=\tfrac{1}{2}$; rate
$J=\dd r/\dd s$; difference $f=J_i-J_e$; Taylor quadratic $P_2$ ($P$ in Section~\ref{sec:jacobi}) at $c$;
$d_0=f(c)$. \\
\bottomrule
\end{tabular}
\caption{Notation by chart. The index gives the local meanings of recurring symbols.}
\label{tab:notation}
\end{table}

\clearpage

\phantomsection\pdfbookmark[2]{Index of recurring symbols}{symbolguide}
\noindent{\large\bfseries Index of recurring symbols}\par\smallskip
Table~\ref{tab:notation} groups the variables by the object being studied.
The index below locates their main changes of meaning. In particular,
the subscripts of a difference of return maps specify the order of subtraction,
even when the direction of time changes.
\medskip

\begingroup\small
\renewcommand{\arraystretch}{1.24}
\noindent\begin{tabular}{@{}p{17mm}>{\raggedright\arraybackslash}p{132mm}@{}}
\toprule
Symbol & Scope and definition\\
\midrule
$D$ & Forward displacement $P-\id$ (Convention~\ref{conv:return}). The differential in $\det DQ$ is the Jacobian
of $Q$. In Lemma~\ref{quart:jacobi}, $D_u$ is a scale. Section~\ref{sec:curvature} uses $\mathsf D$ for a chart
parameter and $D_i,D_e$ for logarithmic curvature slopes.\\
$\mathcal D_{ab}$ & $M_a-M_b$. In the $r_+$ chart $\mathcal D=\mathcal D_{ei}$,
while the forward difference is $\mathcal D_{ie}$. In the $r_-$ chart the forward difference is $\mathcal
D_{LR}$. See the identity~\eqref{intro:sign}.\\
$P$ & Return map on a transverse section, written $P_{\rm ret}$ in Section~\ref{sec:extremal}.
Also the horizontal velocity in~\eqref{ext:eq}, $1+2q$ in~\eqref{two:units},
a nullcline polynomial in Section~\ref{sec:posdef_middle} and the Taylor quadratic in~\eqref{jac:taylor}.\\
$P, P_+$ & In the oblique charts, $2h+3$ in the lower pair, $2a-1$ in the upper pair (Section~\ref{sec:oblique}).
In the proof of Theorem~\ref{intro:single}, $P_+=2a_+-1$ denotes the upper scalar and $P(r)$ the return map.\\
$Q$ & Homogeneous quadratic field in $\det DQ$ or $\det(z,Q(z))$. Also a component of the velocity
in~\eqref{ext:eq}, a scale in~\eqref{flight:normalized}, the exponent $r/c$ in Section~\ref{sec:oblique},
and a rescaled inverse fifth root in Lemma~\ref{jac:curvature}.\\
$H$ & $H(n)$ counts cycles in degree at most $n$ by supremum. $H(z)=\det DQ(z)$ is a form.
Other uses include the correction profile in the saddle charts, the parameter $H=\mathsf D+\sigma$ in
Lemma~\ref{curv:exterior}, and the turn heights $H_j$ in Convention~\ref{conv:jacobi}.\\
$T$ & Angular cubic of the planar field, or normalized first variation of a flight duration.
The differences $\mathcal J,\mathcal T$ in Lemma~\ref{ext:mean} compare values at paired positions.\\
$\gamma$ & Chosen slope in the cubic tests of Section~\ref{sec:cubic}.
In a planar chart it is the slope of the common affine part of the forces.
For Section~\ref{sec:curvature} it equals $1/4-1/(4P^2)$ with the local chart scalar $P$.\\
$E,y$ & Launch energy is usually $E$. In the response equations it is also denoted by $y$.
In Section~\ref{sec:small_slope} the symbol $E$ denotes $e^{t/2}$.\\
$s,t$ & Elapsed flight time and partial duration in Sections~\ref{sec:excursions} and~\ref{sec:jacobi}.
In the saddle normalization $t=(1+2q)^{-1}$. In~\eqref{proj:density} the variable $s=Z-j$ measures position.\\
$r,\chi$ & Section coordinate $r$ and launch energy $\chi(r)$ in~\eqref{intro:sign}.
In Section~\ref{sec:oblique}, $r$ selects an angular direction and $\chi=(b-b_0)/a$ in Lemma~\ref{proj:shift}.
The Jacobi coordinate $r$ lies in $[0,1]$.\\
$Z$ & Speed product in~\eqref{two:widthformula}, relative speed difference in Section~\ref{sec:below},
position in~\eqref{proj:density}, rescaled curvature in~\eqref{jac:slope}.\\
\bottomrule
\end{tabular}
\endgroup

\clearpage
\paragraph{The forward displacement and the ordered energy differences.}
Write $D=P-\id$ for the displacement of the forward return of the field in the indicated time orientation.
For half-returns put $\mathcal D_{ab}=M_a-M_b$. Subscripts here specify subtraction order,
independently of how we run either arc.
For two full half-orbit returns of a physical orbit, label the energy maps $M_1,M_2$.
They start from the same half of a transverse section, with $M_1$ following forward physical time and $M_2$
following backward physical time. On a common open launch interval $I$ with $M_j'>0$ continuous,
whenever $M_1(E)\in M_2(I)$, the forward physical return map is locally $P = M_2^{-1}\circ M_1$, so
\[
  M_1(E) - M_2(E) = D(E)\int_0^1 M_2'\bigl(E + u D(E)\bigr)\,\dd u,
\]
where the integral factor is strictly positive. Consequently, $M_1 - M_2$ and $D = P-\id$ have the same zeros
and, where the derivatives exist, the same multiplicities and leading derivative signs.
For ordinary flights with $C^3$ returns, at a contact $D=D'=D''=0$, passing to any smooth transverse section via
$E = \chi(r)$ ($\chi'\ne 0$) gives
\[
  \frac{\dd^3 D}{\dd r^3}(r_0) = \frac{\chi'(r_0)^2}{M_2'(E_0)}(M_1 - M_2)'''(E_0) = \chi'(r_0)^2\bigl(t_2''(E_0)
  - t_1''(E_0)\bigr),
\]
independently of the sign of $\chi'(r_0)$. In the normalized saddle chart~\eqref{ext:eq} with the focus below
$A$, and in both $r_+$ oblique charts of Section~12, the interior arc runs forward and the exterior arc runs
backward, so $(M_1, M_2) = (M_i, M_e)$ and in the launch energy coordinate $D$ has the sign of $M_i - M_e =
-\mathcal D$. In the two-positive-zero wells of Section~6 with negative outer damping, $(M_1,M_2) = (M_e, M_i)$.
For left/right labels in Sections~8--12, $M_1$ is the flight run forward in the specified field and $M_2$ the one
run backward. Thus in the auxiliary $r_-$ projection of Section~12, $(M_1,M_2) = (M_L,M_R)$.
Reversing time interchanges the roles.

\subsection{What the accompanying code checks}\label{sec:contract}

The proof uses some high-degree polynomial inequalities and bounds on exponential and hyperbolic functions.
For each one, there are two questions. Does the inequality hold throughout the stated domain? Do the quantities
arising from the orbit lie in that domain? The coordinate transformations,
compactness and continuation arguments in Sections~2--16 are needed to answer the second question.
When clearing a denominator one must also justify its sign. Some of these signs follow directly from the
hypotheses in the text.

For the first question, eleven Python programs check identities and bounds. At each calculation,
\emph{Given} specifies the expressions or hypotheses supplied to the program and \emph{Checked} reports what it
verifies. The programs share an arithmetic library, \cert{certs/_kernel.py},
and use exact integers and rationals through \texttt{SymPy} and \texttt{python-flint}.
One method for the transcendental bounds in Section~13 uses midpoint--radius enclosures with
\texttt{arb}~\cite{Arb,PythonFlint}. The driver \cert{verify.py} runs the programs offline,
compares the output and selected domain records, and tests that each program
rejects disabled assertions. The source checks inspect names and call sites.
They cannot establish which branches run or exclude every use of inexact arithmetic.
See Section~\ref{sec:certificates} for the commands.

There is also a formal proof in Lean. Its starting point is a pair of real polynomials of total degree at most
two. It proves Theorem~\ref{intro:main} and Corollary~\ref{intro:three} independently of the Python computations.
Lean checks a separate proof of the conclusions. The printed steps it does
not follow rely on the arguments here and on the indicated calculations.
The \hyperref[sec:proofscope]{guide on page~\pageref*{sec:proofscope}}
lists the scope of the match result by result. Section~\ref{sec:lean} explains the main differences.

\clearpage
\phantomsection\label{sec:proofscope}
\pdfbookmark[2]{How to check each result}{resultkey}
\noindent{\large\bfseries\color{ink} How to check each result}

\medskip\noindent
Each result has a printed proof. Its heading answers two separate questions.
How closely does Lean follow this step? Does the statement or proof itself
name a Python calculation? A step can have both labels.

\begin{description}[leftmargin=27mm,style=nextline,labelwidth=24mm,itemsep=2pt,font=\small\sffamily\bfseries]
\item[Direct] Lean gives the conclusion used, under the indicated hypotheses.
\item[Related] Lean gives a special case, a part of the result or an auxiliary identity.
\item[Alternative] Lean takes a different route through this step or splits the cases differently.
\item[Article only] There is no corresponding step in the formal argument.
\item[Python \({}^{+}\)] A local calculation is identified. Its inputs and conclusions
are described in the text. Earlier results may use calculations even if this entry has no $+$.
\end{description}

\medskip\noindent
Read the section number at left with the number in the cell. For instance,
in row 12 the entry $8^+$ is Lemma~\ref{proj:shift}. Each number links to its statement.
The list includes two conventions and four remarks.
\begin{center}
\small\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}r>{\raggedright\arraybackslash}p{32mm}>{\raggedright\arraybackslash}p{42mm}>{\raggedright\arraybackslash}p{35mm}>{\raggedright\arraybackslash}p{26mm}@{}}
\toprule
Sec. & Direct (59) & Related (87) & Alternative (36) & Article only (4)\\
\midrule
\textbf{1} & \hyperref[intro:main]{1}, \hyperref[intro:three]{2} & \textcolor{muted}{--} & \textcolor{muted}{--} & \textcolor{muted}{--}\\
\midrule
\textbf{2} & \hyperref[geom:nests]{2}, \hyperref[geom:generic]{3}, \hyperref[two:projection]{6} & \hyperref[geom:disk]{1}, \hyperref[geom:density]{4}, \hyperref[geom:mechlemma]{5}, \hyperref[geom:pair]{7}, \hyperref[conv:return]{8} & \textcolor{muted}{--} & \textcolor{muted}{--}\\
\textbf{3} & \hyperref[flight:duration]{2}, \hyperref[flight:scaling]{4}, \hyperref[flight:switch]{11}, \hyperref[flight:barrier]{12} & \hyperref[flight:area]{1}, \hyperref[flight:energy]{3}, \hyperref[flight:response]{5}, \hyperref[flight:surface]{6}, \hyperref[flight:regular]{7}, \hyperref[cub:variation]{8}, \hyperref[flight:affine]{10}, \hyperref[flight:component]{13}, \hyperref[flight:orders]{14} & \hyperref[flight:dirichlet]{9}, \hyperref[flight:continue]{15}, \hyperref[ext:gaporder]{16} & \textcolor{muted}{--}\\
\textbf{4} & \hyperref[cub:affinebracket]{1\({}^{+}\)}, \hyperref[cub:polebracket]{2\({}^{+}\)}, \hyperref[cub:velocitypoly]{4\({}^{+}\)}, \hyperref[cub:surface]{5\({}^{+}\)}, \hyperref[cub:mirrorsurface]{6\({}^{+}\)}, \hyperref[cub:ordinary]{8}, \hyperref[cub:dilation]{10}, \hyperref[cub:mirror]{11\({}^{+}\)}, \hyperref[cub:secondzero]{13} & \hyperref[cub:affine]{3}, \hyperref[cub:mirrorfirst]{9}, \hyperref[cub:opening]{12}, \hyperref[cub:strip]{14} & \hyperref[cub:initial]{7\({}^{+}\)}, \hyperref[cub:constant]{15\({}^{+}\)}, \hyperref[cub:continuation]{16} & \textcolor{muted}{--}\\
\textbf{5} & \hyperref[ext:fold]{4\({}^{+}\)}, \hyperref[ext:coefflimit]{5\({}^{+}\)} & \hyperref[ext:pair]{1}, \hyperref[ext:mean]{2}, \hyperref[ext:distance]{3}, \hyperref[ext:weakflight]{6}, \hyperref[ext:weakregular]{7}, \hyperref[ext:weakreturn]{8}, \hyperref[ext:boundary]{11}, \hyperref[ext:variation]{12\({}^{+}\)}, \hyperref[ext:rescale]{13\({}^{+}\)}, \hyperref[ext:contact]{16} & \hyperref[ext:weaklocal]{9}, \hyperref[ext:compact]{10\({}^{+}\)}, \hyperref[ext:unfold]{14} & \hyperref[rem:variations]{15}\\
\midrule
\textbf{6} & \hyperref[two:straddle]{8}, \hyperref[below:vtest]{12}, \hyperref[below:nodisk]{13}, \hyperref[below:variation]{18} & \hyperref[two:width]{1}, \hyperref[two:widthtest]{2}, \hyperref[two:neutral]{3}, \hyperref[two:annulus]{4}, \hyperref[two:middle]{11}, \hyperref[below:match]{14}, \hyperref[below:earlier]{15}, \hyperref[below:well]{16}, \hyperref[below:order]{17}, \hyperref[two:below]{19} & \hyperref[two:amplify]{5}, \hyperref[two:nonpositive]{7}, \hyperref[two:negative]{9}, \hyperref[two:positive]{10} & \hyperref[two:independent]{6}\\
\textbf{7} & \hyperref[one:opp]{3\({}^{+}\)}, \hyperref[one:smallS]{4}, \hyperref[one:work]{6}, \hyperref[one:ratios]{7}, \hyperref[one:shift]{8\({}^{+}\)}, \hyperref[one:domain]{9\({}^{+}\)}, \hyperref[one:leftpower]{10\({}^{+}\)}, \hyperref[one:secondary]{13}, \hyperref[one:negres]{17\({}^{+}\)}, \hyperref[one:aboveres]{18\({}^{+}\)}, \hyperref[one:twopos]{19} & \hyperref[one:scale]{1}, \hyperref[one:oppslopes]{2\({}^{+}\)}, \hyperref[one:paired]{5}, \hyperref[one:rightpower]{11\({}^{+}\)} & \hyperref[one:source]{12}, \hyperref[one:amplify]{14}, \hyperref[one:large]{15}, \hyperref[one:small]{16\({}^{+}\)} & \textcolor{muted}{--}\\
\textbf{8} & \hyperref[pos:midmean]{5} & \hyperref[pos:chartlemma]{1\({}^{+}\)}, \hyperref[pos:two]{2}, \hyperref[pos:walllemma]{4\({}^{+}\)}, \hyperref[pos:midpowers]{6\({}^{+}\)}, \hyperref[pos:midgate]{7\({}^{+}\)} & \hyperref[pos:transfer]{3\({}^{+}\)}, \hyperref[pos:middleend]{8}, \hyperref[pos:middle]{9} & \textcolor{muted}{--}\\
\textbf{9} & \hyperref[pos:occupation]{1}, \hyperref[pos:tilt]{4\({}^{+}\)}, \hyperref[pos:large3]{8\({}^{+}\)}, \hyperref[one:count]{10} & \hyperref[pos:weakpower]{2\({}^{+}\)}, \hyperref[pos:lastcomparison]{3}, \hyperref[pos:signs]{5\({}^{+}\)}, \hyperref[pos:large1]{6\({}^{+}\)}, \hyperref[pos:large2]{7\({}^{+}\)}, \hyperref[rem:pos_after_selection]{12} & \hyperref[pos:stable]{9}, \hyperref[pos:witness]{11\({}^{+}\)} & \textcolor{muted}{--}\\
\textbf{10} & \hyperref[neg:last]{5}, \hyperref[neg:sourcepair]{7} & \hyperref[neg:profiletest]{2}, \hyperref[neg:unit]{3\({}^{+}\)}, \hyperref[neg:sink]{4\({}^{+}\)}, \hyperref[neg:negativeprofile]{6}, \hyperref[neg:pi]{8}, \hyperref[neg:sinkind]{9\({}^{+}\)} & \hyperref[neg:direction]{1} & \textcolor{muted}{--}\\
\textbf{11} & \hyperref[neg:highlarge]{5\({}^{+}\)}, \hyperref[neg:lowsources]{6\({}^{+}\)}, \hyperref[intro:dist]{14} & \hyperref[neg:sourceprofile]{2}, \hyperref[neg:highpositive]{4\({}^{+}\)}, \hyperref[neg:lineorder]{7}, \hyperref[neg:neutralcurve]{8}, \hyperref[neg:source]{12} & \hyperref[neg:weighted]{1}, \hyperref[neg:highnonpositive]{3\({}^{+}\)}, \hyperref[neg:shearlimit]{9}, \hyperref[neg:allsources]{10}, \hyperref[neg:witness]{13} & \hyperref[rem:orientation]{11}\\
\midrule
\textbf{12} & \hyperref[proj:units]{1\({}^{+}\)}, \hyperref[proj:plus]{4\({}^{+}\)}, \hyperref[proj:upper]{5\({}^{+}\)} & \hyperref[proj:lower]{2\({}^{+}\)}, \hyperref[proj:saddlegap]{3}, \hyperref[proj:valley]{6\({}^{+}\)} & \hyperref[proj:shift]{8\({}^{+}\)}, \hyperref[proj:flights]{9\({}^{+}\)} & \hyperref[proj:extra_stationary_rem]{7}\\
\textbf{13} & \hyperref[quart:algebra]{5\({}^{+}\)} & \hyperref[quart:jacobi]{1}, \hyperref[quart:surface]{2\({}^{+}\)}, \hyperref[quart:lower]{3\({}^{+}\)}, \hyperref[quart:variation]{4}, \hyperref[quart:comparison]{8}, \hyperref[quart:sign]{9\({}^{+}\)} & \hyperref[quart:adjoint]{6\({}^{+}\)}, \hyperref[quart:impulse]{7\({}^{+}\)} & \textcolor{muted}{--}\\
\textbf{14} & \hyperref[curv:incoming]{2\({}^{+}\)}, \hyperref[curv:criteria]{3\({}^{+}\)} & \hyperref[curv:exterior]{1\({}^{+}\)}, \hyperref[curv:identities]{4\({}^{+}\)}, \hyperref[curv:speed]{8\({}^{+}\)}, \hyperref[curv:bump]{9\({}^{+}\)} & \hyperref[curv:lower]{5\({}^{+}\)}, \hyperref[curv:upper]{6\({}^{+}\)}, \hyperref[curv:signs]{7} & \textcolor{muted}{--}\\
\textbf{15} & \hyperref[jac:integral]{3\({}^{+}\)}, \hyperref[jac:positive]{5\({}^{+}\)}, \hyperref[jac:envelope]{8\({}^{+}\)}, \hyperref[jac:short]{13\({}^{+}\)}, \hyperref[jac:earlyendpoint]{14\({}^{+}\)}, \hyperref[jac:monotone]{15\({}^{+}\)}, \hyperref[jac:coefficient]{17\({}^{+}\)} & \hyperref[conv:jacobi]{1}, \hyperref[jac:coordinates]{2\({}^{+}\)}, \hyperref[jac:clocks]{4\({}^{+}\)}, \hyperref[jac:columns]{6\({}^{+}\)}, \hyperref[jac:curvature]{7\({}^{+}\)}, \hyperref[jac:affinebounds]{9\({}^{+}\)}, \hyperref[jac:late]{10\({}^{+}\)}, \hyperref[jac:earlymax]{11\({}^{+}\)}, \hyperref[jac:earlyexcess]{12\({}^{+}\)}, \hyperref[jac:bumpgap]{16\({}^{+}\)} & \hyperref[jac:sign]{18} & \textcolor{muted}{--}\\
\midrule
\textbf{16} & \hyperref[intro:single]{1} & \textcolor{muted}{--} & \textcolor{muted}{--} & \textcolor{muted}{--}\\
\bottomrule
\end{tabular}
\end{center}

\noindent
These labels describe the scope of the match. Even \emph{Direct} does not certify
the printed derivation or every refinement of the statement. For example, the
multiplicity bound of Theorem~\ref{cub:continuation} and the reduction from
two hyperbolic cycles in Lemma~\ref{neg:sinkind} require the printed arguments.
The Lean proof uses the exclusion of four cycles.
The file \cert{lean/Correspondence.html} specifies the match and lists the Lean
declarations. In \cert{lean/Dependencies.html} select a result to see the other
numbered results it cites and those that cite it.


\partbanner{Mechanical Excursions, Cubic Comparisons, and Extremal Selection}{%
Part~I develops the analytical framework for the proof. We reduce planar quadratic periodic orbits to pairs of
damped mechanical flights, build the variational calculus and cubic comparison surfaces for their return maps,
and prove that four hyperbolic cycles in one nest under the normalization and strict inequalities of Section~5
force a regular periodic orbit with $D=D'=D''=0$ and $D'''\le 0$.}

\section{Periodic disks, transverse coordinates, and mechanical reduction}\label{sec:geometry}

How do periodic orbits of a planar quadratic vector field sit in the plane,
and how are their return maps converted into one-dimensional mechanical comparisons? Because the normal velocity
along any straight line is a polynomial of degree at most two, every periodic disk is convex,
encloses a unique focus or center (a focus for a limit cycle), and has two boundary arcs projecting monotonically
onto any line. These facts restrict the plane to at most two nests. We show how to perturb the field so that each
selected nest retains at least the prescribed number of cycles, all hyperbolic.

Placing a generic real direction at infinity on the horizontal axis puts the field into the
form~\eqref{geom:field} on a half-plane $y>0$ containing the disk. We cut the disk by horizontal chords.
A stretched ordinate $\xi$ removes the quadratic velocity term and gives the damped mechanical
equation~\eqref{geom:mech}, following Cherkas~\cite{Cherkas}, Chicone and Shafer~\cite{ChiconeShafer},
and Zhang et al.~\cite{ZhangBook}. By zero divergence flux, every isolated periodic orbit crosses a sign-changing
zero of the damping coefficient $\varphi(y)$. Folding the two sides of that section onto a common height
coordinate $\omega\ge 0$ reduces each half-orbit up to any further damping zero to the unit-damped equation
$\omega_{ss}+\omega_s+W(\omega)=0$. This section proves these geometric reductions,
records the paired-primitive criterion of Zhang et al.~\cite{ZhangBook} and Zegeling--Kooij~\cite{KZHolling},
and sets out the local return-map notation in Convention~\ref{conv:return}.

The disk geometry and perturbations enter the classification in Part~II.
The folding and return conventions are used in Sections~\ref{sec:excursions}--\ref{sec:cubic} and again in
Section~\ref{sec:oblique} when the same orbit is studied in two projections.
Here $Q$ denotes the homogeneous quadratic part of the field, $T(z)=\det(z,Q(z))$ its angular cubic,
and $H(z)=\det DQ(z)$ the determinant of its Jacobian.

\subsection{Periodic disks and nests}

Throughout this paper, a \emph{periodic orbit} of a planar vector field is the image of a nonconstant periodic
solution, and its \emph{periodic disk} is the compact region it bounds in $\R^2$, including the boundary orbit.
For a real-analytic vector field, the Poincar\'e return map on any local analytic transverse section is real
analytic. We count a periodic orbit as a \emph{limit cycle} only when it is isolated; its \emph{multiplicity} is
the order of the zero of the displacement function (return map minus identity) at the orbit.
A simple zero corresponds to a \emph{hyperbolic} limit cycle, whereas a zero of order at least two corresponds to
a \emph{neutral} limit cycle whose Floquet multiplier equals $1$. Recall that the multiplier of a periodic orbit
equals the exponential of the integral of the divergence over one period.

\begin{lemma}[Geometry of a periodic disk]\label{geom:disk}
A periodic disk of a planar quadratic vector field is convex. Each line meeting its interior cuts the boundary
transversely at the two ends of a chord. The velocity component along a fixed normal to the line has opposite
signs at these ends and has exactly one zero in the open chord, which is simple.
The lengths of parallel chords form a concave function of the transverse coordinate on the projection.

The interior of the disk contains exactly one equilibrium, which is simple and has nonreal eigenvalues.
About this equilibrium, the angular velocity has one strict sign throughout the punctured disk,
and the one-turn return map on any ray emanating from the equilibrium is analytic from the equilibrium through
the boundary. If the second component of the field has the form $\dot y = xy+g$,
then the disk lies strictly on one side of $y=0$, the points $(x,y)=(-g/y,y)$ above its open $y$-projection lie
in its interior, the two endpoints of this projection are ordinary turns,
and no other equilibrium has ordinate in the closed projection.
\end{lemma}

\begin{proof}
For the line and convexity arguments see Tung~\cite{Tung} and Chicone and Tian~\cite{ChiconeTian}.
Vorob'ev~\cite[pp.~369--371]{Vorobev} proved that a periodic orbit of a quadratic field cannot surround a node.
We include the chord argument and its consequences for the enclosed equilibrium and the radial return map.
See also Coppel~\cite{Coppel} and Ye et al.~\cite{Ye}.

\proofstep{1}{Convexity, chords, and concavity of chord lengths}
Let $\Gamma$ be a periodic orbit bounding a disk $\Omega$. Any line meeting $\Gamma$ transversely intersects it
in an even number of points. Along the line, the signs of the velocity component normal to the line must
alternate at consecutive intersections by orientation of the Jordan curve $\Gamma$. On any line, however,
this normal velocity is a univariate polynomial of degree at most $2$,
so it has at most two zeros unless it vanishes identically; in particular, four transverse crossings are impossible.

If $\Omega$ were nonconvex, there would exist a line whose intersection with the interior of $\Omega$ contains
two open intervals separated by an open exterior interval. By Sard's theorem (regular values of the linear
projection orthogonal to the line), an arbitrarily small parallel displacement of this line meets $\Gamma$
transversely while still cutting the interior in at least two separated intervals,
producing at least four transverse crossings, a contradiction. Hence $\Omega$ is convex.

Because $\Gamma$ is smooth and bounds a convex body, every tangent line to $\Gamma$ supports $\Omega$ and
therefore cannot meet the interior of $\Omega$. Consequently, every line meeting the interior of $\Omega$
intersects $\Gamma$ transversely at the two endpoints of a chord. The normal velocity has opposite nonzero signs
at these two endpoints, forcing at least one zero in the open chord; since its degree is at most $2$,
there is exactly one zero in the open chord, and it is simple. Finally,
let $I(c_1)$ and $I(c_2)$ be two parallel chords at transverse coordinates $c_1, c_2$. By convexity of $\Omega$,
for every $\theta\in[0,1]$ the convex combination $(1-\theta)I(c_1)+\theta I(c_2)$ is a segment of length
$(1-\theta)|I(c_1)|+\theta|I(c_2)|$ contained in the chord at coordinate $(1-\theta)c_1+\theta c_2$.
Thus chord length is concave on the projection.

\proofstep{2}{Uniqueness and type of the enclosed equilibrium}
Suppose $p$ is an equilibrium in the interior of $\Omega$. If the linearization $DX(p)$ had a real eigenvalue
with eigenvector $u$, then along the line $p+\R u$ the normal velocity would vanish at $p$ together with its
directional derivative along $u$. Hence this quadratic polynomial would either vanish identically (making the
line invariant) or have a double zero at $p$ (having the same sign on both sides of $p$).
Neither allows opposite nonzero signs at the two endpoints of the chord through $p$.
Therefore $DX(p)$ has no real eigenvalues, so every enclosed equilibrium is simple with nonreal conjugate
eigenvalues and Poincar\'e index $+1$. Since the equilibria in the compact disk $\Omega$ are isolated,
they form a finite set whose indices sum to the index $+1$ of the periodic boundary $\Gamma$.
Thus $\Omega$ contains a unique equilibrium.

\proofstep{3}{Angular monotonicity and analytic radial return}
Translate the unique enclosed equilibrium to the origin, writing $X(z)=Lz+Q(z)$ where $L$ is linear with nonreal
eigenvalues and $Q$ is homogeneous quadratic. Along any line through the origin with unit direction $v$,
the angular velocity at $z=rv$ ($r\ne0$) is
\[
  \det\bigl(v, X(rv)/r\bigr) = \det(v, Lv) + r\det\bigl(v, Q(v)\bigr),
\]
which is affine in the signed radius $r$. At the two chord endpoints $r_-<0<r_+$,
the angular velocity $\dot\theta = \det(v,X(rv)/r)$ has the same strict sign because both the normal velocity
$\det(v,X(rv))$ and the signed radius $r$ change sign between the endpoints. By affineness in $r$,
$\dot\theta$ retains that strict sign throughout $[r_-,r_+]$, hence throughout $\Omega\setminus\{0\}$ and also in
the limit $r\to 0$ where $\dot\theta = \det(v,Lv)\ne 0$.

Choose linear coordinates in which $L$ is a rotation plus a scalar dilation,
so that in polar coordinates $(r,\theta)$ the radial equation $\dd r/\dd\theta = \dot r/\dot\theta$ extends
analytically across $r=0$ (as a function of signed $r$ and $\theta$) with angular velocity $\dot\theta$ bounded
away from zero on the closed polar disk, including the circle $r=0$. By uniqueness of trajectories,
orbits starting in the interior of $\Omega$ remain in $\Omega$ for all forward time.
Hence the one-turn return map on any ray from the origin is real analytic on $[0,r_+]$ and,
by transversality and continuous dependence on initial conditions, extends analytically across the boundary
radius $r_+$. In particular, the displacements on the two sides of any periodic orbit in $\Omega$ can be compared
in a single outward coordinate.

\proofstep{4}{Horizontal chords when $\dot y = xy+g$}
Assume now that $\dot y = xy+g$. On the line $y=0$ we have $\dot y = g$,
which is constant: either $y=0$ is invariant (if $g=0$) or trajectories cross it everywhere in one sense (if
$g\ne 0$). In neither case can a periodic orbit cross $y=0$, so $\Omega$ lies strictly in one open half-plane
$y>0$ or $y<0$. Along each horizontal chord at an interior ordinate $y$,
the vertical velocity $\dot y = xy+g$ is strictly monotone in $x$ and vanishes uniquely at $x=-g/y$; since it has
opposite signs at the two chord endpoints, the point $(-g/y,y)$ lies strictly inside the open chord,
hence in the interior of $\Omega$. At either endpoint of the $y$-projection of $\Omega$,
the boundary is tangent to a horizontal line ($\dot y=0$, so $x=-g/y$),
and the second derivative satisfies $\ddot y = y\dot x + x\dot y = y\dot x \ne 0$ because $y\ne 0$ and $\Gamma$
contains no equilibrium. Thus both endpoints are ordinary turns. Finally,
at these endpoints $(-g/y,y)$ lies on $\Gamma$ where $\dot x\ne 0$, and at interior ordinates $(-g/y,y)$ lies in
the interior of $\Omega$ where only the unique enclosed equilibrium has $\dot x=0$; hence no other equilibrium of
$X$ has ordinate in the closed $y$-projection of $\Omega$.
\end{proof}

\medskip
\noindent\textbf{Marks and nests.}
The \emph{mark} of a periodic disk is the unique equilibrium it encloses.
Two periodic orbits belong to the same \emph{nest} if they enclose the same mark.
A focus is \emph{strong} (hyperbolic) if $\tr DX\ne 0$, and \emph{weak} if $\tr DX=0$.
A mark of trace zero can also be a center. In this case the analytic radial return map of
Lemma~\ref{geom:disk} is the identity near radius zero, hence throughout the disk and in a neighborhood
of its boundary orbit. Thus the mark of an isolated periodic orbit must be a focus.

The two-nest bound and the opposite rotation in the two-nest case are classical~\cite{Tung,Coppel}.
We include the line argument and deduce a necessary sign of $\det DQ$ in the two-nest case.

\begin{lemma}[The number of nests]\label{geom:nests}
A planar quadratic vector field has at most two nests of periodic orbits. If there are two nests,
they rotate in opposite senses and the homogeneous quadratic Jacobian determinant $H(z)=\det DQ(z)$ is strictly
positive somewhere in $\R^2$.
\end{lemma}

\begin{proof}
Periodic disks belonging to distinct nests are disjoint, because nested disks would enclose the same unique mark
by Lemma~\ref{geom:disk}. Suppose two periodic disks from distinct nests rotated in the same sense.
A line meeting both interiors intersects each boundary in two transverse points; along the line,
the normal velocity would then take alternating signs $+,-,+,-$ (or $-,+,-,+$),
forcing at least three sign changes and hence at least three zeros on the line,
contradicting the degree bound $\le 2$. Thus any two distinct nests rotate in opposite senses,
so there can be at most two nests.

If two nests exist, write their marks as $m+v$ and $m-v$ with $v\ne 0$,
and decompose the quadratic field as $X(z)=c+Lz+Q(z)$. Since $Q$ is homogeneous of degree $2$,
the difference $Q(m+v)-Q(m-v)$ equals $2\,DQ(m)v$ (for any bilinear symmetric form $B_Q$ with $Q(z)=B_Q(z,z)$,
$Q(m+v)-Q(m-v)=4B_Q(m,v)=2DQ(m)v$). Subtracting $X(m-v)=0$ from $X(m+v)=0$ therefore yields
\[
  0 = X(m+v) - X(m-v) = 2Lv + 2\,DQ(m)v = 2\,DX(m)v.
\]
Since $v\ne 0$, this forces $\det DX(m)=0$. Now $z\mapsto \det DX(z)$ is a polynomial of degree at most $2$ whose
homogeneous quadratic part is $H(z)=\det DQ(z)$. For any such polynomial, the second difference satisfies
\[
  2H(v) = \det DX(m+v) + \det DX(m-v) - 2\det DX(m) = \det DX(m+v) + \det DX(m-v).
\]
By Lemma~\ref{geom:disk}, both marks have nonreal conjugate eigenvalues, so $\det DX(m\pm v)>0$. Hence $H(v)>0$.
\end{proof}

\subsection{Simultaneous perturbation and generic directions}

Gasull and Santana~\cite{GasullSantana} use a rotation of the vector field to obtain hyperbolic cycles in general
degree. A rotation generally changes the highest-degree terms. For quadratic fields the affine perturbation below
keeps $Q$ fixed and retains at least the selected count separately in each nest.
This is useful when a condition on $Q$ must be preserved. Lemma~\ref{geom:density} subsequently allows $Q$ to
vary when generic directions are needed.

\begin{lemma}[Retention of a finite selection]\label{geom:generic}
If $N$ distinct limit cycles surround one equilibrium of a planar quadratic vector field,
then arbitrarily nearby quadratic fields have at least $N$ hyperbolic limit cycles surrounding the continuation
of that equilibrium. If there are two nests, a single arbitrarily small perturbation retains at least the
selected count of hyperbolic limit cycles in each nest. In both cases the homogeneous quadratic part $Q$ can
initially be kept fixed; subsequently, an arbitrarily small perturbation of all coefficients may avoid any finite
union of proper algebraic exceptional sets.
\end{lemma}

\begin{proof}
Write $X$ for the quadratic vector field, $\rho=\diver X$ for its affine divergence,
and $J=\bigl(\begin{smallmatrix}0 & -1\\ 1 & 0\end{smallmatrix}\bigr)$ for positive rotation through $\pi/2$.

\proofstep{1}{First-order Poincar\'e variation}
We use the classical first variation of a Poincar\'e map (see Perko~\cite{PerkoBook}).
Consider a one-parameter family $X+\epsilon Y$ and let $\xi(t)$ denote the trajectory variation in $\epsilon$ at
$\epsilon=0$ starting from $\xi(0)=0$. Along a solution $z(t)$ of $X$,
differentiating $\det(X(z(t)),\xi(t))$ and using $\dot\xi = DX(z)\xi + Y(z)$ together with the identity
$\det(DX\cdot u, v)+\det(u, DX\cdot v) = (\tr DX)\det(u,v)$ yields
\[
  \frac{\dd}{\dd t}\det(X,\xi) = \rho\det(X,\xi) + \det(X,Y).
\]
Let $\Gamma$ be a neutral limit cycle of $X$ with least period $T_0$,
and set $w(t)=\exp\!\bigl(-\int_0^t \rho(z(s))\,\dd s\bigr)$. Its multiplier is $1$, so $w(T_0)=1$.
Choose an analytic transverse section parametrized outward by $r\mapsto c(r)$ with $c(r_0)=z_0\in\Gamma$,
and let $P_\epsilon(r)$ be the perturbed return map. Since the return-time correction to $\xi(T_0)$ is tangent to
$X(z_0)$, taking the determinant with $X(z_0)$ eliminates it and yields
\begin{equation}\label{geom:var}
  \det\bigl(X(z_0), c'(r_0)\bigr)\,\partial_\epsilon P_\epsilon(r_0)\big|_{\epsilon=0}
  = \int_0^{T_0} w(t)\det\bigl(X(z(t)), Y(z(t))\bigr)\,\dd t.
\end{equation}
The factor $\det(X(z_0), c'(r_0))$ is nonzero and has one fixed sign for all outward sections in a given nest
(determined solely by the sense of rotation of the nest).

\proofstep{2}{Affine Hamiltonian perturbation $Y=J\nabla(a\rho)$}
Let $a:\R^2\to\R$ be any affine function, and set $Y = J\nabla(a\rho)$. Because $a$ and $\rho$ are affine,
$a\rho$ is a polynomial of degree at most two and $Y$ is an affine vector field; in particular $X+\epsilon Y$ has
the same homogeneous quadratic part $Q$ as $X$. Along $\Gamma$,
\[
  \det(X,Y) = \det\bigl(X, J\nabla(a\rho)\bigr) = X\cdot\nabla(a\rho) = \frac{\dd}{\dd t}(a\rho).
\]
Integrating by parts in~\eqref{geom:var} and using $w(T_0)=w(0)=1$ together with periodicity of $a\rho$ gives
\[
  \int_0^{T_0} w(t)\frac{\dd}{\dd t}(a\rho)\,\dd t
  = -\int_0^{T_0} \dot w(t)\,a\rho\,\dd t
  = \int_0^{T_0} w(t)\,a\,\rho^2\,\dd t.
\]
Suppose $a$ has one strict sign throughout the periodic disk $\Omega$.
We claim that the integral $\int_0^{T_0} w(t)a\rho^2\,\dd t$ is nonzero and shares the sign of $a$. Indeed,
if it vanished, then the affine function $\rho$ would vanish identically along the closed curve $\Gamma$; a
nontrivial affine function vanishes only on a straight line, which cannot contain a periodic orbit,
so $\rho\equiv 0$ on $\R^2$. That would make $X$ a planar Hamiltonian vector field,
in which every regular periodic orbit lies in a continuous band of periodic orbits,
contradicting the assumption that $\Gamma$ is isolated.

\proofstep{3}{Splitting even and odd multiplicities simultaneously}
Let $m\ge 2$ be the multiplicity of one of the selected neutral cycles at $r=r_0$,
so that $P_0(r)-r = c_m(r-r_0)^m + O((r-r_0)^{m+1})$ with $c_m\ne 0$.
When the right-hand side of~\eqref{geom:var} is nonzero, $\partial_\epsilon P_\epsilon(r_0)|_{\epsilon=0}\ne 0$,
so the implicit function theorem solves $P_\epsilon(r)-r=0$ near $(r_0,0)$ uniquely for $\epsilon$ as a function
of $r$:
\[
  \epsilon = b(r-r_0)^m + O\bigl((r-r_0)^{m+1}\bigr),\qquad b\ne 0.
\]
Near $r_0$, the graph $r\mapsto\epsilon(r)$ is strictly monotone on each side of $r_0$. Consequently,
for every sufficiently small $\epsilon>0$:
\begin{itemize}
  \item each odd-multiplicity cycle ($m$ odd) yields one simple (hyperbolic) cycle;
  \item each even-multiplicity cycle ($m$ even) yields two hyperbolic cycles if $b>0$ and none if $b<0$.
\end{itemize}
Replacing $a$ by $-a$ negates $\partial_\epsilon P_\epsilon(r_0)|_{\epsilon=0}$ and hence negates $b$.
More generally, the sign of $b$ depends on $a$ only through its sign on the disk. In each nest independently,
choose the sign of $a$ so that at least half of the selected even-multiplicity cycles in that nest have $b>0$.
Then the total number of hyperbolic cycles arising from the selected even-multiplicity cycles is at least their
original count, each odd-multiplicity cycle produces one hyperbolic cycle,
and every cycle that was already hyperbolic ($m=1$) persists as a unique hyperbolic cycle by the implicit
function theorem.

To realize these sign choices simultaneously by a single affine function $a$: if there is one nest,
or if both nests require the same sign, take $a\equiv 1$ or $a\equiv -1$ (giving a constant perturbation $Y$).
If there are two nests requiring opposite signs, their outermost selected periodic disks are disjoint, compact,
and convex by Lemmas~\ref{geom:disk} and~\ref{geom:nests}; hence they are strictly separated by a straight line,
and we take $a$ to be an affine defining function of that line with the chosen sign on each disk.
Choosing $\epsilon>0$ sufficiently small so that the local analysis holds in pairwise disjoint neighborhoods of
all selected cycles yields at least the selected count of hyperbolic cycles in each nest,
with the marks continuing smoothly by simplicity and with $Q$ unchanged. Finally,
hyperbolic limit cycles and simple equilibria persist on an open set in the full coefficient space,
which necessarily intersects the complement of any finite union of proper algebraic hypersurfaces.
\end{proof}

\begin{lemma}[Generic directions]\label{geom:density}
After the perturbation of Lemma~\ref{geom:generic}, one may assume in addition that every mark is strong,
that the binary forms $T(z)=\det(z,Q(z))$ and $H(z)=\det DQ(z)$ have nonzero discriminants,
that the two components of $Q$ have no common projective zero, and that the absolute ratios of the tangential and
normal eigenvalues at any two distinct real saddle directions at infinity are unequal.
\end{lemma}

\begin{proof}
First, the vanishing of the discriminant of $T$, the vanishing of the discriminant of $H$,
and the vanishing of the resultant of the two components of $Q$ define proper algebraic subsets of the space of
homogeneous quadratic pairs $Q$: for $Q(x,y)=(x^2,y^2)$ we have $T(x,y)=xy(y-x)$ (three distinct projective
roots), $H(x,y)=4xy$ (two distinct projective roots), and $x^2=y^2=0$ has no projective solution.

Take $Q$ outside the exceptional sets above. Then $|Q|$ is bounded below by a positive constant on the unit
circle, so all equilibria of nearby fields lie in a common bounded disk.
By Sard's theorem an arbitrarily small constant perturbation makes all equilibria simple.
They are then finite in number, and by compactness and the implicit function theorem every equilibrium of a
nearby field is a continuation of one of them. Next, to make the marks strong while preserving the hyperbolic
cycles, let $z_0$ be one of these equilibria and add $\epsilon(z-z_0)$ to $X$.
This fixes $z_0$ and shifts $\tr DX(z_0)$ by $2\epsilon$, so an arbitrarily small $\epsilon$ makes $\tr
DX(z_0)\ne 0$ while keeping all selected hyperbolic cycles intact. Apply the same perturbation at the
continuation of each remaining equilibrium in turn, with parameter small enough to preserve all previously
nonzero traces and all selected hyperbolic cycles.

Finally, examine the behavior at infinity in polar coordinates $(r,u)$ with reciprocal radius $\rho=1/r$ and unit
vector $v=(\cos u,\sin u)$. Multiplying the physical field by $\rho$ and restricting to the circle at infinity
$\rho=0$ yields $\dot u = T(v)$ with normal equation $\dot\rho = -\rho\,v\cdot Q(v) + O(\rho^2)$ nearby.
At a simple real zero $v$ of $T$, we have $Q(v)=cv$ for a scalar $c=v\cdot Q(v)$,
and the linearization on the Poincar\'e compactification at $(\rho,u)=(0,u_0)$ is triangular with tangential
eigenvalue $\partial_u T(v)\ne 0$ and normal eigenvalue $-c$. Replacing $Q(z)$ by $Q(z)+\ell(z)z$ for a linear
functional $\ell:\R^2\to\R$ leaves $T(z)=\det(z,Q(z))$ identically unchanged while adding $\ell(v)$ to $c$.
Because $\ell$ can be prescribed independently at any two distinct projective directions $[v_1]\ne[v_2]$,
equality of the absolute eigenvalue ratios $|\partial_u T(v_j)/(c_j+\ell(v_j))|$ excludes at most two affine
lines in the space of $\ell$. Similarly we may avoid any finite list of exceptional ratios and exclude vanishing
of the projective image angle derivative $1+\partial_u T(v)/(c+\ell(v))$ at each angular zero.
Since all selected hyperbolic cycles and strong marks persist on an open neighborhood in coefficient space,
finitely many open dense conditions hold simultaneously arbitrarily close to the field.
\end{proof}

\subsection{Mechanical reduction}

We follow the classical reduction to a Li\'enard equation~\cite{Cherkas,Ye}.
For related quadratic normal forms see Coppel~\cite{CoppelQuadratic} and Zegeling~\cite{Zegeling}.
We derive the chart and the change of ordinate to fix the signs used on the two sides of a damping zero.

Every binary cubic $T(z)=\det(z,Q(z))$ has at least one real projective zero; under Lemma~\ref{geom:density},
it is simple. Place a simple real angular direction on the horizontal axis,
so $T(1,0)=0$ and the second component of $Q$ factors as $y(\delta x + \epsilon y)$.
Generically $\delta\ne 0$: writing $Q(x,y)=(ax^2+bxy+cy^2,\, y(\delta x+\epsilon y))$,
we have $T(x,y)=y\bigl((\delta-a)x^2+(\epsilon-b)xy-cy^2\bigr)$, so adding $\ell_1 x\cdot(x,y)$ to $Q$ fixes $T$
(hence the horizontal direction) while shifting $\delta$ by $\ell_1$.
Taking $\delta x+\epsilon y$ as the new abscissa puts the second equation into the form $\dot y = xy + ux + vy +
w$. Translating $(x,y)$ to $(x+v, y+u)$ and renaming the translated coordinates back to $(x,y)$ yields the
canonical form
\begin{equation}\label{geom:field}
  \dot x = qx^2 + (d+By)x + Cy^2 + ey + j,\qquad \dot y = xy+g.
\end{equation}
By Lemma~\ref{geom:disk}, any periodic disk of~\eqref{geom:field} lies strictly on one side of $y=0$; reflecting
$y\mapsto -y$ (which preserves the structure of~\eqref{geom:field} after negating $B,e,g$),
we place the disk in the upper half-plane $y>0$.

\begin{lemma}[Mechanical equation and restoring sign]\label{geom:mechlemma}
In~\eqref{geom:field} on $y>0$, define
\[
  R(y) = \dot x\big|_{x=-g/y},\qquad
  \varphi(y) = d + By - \frac{(1+2q)g}{y},\qquad
  \xi_y = y^{-1-q},\qquad
  v = \dot\xi.
\]
Then the system~\eqref{geom:field} on $y>0$ is equivalent to the damped mechanical equation
\begin{equation}\label{geom:mech}
  \dot v = \varphi(y)\,v + y^{-q}R(y),\qquad
  \diver X = \varphi(y) + (1+2q)\frac{\dot y}{y}.
\end{equation}
On the closed $y$-projection of a periodic disk in $y>0$ with mark ordinate $w$,
one has $R(y)>0$ for $y<w$ and $R(y)<0$ for $y>w$, and the Jacobian determinant of $X$ at the mark equals
$-wR'(w)>0$. The Floquet multiplier of the periodic orbit equals $\exp\oint\varphi(y)\,\dd t$ in physical time,
and the flux integral satisfies
\[
  \int_{\mathrm{disk}} y^{-1-2q}\varphi(y)\,\dd x\,\dd y = 0.
\]
In particular, if the periodic orbit is isolated, then $\varphi$ takes both strict signs on the open
$y$-projection of the disk.
\end{lemma}

\begin{proof}
Since $\xi_y = y^{-1-q}$ and $\dot y = xy+g = y(x+g/y)$, we have
\[
  v = \dot\xi = y^{-1-q}\dot y = y^{-q}\Bigl(x+\frac{g}{y}\Bigr),
  \qquad\text{so}\qquad
  x = y^q v - \frac{g}{y}.
\]
Note that $\dot x - R(y) = (x+g/y)\bigl[q(x-g/y)+d+By\bigr]$. Differentiating $v = y^{-q}(x+g/y)$ along
trajectories gives
\begin{align*}
  \dot v
  &= -q y^{-q-1}\dot y\Bigl(x+\frac{g}{y}\Bigr)
     + y^{-q}\Bigl(\dot x - \frac{g\dot y}{y^2}\Bigr) \\
  &= y^{-q}\Bigl[\dot x - R(y) - q\Bigl(x+\frac{g}{y}\Bigr)^2
     - \frac{g}{y}\Bigl(x+\frac{g}{y}\Bigr)\Bigr] + y^{-q}R(y) \\
  &= y^{-q}\Bigl(x+\frac{g}{y}\Bigr)\Bigl[d + By - \frac{(1+2q)g}{y}\Bigr] + y^{-q}R(y)
   = \varphi(y)\,v + y^{-q}R(y).
\end{align*}
Similarly,
\[
  \diver X = (2q+1)x + d + By
  = d + By - \frac{(1+2q)g}{y} + (1+2q)\Bigl(x+\frac{g}{y}\Bigr)
  = \varphi(y) + (1+2q)\frac{\dot y}{y},
\]
establishing~\eqref{geom:mech}.

The map $(x,y)\mapsto(\xi(y), v(x,y))$ is a smooth diffeomorphism on the half-plane $y>0$,
so the Jacobian determinant of the vector field at the mark $(-g/w,w)$ is preserved.
In the coordinates $(\xi,v)$, the mark lies at $v=0$, $y=w$, where $R(w)=0$,
and the derivative of the restoring term $y^{-q}R(y)$ with respect to $\xi$ at $y=w$ is
\[
  \frac{\dd}{\dd\xi}\bigl(y^{-q}R(y)\bigr)\Big|_{y=w}
  = y^{1+q}\bigl(y^{-q}R'(y) - qy^{-q-1}R(y)\bigr)\Big|_{y=w}
  = wR'(w).
\]
Hence the Jacobian matrix in $(\xi,v)$ at the mark is $\bigl(\begin{smallmatrix}0 & 1\\ wR'(w) &
\varphi(w)\end{smallmatrix}\bigr)$, whose determinant is $-wR'(w)$. By Lemma~\ref{geom:disk},
this determinant is strictly positive, so $R'(w)<0$. Any second zero of $R$ on the closed $y$-projection would
furnish a second equilibrium $(-g/y,y)$ with ordinate in the closed projection,
which Lemma~\ref{geom:disk} forbids. Therefore $R(y)>0$ below $w$ and $R(y)<0$ above $w$ on the closed projection.

Around any periodic orbit in $y>0$, the logarithmic derivative $\dot y/y = \frac{\dd}{\dd t}\log y$ integrates to
zero, so~\eqref{geom:mech} gives $\oint\diver X\,\dd t = \oint\varphi(y)\,\dd t$, proving the multiplier formula.
We use $y^{-1-2q}$ as a Dulac function (for this method in quadratic systems see Cherkas and
Zhilevich~\cite{CherkasZhilevich}, Coppel~\cite{Coppel}, and Ye et al.~\cite{Ye}).
Its logarithmic derivative along the field cancels the second term in the divergence, giving
\[
  \diver\bigl(y^{-1-2q}X\bigr)
  = y^{-1-2q}\Bigl(\diver X - (1+2q)\frac{\dot y}{y}\Bigr)
  = y^{-1-2q}\varphi(y).
\]
By the divergence theorem on the periodic disk $\Omega$, the outward flux of $y^{-1-2q}X$ across $\partial\Omega$
vanishes because $X$ is tangent to $\partial\Omega$, whence $\int_\Omega y^{-1-2q}\varphi(y)\,\dd x\,\dd y = 0$.
Since $y^{-1-2q}>0$, either $\varphi$ takes both strict signs on the open $y$-projection of $\Omega$,
or $\varphi\equiv 0$ identically on the projection (hence identically on $y>0$ by analyticity).
In the latter case,~\eqref{geom:mech} is conservative with first integral $\mathscr E(\xi,v) = \tfrac12 v^2 -
\int y^{-q}R(y)\,\dd\xi$. Its gradient $(-y^{-q}R(y), v)$ vanishes only at equilibria and is therefore nowhere
zero on the periodic orbit; consequently, the level curves of $\mathscr E$ foliate a neighborhood of the orbit by
periodic trajectories, contradicting isolation.
\end{proof}

When $q>1/2$ and the damping function $\varphi(y)$ has two simple positive zeros,
convexity of the periodic disk together with the zero-flux identity of Lemma~\ref{geom:mechlemma} yields a strict
lower bound on the ordinate $y$ of any periodic disk.

\begin{lemma}[Projection when both damping zeros are positive]\label{two:projection}
In~\eqref{geom:field}, assume $q>1/2$ and suppose that $By^2+dy-(1+2q)g$ has two simple positive zeros $r_1<r_2$.
Then every point of any periodic disk in $y>0$ satisfies
\[
  y > r_1\,\frac{2q-1}{2q+1}.
\]
\end{lemma}

\begin{proof}
Rescale the ordinate by setting $\tilde y = y/r_1$, drop the tilde, and write $K = r_2/r_1 > 1$.
Let $[l,h]\subset(0,\infty)$ be the closed scaled $y$-projection of the periodic disk. If $l\ge 1$,
the desired bound holds trivially because $(2q-1)/(2q+1)<1$; assume therefore that $l<1$.

Before scaling, the damping coefficient in Lemma~\ref{geom:mechlemma} is $\varphi(y) = (By^2+dy-(1+2q)g)/y$,
which is a nonzero constant multiple of $(y-r_1)(r_2-y)/y$. By Lemma~\ref{geom:mechlemma},
$y\mapsto\varphi(r_1y)$ must change sign on $(l,h)$ and the flux integral vanishes; hence $h>1$ and,
writing $W(y)>0$ for the horizontal chord length of the disk at scaled ordinate $y\in(l,h)$, we obtain
\[
  \int_l^h W(y)(y-1)(K-y)\,y^{-2-2q}\,\dd y = 0.
\]
For $y>K$, the integrand is nonpositive (since $y-1>0$ and $K-y<0$); discarding the interval $[K,h]$ if $h>K$
therefore yields
\[
  \int_l^{\min(K,h)} W(y)(y-1)(K-y)\,y^{-2-2q}\,\dd y \ge 0.
\]
By Lemma~\ref{geom:disk}, $W$ is concave on $[l,h]$ with $W(l)=0$ (at the ordinary turn $y=l$,
the horizontal chord shrinks to a point). Consequently $y\mapsto W(y)/(y-l)$ is nonincreasing on $(l,h)$,
while $y\mapsto K-y$ is strictly positive and strictly decreasing on $(l,\min(K,h))$.
Their product $g(y) = W(y)(K-y)/(y-l)$ is therefore strictly decreasing on $(l,\min(K,h))$.
Since $y-1$ is negative on $(l,1)$ and positive on $(1,\min(K,h))$, we have
\[
  \bigl(g(y)-g(1)\bigr)(y-1) < 0 \qquad\text{for all } y\in(l,\min(K,h))\setminus\{1\}.
\]
Replacing $g(y)$ by the constant $g(1)>0$ therefore strictly increases the integral.
Dividing by $g(1)$ and extending the positive tail from $\min(K,h)$ to $+\infty$ (where $(y-l)(y-1)y^{-2-2q}>0$) gives
\begin{align*}
  0 < \int_l^\infty (y-l)(y-1)\,y^{-2-2q}\,\dd y
  &= \int_l^\infty \bigl(y^{-2q}-(1+l)y^{-1-2q}+l\,y^{-2-2q}\bigr)\,\dd y \\
  &= \frac{l^{1-2q}}{2q-1} - \frac{(1+l)l^{-2q}}{2q} + \frac{l^{-2q}}{2q+1} \\
  &= \frac{l^{-2q}}{2q}\left(\frac{l}{2q-1}-\frac{1}{2q+1}\right).
\end{align*}
Since $q>1/2$ and $l>0$, it follows that $l > (2q-1)/(2q+1)$.
\end{proof}

\subsection{Folding across a damping zero, paired primitives, and matched excursion pairs}

Suppose $A=y_{\mathrm{sec}}>0$ in the open projection of a periodic disk is a simple zero of the damping
coefficient $\varphi(y)$ in~\eqref{geom:mech}. Following Filippov~\cite{Filippov},
we pair positions with the same value of a primitive. Here we use a damping primitive $F(y)$ with $F_y =
\varphi(y)\xi_y = \varphi(y)y^{-1-q}$. Because $\varphi$ changes sign simply at $y_{\mathrm{sec}}$,
$F(y)-F(y_{\mathrm{sec}})$ vanishes to second order at $y_{\mathrm{sec}}$ and has the same sign on both sides of
$y_{\mathrm{sec}}$ locally. Put $\kappa=\sgn\varphi'(A)$. Measuring the two sides of the section
$y=y_{\mathrm{sec}}$ by the common nonnegative height coordinate
\[
  \omega = |F(y) - F(y_{\mathrm{sec}})|,
\]
and introducing the signed damping clock $\dd s = -\varphi(y)\,\dd t$,
we fold the two sides of the section onto $\omega\ge 0$. Specifically,
on both sides up to the next damping zero we have $\omega=\kappa(F(y)-F(A))$,
hence $\omega_y = \kappa\varphi(y)\xi_y$, $\omega_s = \frac{\dd\omega}{\dd y}\frac{\dot y}{-\varphi} =
-\kappa\xi_y\dot y = -\kappa v$ and
\begin{gather*}
  \omega_{ss} = \kappa\frac{\dot v}{\varphi} = -\omega_s + \kappa\frac{y^{-q}R(y)}{\varphi(y)},\\
  \text{that is,}\qquad
  \omega_{ss} + \omega_s + W(\omega) = 0,
  \qquad W(\omega) = -\kappa\frac{y^{-q}R(y)}{\varphi(y)}.
\end{gather*}
Each side uses its own inverse $y(\omega)$. The force has the sign of $R$ below $A$ and of $-R$ above $A$,
while the clock $s$ runs backward in physical time where $\varphi>0$.
At either crossing the two sides have the same limiting velocity $-\kappa v$.
Because $R(y_{\mathrm{sec}})\ne 0$ whenever the mark does not lie on the section,
dividing by $\varphi(y)$ then introduces an inverse-square-root pole in $W(\omega)$ as $\omega\downarrow 0$.
If $R(A)=0$, both forces tend to $-A^{-q}R'(A)/|\varphi'(A)|$. Nonetheless,
every finite excursion with transverse passages across $y=y_{\mathrm{sec}}$ defines a local analytic return map
by the undivided mechanical system~\eqref{geom:mech}, even in the presence of this pole
(Section~\ref{sec:excursions}, Lemma~\ref{flight:regular}, derives the exact endpoint limits of all return
derivatives). At an ordinary turn in increasing height $\omega$, the acceleration equation gives $W(\omega) =
-\omega_{ss} > 0$. If a second zero of $\varphi$ intervenes along an excursion,
we retain the undivided system~\eqref{geom:mech} and the signed clock $\dd s = -\varphi\,\dd t$ across that zero,
where the original height ceases to be monotone. A periodic orbit crossing $y=y_{\mathrm{sec}}$ splits into two
folded excursions---one on each side of $y_{\mathrm{sec}}$---that share both their launch speed and their
terminal speed at $\omega=0$ (Figure~\ref{fig:disk_excursion}).

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
  >=Stealth, font=\scriptsize, line cap=round, line join=round,
  every node/.style={text=ink,inner sep=2pt}
]

\begin{scope}[shift={(-3.97, 0)}]
  \node[font=\footnotesize\bfseries] at (0, 3.42)
    {(a) Periodic disk in the $(x,y)$-plane};

  \draw[dashed, muted, line width=0.7pt] (-3.45, -2.64) -- (3.48, -2.64);
  \node[text=muted, anchor=north east] at (3.47, -2.72) {chart boundary $y=0$};
  \draw[->, muted, line width=0.6pt] (-3.25, -2.25) -- (-2.57, -2.25)
    node[right] {$x$};
  \draw[->, muted, line width=0.6pt] (-3.25, -2.25) -- (-3.25, -1.57)
    node[above] {$y$};

  \def\diskpath{%
    (0.06, 2.15)
    .. controls (1.52, 2.15) and (1.96, 1.06) .. (1.89, 0.35)
    .. controls (1.81,-0.47) and (1.29,-1.55) .. (0.19,-1.55)
    .. controls (-0.98,-1.55) and (-1.82,-0.55) .. (-1.89, 0.35)
    .. controls (-1.96, 1.25) and (-1.34, 2.15) .. (0.06, 2.15) -- cycle}
  \fill[panelbg] \diskpath;
  \begin{scope}
    \clip \diskpath;
    \foreach \yy in {-1.12,-0.74,-0.36,0.02,0.78,1.16,1.54,1.92} {
      \draw[rulecol!75, line width=0.45pt] (-2, \yy) -- (2, \yy);
    }
  \end{scope}

  \draw[densely dotted, ink!72, line width=0.75pt]
    (0.19,-1.55) .. controls (0.10,-0.77) and (0.07,1.01) .. (0.06,2.15);
  \node[anchor=south east, text=muted, align=center] (null) at (-1.92, 1.65)
    {$\dot y=0$\\$x=-g/y$};
  \draw[muted, line width=0.45pt] (null.south east) -- (0.07,1.49);

  \draw[dashed, accent!55, line width=0.65pt]
    (0.07, 1.25)
    .. controls (0.95, 1.25) and (1.33, 0.65) .. (1.28, 0.25)
    .. controls (1.19,-0.47) and (0.75,-0.93) .. (0.14,-0.93)
    .. controls (-0.68,-0.93) and (-1.19,-0.39) .. (-1.24,0.25)
    .. controls (-1.29,0.89) and (-0.67,1.25) .. (0.07,1.25);

  \draw[accent, line width=1.15pt, postaction={decorate},
        decoration={markings, mark=at position 0.69 with {\arrow{Stealth[length=2.3mm]}}}]
    (-1.89, 0.35)
    .. controls (-1.82,-0.55) and (-0.98,-1.55) .. (0.19,-1.55)
    .. controls (1.29,-1.55) and (1.81,-0.47) .. (1.89,0.35);
  \draw[ink, line width=1.15pt, postaction={decorate},
        decoration={markings, mark=at position 0.66 with {\arrow{Stealth[length=2.3mm]}}}]
    (-1.89, 0.35)
    .. controls (-1.96,1.25) and (-1.34,2.15) .. (0.06,2.15)
    .. controls (1.52,2.15) and (1.96,1.06) .. (1.89,0.35);

  \draw[accent, line width=0.8pt] (-3.46,0.35) -- (3.49,0.35);
  \node[anchor=south, fill=panelbg, inner sep=1pt, text=accent]
    at (-0.53,0.46) {$y=y_{\rm sec}$};
  \fill[accent] (-1.89,0.35) circle (2pt);
  \fill[accent] (1.89,0.35) circle (2pt);
  \node[anchor=south] at (-2.75,0.44) {launch};
  \node[anchor=north, align=center] at (-2.75,0.25) {$E$\\$\dot y<0$};
  \node[anchor=south] at (2.76,0.44) {return};
  \node[anchor=north, align=center] at (2.76,0.25) {$M(E)$\\$\dot y>0$};
  \fill[ink] (0.11,-0.30) circle (2.1pt);
  \node[anchor=west, fill=panelbg, inner sep=1pt] at (0.24,-0.30) {focus};

  \node at (0,2.57) {exterior arc $M_e$ (backward)};
  \node[text=accent] at (0,-1.98) {interior arc $M_i$ (forward)};
\end{scope}

\draw[->, accent, line width=0.85pt] (-0.48,1.37) -- (0.66,1.37)
  node[midway,above=2pt,align=center,text=accent] {damping\\clock $s$};

\begin{scope}[shift={(1.05,0)}]
  \node[font=\footnotesize\bfseries] at (2.96,3.42)
    {(b) Damped flight $\omega_{ss}+\omega_s+W(\omega)=0$};

  \def\flightpath{%
    (0,1.95) .. controls (0.82,1.88) and (1.66,1.74) .. (2.30,1.56)
    .. controls (3.58,1.20) and (4.70,0.66) .. (4.70,0)
    .. controls (4.70,-0.58) and (3.55,-1.02) .. (2.30,-1.22)
    .. controls (1.55,-1.34) and (0.76,-1.40) .. (0,-1.44)}
  \fill[accent!10] \flightpath -- cycle;
  \draw[->, muted, line width=0.75pt] (-0.25,0) -- (6.00,0)
    node[right] {$\omega$};
  \draw[->, muted, line width=0.75pt] (0,-2.16) -- (0,2.56)
    node[above] {$\omega_s$};
  \draw[accent, line width=1.2pt, postaction={decorate},
        decoration={markings,
          mark=at position 0.34 with {\arrow{Stealth[length=2.3mm]}},
          mark=at position 0.69 with {\arrow{Stealth[length=2.3mm]}}}]
    \flightpath;

  \draw[<->, ink, line width=0.6pt] (2.30,0.01) -- (2.30,1.55)
    node[midway,right] {$p(\omega)$};
  \draw[<->, ink, line width=0.6pt] (2.30,-0.01) -- (2.30,-1.21)
    node[midway,right] {$n(\omega)$};
  \node[anchor=north east] at (2.20,-0.05) {$\omega$};

  \fill[accent] (0,1.95) circle (2.1pt);
  \fill[accent] (4.70,0) circle (2.1pt);
  \fill[accent] (0,-1.44) circle (2.1pt);
  \node[anchor=south west] at (0.09,2.02) {$p=\sqrt{2E}$};
  \node[anchor=north west] at (0.09,-1.52) {$-n=-\sqrt{2M(E)}$};
  \node[anchor=north west,align=left] at (4.75,-0.12) {turn $h$\\$W(h)>0$};

  \node[text=accent,align=center] at (1.15,0.80) {Area $\mathcal A$\\$=E-M(E)$};
  \node[text=muted,anchor=south] at (4.00,1.54) {outgoing ($\omega_s>0$)};
  \node[text=muted,anchor=north] at (4.06,-1.30) {returning ($\omega_s<0$)};
\end{scope}
\end{tikzpicture}
\caption{Geometric reduction of a periodic orbit of~\eqref{geom:field} in $y>0$: the convex periodic disk and its
horizontal chords, the transverse section $y=y_{\mathrm{sec}}$ at a simple zero of the damping coefficient
$\varphi$, and one folded unit-damping mechanical excursion in $(\omega,\omega_s)$ coordinates.
The arrows on the disk show the directions of the half-returns, one forward and one backward in physical time.}
\label{fig:disk_excursion}
\end{figure}

Zhang et al.~\cite{ZhangBook} and Zegeling and Kooij~\cite[Theorem~2.14]{KZHolling} give a paired-primitive
criterion for excluding limit cycles. We prove the necessary condition below for every periodic orbit in the
stated setting.

\begin{lemma}[Paired primitives]\label{geom:pair}
Consider the Li\'enard system $x'=v$, $v'=-f(x)v-g(x)$ with $f,g\in C^1(I)$ on an open interval $I$ containing a
simple zero $w$ of $g$ such that $(x-w)g(x)>0$ for all $x\in I\setminus\{w\}$. Write $F'=f$ and $G'=g$.
Any periodic orbit lying in $I\times\R$ and enclosing $(w,0)$ has points $l<w<r$ in its $x$-projection such that
$F(l)=F(r)$ and $G(l)=G(r)$. In particular,
\[
  \int_l^r \bigl(g(x) - \gamma F(x)f(x)\bigr)\,\dd x = 0
\]
for every constant $\gamma\in\R$.
\end{lemma}

\begin{proof}
Use Filippov's transformation~\cite{Filippov}, now pairing positions by the restoring primitive $G$.
The coordinates are
\[
  u = \sgn(x-w)\sqrt{2\bigl(G(x)-G(w)\bigr)},\qquad Y = v + F(x) - F(w).
\]
Because $g$ vanishes simply at $w$ with $g'(w)>0$ and $(x-w)g(x)>0$ on $I\setminus\{w\}$,
the map $x\mapsto u(x)$ is a $C^1$ diffeomorphism from $I$ onto an open interval containing $0$,
with $\dd u/\dd x = g(x)/u > 0$ throughout $I$ (taking the positive limit $\sqrt{g'(w)}$ at $x=w$).
Set $\widetilde F(u)=F(x(u))-F(w)$. Differentiating along trajectories gives
\[
  u' = \frac{g(x)}{u}\bigl(Y-\widetilde F(u)\bigr),\qquad
  Y' = v'+f(x)v = -g(x) = -\frac{g(x)}{u}\,u.
\]
Rescaling time by the strictly positive factor $g(x)/u$ transforms the system into
\[
  \dot u = Y - \widetilde F(u),\qquad \dot Y = -u.
\]
On the vertical axis $u=0$, we have $\dot u = Y$, so the open half-axis $Y>0$ is crossed strictly from left to
right and $Y<0$ strictly from right to left. Successive crossings along the axis alternate in direction by the
Jordan curve theorem. Hence the periodic orbit intersects the axis $u=0$ in exactly two points $(0,Y_0)$ and
$(0,Y_1)$ with $Y_0<0<Y_1$, dividing the orbit into two arcs lying in $u>0$ and $u<0$ on which $u$ is a
single-valued function of $Y\in[Y_0,Y_1]$ (since $\dot Y = -u$ has constant sign on each open half-plane).

Set $E_\pm(Y) = \tfrac12 u_\pm(Y)^2 \ge 0$ for the two arcs, and define $F_\pm(E) = \widetilde F(\pm\sqrt{2E})$.
On $(Y_0,Y_1)$, both functions satisfy
\[
  \frac{\dd E_\pm}{\dd Y} = u_\pm\,\frac{\dot u_\pm}{\dot Y_\pm}
  = u_\pm\,\frac{Y-\widetilde F(u_\pm)}{-u_\pm}
  = F_\pm\bigl(E_\pm(Y)\bigr) - Y,
\]
with $E_\pm(Y_0)=E_\pm(Y_1)=0$. Let $a\in\{+,-\}$ label the arc attaining the larger maximum value of $E$ on
$[Y_0,Y_1]$, and let $b$ be the opposite sign; thus $F_a$ is defined on $[0,\max E_a]\supset[0,\max E_b]$,
requiring no inverse potential outside the projection of the orbit. The difference $\Delta E(Y) = E_a(Y)-E_b(Y)$
satisfies the linear differential equation
\[
  \frac{\dd(\Delta E)}{\dd Y} = c(Y)\,\Delta E + \Bigl(F_a\bigl(E_b(Y)\bigr) - F_b\bigl(E_b(Y)\bigr)\Bigr),
\]
where $c(Y) = F_a[E_a(Y),E_b(Y)]$ is the divided difference of $F_a$ (interpreted as $F_a'(E_a(Y))$ whenever
$E_a(Y)=E_b(Y)$). Because $Y_0<0<Y_1$, we have $\frac{\dd E_\pm}{\dd Y}(Y_j) = -Y_j \ne 0$,
so $E_a$ and $E_b$ vanish linearly at both endpoints $Y_0$ and $Y_1$.
Since $F_a'(E) = \pm \widetilde F'(\pm\sqrt{2E})/\sqrt{2E} = O(E^{-1/2})$ as $E\downarrow 0$,
the coefficient $c(Y)$ is integrable on $[Y_0,Y_1]$. Multiplying by the integrating factor $\exp(-\int_{Y_0}^Y
c(s)\,\dd s)$ and integrating from $Y_0$ to $Y_1$, where $\Delta E$ vanishes at both ends, gives
\[
  0 = \int_{Y_0}^{Y_1} \exp\!\left(-\int_{Y_0}^Y c(s)\,\dd s\right)
      \Bigl(F_a\bigl(E_b(Y)\bigr) - F_b\bigl(E_b(Y)\bigr)\Bigr)\,\dd Y.
\]
Hence the continuous factor $F_a(E_b(Y))-F_b(E_b(Y))$ vanishes at some interior point $Y_*\in(Y_0,Y_1)$,
where $E_*=E_b(Y_*)>0$. The two positions $l<w<r$ corresponding to $u=-\sqrt{2E_*}$ and $u=+\sqrt{2E_*}$ both lie
in the projection of the orbit and satisfy $G(l)=G(w)+E_*=G(r)$ and $F(l)=F(r)$. Finally,
for every constant $\gamma\in\R$,
\[
  \int_l^r \bigl(g(x)-\gamma F(x)f(x)\bigr)\,\dd x
  = \Bigl[G(x)-\frac{\gamma}{2}F(x)^2\Bigr]_l^r = 0. \qedhere
\]
\end{proof}

The order of subtraction in a comparison of two half-returns matters.
We use $D$ for the forward return displacement and $\mathcal D_{ab}$ for the difference of half-returns in the
order $a,b$.

\begin{convention}[Regular matched excursion pairs and local return maps]\label{conv:return}
Let $M_i, M_e$ be $C^1$ energy-return (half-return) maps defined on a common open launch-energy interval
$J\subset(0,\infty)$ with strictly positive derivatives $M_j'(E)=e^{-t_j(E)}>0$ ($j\in\{i,e\}$),
where $t_j$ denotes the signed damping-weighted duration of excursion $j$ (Lemma~\ref{flight:energy}).
\begin{enumerate}[label=(\alph*)]
  \item A \emph{regular launch} is a datum (launch energy and parameters) at which the specified excursions exist
  in finite time, meet the return section transversely, and remain defined on the same branches for all nearby
  data. For mechanical flights this entails nonzero section speeds and ordinary turns in regular coordinates,
  using the undivided equation~\eqref{geom:mech} across any second damping zero and the regularized passages of
  Lemma~\ref{flight:regular} at an inverse-square-root section pole. A \emph{regular limit} is a regular launch
  whose local maps coincide with the limits of the approaching maps; for abstract scalar maps only this local
  definition and agreement are required.
  \item For either ordering $(a,b)$ of the excursions, write $\mathcal D_{ab}=M_a-M_b$ on $J$ and
  $P_{ab}=M_b^{-1}\circ M_a$ on the open set $J_{ab}=\{E\in J:M_a(E)\in M_b(J)\}$.
  Every regular match $M_a(E_0)=M_b(E_0)$ has a neighborhood in $J_{ab}$. When the order has been specified,
  we may abbreviate $\mathcal D_{ab}$ to $\mathcal D$.
  \item For $E\in J_{ab}$ the fundamental theorem of calculus gives
  \begin{equation}\label{geom:returngap}
    \mathcal D_{ab}(E)
    = \bigl(P_{ab}(E)-E\bigr)\int_0^1 M_b'\bigl(E+\theta(P_{ab}(E)-E)\bigr)\,\dd\theta.
  \end{equation}
  The factor on the right is positive and equals $M_b'(E_0)$ at a match. For $C^k$ maps ($k\ge 1$),
  the two differences therefore vanish to the same order through $k$.
  If the first nonzero derivative has order $m\le k$, then
  \[
     \mathcal D_{ab}^{(m)}(E_0)=M_b'(E_0)(P_{ab}-\id)^{(m)}(E_0).
  \]
  \item Exchanging the excursions gives $\mathcal D_{ba}=-\mathcal D_{ab}$ and $P_{ba}=P_{ab}^{-1}$ near a match.
  Write $P$ for the forward return in the stated time orientation and $D=P-\id$ for its displacement.
  If $a$ runs forward and $b$ backward from the same launch, $P=P_{ab}$.
  Thus when the interior arc $i$ runs forward, $\mathcal D_{ie}$ has the sign of $D$ and $\mathcal D_{ei}$ has
  the opposite sign. When the exterior arc $e$ runs forward these signs are reversed.
  A change of clock that reverses physical time must therefore be accounted for before transferring a sign.
  \item When $E=0$ is a boundary endpoint and both forces have the same positive limit there,
  Lemma~\ref{ext:gaporder} gives existence and asymptotics of both compositions on a punctured interval under its
  stated regularity assumptions.
\end{enumerate}
\end{convention}


\section{Comparison calculus for damped mechanical excursions}\label{sec:excursions}\label{sec:flights}

After the mechanical reduction of Section~\ref{sec:geometry}, comparing the two sides of a transverse section
becomes a question about two solutions of the unit-damped equation $x_{ss}+x_s+W(x)=0$ that leave $x=0$ with
positive speed, reach a turn at $h>0$, and return to $x=0$. Two parametrizations work together throughout the
paper. In height $x\in[0,h]$, the kinetic-energy loss equals the phase-plane area enclosed by the outgoing and
returning speed curves. In partial duration $t=t(x)\in[0,t_0]$, the elapsed time between the two crossings of
height $x$, which increases from zero at the turn to $t_0$ at the section,
the two flights can be compared without knowing the ratio of their turning heights or initial forces.

The link between the two viewpoints is Lemma~\ref{flight:energy}. Equal first derivatives of two energy-return
maps force equal total durations $t_0$, placing both flights on the same duration interval $[0,t_0]$.
In that shared clock, the variables $z=(p-n)/(p+n)$ and $-b$, where $b=\sigma+j(z)$,
satisfy a two-dimensional cooperative system driven by $W'(x)$, where $W'=1/4$ marks the vanishing potential in
the conjugated Jacobi equation. At the same time, the scaled first duration derivative $T$ and the scaled
negative Schwarzian derivative $G$ obey linear first-order transport equations~\eqref{flight:tg} along the flight.

Here $Q$ normalizes the energy variation. We use these scalars for the cubic comparisons in
Section~\ref{sec:cubic} and for the sign of the third derivative in Part~III.
The height comparisons and continuation of return zeros are also used in Parts~I and~II.
Throughout the flight calculus, $B(t,z)$ and $C(t,z)$ denote the two functions in~\eqref{flight:tg}.
The unadorned constants $B,C$ in~\eqref{geom:field} are coefficients of the planar field.
We write $z_{1/4},T_{1/4}$ for the affine responses at the critical slope $1/4$.
Section~\ref{sec:cubic} also uses $z_c,T_c$ at $c=2/9$.

Subsections~\ref{subsec:area}--\ref{subsec:continue} assemble this comparison calculus in order of dependence.
They cover area and duration inequalities, the response and transport system,
regularity at inverse-square-root poles and $C^1$ joins together with the force-variation density,
the Jacobi--Dirichlet representation and affine benchmark family, common-return line tests,
and finally continuation of zeros and the small-energy return-order lemma.
Background on Li\'enard comparisons may be found in Filippov~\cite{Filippov}, Zhang~\cite{ZhangZF}, and Lins,
de Melo, and Pugh~\cite{LMP}, and background on Sturm comparison and monotone systems in Sturm~\cite{Sturm} and
Smith~\cite{Smith}.

\subsection{Speeds, swept area, and duration}\label{subsec:area}

\noindent\textbf{Flights and endpoints.}
A \emph{flight} is an excursion of the unit-damping equation
\[
  x_{ss} + x_s + W(x) = 0
\]
from $x=0$ up to height $h>0$ and back, with elapsed time $s$.
On $0\le x<h$ write $x_s=p(x)>0$ on the outward leg and $x_s=-n(x)<0$ on the return leg.
Figure~\ref{fig:flight} shows the two ways of joining the legs.
\begin{itemize}
  \item An \emph{ordinary flight} has an \emph{ordinary turn} at $h$, where $p(h)=n(h)=0$
  and $W(h)>0$. Its \emph{turn slope} is $W'(h)$.
  \item A \emph{cut} joins the legs at $h$ with $p(h)=n(h)>0$.
  We allow a cut only when explicitly stated.
\end{itemize}
At a \emph{regular section} the force is finite and locally $C^1$. Both passages must be transverse
($p,n>0$). We distinguish this from a \emph{regular launch} in Convention~\ref{conv:return}(a),
which also allows a pole at the section.

Unless stated otherwise, $W$ is analytic on $(0,h)$ and one-sided analytic at an ordinary turn.
A \emph{one-sided analytic} piece agrees up to the endpoint with a convergent power series about it.
A \emph{$C^1$ join} of two such pieces means that their values and first height derivatives agree at the join.

At the starting section we allow $rW(r^2)$ analytic at $r=0$, where $r=\sqrt{x}$.
A nonzero constant term gives an inverse-square-root pole. To see why launch derivatives survive this pole,
write $y_\pm=x_s^2/2$ on the two legs. Then
\[
  \frac{\dd y_\pm}{\dd r}=\mp2r\sqrt{2y_\pm}-2rW(r^2),\qquad
  \left|\frac{\dd s}{\dd r}\right|=\frac{2r}{\sqrt{2y_\pm}}.
\]
The section energies are positive, so these equations are regular at $r=0$.
The short endpoint passages and their inverses thus preserve the available regularity of the return
at an interior section. Lemma~\ref{flight:regular} gives the precise derivative orders, including at joins.

\begin{lemma}[Area and speeds]\label{flight:area}
On any flight (including one ending at a cut),
\begin{align}
  p_x &= -1 - \frac{W}{p}, & n_x &= 1 - \frac{W}{n}, \label{flight:speeds}\\
  \tfrac12\bigl(p(x)^2 - n(x)^2\bigr) &= \int_x^h \bigl(p(u)+n(u)\bigr)\,\dd u > 0
  \qquad (0\le x < h). \label{flight:loss}
\end{align}
For the following comparisons, assume two flights share the same section speeds $(p(0),n(0))$; then their total
area integrals at $x=0$ are equal. The same applies after shifting the two sections to new heights and measuring
height from each new section, provided the two speed pairs agree there.
\begin{enumerate}[label=(\alph*)]
  \item If two flights end at turns and their forces satisfy a weak order ($W_e\ge W_i$ or $W_e\le W_i$) on their
  common projection, then the forces are equal throughout that common projection and their turning heights coincide.
  \item If flight $e$ ends at a turn, flight $i$ ends at a turn or a cut,
  and $W_e-W_i$ starts positive near $x=0$ and changes sign at most once to negative on the common projection
  (allowing isolated equalities), then $h_e > h_i$.
\end{enumerate}
In~(b), an interior turn of flight $i$ may occur at a second simple damping zero provided it is an ordinary turn
in the undivided mechanical equation~\eqref{geom:mech}.
If there is no switch, $(a)$ rules out two zero-speed turns. In this case $i$ must end at a cut.
\end{lemma}

\begin{proof}
Using $x$ as the independent variable on the outgoing ($x_s=p$) and returning ($x_s=-n$) branches transforms
$x_{ss}+x_s+W(x)=0$ into $p\,p_x = -p - W$ and $n\,n_x = n - W$, yielding~\eqref{flight:speeds}.
Subtracting the two energy equations gives $\frac{\dd}{\dd x}\bigl(\tfrac12(p^2-n^2)\bigr) = -(p+n)$; integrating
from $x$ to $h$, where $p(h)=n(h)$ holds at both a turn and a cut, yields~\eqref{flight:loss}.

For two flights $e$ and $i$ with common section speeds, put
\[
  Y_p(x) = \tfrac12\bigl(p_e(x)^2 - p_i(x)^2\bigr),\qquad
  Y_n(x) = \tfrac12\bigl(n_e(x)^2 - n_i(x)^2\bigr),\qquad
  H(x) = W_e(x) - W_i(x).
\]
Subtracting the kinetic-energy equations gives the linear differential equations
\[
  Y_p'(x) = a_p(x)\,Y_p(x) - H(x),\qquad
  Y_n'(x) = a_n(x)\,Y_n(x) - H(x),
\]
with $a_p = -2/(p_e+p_i)$ and $a_n = 2/(n_e+n_i)$. Thus for any interval $[a,b]$ inside the closed common projection,
\begin{equation*}
  Y_p(b) = e^{\int_a^b a_p}\,Y_p(a) - \int_a^b e^{\int_x^b a_p}H(x)\,\dd x,
  \qquad
  Y_n(b) = e^{\int_a^b a_n}\,Y_n(a) - \int_a^b e^{\int_x^b a_n}H(x)\,\dd x.
\end{equation*}
At a section pole the coefficients are integrable by the nonzero section speeds and integrability of the forces.
Let us verify integrability of $a_p, a_n$, and $H$ up to a common turn $h$:
\begin{itemize}
  \item At an ordinary turn in unit damping, both speeds vanish as square roots of $h-x$, so $a_p,
  a_n = O((h-x)^{-1/2})$ are integrable and $H$ is bounded.
  \item At a second simple damping zero of the undivided mechanical equation~\eqref{geom:mech},
  the remaining folded height $h-x$ vanishes to second order in the mechanical distance to that zero,
  while the undivided speed magnitude (which equals the folded speed magnitude) vanishes as the square root of
  that mechanical distance at an ordinary mechanical turn. Hence the speeds vanish as fourth roots of $h-x$,
  while the divided force $W$ has at most an inverse-square-root singularity $(h-x)^{-1/2}$.
  Both coefficients $a_p, a_n$ and the forcing $H$ remain integrable up to $h$.
\end{itemize}

Now prove~(b). Since $Y_p(0)=Y_n(0)=0$ and $H\ge 0$ (not identically zero on any initial subinterval,
with only isolated equalities allowed) up to the switch height $c$, the variation-of-constants formulas with
$a=0$ yield $Y_p(x)<0$ and $Y_n(x)<0$---that is, $p_e(x)<p_i(x)$ and $n_e(x)<n_i(x)$---for all $x\in(0,c]$ (or on
$(0,\min(h_e,h_i)]$ if there is no switch).
\begin{itemize}
  \item If there is no switch on the common projection and $h_e\le h_i$,
  then $p_e(x)<p_i(x)$ and $n_e(x)<n_i(x)$ throughout $(0,h_e)$, giving $\int_0^{h_e}(p_e+n_e)\,\dd x <
  \int_0^{h_i}(p_i+n_i)\,\dd x$, which contradicts equal areas~\eqref{flight:loss} at $x=0$.
  (Note that if flight $i$ ends at a turn rather than a cut, $p_e<p_i$ would already forbid $h_e>h_i$,
  since $p_e(h_i)\le p_i(h_i)=0$ would be impossible; thus an unswitched positive force difference is possible
  only when flight $i$ ends at a cut.)
  \item If there is a switch at $c<\min(h_e,h_i)$ after which $H\le 0$,
  suppose for contradiction that $h_e\le h_i$. Because flight $e$ ends at a turn,
  $p_e(h_e)=n_e(h_e)=0\le p_i(h_e), n_i(h_e)$, so $Y_p(h_e)\le 0$ and $Y_n(h_e)\le 0$.
  Integrating backward from $b=h_e$ to any $x\in(c,h_e)$, where $H\le 0$, gives
  \[
    Y_p(x) = e^{-\int_x^{h_e}a_p}Y_p(h_e) + \int_x^{h_e} e^{-\int_x^u a_p}H(u)\,\dd u \le 0,
  \]
  and similarly $Y_n(x)\le 0$ on $[c,h_e]$. Combined with the strict inequalities $p_e<p_i$ and $n_e<n_i$ on
  $(0,c]$, we obtain $\int_0^{h_e}(p_e+n_e)\,\dd x < \int_0^{h_i}(p_i+n_i)\,\dd x$,
  again contradicting equal areas at $x=0$. Hence $h_e>h_i$.
\end{itemize}

For~(a), suppose both flights end at turns and $H=W_e-W_i\ge 0$ on $[0,\min(h_e,h_i)]$.
If $H$ were strictly positive anywhere on the common interval, then from that point onward the
variation-of-constants formulas yield $Y_p<0$ and $Y_n<0$ strictly up to $\min(h_e,h_i)$. If $h_e\ge h_i$,
evaluating at $h_i$ gives $0\le p_e(h_i)^2 < p_i(h_i)^2 = 0$, a contradiction; if $h_e<h_i$,
then $p_e\le p_i$ and $n_e\le n_i$ on $[0,h_e]$ with strict inequality on a subinterval,
contradicting equal areas at $x=0$. Reversing roles handles $H\le 0$.
Thus $W_e\equiv W_i$ on the common interval, whence $p_e\equiv p_i$, $n_e\equiv n_i$, and $h_e=h_i$.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[>=Latex, line cap=round, line join=round, scale=1.0]
  \begin{scope}[xshift=0cm]
    \draw[->, muted, thin] (0,-1.5) -- (0,2.2) node[left, ink] {$v$};
    \draw[->, muted, thin] (0,0) -- (5.2,0) node[below, ink] {$x$};
    \node[left, muted] at (0,0) {$0$};
    \node[below right, muted] at (4.3,0) {$h$};
    \fill[panelbg] (0,1.6) .. controls (2.86667,0.93333) and (4.3,0.4) .. (4.3,0)
                   .. controls (4.3,-0.4) and (2.86667,-0.66667) .. (0,-0.8) -- cycle;
    \draw[rulecol, thin] (0,0) -- (4.3,0);
    \draw[accent, thick, postaction={decorate, decoration={markings, mark=at position 0.52 with {\arrow{>}}}}]
      (0,1.6) .. controls (2.86667,0.93333) and (4.3,0.4) .. (4.3,0);
    \draw[accent, thick, postaction={decorate, decoration={markings, mark=at position 0.52 with {\arrow{>}}}}]
      (4.3,0) .. controls (4.3,-0.4) and (2.86667,-0.66667) .. (0,-0.8);
    \fill[accent] (4.3,0) circle (2pt);
    \node[accent, above] at (2.1,1.15) {$p(x)$};
    \node[accent, below] at (2.1,-0.68) {$-n(x)$};
    \node[ink, above right] at (4.25,0.45) {\small Turn};
  \end{scope}
  \begin{scope}[xshift=7.0cm]
    \draw[->, muted, thin] (0,-1.5) -- (0,2.2) node[left, ink] {$v$};
    \draw[->, muted, thin] (0,0) -- (5.2,0) node[below, ink] {$x$};
    \node[left, muted] at (0,0) {$0$};
    \node[below right, muted] at (4.3,0) {$h$};
    \fill[panelbg] (0,1.65) -- (4.3,1.1) -- (4.3,-1.1) -- (0,-0.55) -- cycle;
    \draw[rulecol, thin] (0,0) -- (4.3,0);
    \draw[muted, dashed, thick] (4.3,-1.1) -- (4.3,1.1);
    \draw[accent, thick, postaction={decorate, decoration={markings, mark=at position 0.52 with {\arrow{>}}}}]
      (0,1.65) -- (4.3,1.1);
    \draw[accent, thick, postaction={decorate, decoration={markings, mark=at position 0.52 with {\arrow{>}}}}]
      (4.3,-1.1) -- (0,-0.55);
    \fill[accent] (4.3,1.1) circle (2pt);
    \fill[accent] (4.3,-1.1) circle (2pt);
    \node[accent, above] at (2.1,1.5) {$p(x)$};
    \node[accent, below] at (2.1,-0.9) {$-n(x)$};
    \node[ink, above] at (4.3,1.25) {\small Cut};
  \end{scope}
\end{tikzpicture}
\caption{Velocity $v$ against height $x$ for a unit-damping flight. On the left,
both branches meet at rest at an ordinary turn ($p(h)=n(h)=0$). On the right,
the flight ends at a cut where outgoing and returning velocities have equal nonzero magnitude ($p(h)=n(h)>0$);
the dashed vertical segment is not a trajectory. In both panels, the shaded area $\int_0^h(p+n)\,\dd x$ equals
the kinetic-energy loss $\tfrac12(p(0)^2-n(0)^2)$ between the two passages at $x=0$.}
\label{fig:flight}
\end{figure}

As concrete examples illustrating Figure~\ref{fig:flight}: on the left,
take $h=1$ and $W(x)=2-\tfrac29(1-x)$; the speeds
\[
  p(x) = 2\sqrt{1-x}+\tfrac23(1-x),\qquad n(x) = 2\sqrt{1-x}-\tfrac23(1-x)
\]
satisfy~\eqref{flight:speeds}, and the swept area $\int_0^1 4\sqrt{1-x}\,\dd x = 8/3$ matches
$\tfrac12\bigl[(8/3)^2-(4/3)^2\bigr]=8/3$. On the right, the cut flight with $h=1$ and $W\equiv 0$ has
$p(x)=3-x$, $n(x)=1+x$, and swept area $\int_0^1 4\,\dd x = 4 = \tfrac12(3^2-1^2)$.

\begin{lemma}[Duration]\label{flight:duration}
Under the one-switch hypotheses of Lemma~\ref{flight:area}(b) (including an interior turn of flight $i$ at a
second simple damping zero), the total duration of the exterior flight $e$ is strictly greater than that of the
interior flight $i$ under any of the following conditions.
\begin{enumerate}[label=(\alph*)]
  \item there is no switch before the cut at $h_i$ (no slope condition required); or
  \item $W_e-W_i$ switches sign at $c\in(0,h_i)$ and $W_e'(x)<1/4$ on $(c,h_e)$; or
  \item $W_e-W_i$ switches sign at $c\in(0,h_i)$ and, with $k=(h_e-c)/(h_i-c)>1$,
  \[
    \frac{1}{k}\,W_e\bigl(c+k(u-c)\bigr) < W_i(u) \qquad (c < u < h_i).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
The total duration of a flight is $\int_0^h(p^{-1}+n^{-1})\,\dd x$.

In case~(a), the proof of Lemma~\ref{flight:area} gives $p_e<p_i$ and $n_e<n_i$ throughout $(0,h_i)$ together
with $h_e>h_i$, so $\int_0^{h_e}(p_e^{-1}+n_e^{-1})\,\dd x > \int_0^{h_i}(p_i^{-1}+n_i^{-1})\,\dd x$ immediately.

In case~(c), define rescaled speeds $\tilde p_e(u) = p_e(c+k(u-c))/k$ and $\tilde n_e(u) = n_e(c+k(u-c))/k$ on
$[c,h_i]$. They satisfy~\eqref{flight:speeds} with the rescaled force $\widetilde W_e(u)=W_e(c+k(u-c))/k$ and
vanish at $u=h_i$, while preserving the duration integral:
\[
  \int_c^{h_e}\bigl(p_e(x)^{-1}+n_e(x)^{-1}\bigr)\,\dd x
  = \int_c^{h_i}\bigl(\tilde p_e(u)^{-1}+\tilde n_e(u)^{-1}\bigr)\,\dd u.
\]
Since $\widetilde W_e(u)<W_i(u)$ on $(c,h_i)$ and $\tilde p_e(h_i)=\tilde n_e(h_i)=0\le p_i(h_i)=n_i(h_i)$,
backward comparison from $h_i$ (using the variation-of-constants formulas from the proof of
Lemma~\ref{flight:area}) yields $\tilde p_e(u)<p_i(u)$ and $\tilde n_e(u)<n_i(u)$ on $(c,h_i)$.
Combining this with $p_e<p_i$ and $n_e<n_i$ on $(0,c]$ proves that the exterior duration strictly exceeds the
interior duration.

In case~(b), suppose for contradiction that the exterior duration $t_e$ satisfies $t_e\le t_i$.
Launch both flights simultaneously at elapsed time $s=0$. Because $p_e<p_i$ and $n_e<n_i$ on $(0,c]$,
flight $e$ takes strictly longer than flight $i$ to climb from $0$ to $c$ and strictly longer to descend from $c$
to $0$. Letting $s_e^+<s_e^-$ be the two passage times of flight $e$ through height $c$ and $s_i^+<s_i^-$ those
of flight $i$, we have $s_i^+ < s_e^+$ and $t_e-s_e^- > t_i-s_i^-$, whence $s_e^- < s_i^-$ (since $t_e\le t_i$).
Thus $[s_e^+,s_e^-]\subset(s_i^+,s_i^-)$.

On $[s_e^+,s_e^-]$, both flights remain at or above height $c$ (in particular $x_i(s)>c$ at both endpoints
$s_e^\pm$, while $x_e(s_e^\pm)=c$). Therefore the height difference $f(s)=x_e(s)-x_i(s)$ is strictly negative at
$s_e^+$ and $s_e^-$, whereas at the exterior turn time $s_*$ we have $f(s_*)=h_e-x_i(s_*)\ge h_e-h_i>0$.
Consider a connected component $(a,b)\subset(s_e^+,s_e^-)$ of $\{s: f(s)>0\}$.
On $(a,b)$ we have $h_e\ge x_e(s)>x_i(s)>c$, where $W_e\le W_i$ and $W_e'<1/4$. Consequently,
on every open smooth subinterval of $(a,b)$,
\[
  -f''(s)-f'(s) = W_e\bigl(x_e(s)\bigr)-W_i\bigl(x_i(s)\bigr)
  \le W_e\bigl(x_e(s)\bigr)-W_e\bigl(x_i(s)\bigr) < \frac{1}{4}\,f(s),
\]
and hence
\[
  \bigl(e^{s/2}f(s)\bigr)'' = e^{s/2}\bigl(f''(s)+f'(s)+\tfrac14 f(s)\bigr) > 0.
\]
Thus $e^{s/2}f(s)$ is strictly convex on each smooth piece of $(a,b)$. At an interior cut of flight $i$,
$x_i'$ jumps downward from $+p_i(h_i)$ to $-n_i(h_i)$, so $f'=x_e'-x_i'$ and $(e^{s/2}f)'$ jump strictly upward.
At a zero-speed turn of flight $i$ (including one at a second simple damping zero,
where both folded speeds tend to zero), $x_i'$ is continuous and so is $(e^{s/2}f)'$.
Therefore $e^{s/2}f$ is strictly convex on the entire interval $[a,b]$,
contradicting $e^{a/2}f(a)=e^{b/2}f(b)=0$ and $f>0$ on $(a,b)$.
\end{proof}

\subsection{Moving the section, normalized variations, and response equations}\label{subsec:response}

For an ordinary flight, let
\[
  t = t(x) = \int_x^h \bigl(p(u)^{-1}+n(u)^{-1}\bigr)\,\dd u
\]
be the remaining duration from the outgoing to the returning passage at height $x$.
As $x$ decreases from the turn $h$ to the section $0$, $t$ increases from $0$ to the full duration $t_0$.
Throughout the response calculus, an overdot $\dot{(\cdot)}=\dd/\dd t$ denotes differentiation with respect to
this increasing partial duration $t$ along a \emph{fixed} flight. By contrast,
launch-energy derivatives are taken at a \emph{fixed} section height, comparing nearby trajectories.

For a smooth planar field the derivative of a transition map is given by the integrated divergence
and a ratio of transverse velocities~\cite{PerkoBook}. Kinetic energy absorbs that ratio at
position sections. We give the argument also for the piecewise smooth and time-reversed passages used below.

\begin{lemma}[Energy derivative and signed duration]\label{flight:energy}
In the undivided mechanical system $\xi_s=v$, $v_s=-f(\xi)v-g(\xi)$, consider a finite oriented orbit arc between
two transverse position sections (possibly the same section). Assume $f$ and $g$ are locally Lipschitz and $C^1$
away from finitely many positions. For the local passage following this arc,
let $M$ map the entering kinetic energy $\tfrac12 v_{\mathrm{in}}^2$ to the terminal kinetic energy $\tfrac12
v_{\mathrm{out}}^2$, using the specified velocity sign at each end. Then $M$ is differentiable at the arc with
\[
  M' = e^{-t},\qquad t = \int_{s_{\mathrm{in}}}^{s_{\mathrm{out}}} f\bigl(\xi(s)\bigr)\,\dd s.
\]
This holds equally for reversed time ($s_{\mathrm{out}}<s_{\mathrm{in}}$),
in the presence of intervening zeros of $f$, and when $|v_{\mathrm{in}}|=|v_{\mathrm{out}}|$.

In particular, for an ordinary unit-damping flight ($f\equiv 1$), write $\mathcal R_x$ for the fixed-height
energy-return map at height $x$ and let $E_+(x), E_-(x)$ be the outgoing and returning kinetic-energy variations
at fixed height $x$ induced by a positive launch-energy variation. At all regular heights $x\in(0,h)$,
\[
  (\log E_+)_x = -\frac{1}{p},\qquad (\log E_-)_x = \frac{1}{n},\qquad
  \mathcal R_x' = \frac{E_-}{E_+} = e^{-t}.
\]
\end{lemma}

\begin{proof}
Write $X(\xi,v)=(v,-f(\xi)v-g(\xi))$ for the vector field and let $Z(s)$ be the trajectory variation with respect
to the entering velocity $v_{\mathrm{in}}$ at fixed elapsed time $s$, so $Z(s_{\mathrm{in}})=(0,1)$.
In the $C^1$ case, $Z$ solves the variational equation $Z_s = DX(\xi(s),v(s))Z$, whence
\[
  \frac{\dd}{\dd s}\det(X,Z) = (\tr DX)\det(X,Z) = -f(\xi(s))\det(X,Z).
\]
At $s=s_{\mathrm{in}}$, $\det(X,Z)=v_{\mathrm{in}}$. At $s=s_{\mathrm{out}}$,
the terminal variation $(0,\partial v_{\mathrm{out}}/\partial v_{\mathrm{in}})$ at fixed position differs from
$Z(s_{\mathrm{out}})$ by a vector parallel to $X$ (coming from the shift in arrival time),
which drops out of the determinant:
\[
  v_{\mathrm{out}}\,\frac{\partial v_{\mathrm{out}}}{\partial v_{\mathrm{in}}}
  = \det\bigl(X(s_{\mathrm{out}}), Z(s_{\mathrm{out}})\bigr)
  = e^{-t}\det\bigl(X(s_{\mathrm{in}}), Z(s_{\mathrm{in}})\bigr)
  = e^{-t} v_{\mathrm{in}}.
\]
Dividing by $v_{\mathrm{in}}\ne 0$ and applying the chain rule to $E_{\mathrm{in}}=\tfrac12 v_{\mathrm{in}}^2$
and $E_{\mathrm{out}}=\tfrac12 v_{\mathrm{out}}^2$ yields $M' = (v_{\mathrm{out}}/v_{\mathrm{in}})\,\partial
v_{\mathrm{out}}/\partial v_{\mathrm{in}} = e^{-t}$, irrespective of the sign of
$s_{\mathrm{out}}-s_{\mathrm{in}}$ or of zeros of $f$.

Under the piecewise-$C^1$ locally Lipschitz hypothesis, any encounter of the compact arc with one of the finitely
many join positions has either $v\ne 0$ (transverse crossing) or $v=0$ and $g\ne 0$ (ordinary turn,
since the arc contains no equilibrium). Every such encounter time is therefore isolated,
so there are only finitely many join hits on the compact arc. The local Lipschitz bound and Gronwall's inequality
uniformly bound the trajectory difference quotients with respect to $v_{\mathrm{in}}$.
Away from the finitely many join times, the linearization error divided by the entering variation tends to zero
pointwise while remaining uniformly bounded across the whole arc. Applying dominated convergence to the integral
form of the difference-quotient equation and Gronwall's inequality shows that the continuous variation $Z$ exists
and satisfies the variational equation almost everywhere, whence $\det(X,Z)$ still obeys the same linear ODE
almost everywhere. Because the terminal section is crossed transversely ($v_{\mathrm{out}}\ne 0$),
the arrival time is differentiable in $v_{\mathrm{in}}$, yielding the identical determinant formula.

For an ordinary unit-damping flight, differentiating the kinetic-energy equations $\tfrac{\dd}{\dd x}(\tfrac12
p^2)=-p-W(x)$ and $\tfrac{\dd}{\dd x}(\tfrac12 n^2)=n-W(x)$ with respect to the launch energy at fixed height $x$
gives $(E_+)_x = -E_+/p$ and $(E_-)_x = E_-/n$. By the passage formula just proved,
$E_+>0$ and $E_->0$ on $(0,h)$. In terms of fixed-time variations $(\delta x,\delta v)$ of position and signed
velocity $v=x_s$, the fixed-height energy variation equals $v\,\delta v - v_s\,\delta x$,
which approaches the common limit $W(h)\,\delta h$ on both branches as $x\uparrow h$; since $1/p$ is integrable
up to $h$, integrating $(\log E_+)_x = -1/p$ confirms that this common limit is strictly positive.
Consequently $\mathcal R_x' = E_-/E_+ = e^{-t}$.
\end{proof}

Lemma~\ref{flight:regular} extends the energy-derivative identity $M'=e^{-t}$ to a section with an
inverse-square-root pole. On a signed continuation across a further damping zero,
the undivided arc of Lemma~\ref{flight:energy} supplies the signed duration $t$.

At a fixed height $x$ on a unit-damping flight, write $M=\mathcal R_x$ and $y=\tfrac12 p(x)^2$.
Introduce the combined speed, normalized speed asymmetry, and normalized force
\[
  V = p+n,\qquad z = \frac{p-n}{V}\in(0,1),\qquad \sigma = \frac{W}{V(1-z^2)},
\]
so that $p=\tfrac12 V(1+z)$, $n=\tfrac12 V(1-z)$, and $p^2-n^2=V^2 z$.
Recall the Schwarzian derivative $\mathscr S f = f'''/f' - \tfrac32(f''/f')^2$. For $p>n>0$,
define the normalization factor $Q$ and the two invariants $T,G$ by
\[
  Q = \frac{\sqrt{E_+ E_-}}{V^2 z},\qquad
  T = \frac{\delta t}{Q},\qquad
  G = -\frac{E_+^2}{Q^2}\,\mathscr S\mathcal R_x.
\]
The denominator of $Q$ is twice the energy lost between the two passages.
Its numerator is the geometric mean of the two energy variations. This choice removes the size
of the variation from $T$ and $G$. There are two reasons to use the negative Schwarzian for $G$.
At a match of the first two return derivatives, the squared logarithmic derivative cancels in the
Schwarzian difference, leaving the third-derivative comparison in~\eqref{flight:third}.
As we move the section, the Schwarzian chain rule gives a linear equation for $G$
whose coefficients depend only on $(t,z)$.

\begin{lemma}[Normalized return derivatives]\label{flight:scaling}
At a fixed regular section with $M'=e^{-t}$ and $p>n>0$, normalize the launch variation by $E_+=1$.
If the duration $t$ is differentiable in launch energy $y$, the first two identities of~\eqref{flight:normalized}
hold; if $t$ is twice differentiable in $y$, the third holds as well:
\begin{equation}\label{flight:normalized}
  Q = \frac{e^{-t/2}}{p^2-n^2},\qquad t_y = QT,\qquad G = \frac{t_{yy}+\tfrac12 t_y^2}{Q^2}.
\end{equation}
For two flights with twice-differentiable durations that match at the section in launch energy, terminal energy,
and first two return derivatives ($M_1=M_2$, $M_1'=M_2'$, $M_1''=M_2''$),
\begin{equation}\label{flight:third}
  \mathcal D_{12}''' = (M_1-M_2)''' = e^{-t} Q^2(G_2-G_1).
\end{equation}
Where defined, $T$ and $G$ are independent of the choice of positive launch variation and invariant under
simultaneous scaling of height, speed, and force by any constant factor $c>0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{flight:energy}, $E_-/E_+=M'=e^{-t}$. With $E_+=1$, we have $E_-=e^{-t}$,
so $Q=e^{-t/2}/(V^2z)=e^{-t/2}/(p^2-n^2)$ and $t_y=\delta t=QT$. Differentiating $M'=e^{-t}$ twice with respect
to $y$ gives $M''=-e^{-t}t_y$ and $M'''=e^{-t}(t_y^2-t_{yy})$, whence
\[
  \mathscr S M = \frac{M'''}{M'}-\frac32\left(\frac{M''}{M'}\right)^2
  = (t_y^2-t_{yy}) - \frac32 t_y^2 = -\bigl(t_{yy}+\tfrac12 t_y^2\bigr),
\]
establishing $G = -Q^{-2}\mathscr S M = (t_{yy}+\tfrac12 t_y^2)/Q^2$.
When two flights agree at the section in $p,n,M',M''$, they share $t$, $Q$, and $t_y$, so
\[
  (M_1-M_2)''' = e^{-t}\bigl((t_{1,y}^2-t_{1,yy})-(t_{2,y}^2-t_{2,yy})\bigr)
  = e^{-t}(t_{2,yy}-t_{1,yy}) = e^{-t}Q^2(G_2-G_1).
\]
Scaling the launch variation by any $\alpha>0$ multiplies $E_+,E_-,Q$, and $\delta t$ by $\alpha$,
leaving $T$ and $G$ unchanged. Finally, scaling height, speed, and force simultaneously by $c>0$ preserves
$x_{ss}+x_s+W(x)=0$ and the duration $t$, while scaling the energy $y$ by $c^2$; with $E_+=1$,
this scales $Q$ and $t_y$ by $c^{-2}$ and $t_{yy}$ by $c^{-4}$, leaving $T=t_y/Q$ and $G=(t_{yy}+\tfrac12
t_y^2)/Q^2$ invariant.
\end{proof}

Lemma~\ref{flight:regular} extends the fixed-section identities~\eqref{flight:normalized}
and~\eqref{flight:third} to an inverse-square-root section pole. At a $C^1$ join of force pieces,
we invoke $G$ only when the third launch derivative exists.

The two transport equations will therefore be useful if we can compare $z$.
In the $(z,\sigma)$ equations the sign of $\partial_z\dot\sigma$ depends on $\sigma$.
The shift by $j(z)$ below makes both off-diagonal derivatives positive in coordinates $(z,-b)$.
Thus increasing the sampled slope preserves coordinatewise order, by the cooperative system
comparison principle~\cite{Smith}.

\begin{lemma}[Response equations]\label{flight:response}
\emph{Evolution.} Set $E=e^{t/2}$. On every open smooth piece of a unit-damping flight where $p>n>0$,
to the order of the available launch derivatives,
\begin{align}
  \dot x &= -\frac{V(1-z^2)}{4},\qquad \dot V = W,\qquad
  \bigl(\log(V^2 z)\bigr)^{\displaystyle\cdot} = \frac{1-z^2}{2z}, \label{flight:velocity}\\
  \dot z &= (1-z^2)\left(\frac{1}{2}-2z\sigma\right),\qquad
  \dot\sigma = -(1+3z^2)\sigma^2 + z\sigma - \frac{W'}{4}, \label{flight:input}\\
  \dot T &= \frac{T}{2z} - B(t,z),\qquad \dot G = \frac{G}{z} + C(t,z), \label{flight:tg}
\end{align}
where
\[
  B(t,z) = 2z\left[E\frac{1-z}{(1+z)^2} + E^{-1}\frac{1+z}{(1-z)^2}\right],\qquad
  C(t,z) = 24z^2\left[E^2\frac{1-z}{(1+z)^4} + E^{-2}\frac{1+z}{(1-z)^4}\right].
\]
\emph{Comparison.} Put $j(z)=\tfrac14 z - \tfrac16 z\log z$ and $b=\sigma+j(z)$. On $0<z<1$,
the differential system for $(z,-b)$ in increasing $t$ (and equivalently for $(z,b)$ in decreasing $t$) is
strictly cooperative, with right-hand sides nondecreasing in the sampled input $W'(x(t))$.
The increasing forward order in $(z,-b)$ also holds from $t=0$ at an ordinary turn for inputs ordered from $t=0$.

\emph{Parameter derivative.} For an analytic family of ordinary flights, write $H$ for a parameter
derivative taken at fixed $t$. If $H[W'(x(t))]\ge0$ on a common interval from the turn and
$H[W'(h)]>0$, then $Hz>0$ and $H(-b)>0$ at all positive regular times in that interval.

\emph{Turn expansions.} At an ordinary analytic turn,
\[
  z = \frac{t}{6} + O(t^3),\qquad
  \sigma = \frac{1}{t} + O(t),\qquad
  T = \frac{2}{3}\,t^2 + O(t^4),\qquad
  G = -\frac{4}{9}\,t^3 + O(t^5).
\]
\emph{Section limit.} If a strict forward order in $(z,-b)$ has been established on a final interval of $t$ on which the
inputs remain ordered, and both flights reach their final sections with positive unequal speeds $p>n>0$ and at
worst inverse-square-root force singularities, then the strict order in $z$ persists at the section.
\end{lemma}

\begin{proof}
\proofstep{1}{Evolution at a moving section}
From $t_x = -(p^{-1}+n^{-1}) = -V/(pn)$ and $pn = \tfrac14 V^2(1-z^2)$ we obtain $\dot x = 1/t_x = -V(1-z^2)/4$.
Applying $\dot{(\cdot)}=\dot x\,\partial_x$ to $V=p+n$ and $V^2 z = p^2-n^2$ via~\eqref{flight:speeds} gives
\[
  \dot V = -\frac{pn}{p+n}\left(-W\frac{p+n}{pn}\right) = W,\qquad
  (p^2-n^2)^{\displaystyle\cdot} = -\frac{pn}{p+n}\cdot\bigl(-2(p+n)\bigr) = 2pn = \frac{V^2(1-z^2)}{2},
\]
proving~\eqref{flight:velocity}. Next, from $z=(p^2-n^2)/V^2$ and $\sigma=W/[V(1-z^2)]$ we compute
\[
  \dot z = z\left(\frac{1-z^2}{2z} - \frac{2W}{V}\right) = (1-z^2)\left(\frac{1}{2}-2z\sigma\right),
\]
and differentiating $\sigma = W/[V(1-z^2)]$ directly gives, even at a zero of $W$,
\begin{align*}
  \dot\sigma &= \frac{W'\dot x}{V(1-z^2)} + \sigma\left(- \frac{W}{V} + \frac{2z\dot z}{1-z^2}\right) \\
  &= -\frac{W'}{4} - (1-z^2)\sigma^2 + 2z\sigma\left(\frac{1}{2}-2z\sigma\right)
   = -(1+3z^2)\sigma^2 + z\sigma - \frac{W'}{4},
\end{align*}
establishing~\eqref{flight:input}.

For $T$ and $G$, recall from Lemma~\ref{flight:energy} that $(\log\sqrt{E_+E_-})_x = \tfrac12(n^{-1}-p^{-1})$, so
\[
  (\log\sqrt{E_+E_-})^{\displaystyle\cdot} = -\frac{pn}{p+n}\cdot\frac{p-n}{2pn} = -\frac{z}{2}.
\]
Combined with $(\log(V^2 z))^{\displaystyle\cdot} = (1-z^2)/(2z)$, this yields
\[
  (\log Q)^{\displaystyle\cdot} = -\frac{z}{2} - \frac{1-z^2}{2z} = -\frac{1}{2z}.
\]
Differentiating $t_x = -(p^{-1}+n^{-1})$ with respect to the launch parameter at fixed $x$ gives $(\delta t)_x =
E_+/p^3 + E_-/n^3$. Since $E_+/E_- = e^t = E^2$, we have $\sqrt{E_+/E_-}=E$ and $\sqrt{E_-/E_+}=E^{-1}$, whence
\[
  \dot T = \frac{\dot x(\delta t)_x}{Q} - T(\log Q)^{\displaystyle\cdot}
  = \frac{T}{2z} - \frac{V^3 z(1-z^2)}{4}\left(\frac{E}{p^3}+\frac{E^{-1}}{n^3}\right)
  = \frac{T}{2z} - B(t,z),
\]
after substituting $p=\tfrac12 V(1+z)$ and $n=\tfrac12 V(1-z)$.

For the third-order invariant $G$, let $F_\pm^{x,\epsilon}$ denote the outgoing and returning kinetic-energy
flows from height $x$ to height $x+\epsilon$, governed by the height-variable ODEs $y_+' = f_+(y_+)$ and $y_-' =
f_-(y_-)$ with $f_+(y) = -\sqrt{2y}-W(x)$ and $f_-(y) = \sqrt{2y}-W(x)$.
Because both energies are strictly positive, $\mathcal R_{x+\epsilon}\circ F_+^{x,\epsilon} =
F_-^{x,\epsilon}\circ\mathcal R_x$. Locally in energy, $(F_\pm^{x,\epsilon})'(y) = 1+\epsilon
f_\pm'(y)+O(\epsilon^2)$ and $\mathscr S F_\pm^{x,\epsilon}(y) = \epsilon f_\pm'''(y)+O(\epsilon^2)$,
where $f_+'''(p^2/2)=-3/p^5$ and $f_-'''(n^2/2)=3/n^5$. We use these respective arguments below.
Applying the Schwarzian chain rule $\mathscr S(f\circ g) = (\mathscr S f\circ g)(g')^2+\mathscr S g$ to both
sides, differentiating at $\epsilon=0$, and multiplying by $E_+^2$ (using $(E_+^2)_x = -2E_+^2/p = 2E_+^2 f_+'$)
yields
\[
  \frac{\dd}{\dd x}\Bigl(E_+^2\,\mathscr S\mathcal R_x\bigl(\tfrac12 p(x)^2\bigr)\Bigr)
  = E_+^2\Bigl((\mathcal R_x')^2 f_-''' - f_+'''\Bigr)
  = 3\left(\frac{E_-^2}{n^5} + \frac{E_+^2}{p^5}\right).
\]
Consequently,
\[
  \dot G = -\frac{\dd}{\dd t}\!\left(\frac{E_+^2\mathscr S\mathcal R_x}{Q^2}\right)
  = 2(\log Q)^{\displaystyle\cdot}(-G) - \frac{3\dot x}{Q^2}\left(\frac{E_-^2}{n^5}+\frac{E_+^2}{p^5}\right)
  = \frac{G}{z} + C(t,z),
\]
proving~\eqref{flight:tg}. On a signed continuation across an intervening damping zero,
the same normalized identities hold on any open piece in unit positive damping with $p>n>0$,
using the full signed remaining duration in $t$, because $E_-/E_+=e^{-t}$ incorporates all other pieces by
Lemma~\ref{flight:energy}. (This ratio remains valid at an equal-speed section,
where normalization by $V^2 z=p^2-n^2$ is undefined.)

\proofstep{2}{Cooperativity on an open excursion}
Hold the sampled input $W'(x(t))$ fixed and compute the off-diagonal Jacobian entries of $(\dot z,
\dot b)$ in $(z,b)$ coordinates, where $b=\sigma+j(z)$. Since $\sigma = b-j(z)$, we immediately have
\[
  \left.\frac{\partial\dot z}{\partial b}\right|_z = -2z(1-z^2) < 0 \qquad (0<z<1).
\]
To check $\left.\frac{\partial\dot b}{\partial z}\right|_b < 0$, write $u=j'(z)=\tfrac1{12}-\tfrac16\log z$ and
$v=j''(z)=-\tfrac1{6z}$. From $\dot b = \dot\sigma + u\dot z$, differentiating in $z$ at fixed $b$ (so
$\partial\sigma/\partial z = -u$) yields the quadratic expression in $\sigma$:
\begin{align*}
  \left.\frac{\partial\dot b}{\partial z}\right|_b
  &= -6z\sigma^2 + \bigl[1+12z^2 u - 2z(1-z^2)v\bigr]\sigma
     - 2zu + 2z(1-z^2)u^2 + \tfrac12(1-z^2)v \\
  &= -6z\sigma^2 + \Bigl(\frac43 - \frac{z^2}{3} + 12z^2 u\Bigr)\sigma
     + 2z(1-z^2)u^2 - 2zu - \frac{1-z^2}{12z}.
\end{align*}
Because the leading coefficient $-6z$ is strictly negative on $(0,1)$,
this quadratic is strictly negative for all $\sigma\in\R$ if and only if its discriminant in $\sigma$ is strictly
negative. Expanding that discriminant directly in powers of $u$ gives
\[
  \Delta(z,u) = 48z^2(2z^2+1)\,u^2 - 8z^2(z^2+2)\,u + \frac{z^4+10z^2-2}{9}.
\]
Its second derivative in $u$ is $\partial_u^2\Delta = 96z^2(2z^2+1) > 0$,
so $\Delta(z,\cdot)$ is strictly convex in $u$. For $0<z<1$, setting $\theta = -\tfrac12\log z > 0$ gives $0 <
-\log z = 2\theta < 2\sinh\theta = (1-z)/\sqrt{z}$, whence $u = \tfrac1{12}-\tfrac16\log z$ lies strictly between
$u_1=\tfrac1{12}$ and $u_2=\tfrac1{12}+(1-z)/(6\sqrt{z})$. Direct substitution at the two endpoints yields
\[
  \Delta(z,u_1) = \frac{(z^2-1)(z^2+2)}{9} < 0,
\]
and, setting $\sqrt{z}=y/(1+y)$ with $y>0$ (so $u_2=\tfrac1{12}+\frac{2y+1}{6y(y+1)}$),
\[
  \Delta(z,u_2) = -\frac{(2y+1)\bigl(6y^8+10y^7+81y^6+84y^5+63y^4+64y^3+46y^2+16y+2\bigr)}{9(1+y)^{10}} < 0.
\]
By convexity in $u$, $\Delta(z,u)<0$ for all $z\in(0,1)$, so $\left.\frac{\partial\dot b}{\partial z}\right|_b <
0$ everywhere on $0<z<1$.

Changing sign in the second coordinate makes both off-diagonal entries of the Jacobian in $(z,
-b)$ coordinates strictly positive, while increasing $W'$ increases $-\dot b = (1+3z^2)\sigma^2 - z\sigma - u\dot
z + W'/4$ (and reversing $t$ makes both off-diagonal entries of the Jacobian of $(-\dot z,-\dot b)$ in $(z,b)$
positive, i.e., $(z,b)$ cooperative backward with increasing $W'$). For any two trajectories,
the difference $(\Delta z, -\Delta b)$ satisfies a linear ODE whose matrix is the line-segment mean of the
Jacobian and whose additive forcing is $(0, \tfrac14(W_2'-W_1'))^\top$.
By standard monotone-system theory~\cite{Smith}, variation of constants preserves the positive quadrant $\Delta
z\ge 0, -\Delta b\ge 0$, and produces strict inequalities in both coordinates after any open interval on which
$W_2'>W_1'$.

\proofstep{3}{Initialization at an ordinary turn}
At an ordinary analytic turn $x=h$ with $W(h)>0$, set $w=\sqrt{h-x}$.
The two speed branches $p(x)$ and $-n(x)$ are the two values of a single analytic function of signed $w$ starting
with $\sqrt{2W(h)}\,w$, interchanged under $w\mapsto -w$. Consequently $t$ is an odd analytic function of $w$
with $t(w) = 2\sqrt{2/W(h)}\,w + O(w^3)$, so $w$ is an odd analytic function of $t$,
$V=p+n$ is odd in $t$ with $V = W(h)t+O(t^3)$, $p-n$ is even with $p-n = \tfrac16 W(h)t^2 + O(t^4)$
(by~\eqref{flight:loss}), $z=(p-n)/V$ is odd, and $\sigma = W/[V(1-z^2)]$ is odd meromorphic.
Choosing the launch variation $\delta h = 1$ interchanges $E_+$ and $E_-$ under $w\mapsto -w$,
so $Q=\sqrt{E_+E_-}/(p^2-n^2)$ is odd meromorphic with a pole of order $3$ (since $p^2-n^2 \sim W(h)^2 t^3/6$ and
$E_\pm = W(h)+O(t)$) and $\delta t$ is odd; at fixed $x$, $w_h = 1/(2w)$,
so $\delta t$ has at most a simple pole in $w$, whence $T = \delta t/Q$ is even and $T=O(t^2)$.
Interchanging the two branches replaces $\mathcal R_x$ by $\mathcal R_x^{-1}$,
whose Schwarzian at the output is $-(\mathscr S\mathcal R_x)/(E_-/E_+)^2$; hence $G = -(E_+^2/Q^2)\mathscr
S\mathcal R_x$ is odd. At fixed $x$, write $h=x+w^2$. Since $p=\sqrt{2W(x)}\,w+O(w^2)$,
$w$ depends analytically on $(x,p)$ near the turn. Also $n=p+O(p^2)$,
so $\mathcal R_x(y)=y+O(y^{3/2})$ has a convergent series in $\sqrt y$, locally uniformly in $x$.
Differentiating this series in $y=p^2/2$ gives
\[
  \mathcal R_x'=1+O(y^{1/2}),\qquad
  \mathcal R_x''=O(y^{-1/2}),\qquad
  \mathcal R_x'''=O(y^{-3/2}).
\]
Hence $\mathscr S\mathcal R_x=O(y^{-3/2})$. Along the given flight $y\sim W(h)^2t^2/8$ and $E_+^2/Q^2=O(t^6)$,
giving $G=O(t^3)$.

Substitute these series into~\eqref{flight:velocity}--\eqref{flight:tg}. Since $V=W(h)t+O(t^3)$,
we have $\sigma = 1/t + O(t)$, so $\dot z = \tfrac12 - 2z/t + O(t^2)$ gives $z = t/6 + O(t^3)$.
Then $B(t,z) = 4z + O(t^3) = \tfrac23 t + O(t^3)$, and $\dot T - 3T/t = -\tfrac23 t + O(t^3)$ forces $T =
\tfrac23 t^2 + O(t^4)$ (note the homogeneous solution has degree $3$,
which is odd and excluded by evenness of $T$). Similarly $C(t,z) = 48z^2 + O(t^4) = \tfrac43 t^2 + O(t^4)$,
and $\dot G - 6G/t = \tfrac43 t^2 + O(t^4)$ forces $G = -\tfrac49 t^3 + O(t^5)$ (the homogeneous solution has
degree $6$, excluded by oddness of $G$).

For the initial comparison at $t=0$ between two one-sided analytic flights,
expand the difference equations in the original $(z,\sigma)$ variables: the diagonal coefficients of $(\Delta z,
\Delta\sigma)$ are both $-2/t+O(t)$, the coefficient of $\Delta\sigma$ in the $\Delta z$-equation is
$-t/3+O(t^3)$, and the coefficient of $\Delta z$ in the $\Delta\sigma$-equation is $O(t^{-1})$.
If the leading term of $W_2'(x_2(t))-W_1'(x_1(t))$ is $c\,t^m$ ($m\ge 0$, $c\ne 0$),
solving the leading recurrence yields
\[
  \Delta\sigma = -\frac{c\,t^{m+1}}{4(m+3)} + o(t^{m+1}),\qquad
  \Delta z = \frac{c\,t^{m+3}}{12(m+3)(m+5)} + o(t^{m+3}).
\]
Because $j'(z) = O(|\log t|)$, the difference $\Delta j = j(z_2)-j(z_1) = O(t^{m+3}|\log t|)$ is strictly smaller
in magnitude than $\Delta\sigma$, so $\Delta z > 0$ and $-\Delta b > 0$ for small $t>0$ whenever $c>0$.
Equal inputs give identical solutions to all orders by the same recurrence.
This establishes forward cooperation from $t=0$ for one-sided analytic arcs.

In the cooperative coordinates $(z,-b)$, the parameter derivative satisfies the linearized system with the Jacobian along a single flight
and forcing $(0,\tfrac14 H[W'(x(t))])^\top$. The preceding recurrence for the linearization
with $m=0$ and $c=H[W'(h)]>0$ gives $Hz\sim ct^3/180$ and $H(-b)\sim ct/12$.
These strictly positive initial signs persist by the positive off-diagonal entries and the nonnegative forcing.

\proofstep{4}{Persistence up to a singular section}
Suppose that on a final interval $[t_1,t_0)$ the inputs remain ordered ($W_2'\ge W_1'$) and the strict forward
order $z_2>z_1$, $b_2<b_1$ holds at $t_1$, hence throughout $[t_1,t_0)$.
If both flights reach $t_0$ with positive unequal speeds $p_j>n_j>0$,
then both $z_1$ and $z_2$ remain in a compact subinterval of $(0,1)$ on $[t_1,t_0]$.
Because $b_2<b_1$ and $\partial_b\dot z<0$, the first row of the difference system satisfies $\Delta\dot z \ge
a(t)\,\Delta z$, where the mean-value coefficient $a(t)$ is bounded in magnitude by
$C(1+|\sigma_1(t)|+|\sigma_2(t)|)$. Since $-\dot x_j = V_j(1-z_j^2)/4$ has a strictly positive finite limit as
$t\uparrow t_0$ and each force has at worst an inverse-square-root singularity in $x$,
we have $|\sigma_j(t)| = O((t_0-t)^{-1/2})$, which is integrable on $[t_1,t_0]$.
Hence the scalar integrating factor $\exp(-\int_{t_1}^t a(s)\,\dd s)$ has a finite strictly positive limit as
$t\uparrow t_0$, forcing $\Delta z(t_0) > 0$. This conclusion concerns $z$ alone and requires no finite limit of
$b$ at the pole.
\end{proof}

In comparisons against auxiliary families of forces, we encounter two distinct derivatives: holding the auxiliary
force and its turn fixed while moving the section obeys~\eqref{flight:tg},
whereas varying the auxiliary parameters with $t$ to maintain a continuous match in $(z,T)$ introduces a
parameter-drift term. The following transport identity isolates this drift cleanly.

\begin{lemma}[Differentiation along matching excursions]\label{flight:surface}
Let $a$ range over an open subset of $\R^2$ parametrizing a family of regular excursions (with heights and speeds
allowed to be jointly rescaled by any common positive factor), and let $z_c(t,a)$, $T_c(t,a)$,
$G_c(t,a)$ be their responses, continuously differentiable on an open set of $(t,a)$ and
satisfying~\eqref{flight:tg} at fixed $a$. Suppose
\[
  \det\partial_a(z_c, T_c) \ne 0.
\]
Near a match, solve locally for $a=a(t,z,T)$ and set $\Gamma(t,z,T)=G_c(t,a(t,z,T))$.
Let $(z(t),T(t),G(t))$ be the response data of a tested excursion along a differentiable match in $(z,T)$,
and set $Z_c = (\partial_t z_c)(t, a(t,z,T))$, the partial derivative at fixed $a$. Then
\begin{align}
  \frac{\dd a}{\dd t} &= a_z(\dot z - Z_c), \label{flight:da}\\
  \frac{\dd}{\dd t}(G-\Gamma) - \frac{G-\Gamma}{z} &= \Gamma_z(Z_c-\dot z). \label{flight:transport}
\end{align}
More generally, any differentiable quantity depending only on $a$, expressed on the matching surface as
$\Lambda(t,z,T)$, satisfies $\dd\Lambda/\dd t = \Lambda_z(\dot z - Z_c)$,
where partial derivatives in $z$ hold $t$ and $T$ fixed. The same identities extend to any boundary where the
inverse functions admit differentiable extensions and the derivatives and products in the identities have finite
one-sided limits.
\end{lemma}

\begin{proof}
At fixed $t$, the nonvanishing Jacobian $\det\partial_a(z_c,T_c)\ne 0$ inverts $(z_c(t,a),T_c(t,a))=(z,T)$ to
$a=a(t,z,T)$. Differentiating the matching identities $z_c(t,a(t))=z(t)$ and $T_c(t,a(t))=T(t)$ along the tested
excursion gives
\[
  \partial_a z_c\,\frac{\dd a}{\dd t} = \dot z - Z_c,\qquad
  \partial_a T_c\,\frac{\dd a}{\dd t} = \dot T - \partial_t T_c = 0,
\]
because by~\eqref{flight:tg} the fixed-$a$ derivative $\partial_t T_c = T_c/(2z_c)-B(t,z_c)$ depends only on
$(t,z,T)$ and therefore equals $\dot T$ at the match. Inverting $\partial_a(z_c,T_c)$ yields $\dd a/\dd t =
(\partial_a(z_c,T_c))^{-1}(\dot z-Z_c,0)^\top = a_z(\dot z-Z_c)$, proving~\eqref{flight:da} and the general
formula for $\Lambda(a(t,z,T))$.

Similarly, differentiating $\Gamma(t,z(t),T(t)) = G_c(t,a(t))$ and using~\eqref{flight:tg} (where $C(t,z)$ agrees
for the tested and comparison flights at the match) gives
\[
  \frac{\dd\Gamma}{\dd t} = \partial_t G_c + (\partial_a G_c)\frac{\dd a}{\dd t}
  = \frac{\Gamma}{z} + C(t,z) + \Gamma_z(\dot z - Z_c),
\]
since $(\partial_a G_c)a_z = \Gamma_z$. Subtracting this from $\dot G = G/z + C(t,z)$
establishes~\eqref{flight:transport}.
\end{proof}

At an ordinary turn, $z = t/6 + O(t^3)$, so the integrating factor $\exp(-\int z^{-1}\,\dd t)$
for~\eqref{flight:transport} has order $t^{-6}$ as $t\downarrow 0$. Consequently,
integrating~\eqref{flight:transport} from $t=0$ requires either a bound $G-\Gamma = o(t^6)$ or explicit
evaluation of the limiting boundary term; matching $(z,T)$ at a single positive duration does not by itself
supply that bound. In every later application, we verify the domain of the comparison family,
its turn asymptotics, and the sign of $\Gamma_z(Z_c-\dot z)$.

\subsection{Regularity at poles and joins, and variation of the force}\label{subsec:regularity}

At a simple zero of an analytic mechanical damping function $\varphi(y)$,
the folded height $\omega$ vanishes to second order in $y-y_{\mathrm{sec}}$,
so its inverse on each side is analytic in $r=\sqrt{\omega}$ and the divided force $W(\omega)$ may exhibit an
inverse-square-root pole $O(\omega^{-1/2})$. The following lemma establishes full analytic and $C^j$ regularity
of the energy-return and duration maps up to such section poles and across piecewise-smooth joins.

\begin{lemma}[Regularity of the energy return]\label{flight:regular}
Suppose a unit-damping flight reaches its section $x=0$ with both speeds strictly positive.
Write $x=r^2$ and set $w(r)=rW(r^2)$.
\begin{enumerate}[label=(\alph*)]
  \item Assume $w(r)$ extends analytically across $r=0$, jointly with any parameters under consideration
  (allowing parameters at which $w(0)=0$). Then on each leg, the energy passage from height $0$ to height
  $\epsilon>0$, its inverse, and the travel time between $0$ and $\epsilon$ extend jointly analytically in
  $\sqrt{\epsilon}$, the entering energy, and the parameters across $\sqrt{\epsilon}=0$ near the section data.
  As $\epsilon\downarrow 0$, the passages and their inverses converge to the identity,
  and the travel times converge to zero, in every $C^k$ norm in energy and parameters on compact subsets of these
  neighborhoods. For convergence in $C^k$ in energy alone, mere continuity of $w$ near $r=0$ suffices.
  \item If the remainder of the flight is also jointly analytic in state and parameters through an ordinary turn,
  then the fixed-section energy return $\mathcal R_\epsilon$ and remaining duration $t_\epsilon$ from height
  $\epsilon$ to itself are jointly analytic in $\sqrt{\epsilon}$, launch energy at height $\epsilon$,
  and parameters down to $\epsilon=0$. Their values at $\epsilon=0$ are the full return $M$ and total duration
  $t$, and all launch derivatives converge to those at $\epsilon=0$ (also along a fixed flight with its varying
  section energy). In particular, \eqref{flight:normalized} and~\eqref{flight:third} hold at $\epsilon=0$,
  and $z,T,G$ are continuous on the closed interval $[0,t_0]$ of partial durations.
  \item For $C^j$ data ($j\ge 1$), assume $w$ is $C^j$ in $r$ and parameters near $r=0$,
  and $W$ is $C^j$ in height and parameters away from $0$ through the ordinary turn (including any $C^j$ join at
  the turn). Then $\mathcal R_\epsilon$ and $t_\epsilon$ are $C^j$ in $\sqrt{\epsilon}$, launch energy,
  and parameters down to $\epsilon=0$, and $\mathcal R_\epsilon$ has a jointly continuous launch derivative of
  order $j+1$. For a continuous parameter family composed of finitely many closed $C^j$ stages,
  this holds up to each stage endpoint with one-sided parameter derivatives. Finally, at fixed parameters,
  analytic pole data $w(r)$ and one-sided analytic force pieces yield analytic dependence of $\mathcal
  R_\epsilon$ and $t_\epsilon$ on launch energy and $\sqrt{\epsilon}$ provided all nonsmooth joins lie strictly
  between the initial section and the turn and are crossed transversely.
\end{enumerate}
\end{lemma}

\begin{proof}
In the regular coordinate $r=\sqrt{x}$, the kinetic-energy equations $\dd y_\pm/\dd x = \mp\sqrt{2y_\pm}-W(x)$
and elapsed-time relation $|\dd s/\dd x|=1/\sqrt{2y_\pm}$ become
\[
  \frac{\dd y_\pm}{\dd r} = \mp 2r\sqrt{2y_\pm} - 2w(r),\qquad
  \left|\frac{\dd s}{\dd r}\right| = \frac{2r}{\sqrt{2y_\pm}}.
\]
Because the energies $y_\pm$ are bounded away from zero near the section,
these are regular initial-value problems through $r=0$.

In~(a), analyticity of $w$ in $r$ and parameters makes the right-hand sides jointly analytic,
so the energy passages $F_\pm^\epsilon$ from $r=0$ to $r=\sqrt{\epsilon}$ and the positive travel times
$\tau_\pm^\epsilon$ are jointly analytic in $\sqrt{\epsilon}$, initial energy,
and parameters in a neighborhood of the section data, with $F_\pm^0=\id$ and $\tau_\pm^0=0$.
Joint continuity of all derivatives on compact sets yields $C^k$ convergence as $\epsilon\downarrow 0$,
and the inverse function theorem gives the identical regularity for $(F_\pm^\epsilon)^{-1}$.
When $w$ is merely continuous in $r$, the displayed right-hand sides are still infinitely differentiable in the
energy variables $y_\pm$ with derivatives jointly continuous in $(r,y_\pm)$; integrating the successive
variational equations in initial energy therefore still yields $C^k$ convergence in energy alone as
$\epsilon\downarrow 0$.

For~(b), fix a small regular height $\epsilon_0>0$. Through the ordinary turn,
use elapsed time $s$; the turn event $x_s=0$ is transverse since $x_{ss}=-W(h)<0$,
and the return to height $\epsilon_0$ is transverse since $n(\epsilon_0)>0$.
Thus the interior return $\mathcal R_{\epsilon_0}$ and interior duration $t_{\epsilon_0}$ are jointly analytic in
launch energy and parameters. Writing
\[
  M = (F_-^{\epsilon_0})^{-1}\circ \mathcal R_{\epsilon_0}\circ F_+^{\epsilon_0}
\]
first establishes joint analyticity of $M$ at $x=0$; then the change of section
\[
  \mathcal R_\epsilon = F_-^\epsilon \circ M \circ (F_+^\epsilon)^{-1}
\]
establishes joint analyticity of $\mathcal R_\epsilon$ in $\sqrt{\epsilon}$, launch energy,
and parameters down to $\epsilon=0$. Likewise, the remaining duration $t_\epsilon$ equals the total duration $t$
(evaluated at $(F_+^\epsilon)^{-1}(y)$) minus the two short travel times from $0$ to $\epsilon$ with entering
energies $(F_+^\epsilon)^{-1}(y)$ and $M((F_+^\epsilon)^{-1}(y))$, giving joint analyticity of $t_\epsilon$.
By~\eqref{flight:loss}, $p(0)^2-n(0)^2>0$, so the normalization $Q=e^{-t/2}/(p^2-n^2)$ remains regular at
$\epsilon=0$, and~\eqref{flight:normalized}--\eqref{flight:third} pass to the limit $\epsilon\downarrow 0$.
Continuity of $z,T,G$ at $t=0$ follows from the turn expansions in Lemma~\ref{flight:response},
and at $t=t_0$ from the limit $\epsilon\downarrow 0$ (no finite limit of $\sigma$ at the pole is required).

For~(c), the exact same composition of regular ODE flows and transverse events yields $C^j$ dependence of
$\mathcal R_\epsilon$ and $t_\epsilon$ in $(\sqrt{\epsilon},y,\text{parameters})$,
including when the turn lies on a $C^j$ join (since the elapsed-time ODE is $C^j$ across the join and
$x_{ss}=-W(h)<0$ keeps the event $x_s=0$ transverse). By Lemma~\ref{flight:energy} and passage to the limit
$\epsilon\downarrow 0$, we have $\partial_y \mathcal R_\epsilon = e^{-t_\epsilon}$; since $t_\epsilon$ is $C^j$,
$\mathcal R_\epsilon$ automatically admits a jointly continuous launch derivative of order $j+1$ (for $j=1$,
this yields $M_{yy}=-e^{-t}t_y$, without asserting existence of $M_{yyy}$ at a merely $C^1$ join).
On a continuous family of finitely many closed $C^j$ stages, the same argument applies on each stage up to its
endpoints with one-sided parameter derivatives. Finally, at fixed parameters,
if all nonsmooth joins lie strictly inside $(0,h)$ and are crossed transversely on both legs,
we split the flight at those join heights and compose the individual analytic passage maps on each smooth piece
(with one-sided analytic extensions up to each join) together with the analytic turn passage,
obtaining analytic dependence on launch energy and $\sqrt{\epsilon}$.
\end{proof}

We next compute the first variation of the terminal energy $M$ under a perturbation of the force $W$ at fixed
launch energy, together with the monotonicity of the resulting positive weight across nested launches.
In this lemma we write $\omega$ for height and $y$ for launch energy,
matching the notation of the cubic-comparison and extremal-selection sections that follow.

\begin{lemma}[Variation of the force]\label{cub:variation}
For $0\le\omega<h$, let $0\le\tau_+(\omega)<\tau_-(\omega)\le t$ be the outgoing and returning passage times
measured from launch on a unit-damping flight with an ordinary turn at height $h$,
and define the positive weight $v(\omega) = e^{\tau_-(\omega)} - e^{\tau_+(\omega)}$. At fixed launch energy $y$,
vary the force from $W$ to $W_\epsilon$ with first variation $f$: assume that on every compact positive height
interval through the turn, $W_\epsilon$ and $W$ are continuous and piecewise $C^1$ with a common Lipschitz bound,
and that $(W_\epsilon-W)/\epsilon$ is uniformly bounded there and converges locally uniformly to $f$ away from
finitely many join heights of the limiting pieces; near $\omega=0$, assume that the difference quotients
$r(W_\epsilon(r^2)-W(r^2))/\epsilon$ converge almost everywhere to $r f(r^2)$ and are dominated in absolute value
by a common function integrable in $r$. (These assumptions permit moving joins, one-sided parameter variations,
and a vanishing pole coefficient.) Then the terminal energy $M$ satisfies
\begin{equation}\label{cub:density}
  \delta M = e^{-t}\int_0^h v(\omega)\,f(\omega)\,\dd\omega.
\end{equation}
Furthermore, for fixed force $W$:
\begin{enumerate}[label=(\alph*)]
  \item For two nested launches with strictly increasing durations ($t_{\mathrm{out}}>t_{\mathrm{in}}$),
  the ratio $v_{\mathrm{out}}(\omega)/v_{\mathrm{in}}(\omega)$ increases strictly in $\omega$ on the common
  height interval $[0,h_{\mathrm{in}})$.
  \item If $t_y>0$ at a launch $y$, then $\partial_y\log v(\omega)$ increases strictly in $\omega$ on $[0,h)$.
  \item Consequently, the $v$-weighted mean of any strictly increasing function of height increases strictly
  between the two launches in~(a), and has strictly positive derivative with respect to launch energy under~(b).
  One may multiply $v$ by any fixed nonnegative function $\psi(\omega)$,
  with strictness whenever the averaged function is nondecreasing everywhere and strictly increasing on a common
  subinterval of positive $\psi v$-weight, assuming all integrands (including products with $\psi$) are
  integrable at $\omega=0$ and locally bounded and piecewise continuous on $(0,h]$.
  For a two-sided launch derivative assume the fixed multipliers satisfy these requirements also on a
  neighborhood of the turn.
\end{enumerate}
\end{lemma}

\begin{proof}
\proofstep{1}{Derivation of the variational density~\eqref{cub:density}}
Near the section $\omega=0$, pass to $r=\sqrt{\omega}$ and apply the regular energy equations $\dd y_\pm/\dd r =
\mp 2r\sqrt{2y_\pm}-2rW_\epsilon(r^2)$ of Lemma~\ref{flight:regular}.
By the dominated-convergence hypothesis on $r(W_\epsilon(r^2)-W(r^2))/\epsilon$ and Gronwall's inequality,
the short energy passages from $r=0$ to a small positive $r_0$ are differentiable in $\epsilon$ at $\epsilon=0$.

On the compact arc away from the section through the ordinary turn, work in elapsed time $s$.
The uniform Lipschitz bound and Gronwall's inequality bound the trajectory difference quotients
$(\omega_\epsilon-\omega)/\epsilon$ and $(u_\epsilon-u)/\epsilon$ (where $u=\omega_s$) uniformly.
Because the unperturbed trajectory meets the finitely many join heights at isolated times (every crossing is
transverse or an ordinary turn), the force difference quotients converge almost everywhere along the trajectory
while remaining uniformly bounded. Dominated convergence in the integral equation followed by Gronwall's
inequality yields the continuous first variations $(\delta\omega,\delta u)$ at fixed elapsed time.
The turn event $u=0$ is transverse ($u_s=-W(h)<0$), so $\delta h = \delta\omega$ at the turn time.
At any fixed height $\omega\in(0,h)$, the kinetic-energy variation $\delta y_\pm$ relates to the fixed-time
variations by $\delta y_\pm = u\,\delta u - u_s\,\delta\omega$; on both legs this converges as $\omega\uparrow h$
to the common limit $W(h)\,\delta h$.

In increasing height $\omega$, the kinetic energies satisfy $\dd y_+/\dd\omega = -\sqrt{2y_+}-W(\omega)$ and $\dd
y_-/\dd\omega = \sqrt{2y_-}-W(\omega)$. Differentiating at fixed $\omega$ gives
\[
  \frac{\dd(\delta y_+)}{\dd\omega} + \frac{\delta y_+}{\sqrt{2y_+}} = -f(\omega),\qquad
  \frac{\dd(\delta y_-)}{\dd\omega} - \frac{\delta y_-}{\sqrt{2y_-}} = -f(\omega).
\]
Since $\dd\tau_+/\dd\omega = 1/\sqrt{2y_+}$ and $\dd\tau_-/\dd\omega = -1/\sqrt{2y_-}$,
the integrating factors are $e^{\tau_+(\omega)}$ and $e^{\tau_-(\omega)}$, respectively:
\[
  \frac{\dd}{\dd\omega}\bigl(e^{\tau_+}\delta y_+\bigr) = -e^{\tau_+}f(\omega),\qquad
  \frac{\dd}{\dd\omega}\bigl(e^{\tau_-}\delta y_-\bigr) = -e^{\tau_-}f(\omega).
\]
Integrate both identities over $[0,h]$. At $\omega=h$, both integrating factors equal $e^{\tau_{\mathrm{turn}}}$
and both energy variations equal $W(h)\,\delta h$, so the upper boundary terms coincide and cancel upon
subtraction. At $\omega=0$, we have $\delta y_+(0)=0$ (fixed launch), $\tau_-(0)=t$,
and $\delta y_-(0)=\delta M$. Subtracting the outgoing integral from the returning integral yields
\[
  -e^t\,\delta M = -\int_0^h \bigl(e^{\tau_-(\omega)}-e^{\tau_+(\omega)}\bigr)f(\omega)\,\dd\omega,
\]
which is~\eqref{cub:density}.

\proofstep{2}{Regularity of launch differentiation under the integral}
At a regular ordinary turn, the passage times satisfy $\tau_\pm(\omega) = \tau_{\mathrm{turn}} \mp
\sqrt{2(h-\omega)/W(h)} + O(h-\omega)$, so $v(\omega) = O(\sqrt{h-\omega})$ vanishes as the square root of
distance to the turn. Implicit differentiation of $\omega(s,y)=\text{const}$ divides by the speed
$\sqrt{2y_\pm}\sim\sqrt{2W(h)(h-\omega)}$, whence $v_y(\omega)=O((h-\omega)^{-1/2})$ uniformly for launches near
$y$. Extending $v(\omega)$ by zero for $\omega>h(y)$, since $h_y>0$ the extension is absolutely continuous in
launch at each fixed $\omega$ near $h(y)$, and the integral of $|v_y|$ over a height interval of length $\delta$
near $h(y)$ is $O(\sqrt{\delta})$ uniformly in launch. Integrating first in launch yields the same
$O(\sqrt{\delta})$ bound for the integrated absolute difference quotient,
justifying differentiation under the integral sign with a fixed locally bounded multiplier $\psi(\omega)$ (the
endpoint contribution vanishes because $v(h)=0$). Near $\omega=0$, integrable variations are justified by the
regular passages of Lemma~\ref{flight:regular} at nonzero section speeds.

\proofstep{3}{Monotonicity of weight ratios and means}
For~(a), set $r_\pm(\omega) = e^{\tau_{\mathrm{out},\pm}(\omega) - \tau_{\mathrm{in},\pm}(\omega)}$ on
$[0,h_{\mathrm{in}})$. Since the outer launch has strictly larger speeds on both legs
($p_{\mathrm{out}}>p_{\mathrm{in}}$ and $n_{\mathrm{out}}>n_{\mathrm{in}}$) and $\tau_+'=1/p$, $\tau_-'=-1/n$, we have
\[
  (\log r_+)' = \frac{1}{p_{\mathrm{out}}}-\frac{1}{p_{\mathrm{in}}} < 0,\qquad
  (\log r_-)' = \frac{1}{n_{\mathrm{in}}}-\frac{1}{n_{\mathrm{out}}} > 0.
\]
Hence $r_-$ increases strictly and $r_+$ decreases strictly on $[0,h_{\mathrm{in}})$. At $\omega=0$,
$r_-(0)=e^{t_{\mathrm{out}}-t_{\mathrm{in}}} > 1 = r_+(0)$, so $r_- > r_+$ everywhere on $[0,h_{\mathrm{in}})$.
Rewriting the weight ratio using the inner passage times as
\[
  \frac{v_{\mathrm{out}}}{v_{\mathrm{in}}}
  = r_- + (r_- - r_+)\frac{e^{\tau_{\mathrm{in},+}}}{v_{\mathrm{in}}}
  = r_- + \frac{r_- - r_+}{e^{\tau_{\mathrm{in},-}-\tau_{\mathrm{in},+}}-1},
\]
observe that $r_-$ increases strictly, $r_--r_+>0$ increases strictly,
and $\tau_{\mathrm{in},-}-\tau_{\mathrm{in},+}$ decreases strictly (making
$(e^{\tau_{\mathrm{in},-}-\tau_{\mathrm{in},+}}-1)^{-1}>0$ strictly increasing).
Therefore $v_{\mathrm{out}}/v_{\mathrm{in}}$ increases strictly on $[0,h_{\mathrm{in}})$.

For~(b), under $t_y>0$, differentiating $\log v = \log(e^{\tau_-}-e^{\tau_+})$ gives
\[
  \partial_y\log v = \partial_y\tau_- + \frac{\partial_y\tau_- - \partial_y\tau_+}{e^{\tau_--\tau_+}-1}.
\]
Because $p_y>0$ and $n_y>0$, we have $(\partial_y\tau_+)' = -p_y/p^2 < 0$ and $(\partial_y\tau_-)' = n_y/n^2 >
0$, with $\partial_y\tau_-(0)=t_y>0=\partial_y\tau_+(0)$. Thus $\partial_y\tau_-$ and
$\partial_y\tau_--\partial_y\tau_+>0$ both increase strictly in $\omega$,
and $(e^{\tau_--\tau_+}-1)^{-1}>0$ increases strictly in $\omega$, so $\partial_y\log v$ increases strictly on
$[0,h)$.

For~(c), let $\mu_{\mathrm{in}} = \psi v_{\mathrm{in}}$ and $\mu_{\mathrm{out}} = \psi v_{\mathrm{out}}$,
and let $m$ be the $\mu_{\mathrm{in}}$-mean of a nondecreasing function $k$ that increases strictly on a common
subinterval of positive $\mu_{\mathrm{in}}$-weight. Choose a height $d\in(0,h_{\mathrm{in}})$ across which $k$
passes $m$ (allowing a jump at $d$). With $\rho = v_{\mathrm{out}}/v_{\mathrm{in}}$,
we have $(k(\omega)-m)(\rho(\omega)-\rho(d))\ge 0$ on $[0,h_{\mathrm{in}})$,
strictly on a set of positive $\mu_{\mathrm{in}}$-weight, while $k(\omega)-m\ge 0$ on
$[h_{\mathrm{in}},h_{\mathrm{out}}]$. Hence
\[
  \int_0^{h_{\mathrm{out}}}(k-m)\,\mu_{\mathrm{out}}\,\dd\omega
  \ge \int_0^{h_{\mathrm{in}}}(k-m)\rho\,\mu_{\mathrm{in}}\,\dd\omega
  > \rho(d)\int_0^{h_{\mathrm{in}}}(k-m)\,\mu_{\mathrm{in}}\,\dd\omega = 0,
\]
showing that the outer mean strictly exceeds $m$. Under~(b), differentiating the $\psi v$-mean of $k$ with
respect to $y$ yields the covariance of $k$ with the strictly increasing function $\partial_y\log v$ under the
normalized measure $\psi v/\int\psi v$, which is strictly positive by the same Chebyshev argument (the endpoint
term at $h(y)$ vanishes since $v(h)=0$).
\end{proof}

\subsection{The Jacobi equation, affine comparison, and first-variation barrier}\label{subsec:affine}

We now connect the first duration variation $t_y$ (and $T$) to the linearized Jacobi equation along the flight,
classify the complete family of affine-force responses ($W'=\lambda$),
and establish the one-switch and first-variation barrier comparisons.

\begin{lemma}[Dirichlet variation]\label{flight:dirichlet}
On an ordinary flight with a regular section $x=0$ and total duration $t$,
let $u$ solve the conjugated Jacobi initial-value problem
\[
  u''(s) = \left(\frac{1}{4} - W'\bigl(x(s)\bigr)\right)u(s),\qquad u(0)=0,\quad u'(0)=1.
\]
Then
\[
  t_y = \frac{e^{-t/2}\,u(t)}{pn},\qquad T = \frac{4z\,u(t)}{1-z^2}.
\]
In particular, if $W'\le 1/4$ throughout the flight, then $u(t)\ge t$ and $t_y>0$. Whenever $T>0$ at the section,
$T$ remains strictly positive on all shorter partial flights about the same turn,
and the Jacobi equation $w_{ss}+w_s+W'(x(s))w=0$ admits a solution strictly positive throughout the closed
regular flight $[0,t]$. These strict duration signs extend to sections with inverse-square-root poles under the
slope bound $W'\le 1/4$ (with positivity on shorter partial flights whenever $T>0$ at the pole).
\end{lemma}

\begin{proof}
Let $w(s) = \partial x(s)/\partial p_0$ be the trajectory variation with respect to the initial speed $p_0=p(0)$.
It solves $w_{ss}+w_s+W'(x(s))w=0$ with $w(0)=0$ and $w_s(0)=1$, so $w(s)=e^{-s/2}u(s)$.
Differentiating the return condition $x(t(y),y)=0$ with respect to $y=\tfrac12 p_0^2$ (using $\partial
p_0/\partial y = 1/p_0 = 1/p$ and $x_s(t)=-n$) yields $-n\,t_y + w(t)/p = 0$, whence $t_y = e^{-t/2}u(t)/(pn)$.
Substituting $Q=e^{-t/2}/(p^2-n^2)$ and $pn/(p^2-n^2)=(1-z^2)/(4z)$ into $T=t_y/Q$ from~\eqref{flight:normalized}
gives $T = 4z\,u(t)/(1-z^2)$.

If $W'\le 1/4$ on the flight, then $u''\ge 0$ while $u>0$, so $u'(s)\ge 1$ and $u(s)\ge s>0$ on $(0,t]$,
giving $u(t)\ge t$ and $t_y\ge t e^{-t/2}/(pn)>0$.

Suppose next that $T>0$ at a regular section. Because $B(t,z)>0$ in~\eqref{flight:tg},
$\dot T = T/(2z)-B < T/(2z)$, so moving backward toward the turn ($t$ decreasing) preserves $T>0$ on all shorter
partial durations $(0,t]$. In particular, $t_y>0$, so we may locally parametrize nearby flights by their total
duration $t$, writing $x=x(s;t)$. Define
\[
  v(s)=x_s(s;t),\qquad V_0(s)=\partial_t x(s;t),\qquad U_0(s)=V_0(s)+v(s).
\]
Differentiating $x(0;t)=0$ and $x(t;t)=0$ in $t$ gives $V_0(0)=0$ and $V_0(t) = -x_s(t;t) = n$,
while $v(0)=p$ and $v(t)=-n$; hence $U_0(0)=p$ and $U_0(t)=0$. All three functions solve the Jacobi equation
$w_{ss}+w_s+W'w=0$. Moreover, $V_0(s) = (\partial y/\partial t)(\partial x/\partial y) = t_y^{-1} p^{-1} w(s)$,
so $V_{0,s}(0) = (p t_y)^{-1}$, and the weighted Wronskian of $U_0$ and $V_0$ is constant:
\[
  e^s\bigl(U_0 V_{0,s} - U_{0,s}V_0\bigr) = U_0(0)V_{0,s}(0) = \frac{1}{t_y} > 0.
\]
Since $v=x_s$ has exactly one zero in $(0,t)$ (at the turn), Sturm's separation theorem~\cite{Sturm} implies that
$V_0$ has no zero in $(0,t)$: two interior zeros of $V_0$ together with $V_0(0)=0$ would force two zeros of $v$,
while a single interior zero (which must be simple) would force $V_0$ to change sign from positive near $0$ (as
$V_{0,s}(0)>0$) to negative at $t$, contradicting $V_0(t)=n>0$. By the same argument applied backward from $t$
(noting $U_0(t)=0$, $U_{0,s}(t)=-e^{-t}/(nt_y)<0$, and $U_0(0)=p>0$), $U_0$ is strictly positive on $[0,t)$.
Consequently $Y = U_0+V_0$ is strictly positive on the closed interval $[0,t]$,
and $e^{s/2}Y$ is a strictly positive solution of the conjugated Jacobi equation.
For any smooth test function $f$ vanishing at the endpoints of $[0,t]$ (or any subinterval),
Jacobi's identity gives the positive-definite quadratic form
\[
  \int e^s\bigl(f'^2 - W' f^2\bigr)\,\dd s = \int e^s Y^2\bigl[(f/Y)'\bigr]^2\,\dd s \ge 0.
\]

Finally, at a section with an inverse-square-root pole, apply Lemma~\ref{flight:regular} to pass to the limit
$\epsilon\downarrow 0$ from regular sections $x=\epsilon>0$: under $W'\le 1/4$,
the lower bound $t_\epsilon e^{-t_\epsilon/2}/(p(\epsilon)n(\epsilon))$ for $\partial_y t_\epsilon$ converges to
the strictly positive limit $t e^{-t/2}/(p(0)n(0))>0$. Likewise, if $T>0$ at the pole,
continuity of $T$ (Lemma~\ref{flight:regular}) and $\dot T < T/(2z)$ transmit $T>0$ to every open partial
duration $(0,t_0)$.
\end{proof}

We now analyze the affine-force comparison family $W(x)=a+\lambda x$ with constant slope $W'=\lambda$.
Write $z_\lambda(t)$ and $T_\lambda(t)$ for its responses at partial duration $t$; by Lemma~\ref{flight:scaling},
these depend only on $(t,\lambda)$, independent of turning height and force scale. At fixed $t$,
a bracket $f[u,v]$ following a function $f$ of $z$ denotes its divided difference $(f(u)-f(v))/(u-v)$,
interpreted as $f'(u)$ when $u=v$.

\begin{lemma}[Affine responses]\label{flight:affine}
\emph{Affine graph.} For each fixed $t>0$, the constant slopes $\lambda\in\R$ admitting a regular affine flight of duration $t$ form
an open interval $(-\infty,\lambda_{\max}(t))$. On this interval, $\partial_\lambda z_\lambda > 0$ and
$\partial_\lambda T_\lambda < 0$, so the responses define an analytic graph $T_a(t,z)$ on $0<z<1$.
The positive-$T$ portion corresponds to $\lambda < 1/4+\pi^2/t^2$ and $0 < z < z_0 = \tanh(t/4)$,
covering every $T>0$ uniquely. Here $z_0$ denotes the response with zero $T$. Write $z_a(t,T)$ for its inverse there.

\emph{Divided difference.} For every regular affine response with $T_\lambda\ge 0$,
\begin{equation}\label{flight:divdiff}
  B(t,\cdot)[z_\lambda, v] + \frac{T_\lambda}{2z_\lambda v} > 0
  \qquad (0 < v < 1).
\end{equation}
\emph{Critical slope.} At $\lambda=1/4$, for all $t>0$ we have
\begin{equation}\label{flight:qbracket}
  z_{1/4} \ge \tanh(t/6),\qquad
  B_z(t,v) + \frac{T_{1/4}}{2v^2} > 0\;\; (0<v<1),\qquad
  B_z(t,v) > 0\;\; (z_{1/4}\le v < 1).
\end{equation}
Any flight whose force satisfies $W'\le 1/4$ throughout has $z\le z_{1/4}$ and $T\ge T_{1/4}>0$,
and in particular satisfies~\eqref{flight:divdiff} with its own $(z,T)$ in place of $(z_\lambda,T_\lambda)$.

\emph{Persistence.} On any interval of partial duration of an ordinary flight where $z\ge z_{1/4}$ and $W\le 0$,
the strict inequality $T + 2z^2 B_z(t,z) > 0$ persists forward in $t$ if it holds at the left endpoint (including
up to a section pole).

\emph{Lower bound.} We have $T_a(t,z) \ge -4tz/(1-z^2)$ throughout $0<z<1$.
\end{lemma}

\begin{proof}
\proofstep{1}{Exact formulas and the regular branch}
Measure height $u$ from the current section and write $W(u)=a+\lambda u$.
Set $\alpha = \tfrac12+\sqrt{\tfrac14-\lambda}$ and $\beta=1-\alpha$,
so that $u_{ss}+u_s+\lambda u = -a$ factors as $(\partial_s+\alpha)(u_s+\beta u)=-a$.
Multiplying by $e^{\alpha s}$ and integrating between the two passages $u(0)=u(t)=0$ with $u_s(0)=p$ and
$u_s(t)=-n$ gives
\[
  e^{\alpha t}(-n) - p = -\frac{a}{\alpha}(e^{\alpha t}-1)
  \quad\Longrightarrow\quad
  \frac{2a}{p+n} = \alpha\bigl(\coth(\alpha t/2)-z\bigr).
\]
Interchanging $\alpha$ and $\beta$ yields the companion identity $\frac{2a}{p+n}=\beta(\coth(\beta t/2)-z)$.
Eliminating $a$ gives
\[
  z_\lambda = \frac{\alpha\coth(\alpha t/2)-\beta\coth(\beta t/2)}{\alpha-\beta},
\]
extended continuously across $\lambda=1/4$ ($\alpha=\beta=1/2$) and $\lambda=0$ ($\beta=0$). Set $x=t/2$,
$\xi = t\sqrt{\lambda-1/4}$ (purely imaginary when $\lambda<1/4$), and $d = x\sin(\xi)/\xi$.
Using Lemma~\ref{flight:dirichlet}, where $u''=-(\lambda-1/4)u$ has solution $u(t)=t\sin(\xi)/\xi = 2d$,
and simplifying the hyperbolic/trigonometric quotient for $z_\lambda$ yields
\begin{equation}\label{flight:affineformula}
  z_\lambda = \frac{\sinh x - d}{\cosh x - \cos\xi},\qquad
  T_\lambda = \frac{8z_\lambda d}{1-z_\lambda^2},
\end{equation}
interpreted by hyperbolic continuation ($d=x\sinh(|\xi|)/|\xi|$, $\cos\xi=\cosh|\xi|$) for $\lambda<1/4$ and by
limiting values at removable singularities.

For $\lambda\le 1/4$, we have $\alpha\ge|\beta|$. The function $v\mapsto v\coth(vt/2)$ is even and on $v>0$
satisfies $0 < \frac{\dd}{\dd v}(v\coth(vt/2)) = \coth(vt/2) - (vt/2)\operatorname{csch}^2(vt/2) < 1$; hence
$0<z_\lambda<1$. As $\lambda\to -\infty$, $z_\lambda\sim (\alpha-\beta)^{-1}\to 0$ and $T_\lambda\to +\infty$
by~\eqref{flight:affineformula}. Moreover, substituting $p+n$ and $2a/(p+n)$ into $\sigma_\lambda =
a/[(p+n)(1-z_\lambda^2)]$ gives
\[
  \sigma_\lambda = \frac{\alpha}{2(1+z_\lambda)}\left(1 + \frac{2}{(1-z_\lambda)(e^{\alpha t}-1)}\right) > 0.
\]
For $0<\xi\le\pi$, $\sinh x > x \ge d\ge 0$ gives $z_\lambda>0$. Also $e^{-x}+d > \cos\xi$ (when $\cos\xi>0$,
$\sin\xi/\xi\ge\cos\xi$ and $e^{-x}+x>1$, while when $\cos\xi\le 0$ the left side is positive),
which rearranges to $\sinh x - d < \cosh x - \cos\xi$, so $z_\lambda<1$. At $\xi=\pi$ ($\lambda=1/4+\pi^2/t^2$),
we have $d=0$, $z_\lambda = \sinh x/(\cosh x+1)=\tanh(t/4)=z_0$, $T_\lambda=0$, and $a=0$. For $\pi<\xi\le 2\pi$,
$d\le 0$ so the numerator $\sinh x - d > 0$, while at $\xi=2\pi$ we have $z_\lambda = \sinh x/(\cosh
x-1)=\coth(x/2)>1$. Let $\lambda_{\max}(t)$ correspond to the first $\xi\in(\pi,2\pi)$ where $z_\lambda=1$.

Every $\lambda\in(-\infty,\lambda_{\max}(t))$ realizes a regular affine flight: normalizing $p+n=1$ determines
$p,n>0$ and $a$ from the formulas above, and the two integrated equations force $u(t)=0,
u_s(t)=-n$ for the trajectory starting at $(0,p)$ (also at $\lambda=1/4$ by continuity).
The velocity $u_s$ solves the homogeneous equation $v_{ss}+v_s+\lambda v=0$ and has opposite signs at $0$ and
$t$; for $\lambda\le 1/4$ it has at most one zero, and for $\lambda>1/4$ consecutive zeros are spaced by
$\pi/\sqrt{\lambda-1/4}$, so $\xi<2\pi$ allows at most two zeros. Because all zeros of a nontrivial solution are
simple, opposite endpoint signs force exactly one zero, which is an ordinary turn.
By forward cooperation (Lemma~\ref{flight:response}), no regular affine branch can exist for
$\lambda\ge\lambda_{\max}(t)$ at this $t$, because its $z$ would have to dominate $z_\lambda$ up to the limit
$1$. Linearizing the cooperative system of Lemma~\ref{flight:response} gives $\partial_\lambda z_\lambda>0$
(starting with $\partial_\lambda z_\lambda = t^3/180+O(t^5)$ and $\partial_\lambda(-b_\lambda)=t/12+o(t)$).
Analyticity at $\lambda=1/4$ (evenness in $\sqrt{1/4-\lambda}$) and at $\lambda=0$ (removable singularity of
$v\coth(vt/2)$) makes the map $\lambda\mapsto z_\lambda$ an analytic diffeomorphism onto $(0,1)$. Moreover,
moving the section toward the turn truncates any regular affine flight to every shorter positive duration at the
same slope, and each truncation lies on the regular branch for its own duration.

\proofstep{2}{Critical slope $\lambda=1/4$ and proof of~\eqref{flight:qbracket}}
Taking $\lambda\to 1/4$ ($\xi\to 0$, $d\to x=t/2$) in~\eqref{flight:affineformula} gives $z_{1/4} = (\sinh x -
x)/(\cosh x - 1) = \coth(t/4) - \frac{t}{4}\operatorname{csch}^2(t/4)$, and since
\[
  \frac{E-1}{1+z_{1/4}} + \frac{1-E^{-1}}{1-z_{1/4}}
  = \frac{2\sinh x - 2z_{1/4}(\cosh x-1)}{1-z_{1/4}^2}
  = \frac{2x}{1-z_{1/4}^2}
  = \frac{t}{1-z_{1/4}^2},
\]
we obtain the equivalent expressions
\[
  z_{1/4} = \coth(t/4) - \frac{t}{4}\operatorname{csch}^2(t/4),\qquad
  T_{1/4} = \frac{4z_{1/4} t}{1-z_{1/4}^2} = 4z_{1/4}\left(\frac{E-1}{1+z_{1/4}} + \frac{1-E^{-1}}{1-z_{1/4}}\right).
\]

To prove $z_{1/4}\ge\tanh(t/6)$, put $y=t/6$ (so $x=3y$). Clearing denominators in $(\sinh(3y)-3y)/(\cosh(3y)-1)\ge
\sinh y/\cosh y$ yields
\[
  \sinh(3y)\cosh y - \cosh(3y)\sinh y + \sinh y \ge 3y\cosh y,
\]
that is, $\sinh(2y)+\sinh y \ge 3y\cosh y$, which upon dividing by $2\cosh y$ becomes $\sinh y + \tfrac12\tanh y
\ge \tfrac32 y$. This holds for all $y\ge 0$ because it vanishes at $y=0$ and its derivative is
\[
  \cosh y + \tfrac12\operatorname{sech}^2 y - \tfrac32
  = \sinh^2 y\,\frac{(2\cosh y+1)(\cosh y-1)}{2\cosh^2 y\,(\cosh y+1)} \ge 0.
\]

Next, differentiating $B(t,v)$ in $v$ gives
\[
  B_z(t,v) = 2\left[E\frac{1-3v}{(1+v)^3} + E^{-1}\frac{1+3v}{(1-v)^3}\right].
\]
For $0<v\le 1/3$, the first term is nonnegative and the second is positive, so $B_z(t,v)>0$. For $1/3<v<1$,
the negative first bracket satisfies $|(1-3v)/(1+v)^3|\le 1/4$ (since its derivative $-6(1-v)/(1+v)^4$ is
negative on $(0,1)$, so it attains its minimum $-1/4$ at $v=1$), while $(1+3v)/(1-v)^3 > 2/(2/3)^3 = 27/4$.
Thus $B_z(t,v)>0$ whenever $E/4 \le 27E^{-1}/4$, i.e., $E^2=e^t\le 27$ ($t\le\log 27$). For $t>\log 27$,
we have $z_{1/4}\ge\tanh(\tfrac16\log 27)=\tfrac12$, so $T_{1/4} > 4z_{1/4}\frac{E-1}{1+z_{1/4}} \ge \frac43(E-1) > E$ (as
$E>\sqrt{27}>4$). Hence $B_z(t,v)+T_{1/4}/(2v^2) > -E/2 + E/(2v^2) > 0$ for all $v\in(1/3,1)$.
This establishes the middle inequality of~\eqref{flight:qbracket}.

For the third inequality of~\eqref{flight:qbracket}, when $z_{1/4}\le v<1$ we have $v\ge\tanh(t/6)$,
so $\frac{1+v}{1-v}\ge e^{t/3}$ and therefore $(\frac{1+v}{1-v})^3 \ge e^t = E^2$; since $1+3v > |1-3v|$,
it follows that $E^{-1}(1+3v)/(1-v)^3 > E|1-3v|/(1+v)^3$, whence $B_z(t,v)>0$.

Now let $(z,T)$ be any flight satisfying $z\le z_{1/4}$ on $(0,t]$ (which holds automatically by forward cooperation
in Lemma~\ref{flight:response} whenever $W'\le 1/4$). Comparing~\eqref{flight:tg} at fixed $T_{1/4}$ yields
\[
  (T-T_{1/4})^{\displaystyle\cdot} - \frac{T-T_{1/4}}{2z}
  = \left(B(t,\cdot)[z,z_{1/4}] + \frac{T_{1/4}}{2z z_{1/4}}\right)(z_{1/4}-z) \ge 0,
\]
because $B(t,\cdot)[z,z_{1/4}]+\frac{T_{1/4}}{2z z_{1/4}}$ is the average of $B_z(t,v)+T_{1/4}/(2v^2)>0$ over $[z,z_{1/4}]$ (as
$\frac{\dd}{\dd v}(-T_{1/4}/(2v))=T_{1/4}/(2v^2)$) and is therefore strictly positive by~\eqref{flight:qbracket}.
The integrating factor $\exp(-\int\frac{\dd s}{2z(s)})$ has order $t^{-3}$ near $t=0$,
whereas $T-T_{1/4}=O(t^4)$ by Lemma~\ref{flight:response}; integrating from $0$ therefore yields $T\ge T_{1/4}$.
Integrating $B_z(t,v)+T/(2v^2) \ge B_z(t,v)+T_{1/4}/(2v^2) > 0$ over $v$ between $z$ and any $v_0\in(0,1)$ then
yields~\eqref{flight:divdiff} for $(z,T)$ (and in particular for all $\lambda\le 1/4$).

\proofstep{3}{Proof of~\eqref{flight:divdiff} for $1/4<\lambda\le 1/4+\pi^2/t^2$}
Assume $0<\xi\le\pi$, and set $u=z_\lambda$ and $H=E(1-u)$. We claim that $H\le 2(1+d)$. For $E\le 2$,
$H=E(1-u)<E\le 2\le 2(1+d)$ immediately. For $E>2$, substituting $1-u = (\cosh x-\cos\xi-\sinh x+d)/(\cosh
x-\cos\xi) = (E^{-1}+d-\cos\xi)/(\cosh x-\cos\xi)$ and clearing the positive denominator $\cosh x-\cos\xi$
reduces $H\le 2(1+d)$ to
\[
  E + E^{-1} - 1 + (E-2)\cos\xi + d(E^{-1}-2\cos\xi) \ge 0.
\]
At fixed $x$ and $d\in[0,x]$, the left-hand side is affine in $\cos\xi\in[-1,1]$.
At $\cos\xi=-1$ it equals $(1+E^{-1}) + d(E^{-1}+2) > 0$. At $\cos\xi=1$, since $d\le x$ and $E^{-1}-2<0$,
it is at least
\[
  E+E^{-1}-1 + (E-2) + x(E^{-1}-2) = (2\cosh x - 1 - 2x) + (E-2) + xE^{-1}.
\]
Since $2\cosh x - 1 - 2x \ge 1 - 2x + x^2 = (1-x)^2$ and $E-2>0$, $xE^{-1}>0$, this is strictly positive.
Hence $H\le 2(1+d)$ in all cases.

Now compute the divided difference of the two terms in $B(t,w) = 2Ew\frac{1-w}{(1+w)^2} +
2E^{-1}w\frac{1+w}{(1-w)^2}$ between $u$ and $v\in(0,1)$. For the first term,
$\frac{\dd}{\dd w}\bigl(2w\frac{1-w}{(1+w)^2}\bigr) = 2\frac{1-3w}{(1+w)^3} \ge -\frac12$ on $(0,1)$,
so its divided difference is at least $-E/2$. For the second term, direct algebra gives
\[
  2E^{-1}\frac{\frac{u(1+u)}{(1-u)^2} - \frac{v(1+v)}{(1-v)^2}}{u-v}
  = 2E^{-1}\frac{1+u+v-3uv}{(1-u)^2(1-v)^2} > \frac{2E^{-1}}{(1-u)^2},
\]
because $1+u+v-3uv - (1-v)^2 = u(1-3v) + v(3-v) > 0$ (as an affine function of $u\in(0,1)$,
it equals $v(3-v)>0$ at $u=0$ and $1-v^2>0$ at $u=1$). Furthermore, $T_\lambda/(2uv) = 4d/[(1-u^2)v] \ge
2d/(1-u)$ since $d\ge0$, $1+u<2$ and $v<1$. Multiplying the left-hand side of~\eqref{flight:divdiff} by $2/E$ and
using $H=E(1-u)\le 2(1+d)$ gives
\[
  \frac{2}{E}\left(B(t,\cdot)[u,v]+\frac{T_\lambda}{2uv}\right)
  > -1 + \frac{4}{H^2} + \frac{4d}{H}
  \ge -1 + \frac{1}{(1+d)^2} + \frac{2d}{1+d}
  = \frac{d^2}{(1+d)^2} \ge 0,
\]
proving~\eqref{flight:divdiff}.

\proofstep{4}{Persistence of $T+2z^2 B_z > 0$ and proof that $\partial_\lambda T_\lambda < 0$}
Put $K(t,z) = 2z^2 B_z(t,z)$. For $z\ge z_{1/4}$, we have $K>0$ by~\eqref{flight:qbracket},
and direct differentiation yields
\[
  K_z = 8z\left[E^{-1}\frac{1+5z}{(1-z)^4} + E\frac{1-5z}{(1+z)^4}\right] > 0,
\]
because $((1+z)/(1-z))^4 \ge e^{4t/3} > e^t = E^2$ and $1+5z > |1-5z|$.
On any interval of an ordinary flight where $z\ge z_{1/4}$ and $W\le 0$, we have $\sigma\le 0$ and hence $\dot z \ge
(1-z^2)/2$ by~\eqref{flight:input}. Using $\dot T = T/(2z)-B$ and $K_z>0$, we compute
\begin{align*}
  (T+K)^{\displaystyle\cdot} - \frac{T+K}{2z}
  &\ge -\frac{K}{2z} - B + K_t + \frac{1-z^2}{2}\,K_z \\
  &= 16z^2\left[E^{-1}\frac{1+z}{(1-z)^3} - E\frac{1-z}{(1+z)^3}\right] > 0,
\end{align*}
where the last strict inequality holds because $((1+z)/(1-z))^3 \ge e^t = E^2$ and $(1+z)/(1-z)>1$.
Multiplying by the positive integrating factor $\exp(-\int\frac{\dd s}{2z(s)})$ shows that a strictly positive
value of $T+K$ at the left endpoint persists strictly throughout the interval,
including up to a terminal section pole by Lemma~\ref{flight:regular}.

Applying this persistence result proves $B_z(t,z_\lambda)+T_\lambda/(2z_\lambda^2)>0$ on the entire regular
affine branch: for $T_\lambda\ge 0$, take $v=z_\lambda$ in~\eqref{flight:divdiff}; for $T_\lambda<0$
($\xi\in(\pi,2\pi)$ at fixed $\lambda>1/4$), forward cooperation gives $z_\lambda>z_{1/4}$,
at $\xi=\pi$ we have $T_\lambda=0$ and $W=a=0$ (so $T_\lambda+K=K>0$),
and for $\xi>\pi$ the section height decreases as $t$ increases while the affine force $W$ increases in height,
so $W<0$ throughout, whence persistence keeps $T_\lambda+2z_\lambda^2 B_z(t,z_\lambda)>0$.

Now differentiate $\dot T_\lambda = T_\lambda/(2z_\lambda) - B(t,z_\lambda)$ with respect to $\lambda$; setting
$S=\partial_\lambda T_\lambda$, we obtain
\[
  \dot S - \frac{S}{2z_\lambda}
  = -\left(B_z(t,z_\lambda)+\frac{T_\lambda}{2z_\lambda^2}\right)\partial_\lambda z_\lambda < 0.
\]
Since $S = O(t^4)$ near $t=0$ while the integrating factor has order $t^{-3}$,
integrating from $0$ gives $S = \partial_\lambda T_\lambda < 0$ everywhere on the regular branch. Finally,
from~\eqref{flight:affineformula} and $d=x\sin(\xi)/\xi \ge -x = -t/2$ (valid for all $\xi\in(0,2\pi)$ and all
imaginary $\xi$), we obtain $T_a(t,z) = 8zd/(1-z^2) \ge -4tz/(1-z^2)$.
\end{proof}

\begin{lemma}[Comparison with one switch]\label{flight:switch}
Compare an ordinary flight with a regular affine flight of slope $\lambda$ from Lemma~\ref{flight:affine} at
equal partial durations, allowing finitely many $C^1$ joins of one-sided analytic pieces on the ordinary flight.
Suppose $W'(x(t))-\lambda$, sampled in partial duration $t$ from the turn,
is nonpositive on an initial interval and then nonnegative on the remainder (allowing either interval to be
empty). Then:
\begin{enumerate}[label=(\alph*)]
  \item Up to the switch time, $z\le z_\lambda$.
  \item If a strict gap $z<z_\lambda$ has occurred, then any first subsequent equality $z=z_\lambda$ at a regular
  height satisfies $b<b_\lambda$ and $\dot z>\dot z_\lambda$; at all later regular heights,
  $z>z_\lambda$ and $b<b_\lambda$.
  \item If the inputs agree identically until the switch, then the responses agree there,
  and any subsequent strict positive input difference produces the same strict orders $z>z_\lambda$ and
  $b<b_\lambda$ thereafter.
\end{enumerate}
All conclusions hold equally with every order reversed. Moreover, a strict order in $z$ after the crossing
persists at a terminal inverse-square-root pole with $p>n>0$.
\end{lemma}

\begin{proof}
Up to the switch time, $W'\le\lambda$, so forward cooperation from the turn (Lemma~\ref{flight:response}) gives
$z\le z_\lambda$, with strict inequality $z<z_\lambda$ from any open subinterval on which $W'<\lambda$ onward to
the switch.

Suppose $z<z_\lambda$ on some subinterval before a subsequent first equality $z(t_1)=z_\lambda(t_1)$ at a regular
height ($t_1$ necessarily lies after the switch, since $W'\le\lambda$ before the switch preserves a strict gap).
Because $z-z_\lambda$ approaches $0$ from below, $\dot z(t_1)\ge\dot z_\lambda(t_1)$,
whence~\eqref{flight:input} gives $b(t_1)\le b_\lambda(t_1)$. If equality $b(t_1)=b_\lambda(t_1)$ held as well,
then backward cooperation in $(z,b)$ on the post-switch interval (where $W'\ge\lambda$) would yield $z\ge
z_\lambda$ back to the switch time, contradicting the strict gap $z<z_\lambda$ immediately before $t_1$.
Therefore $b(t_1)<b_\lambda(t_1)$, so $\dot z(t_1)>\dot z_\lambda(t_1)$,
and forward cooperation preserves $z>z_\lambda$ and $b<b_\lambda$ at all later regular heights.

If $W'\equiv\lambda$ up to the switch, the responses agree identically up to the switch; a subsequent strict
positive input difference immediately yields $z>z_\lambda$ and $b<b_\lambda$ by forward cooperation,
while if $W'\equiv\lambda$ throughout, the responses coincide everywhere.
The exact same proof applies with all inequalities reversed. At a terminal pole with $p>n>0$,
persistence of the strict order in $z$ follows directly from Lemma~\ref{flight:response}.

Finally, these arguments use only continuity of the input $W'$ on the open projection and the one-sided turn
initialization of Lemma~\ref{flight:response}, so finitely many $C^1$ joins between one-sided analytic pieces are
permitted: the cooperative differential inequalities integrate continuously across every join.
If the turn itself lies on a $C^1$ join, Lemma~\ref{flight:regular} shows that $t_y$ at the join is also the
limit from the visited side, justifying the use of that side's one-sided analytic expansion for $T$ as well.
\end{proof}

\begin{lemma}[First-variation barrier]\label{flight:barrier}
Let $L$ be an ordinary flight, allowing $C^1$ joins of one-sided analytic force pieces and the section poles of
Lemma~\ref{flight:regular}. Suppose that for every $\lambda\ge 1/4$, the difference $W_L'(x_L(t))-\lambda$ in
partial duration changes sign at most once, and only upward (from nonpositive to nonnegative), if at all.
Assume also that $W_L$ is positive up to a possible final interval on which $W_L\le 0$.

Then for every positive partial duration $t$, the right-hand side $\frac{T_L(t)}{2z}-B(t,z)$ of the
$T$-equation~\eqref{flight:tg} (with $T=T_L(t)$ held fixed) is a strictly decreasing function of $z$ on $[z_L(t),1)$.

Consequently, for any second ordinary flight $R$ of the same regularity, if $z_L\le z_R$ on $(0,t]$,
then $T_L(t)\ge T_R(t)$, with strict inequality if $z_L<z_R$ on any preceding open subinterval (including when
$z_L(t)=z_R(t)$ at a terminal section pole). Alternatively, if the second response $(z_R,T_R)$ starts at a
positive time $t_1>0$ with $0<z_R(t_1)<1$ and $T_L(t_1)>T_R(t_1)$, then $T_L>T_R$ persists strictly for as long
as $z_L\le z_R<1$ and~\eqref{flight:tg} holds for $R$.
\end{lemma}

\begin{proof}
Write $z_{1/4},T_{1/4}$ for the critical affine response ($\lambda=1/4$) of Lemma~\ref{flight:affine}.
Differentiating $\frac{T_L}{2z}-B(t,z)$ with respect to $z$ gives $-\bigl(B_z(t,z)+T_L/(2z^2)\bigr)$,
so we must prove $B_z(t,z)+T_L(t)/(2z^2)>0$ for all $z\in[z_L(t),1)$.

\proofstep{1}{Sign of the $z$-derivative}
Fix a partial duration $\tau>0$ and consider three exhaustive regimes:
\begin{itemize}
  \item \emph{Case $z_L(\tau)\le z_{1/4}(\tau)$:} By Lemma~\ref{flight:switch} applied with $\lambda=1/4$,
  $z_L\le z_{1/4}$ must have held throughout $(0,\tau]$. Hence $T_L(\tau)\ge T_{1/4}(\tau)$ by Lemma~\ref{flight:affine},
  and~\eqref{flight:qbracket} gives $B_z(\tau,z)+T_L(\tau)/(2z^2)\ge B_z(\tau,z)+T_{1/4}(\tau)/(2z^2)>0$ for all
  $z\in(0,1)$.
  \item \emph{Case $z_L(\tau)>z_{1/4}(\tau)$ and $W_L(x_L(\tau))\ge 0$:} Consider the affine slope
  $a=1/4+\pi^2/\tau^2$, for which $z_a(\tau)=\tanh(\tau/4)$, $T_a(\tau)=0$,
  and $\sigma_a(\tau)=0$ by Lemma~\ref{flight:affine}. If $z_L(\tau)\ge z_a(\tau)$,
  then Lemma~\ref{flight:switch} gives $b_L(\tau)\le b_a(\tau)$. Since $b=\sigma+j(z)$ and $j'(z)>0$,
  this implies $\sigma_L(\tau)\le\sigma_a(\tau)=0$, contradicting $W_L\ge 0$ unless $(z_L,b_L)=(z_a,b_a)$ at
  $\tau$, in which case $W_L'(x_L(t))=a$ for $0<t\le\tau$ and $T_L(\tau)=T_a(\tau)=0$.
  Otherwise $z_{1/4}(\tau)<z_L(\tau)<z_a(\tau)$, so by Lemma~\ref{flight:affine} we may match
  $z_L(\tau)=z_\lambda(\tau)$ with a unique affine slope $\lambda\in(1/4,a)$. By Lemma~\ref{flight:switch},
  $z_L\le z_\lambda$ throughout $(0,\tau]$, and integrating the difference of~\eqref{flight:tg} against
  $(z_\lambda,T_\lambda)$ using~\eqref{flight:divdiff} gives $T_L(\tau)\ge T_\lambda(\tau)>0$.
  In both subcases $T_L(\tau)\ge 0$, and since $z\ge z_L(\tau)>z_{1/4}(\tau)$,~\eqref{flight:qbracket} gives
  $B_z(\tau,z)>0$, whence $B_z(\tau,z)+T_L(\tau)/(2z^2)>0$. At a positive section pole,
  pass to the limit from open time, retaining $T_L\ge 0$ and $B_z>0$.
  \item \emph{Case $z_L(\tau)>z_{1/4}(\tau)$ and $W_L(x_L(\tau))<0$.}
  Take the interval ending at $\tau$ on which both strict inequalities hold, extending it as far
  to the left as possible. Its left endpoint $a$ is positive since the turn force is positive.
  The force is continuous there, even at a join, and so are $z_L,T_L$ by Lemma~\ref{flight:regular}.
  Thus $W_L(x_L(a))=0$ or $z_L(a)=z_{1/4}(a)$. One of the preceding cases gives
  $T_L+2z_L^2 B_z>0$ at $a$. By Lemma~\ref{flight:affine} this inequality persists through
  $\tau$, including a terminal pole. Also, $2z^2 B_z(\tau,z)$ is strictly increasing
  in $z$ for $z\ge z_{1/4}(\tau)$. Hence $T_L(\tau)+2z^2 B_z(\tau,z)\ge T_L(\tau)+2z_L(\tau)^2 B_z(\tau,z_L(\tau))>0$
  for all $z\in[z_L(\tau),1)$.
\end{itemize}

\proofstep{2}{Comparison of $T_L$ and $T_R$}
When $z_L\le z_R < 1$, the strict decrease just established yields
\[
  (T_L - T_R)^{\displaystyle\cdot}
  = \left(\frac{T_L}{2z_L}-B(t,z_L)\right) - \left(\frac{T_L}{2z_R}-B(t,z_R)\right)
    + \frac{T_L-T_R}{2z_R}
  \ge \frac{T_L-T_R}{2z_R},
\]
with strict inequality wherever $z_L<z_R$. Multiplying by the positive integrating factor
$\mu(t)=\exp(-\int\frac{\dd s}{2z_R(s)})$ makes $\mu(T_L-T_R)$ nondecreasing,
and strictly increasing on any open subinterval where $z_L<z_R$. For two flights measured from their respective
turns at $t=0$, $\mu(t)$ has order $t^{-3}$ while $T_L-T_R=O(t^4)$, so $\mu(T_L-T_R)\to 0$ as $t\downarrow 0$;
hence $T_L\ge T_R$, strictly after any open subinterval with $z_L<z_R$. At a terminal section pole,
$\mu$ has a finite strictly positive limit and the responses are continuous by Lemma~\ref{flight:regular},
preserving the (strict) inequality at the pole. For a response $R$ starting at $t_1>0$ with $T_L(t_1)>T_R(t_1)$,
$\mu(T_L-T_R)$ starts strictly positive and remains nondecreasing, preserving $T_L>T_R$ strictly.
\end{proof}

\subsection{Dilation, line comparisons, and common-return orders}\label{subsec:line}

When two non-affine flights are compared at equal partial durations and $W_1'$ is nondecreasing in height,
the difference $z_2-z_1$ cannot create a positive component starting at a positive time $t_1>0$ and ending at
$t_2$ with $z_2(t_2)=z_1(t_2)$ and $T_1(t_2)>0$ whenever the slope difference $W_2'-W_1'$ obeys a one-way
sign-change test along positive-slope affine lines. The proof combines a rescaling (dilation) at the left
endpoint $t_1$ with the disconjugacy of Lemma~\ref{flight:dirichlet}.

\begin{lemma}[Dilation and an interval of strict speed order]\label{flight:component}
Consider two ordinary flights with $W_1'$ nondecreasing in height, allowing finitely many $C^1$ joins of
one-sided analytic force pieces.
\begin{enumerate}[label=(\alph*)]
  \item \emph{Dilation at two regular sections.} Suppose that at heights $i$ of flight~$1$ and $j$ of flight~$2$
  the remaining durations $t$ and speed ratios $z$ are equal, and $T_1(t)>0$.
  Put $\nu = V_2(t)/V_1(t)>0$ and define the aligned forces
  \[
    \widehat W_1(u) = \nu\,W_1(i+u/\nu),\qquad \widehat W_2(u) = W_2(j+u).
  \]
  On the common projection $u\ge 0$ from these sections toward the turns,
  if $\widehat W_2-\widehat W_1$ has one weak sign, then it vanishes identically. Moreover,
  a single switch of $\widehat W_2-\widehat W_1$ from negative to positive (allowing isolated equalities) is
  impossible.
  \item \emph{A test on lines.} Compare the two flights at equal partial durations in their common duration
  interval. Assume that along every positive-slope line $x_1 = i+(x_2-j)/\nu$ ($\nu>0$) intersecting the two open
  projections (including heights below $i,j$), once the slope gap $W_2'(x_2)-W_1'(x_1)$ takes a strictly negative
  value, it can change sign only upward (from negative to positive) as height increases; in the
  piecewise-analytic case, exclude also a subsequent interval on which the slope gap vanishes identically.
  Then every connected component of $\{t>0 : z_2(t)>z_1(t)\}$ whose right endpoint $t_2$ satisfies
  $z_2(t_2)=z_1(t_2)$ and $T_1(t_2)>0$ must have left endpoint $t_1=0$.
  (The condition $T_1(t_2)>0$ is automatic if $W_1'\le 1/4$.)

  \emph{Restricted line test.} The same conclusion holds with the line test restricted to $x_2\ge b_0>0$ provided every component $(t_1,t_2)$
  under test with $t_1>0$ contains a time $s\in(t_1,t_2)$ with $x_2(s)\ge b_0$ and $W_2'(x_2(s))<W_1'(x_1(s))$.

  \emph{A sufficient endpoint test.} The restriction is valid if $b_0<h_2$ and, for some $\mu\le 1/4$,
  \[
    W_2'(x) \ge W_2'(b_0) = \mu \quad (0<x\le b_0),\qquad z_2(t_0) < z_\mu(t_0),
  \]
  where $t_0$ is the full duration of flight~$2$.
\end{enumerate}
\end{lemma}

\begin{proof}
\proofstep{1}{Proof of~(a)}
Rescale the height increment $u=\nu(x_1-i)$ and both speeds of flight~$1$ by $\nu$.
The rescaled flight solves $u_{ss}+u_s+\widehat W_1(u)=0$ with the same duration $t$ and section speed sum $\nu
V_1(t)=V_2(t)$; since $z_1(t)=z_2(t)$, both outgoing and returning speeds at $u=0$ agree with those of the
shifted flight~$2$ (which solves $u_{ss}+u_s+\widehat W_2(u)=0$).

By Lemma~\ref{flight:area}(a), a weak order of $\widehat W_2-\widehat W_1$ on the common projection forces
$\widehat W_2\equiv\widehat W_1$. Suppose instead that $\widehat W_2-\widehat W_1$ starts negative and switches
once to positive at $u=c>0$. By Lemma~\ref{flight:area}(b) (with flight~$1$ in the role of exterior flight $e$,
since $\widehat W_1-\widehat W_2$ starts positive and switches once to negative),
the rescaled turning height $\hat h_1$ strictly exceeds the shifted turning height $\hat h_2$.
Write $u_1(s)$ and $u_2(s)$ for the two flights in common elapsed time $s\in[0,t]$.
Because $\widehat W_1>\widehat W_2$ on $(0,c)$, the proof of Lemma~\ref{flight:area} gives $\hat p_1<\hat p_2$
and $\hat n_1<\hat n_2$ on $(0,c]$, so flight~$2$ climbs to $c$ faster and descends from $c$ faster than
flight~$1$. Since both flights have the same total duration $t$, at both passage times $s_1^+<s_1^-$ of
flight~$1$ through height $c$ we have $u_2(s_1^\pm) > c = u_1(s_1^\pm)$,
and hence $u_2(s)>c$ throughout $[s_1^+,s_1^-]$.

Because $W_1'$ is nondecreasing, $\widehat W_1$ is convex on $[0,\hat h_1]$, which contains $[0,\hat h_2]$.
Therefore, for every $s\in[s_1^+,s_1^-]$ (where $u_2(s)>c$, so $\widehat W_2(u_2(s))\ge\widehat W_1(u_2(s))$),
\begin{align*}
  \bigl(-\partial_s^2-\partial_s-\widehat W_1'(u_1)\bigr)(u_2-u_1)
  &= \widehat W_2(u_2) - \widehat W_1(u_1) - \widehat W_1'(u_1)(u_2-u_1) \\
  &\ge \widehat W_2(u_2) - \widehat W_1(u_2) \ge 0.
\end{align*}
Since $T_1(t)>0$, Lemma~\ref{flight:dirichlet} provides a solution $Y(s)>0$ of $Y_{ss}+Y_s+\widehat W_1'(u_1)Y=0$
on $[0,t]$. Setting $v=(u_2-u_1)/Y$ transforms the inequality above into $(e^s Y^2 v')'\le 0$ on $[s_1^+,s_1^-]$.
Consequently $v$ attains its minimum on $[s_1^+,s_1^-]$ at one of the endpoints $s_1^\pm$,
where $v(s_1^\pm)=(u_2(s_1^\pm)-c)/Y(s_1^\pm)>0$. Thus $u_2>u_1$ throughout $[s_1^+,s_1^-]$,
contradicting $u_2\le\hat h_2<\hat h_1=u_1$ at the turn time of flight~$1$.

\proofstep{2}{Existence of a strictly negative sampled slope gap on $(t_1,t_2)$}
For~(b), let $d(t)=z_2(t)-z_1(t)$ and suppose for contradiction that $0<t_1<t_2$ bound a connected component on
which $d>0$, with $d(t_1)=d(t_2)=0$ and $T_1(t_2)>0$. At $t_1$, $d(t_1)=0$ and $\dot d(t_1)\ge 0$,
so~\eqref{flight:input} gives $b_2(t_1)\le b_1(t_1)$.

We claim that $b_2(t)>b_1(t)$ at points $t<t_2$ arbitrarily close to $t_2$.
Suppose to the contrary that $b_2\le b_1$ on some final subinterval $[t_*,t_2)$.
Writing the first equation of~\eqref{flight:input} as $\dot z = (1-z^2)(\tfrac12+2zj(z)-2zb)$,
which decreases in $b$, we bound $\dot d$ from below by replacing $b_2$ with $b_1$ and taking the divided
difference in $z$:
\[
  \dot d \ge a(t)\,d \qquad \text{on } [t_*,t_2).
\]
Near $t_2$, both $z_1$ and $z_2$ stay in a compact subset of $(0,1)$, so $|a(t)|\le C(1+|b_1(t)|)$.
Even if $t_2$ is a section pole,~\eqref{flight:velocity} gives $|b_1(t)|=O((t_2-t)^{-1/2})$,
which is integrable on $[t_*,t_2]$. Integrating $\dot d\ge a(t)d$ from $t_*$ to $t_2$ would yield $d(t_2)\ge
d(t_*)\exp(\int_{t_*}^{t_2}a(s)\,\dd s)>0$, a contradiction.

Pick a point $t^*\in(t_1,t_2)$ with both $z_2(t^*)>z_1(t^*)$ and $b_2(t^*)>b_1(t^*)$.
If $W_2'(x_2(t))\ge W_1'(x_1(t))$ held for all $t\in(t_1,t^*]$, backward cooperation in $(z,b)$
(Lemma~\ref{flight:response}) would preserve both strict inequalities down to $t_1$,
contradicting $z_2(t_1)=z_1(t_1)$ and $b_2(t_1)\le b_1(t_1)$. Thus there exists $s\in(t_1,t_2)$ with
$W_2'(x_2(s))<W_1'(x_1(s))$ (this holds even if $b_1,b_2$ diverge at $t_2$).

\proofstep{3}{Verification of the restricted-test criterion}
Assume the sufficient condition with $b_0<h_2$ and $\mu\le 1/4$, and suppose the negative sample $s\in(t_1,t_2)$
satisfies $x_2(s)<b_0$. Then $W_1'(x_1(s)) > W_2'(x_2(s)) \ge \mu$, and since $W_1'$ is nondecreasing in height
(hence nonincreasing in $t$), we have $W_1'(x_1(t))>\mu$ for all $t\in(0,s]$. If $x_2(t_1)>b_0$,
then at the unique time $s_0\in(t_1,s)$ where $x_2(s_0)=b_0$ we have $W_2'(x_2(s_0))=\mu < W_1'(x_1(s_0))$,
giving the required negative sample with $x_2\ge b_0$. If instead $x_2(t_1)\le b_0$,
then on $(0,t_1]$ we have $W_1'>\mu$, so forward cooperation against the regular affine flight of slope $\mu\le
1/4$ (Lemma~\ref{flight:affine}) gives $z_1(t_1)\ge z_\mu(t_1)$ and $b_1(t_1)\le b_\mu(t_1)$. At $t_1$,
it follows that
\[
  z_2(t_1) = z_1(t_1) \ge z_\mu(t_1),\qquad b_2(t_1) \le b_1(t_1) \le b_\mu(t_1).
\]
Since $x_2(t)\le x_2(t_1)\le b_0$ for all $t\in[t_1,t_0]$, we have $W_2'(x_2(t))\ge\mu$ throughout $[t_1,t_0]$.
Forward cooperation (including persistence to a terminal pole by Lemma~\ref{flight:response}) then yields
$z_2(t_0)\ge z_\mu(t_0)$, contradicting $z_2(t_0)<z_\mu(t_0)$.

\proofstep{4}{Aligning sections at $t_1$}
Let $i=x_1(t_1)$, $j=x_2(t_1)$, and $\nu = V_2(t_1)/V_1(t_1)$. By~\eqref{flight:velocity},
\[
  \frac{\dd}{\dd t}\log\frac{V_2^2 z_2}{V_1^2 z_1}
  = \frac{1-z_2^2}{2z_2} - \frac{1-z_1^2}{2z_1} < 0
\]
throughout $(t_1,t_2)$ because $z_2>z_1$ there. Since $V_2^2 z_2/(V_1^2 z_1) = \nu^2$ at $t_1$,
we have $V_2^2 z_2/(V_1^2 z_1) < \nu^2$ on $(t_1,t_2)$, and because $z_2>z_1$ this gives $V_2/V_1 < \nu$.
Moreover, $1-z_2^2 < 1-z_1^2$, so~\eqref{flight:velocity} yields
\[
  0 < \frac{\dot x_2}{\dot x_1} = \frac{V_2(1-z_2^2)}{V_1(1-z_1^2)} < \nu \qquad \text{on } (t_1,t_2).
\]
Because both heights decrease as $t$ increases, integrating from $t_1$ to any $s\in(t_1,t_2)$ gives $j-x_2(s) <
\nu(i-x_1(s))$, that is,
\[
  x_1(s) < i + \frac{x_2(s)-j}{\nu} < i.
\]
Take $s\in(t_1,t_2)$ to be the strictly negative sample found above (with $x_2(s)\ge b_0$ in the restricted
case). Because $W_1'$ is nondecreasing, replacing $x_1(s)$ by the larger height $i+(x_2(s)-j)/\nu$ preserves the
strict inequality:
\[
  W_2'\bigl(x_2(s)\bigr) - W_1'\!\left(i+\frac{x_2(s)-j}{\nu}\right) < 0.
\]
Now compare the two flights from $t_1$ toward their turns using the aligned forces $\widehat W_1(u)=\nu
W_1(i+u/\nu)$ and $\widehat W_2(u)=W_2(j+u)$ of part~(a). At $u=0$, $z_2(t_1)=z_1(t_1)$ and $b_2(t_1)\le
b_1(t_1)$ imply $\sigma_2(t_1)\le\sigma_1(t_1)$, whence $\widehat W_2(0)-\widehat W_1(0)\le 0$. Meanwhile,
the derivative $\widehat W_2'(u)-\widehat W_1'(u) = W_2'(j+u)-W_1'(i+u/\nu)$ is strictly negative at the negative
coordinate $u_s = x_2(s)-j < 0$ on this line. By the line-test hypothesis,
for $u\ge 0$ the derivative $\widehat W_2'-\widehat W_1'$ can change sign at most once,
and only upward from negative to positive, and cannot vanish on a nontrivial interval (by analyticity along the
line from $u_s$ in the analytic case, or by explicit hypothesis in the piecewise-analytic case).
Therefore $\widehat W_2-\widehat W_1$ (which starts $\le 0$ at $u=0$) either retains one weak sign on the common
projection $u\ge 0$ or switches once from negative to positive, without vanishing identically. Finally,
$T_1(t_2)>0$ implies $T_1(t_1)>0$ by Lemma~\ref{flight:dirichlet}. Part~(a) rules out both possibilities,
completing the proof.
\end{proof}

\begin{lemma}[Orders at a common return]\label{flight:orders}
Let $e$ and $i$ be ordinary exterior and interior flights meeting a common section with opposite
inverse-square-root poles, positive on the exterior ($W_e\to +\infty$ and $W_i\to -\infty$ as $x\downarrow 0$).
Suppose $W_e>0$, $W_e'<\mu<1/4$, and $W_e''>0$ on the exterior projection. On the interior projection,
put $I=\{0<x\le h_i: W_i'(x)<\mu\}$. Require either $I=\varnothing$ or that $I$ be an interval
with a unique minimizer $m_i\in I$ of $W_i'$. In the latter case require $W_i'$ strictly decreasing
on $I\cap(0,m_i]$ and strictly increasing on all of $[m_i,h_i]$, including any part above level $\mu$.
The case $m_i=h_i$ allows the turn to truncate the descent.
Assume the line test of Lemma~\ref{flight:component}(b) for $W_i'-W_e'$ after a negative gap.

At a common return through order two ($M_i=M_e$, $M_i'=M_e'$, $M_i''=M_e''$ at $x=0$),
$I$ is nonempty, $m_i<h_i$,
and there exists $t_1\in(0,t_0)$ (where $t_0$ is the common full duration) such that
\begin{gather*}
  z_i(t) > z_e(t)\quad (0<t<t_1),\qquad z_i(t) \le z_e(t)\quad (t_1\le t<t_0),\\
  0 < T_i(t) < T_e(t)\quad (0<t<t_0),
\end{gather*}
with $z_i<z_e$ strictly near $t_0$. If in addition $W_e'''<0$ on the exterior projection and $W_i'''>0$ from just
past the interior minimum through the turn, then the line test holds automatically and
\[
  W_i'(h_i) > W_e'(h_e),\qquad W_i(h_i)\,W_i''(h_i) > W_e(h_e)\,W_e''(h_e).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{flight:regular}, we may evaluate both flights at the pole section $x=0$.
By Lemma~\ref{flight:energy} and~\eqref{flight:normalized}, the common return data through order two force equal
section speeds $p,n$, equal total duration $t_0$, and equal terminal values $z_i(t_0)=z_e(t_0)$ and
$T_i(t_0)=T_e(t_0)$. Because $W_e'<1/4$, Lemma~\ref{flight:dirichlet} gives $T_e(t_0)>0$; hence
$T_i(t_0)=T_e(t_0)>0$, and Lemma~\ref{flight:dirichlet} implies $T_i>0$ and $T_e>0$ throughout $(0,t_0]$.

Near $t_0$, the opposite section poles give $\sigma_e\to +\infty$ and $\sigma_i\to -\infty$,
whence $\dot z_i - \dot z_e > 0$ near $t_0$ by~\eqref{flight:input}. Since $z_i(t_0)=z_e(t_0)$,
we obtain $z_i(t)<z_e(t)$ strictly on a final open interval near $t_0$.
Subtracting the $T$-equations~\eqref{flight:tg} for $\Delta T = T_i - T_e$ yields
\[
  (\Delta T)^{\displaystyle\cdot} - \frac{\Delta T}{2z_i}
  = -\left(B(t,\cdot)[z_i,z_e] + \frac{T_e}{2z_i z_e}\right)(z_i-z_e).
\]
Because $W_e'<1/4$, the bracket is strictly positive everywhere on $(0,t_0)$ by Lemma~\ref{flight:affine}.
The integrating factor $\exp(-\int\frac{\dd s}{2z_i(s)})$ has order $t^{-3}$ as $t\downarrow 0$ (where $\Delta
T=O(t^4)$) and a finite strictly positive limit as $t\uparrow t_0$ (where $\Delta T(t_0)=0$). Consequently,
the product of $\Delta T$ with the integrating factor vanishes at both $0$ and $t_0$,
forcing $z_i-z_e$ to change sign on $(0,t_0)$.

Since $W_e''>0$ ($W_e'$ is increasing) and $T_e(t)>0$ on $(0,t_0]$, Lemma~\ref{flight:component}(b) (with
flight~$e$ as flight~$1$ and flight~$i$ as flight~$2$) shows that every component of $\{z_i>z_e\}$ ending in
equality starts at $t=0$. Because $z_i-z_e$ takes positive values and is negative near $t_0$,
the set $\{z_i>z_e\}$ is a single initial interval $(0,t_1)$ with $0<t_1<t_0$, and $z_i\le z_e$ on $[t_1,t_0)$.
Integrating the $\Delta T$ equation forward from $0$ on $(0,t_1]$ gives $\Delta T<0$ on $(0,t_1]$,
and integrating backward from $t_0$ on $[t_1,t_0)$ (where $z_i\le z_e$ with strict inequality near $t_0$) gives
$\Delta T<0$ on $[t_1,t_0)$. Thus $0<T_i<T_e$ on $(0,t_0)$.

Because $z_i>z_e$ on $(0,t_1)$, comparison from the turn (Lemma~\ref{flight:response}) forces $W_i'(h_i)\ge
W_e'(h_e)$. On the other hand, there must exist $s\in(0,t_1)$ where $W_i'(x_i(s)) < W_e'(x_e(s))$; otherwise
$W_i'\ge W_e'$ on $(0,t_1)$ together with the initial strict order would preserve $z_i>z_e$ up to $t_1$ by
forward cooperation, contradicting $z_i(t_1)=z_e(t_1)$. Since $W_e'<\mu$,
this point $x_i(s)$ lies strictly inside the sublevel $\{W_i'<\mu\}$, which is therefore nonempty.
If $W_i'$ were still decreasing all the way from $x_i(s)$ to $h_i$, it would remain inside the sublevel and satisfy
\[
  W_i'(h_i) \le W_i'\bigl(x_i(s)\bigr) < W_e'\bigl(x_e(s)\bigr) \le W_e'(h_e),
\]
contradicting $W_i'(h_i)\ge W_e'(h_e)$. Hence the unique minimum of $W_i'$ lies strictly below $h_i$.

Now assume $W_e'''<0$ on the exterior projection and $W_i'''>0$ past the interior minimum through $h_i$.
Along any positive-slope line $x_e = i+(x_i-j)/\nu$, the slope gap $W_i'(x_i)-W_e'(i+(x_i-j)/\nu)$ has derivative
$W_i'' - W_e''/\nu$, which is strictly negative on the falling part of the sublevel $\{W_i'<\mu\}$ (since
$W_i''\le 0$ there and $W_e''>0$). A negative gap before the minimum lies in this sublevel because $W_e'<\mu$,
so from such a value the gap decreases strictly until the minimum. Past the minimum its second derivative is
$W_i''' - W_e'''/\nu^2 > 0$, making it strictly convex. A function that decreases from a negative value and then
becomes strictly convex can cross zero at most once, and only upward,
proving the line test automatically (even when the turn truncates the decreasing part).

Finally, set $\nu = W_i(h_i)/W_e(h_e) > 0$. By~\eqref{flight:velocity},
on $(0,t_1)$ (where $z_i>z_e$) the ratio $V_i^2 z_i/(V_e^2 z_e)$ decreases strictly from its turn limit
$\lim_{t\downarrow 0}(W_i(h_i)^2 t^3/6)/(W_e(h_e)^2 t^3/6) = \nu^2$. As in Step~4 of the proof of
Lemma~\ref{flight:component}, this implies $0 < \dot x_i/\dot x_e < \nu$ on $(0,t_1)$,
whence integrating from $0$ to $s\in(0,t_1)$ gives $h_i-x_i(s) < \nu(h_e-x_e(s))$, i.e.,
$x_e(s) < h_e + (x_i(s)-h_i)/\nu$. Since $W_e'$ is increasing, the function
\[
  g(u) = W_i'(u) - W_e'\!\left(h_e + \frac{u-h_i}{\nu}\right)
\]
satisfies $g(x_i(s)) < W_i'(x_i(s)) - W_e'(x_e(s)) < 0$. If $x_i(s)$ lies below the interior minimum $m_i$ of
$W_i'$, then $g$ decreases strictly on $[x_i(s),m_i]$, so $g(m_i)<0$ as well. On $[\max(x_i(s),m_i), h_i]$,
$g$ is strictly convex ($g''=W_i''' - W_e'''/\nu^2>0$), starts strictly negative,
and satisfies $g(h_i)=W_i'(h_i)-W_e'(h_e)\ge 0$. Hence $g'(h_i)>0$, which rearranges to $W_i(h_i)W_i''(h_i) >
W_e(h_e)W_e''(h_e)$. Moreover, if $g(h_i)=0$, then using $x_j(t)=h_j-\tfrac18 W_j(h_j)t^2+O(t^4)$
(from~\eqref{flight:velocity} and $V_j=W_j(h_j)t+O(t^3)$), the sampled slope gap would start as
\begin{align*}
  W_i'\bigl(x_i(t)\bigr) - W_e'\bigl(x_e(t)\bigr)
  &= -\frac{t^2}{8}\bigl(W_i(h_i)W_i''(h_i)-W_e(h_e)W_e''(h_e)\bigr) + O(t^4)\\
  &= -\frac{W_i(h_i)\,g'(h_i)}{8}\,t^2 + O(t^4) < 0,
\end{align*}
and comparison from the turn (Lemma~\ref{flight:response}) would force $z_i<z_e$ near $t=0$, a contradiction.
Therefore $g(h_i)>0$, i.e., $W_i'(h_i)>W_e'(h_e)$.
\end{proof}

\subsection{Continuation of returns and zero-energy return order}\label{subsec:continue}

A strict second- or third-derivative sign at neutral returns does not by itself bound the number of simple
returns unless one controls how zeros evolve along a parameter deformation and ensures that they cannot escape
the regular domain. Using the notions of \emph{regular launch} and \emph{regular limit} fixed in
Convention~\ref{conv:return}(a), Lemma~\ref{flight:continue} gathers the three continuation mechanisms used in
this paper. They follow individual simple branches, preserve a positive maximum on a compact launch interval,
and maintain a pair of simple upward crossings with an auxiliary parameter.

\begin{lemma}[Continuation of returns]\label{flight:continue}
Work with a scalar function $\Psi(w,\lambda)$ of a real launch coordinate $w$ and a parameter $\lambda\in[0,L]$
($L>0$). In applications $\Psi$ can be $D$, an ordered gap $\mathcal D_{ab}$, or its negative.
Let the \emph{allowed domain} be a chosen set of regular data that is relatively open in $\R\times[0,L]$ for
$(w,\lambda)$ (or in $\R\times[0,L]\times\R$ for $(w,\lambda,a)$ in~(iii)),
on which $\Psi$ is defined; thus around every datum it contains an open launch interval times a parameter
neighborhood relative to the stated parameter range. Compact intervals or pairs selected inside the allowed
domain may be subject to additional restrictions. In~(iii), any such restrictions apply to the initial and newly
produced pairs, and at a limit one takes their closure. Call a zero of $\Psi(\cdot,\lambda)$ \emph{neutral} if
$\Psi_w=0$ and \emph{simple} otherwise; a simple \emph{upward crossing} has $\Psi_w>0$.
\begin{enumerate}[label=(\roman*)]
  \item Assume $\Psi, \Psi_w, \Psi_{ww}$ are jointly continuous near every zero in the allowed domain and near
  every regular limit of the graphs followed below. Suppose $\Psi_\lambda$ is jointly continuous in $(w,\lambda)$
  on each of finitely many closed parameter stages partitioning $[0,L]$, with one-sided values at stage joins.
  At every neutral zero in the allowed domain, require $\Psi_\lambda>0$ and $\Psi_{ww}<0$ (or reverse both signs
  throughout), imposed on both sides of any stage join.

  Select finitely many initial zeros at $\lambda=0$. From each initial simple zero,
  and on each side of each split initial neutral zero, follow the continuous graph $w=w(\lambda)$ of simple zeros
  in the allowed domain over its maximal forward interval $[0,b)$ (or $(0,b)$ for split branches), with $b\le L$.
  Assume that for each such graph and every sequence $\lambda_n\uparrow b$,
  a subsequence of $(w(\lambda_n),\lambda_n)$ has a regular limit in the allowed domain.

  Then each initial neutral zero splits into two simple zeros as $\lambda$ increases from $0$; all simple
  branches persist across $[0,L]$ with unchanged crossing signs; and distinct branches cannot merge.
  If the neutral-zero test is omitted only at the terminal value $\lambda=L$, these conclusions hold on $[0,L)$,
  and at $\lambda=L$ there exist regular subsequential limits, with $\Psi_w=0$ at any coincident limit of two
  distinct branches.

  \item Suppose a fixed compact launch interval $[w_-,w_+]$ is regular for all $\lambda\in[0,L]$,
  $\Psi$ is jointly continuous on $[w_-,w_+]\times[0,L]$, twice differentiable in $w$ near each interior zero,
  strictly negative at both launch endpoints $w_\pm$ for all $\lambda\in[0,L]$,
  and satisfies $\Psi_{ww}>0$ at every interior neutral zero. If $\max_{w\in[w_-,w_+]} \Psi(w,0) > 0$,
  then $\max_{w\in[w_-,w_+]} \Psi(w,\lambda) > 0$ for all $\lambda\in[0,L]$.
  If the neutral-zero test is omitted only at $\lambda=L$, then $\max_{w\in[w_-,w_+]} \Psi(w,L) \ge 0$.

  \item Allow an auxiliary real parameter $a$, and suppose two distinct simple upward crossings occur at
  $\lambda=0$ for a common $a$. Assume $\Psi, \Psi_w, \Psi_{ww}$ are jointly continuous in $(w,\lambda,a)$ near
  these crossings, near all pairs considered below, and near their regular limits.
  Assume that for any sequence of such pairs with convergent $\lambda$,
  a subsequence has convergent $a$ and regular limits for both launches; assume also that at any possible
  coincident limit of the two launches, $\Psi_{www}$ is jointly continuous locally and satisfies $\Psi_{www}<0$
  wherever $\Psi=\Psi_w=\Psi_{ww}=0$. Suppose further that whenever two distinct limiting zeros with $\Psi_w\ge
  0$ occur at some $\lambda<L$ (for some $a$), there exist arbitrarily small positive advances of $\lambda$
  admitting two simple upward crossings (adjusting $a$ if needed). Then at $\lambda=L$ some $a$ gives two
  distinct zeros with $\Psi_w\ge 0$. If \emph{all} sufficiently small positive advances from every such limiting
  pair at $\lambda<L$ admit a simple pair, then the closure in $[0,L]$ of the set of parameters $\lambda$
  admitting a simple pair is the entire interval $[0,L]$.
\end{enumerate}
\end{lemma}

\begin{proof}
In~(i), negate $\Psi$ if the reversed sign pair holds, so $\Psi_\lambda>0$ and $\Psi_{ww}<0$ at every neutral
zero. Near any neutral zero $(w_0,\lambda_0)$ in the allowed domain, choose a small closed interval
$[w_0-\delta,w_0+\delta]$ on which $\Psi(\cdot,\lambda_0)<0$ at both endpoints,
and a neighborhood on which $\Psi_{ww}<0$ and $\Psi_\lambda>0$ (using the applicable one-sided
$\lambda$-derivative on each side of a stage join). At $\lambda=\lambda_0$,
the strict maximum of $\Psi(\cdot,\lambda_0)$ on $[w_0-\delta,w_0+\delta]$ is $0$ (attained at $w_0$).
For $\lambda$ slightly below $\lambda_0$, $\Psi<0$ throughout $[w_0-\delta,w_0+\delta]$ (since $\Psi_\lambda>0$),
so no branch from smaller parameters can approach $(w_0,\lambda_0)$. For $\lambda$ slightly above $\lambda_0$,
$\Psi(w_0,\lambda)>0$ while $\Psi(w_0\pm\delta,\lambda)<0$, and strict concavity ($\Psi_{ww}<0$) forces precisely
two simple zeros, one on each side of $w_0$, forming two continuous branches by the implicit function theorem.

By the implicit function theorem, every simple zero yields a unique local continuous graph $w(\lambda)$ (joining
the left and right graphs continuously across a stage join). Let $[0,b)$ (or $(0,b)$) be the maximal forward
interval of a simple branch, and let $(w_*,\lambda_*)$ with $\lambda_*=b$ be a regular subsequential limit as
$\lambda_n\uparrow b$. By continuity, $\Psi(w_*,b)=0$. If the neutral-zero test applies at $b$,
then $(w_*,b)$ cannot be neutral by the local analysis above, so it is a simple zero.
By local uniqueness in the implicit function theorem, the unique local branch of simple zeros through $(w_*,b)$
coincides with $w(\lambda)$ for $\lambda$ near $b$, extending the branch strictly past $b$ if $b<L$
(contradicting maximality) and reaching $b=L$ with the same crossing sign.
Local uniqueness likewise prevents two distinct branches from merging at any simple zero.
If the neutral test is omitted only at $L$, the same argument carries all branches to $[0,L)$; taking successive
subsequences for the finitely many branches produces regular limits at $L$,
and if two distinct branches converge to the same limit $w_*$ at $L$,
Rolle's theorem yields a point between them with $\Psi_w=0$ for each $\lambda_n$,
giving $\Psi_w(w_*,L)=0$ by joint continuity.

In~(ii), $m(\lambda)=\max_{w\in[w_-,w_+]} \Psi(w,\lambda)$ is continuous on $[0,L]$ by uniform continuity of
$\Psi$ on the compact rectangle. If $m$ ever reached $0$ at a parameter $\lambda_0$ where the neutral test
applies, any maximizer $w_0$ would lie in the open interval $(w_-,w_+)$ (since $\Psi(w_\pm,\lambda_0)<0$) and
therefore satisfy $\Psi=0$, $\Psi_w=0$, and $\Psi_{ww}\le 0$, contradicting $\Psi_{ww}>0$ at interior neutral
zeros. Thus $m(\lambda)>0$ throughout $[0,L]$, or on $[0,L)$ with $m(L)\ge 0$ by continuity if the test is
omitted at $L$.

In~(iii), let $S\subset[0,L]$ be the set of parameters $\lambda$ admitting a pair of distinct simple upward
crossings for some $a$, and let $E=\overline{S}\subset[0,L]$. At any $\lambda_*\in E$,
choose a sequence in $S$ converging to $\lambda_*$; the compactness hypothesis yields a subsequence with
convergent $a_n\to a_*$ and regular limits $w_{1,n}\to w_1^*$, $w_{2,n}\to w_2^*$ satisfying $\Psi=0$ and
$\Psi_w\ge 0$ at $(w_j^*,\lambda_*,a_*)$. Suppose for contradiction that $w_1^*=w_2^*=w_*$.
By relative openness at this regular limit the whole interval $[w_{1,n},w_{2,n}]$ is allowed for all sufficiently
large $n$. Between the two simple upward crossings $w_{1,n}<w_{2,n}$,
continuity forces an intermediate zero of $\Psi(\cdot,\lambda_n,a_n)$,
so $\Psi(\cdot,\lambda_n,a_n)$ has at least three zeros in $[w_{1,n},w_{2,n}]$.
Two applications of Rolle's theorem and joint continuity give $\Psi=\Psi_w=\Psi_{ww}=0$ at $(w_*,\lambda_*,a_*)$.
By hypothesis, $\Psi_{www}<0$ throughout a neighborhood of $(w_*,\lambda_*,a_*)$,
so for all sufficiently large $n$ the derivative $\Psi_w(\cdot,\lambda_n,a_n)$ is strictly concave on
$[w_{1,n},w_{2,n}]$. Since $\Psi_w(w_{1,n},\lambda_n,a_n)>0$ and $\Psi_w(w_{2,n},\lambda_n,a_n)>0$,
strict concavity forces $\Psi_w>0$ throughout $[w_{1,n},w_{2,n}]$, contradicting
$\Psi(w_{1,n},\lambda_n,a_n)=\Psi(w_{2,n},\lambda_n,a_n)=0$. Therefore $w_1^*\ne w_2^*$.

Since $E$ is nonempty ($0\in S$) and compact, $\lambda_{\max}=\max E$ exists. If $\lambda_{\max}<L$,
the distinct limiting zeros at $\lambda_{\max}$ admit an arbitrarily small positive advance into $S$,
contradicting maximality; hence $\lambda_{\max}=L$, yielding two distinct zeros with $\Psi_w\ge 0$ at
$\lambda=L$. Finally, if all sufficiently small positive advances from every such limiting pair at $\lambda<L$
lie in $S$, let $c=\max\{r\in[0,L] : [0,r]\subset E\}$; if $c<L$, then $c\in E$ yields a limiting pair from which
$[c,c+\delta]\subset E$ for some $\delta>0$, contradicting maximality of $c$. Hence $c=L$ and $E=[0,L]$.
\end{proof}

Bounds on parameters alone do not guarantee regular limits in Lemma~\ref{flight:continue}; each application
establishes the required a priori orbit bounds in its own coordinates.

For small energy we use the classical idea of computing a Li\'enard focal value from the first
unequal terms on the two sides of the equilibrium~\cite{Cherkas,Ye}.
Here the forces have a common limit $W_0>0$. We derive the return order and sign on a punctured
interval $(0,E_0)$ for both compositions in Convention~\ref{conv:return}.

\begin{lemma}[From a force difference to a return order]\label{ext:gaporder}
Suppose $W_i$ and $W_e$ are analytic functions of $\sqrt{x}$ near $x=0$ with a common positive value
$W_i(0)=W_e(0)=W_0>0$. Write $M_i$ and $M_e$ for the terminal energies of the corresponding ordinary unit-damping
flights. Then both compositions $M_e^{-1}\circ M_i$ and $M_i^{-1}\circ M_e$ exist for every sufficiently small
launch energy $E>0$. If, for an integer $m\ge 1$,
\[
  W_e(x) - W_i(x) = c_1\,x^{m/2}\bigl(1 + O(\sqrt{x})\bigr),\qquad c_1\ne 0,
\]
then in the amplitude coordinate $r=\sqrt{2E}>0$, the displacement $\sqrt{2(M_e^{-1}\circ M_i)(E)} - r$ is
asymptotic as $r\downarrow 0$ to a nonzero constant multiple of $r^{m+2}$ of sign $-\sgn(c_1)$.
The displacement of $M_i^{-1}\circ M_e$ has the opposite leading coefficient.
\end{lemma}

\begin{proof}
Interpolate linearly between the two forces by setting $W_\theta = (1-\theta)W_i + \theta W_e$ for
$\theta\in[0,1]$. Uniformly in $\theta\in[0,1]$, dissipation gives $\tfrac12 x_s^2 + \int_0^x W_\theta(u)\,\dd u
\le E$ along every flight launched with small energy $E>0$. Choose a fixed neighborhood $[0,\delta]$ on which
$W_\theta(x) > W_0/2$ for all $\theta\in[0,1]$. For all sufficiently small $E>0$,
the flight remains inside $[0,\delta]$ with $x=O(E)$, $|x_s|\le\sqrt{2E}$,
and $x_{ss} = -W_\theta(x)-x_s < -W_0/4$; hence it makes a unique ordinary turn at some height $h=O(E)$ and
returns transversely to $x=0$. Throughout the flight, $W_\theta(x) = W_0 + O(\sqrt{E})$ uniformly in $\theta$.

Integrating the kinetic-energy equations $\dd(\tfrac12 p^2)/\dd x = -p-W_\theta$ and $\dd(\tfrac12 n^2)/\dd x =
n-W_\theta$ backward from $x=h$ shows that both kinetic energies at height $x\in[0,h]$ satisfy
\[
  \tfrac12 p(x)^2 = (h-x)\bigl(W_0+O(\sqrt{E})\bigr),\qquad
  \tfrac12 n(x)^2 = (h-x)\bigl(W_0+O(\sqrt{E})\bigr),
\]
including at $x=0$, where $\tfrac12 p(0)^2 = E$. Consequently,
\[
  h = \frac{E}{W_0}\bigl(1+O(\sqrt{E})\bigr),\qquad
  M_\theta(E) = \tfrac12 n(0)^2 = E\bigl(1+O(\sqrt{E})\bigr).
\]
Integrating $p^{-1}+n^{-1}$ from $x$ to $h$ gives the remaining duration between the two passages at height $x$:
\[
  \tau_-(x) - \tau_+(x) = \sqrt{\frac{8(h-x)}{W_0}}\bigl(1+O(\sqrt{E})\bigr),
\]
uniformly for $x\in[0,h)$ and $\theta\in[0,1]$. In particular, the total duration $t_\theta(E) = \tau_-(0) =
O(\sqrt{E})$ tends to zero uniformly as $E\downarrow 0$.

Because $E=0$ is a boundary endpoint, local inversion at an interior match (Convention~\ref{conv:return}) does
not apply directly. Instead, on a common punctured interval $J=(0,E_0)$,
for $a\in\{i,e\}$ we have $M_a(E)\sim E$ as $E\downarrow 0$ and $M_a'(E) = e^{-t_a(E)}\to 1$ by
Lemmas~\ref{flight:energy} and~\ref{flight:regular}. Hence both $M_i$ and $M_e$ are strictly increasing on $J$
with $\lim_{E\downarrow 0} M_a(E)=0$, so their images $M_i(J)$ and $M_e(J)$ both contain an open interval
$(0,\eta)$ for some $\eta>0$. For every sufficiently small $E>0$, both $M_i(E)$ and $M_e(E)$ lie in $(0,\eta)$,
so $P_{ie}=M_e^{-1}\circ M_i$ and $P_{ie}^{-1}=M_i^{-1}\circ M_e$ are both well defined and satisfy
$P_{ie}^{\pm1}(E)\sim E$ as $E\downarrow 0$.

Now apply the force-variation identity~\eqref{cub:density} of Lemma~\ref{cub:variation} to the linear
interpolation $W_\theta$ (with variation $f=W_e-W_i$). Because $t_\theta = O(\sqrt{E})$, the weight satisfies
\[
  e^{-t_\theta}\bigl(e^{\tau_-(x)}-e^{\tau_+(x)}\bigr)
  = \bigl(\tau_-(x)-\tau_+(x)\bigr)\bigl(1+O(\sqrt{E})\bigr)
  = \sqrt{\frac{8(h-x)}{W_0}}\bigl(1+O(\sqrt{E})\bigr)
\]
uniformly in $x\in[0,h)$ and $\theta\in[0,1]$. Integrating $\partial_\theta M_\theta$ over $\theta\in[0,1]$ and
substituting $x = h u$ yields
\begin{align*}
  M_e(E) - M_i(E)
  &= \int_0^1 \left(e^{-t_\theta}\int_0^{h_\theta} v_\theta(x)\bigl(W_e(x)-W_i(x)\bigr)\,\dd x\right)\dd\theta \\
  &= c_1\sqrt{\frac{8}{W_0}}\left(\frac{E}{W_0}\right)^{(m+3)/2}
     \left[\int_0^1 u^{m/2}\sqrt{1-u}\,\dd u + O(\sqrt{E})\right].
\end{align*}
Because $M_e(P_{ie}(E)) = M_i(E)$ and the entire closed segment between $E$ and $P_{ie}(E)$ lies in $J$ and
shrinks to $0$ as $E\downarrow 0$, the mean value theorem applied to $M_e$ (whose derivative satisfies $M_e'\to
1$) gives
\[
  P_{ie}(E) - E = \frac{M_i(E)-M_e(E)}{M_e'(\xi_E)} \sim M_i(E) - M_e(E).
\]
Rationalizing the square-root difference in the coordinate $r=\sqrt{2E}$ yields
\[
  \sqrt{2P_{ie}(E)} - r = \frac{2\bigl(P_{ie}(E)-E\bigr)}{\sqrt{2P_{ie}(E)}+r}
  \sim \frac{M_i(E)-M_e(E)}{r},
\]
which is asymptotic to a nonzero constant multiple of $r^{m+2}$ with sign $-\sgn(c_1)$ (since $E^{(m+3)/2}/r =
2^{-(m+3)/2}r^{m+2}$ and $\int_0^1 u^{m/2}\sqrt{1-u}\,\dd u > 0$). Interchanging the roles of $i$ and $e$ negates
$c_1$ and therefore negates the leading coefficient for $M_i^{-1}\circ M_e$.
\end{proof}


\section{Cubic comparison surfaces and third-order contact}\label{sec:cubic}

Subsection~\ref{sec:roadmap} explains why the slope $1/4$ enters the variational equation and
why $2/9$ is the reference slope for the cubic in velocity.

When two unit-damped excursions match through the second derivative of their energy-return maps,
the third derivative of their energy difference is governed at the contact by $\mathcal D_{12}''' = e^{-t}Q^2(G_2
- G_1)$. Ordering $G_1$ and $G_2$ at the section is a central difficulty in bounding the Hilbert number $H(2)$.
Even when $T_1$ and $T_2$ agree at the section, the speed asymmetries $z_1$ and $z_2$ can cross in open partial
duration, so monotone comparison in $z$ alone does not control $G$. A one-parameter family of affine comparison
forces matches $T$ when one of the two forces is affine (Subsection~\ref{subsec:cub_affine}),
yet a single parameter cannot track both $z$ and $T$ for two curved forces.

To track both coordinates at once, we introduce a two-parameter family of comparison forces whose shifted slope
obeys the $(-2/3)$-power law $|c - W'|^{-2/3} = l\omega + j$ anchored at the reference slope $c = 2/9$.
Its two turn parameters $(W'(h), W(h)W''(h))$ recover the turn data $(z,T)$ through sixth order in partial
duration. For a regular model excursion with positive force, the coefficients of a polynomial in velocity vary
with height so that the polynomial decays exponentially along trajectories.
Its value at the section is a polynomial $f(v)$ of degree at most three.
The return speed $n$ and launch speed $p$ then satisfy $\int_{-n}^p v\,\dd v/f(v)=0$.

These models generate two smooth comparison surfaces $G=\Gamma(t,z,T)$,
the \emph{ordinary} surface for $W' < 2/9$ and the \emph{reflected} surface for $W' > 2/9$,
each strictly increasing in $z$ on its interior at fixed $(t,T)$ (Subsection~\ref{cub:models}).
Comparing two given excursions against the matching surface yields strict third-order contact signs from the
curvature test $(|c - W'|^{-2/3})'' \lessgtr 0$ (Subsection~\ref{cub:local}).
Subsection~\ref{cub:count} then converts this local sign into a bound of at most three matches on a restoring
branch by continuing pairs of upward crossings along a two-parameter deformation toward an affine force,
echoing the continuation methods of rotated vector fields~\cite{Duff,Perko}.

The continuation bound enters Sections~\ref{sec:one} and~\ref{sec:indef_sinks}.
Section~\ref{sec:posdef_middle} uses the reflected sign test, and Section~\ref{sec:oblique} uses both tests.
The symbols $Q,T,G$ retain their flight meanings from Section~\ref{sec:excursions}.
Here $\gamma$ is a comparison slope specified in each result. Auxiliary uses of $P$ and $H$ are local to the
bracket, velocity polynomial, and comparison arguments where they are defined.

\medskip
\noindent\textbf{Standing setup for Section~\ref{sec:cubic}.}\enspace
Except for the signed continuation across a second damping zero in Subsection~\ref{cub:count},
we work with the unit-damping mechanical equation $\omega_{\tau\tau} + \omega_\tau + W(\omega) = 0$ on excursions
to a regular turn at $h > 0$ with $W(h) > 0$ and nonzero section velocities $p > 0$ and $-n < 0$.
The section $\omega = 0$ may carry an inverse-square-root pole of order $1/\sqrt{\omega}$,
in which case we require $\sqrt{\omega}\,W(\omega)$ to extend analytically in $\sqrt{\omega}$ through $0$; at
positive heights the force is real analytic unless a piecewise analytic join is explicitly permitted.
Following Convention~\ref{conv:return} and Lemma~\ref{flight:regular},
the energy-return map $M_j(y) = n_j^2/2$ ($y = p^2/2$) and its first three launch derivatives at a pole section
are the limits from positive sections whenever the turn is smooth; at a join we specify separately which
derivatives exist.

Recall from Lemma~\ref{flight:response} the moving-section variables measured in partial duration $t$ from turn
to section:
\[
  V = p + n,\qquad z = \frac{p-n}{V},\qquad E = e^{t/2},\qquad M = e^{-t/2},
\]
and the normalized return variations (with $y = p^2/2$ differentiated at fixed section height):
\[
  Q = \frac{M}{p^2-n^2},\qquad T = \frac{t_y}{Q},\qquad G = \frac{t_{yy} + t_y^2/2}{Q^2}.
\]
Here $M=e^{-t/2}$ is a scalar, distinct from the energy-return maps $M_j(y)$.
A dot henceforth denotes differentiation with respect to $t$ from turn to section.
We call agreement of two energy-return maps $M_1, M_2$ through their second launch derivative a \emph{third-order
contact} (this includes every higher-order contact). At a third-order contact, $t, z, T, Q$ all agree,
and $M_j' = e^{-t_j}$ by Lemma~\ref{flight:energy}; differentiating twice more yields
\begin{equation}\label{cub:sign}
  \mathcal D_{12}''' = (M_1 - M_2)''' = e^{-t} Q^2 (G_2 - G_1).
\end{equation}
By Convention~\ref{conv:return}, at any regular third-order contact the displacement $M_2^{-1}\circ M_1 - \id$
has third derivative $(M_1 - M_2)'''/M_2'$ of the same sign as $G_2 - G_1$,
while reversing the order of subtraction negates the sign. Along smooth regular pieces,
Lemma~\ref{flight:response} gives the moving-section evolution equations
\begin{equation}\label{cub:response}
  \dot z = \frac{1-z^2}{2} - \frac{2zW}{V},\qquad
  \dot T = \frac{T}{2z} - B(t,z),\qquad
  \dot G = \frac{G}{z} + C(t,z),
\end{equation}
with $B,C$ from Lemma~\ref{flight:response}. Set $c = 2/9$ and define the three reference curves
\[
  z_c = \tanh(t/6),\qquad
  T_c = \frac{24 z_c^2 E}{(1+z_c)^3},\qquad
  z_0 = \tanh(t/4).
\]
The pair $(z_c,T_c)$ is the affine response at slope $c=2/9$.
We reserve $(z_{1/4},T_{1/4})$ for the critical slope in Lemma~\ref{flight:affine}.
Here $z_0$ denotes the asymmetry at which the affine first variation vanishes.
Cooperative comparison~\cite{Smith} is applied in the
coordinates $(z,-b)$ for increasing $t$ and $(z,b)$ for decreasing $t$ and with the turn initialization
established in Lemma~\ref{flight:response}; at any regular equality $z_1 = z_2 = z$,
\[
  \dot z_2 - \dot z_1 = -2z(1-z^2)(b_2 - b_1),
\]
so a crossing imparts a weak order to both cooperative variables even when the derivative vanishes at the crossing.

At any regular analytic turn with $\lambda = W'(h)$ and $\eta = W(h)W''(h)$,
direct substitution into~\eqref{cub:response} together with $\dot V = W$ and $\dot\omega = -V(1-z^2)/4$ yields
the turn expansions
\begin{equation}\label{cub:series}
\begin{aligned}
  z &= \frac{t}{6} + \frac{2\lambda-1}{360}\,t^3
       + \frac{6\lambda^2-8\lambda+2-9\eta}{30240}\,t^5 + O(t^7),\\
  T &= \frac{2}{3}\,t^2 + \frac{19-48\lambda}{540}\,t^4
       + \frac{1440\lambda^2-1248\lambda+277+864\eta}{544320}\,t^6 + O(t^8),\\
  G &= -\frac{4}{9}\,t^3 - \frac{2(12\lambda-1)}{135}\,t^5 + O(t^7).
\end{aligned}
\end{equation}
After dividing heights, speeds and forces by the original turn force $W(h)$,
one has $\omega - h = -t^2/8 + (\lambda/24 + 1/36)t^4/16 + O(t^6)$. Parametrization by $\sqrt{h-\omega}$ gives
convergent analytic expansions in which $V, z, G$ are odd in $t$ and $\omega, T$ are even; in particular,
the homogeneous terms of degree $3$ in $T$ and degree $6$ in $G$ vanish identically,
and in any regular analytic family these expansions hold locally uniformly with analytic parameter dependence.

\certref{cert_04_cubic.py}{check_moving_section_and_series}{The kinetic equations with $p>n>0$,
the energy derivative $M_j'=e^{-t}$, and formal turn data with $W(h)>0$ and unrestricted slope and higher derivatives.}{The moving-section
formulas~\eqref{cub:response}, the rational expressions for $B,C$, and the displayed coefficients and parity
through the indicated orders in~\eqref{cub:series}. Analyticity and convergence follow from the turn parametrization.}

\subsection{Affine and pole boundaries}\label{subsec:cub_affine}

An affine force profile of constant slope $\lambda$ has responses $z_\lambda, T_\lambda,
G_\lambda$ that depend only on $(t,\lambda)$ and are independent of the intercept.
Using $z = z_\lambda(t)$ in place of $\lambda$, we write $T_a(t,z)$ and $G_a(t,z)$ for the same responses,
and for $T>0$ we write $z_a(t,T)$ for the unique inverse in $z$. By Lemma~\ref{flight:affine},
$z_\lambda$ increases strictly and $T_\lambda$ decreases strictly in $\lambda$,
with $T_a(t,z) > 0$ precisely on $0 < z < z_0(t)$.

For fixed $t > 0$, let $[B]$ and $[C]$ denote the divided differences of $B(t,\cdot)$ and $C(t,\cdot)$ at
$(v,z)$, interpreted as partial derivatives in the second argument when $v = z$. Define the \emph{comparison bracket}
\begin{equation}\label{cub:bracket}
  \mathcal{B}(v,z,T,G,P) = [C] - \frac{G}{zv} + P\left([B] + \frac{T}{2zv}\right).
\end{equation}
When an auxiliary slope or boundary datum is varied continuously so as to match $T$ along a tested excursion,
$\mathcal{B}$ is the exact coefficient multiplying the speed-asymmetry difference $v - z$ in the differential
equation for the difference in $G$ on the affine branch. On the pole branch the same term gives an upper bound,
by~\eqref{cub:edge}. The next two lemmas certify strict positivity of $\mathcal{B}$ along the affine boundary and
along the positive-pole boundary, respectively.

\begin{lemma}[Affine boundary]\label{cub:affinebracket}
Set $z = z_\lambda$, $T = T_\lambda > 0$, $G = G_\lambda$, and $P = (\partial_\lambda
G_\lambda)/(\partial_\lambda T_\lambda)$ at fixed $t > 0$. Then $\mathcal{B}(v,z,T,G,P) > 0$ for every $0 < v < 1$.
\end{lemma}

\begin{proof}
Set $J = B(t,z) + 2(E-M)$ and $A = B_z(t,z) + T/(2z^2) > 0$ (strictly positive by Lemma~\ref{flight:affine}).

\proofstep{1}{Exact affine formulas and lower bounds on $T$ and $P$}
At a fixed section, Lemma~\ref{flight:energy} gives $(\log Q)_y = -Q[T/2 + 2(E-M)]$.
For an affine force of fixed slope $\lambda$, the response $T$ depends on the launch energy $y$ solely through
the duration $t$, so $T_y = t_y \dot T$. Combining this relation with~\eqref{cub:response} and differentiating in
$z$ at fixed $t$ yields
\begin{equation}\label{cub:affformula}
  G = T\left(\frac{T}{2z} - J\right),\qquad
  P = \frac{T}{z} - J + \frac{TA}{-T_{a,z}}.
\end{equation}
Introduce the auxiliary quantities
\[
  f = \frac{E(1-z)}{1+z} > 1,\qquad
  \Xi = \frac{E(1-z) - M(1+z)}{2},\qquad
  b_1 = 1 - \frac{(1+z)(1-1/f)}{2}.
\]
Because $0 < z < z_0 = \tanh(t/4)$, we have $f > 1$, $\Xi = zf + (1-z)(f-1/f)/2 > zf$, and $1/f < b_1 < 1$. Define
\[
  T_0 = \frac{8z(\Xi-z)}{1-z^2},\qquad
  T_1 = \frac{8z(\Xi-zb_1)}{1-z^2},\qquad
  H = \frac{J}{2} + v[B],\qquad
  K = zv\bigl([C] - J[B]\bigr).
\]
By Lemma~\ref{flight:affine}, the coefficient $[B] + T/(2zv)$ of $P$ in~\eqref{cub:bracket} is strictly positive,
so $\mathcal{B}$ increases strictly in $P$. Moreover $H > 0$, because $J/2 > E-M$ and $B_z \ge -E/2 + 2M >
-(E-M)/2$. We first establish the two bounds
\[
  T \ge T_0,\qquad P > \frac{\max(T,T_1)}{z} - J.
\]
Put $x = t/2$, $\xi = t\sqrt{\lambda - 1/4}$, $b = -\cos\xi$, and $d = x\sin(\xi)/\xi$,
using hyperbolic continuation for $\lambda < 1/4$ and removable limits at $\lambda = 1/4$.
By~\eqref{flight:affineformula}, $d = \Xi - zb$ and $T = 8zd/(1-z^2)$; since $b \le 1$,
it follows immediately that $T \ge T_0$. Since $TA/(-T_{a,z}) > 0$ in~\eqref{cub:affformula},
we already have $P > T/z - J$, so only the range $T < T_1$ requires an improved bound.
In that range $b>b_1>1/f$, hence $b\Xi>z$ and $\pi/2<\xi<\pi$. At fixed $x$,
\[
  R = \frac{\partial_\xi \cos\xi}{\partial_\xi d}
    = \frac{1-b^2}{d(\sin(\xi)/\xi + b)} < \frac{1-b^2}{db},
  \qquad
  1 - zR > \frac{b\Xi - z}{bd} > 0.
\]
From $-d_z = (\cosh x + b)/(1 - zR)$, differentiating $T_a = 8zd/(1-z^2)$ yields
\[
  0 < -T_{a,z} < \frac{8d\,W_0}{(1-z^2)^2(b\Xi - z)},\qquad
  W_0 = zb(1-z^2)(\cosh x + b) - (1+z^2)(b\Xi - z).
\]
In particular $W_0 > 0$. The polynomial inequality $N > 0$ verified in Step~2 gives
\[
  \frac{TA}{-T_{a,z}} > \frac{z(1-z^2)(b\Xi - z)A}{W_0}
  \ge \frac{8z(b - b_1)}{1-z^2} = \frac{T_1 - T}{z},
\]
establishing $P > T_1/z - J$ as claimed.

\proofstep{2}{Reduction to two positive-orthant polynomials}
Introduce the speed ratios $u = (1+z)/(1-z) > 1$ and $w = (1+v)/(1-v) > 1$, so that $E = fu$ and $M = 1/(fu)$.
When $T \ge T_1$, substituting $P > T/z - J$ into~\eqref{cub:bracket} and~\eqref{cub:affformula} gives
$zv\mathcal{B} > K + TH \ge K + T_1 H$. When $T_0 \le T < T_1$, substituting $P > T_1/z - J$ gives $zv\mathcal{B}
> K + T_1 H + (T_1 - T)(T/z - J)/2$. In the latter case, direct algebra gives
\[
  T_1 - T_0 = \frac{2(f-1)(u-1)^2}{f(u+1)},\qquad
  \frac{T_0}{z} - J = \frac{u+1}{u}\Bigl[f - f^{-1} - (u-1)(2 + f^{-1})\Bigr]
  > -\frac{3(u^2-1)}{u}.
\]
Hence in both regimes $zv\mathcal{B}$ strictly exceeds the first expression $L$ below. Define
\[
\begin{aligned}
  L &= K + T_1 H - \frac{3(f-1)(u-1)^3}{fu},\\
  N &= (1-z^2)^2 A(b\Xi - z) - 8(b - b_1)W_0.
\end{aligned}
\]
With $E = fu$ and $M = 1/(fu)$ held fixed during differentiation in $z$ (so that $B(t,z) = (u-1)(E/u^2 + u/E)$
and $C(t,z) = 3(u-1)^2(u+1)(E^2/u^4 + u/E^2)$), parametrize $b \in (b_1,
1)$ in $N$ by $b = (b_1 + j)/(1+j)$ with $j > 0$ and set $T = 8z(\Xi - zb)/(1-z^2)$.
After exact rational cancellation, multiplying $L$ and $N$ by the strictly positive denominators displayed below
produces polynomials in the strictly positive shifted variables whose nonzero coefficients are all positive integers:
\[
\begin{array}{lll}
  \text{Cleared polynomial} & \text{Positive variables} & \text{Terms}\\
  2 f^2 u^2 w^4\, L & u-1,\; w-1,\; f-1 & 102\\
  f^3 (u-1)(u+1)^6 (1+j)^3\, N & u-1,\; j,\; f-1 & 133
\end{array}
\]
The factor $w-u$ cancels from both divided differences $[B],[C]$. Thus the same
polynomial for $L$ applies for $v<z$ and $v>z$, and its continuous limit at $v=z$
gives the expression with $B_z,C_z$ in place of the divided differences.
The positivity of the coefficients, checked below, proves $L,N>0$.

\certref{cert_04_cubic.py}{check_affine_boundary}{$u,w,f>1$ for $L$ and $u,f>1$, $j>0$ for $N$.
The variables range independently, so the test does not require an affine response.
The program calls $\Xi$ \texttt{D}.}{Two expansions agree coefficient by coefficient on all $102$
and $133$ terms, respectively. All coefficients are positive. A separate Bernstein calculation
on the open cube also gives $L,N>0$. The proof above reduces the bracket to these sign tests.}
\end{proof}

\begin{lemma}[Pole boundary]\label{cub:polebracket}
Suppose $0 < v \le z < z_c(t)$, $T > T_c(t)$, $G \le T[T/(2z) - J]$, and $P \ge \max(0, 2G/T + zE)$,
where $J = B(t,z) + 2(E-M)$. Then $\mathcal{B}(v,z,T,G,P) > 0$.
\end{lemma}

\begin{proof}
Since $T$ exceeds $T_c$, the affine first variation at slope $c = 2/9$,
which in turn exceeds the critical affine variation $T_{1/4}$ at slope $1/4$ by Lemma~\ref{flight:affine},
the reference inequality of Lemma~\ref{flight:affine} ensures that the coefficient $[B] + T/(2zv)$ of $P$
in~\eqref{cub:bracket} is strictly positive. It therefore suffices to evaluate $\mathcal{B}$ at $P_0 = \max(0,
2G/T + zE)$.

The derivatives with respect to $z$ of the positive-exponential parts of $B(t,z)$ and $C(t,z)$,
divided respectively by $E$ and $E^2$, are
\[
  \frac{2(1-3z)}{(1+z)^3},\qquad \frac{24z(z^2-5z+2)}{(1+z)^5}.
\]
Both rational functions are nonnegative on $(0, 1/3]$ and attain their minima on $(0,1]$ at $z = 1$,
where they equal $-1/2$ and $-3/2$ respectively; the negative-exponential terms of $B$ and $C$ are strictly
increasing in $z$. Hence $[B] > 0$ and $[C] > 0$ whenever $z \le 1/3$,
which makes the case $z \le 1/3$ immediate because $P_0 T - 2G \ge zET > 0$.

Now suppose $1/3 < z < z_c$. On $(1/3, 1)$ we have $8z_c > (1+z_c)^3$ and $(1+z)^3/(1-z)^2 > 16/3$.
The first inequality gives $T > T_c = 24z_c^2 E/(1+z_c)^3 > 3z_c E > 3zE$.
Since $z < z_c = \tanh(t/6)$ implies $E^2 = e^t > (1+z)^3/(1-z)^3$, the second inequality yields $(1-z)E^2 >
(1+z)^3/(1-z)^2 > 16/3$, which in turn implies $2J > (3+z)E$. Combining this with $G \le T[T/(2z) - J]$ gives
\[
  \frac{2G}{T} + zE \le \frac{T}{z} - 2J + zE < \frac{T}{z} - 3E,
\]
and since $T/z - 3E > 0$ we obtain $P_0 < T/z - 3E$. Using the lower bounds $[B] > -E/2$ and $[C] > -3E^2/2$
together with $v \le z$ and $P_0 T - 2G \ge zET$, multiplying~\eqref{cub:bracket} by $2zv$ yields
\[
  2zv\,\mathcal{B}(v,z,T,G,P_0) > zET - z^2(3E^2 + P_0 E) > zET - z^2(3E^2 + (T/z - 3E)E) = 0.
\]

\certref{cert_04_cubic.py}{check_pole_boundary}{The rational coefficients of $E$ in $B$ and of $E^2$ in $C$,
on the whole interval $0<z<1$, independently of the remaining response data.}{The program checks their derivatives, the lower bounds $-1/2,-3/2$, positivity below $1/3$,
and the two rational inequalities above $1/3$.}
\end{proof}

We now combine Lemma~\ref{cub:affinebracket} with cooperative comparison to determine the third-order contact
sign whenever one of the two excursions has an affine force of slope $\gamma < 1/4$.

\begin{proposition}[Both orientations]\label{cub:affine}\label{cub:affinemirror}
Let $\mathcal D = \mathcal D_{\mathrm{aff},W} = M_{\mathrm{aff}} - M_W$ for regular excursions,
the first on an affine force of slope $\gamma < 1/4$ (throughout, the subscript $\gamma$ denotes this affine
slope, also when $\gamma = 0$). For some $\epsilon \in \{1,-1\}$, suppose $\epsilon(W' - \gamma)$ has signs
$+,-,+$ in increasing height, with the outer two signs allowed to be weak,
and that $\epsilon W'$ is strictly increasing on the last part. Allow truncation by the turn,
$C^1$ piecewise analytic joins at the two sign-change boundaries, and finitely many $C^4$ piecewise analytic
joins elsewhere.

At a third-order contact assume $\epsilon(z_W - z_\gamma) < 0$ just before the common terminal time $t_0$ (a
section pole with $\epsilon W \to -\infty$ guarantees this condition). Then $\epsilon \mathcal D''' < 0$.
\end{proposition}

\begin{proof}
For any fixed affine slope $\lambda$ with positive first variation $T_\lambda > 0$,
subtracting the two $\dot T$-equations in~\eqref{cub:response} gives
\begin{equation}\label{cub:Tdiff}
  \left(\partial_t - \frac{1}{2z_W}\right)(T_W - T_\lambda)
  = -\left([B] + \frac{T_\lambda}{2z_W z_\lambda}\right)(z_W - z_\lambda).
\end{equation}
The difference identity holds also for two variable forces by subtraction of~\eqref{cub:response}.
For the affine comparison here the bracket on the right is strictly positive by Lemma~\ref{flight:affine}.
Near the turn $t = 0$, the integrating factor $\exp(-\int \dd t/(2z_W))$ has order $t^{-3}$,
while $T_W - T_\lambda = O(t^4)$, so their product tends to $0$ as $t \downarrow 0$.

\proofstep{1}{Sign pattern of $z_W - z_\gamma$ and positivity of $T_W$}
First take $\lambda = \gamma$ and set $\phi = \epsilon(z_W - z_\gamma)$.
Because $T_W = T_\gamma$ at $t_0$ while $\phi < 0$ just before $t_0$,
equation~\eqref{cub:Tdiff} forces $\phi$ to take both signs on $(0, t_0)$.
In increasing partial time $t$ (from turn to section), height decreases,
so the signed input $\epsilon(W' - \gamma)$ has signs $+,-,+$ if all three parts are visited.
On the negative part, any downward crossing of $\phi$ establishes lower order in both cooperative variables of
Lemma~\ref{flight:response} and preserves it until the input next changes sign; on the final positive part,
an upward crossing of $\phi$ would similarly force strict upper order $\phi > 0$ through the section,
contradicting the terminal hypothesis. Consequently, $\phi$ is positive on an initial interval and nonpositive
thereafter, and the turn must lie strictly past the second boundary (i.e.,
in the upper region where $\epsilon W'$ is strictly increasing). Integrating~\eqref{cub:Tdiff} from both
endpoints yields $\epsilon(T_W - T_\gamma) < 0$ on $(0, t_0)$. Moreover, $T_W > 0$ on $(0,
t_0]$ because $T_W(t_0) = T_\gamma(t_0) > 0$ and $B > 0$ in~\eqref{cub:response}.
If $W$ has a section pole with $\epsilon W \to -\infty$, then $\epsilon \dot z_W \to +\infty$
by~\eqref{cub:response}, which automatically enforces $\phi < 0$ immediately before equality at $t_0$.

\proofstep{2}{Matching $T_W(t)$ by a varying affine slope $\lambda(t)$}
By Lemma~\ref{flight:affine}, for each $t \in (0, t_0]$ there is a unique affine slope $\lambda(t)$ with
$T_{\lambda(t)}(t) = T_W(t) > 0$, and $\epsilon(\lambda(t) - \gamma) > 0$ on $(0,
t_0)$ with $\lambda(t_0) = \gamma$. Fix a testing time $t \in (0, t_0)$ and hold the matching slope $\lambda =
\lambda(t)$ fixed on $(0, t]$. As partial time runs from the turn toward the section,
we traverse the upper boundary first. Until the lower boundary is reached,
strict increase of $\epsilon W'$ on the upper part and $\epsilon(\lambda - \gamma) > 0$ imply that $\epsilon(W' -
\lambda)$ can switch only downwards in time; Lemma~\ref{flight:switch} governs this initial interval.
On the remaining part below the lower boundary, whenever $\phi \ge 0$ we must have $\epsilon(b_W - b_\gamma) > 0$
in the cooperative variables of Lemma~\ref{flight:response}, since the opposite order would persist to the
section and contradict $\phi < 0$ near $t_0$. At any equality $z_W = z_\lambda$ on that remaining part,
$\epsilon(\lambda - \gamma) > 0$ implies $\phi = \epsilon(z_\lambda - z_\gamma) > 0$,
and affine comparison gives $\epsilon(b_\gamma - b_\lambda) > 0$; hence $\epsilon(b_W - b_\lambda) > 0$,
so $\epsilon(z_W - z_\lambda)$ crosses strictly downwards.

It follows that no positive component of $\epsilon(z_W - z_\lambda)$ can start at a positive time,
even one lasting up to the testing time $t$. Therefore, if $v = z_W(t)$ and $z = z_{\lambda(t)}(t)$ satisfied
$\epsilon(v - z) > 0$, then $\epsilon(z_W - z_\lambda)$ would be strictly positive on all of $(0, t]$,
contradicting $T_W(t) = T_\lambda(t)$ via~\eqref{cub:Tdiff}. Hence $\epsilon(v - z) \le 0$ for all $t \in (0, t_0)$.

\proofstep{3}{Differential inequality for $Y = G_W - G_{\lambda(t)}$}
Set $Y(t) = G_W(t) - G_{\lambda(t)}(t)$. Differentiating the identity $T_W(t) = T_{\lambda(t)}(t)$ and
applying~\eqref{cub:response} gives
\[
  \dot Y - \frac{Y}{v} = (v - z)\,\mathcal{B}(v, z, T_\lambda, G_\lambda, P),
\]
where $P = (\partial_\lambda G_\lambda)/(\partial_\lambda T_\lambda)$. By Lemma~\ref{cub:affinebracket},
$\mathcal{B} > 0$ throughout $(0, t_0)$. Near the turn, inverting the degree-$4$ coefficient of $T$
in~\eqref{cub:series} gives $\lambda(t) = W'(h) + O(t^2)$ and hence $Y(t) = O(t^7)$,
while the integrating factor for $\partial_t - 1/v$ has order $t^{-6}$. If $v = z$ held identically on $(0,
t_0)$, then~\eqref{cub:Tdiff} would force $\lambda' \equiv 0$, contradicting $\epsilon(\lambda(t) - \gamma) > 0$
on $(0, t_0)$ and $\lambda(t_0) = \gamma$. Integrating from $0$ to $t_0$ therefore gives $\epsilon Y(t_0) < 0$,
which yields $\epsilon \mathcal D''' < 0$ by~\eqref{cub:sign} (since $\mathcal D = M_\gamma - M_W$ has $\mathcal
D''' = e^{-t_0}Q^2(G_W - G_\gamma)$).

\proofstep{4}{Justification at piecewise analytic joins}
At any join crossed transversely with nonzero speed on both legs, take the join height itself as an intermediate
section. The adjacent analytic flows meet it transversely; composing their passage maps and adding their passage
times at the fixed join height produces all launch derivatives locally (using Lemma~\ref{flight:regular} at the
original section if it has a pole).

If the turn occurs at a $C^1$ join, consider the analytic continuation of the lower piece across the turn.
Because both $W$ and $W'$ agree at the turn, the trajectory and its linear variational equation along it are
unchanged, and $W(h) > 0$ makes the turning event $\partial_\tau\omega = 0$ transverse in elapsed time.
Hence the duration $t_W$ and its first launch derivative agree with those of the analytic continuation.
Step~1 uses only $(z, T)$ and already places the turn strictly past the upper boundary,
thereby ruling out a turn at either $C^1$ sign-change boundary before $G$ is invoked.

Finally, if the turn occurs at an allowed $C^4$ join, the flow and the transverse turn and section events are
$C^4$ in the launch energy. For slightly smaller turns the return maps agree with those of the lower analytic
extension, so their first three launch derivatives agree in the limit at every fixed section below the turn.
Hence the partial-duration responses $z, T, G$ near this turn coincide with those of the lower extension and
still obey~\eqref{cub:series}.
\end{proof}

\subsection{The ordinary and reflected cubic comparison surfaces}\label{cub:models}

We now introduce the two-parameter comparison families in which $|c - W'|^{-2/3}$ is affine in height ($c =
2/9$). This choice supplies two independent turn invariants, $W'(h)$ and $W(h)W''(h)$,
together with a polynomial $f$ of degree at most three in the signed velocity with height-dependent coefficients,
satisfying $\dd f/\dd\tau=-f$. For each family we construct the smooth surface $G = \Gamma(t, z,
T)$ on the domain of positive section forces and prove that $\Gamma_z>0$ there at fixed $(t, T)$.
The ordinary family terminates at a positive section pole; the reflected family terminates where the section
force tends to zero, beyond which the comparison is continued by an explicit boundary function of $(t,z)$.

The integrability of this force family is classical. For $l>0$ in~\eqref{cub:power},
put $x=\omega+j/l$ and $u=-\omega_\tau$ on a monotone leg. Then
\[
  u\,\frac{\dd u}{\dd x}-u=-W(\omega)=-\frac{2x}{9}+A+\frac{B}{\sqrt{x}}
\]
for constants $A,B$. This is a solvable Abel equation of the second kind (Polyanin and Zaitsev~\cite[Eqs.~1.3.1.3
and 1.3.1.26]{PolyaninZaitsev}). We use this family to match the speed asymmetry and first duration variation at
fixed duration and bound the third derivative by comparison with the resulting surface.

\begin{lemma}[Velocity polynomial and return integral]\label{cub:velocitypoly}
Consider the two families of forces defined by
\begin{equation}\label{cub:power}
  W'(\omega) = c \pm (l\omega + j)^{-3/2},\qquad c = \frac{2}{9},\qquad l \ge 0,
\end{equation}
requiring $l\omega + j > 0$ at all positive heights and allowing $l\omega + j = 0$ at the initial section $\omega
= 0$ when $l > 0$ (an integrable pole of $W$). Call the minus family \emph{ordinary} and the plus family
\emph{reflected}. For $l > 0$, the singular part of $W$ is $\mp 2(l\omega + j)^{-1/2}/l$,
so only the ordinary family admits a positive section pole; the boundary $l = 0$ consists of affine forces with
slope different from $c$. By Lemma~\ref{flight:scaling}, translating height and simultaneously scaling height,
force, and speed by a positive factor preserves $(t, z, T, G)$. Call a profile \emph{normalized} if its initial
section is at $\omega = 0$ and $p^2 - n^2 = 1$.

Every normalized regular excursion of either family with positive force through the turn (allowing a positive
section pole) admits a section polynomial of degree at most three $f(v) = a_0 + a_1 v + a_2 v^2 + a_3 v^3$
satisfying $f(p) = E$, $f(-n) = M$, $f > 0$ on $[-n, p]$, and the closure integral
\begin{equation}\label{cub:closure}
  \int_{-n}^p \frac{v\,\dd v}{f(v)} = 0,
\end{equation}
with $a_1 > 0$, $a_3 \ge 0$ at a regular section, and $a_1 = 0$, $a_3 > 0$ at a positive pole.

Conversely, fix $t > 0$ and $p > n > 0$ with $p^2 - n^2 = 1$. Every polynomial $f$ of degree at most three
satisfying $f(p) = E$, $f(-n) = M$, $f > 0$ on $[-n, p]$, \eqref{cub:closure},
and one of the two coefficient conditions above determines a regular excursion of duration $t$ with positive
force through the turn (and a positive section pole in the second case) whose force satisfies~\eqref{cub:power}
unless $W' \equiv c$. For this fixed force, \eqref{cub:closure} defines the return map locally in the launch energy.
\end{lemma}

\begin{proof}
\proofstep{1}{Differentiate closure and propagate the polynomial}
Hold the polynomial $f$ fixed when differentiating with respect to the launch energy (the normalization $p^2 -
n^2 = 1$ is evaluated only at the tested launch). Implicit differentiation of~\eqref{cub:closure} gives $M_W'(y)
= f(-n)/f(p)$. Once~\eqref{cub:closure} is identified with the mechanical return map in Steps~2--3,
Lemma~\ref{flight:energy} gives $t = \log f(p) - \log f(-n)$, matching $f(p)=E$ and $f(-n)=M$.
Setting $\mathscr V = v^{-1}\partial_v$, logarithmic differentiation at the normalized launch ($Q = M = 1/E$) yields
\begin{equation}\label{cub:end}
\begin{aligned}
  T &= \mathscr Vf(p) - \mathscr Vf(-n),\\
  G &= E\,\mathscr V^2 f(p) - M\,\mathscr V^2 f(-n)
       - \frac{\bigl(\mathscr Vf(p)\bigr)^2 - \bigl(\mathscr Vf(-n)\bigr)^2}{2}.
\end{aligned}
\end{equation}

For $a_0 > 0$, $a_1 \ne 0$, and $a_3 \ge 0$, propagate the coefficients in height $\omega$ by the ODE system
\begin{equation}\label{cub:prop}
  W = \frac{a_0}{a_1},\qquad
  a_0' = 2a_2 W,\qquad
  a_1' = a_2 + 3a_3 W,\qquad
  a_2' = 2a_3,\qquad
  a_3' = 0.
\end{equation}
Direct algebra gives the cofactor identity $v f_\omega = (v + W) f_v - f$,
which states that along every trajectory ($\dd\omega/\dd\tau = v$, $\dd v/\dd\tau = -v - W$) the polynomial
satisfies $\dd f/\dd\tau = -f$. Thus the full function $f(\omega,v)$ is an \emph{inverse integrating factor} for
the smooth mechanical field $X=(v,-v-W)$, in the sense of Giacomini, Llibre, and Viano~\cite{GLV}.
Indeed $Xf=(\diver X)f$ with $\diver X=-1$. The polynomial $f(v)$ at a fixed section is its restriction there.
Wherever $f\ne0$, the one-form
\[
    \frac{(v+W)\,\dd\omega+v\,\dd v}{f(\omega,v)}
\]
annihilates $X$ and is closed, since $\partial_\omega(v/f) = \partial_v((v + W)/f)$.
Its local primitive is a first integral. Since the signed velocity along each leg obeys $v_\omega = -(v + W)/v$,
the integral $\int_{-n(\omega)}^{p(\omega)} v\,\dd v / f(v)$ is independent of $\omega$ whenever $f$ is nonzero
between the two speeds. Writing $J = a_0/a_1^2$, differentiation of~\eqref{cub:prop} yields
\begin{equation}\label{cub:prop2}
  W' = J(a_2 - 3a_3 W),\qquad
  J' = -6a_3 J^2,\qquad
  W'' = 9a_3 J(c - W').
\end{equation}
In particular $(1/J)' = 6a_3$ is constant, so $1/J$ is affine in $\omega$,
and unless $W' \equiv c$ the third equation implies that $|c - W'|^{-2/3}$ is a positive constant multiple of
$1/J$. Conversely, given any profile in~\eqref{cub:power}, setting $J = A/(l\omega + j)$ with an arbitrary scale
$A > 0$ and
\[
  a_3 = \frac{l}{6A},\qquad
  a_2 = \frac{W'}{J} + 3a_3 W,\qquad
  a_1 = \frac{W}{J},\qquad
  a_0 = \frac{W^2}{J}
\]
satisfies~\eqref{cub:prop} at every regular height with $W \ne 0$, extends smoothly across any zero of $W$ (where
$a_0 = a_1 = 0$), and scales $f$ uniformly by $A^{-1}$ as $A$ varies. For $l>0$,
$a_1=W/J$ contains a nonzero multiple of $\sqrt{l\omega+j}$. Thus $f$ is polynomial in velocity,
but in general its coefficients are nonpolynomial in height. At a pole the field in $(\omega,v)$ is singular.
With $u=\sqrt{\omega}$ and $\dd\tau=2u\,\dd s$, the field becomes $(v,-2u(v+W(u^2)))$. Its divergence is $-2u$,
and $\dd f(u^2,v)/\dd s=-2u f(u^2,v)$. Both the field and this inverse integrating factor extend analytically to
$u=0$.

\proofstep{2}{Pass between regular trajectories and polynomials}
Suppose first that the section is regular and $W > 0$ through the turn.
Then $f(v) > 0$ on the closed interval $[-n(\omega), p(\omega)]$ at every height $\omega$: indeed,
following any intermediate nonzero velocity $v \in (-n, p)$ toward greater heights keeps its magnitude below that
of the enclosing leg by uniqueness for $v_\omega = -(v+W)/v$, so it reaches $v = 0$ at or before the turn,
where $f(0) = W^2/J > 0$; the law $\dd f/\dd\tau = -f$ transports positivity back to the initial height.
The same argument applies to both enclosing velocities, which reach rest at the turn.
As $\omega$ increases to the turn, the endpoints $-n(\omega), p(\omega)$ coalesce to $0$ while $f(0) > 0$,
so the constant integral $\int_{-n(\omega)}^{p(\omega)} v\,\dd v / f(v)$ vanishes,
giving~\eqref{cub:closure} for the tested launch and all nearby launches on the same force.
Since $\dd f/\dd\tau = -f$ gives $f(p)/f(-n) = e^t$, choosing the scale factor $A > 0$ normalizes $f(p) = E$ and
$f(-n) = M$.

Conversely, suppose $a_1 > 0$, $a_3 \ge 0$, $f > 0$ on $[-n, p]$, and~\eqref{cub:closure} holds.
First solve $J' = -6a_3 J^2$, $a_2' = 2a_3$, and the linear ODE $W' = J(a_2 - 3a_3 W)$ for $\omega \ge 0$; this
produces finite coefficients with $J > 0$ at every finite height $\omega \ge 0$.
Continue the outgoing and returning speeds $p(\omega), n(\omega)$ upward until the first height $h$ where $p$,
$n$, or $W$ vanishes. Since $p_\omega = -1 - W/p \le -1$ while $W > 0$, this stopping height $h$ is finite,
and both speeds have finite limits at $h$ by the energy equations. Every intermediate nonzero velocity at $\omega
\in (0, h)$ can be followed downward in height back to $\omega = 0$; it stays strictly between $-n$ and $p$ and
cannot hit $v = 0$ (where its kinetic energy has height derivative $-W < 0$). Hence $f > 0$ on $[-n(\omega),
p(\omega)]$ for all $\omega \in [0, h)$, and~\eqref{cub:closure} persists up to $h$. If $W(h) = 0$,
then at $\omega = h$ we would have $a_0 = a_1 = 0$ and $a_2 = W'(h)/J(h) \le 0$,
whence $f(-n(h)) = a_2 n(h)^2 - a_3 n(h)^3 \le 0$, contradicting $f(-n(\omega)) \ge M > 0$ along the returning
leg followed backward in time.

Therefore $W(h) > 0$ and $f(0) = W(h)^2/J(h) > 0$ at the stopping height $h$.
On the side of whichever speed vanishes at $h$, the integral of $|v|/f(v)$ tends to $0$; by~\eqref{cub:closure},
the integral on the opposite side also tends to $0$, and since $f$ is bounded above, both speeds vanish at $h$.
This yields a regular turn at $h$ with positive force throughout $[0, h]$,
local return map given by~\eqref{cub:closure}, and duration $\log(f(p)/f(-n)) = t$.

\proofstep{3}{Handle a positive section pole}
At a positive pole where $a_1 = 0$ and $a_0, a_3 > 0$, reparametrize~\eqref{cub:prop} using $a_1$ as independent
variable:
\[
  \frac{\dd\omega}{\dd a_1} = \frac{a_1}{a_1 a_2 + 3a_3 a_0},\qquad
  \frac{\dd a_0}{\dd a_1} = \frac{2a_2 a_0}{a_1 a_2 + 3a_3 a_0},\qquad
  \frac{\dd a_2}{\dd a_1} = 2a_3\,\frac{\dd\omega}{\dd a_1}.
\]
Because $3a_3 a_0 > 0$, this system is regular at $a_1 = 0$, height vanishes quadratically in $a_1$,
and the speed equations multiplied by $\dd\omega/\dd a_1$ are regular at every nonzero section velocity.
Taking $a_1 > 0$ selects $W > 0$ immediately above the section and reduces existence and uniqueness of the turn
to Step~2 after advancing both speeds a short distance in height; the section derivatives pass to the limit by
Lemma~\ref{flight:regular}. Conversely, any positive-pole profile in~\eqref{cub:power} has $a_0 > 0$ and $a_1 =
0$ at $\omega = 0$ from the explicit formulas in Step~1. For any nonzero intermediate velocity $v \in [-n, p]$,
the regular equations in $\sqrt{\omega}$ carry the trajectory in finite elapsed time to a positive height inside
the velocity interval there, so $\dd f/\dd\tau = -f$ transports positivity back to the pole; at $v = 0$,
$f(0) = a_0 > 0$.

\proofstep{4}{Parametrize the endpoint data}
Fix $t > 0$ and $0 < z < 1$, and set
\[
  p = \frac{1+z}{2\sqrt{z}},\qquad n = \frac{1-z}{2\sqrt{z}},\qquad
  d = \frac{p+n}{2pn},\qquad e = zd,\qquad
  U = \frac{1/v + e}{d},\qquad Y = U^2 - 1.
\]
The endpoints $v = p$ and $v = -n$ correspond to $U = 1$ and $U = -1$.
Here the polynomial parameters $b,\sigma$ are distinct from the variables of Lemma~\ref{flight:response}.
For $a_0 > 0$, introduce polynomial parameters $(a, b)$ and normalizing factor $H$ by
\begin{equation}\label{cub:poly}
\begin{aligned}
  f(v) &= a_0 (dv)^3 P(U),\qquad P(U) = U(Y + a) - bY + \sigma a,\\
  a_0 a &= H = \frac{E(1-z)^3 + M(1+z)^3}{2},\qquad
  \sigma = \tanh\!\bigl(t/2 - 3\operatorname{artanh} z\bigr).
\end{aligned}
\end{equation}
This parametrizes all such polynomials with $a_0>0$ satisfying the normalized endpoint values $f(p) = E$ and
$f(-n) = M$, and direct substitution into~\eqref{cub:end} yields
\begin{equation}\label{cub:coords}
  T = \frac{8zH}{(1-z^2)^3}\Bigl[3(\sigma + z) + \frac{2b}{a}(1-z^2)\Bigr],\qquad
  a_1 = a_0 d(3z - b),\qquad
  a_3 = a_0 d^3 P(z).
\end{equation}
At a regular section with $W \ne 0$, the sign of $c - W'$ coincides with the sign of $P(b/3)/a_1$ via the identity
\[
  c - W' = \frac{3W^2}{a_1}\left(a_3 - \frac{a_1 a_2}{3a_0} + \frac{2a_1^3}{27a_0^2}\right),
\]
whose parenthesis equals $a_0 d^3 P(b/3)$. At a positive pole ($a_1 = 0$),
the parenthesis tends to $a_3 > 0$ while $a_1 > 0$ just above the section, confirming $W' < c$.

\certref{cert_04_cubic.py}{check_velocity_polynomial_and_moments}{The cubic $f$,
the coefficient equations~\eqref{cub:prop}, and $a_0>0$, $a_3\ge0$ with $a_1\ne0$ away from the pole.
The rational identities use no return condition.}{The
cofactor identity and closedness of the one-form, \eqref{cub:prop2}, the power and slope identities,
and the rational derivatives of $\omega,a_0$ in the pole coordinate $a_1$.
The return integral follows by the trajectory argument above.}
\end{proof}

\begin{proposition}[Ordinary surface]\label{cub:surface}
For each $t > 0$ and $0 < z < z_c(t)$, the ordinary family ($W' < c = 2/9$) covers precisely the closed interval
\[
  T_b(t,z) \le T \le T_a(t,z),
\]
ranging from the positive-pole boundary $T_b$ to the affine boundary $T_a$,
with a unique normalized profile at every point. Both boundary graphs $T_a(t,\cdot)$ and $T_b(t,\cdot)$ decrease
strictly from $+\infty$ to $T_c(t)$ as $z$ increases from $0$ to $z_c(t)$. The resulting surface $G = \Gamma(t,
z, T)$ is smooth up to both boundary graphs, and its partial derivative $\Gamma_z$ at fixed $(t,
T)$ is strictly positive everywhere except along the pole boundary $T = T_b$, where
\begin{equation}\label{cub:poleedge}
  \Gamma_z = 0,\qquad
  \Gamma_T > \max\!\left(0,\, \frac{2\Gamma}{T} + zE\right),\qquad
  \Gamma = T\left[\frac{T}{6z} - 2\left(\frac{E}{1+z} - \frac{M}{1-z}\right)\right].
\end{equation}
As $T \downarrow T_c(t)$, the surface converges to the affine value $G$ of slope $c$.
\end{proposition}

\begin{proof}
\proofstep{1}{Positivity of the force and sign of $\sigma$}
An ordinary profile cannot have a zero of $W$ within a regular excursion: if it did,
letting $x$ be the last force zero before the turn, the function $e^{\tau/2}(\omega - x)$ on the excursion
segment above $x$ would satisfy
\[
  \frac{\dd^2}{\dd\tau^2}\bigl(e^{\tau/2}(\omega - x)\bigr)
  = e^{\tau/2}\Bigl(\frac{\omega - x}{4} - W(\omega)\Bigr) > 0
\]
because $W' < c < 1/4$ implies $W(\omega) < (\omega - x)/4$, contradicting positivity of $e^{\tau/2}(\omega - x)$
between two zero endpoints. Hence Lemma~\ref{cub:velocitypoly} applies to every ordinary excursion (including
positive section poles by Lemma~\ref{flight:regular}). Moreover, $W' < c$ forces $z < z_c(t)$ by
Lemma~\ref{flight:response}, which is equivalent to $\sigma > 0$ in~\eqref{cub:poly}.

\proofstep{2}{Unique solution of the closure equation at fixed $a > 0$}
Passing to the reciprocal variable $U$ in~\eqref{cub:closure} and pairing the two tails $U \ge 1$ and $-U \le
-1$, set $Y = U^2 - 1 \ge 0$ and
\[
  X = (1+Y)(Y+a)^2,\qquad Z = (bY - \sigma a)^2,\qquad K = X - Z.
\]
Positivity of $f$ on $[-n, p]$ is equivalent to $K > 0$ on $U \ge 1$, and closure~\eqref{cub:closure} becomes
\begin{equation}\label{cub:pos}
  F(a,b) = \int_1^\infty \frac{bY - \sigma a}{K}\,\dd U = 0.
\end{equation}
For fixed $a > 0$, the admissible values of $b$ form an open interval containing $0$ (since $0 < \sigma < 1$
implies $\sigma a < \sqrt{X}$ for all $Y \ge 0$). For $b \le 0$, the integrand is negative and $F(a,b) < 0$.
On the admissible interval, differentiation under the integral sign (justified by locally uniform integrable
$O(U^{-4})$ decay) gives
\[
  F_b(a,b) = \int_1^\infty \frac{Y(X+Z)}{K^2}\,\dd U > 0.
\]
The upper endpoint $b_{\max}(a)$ of the admissible interval is $\inf_{Y>0} (\sqrt{X} + \sigma a)/Y$,
attained at an interior point $Y_0 > 0$ because the quotient diverges as $Y \downarrow 0$ and as $Y \to \infty$.
As $b \uparrow b_{\max}(a)$, we have $bY - \sigma a \to \sqrt{X} > 0$ at $Y=Y_0$.
The quantity $bY-\sigma a$ is bounded away from zero nearby, and $\sqrt{X} - (bY - \sigma a)$ is bounded above
locally by $C_1(Y - Y_0)^2 + C_2(b_{\max}(a) - b)$. Hence the positive part of~\eqref{cub:pos} diverges to
$+\infty$ while the negative part remains bounded. Thus~\eqref{cub:pos} has a unique root $b = b(a) > 0$ for
every $a > 0$.

\proofstep{3}{Monotonicity of $b(a)$, $b(a)/a$, and range of $T$}
We show that along the closure root, $b'(a) > 0$ and $(b/a)' < 0$. For the first,
substitute $Y = au$ in~\eqref{cub:pos} to write
\[
  F(a,b) = \frac{1}{2}\int_0^\infty \frac{bu - \sigma}{\sqrt{1+au}\,\bigl[(1+au)(1+u)^2 - (bu -
  \sigma)^2\bigr]}\,\dd u.
\]
Differentiating in $a$ at fixed $b$ multiplies the integrand by
\[
  -\frac{u}{1+au}\left(\frac{1}{2} + \frac{1}{1-\psi}\right),\qquad
  \psi = \frac{(bu - \sigma)^2}{(1+au)(1+u)^2}.
\]
Set $s = \sigma/b > 0$. For $0 < u < s$, $\sigma < 1$ implies $\psi < (s-u)/(s(1+au))$ and hence
$u/[(1+au)(1-\psi)] < s/(1+as)$; for $u > s$, $\psi \ge 0$ reverses the inequality.
Thus the magnitude of the multiplier is strictly smaller than its value at $s$ for $u < s$ and strictly larger
for $u > s$. Subtracting that constant value at $s$ (using $F = 0$) yields $F_a < 0$ at closure,
hence $b'(a) = -F_a/F_b > 0$.

For $(b/a)' < 0$, set $r = \sigma a/b > 0$ (noting $br = \sigma a < a$) and define
\[
  N = \int_1^\infty \frac{2bU^2 Y(Y+a)(Y-r)}{K^2}\,\dd U,\qquad
  I_j = \int_1^\infty \frac{Y^j(X+Z)}{K^2}\,\dd U\quad (j = 1, 2).
\]
Along the root $F = 0$, Euler differentiation gives $a F_a + b F_b = N$.
The integrand of $N$ equals that of $F$ multiplied by $2Y/[(Y+a)(1 - Z/X)]$. For $0 < Y < r$,
$br < a$ implies $Z/X < a(r-Y)/(r(Y+a))$, placing this multiplier strictly below its value at $Y = r$,
whereas for $Y > r$ it lies strictly above. Subtracting the value at $Y = r$ shows $N > 0$,
whence $(b/a)' = -N/(a^2 F_b) < 0$.

As $a \downarrow 0$, we have $b(a) \to 0$: for any fixed $0 < b < 1$,
the positive part of the $u$-integral diverges logarithmically as $a \downarrow 0$ while the negative part stays
bounded. As $a \to \infty$, we have $b(a) \to \infty$: for any fixed $b$,
$|bY - \sigma a|/\sqrt{X} \le \sigma + o(1) < 1$ uniformly and $a F(a,b)$ tends to a strictly negative limit by
dominated convergence (majorant $C U^{-2}$). Consequently $P(z) = a(\sigma + z) + (b - z)(1 - z^2)$ increases
strictly from $-z(1-z^2)<0$ to $+\infty$ and vanishes uniquely before $b$ reaches $3z$.
Thus the affine boundary $a_3 = 0$ ($P(z) = 0$) and the pole boundary $a_1 = 0$ ($b = 3z$) are unique endpoints
of the admissible $a$-interval, in that order. Throughout this closed interval $b \le 3z < 3$, so
\[
  P(b/3) = b\left(\frac{a+2}{3} + r - \frac{2b^2}{27}\right) > 0,
\]
confirming $W' < c$. By Lemma~\ref{cub:velocitypoly}, every point of this interval corresponds to a genuine
ordinary excursion (including the regularized pole). By~\eqref{cub:coords},
$T$ has strictly negative derivative in $a$ along closure, so the implicit function theorem produces a smooth
surface $G = \Gamma(t, z, T)$ up to both boundaries $T_b \le T \le T_a$.

\proofstep{4}{Two exact moment inequalities}
We next establish
\begin{equation}\label{cub:posints}
  (2 + 3r) b I_2 > 4a N,\qquad (2 + 3r) b I_1 > 2N.
\end{equation}
For any polynomial $g(Y)$, define $\mathscr B_g = [2(1+Y)g' + g]K - 2(1+Y)g K_Y$.
Then $\mathscr B_g/K^2 = \partial_U(Ug/K)$ has zero integral on $[1, \infty)$ for $g(Y) = Y$ and $g(Y) = Y^2$ (as
$Y = 0$ at $U = 1$ and $Ug/K = O(U^{-1})$ at $\infty$). Dividing the first difference in~\eqref{cub:posints} by
$b$ and adding $(2+3r)\mathscr B_{Y^2}/K^2$ turns its numerator over $K^2$ into
\[
  4Y(1+Y)\bigl[a(a+Y)(3rY + 5r + 2) + b^2 r(Y-r)(3r+2)\bigr].
\]
Dividing the second difference by $b$ and adding $[2(Y-r)K + r \mathscr B_Y]/K^2$ (whose integral vanishes
by~\eqref{cub:pos} and $\partial_U(UY/K)$) turns its numerator over $K^2$ into
\[
  4Y(1+Y)\bigl[a(a+Y)(r+1) + b^2 r(Y-r)\bigr].
\]
Because $a > br > 0$, setting $a = br + y$ ($y > 0$) shows that both expressions are strictly positive for all $Y
> 0$, proving~\eqref{cub:posints}.

\proofstep{5}{Partial derivatives $\Gamma_z$ and $\Gamma_T$ and the pole edge}
To vary $z$ at fixed $(t, T)$, vary $s = n^2/2 = (1-z)^2/(8z)$, for which $s_z = -(1-z^2)/(8z^2) < 0$.
Since $p^2/2 - n^2/2 = 1/2$ is fixed, both endpoint energies increase at unit rate with $s$,
so differentiating a function of $(s, v)$ at either moving endpoint applies $\partial_s + \mathscr V$.
Set $g = f_s + \mathscr Vf$ and $L(v) = (v-p)(v+n)$. Differentiating $f(p)=E$, $f(-n)=M$,
the formula for $T$ in~\eqref{cub:end}, and the closure integral~\eqref{cub:closure} yields
\[
  g(p) = g(-n) = 0,\qquad \mathscr Vg(p) = \mathscr Vg(-n),\qquad
  \int_{-n}^p \frac{vg}{f^2}\,\dd v = 0,
\]
because the boundary terms in the differentiated closure integral cancel $\int_{-n}^p f_v/f^2\,\dd v$.
Notice that $vg$ is a polynomial regular at $v = 0$. Subtracting $a_1 L^2/[(pn)^2 v]$ from $g$ removes its simple
pole at $v = 0$ while preserving $g(p) = g(-n) = 0$ and $\mathscr Vg(p) = \mathscr Vg(-n)$.
The remainder must be $L(v)$ times a linear polynomial whose $\mathscr V$-values agree at $p$ and $-n$, forcing
\[
  g = \frac{a_1 L^2}{(pn)^2 v} + \eta L\bigl(v + 1/e\bigr).
\]
Under the reciprocal substitution $v = 1/(d(U-z))$, we have
\[
  L = -\frac{pn Y}{(U-z)^2},\qquad
  v\bigl(v + 1/e\bigr) = \frac{U}{zd^2(U-z)^2},\qquad
  \frac{|\dd v|}{f^2} = \frac{(U-z)^4}{a_0^2 d P(U)^2}\,|\dd U|.
\]
Summing the two tails $U \ge 1$ and $-U \le -1$, the integrals of $Y^\nu/P^2$ and $UY/P^2$ equal $2I_\nu$ and
$2N$, respectively, giving
\begin{equation}\label{cub:ratios}
  \frac{\int_{-n}^p L^2/f^2\,\dd v}{-\int_{-n}^p v(v+1/e)L/f^2\,\dd v}
  = pn z d^2\,\frac{I_2}{N},\qquad
  \frac{\int_{-n}^p v^2 L/f^2\,\dd v}{\int_{-n}^p v(v+1/e)L/f^2\,\dd v}
  = z\,\frac{I_1}{N}.
\end{equation}
The condition $\int_{-n}^p vg/f^2\,\dd v = 0$ and the first ratio in~\eqref{cub:ratios} give $\eta = a_1 z d^2
I_2 / (pn N)$. Similarly, differentiating with respect to $T$ at fixed $(t,
z)$ holds the endpoints fixed and sets $\mathscr Vf_T(p) - \mathscr Vf_T(-n) = 1$; the second ratio
in~\eqref{cub:ratios} gives
\[
  f_T = \frac{L}{2(p+n)}\left[v - \frac{z I_1}{N}\bigl(v + 1/e\bigr)\right].
\]
Define the linear functional $S(h) = E\,\mathscr V^2 h(p) - M\,\mathscr V^2 h(-n) - T\,\mathscr Vh(p)$.
Because $\mathscr V$ commutes with $\partial_s + \mathscr V$, differentiating~\eqref{cub:end} gives $\Gamma_s =
S(g)$ and $\Gamma_T = S(f_T) - \mathscr Vf(-n)$. Direct algebraic expansion yields
\begin{align*}
  S(L^2/v) &= 8pn(p+n) a_0 d^4 a,\\
  S\bigl(L(v + 1/e)\bigr) &= -\frac{2(p+n) a_0 d^2 b(2+3r)}{z},\\
  \frac{S(vL)}{2(p+n)} - \mathscr Vf(-n) &= 2a_0 d^2,
\end{align*}
whence
\begin{equation}\label{cub:partials}
\begin{aligned}
  \Gamma_s &= \frac{2(p+n)a_0 d^4 a_1}{pn}\left[4a - b(2+3r)\frac{I_2}{N}\right],\\
  \Gamma_T &= a_0 d^2\left[2 + b(2+3r)\frac{I_1}{N}\right].
\end{aligned}
\end{equation}
By~\eqref{cub:posints}, $\Gamma_s < 0$ (hence $\Gamma_z = s_z \Gamma_s > 0$) throughout the regular range $a_1 >
0$, while $\Gamma_T > 4a_0 d^2 > 0$ up to both boundaries. At the pole boundary $a_1 = 0$, we have $g \equiv 0$,
so $\Gamma_z = 0$; evaluating~\eqref{cub:end} at $a_1 = 0$ gives the explicit formula for $\Gamma$
in~\eqref{cub:poleedge}, and there
\[
  \frac{4a_0 d^2 - 2\Gamma/T - zE}{a_0}
  = \frac{z\bigl[a(z^2 + 4z + 7) + 3rz(z^2 + 4z - 1)\bigr]}{(1-z)^2(1+z)^3} > 0
\]
since $3rz = br < a$ and $(z^2+4z+7) + (z^2+4z-1) = 2(z^2+4z+3) > 0$. This proves~\eqref{cub:poleedge}.

\proofstep{6}{Monotonicity and limits of the boundary graphs}
At the pole boundary $a_1 = 0$, the identity $g = f_s + \mathscr Vf = 0$ gives $\partial_s a_1 = -3a_3 < 0$,
so $\partial_z a_1 > 0$ at fixed $(t, T)$. Meanwhile $\partial_T a_1 > 0$ along closure by~\eqref{cub:coords} and
the derivative signs of Step~3. Hence $\partial_z T_b = -(\partial_z a_1)/(\partial_T a_1) < 0$.
As $z \uparrow z_c(t)$, we have $\sigma \downarrow 0$ and hence $b(a) \to 0$ at every fixed $a > 0$
by~\eqref{cub:pos}; therefore the pole condition $b = 3z$ forces $a \to \infty$,
giving $T_b \to T_c$ by~\eqref{cub:coords}. As $z \downarrow 0$ along the pole $b = 3z$,
strict increase of $b(a)$ and $\sigma \to \tanh(t/2) > 0$ force $a \downarrow 0$. Since $\sqrt{Z/X} \le \max(b,
\sigma)$, $K$ is uniformly comparable to $X$; in $b \int_1^\infty Y/K\,\dd U = \sigma a \int_1^\infty 1/K\,\dd
U$, the left integral is $O(1 + |\log a|)$ while the right side is bounded away from $0$ (integrating over $0 \le
Y \le 1$ with bounded tails). Thus $z^2/a \to \infty$, and~\eqref{cub:coords} yields $T_b \to +\infty$.

The affine graph $T_a(t,z)$ has the same strict decrease and boundary limits by Lemma~\ref{flight:affine}.
For fixed $T > T_c$, the $z$-slice of the surface is therefore $[z_b(t,T),
z_a(t,T)]$ in terms of the inverse graphs, both of which tend to $z_c(t)$ as $T \downarrow T_c(t)$. At $z = z_c$,
the affine formula~\eqref{cub:affformula} and the pole formula~\eqref{cub:poleedge} yield the same limiting value
of $G$, which squeezes all intermediate values by $\Gamma_z \ge 0$; continuity and monotonicity of the graphs
extend this limit locally uniformly as $t$ varies toward any fixed positive duration.

\certref{cert_04_cubic.py}{check_velocity_polynomial_and_moments, check_surface_endpoints_and_boundaries}{The
normalized endpoint polynomial, the moment expressions with $U>1$, $a>br>0$, $b,r>0$, $K>0$,
and the pole substitution $b=3z$. The moment signs use only these inequalities,
without imposing the orbit closure equation.}{Positivity of both adjusted moment numerators in~\eqref{cub:posints}.
The program also verifies~\eqref{cub:coords}, the changes of variable and basis identities used
in~\eqref{cub:ratios} and~\eqref{cub:partials}, and the pole value and factorization used in~\eqref{cub:poleedge}.}
\end{proof}

\begin{proposition}[Reflected surface]\label{cub:mirrorsurface}
At each fixed $t > 0$, the reflected family ($W' > c = 2/9$) with positive section force covers precisely the region
\[
  z_c(t) < z < z_0(t),\qquad T_a(t,z) \le T < T_{\partial}(t,z),
\]
with a unique normalized profile at each point, where the zero-force boundary functions are
\begin{equation}\label{cub:zero}
\begin{aligned}
  T_{\partial}(t,z) &= 12z\left(\frac{E}{(1+z)^2} - \frac{M}{(1-z)^2}\right),\\
  G_{\partial}(t,z) &= -24z^2\left(\frac{E^2}{(1+z)^4} - \frac{M^2}{(1-z)^4}\right).
\end{aligned}
\end{equation}
The surface $G = \Gamma(t, z, T)$ is smooth up to the affine boundary $T = T_a$,
with $\Gamma_z > 0$ and $\Gamma_T > 0$ throughout. As $T \uparrow T_{\partial}(t,z)$,
$\Gamma(t,z,T) \to G_{\partial}(t,z)$ and the normalized section force tends to $0$,
locally uniformly in $(t,z)$ for $z_c < z < z_0$. Moreover, $T_{\partial}$ and $G_{\partial}$ agree with the
affine data of slope $c$ at $z = z_c$, and $T_{\partial} = T_a = 0$ at $z = z_0$.
\end{proposition}

\begin{proof}
Because $W' > c$ and the section force is positive, the force remains strictly positive up to the turn,
and Lemma~\ref{flight:response} gives $z > z_c(t)$, so $\delta = -\sigma > 0$ in~\eqref{cub:poly}.
In the variables of Lemma~\ref{cub:velocitypoly}, negating both $b$ and $\sigma$ preserves $K$ and negates $F$
in~\eqref{cub:pos}. Hence for every $a > 0$ the unique closure root has $b(a) < 0$; as $a$ increases from $0$ to
$\infty$, $b(a)$ decreases strictly from $0$ to $-\infty$ and $b(a)/a$ increases with strictly positive
derivative to $0$ (evaluating $K > 0$ at $Y = a$ gives $|b| = O(\sqrt{a})$).

Throughout $a > 0$ we have $a_1 = a_0 d(3z - b) > 0$ and $P(b/3) < 0$: if $b \le -3$ then $b/3 \le -1$ where
$P(U) < 0$, while if $-3 < b < 0$ then $P(b/3) = b[(a+2)/3 - 2b^2/27] - \delta a < 0$.
Hence the recovered profile has $W' > c$. Next,
\[
  \frac{P(z)}{a} = z - \delta + \frac{(b - z)(1-z^2)}{a}
\]
increases strictly from $-\infty$ to $z - \delta$ as $a$ increases from $0$ to $\infty$.
Thus the condition $a_3 \ge 0$ ($P(z) \ge 0$) is attainable if and only if $z > \delta$,
which is equivalent to $z < z_0(t) = \tanh(t/4)$; it selects the half-line $a \ge a_{\mathrm{aff}}$ starting at
the unique affine root $P(z) = 0$. By~\eqref{cub:coords}, $T$ increases with strictly positive derivative in $a$
from $T_a(t,z)$ to
\[
  \frac{24zH(z - \delta)}{(1-z^2)^3} = T_{\partial}(t,z).
\]
In the derivative formulas~\eqref{cub:partials}, passing from $\sigma > 0$ to $\sigma < 0$ negates both $b$ and
$N$ while leaving $r = \sigma a/b > 0$, $I_1$, and $I_2$ unchanged; hence~\eqref{cub:posints} again gives
$\Gamma_z > 0$ and $\Gamma_T > 0$ throughout.

As $T \uparrow T_{\partial}(t,z)$, we have $a \to \infty$ and $b \to -\infty$ locally uniformly in $(t,z)$
because $T$ and $-b$ increase with $a$ while at any fixed finite $a$ the root is continuous in $(t,z)$ with $T <
T_{\partial}$. Consequently $W = 1/[d(3z - b)] \to 0$, $a_0 = H/a \to 0$, and $a_1 = a_0 d(3z - b) \to 0$.
Solving the endpoint conditions $f(p) = E$ and $f(-n) = M$ in this limit yields the coefficients of the limiting
quadratic-cubic polynomial (with double root at $v = 0$):
\[
  a_2 = \frac{nE/p^2 + pM/n^2}{p+n},\qquad
  a_3 = \frac{E/p^2 - M/n^2}{p+n}.
\]
Substituting these limiting coefficients into~\eqref{cub:end}---which evaluates $f$ and its derivatives only at
the nonzero velocities $p$ and $-n$, requiring no integral through $v = 0$---gives~\eqref{cub:zero}. Finally,
at $z = z_c$ we have $M/E = [(1-z_c)/(1+z_c)]^3$ and~\eqref{cub:affformula} matches~\eqref{cub:zero},
while at $z = z_0$ we have $M/E = [(1-z_0)/(1+z_0)]^2$, giving $T_{\partial}(t, z_0) = 0 = T_a(t, z_0)$.

\certref{cert_04_cubic.py}{check_surface_endpoints_and_boundaries}{The input at zero force is
$f(v)=a_2v^2+a_3v^3$ with $p^2-n^2=1$, $f(p)=E$ and $f(-n)=1/E$.
The identities hold throughout the normalized endpoint domain wherever the denominators are nonzero.}{The interpolated coefficients,
the responses~\eqref{cub:zero}, the zero of $T_\partial$ at $z_0$, and the affine join at $z_c$.
The limiting argument is given above.}
\end{proof}

To initialize integration along either comparison surface from a regular turn $t = 0$,
we use the turn invariants $\lambda = W'(h)$ and $\eta = W(h)W''(h)$ in~\eqref{cub:series} as local model
parameters: after translating the turn to a fixed height and scaling its force to $1$, $(\lambda,
\eta)$ determines the value and derivative of $|c - W'|^{-2/3}$ at the turn and hence the entire model force.

\begin{lemma}[Matching near a turn]\label{cub:initial}
Let $c = 2/9$ and take $\lambda = W'(h)$, $\eta = W(h)W''(h)$ from~\eqref{cub:series}.
If $(c - \lambda)\eta > 0$ at the turn of an analytic excursion, then for all sufficiently small $t > 0$ there is
a unique normalized comparison model matching $(t, z, T)$ in the interior of the ordinary surface of
Proposition~\ref{cub:surface} when $\lambda < c$, or in the interior of the reflected surface of
Proposition~\ref{cub:mirrorsurface} when $\lambda > c$. Its turn parameters $(\lambda_m,
\eta_m)$ are analytic functions of $t^2$ satisfying
\[
  \lambda_m = \lambda + O(t^4),\qquad
  \eta_m = \eta + O(t^2),\qquad
  G_m - G = O(t^7).
\]
\end{lemma}

\begin{proof}
With turn force scaled to $1$, the hypothesis $(c - \lambda)\eta > 0$ ensures that the affine power $|c -
W_m'|^{-2/3}$ of the limiting model has strictly positive derivative $l > 0$ at the turn. In either family,
introduce the reduced turn data
\[
  \Phi_1 = \frac{z - t/6}{t^3},\qquad
  \Phi_2 = \frac{T + 16tz - 10t^2/3 + t^4/108}{t^6}.
\]
By~\eqref{cub:series}, both $\Phi_1$ and $\Phi_2$ are analytic in $(t^2, \lambda_m,
\eta_m)$ near $t = 0$; at $t = 0$, $\Phi_1 = (2\lambda_m - 1)/360$ depends only on $\lambda_m$,
and $\Phi_2$ is affine in $\eta_m$ with coefficient $-1/315$. Hence the Jacobian $\partial(\Phi_1,
\Phi_2)/\partial(\lambda_m, \eta_m)$ at $t = 0$ is lower triangular with nonzero diagonal entries $1/180$ and
$-1/315$. The implicit function theorem yields unique analytic functions $\lambda_m(t^2) = \lambda + O(t^2)$ and
$\eta_m(t^2) = \eta + O(t^2)$. Matching $z$ through order $t^5$ then improves the slope error to $\lambda_m =
\lambda + O(t^4)$, and substituting this into the expansion of $G$ in~\eqref{cub:series} (whose $t^5$-coefficient
depends only on $\lambda$ and whose $t^6$-term vanishes by oddness) gives $G_m - G = O(t^7)$.
Since the section force remains strictly positive near the turn and $l > 0$,
the matching model lies strictly in the interior of the corresponding surface for all sufficiently small $t > 0$.

\certref{cert_04_cubic.py}{check_moving_section_and_series}{The turn expansion with $W(h)>0$ and the definitions
of $\Phi_1,\Phi_2$. The Taylor coefficients are checked without restrictions on the slope or curvature.}{Cancellation in the numerator of $\Phi_2$ through degree four and the two diagonal entries
$1/180$ and $-1/315$. The calculation also checks the coefficient of $W(h)^2W'''(h)$ in the $t^7$ term of $z$.}
\end{proof}

\subsection{Local third-order contact comparisons}\label{cub:local}

The two comparison theorems in this subsection govern individual third-order contacts; their hypotheses on each
force need hold only between the section and its own turn. Because they yield opposite third-derivative signs for
the indicated differences of energy returns, every application must track both the clock direction and the order
of subtraction carefully.

At a point of either surface with positive finite section force, let $b_{\rm cl}(t,z,T)$
be the root called $b$ in~\eqref{cub:coords}. The \emph{fixed} model through that point
has normalized speed $V_m=1/\sqrt{z}$ and satisfies
\[
  \frac{W_m}{V_m}=\frac{1-z^2}{2(3z-b_{\rm cl})},\qquad
  \dot z_m=\frac{(1-z^2)(z-b_{\rm cl})}{2(3z-b_{\rm cl})}.
\]
Both expressions vary smoothly with $(t,z,T)$. For any flight $k$ in the cooperative comparisons
we keep $b_k=\sigma_k+j(z_k)$ as in Lemma~\ref{flight:response}.
Moving the section along a fixed model keeps its responses on the same surface by Lemma~\ref{flight:scaling},
so $\Gamma_t + \Gamma_z \dot z_m + \Gamma_T \dot T_m = \Gamma/z + C$. Along any tested excursion matching $(z,
T)$, we have $\dot T = \dot T_m$ by~\eqref{cub:response}, recovering the transport identity of
Lemma~\ref{flight:surface}:
\[
  \left(\frac{\dd}{\dd t} - \frac{1}{z}\right)(G - \Gamma) = \Gamma_z(\dot z_m - \dot z).
\]
This identity extends smoothly up to the affine boundary; the pole and zero-force boundaries are handled by
limits below.

\begin{theorem}[Ordinary cubic comparison]\label{cub:ordinary}
Consider two excursions to regular turns with section poles of opposite signs: positive for $W_e$ and negative
for $W_i$. Let $\gamma \le c = 2/9$. On $0 < \omega \le h_e$, assume
\[
  W_e > 0,\qquad W_e' < \gamma,\qquad W_e'' > 0,\qquad
  \bigl((c - W_e')^{-2/3}\bigr)'' < 0.
\]
Let $I=\{0<\omega\le h_i: W_i'(\omega)<\gamma\}$. If nonempty, $I$ must be an interval
with a unique minimizer $m_i\in I$ of $W_i'$. Require $W_i'$ strictly decreasing on
$I\cap(0,m_i]$ and strictly increasing on all of $[m_i,h_i]$. On the rising part require
\[
  \bigl((c-W_i')^{-2/3}\bigr)''>0
  \qquad (m_i<\omega\le h_i,\;\;W_i'(\omega)<c).
\]
This last test is vacuous if $I=\varnothing$ or if the turn truncates the descent ($m_i=h_i$).
Then at any third-order contact, $\mathcal D_{ei}=M_e-M_i$ satisfies $\mathcal D_{ei}'''<0$.
\end{theorem}

\begin{proof}
Let $t_0 > 0$ be the common duration at the section. We place the exterior trajectory $(t, z_e,
T_e)$ strictly inside the ordinary surface of Proposition~\ref{cub:surface},
and bound the interior trajectory by a continuous extension $\mathcal{G}$ of $\Gamma$ across its affine and pole
boundaries.

\proofstep{1}{Order the speed asymmetries before any simultaneous match}
The interior sublevel $\{W_i' < \gamma\}$ is nonempty, for otherwise Lemma~\ref{flight:response} (including
persistence at the poles) would give $z_i(t_0) \ge z_\gamma(t_0) > z_e(t_0)$, contradicting the contact.
Let $B_1$ be its lower endpoint. For any fixed ordinary model $m$, consider the three ordered pairs $(1,
2) \in \{(e, i), (e, m), (m, i)\}$; for $(m, i)$ restrict the line test below to interior heights $\omega_i \ge
B_1$. In every case, $W_1' < c$ is nondecreasing in height.

Along any positive-slope affine line relating heights on flights $1$ and $2$,
once the slope gap $W_2' - W_1'$ is strictly negative it can switch sign only upwards as heights increase:
\begin{itemize}
  \item For $(e, m)$, subtracting the strictly concave power $(c - W_e')^{-2/3}$ from the affine model power $(c
  - W_m')^{-2/3}$ gives a strictly convex function of height.
  \item For $(e, i)$, any negative gap requires $W_i' < \gamma$; the transformed power gap decreases before the
  interior minimum and is strictly convex thereafter while $W_i' < c$,
  and once $W_i' \ge c$ on the rising part the gap remains positive.
  \item For $(m, i)$, the same reasoning holds from $B_1$ onward.
\end{itemize}
Applying Lemma~\ref{flight:orders} to $(e, i)$ gives $0 < T_i < T_e$ on $(0,
t_0)$ and places the interior turn strictly past the minimum of $W_i'$. For both pairs involving $m$,
$W_1' < c < 1/4$ guarantees $T_1 > 0$. By Lemma~\ref{flight:component}(b),
every component of $z_2 > z_1$ ending in equality must start at the turn $t = 0$ (including a positive pole on
side $2$ against a regular section on side $1$); for $(m, i)$, restricting the line test to $\omega_i \ge B_1$ is
justified by the last clause of Lemma~\ref{flight:component}(b) with $\mu = \gamma$,
since $W_i' \ge \gamma$ below $B_1$ and $z_i(t_0) = z_e(t_0) < z_\gamma(t_0)$.

Consequently, at any regular simultaneous match of $(z, T)$ between side $1$ and side $2$ (for $(e, m)$ or $(m,
i)$), we must have
\begin{equation}\label{cub:componentder}
  \dot z_2 \ge \dot z_1.
\end{equation}
Indeed, if $z_1$ and $z_2$ differ before the match, their difference must take both signs by~\eqref{cub:Tdiff}
(whose bracket is strictly positive since $W_1' < 1/4$ and Lemma~\ref{flight:affine} applies); since any positive
component of $z_2 - z_1$ starts at $t = 0$, the positive sign comes first and $z_2 - z_1 \le 0$ immediately
before equality, yielding~\eqref{cub:componentder}.

\proofstep{2}{Locate the exterior and interior trajectories relative to the surface}
For the exterior flight, comparison against affine slope $c$ gives $z_e < z_c$ and $T_e > T_c$ on $(0, t_0]$.
Fix any open time $t \in (0, t_0)$. Against the affine profile matching $z_e(t)$ at time $t$,
the sampled exterior slope decreases strictly in partial time, so $z_e > z_{\mathrm{aff}}$ before equality by
Lemma~\ref{flight:switch}; equation~\eqref{cub:Tdiff} then gives $T_e(t) < T_a(t, z_e(t))$.
Against the positive-pole ordinary model $m$ matching $z_e(t)$ at time $t$,
$\dot z_m \to -\infty$ at the pole forces $z_m > z_e$ immediately before equality; by Step~1 this component
starts at $t = 0$, so $z_m > z_e$ throughout $(0, t)$ and hence $T_b(t, z_e(t)) < T_e(t)$. Thus $(t, z_e(t),
T_e(t))$ lies strictly in the interior of the ordinary surface for all $t \in (0, t_0)$.

For the interior flight, we claim $z_i(t) \le z_a(t, T_i(t))$ for all $t \in (0, t_0)$. Fix $t \in (0,
t_0)$ and let $\lambda$ be the unique affine slope with $T_\lambda(t) = T_i(t) > 0$. If $\lambda \ge \gamma$,
then $W_i' - \lambda$ can switch only downwards in partial duration until $B_1$ is reached,
while below $B_1$ any equality $z_i = z_\lambda$ has $z_i \ge z_\gamma$ and hence $b_i > b_\gamma \ge b_\lambda$
(the first inequality coming from the strict terminal order $z_i(t_0) < z_\gamma(t_0)$),
so every crossing there is strictly downward. If instead $\lambda < \gamma$,
then $T_e(t) > T_i(t) = T_\lambda(t)$ forces $z_e < z_\lambda$ somewhere in $(0, t)$ by~\eqref{cub:Tdiff},
and strict decrease of the sampled exterior slope preserves $z_e < z_\lambda$ up to $t_0$,
giving $z_i(t_0) = z_e(t_0) < z_\lambda(t_0)$; since $\{W_i' < \lambda\}$ is at most one interval,
no positive component of $z_i - z_\lambda$ can start on the negative input after losing upper order,
nor on the final positive input (where it would persist to $t_0$). In either range of $\lambda$,
every positive component of $z_i - z_\lambda$ starts at $t = 0$; hence $z_i(t) > z_\lambda(t)$ would keep $z_i >
z_\lambda$ on all of $(0, t]$, contradicting $T_i(t) = T_\lambda(t)$ by~\eqref{cub:Tdiff}.

\proofstep{3}{Differential inequalities on the extended surface}
On the domain $t > 0$, $T > 0$, $0 < z \le z_a(t, T)$, define
\[
  \mathcal{G}(t, z, T) =
  \begin{cases}
    G_a\bigl(t, z_a(t, T)\bigr), & 0 < T \le T_c(t),\\
    \Gamma\bigl(t, z_b(t, T), T\bigr), & T > T_c(t),\; z \le z_b(t, T),\\
    \Gamma(t, z, T), & T > T_c(t),\; z_b(t, T) \le z \le z_a(t, T).
  \end{cases}
\]
By Proposition~\ref{cub:surface}, $\mathcal{G}$ is continuous everywhere on this domain and $C^1$ across the pole
join $z = z_b(t, T)$ because $\Gamma_z = 0$ there. Set $Y = G - \mathcal{G}$ along each flight.
Whenever a trajectory lies in the third (cubic surface) branch with $z>z_b(t,T)$,
the transport identity of Lemma~\ref{flight:surface} yields
\[
  \dot Y - \frac{Y}{z} = \Gamma_z(\dot z_m - \dot z),
\]
which by~\eqref{cub:componentder} and $\Gamma_z \ge 0$ is nonnegative on $e$ and nonpositive on $i$.

Only the interior flight can enter the first two branches. On either boundary branch, write $w = z_a(t,
T)$ or $w = z_b(t, T)$ and $P = \partial_T \mathcal{G}$. We verify
\begin{equation}\label{cub:edge}
  \mathcal{G}_t + P\left(\frac{T}{2w} - B(t, w)\right) \ge \frac{\mathcal{G}}{w} + C(t, w).
\end{equation}
On the affine branch $0 < T \le T_c$,~\eqref{cub:edge} holds with equality along the fixed affine profile.
On the pole branch $z \le z_b(t, T)$, take the limit from the interior of the surface at fixed $(t,
T)$: at a model point $z > w$, the left minus right side of~\eqref{cub:edge} with $\Gamma$ equals
\[
  -\Gamma_z \dot z_m = \frac{\Gamma_z}{a_1}\left[\frac{2z a_0}{p+n} - \frac{a_1(1-z^2)}{2}\right].
\]
As $z \downarrow w$ ($a_1 \downarrow 0$), $\Gamma_z/a_1$ tends to a strictly positive finite limit
by~\eqref{cub:partials}, $s_z < 0$, and~\eqref{cub:posints}, while the bracket tends to $2wa_0/(p+n) > 0$.
Since $\Gamma_z = 0$ on $z = z_b$, the remaining partial derivatives of $\Gamma$ converge to those of the
boundary value, establishing strict inequality in~\eqref{cub:edge}. Subtracting~\eqref{cub:edge} from the $\dot
G$-equation~\eqref{cub:response} along the interior flight yields
\[
  \dot Y_i - \frac{Y_i}{z_i} \le (z_i - w)\,\mathcal{B}(z_i, w, T_i, \mathcal{G}, P) \le 0.
\]
Here $z_i \le w$ and $\mathcal{B} > 0$: on the affine branch this is Lemma~\ref{cub:affinebracket},
and on the pole branch it follows from~\eqref{cub:poleedge} and Lemma~\ref{cub:polebracket},
because the difference between the required upper bound $T_i[T_i/(2w) - J]$ and the pole
value~\eqref{cub:poleedge} equals
\[
  T_i\left[\frac{T_i}{3w} - 4w\left(\frac{E}{(1+w)^2} + \frac{M}{(1-w)^2}\right)\right] > 0,
\]
as $12w^2[E/(1+w)^2 + M/(1-w)^2]$ increases strictly in $w \in (0, z_c]$ to $T_c < T_i$.

\proofstep{4}{Turn initialization and strict separation at the section}
The integrating factor for $\partial_t - 1/z$ has order $t^{-6}$ as $t \downarrow 0$.
Lemma~\ref{cub:initial} yields $Y_e = O(t^7)$ on $e$, and also $Y_i = O(t^7)$ on $i$ whenever the interior turn
slope $\lambda_i = W_i'(h_i)$ is strictly below $c$ (since the interior turn lies past the minimum,
strict convexity of the increasing power gives $\eta_i > 0$).

If $\lambda_i > c$, then $T_i < T_c$ near $t = 0$, so the interior match lies on the affine branch and $Y_i =
O(t^7)$ as in Proposition~\ref{cub:affine}. If $\lambda_i = c$, the same bound holds wherever $T_i \le T_c$; at
small times where $T_i > T_c$, we have $T_i = T_c + O(t^6)$, and the pole-value formula in~\eqref{cub:poleedge}
evaluated at $T = T_i$ decreases in $w \in (0, z_c]$ by the bound $12w^2[E/(1+w)^2 + M/(1-w)^2] \le T_c < T_i$.
Using $\Gamma_z \ge 0$, $\mathcal{G}(t, z_i, T_i)$ is at least this pole formula at $(z_c, T_i)$,
which equals the affine $G$ of slope $c$ plus $O(t^7)$ (since its $T$-derivative at $(z_c, T_c)$ is $O(t)$).
By~\eqref{cub:series}, $G_i$ has the same approximation, so $\limsup_{t\downarrow 0} t^{-6} Y_i(t) \le 0$.

Along $i$, crossings of $T_i = T_c$ are isolated on compact subintervals of $(0,
t_0)$ by analyticity and $T_i(t_0) = T_e(t_0) > T_c(t_0)$, and continuity integrates the differential inequality
across them. Thus $Y_i \le 0$ and $Y_e \ge 0$ on $(0, t_0)$. If $Y_e$ vanished on an initial interval,
then $\dot z_e = \dot z_m$ would hold throughout it. Because $\dot z_m(t, z,
T)$ is smooth on the interior of the ordinary surface, coupling it with the common $\dot T$-equation determines a
unique local solution at every open time---namely the fixed cubic comparison trajectory.
Equations~\eqref{cub:response} and~\eqref{flight:velocity} then recover $\dot V_e / V_e = W_e / V_e$,
determining $V_e$ up to scale and height up to the same scale and a translation; this would make $(c -
W_e')^{-2/3}$ affine, contradicting $((c - W_e')^{-2/3})'' < 0$. Hence $Y_e > 0$ on an open set and remains
strictly positive thereafter. The integrating factor has a finite positive limit at $t_0$
because $z_e(t_0)>0$. Step~2 places the exterior response inside the surface at open times.
Its limit at $t_0$ belongs to the closed strip $z_b\le z\le z_a$ with $T>T_c$ and may lie
on the pole edge $z=z_b$. There $\mathcal G$ still agrees with $\Gamma$ and is continuous by
Step~3. At the common section data $(t_0,z_e(t_0),T_e(t_0))$ the two extended surface values
therefore have the same finite limit. Continuity of $G_e,G_i$ by Lemma~\ref{flight:regular}
now gives $G_i(t_0)\le\mathcal G(t_0,z_e(t_0),T_e(t_0))<G_e(t_0)$.
Equation~\eqref{cub:sign} yields $\mathcal D_{ei}'''<0$.
\end{proof}

We now develop the dual comparison theorem for concave forces with slope above $c = 2/9$.
Two short auxiliary lemmas prepare the proof: Lemma~\ref{cub:mirrorfirst} keeps the first variation strictly
above the affine graph $T_a$, and Lemma~\ref{cub:dilation} rules out a force crossing at a joint match.

\begin{lemma}[First reflected variation]\label{cub:mirrorfirst}
On any regular excursion with $W'' < 0$ up to the turn,
\[
  T > T_a(t, z) \ge -\frac{4tz}{1-z^2}
\]
at every positive partial duration $t$, including at the terminal section with nonzero speeds,
whether regular or carrying an integrable pole.
\end{lemma}

\begin{proof}
At each open time $t$, let $\lambda(t)$ be the unique affine slope matching $z(t)$ via the extended affine graph
of Lemma~\ref{flight:affine} (covering all $0 < z < 1$), and set $U(t) = T(t) - T_a(t, z(t))$. Because $W'' < 0$,
the sampled slope $W'(\omega(t))$ increases strictly in partial time $t$.
Against any fixed matching slope $\lambda = \lambda(t_1)$, Lemmas~\ref{flight:response} and~\ref{flight:switch}
show that $z - z_\lambda$ starts negative near the turn and can reach $0$ only strictly after $W' - \lambda$
changes sign to positive, with strictly positive derivative at equality (a joint equality of both cooperative
variables would force positive order just before equality by backward cooperation).
Once $z > z_\lambda$ is attained it persists. Since $\partial_\lambda z_\lambda > 0$,
it follows that $\lambda'(t) > 0$ throughout open time. Differentiating $U = T - T_{\lambda(t)}$
using~\eqref{cub:response} gives
\begin{equation}\label{cub:U}
  \dot U - \frac{U}{2z} = -(\partial_\lambda T_\lambda)\,\lambda'(t) > 0,
\end{equation}
as $\partial_\lambda T_\lambda < 0$ by Lemma~\ref{flight:affine}. Near the turn,
inverting the degree-$3$ coefficient of $z$ in~\eqref{cub:series} gives $\lambda(t) = W'(h) + O(t^2)$ and hence
$U = O(t^4)$, so the product of $U$ with the $O(t^{-3})$ integrating factor vanishes as $t \downarrow 0$.
Integrating~\eqref{cub:U} gives $U > 0$ in open time, which in turn implies $\dot U > 0$ by~\eqref{cub:U}; hence
the strict inequality $U > 0$ persists at a terminal section pole by Lemma~\ref{flight:regular}.
The lower bound $T_a(t,z) \ge -4tz/(1-z^2)$ follows directly from~\eqref{flight:affineformula}.
\end{proof}

\begin{lemma}[Dilation of heights]\label{cub:dilation}
Measure heights from a common initial section, and suppose two regular excursions have equal speed magnitudes at
both ends ($p_1 = p_2$ and $n_1 = n_2$). On the common height interval,
suppose $W_2 - W_1$ is positive and then negative with a single crossing at $d$ (allowing isolated equalities and
an initial interval of equality). If $W_2$ is positive and concave on $[d, h_2]$,
then the duration of excursion~$1$ is strictly shorter than that of excursion~$2$.
\end{lemma}

\begin{proof}
An initial interval of equal forces contributes equal elapsed times and preserves equality of both speeds at its
upper endpoint, so we may assume no such initial interval exists. By Lemma~\ref{flight:area},
the single-crossing sign pattern forces $d < h_1 < h_2$. Put $\mu = (h_2 - d)/(h_1 - d) > 1$.
Positivity and concavity of $W_2$ on $[d, h_2]$ yield, for every $s \in (d, h_1]$,
\[
  \frac{W_2\bigl(d + \mu(s - d)\bigr)}{\mu}
  \le W_2(s) - \left(1 - \frac{1}{\mu}\right) W_2(d) < W_1(s),
\]
where the last inequality holds because $W_2(d) > 0$ and $W_2(s) \le W_1(s)$ on $(d, h_1]$.
This is precisely the dilation hypothesis of Lemma~\ref{flight:duration}, which concludes $t_1 < t_2$.
\end{proof}

\begin{theorem}[Reflected cubic comparison]\label{cub:mirror}
Consider two regular excursions with section poles. Assume the pole of $W_L$ is negative.
Let $c = 2/9 \le \gamma < 1/4$. On $0 < \omega \le h_L$, assume
\[
  W_L' > \gamma,\qquad W_L'' < 0,\qquad
  \bigl((W_L' - c)^{-2/3}\bigr)'' < 0.
\]
On $0 < \omega \le h_R$, assume $W_R > 0$ and that $\{W_R' > \gamma\}$ is at most one interval,
on which $W_R'$ increases strictly to a maximum and then decreases; after that maximum (if reached at $\omega_m <
h_R$), assume
\[
  W_R'' < 0 \quad \text{on } (\omega_m, h_R],\qquad
  \bigl((W_R' - c)^{-2/3}\bigr)'' > 0 \quad \text{wherever } W_R' > c \text{ on } (\omega_m, h_R].
\]
If the turn truncates the rising part, these last two tests are vacuous,
and no condition is imposed on earlier components of $\{c < W_R' \le \gamma\}$. Then at any third-order contact,
$\mathcal D_{LR} = M_L - M_R$ satisfies $\mathcal D_{LR}''' > 0$.
\end{theorem}

\begin{proof}
We construct a single continuous comparison function $K(t, z, T)$ satisfying $G_L < K$ and $G_R \ge K$ along the
two excursions. The reflected surface is invoked only while its section force is positive; across the zero-force
limit, the sign is controlled directly by the signs of $W_L$ and $W_R$.
On the right the sign of the pole already follows from $W_R>0$ on the open projection.

\proofstep{1}{Exclude the affine boundary $T = T_a$}
If $\gamma = c$, we may increase $\gamma$ slightly while keeping $\gamma < 1/4$: because $W_L$ has a negative
inverse-square-root pole at $\omega = 0$, $W_L' \to +\infty$ as $\omega \downarrow 0$, so $\min_{(0,
h_L]} W_L' > c$. Raising $\gamma$ within this margin only shrinks $\{W_R' > \gamma\}$ while retaining the same
maximum or truncated rising part, and the power tests continue to use $c = 2/9$. We therefore assume $\gamma > c$.

Let $\lambda_i(t)$ be the affine slope matching $z_i(t)$ (Lemma~\ref{flight:affine}),
and set $U_i(t) = T_i(t) - T_a(t, z_i(t))$ for $i \in \{L, R\}$. At the section $t_0$,
$U_R(t_0) = U_L(t_0) > 0$ by Lemma~\ref{cub:mirrorfirst}, and $z_R(t_0) = z_L(t_0) > z_\gamma(t_0) > z_c(t_0)$ by
cooperation and the negative left pole. On $L$, Lemma~\ref{cub:mirrorfirst} gives $\lambda_L' > 0$ on $(0,t_0)$
and $U_L > 0$ on $(0, t_0]$. We now establish $U_R > 0$ on $(0, t_0]$ as well.

By the terminal inequality $z_R(t_0) > z_\gamma(t_0)$, the set $\{W_R' > \gamma\}$ is nonempty. Moreover,
the right turn $h_R$ must lie strictly past the maximum $\omega_m$: otherwise $W_R' - \gamma$ could switch only
from positive to negative in partial time $t$, which by Lemma~\ref{flight:switch} and $z_R(t_0) > z_\gamma(t_0)$
would keep $z_R > z_\gamma$ on $(0, t_0]$, and against every fixed slope $\lambda > \gamma$ the same single
reversal would force $\lambda_R' < 0$ everywhere, contradicting~\eqref{cub:U} and $U_R(t_0) > 0$.

On the final time interval where $W_R' \le \gamma$, whenever $z_R \le z_\gamma$ we must have $b_R < b_\gamma$
(since the opposite order would persist to $t_0$ and contradict $z_R(t_0) > z_\gamma(t_0)$).
Hence any equality $z_R = z_\lambda$ with a fixed $\lambda \le \gamma$ there has $b_R < b_\gamma \le b_\lambda$
and is strictly upward. Before that final interval, $W_R' - \lambda$ ($\lambda \le \gamma$) can switch only from
negative to positive in partial time, so any equality is again strictly upward by Lemma~\ref{flight:switch}.
Thus $\lambda_R' > 0$ wherever $\lambda_R \le \gamma$. At any stationary point $\lambda_R'(t) = 0$,
the matching slope therefore satisfies $\lambda > \gamma$, so the input $W_R' - \lambda$ in partial time has sign
pattern $-,+,-$ (with parts possibly absent). A joint contact in $(z,
b)$ can occur only on the final strictly negative input: the initial part alone yields strict order,
and on the positive part (including its upper endpoint) a joint contact would imply $z_R > z_\lambda$ just before
equality by backward cooperation, which would then have started at the turn or at an upward crossing on the
positive part and remained strict in both coordinates. Differentiating~\eqref{cub:response} together with
$(W/V)^{\displaystyle\cdot} = -(1-z^2)W'/4 - (W/V)^2$ at a joint contact yields
\[
  (\partial_\lambda z_\lambda)\,\lambda_R'' = \frac{z_R(1-z_R^2)}{2}(W_R' - \lambda) < 0.
\]
Hence every stationary point of $\lambda_R$ is a strict maximum. Since $W_R''(h_R) < 0$ gives $\lambda_R' > 0$
near $t = 0$, $\lambda_R'$ changes sign at most once (from positive to negative). By~\eqref{cub:U},
the integrated gap $e^{-\int \dd t/(2z_R)} U_R$ increases and then can only decrease; since it vanishes at $t =
0$ and is strictly positive at $t = t_0$, it stays strictly positive on $(0, t_0]$. Thus
\begin{equation}\label{cub:strictTa}
  T_i(t) > T_a\bigl(t, z_i(t)\bigr)\qquad (0 < t \le t_0,\; i = L, R),
\end{equation}
and in particular $T_i > 0$ whenever $z_i \le z_0$.

\proofstep{2}{Common comparison function $K(t, z, T)$}
On the open domain $0 < z < 1$, $T > T_a(t, z)$, define
\begin{equation}\label{cub:mirrorcap}
  K(t, z, T) =
  \begin{cases}
    G_a(t, z), & z \le z_c(t),\\
    \Gamma(t, z, T), & z_c(t) < z < z_0(t),\; T < T_{\partial}(t, z),\\
    G_{\partial}(t, z), & \text{otherwise},
  \end{cases}
\end{equation}
and set $Y_i(t) = G_i(t) - K(t, z_i(t), T_i(t))$ for $i \in \{L, R\}$. By Proposition~\ref{cub:mirrorsurface},
$K$ is continuous on its entire domain: the middle region cannot approach $z = z_c$ or $z = z_0$ within $T >
T_a(t, z)$ because $T_a = T_{\partial}$ at both curves, while $G_a = G_{\partial}$ along $z = z_c$. Consequently,
every entry into or exit from the middle region in open time occurs across the zero-force boundary $T =
T_{\partial}(t, z)$ with $z_c < z < z_0$.

\proofstep{3}{Derivative sign in the middle region}
At any time when a tested excursion lies in the middle region, let $m$ be the matching reflected model and
consider the ordered pairs $(1, 2) = (L, m)$ and $(1, 2) = (m, R)$. Set $H = \dot z_1 - \dot z_2$,
taking $\dot z_m$ along the fixed model profile. We claim that at any zero of $H$,
\begin{equation}\label{cub:Hder}
  \dot H = \frac{z(1-z^2)}{2}(W_1' - W_2') > 0.
\end{equation}
Indeed, at a zero of $H$ the tested curve $(t, z(t), T(t))$ is tangent to the fixed-model curve (both $\dot z$
and $\dot T$ agree), so differentiating the smooth function $\dot z_m(t, z,
T)$ along either curve gives the same derivative; differentiating the two fixed-profile equations
in~\eqref{cub:response} yields the equality in~\eqref{cub:Hder}.

To prove the strict inequality $W_1' > W_2'$ at $H = 0$, scale both profiles to a common $V$ and translate both
current sections to height $0$, so that $p, n, t$, and $W$ all agree at height $0$.
Suppose for contradiction that $W_2' \ge W_1'$ at height $0$. Under this assumption at the new section,
$W_2'-W_1'$ can switch only from positive to negative as height increases toward the turns.
\begin{itemize}
  \item For $(L,m)$, the sign of $W_m'-W_L'$ is the sign of $(W_L'-c)^{-2/3}-(W_m'-c)^{-2/3}$,
  since the inverse power decreases on positive arguments. The first term is strictly concave and the second is
  affine. By the assumption at height $0$, the nonnegative set of this difference is an interval containing $0$.
  \item For $(m, R)$, the testing point cannot lie on the final time interval $W_R' \le \gamma$: otherwise $W_m'
  \le \gamma$ at the section and hence at all smaller partial durations (since $W_m'' < 0$ makes the sampled
  model slope nondecreasing toward the section), which would force $z_m \le z_\gamma$ and $b_m \ge b_\gamma$,
  contradicting $b_R < b_\gamma$ (from Step~1) at a joint contact $z_R = z_m$, $b_R = b_m$.
  At all remaining testing points, either $W_R'$ is increasing toward its maximum $\omega_m$ (where $W_R' - W_m'$
  increases because $W_m'$ decreases in height) or $W_R'$ is already on its decreasing part above $\omega_m$,
  where strict convexity of $(W_R' - c)^{-2/3}$ against the affine model power allows at most a downward switch
  while $W_R' > c$, and once $W_R' \le c$ the gap stays negative.
\end{itemize}
If $W_2' = W_1'$ at height $0$, the gap may start negative immediately; the two forces cannot coincide
identically because of the strict power inequalities. A single weak sign of $W_2 - W_1$ is ruled out by
Lemma~\ref{flight:area}. The only remaining possibility is that $W_2 - W_1$ is positive and then negative with a
single crossing. On both pairs, $W_2 > 0$ and $W_2$ is concave from that crossing to its turn (everywhere on $m$,
and on $R$ because a downward slope reversal can occur only past the maximum $\omega_m$).
Lemma~\ref{cub:dilation} then contradicts equality of durations, proving~\eqref{cub:Hder}.

\proofstep{4}{Sign of $H$ near the turn when $\lambda > c$}
Whenever the turn of excursion $L$ or $R$ satisfies $\lambda > c$ and $\eta < 0$,
Lemma~\ref{cub:initial} places its match in the middle region for all small $t > 0$.
Hold fixed the model $m$ matched at time $t$, and put $\phi(s) = z_1(s) - z_2(s)$ for $0 < s \le t$ (with $(1,2)
= (L,m)$ or $(m,R)$). By Lemma~\ref{cub:initial}, $\phi(s)/s^3$ is analytic in $(s^2, t^2)$ with expansion
\[
  \frac{\phi(s)}{s^3} = \alpha t^4 + \beta t^2 s^2 + \epsilon s^4 + O\bigl((s^2 + t^2)^3\bigr),\qquad \epsilon > 0.
\]
To see $\epsilon > 0$: at $t = 0$, after scaling both turn forces to $1$,
the limiting model matches both $\lambda$ and $\eta$; since the sign of $((W'-c)^{-2/3})''$ at the turn equals
the sign of $5\eta^2 - 3(\lambda - c)W'''$, comparing the strict power inequality on $L$ or $R$ against the
affine model power gives $W_1''' > W_2'''$ in both pairs. Because both heights expand as $h - s^2/8 + O(s^4)$
with matching fourth-order coefficients, the sampled slope difference at $t = 0$ begins with $(W_1''' -
W_2''')s^4/128$, and the leading turn comparison of Lemma~\ref{flight:response} gives $\epsilon = (W_1''' -
W_2''')/(128 \cdot 12 \cdot 7 \cdot 9) > 0$. Equality of $z$ and $T$ at $s = t$ yields $\alpha + \beta + \epsilon
= 0$ and $\alpha + \beta/3 + \epsilon/5 = 0$ (integrating the difference of the $\dot T$-equations with
integrating factor times forcing equal to $-s^{-3}(16 + O(s^2))\phi(s)$ by~\eqref{cub:series}).
Solving gives $\alpha = \epsilon/5$, $\beta = -6\epsilon/5$, and therefore
\[
  H(t) = \partial_s \phi(s)\big|_{s=t} = \frac{8\epsilon}{5}\,t^6 + O(t^8) > 0.
\]

\proofstep{5}{Continuation across the zero-force boundary}
On $L$, the match starts in the middle region with $H > 0$, which persists in the middle region
by~\eqref{cub:Hder}. At any first exit to $T = T_{\partial}$ in open time,~\eqref{cub:response} and
Proposition~\ref{cub:mirrorsurface} give
\[
  \frac{W_L}{V_L} < \frac{W_m}{V_m} \longrightarrow 0
\]
on approach to the exit. Hence $W_L \le 0$ at exit, and since height decreases while $W_L' > 0$,
$W_L < 0$ at every later time. Consequently, whenever $L$ re-enters (or touches) the middle region,
$W_L/V_L < 0 < W_m/V_m$ immediately restores $H > 0$. On $R$, $W_R > 0$ everywhere,
so at any entry into the middle region at positive time, $H \to 2z_R W_R/V_R > 0$ from inside,
and~\eqref{cub:Hder} preserves $H > 0$ across every middle interval (the case of an initial middle interval with
$W_R'(h_R) = c$ is treated in Step~7).

In the middle region, the transport identity of Lemma~\ref{flight:surface} yields
\[
  \dot Y_L - \frac{Y_L}{z_L} = -\Gamma_z H < 0,\qquad
  \dot Y_R - \frac{Y_R}{z_R} = \Gamma_z H > 0.
\]
On the zero-force branch $K = G_{\partial}(t,z)$ of~\eqref{cub:mirrorcap},
direct differentiation of~\eqref{cub:zero} gives
\begin{align}
  \partial_z G_{\partial} &= \frac{48z\bigl[(1+z)^6 - (1-z)^6 E^4\bigr]}{E^2(1-z^2)^5} > 0
    \qquad (z > z_c),\label{cub:gcz}\\
  \left(\frac{\dd}{\dd t} - \frac{1}{z}\right)(G - G_{\partial})
    &= \frac{2zW}{V}\,\partial_z G_{\partial},\label{cub:gcid}
\end{align}
because $\partial_t G_{\partial} + \tfrac{1}{2}(1-z^2)\partial_z G_{\partial} = G_{\partial}/z + C(t,z)$. On $R$,
$W_R > 0$ makes~\eqref{cub:gcid} strictly positive. On $L$, since $z_L > z_\gamma > z_c$ throughout,
this branch is entered only after the first exit analyzed above, where $W_L \le 0$ makes~\eqref{cub:gcid}
nonpositive (this also covers $z \ge z_0$, where $T$ need not stay positive).

\proofstep{6}{Comparison on the affine branch $z \le z_c$}
Only $R$ can visit $z \le z_c$. On $0 < z \le z_c$, we claim $G_{a,z} < 0$. Indeed, since $T_{a,z} < 0$,
formula~\eqref{cub:affformula} gives $G_{a,z}/T_{a,z} > T_a/z - J$, where $J = B(t,z) + 2(E-M)$.
Because $z \le z_c$ implies $M/E \le [(1-z)/(1+z)]^3$, we have
\[
  z B(t,z) \le \frac{4z^2 E(1-z)}{(1+z)^2} \le \frac{4z_c^2 E}{(1+z_c)^2},
\]
and evaluating at $z_c$ gives
\[
  zJ \le \frac{4z_c^2 E(4 + z_c + z_c^2)}{(1+z_c)^3} < \frac{24z_c^2 E}{(1+z_c)^3} = T_c \le T_a.
\]
Hence $T_a/z - J > 0$ and $G_{a,z} < 0$. By Step~1, $\lambda_R' > 0$ wherever $z_R \le z_c < z_\gamma$,
so $\dot z_R > \dot z_\lambda$ for the fixed affine match; therefore
\[
  \dot Y_R - \frac{Y_R}{z_R} = G_{a,z}(\dot z_\lambda - \dot z_R) > 0.
\]

\proofstep{7}{Integration, borderline turn slope $W_R'(h_R) = c$, and conclusion}
If $W_R'(h_R) < c$, the right comparison begins on the affine branch and $Y_R = O(t^7)$ by~\eqref{cub:series} and
$\lambda_R(t) = W_R'(h_R) + O(t^2)$. If $W_R'(h_R) > c$, Lemma~\ref{cub:initial} gives $Y_R = O(t^7)$,
and likewise $Y_L = O(t^7)$ on $L$. Since the integrating factor has order $t^{-6}$ and the branch boundaries are
defined by analytic equations on compact subintervals of $(0,t_0)$ (so crossings are isolated unless a boundary
is followed identically, in which case~\eqref{cub:gcid} applies along $T = T_{\partial}$),
integration across branch changes yields $Y_L < 0$ (strictly, as $H > 0$ near $t = 0$) and $Y_R \ge 0$ on $(0, t_0)$.

It remains to handle the borderline turn slope $W_R'(h_R) = c$. For small $\epsilon > 0$,
replace $W_R$ locally near $h_R$ by $W_{R,\epsilon}(\omega) = W_R(\omega) - \epsilon(\omega - h_R)$.
On a fixed short height interval ending at $h_R$, these perturbed forces are positive and strictly concave,
with turn slope $c - \epsilon < c$; wherever $W_{R,\epsilon}' > c$, their powers remain strictly convex for all
small $\epsilon > 0$ because $5(W_R'')^2 - 3(W_R' - c)W_R''' = 5(W_R''(h_R))^2 > 0$ at $h_R$.
On a common short time interval $(0, \tau]$, the right-hand argument applies to each $W_{R,\epsilon}$ on its own:
Lemma~\ref{cub:mirrorfirst} gives $T > T_a$ and $\lambda' > 0$, the proof of~\eqref{cub:Hder} uses only the
decreasing part of the slope, and every middle interval is entered at positive time because the perturbed turn
starts on the affine branch. Letting $\epsilon \downarrow 0$ at fixed $t \in (0,
\tau]$ yields $Y_R \ge 0$ by continuity and $H \ge 0$ wherever the unperturbed match lies in the middle region.
An interior zero of $H$ there is impossible by~\eqref{cub:Hder} and the preceding nonnegative sign,
so $H > 0$ persists and the comparison continues to $t_0$ as before.

Since $Y_L < 0$ on $(0, t_0)$ and $\dot Y_L \le Y_L/z_L$ on every branch,
the strict inequality $Y_L < 0$ persists in the limit at $t_0$. Both responses $G_L,
G_R$ extend continuously to $t_0$ by Lemma~\ref{flight:regular}, and $K(t_0, z_L(t_0), T_L(t_0)) = K(t_0,
z_R(t_0), T_R(t_0))$ by continuity and~\eqref{cub:strictTa}. Hence $G_L(t_0) < G_R(t_0)$,
and~\eqref{cub:sign} yields $\mathcal D_{LR}''' > 0$.

\certref{cert_04_cubic.py}{check_surface_endpoints_and_boundaries, check_affine_motion_and_joint_match}{The
zero-force endpoint polynomial and the fixed-profile evolution equations for $z$ and $W/V$.
The rational identities apply wherever defined and require no slope inequalities.}{The
derivative~\eqref{cub:gcz}, the transport identity~\eqref{cub:gcid}, and the coefficient $z(1-z^2)/2$ of the
slope difference in~\eqref{cub:Hder}. Step~3 proves the sign of the slope difference.}
\end{proof}

\subsection{Continuing pairs of crossings}\label{cub:count}

A strict third-derivative sign at every third-order contact does not by itself bound the number of simple
crossings of two return maps. To prove that there are at most three matches counted with multiplicity,
we convert a putative configuration of total multiplicity at least four into a pair of simple upward crossings
and continue such pairs along a two-parameter deformation of the exterior force toward an affine force,
using an intercept parameter to keep the displacements ordered---a return-map counterpart of continuation for
rotated vector fields~\cite{Duff,Perko}. Both the affine count and the compactness argument accommodate an
infinite exterior ray as well as a finite interior interval ending at a second damping zero.

Call a zero of a scalar function $\Psi(y)$ \emph{upward} if $\Psi < 0$ immediately to its left and $\Psi > 0$
immediately to its right, and call it \emph{neutral} if $\Psi_y = 0$.
The \emph{multiplicity} of a zero is the index of its first nonvanishing launch derivative.
A \emph{positive double} has $\Psi_{yy}>0$ and a \emph{negative double} has $\Psi_{yy}<0$.
A \emph{negative triple} has $\Psi_{yyy}<0$ and crosses downward.
Of two roots, the \emph{inner} one has smaller launch $y$, the \emph{outer} one larger.
The first assertion below is the noncoalescence argument used in Lemma~\ref{flight:continue}(iii).

\begin{lemma}[Opening two upward crossings]\label{cub:opening}
At $(s, a) = (s_0, a_0)$, let $\Psi(y, s, a)$ be a continuous scalar function on a connected interval of regular
launches. Assume every root considered below is interior, that $\Psi$ and its first three launch derivatives are
jointly continuous in $(y, s, a)$ near each root, and that $\Psi_{yyy} < 0$ at every base root with $\Psi_y =
\Psi_{yy} = 0$. Then two distinct upward crossings along a sequence of parameter pairs $(s_k, a_k) \to (s_0,
a_0)$ cannot converge to the same regular limit.

For assertions~(1)--(3) below, assume in addition that near any finite selection of base roots the regular domain
contains $\{s_0 \le s < s_0 + \eta,\; |a - a_0| < \eta\}$ for some $\eta > 0$, that $\Psi_a, \Psi_s, \Psi_{ya},
\Psi_{ys}$ are jointly continuous there (using right derivatives in $s$ at $s_0$ if needed), and that at $(s_0,
a_0)$ we have $\Psi_a > 0$ at every neutral root, with the ratio $\Psi_s/\Psi_a$ strictly increasing along the
order of those neutral roots and $\partial_y(\Psi_s/\Psi_a) > 0$ at every triple root.
\begin{enumerate}
  \item If the base roots have total multiplicity at least four, then for every sufficiently small $h > 0$ there
  exists $a = a_0 + O(h)$ giving two simple upward crossings at $s = s_0 + h$.
  \item Two distinct base roots with $\Psi_y \ge 0$ (including any regular limits of two upward crossings)
  suffice for the same conclusion; the two new crossings may use an intervening root.
  If $\Psi_s/\Psi_a < 0$ at all relevant neutral roots, one may choose $a > a_0$.
  \item In~(2), suppose the larger base root equals a ceiling $Y$ across which the regular domain extends.
  If $\Psi_a > 0$ and $\partial_y(\Psi_s/\Psi_a) > 0$ on the entire closed interval between the two base roots,
  then both new simple upward crossings can be chosen at launches at most $Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
\proofstep{1}{Noncoalescence of upward crossings}
At $(s_0, a_0)$, every upward crossing is simple (a triple root has $\Psi_{yyy} < 0$ and is downward).
If two distinct upward crossings at $(s_k, a_k) \to (s_0, a_0)$ converged to the same regular limit $y_*$,
then an intervening zero of $\Psi$ and Rolle's theorem would force $\Psi = \Psi_y = \Psi_{yy} = 0$ at $(y_*, s_0,
a_0)$. By continuity, $\Psi_{yyy} < 0$ would hold on a neighborhood of $(y_*, s_0, a_0)$; for large $k$,
$\Psi_y$ would then be strictly concave between the two approaching upward crossings and nonnegative at both of
them, hence strictly positive on the open interval between them, contradicting $\Psi = 0$ at both endpoints.

\proofstep{2}{Local bifurcation mechanics and parts~(1)--(2)}
Every closed interval between selected base roots contains only finitely many roots,
because each root has multiplicity at most $3$ and an accumulation point would itself be a root. Consequently,
any sign change from negative to positive inside such an interval supplies a simple upward crossing.

Near a simple crossing, the crossing persists as a simple root. Near a double root ($\Psi_y = 0$,
$\Psi_{yy} \ne 0$), shifting $\Psi$ opposite to the sign of $\Psi_{yy}$ splits it into two simple crossings (one
upward, one downward) by strict local convexity or concavity. Near a triple root ($\Psi_y = \Psi_{yy} = 0$,
$\Psi_{yyy} < 0$), holding $\Psi(y_*, s, a) = 0$ uniquely for $a = a(s)$ via the implicit function theorem
($\Psi_a > 0$) yields $a'(s_0) = -(\Psi_s/\Psi_a)(y_*)$, so the launch derivative at $y_*$ changes at rate
\[
  \frac{\dd}{\dd s} \Psi_y\bigl(y_*, s, a(s)\bigr)\Big|_{s=s_0}
  = \Psi_{ys} - \frac{\Psi_s}{\Psi_a} \Psi_{ya}
  = \Psi_a\,\partial_y\!\left(\frac{\Psi_s}{\Psi_a}\right) > 0,
\]
producing a simple upward crossing at $y_*$ for all small $h = s - s_0 > 0$.

More generally, along any smooth parameter path with $\dd a/\dd s = k$,
the first-order rate of change of $\Psi$ at a fixed neutral root, divided by $\Psi_a > 0$,
is $\Psi_s/\Psi_a + k$. For two double roots $y_1 < y_2$, the strict order $(\Psi_s/\Psi_a)(y_1) <
(\Psi_s/\Psi_a)(y_2)$ allows realizing every pair of desired shift signs except ``positive at $y_1$ and negative
at $y_2$''; in that sole excluded case, $\Psi$ is negative just right of $y_1$ and positive just left of $y_2$,
so an intervening upward crossing already exists between $y_1$ and $y_2$,
and opening either double alone supplies the second upward crossing. Similarly,
holding a triple root at value $0$ shifts an inner double negatively and an outer double positively; whenever
that sign is the wrong one for opening the double, the same intervening upward crossing is already present.
Two negative triple roots likewise enclose an intervening upward crossing,
and opening either one yields two simple upward crossings. When $\Psi_s/\Psi_a < 0$ at all relevant neutral
roots, every threshold $-\Psi_s/\Psi_a$ is strictly positive, so the linear paths can be chosen with $k > 0$ and
the implicit paths have $k > 0$ and hence $a > a_0$.

This already covers part~(2) (two distinct base roots with $\Psi_y \ge 0$ are simple upward, double,
or negative triple). For part~(1) (total multiplicity at least $4$): the interval spanned by four simple roots
(or more generally four strict crossings) contains at least two upward crossings; two nonsimple roots are covered
above; a triple root plus any other odd root gives either an existing upward crossing or an intervening one plus
the opened triple; and a double root plus two simple roots supplies an existing upward crossing together with the
opening of the double.

\proofstep{3}{Ceiling constraint (part~(3))}
Suppose now that the larger base root equals $Y$, and that $\Psi_a > 0$ and $\partial_y(\Psi_s/\Psi_a) > 0$ on
the entire closed interval $[y_1, Y]$ between the two base roots (so in particular $(\Psi_s/\Psi_a)(y_1) <
(\Psi_s/\Psi_a)(Y)$ even if $Y$ is simple). Put $y_2=Y$ and $k_j=-(\Psi_s/\Psi_a)(y_j)$ at the base parameters,
so $k_2<k_1$. If $Y$ is a simple upward root or a negative double, choosing $k>k_2$ shifts $\Psi(Y)$ positively
and gives an upward root strictly below $Y$. A simple upward root at $y_1$ persists.
If $y_1$ is a positive double, take $k_2<k<k_1$ to shift $\Psi(y_1)$ negatively. If it is a negative double,
take $k>k_1$ to shift $\Psi(y_1)$ positively. If it is a triple, hold $\Psi(y_1,s,a(s))=0$ exactly as in Step~2,
producing a simple upward crossing at $y_1$ with initial parameter slope $k_1>k_2$.
If $Y$ is a positive double or a negative triple, hold $\Psi(Y, s, a(s)) = 0$ exactly: its launch derivative at
$Y$ increases at initial rate $\Psi_a\,\partial_y(\Psi_s/\Psi_a)>0$ by Step~2,
keeping a simple upward crossing at $Y$ itself (for a positive double,
$\Psi_y(Y) > 0$ and $\Psi(Y) = 0$ immediately makes $Y$ a simple upward root),
while the induced shift at $y_1$ is strictly negative since the initial parameter slope is $k_2<k_1$---which
opens a positive double at $y_1$; if $y_1$ is instead a negative double or negative triple,
then $\Psi < 0$ just right of $y_1$ while $\Psi > 0$ just left of $Y$,
so an intervening upward crossing persists strictly below $Y$.

Every parameter path constructed above is either linear in $h$ or given by holding $\Psi = 0$ at a fixed root
with $\Psi_a > 0$; thus it is defined for all small $h > 0$ with $a - a_0 = O(h)$,
and both resulting upward crossings are simple.
\end{proof}

\medskip
\noindent\textbf{Passing a second damping zero.}\enspace
To include excursions whose interior turns cross a second simple zero of the damping,
choose undivided coordinates $(x, u)$ and the time direction so that
\[
  \frac{\dd x}{\dd s} = u,\qquad
  \frac{\dd u}{\dd s} = -f(x)u - g(x),
\]
where $f > 0$ on $(x_0, x_H)$ and $f$ has a simple zero at $x_H$. Assume $f,
g$ are smooth near $x_H$ and along the continuation to each regular turn. On $[x_0, x_H]$,
the height $\omega(x) = \int_{x_0}^x f(\xi)\,\dd\xi$ reaches its maximum $H$ at $x_H$.
We consider continuations with $g(x_H) > 0$ and with $f < 0$, $g > 0$ on $(x_H,
x_t]$; on this second exterior we use the positive height $\omega_2(x) = -\int_{x_H}^x f(\xi)\,\dd\xi$.
Writing $p(x), n(x) > 0$ for the outgoing and returning speed magnitudes in the undivided equation,
the signed duration and energy-return derivative for a turn at $x_t$ are
\[
  t_i = \int_{x_0}^{x_t} f(x)\left(\frac{1}{p(x)} + \frac{1}{n(x)}\right)\dd x,\qquad
  M_i' = e^{-t_i},
\]
because the divergence in undivided time is $-f(x)$ and the velocity factors in the section flux formula cancel
in energy coordinates (Lemma~\ref{flight:energy}). For $x_t > x_H$, the signed duration $t_i$ subtracts the
duration of the excursion on the second exterior, which in the unit-damping direction starts at velocity
$n(x_H)$, returns at velocity $-p(x_H)$, and has positive force $g/(-f)$.

\begin{lemma}[Second damping zero]\label{cub:secondzero}
Suppose that for every regular excursion crossing $x_H$, the force $g/(-f)$ on the second exterior has height
derivative $\dd[g/(-f)]/\dd\omega_2 < 1/4$ up to the turn. Then $t_{i,y} < 0$ for every crossing excursion and
also for a turn at $x_H$ itself. If the first exterior has force slope below $1/4$ up to its regular turn,
then $\mathcal D_{ei} = M_e - M_i$ satisfies $\mathcal D_{ei}'' < 0$ at all such launches.
\end{lemma}

\begin{proof}
Set $P = \partial_y(p^2/2)$ and $N = \partial_y(n^2/2)$ at fixed undivided position $x$.
Differentiating the kinetic energy equations gives
\[
  P_x = -\frac{fP}{p},\qquad N_x = \frac{fN}{n},\qquad P(x_0) = 1.
\]
The coefficients are integrable up to a regular turn $x_t$, where both $P$ and $N$ converge to
$g(x_t)\,\partial_y x_t$: along the motion, the fixed-position energy variation equals $u\,\partial_y u -
u_s\,\partial_y x$ (with variations on the right at fixed elapsed time),
and at rest $u_s = -g(x_t)$ and $\partial_y x = \partial_y x_t$. Hence $P, N$,
and $\partial_y x_t$ are all strictly positive. For any crossing launch $x_t > x_H$, the contribution of $(x_0,
x_H)$ to $t_{i,y}$ is
\[
  -\int_{x_0}^{x_H} f(x)\left(\frac{P(x)}{p(x)^3} + \frac{N(x)}{n(x)^3}\right)\dd x < 0,
\]
and the same integral restricted to any fixed closed subinterval of positive length inside $(x_0,
x_H)$ stays bounded above by a strictly negative constant near a regular turn at $x_H$ by continuity.
On the second exterior, the launch speed $n(x_H)$ increases strictly with $y$ (since $N(x_H) > 0$),
so its duration increases strictly with $y$ by Lemma~\ref{flight:dirichlet}; since that duration is subtracted
from $t_i$, we obtain $t_{i,y} < 0$ for every $x_t > x_H$.

At $x_t = x_H$, the signed duration is the integral of $f$ along the undivided trajectory,
which depends smoothly on $y$ because $g(x_H) > 0$ gives a transverse turn event,
both section speeds are nonzero, and any pole passage at $x_0$ is regular by Lemma~\ref{flight:regular}.
Slightly larger launches cross $x_H$. Because $f$ vanishes simply at $x_H$,
the second-exterior height $\omega_2$ vanishes quadratically there, so $\sqrt{\omega_2}$ is a smooth coordinate
and $\sqrt{\omega_2}\,g/(-f)$ extends smoothly with strictly positive value at $0$. In particular,
the second-exterior force slope tends to $-\infty$ near $\omega_2 = 0$,
so nearby crossing launches automatically satisfy the slope bound $< 1/4$ even if the original branch stops at
$x_H$. Passing the strict negative bound from the fixed compact subinterval in $(x_0,
x_H)$ to the limit gives $t_{i,y} < 0$ at $x_t = x_H$ as well. Finally,
Lemma~\ref{flight:dirichlet} gives $t_{e,y} > 0$, so Lemma~\ref{flight:energy} yields
\[
  \mathcal D_{ei}'' = -e^{-t_e} t_{e,y} + e^{-t_i} t_{i,y} < 0. \qedhere
\]
\end{proof}

Before proving the affine intersection count, we record the elementary topological-monotonicity lemma used to
track connected components of the nonpositive set as the section height varies.

\begin{lemma}[Persistence of separated intervals]\label{cub:strip}
Consider a compact strip of turns $u \in [l, r]$ and sections $s \in [0, S]$, with a sign ($+$, $0$,
or $-$) assigned to each point such that the positive and negative sets are both relatively open in the strip.
Near every zero, assume the assigned sign coincides with the sign of a function $F(u, s)$ for which $F, F_u,
F_{uu}, F_s$ are jointly continuous (one-sided on the strip boundary), and suppose that at every zero:
\begin{itemize}
  \item if $l < u < r$, then either $F_u \ne 0$, or $F_{uu} > 0$ and $F_s < 0$;
  \item if $u = l$, then $F_u < 0$; if $u = r$, then $F_u > 0$.
\end{itemize}
Then as $s$ increases from $0$ to $S$, the number of connected components of the nonpositive set $\{u \in [l,
r] : \text{sign}(u, s) \le 0\}$ cannot decrease (where a single point counts as a component).
\end{lemma}

\begin{proof}
At any fixed section $s_0 \in [0, S]$, the zero set is compact and each zero is isolated by the derivative
conditions. Hence the set is finite. Enclose each zero in a small disjoint $u$-interval (truncated at $l$ or $r$
if it is an edge zero). By compactness and relative openness of the positive and negative sets,
the complement of these intervals retains its strict signs for all $s$ sufficiently close to $s_0$.
\begin{itemize}
  \item Near a simple interior zero ($F_u \ne 0$), strict monotonicity in $u$ and opposite endpoint signs
  maintain a unique simple crossing for all nearby $s$.
  \item Near an edge zero ($u = l$ with $F_u < 0$, or $u = r$ with $F_u > 0$),
  the inner endpoint of the small interval stays strictly negative; as the zero moves into or out of the edge,
  it merely adjusts the length of the nonpositive component attached to that inner endpoint without creating or
  destroying a component.
  \item Near a critical interior zero ($F_u = 0$, $F_{uu} > 0$, $F_s < 0$),
  $F > 0$ at both endpoints of the small interval, and on a sufficiently small rectangle around the zero $F_{uu}
  > 0$, $F_s < 0$, and $F_u$ has opposite signs at the two endpoints. The unique minimum of $F(\cdot,
  s)$ in this interval decreases strictly with $s$ (by pointwise strict decrease $F_s < 0$).
  Hence the nonpositive set in the interval transitions strictly in the order: empty (for $s < s_0$),
  a singleton (at $s = s_0$), and a nondegenerate closed interval (for $s > s_0$),
  remaining separated from all other components (with the appropriate one-sided restriction if $s_0 \in \{0, S\}$).
\end{itemize}
Thus the component count is nondecreasing on a neighborhood of every section $s_0 \in [0, S]$,
and a finite subdivision of $[0, S]$ subordinate to these neighborhoods yields monotonicity across the entire strip.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95]
  \draw[muted,thin,->] (0,0) -- (8.8,0) node[right,ink] {$s$};
  \draw[muted,thin,->] (0,0) -- (0,4.5) node[above,ink] {$u$};
  \draw[muted,thin] (0,4.0) -- (8.0,4.0) -- (8.0,0);
  \draw[muted,thin] (4.0,0) -- (4.0,-0.15) node[below,ink] {$1$};
  \draw[muted,thin] (8.0,0) -- (8.0,-0.15) node[below,ink] {$2$};
  \draw[muted,thin] (0,0) node[below left,ink] {$0$};
  \draw[muted,thin] (0,2.0) -- (-0.15,2.0) node[left,ink] {$2$};
  \draw[muted,thin] (0,4.0) -- (-0.15,4.0) node[left,ink] {$4$};
  \fill[panelbg] plot[domain=0:1,samples=40] ({4+4*\x*\x},{2+\x})
    -- plot[domain=1:0,samples=40] ({4+4*\x*\x},{2-\x}) -- cycle;
  \draw[accent,thick] plot[domain=-1:1,samples=60] ({4+4*\x*\x},{2+\x});
  \draw[accent,line width=2pt] (8.0,1.0) -- (8.0,3.0);
  \fill[accent] (4.0,2.0) circle (2.2pt);
  \node[ink] at (2.0,2.0) {$F > 0$};
  \node[accent] at (6.5,2.0) {$F < 0$};
\end{tikzpicture}
\caption{Birth of a nonpositive component at an interior critical zero in Lemma~\ref{cub:strip},
illustrated by $F(u,s) = (u-2)^2 + 1 - s$. Each vertical slice fixes the section coordinate $s$ and ranges over
turns $u$. The nonpositive set $\{F \le 0\}$ appears as a singleton at $s = 1$ and widens into the marked
interval $1 \le u \le 3$ at $s = 2$; in the proof of Lemma~\ref{cub:constant}, $s = \sqrt{x}$.}
\label{fig:cub_strip}
\end{figure}

In the next two results, a \emph{regular launch} (Convention~\ref{conv:return}) produces positive section speeds,
nonzero speeds on both open legs, and a single transverse turn in regular coordinates.
The \emph{regular restoring branch} for $W$ consists of those regular launches whose turns lie in a specified
interval of strictly positive restoring force (in undivided position $x$ when the damping has a second zero
$x_H$). Saying that a launch \emph{reaches} or \emph{crosses} $H$ means $x_t = x_H$ or $x_t > x_H$, respectively.

\begin{lemma}[Count against an affine force]\label{cub:constant}\label{cub:affinecountmirror}
Fix $\epsilon \in \{1, -1\}$, $0 \le \gamma < 1/4$, and an analytic force $W$ on $(0,
H)$ such that $\sqrt{\omega}\,W(\omega)$ extends analytically in $\sqrt{\omega}$ with nonzero value at $0$.
Suppose there exist heights $0 < B_1 < C_1 < H$ such that $\epsilon(W' - \gamma)$ has signs $+, -, +$ on $(0,
B_1)$, $(B_1, C_1)$, and $(C_1, H)$ respectively, allowing isolated equalities on the outer intervals,
and require $\epsilon W'$ to be strictly increasing on $(C_1, H)$. Use the following restoring branches:
\begin{itemize}
  \item For $\epsilon = 1$, suppose $W$ has a negative pole at $0$ and a unique simple zero $w < B_1$,
  with $W'(w) > 1/4$. Allow $H = \infty$ without any asymptotic condition. For finite $H$,
  require a positive pole at $H$, with both poles coming from simple damping zeros with nonzero restoring force
  in a smooth undivided chart; on any continuation beyond $H$, assume the hypotheses of
  Lemma~\ref{cub:secondzero} throughout the second exterior of every included excursion,
  using a single restoring interval past $w$ with no other zero of $g$ and no further zero of $f$ beyond $x_H$.
  \item For $\epsilon = -1$, suppose $H < \infty$, $W > 0$ on $(0, H)$,
  with a positive pole at $0$ and a Lipschitz extension to $W(H) = 0$; take turns strictly below $H$.
\end{itemize}
For any $a > 0$, let $M_a$ be the energy return for the affine force $a + \gamma\omega$,
and set $\mathcal D(y,a) = M_a(y) - M_W(y)$. Then at most one distinct regular launch satisfies $\mathcal D = 0$
and $\epsilon \mathcal D' \ge 0$.
\end{lemma}

\begin{proof}
Strict increase of $\epsilon W'$ on $(C_1, H)$ enables Proposition~\ref{cub:affine} at every critical zero of the
matching condition below.

\proofstep{1}{Regularity between launches and a uniform return-speed lower bound}
In either orientation, every launch strictly between two regular launches in the restoring branch is itself
regular in the same restoring interval: outgoing speeds are ordered by the scalar equations of
Lemma~\ref{flight:area} (in undivided position across a damping zero),
so an intermediate launch turns between the two given turns (where the restoring sign is strict) and its
returning speed stays strictly above the smaller returning speed all the way to the section.

For later use, whenever $W \ge b_{\min} > 0$ on $[a, h]$ up to a turn at $h$, we have
\begin{equation}\label{cub:speedbound}
  n(x) \ge \min\!\left\{\frac{b_{\min}}{2},\, \sqrt{b_{\min}(h - x)}\right\}\qquad (a \le x < h).
\end{equation}
Indeed, in distance $h - x$ from the turn, $n^2/2$ has derivative $W - n \ge b_{\min}/2$ while $n \le
b_{\min}/2$, and $n$ cannot cross the level $b_{\min}/2$ downwards thereafter; integrating from the zero limiting
speed shows that~\eqref{cub:speedbound} also holds at a positive pole $h = H$.

\proofstep{2}{Reduction to finite $H$}
If $H = \infty$ (hence $\epsilon = 1$) and two launches satisfy $\mathcal D = 0$, $\epsilon \mathcal D' \ge 0$,
choose $J > C_1$ strictly above both turning heights, pick any finite $H_{\mathrm{new}} > J$,
and replace $W$ on $(0, H_{\mathrm{new}})$ by
\[
  W_{\mathrm{new}}(\omega) = W(\omega) + \frac{(\omega - J)_+^5}{\sqrt{H_{\mathrm{new}} - \omega}},\qquad
  v_+ = \max(v, 0).
\]
This leaves the return map unchanged near both selected launches. Above $J$,
the added term has strictly positive first and second derivatives, and the join at $J$ is piecewise analytic and
$C^4$ (as permitted by Proposition~\ref{cub:affine}). Near $H_{\mathrm{new}}$,
setting $\omega = H_{\mathrm{new}} - (x_H - x)^2/2$ yields $f = x_H - x$ and $g = f W_{\mathrm{new}}$ analytic
with $g(x_H) > 0$, while $\omega = (x - x_0)^2/2$ gives the regular undivided chart near $0$.
Hence it suffices to prove the finite-$H$ case (only the affine comparison of Proposition~\ref{cub:affine} uses
the modified interval, with no power condition required).

\proofstep{3}{Unique matching affine intercept and its derivative}
In Steps~3--6, $x$ denotes folded section height, while $x_t,x_H$ denote positions in the original equation.
First consider an ordinary turn $h < H$ on $W$. Move the section to height $x$ with $0 \le x \le B_1$ and $x <
h$, and define
\[
  \delta(h, x) = \epsilon\bigl(z_W - z_\gamma(t_W)\bigr),
\]
measuring affine height from the current section $x$. Here $z_\gamma$ denotes the affine response of slope
$\gamma$ (including $\gamma = 0$, where $z_\gamma(t) = \coth(t/2) - 2/t$).
Writing $\alpha = (1 + \sqrt{1 - 4\gamma})/2$ and $\beta = 1 - \alpha$, Lemma~\ref{flight:affine} gives
\[
  z_\gamma(t) = \frac{\alpha\coth(\alpha t/2) - \beta\coth(\beta t/2)}{\alpha - \beta},\qquad
  \frac{a}{p} = \frac{\alpha}{1 + z_\gamma}\left(1 - z_\gamma + \frac{2}{e^{\alpha t} - 1}\right)
\]
(taking the continuous limit at $\beta = 0$). Because $u/\sinh u$ decreases strictly for $u > 0$,
$z_\gamma(t)$ increases strictly from $0$ to $1$ as $t$ runs over $(0, \infty)$,
and $a/p$ decreases strictly from $+\infty$ to $0$. At fixed launch energy $y = p^2/2$,
the affine return $M_a = y[(1 - z_\gamma)/(1 + z_\gamma)]^2$ therefore increases strictly from $0$ to $y$ with
positive $a$-derivative. Consequently, whenever $0 < M_W < y$, there is a unique matching intercept
$\widehat{a}(y, x) > 0$ with $M_{\widehat{a}}(y) = M_W(y)$. Implicit differentiation and
Lemma~\ref{flight:energy} give, at a match,
\[
  \widehat{a}_y = -\frac{\mathcal D'}{\mathcal D_a},\qquad
  \mathcal D' = e^{-z_\gamma^{-1}(z_W)} - e^{-t_W}.
\]
Thus $\epsilon \widehat{a}_y$ equals a strictly positive smooth factor times $\delta$ (smooth also across $\delta
= 0$). It follows that at any neutral match ($\delta = 0$), $\epsilon \mathcal D''$ has sign opposite to
$\delta_y$, and if $\delta_y = 0$ then $\epsilon \mathcal D'''$ has sign opposite to $\delta_{yy}$; the same sign
correspondence holds with respect to $h$ because $h_y > 0$ at ordinary turns.

\proofstep{4}{Sign of $\delta$ and motion of a critical zero}
We will prove that at $x = 0$, the set of regular turns with $\delta \le 0$ is connected (an interval,
possibly empty or a singleton). For $x < B_1$, let $\phi(t) = \epsilon(z_W(t) - z_\gamma(t))$ along the partial
excursion from $h$ to $x$, so $\phi(t_W) = \delta(h, x)$.
\begin{itemize}
  \item For $h \le B_1$, the signed input $\epsilon(W' - \gamma)$ is nonnegative (not identically zero),
  so $\delta > 0$ by Lemma~\ref{flight:response}.
  \item For $B_1 < h \le C_1$, the signed input switches only from negative to positive in partial time; by
  Lemma~\ref{flight:switch}, at any zero $\delta = 0$ we had $\phi < 0$ on $(0, t_W)$,
  so~\eqref{cub:Tdiff} gives $\epsilon(T_W - T_\gamma) > 0$, hence $\epsilon \mathcal D'' > 0$ and $\delta_h < 0$.
  \item At any critical zero $\delta = \delta_h = 0$, we must therefore have $h > C_1$.
  Because $T_W = T_\gamma$,~\eqref{cub:Tdiff} forces $\phi$ to take both signs; by cooperation on the signed
  input $+, -, +$, $\phi$ is positive first and negative immediately before $t_W$.
  Proposition~\ref{cub:affine} then gives $\epsilon \mathcal D''' < 0$, hence $\delta_{hh} > 0$. If $x > 0$,
  then $\dot\phi(t_W) > 0$ (otherwise both cooperative variables would agree at $t_W$,
  forcing $\phi > 0$ just before $t_W$ by backward comparison on the final positive input); since $\partial_x t_W
  = -1/p - 1/n < 0$, we obtain $\delta_x < 0$. At $x = 0$, set $s = \sqrt{x}$ and $k_p = \lim_{x\downarrow 0}
  \sqrt{x}\,W(x)$ (nonzero with $\epsilon k_p < 0$). The speed equations give $\partial_x z_W = -2/V + 2z_W
  W/(pn)$ while $\partial_s t_W = 0$ at $s = 0$, whence
  \[
    \partial_s \delta(h, 0) = \frac{4\epsilon z_W k_p}{pn} < 0.
  \]
\end{itemize}

\proofstep{5}{Control of the regular-return boundary}
For $\epsilon = -1$, every turn $h \in [C_1, H)$ gives strictly positive speeds $p,
n$ at every section $0 \le x \le B_1$: positivity of $W$ precludes an earlier rest on either leg (including at
the positive pole by the energy equations), the speeds are bounded below uniformly by those of the turn $C_1$ and
above by integrability of $W$, so $z_W$ stays bounded away from $1$. As $h \uparrow H$,
the time to descend from rest to $B_1$ tends to $+\infty$ by continuous dependence at the Lipschitz equilibrium
$W(H) = 0$, so $z_\gamma(t_W) \to 1$ uniformly in $x \in [0, B_1]$. Thus there exists $H_1 \in (C_1,
H)$ such that $\delta > 0$ everywhere on $[H_1, H) \times [0, B_1]$, and we restrict to the compact strip $0 \le
x \le B_1$, $C_1 \le h \le H_1$.

For $\epsilon = 1$, take the strip $0 \le x \le B_1$, $C_1 \le h \le H_1 = H$. For each fixed $x$,
the regular turns form a terminal interval by speed ordering. Assign the sign $+$ to every irregular pair $(h,
x)$ in the strip; we verify that this positive sign is relatively open in the strip. For the turn $C_1$,
both legs reach $w$ with nonzero speeds: $W > 0$ on $(w, C_1]$ prevents an earlier rest,
and monotone approach to $w$ in infinite time is impossible because $W'(w) > 1/4$ bounds the angular speed in
linear focus coordinates away from $0$ near the equilibrium $(w, 0)$. By speed ordering,
there is a fixed $d_0 > 0$ such that both speeds stay uniformly bounded away from $0$ on $[w - d_0,
w + d_0]$ for all $h \in [C_1, H]$. On $[w + d_0, h]$, estimate~\eqref{cub:speedbound} (with $p > n$ and a
uniform $b_{\min} > 0$, available because $W$ has a positive pole at $H$) bounds the travel time uniformly.
Below $w - d_0$, the negative pole at $0$ and strict restoring sign give $(n^2/2)' = n - W \ge b_0 > 0$,
so at any regular section $x < w - d_0$ we have $n(\xi) \ge \sqrt{2b_0(\xi - x)}$ on $(x, w - d_0]$.
Together these bounds keep $t_W$ uniformly bounded over all regular pairs in the strip,
while the swept area on a fixed subinterval of $(B_1, C_1)$ bounds $p(x)$ uniformly away from $0$.
At any irregular limit of regular pairs we must therefore have $n(x) \to 0$ (otherwise continuous dependence from
the turn---using undivided position at $H$ and $\sqrt{x}$ at $0$---would yield a regular pair); hence $z_W \to 1$
while $z_\gamma(t_W)$ stays uniformly bounded away from $1$, forcing $\delta > 0$ near every irregular pair.

\proofstep{6}{Component count via Lemma~\ref{cub:strip}}
Put $s = \sqrt{x} \in [0, \sqrt{B_1}]$. Set $u = h$ when $\epsilon = -1$,
and $u = -\sqrt{2(H - h)}$ when $\epsilon = 1$; in the latter case $u$ increases with $h$ and defines a smooth
coordinate in undivided turning position across $x_H$ (extending with the opposite sign on the far side of
$x_H$). Irregular points have strictly positive neighborhoods by Step~5. Near any zero of $F = \delta$,
start both legs from rest at the turn and follow them to a fixed regular section slightly above $x$;
transversality at that intermediate section gives smooth dependence on $u$ (at $x_H$,
work in the undivided system with the signed clock, valid since $g(x_H) > 0$; at the artificial $C^4$ join $J$ of
Step~2, the flow is $C^4$ even for turns at $J$). Across the remaining short passages near $s = 0$,
$2s W(s^2)$ is analytic and speeds are nonzero, so Lemma~\ref{flight:regular} gives analytic energy transfers in
$(s, \text{energy})$ whose duration increments have $s$-derivatives $\pm 2s/p$ and $\pm 2s/n$ (away from $s = 0$,
ordinary transverse passage suffices). Thus $\delta, \delta_u, \delta_{uu},
\delta_s$ are jointly continuous near every zero (one-sided at the strip boundary),
and at every interior critical zero $\delta_{uu} = (\partial_u h)^2 \delta_{hh} > 0$ and $\delta_s < 0$ by Step~4.

Along the lower edge $h = C_1$, Step~4 gives $\delta_u < 0$ at every zero for $s < \sqrt{B_1}$ (and at $s =
\sqrt{B_1}$ we have $\delta < 0$ on $(B_1, C_1]$). Along the upper edge $h = H_1$,
a zero can occur only for $\epsilon = 1$ ($h = H$): at $x_t = x_H$, both the signed duration and energy loss are
strictly positive, so the matching-intercept identity of Step~3 extends through $x_H$,
and Lemma~\ref{cub:secondzero} (applied from the current section $x$) gives $\delta_y > 0$ and $\partial_y u >
0$, whence $\delta_u > 0$.

At the final section $x = B_1$ ($s = \sqrt{B_1}$), all turns $h \in (B_1, C_1]$ satisfy $\delta < 0$.
For $h > C_1$, the signed input has only a single switch (from positive to negative in partial time),
so at any zero $\phi > 0$ until equality, yielding $\epsilon(T_W - T_\gamma) < 0$ and $\delta_h > 0$ at every
ordinary turn (and $\delta_u > 0$ at $H$). Hence the final slice $s = \sqrt{B_1}$ has at most one nonpositive
component. By Lemma~\ref{cub:strip}, the initial slice $x = 0$ also has at most one nonpositive component on
$[C_1, H_1]$. Any nonpositive turns below $C_1$ attach directly to this component at $C_1$,
because every zero on $(B_1, C_1]$ crosses strictly downwards ($\delta_h < 0$) and all larger turns remain
regular. Thus the set $\{\delta \le 0\}$ at $x = 0$ is connected. Because zeros of $\delta$ are isolated,
$\epsilon\widehat{a}$ decreases strictly between any two distinct launches in $\{\delta \le 0\}$,
proving that at most one ordinary launch satisfies $\mathcal D = 0$, $\epsilon \mathcal D' \ge 0$.

\proofstep{7}{Turns crossing the second damping zero}
For $\epsilon = 1$ and turns beyond $x_H$, Lemmas~\ref{cub:secondzero} and~\ref{flight:energy} give $(y - M_W)''
= e^{-t_W} t_{W,y} < 0$. At a regular turn $x_t = x_H$, the energy loss $y - M_W$ is strictly positive by area;
concavity therefore keeps the matching-intercept domain $\{0 < M_W < y\}$ connected to the ordinary branch
whenever both occur. At any stationary point of $\widehat{a}$ on the continuation (including at $x_t = x_H$),
$\widehat{a}_{yy} = -\mathcal D''/\mathcal D_a > 0$ by Lemma~\ref{cub:secondzero}.
Hence $\widehat{a}_y$ cannot cross from positive to nonpositive beyond $x_H$,
so $\{\widehat{a}_y \le 0\}$ remains connected across the entire restoring branch,
and $\widehat{a}$ takes the prescribed value $a$ at most once there. If only crossing turns are regular,
strict concavity $\mathcal D'' < 0$ yields the bound directly.

\certref{cert_04_cubic.py}{check_affine_motion_and_joint_match}{The affine solutions with $0<\gamma<1/4$ or
$\gamma=0$, and the kinetic equations at a moving section with $p>n>0$.
These identities require no intersection hypothesis.}{The program checks $z_\gamma$ and $a/p$ in both
cases, $\partial_t z_\gamma$ for positive slope, and the section derivative $\partial_x z_W$.
The intersection count uses the preceding continuation argument.}
\end{proof}

We now assemble Theorem~\ref{cub:ordinary}, Lemma~\ref{cub:opening}, Lemma~\ref{cub:secondzero},
and Lemma~\ref{cub:constant} into the three-match bound on the restoring branch used in Part~II.

\begin{theorem}[Three matches]\label{cub:continuation}\label{cub:ray}
Let $0 \le \gamma \le c = 2/9$, with analytic interior force $W$ on $(0,
H)$ and analytic exterior force $W_e$ on $(0, \infty)$. At $\omega = 0$,
require inverse-square-root poles---negative for $W$ and positive for $W_e$---such that both
$\sqrt{\omega}\,W(\omega)$ and $\sqrt{\omega}\,W_e(\omega)$ extend analytically in $\sqrt{\omega}$. Assume:
\begin{enumerate}[label=(\roman*)]
  \item There exist $0 < w < B_1 < C_1 < H$ such that $w$ is the unique zero of $W$, $W'(w) > 1/4$,
  and $W' - \gamma$ has signs $+, -, +$ on $(0, B_1)$, $(B_1, C_1)$, and $(C_1,
  H)$ respectively (allowing isolated equalities on the outer intervals). On $(B_1, C_1)$,
  $W'$ decreases strictly to a unique minimum and then increases. From that minimum to $H$,
  $W'$ increases strictly with $((c - W')^{-2/3})'' > 0$ strictly above the minimum wherever $W' < c$.
  \item Either $H = \infty$, or $W$ ends in a positive pole at $H$. In the latter case,
  both interior poles come from simple damping zeros in a smooth undivided system as in
  Lemma~\ref{cub:secondzero}, with $f > 0$ between them and $g \ne 0$ at them.
  Use the restoring branch on a single restoring interval past $w$, with $g > 0$ there (including at $x_H$ if
  reached), and for each included turn $x_t > x_H$ require throughout $x_H < x \le x_t$ that $f(x) < 0$ and
  \[
    \frac{\dd}{\dd\omega_2}\!\left(\frac{g(x)}{-f(x)}\right) < \frac{1}{4},\qquad
    \omega_2 = -\int_{x_H}^x f(\xi)\,\dd\xi.
  \]
  \item On the entire positive height ray $\omega > 0$,
  \[
    W_e' < \gamma,\qquad W_e'' > 0,\qquad \bigl((c - W_e')^{-2/3}\bigr)'' < 0.
  \]
\end{enumerate}
Then there are at most three regular launches on this restoring branch with $M_e = M_W$,
counted with multiplicity. When $H < \infty$, at most two such launches (counted with multiplicity) have
undivided interior turn $x_t \ge x_H$.
\end{theorem}

\begin{center}
\begin{minipage}{0.95\linewidth}
\centering
\begin{tikzpicture}[>=Latex,x=0.94cm,y=0.72cm,line cap=round,font=\small]
  \begin{scope}
    \node[ink] at (3.0,4.55) {\textbf{Interior slope} $W'$};
    \draw[->,muted] (0,0) -- (0,4.1);
    \draw[->,muted] (0,0) -- (6.45,0) node[below] {$\omega$};
    \draw[dashed,muted] (0,2.5) node[left] {$\gamma$} -- (6.05,2.5);
    \draw[muted,densely dotted] (1.55,2.5) -- (1.55,0) node[below,ink] {$B_1$};
    \draw[muted,densely dotted] (3.2,1.12) -- (3.2,0) node[below,ink] {$m_i$};
    \draw[muted,densely dotted] (4.98,2.5) -- (4.98,0) node[below,ink] {$C_1$};
    \draw[accent,very thick] (0.35,4) .. controls (0.5,3.2) and (1.15,3.1) .. (1.55,2.5)
      .. controls (1.95,1.9) and (2.50,1.12) .. (3.2,1.12)
      .. controls (3.87,1.12) and (4.43,1.72) .. (4.98,2.5)
      .. controls (5.25,2.88) and (5.48,3.45) .. (5.60,4);
    \fill[accent] (3.2,1.12) circle (1.8pt);
  \end{scope}
  \begin{scope}[xshift=7.5cm]
    \node[ink] at (2.7,4.55) {\textbf{Exterior slope} $W_e'$};
    \draw[->,muted] (0,0) -- (0,4.1);
    \draw[->,muted] (0,0) -- (5.65,0) node[below] {$\omega$};
    \draw[dashed,muted] (0,2.5) node[left] {$\gamma$} -- (5.4,2.5);
    \draw[accent,very thick] (0.35,0.35) .. controls (0.65,1.65) and (1.55,2) .. (5.3,2.14);
  \end{scope}
\end{tikzpicture}
\par\small\raggedright
\textbf{Slope hypotheses of Theorem~\ref{cub:continuation}.}
Only the level $\gamma$ is marked on the vertical axes. The interior slope can vary above
$\gamma$ before $B_1$. It falls to its minimum at $m_i$ and rises from there to $H$.
The exterior slope increases but stays below $\gamma$. The two curvature tests
in~(i) and~(iii) are separate hypotheses.
\end{minipage}
\end{center}

Figure~\ref{fig:cub_continuation} summarizes the continuation in the proof.
Choosing the intercept $a$ locally at each $b$ avoids having to find a continuous curve of pairs
all the way from $b=1$ to $b=0$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  box/.style={draw=rulecol,fill=panelbg,rounded corners=3pt,inner sep=5pt,align=center,font=\small},
  arr/.style={-{Stealth[length=5pt]},accent,thick}
]
  \node[box] (top) at (0,3.2) {At least four zeros counted with multiplicity at $a=0,\; b=1$};
  \node[box] (mid1) at (0,1.9) {Pairs of upward crossings at $(a_j, b_j)$ with $b_j \to b_*$};
  \node[box] (mid2) at (0,0.6) {Two distinct regular zeros with $\mathcal D' \ge 0$ at one limiting pair $(a_*,
  b_*)$};
  \node[box,text width=5.6cm,align=center] (left) at (-3.6,-1.0) {$b_* > 0$ permits a smaller $b$
  (Lemma~\ref{cub:opening})};
  \node[box,text width=5.6cm,align=center] (right) at (3.6,-1.0) {$b_* = 0$ violates the affine count
  (Lemma~\ref{cub:constant})};
  \draw[arr] (top) -- (mid1);
  \draw[arr] (mid1) -- (mid2);
  \draw[arr] (mid2.south) -- ++(0,-0.35) -| (left.north);
  \draw[arr] (mid2.south) -- ++(0,-0.35) -| (right.north);
\end{tikzpicture}
\caption{Infimum-continuation argument in Theorem~\ref{cub:continuation},
where $b_*$ is the infimum of $b \in (0, 1]$ admitting a pair of upward crossings at launches $\le Y$ for some
intercept $a$.}
\label{fig:cub_continuation}
\end{figure}

\begin{proof}
\proofstep{1}{Deform the exterior while preserving local contact signs}
Keep the interior force $W$ fixed, and deform the exterior force through the two-parameter family
\[
  F_{a,b}(\omega) = a + \gamma\omega + b\bigl(W_e(\omega) - \gamma\omega\bigr),\qquad
  0 < b \le 1,
\]
allowing $a \in \R$ to vary freely. Since $F_{a,b}' < \gamma \le 2/9 < 1/4$,
the exterior force stays strictly positive up to every regular turn (by the same convexity contradiction as in
Step~1 of Proposition~\ref{cub:surface}). Moreover,
\[
  c - F_{a,b}' = b(c - W_e') + (1 - b)(c - \gamma).
\]
For any positive function $g$, the condition $(g^{-2/3})'' < 0$ is equivalent to $3g g'' > 5(g')^2$,
which is preserved under positive scaling and addition of a nonnegative constant to $g$.
Hence $F_{a,b}$ satisfies hypothesis~(iii) for every $0 < b \le 1$.

Set $\mathcal D(y,a,b) = M_{F_{a,b}}(y) - M_W(y)$. Here subscripts $a,b$ on $\mathcal D$ denote parameter
derivatives. At every third-order contact with an ordinary interior turn,
Theorem~\ref{cub:ordinary} gives $\mathcal D''' < 0$. On the continuation $x_t \ge x_H$ (when $H < \infty$),
Lemma~\ref{cub:secondzero} gives $\mathcal D'' < 0$ throughout, which immediately proves the second assertion of
the theorem (at most two matches, counted with multiplicity, on $x_t \ge x_H$). At $b = 0$,
a regular affine return requires $a > 0$: the affine solution with initial speed $p > 0$ has height $p K(t) - a
\int_0^t K(v)\,\dd v$, where $K(t) = (e^{r_+ t} - e^{r_- t})/(r_+ - r_-) > 0$ for $t > 0$ and $r_\pm = (-1 \pm
\sqrt{1 - 4\gamma})/2$. For $b = 0$ and $a > 0$, Proposition~\ref{cub:affine} likewise yields $\mathcal D''' < 0$
at every ordinary third-order contact.

\proofstep{2}{Open two upward crossings and take the infimum $b_*$}
Suppose for contradiction that at $(a, b) = (0, 1)$, $\mathcal D$ has regular roots of total multiplicity at
least $4$. Choose a finite selection of such roots with total multiplicity at least $4$.
By the second assertion already proved, at least one selected root has an ordinary interior turn; call its launch
$y_0$. Pick a ceiling $Y$ slightly larger than the largest selected launch such that a neighborhood of $Y$ still
yields regular interior returns in the same restoring interval (possible by the strict restoring and slope
hypotheses, including at $x_H$ by the proof of Lemma~\ref{cub:secondzero}).
Restrict attention to launches at most $Y$: regularity persists between any two interior launches by the
enclosing speed bounds, and between any two exterior matches because $F_{a,b} > 0$ up to the larger turn.

Advance the deformation parameter $s = -b$ and adjust $a$. By Lemma~\ref{cub:variation},
$\mathcal D_a > 0$ on every regular exterior return, and $-\mathcal D_b/\mathcal D_a = \mathcal D_s/\mathcal D_a$
equals the mean of $\gamma\omega - W_e(\omega)$ with respect to the positive exterior density.
Because $(\gamma\omega - W_e)' = \gamma - W_e' > 0$, this height function is strictly increasing.
Since $F_{a,b}'<1/4$, Lemma~\ref{flight:dirichlet} gives $t_y>0$ (its conjugated Jacobi solution dominates that
of zero coefficient by Sturm comparison~\cite{Sturm}). By Lemma~\ref{cub:variation}(b)--(c),
the mean has strictly positive launch derivative $\partial_y(\mathcal D_s/\mathcal D_a) > 0$ on every regular
exterior return. Lemma~\ref{cub:opening}(1) therefore produces, for some $b \in (0, 1)$ and some $a$,
two simple upward crossings strictly below $Y$. Let $b_* \in [0, 1)$ be the infimum of all $b \in (0,
1]$ for which some $a \in \R$ produces two upward crossings at launches $\le Y$, and choose a sequence $(a_j,
b_j)$ with $b_j \to b_*$ realizing such pairs.

\proofstep{3}{Uniform bounds on durations, energy loss, turning heights, and $a$}
At any match with $\mathcal D' \ge 0$, we have $t_i \ge t_e > 0$ by Lemma~\ref{flight:energy}.
We establish uniform upper bounds on $t_i$ and uniform lower bounds on the energy loss $y - M_W$ across all such
matches with $y \le Y$.
\begin{itemize}
  \item For an ordinary interior excursion, $n' = 1 - W/n \ge 1$ on $(0,w]$,
  giving $n(\omega) \ge \omega$ there; since $p > n$, Lemma~\ref{flight:area} gives $y - M_W > w^2$.
  \item On $[y_0, Y]$, the interior returns form a compact regular family, so $t_i$ is uniformly bounded above.
  If the ceiling $Y$ reaches or crosses $x_H$, the continuously increasing undivided turn position yields a
  regular launch in $[y_0, Y]$ turning at $x_H$, whose loss is at least $w^2$ by continuity; at any later match
  under test, $t_i > 0$ and $t_i$ decreases on the continuation (Lemma~\ref{cub:secondzero}),
  so $(y - M_W)' = 1 - e^{-t_i} > 0$ by Lemma~\ref{flight:energy}, keeping $y - M_W \ge w^2$.
  \item For launches below $y_0$, all interior turns are ordinary and bounded above by the turn $h_0 < H$ of
  $y_0$. Since $(n^2/2)' = n - W \ge -W$, the negative inverse-square-root pole gives $n(\omega) \ge
  C\omega^{1/4}$ near $0$ (with $C > 0$ independent of the launch). Since $n(w) \ge w$,
  the same inequality keeps $n \ge w/2$ on $[w, w+\delta]$ for a fixed $\delta > 0$,
  separating all turns from $w$. Above $w + \delta$,~\eqref{cub:speedbound} with $b_{\min} = \min_{[w+\delta,
  h_0]} W > 0$ and $p > n$ uniformly bounds the duration $t_i$.
\end{itemize}

Consequently, $t_e \le t_i$ is uniformly bounded above. By Lemmas~\ref{flight:response} and~\ref{flight:affine},
$z_e \le z_\gamma(t_e)$ stays uniformly bounded away from $1$. Because $y \ge y - M_W \ge w^2$,
both the launch speed and the common returning speed stay bounded away from $0$. On the exterior,
$p_\omega \le -1$ gives $h_e \le \sqrt{2Y}$, while $h_e$ is bounded away from $0$ because both speeds are at most
$\sqrt{2Y}$ and the swept area is bounded below by $w^2$. Since $h_e$ remains in a compact subinterval of $(0,
\infty)$, the positivity $F_{a,b}(h_e) > 0$ bounds $a$ from below, and the outgoing kinetic equation
$\int_0^{h_e} F_{a,b}\,\dd\omega \le Y$ bounds $a$ from above (by integrability of the pole of $W_e$).

\proofstep{4}{Regularity of the limiting launches}
Pass to a subsequence along which $a_j \to a_*$, the two launches converge, their section speeds converge,
and their exterior turning heights $h_e$ converge. Write $h = h_e$ and $F = F_{a,b}$. For some fixed $d > 0$,
the intervals $[h - d, h]$ stay in a compact subset of $(0, \infty)$ where $|F'| \le K$ uniformly.
Along the returning leg, the kinetic equation yields
\[
  n(h - u)^2 \le 2\int_{h-u}^h F(x)\,\dd x \le 2F(h) u + K u^2\qquad (0 < u \le d).
\]
If $F(h) \to 0$, then $\int_0^d \dd u / n(h - u)$ would diverge, contradicting the uniform duration bound.
Hence $F_{a_*, b_*}(h_*) > 0$ at each limiting exterior turn. To exclude an earlier rest on the limiting
exterior, apply $z_e(t) \le z_\gamma(t)$ at \emph{every} partial duration $t \le t_e$: since $z_\gamma(t)$ stays
uniformly below $1$ and $p_\omega \le -1$, a fixed constant $c_0 > 0$ gives
\[
  n(\omega) = p(\omega)\,\frac{1 - z_e(t)}{1 + z_e(t)} \ge c_0 p(\omega) \ge c_0(h - \omega).
\]
Thus on either side of the limiting turn, the ordinary elapsed-time flow from rest crosses a nearby lower height
transversely, from which both energy equations have uniformly positive speeds down to the section; continuous
dependence (using $\sqrt{\omega}$ near $0$ as in Lemma~\ref{flight:regular}) yields regular limiting exterior
passages.

On the fixed interior, any limit in $[y_0, Y]$ is regular by the enclosing speed bounds (using undivided position
at $x_H$). For a limit below $y_0$, extract convergent turning heights in $[w + \delta, h_0]$,
where $W \ge b_{\min} > 0$; the bounds of Step~3 (together with $n(\omega) \ge n(0)$ up to $w$) keep both speeds
uniformly positive away from the turn, again producing regular limiting passages.
(Note that no bound on individual undivided half-times was inferred from the bound on their signed sum.)

\proofstep{5}{Convergence of launch derivatives down to $b = 0$}
Around each regular limiting excursion, fix a small height $\eta > 0$ below its turn.
On $0 \le r = \sqrt{\omega} \le \sqrt{\eta}$, the regularized coefficient
\[
  2r F_{a,b}(r^2) = 2ar + 2(1 - b)\gamma r^3 + 2b\,r W_e(r^2)
\]
extends analytically in $(r, a, b)$, including across $b = 0$, while the limiting speeds at $\eta$ are separated
from $0$. By Lemma~\ref{flight:regular}, the energy transfers on both short legs are jointly analytic in $(a, b,
\text{energy})$ down to $b = 0$. The return from $\eta$ to itself is smooth in these variables by ordinary flow
through a regular turn and transversality at $\eta$, so the composed return map has three jointly continuous
launch derivatives down to $b = 0$. The same applies to the fixed interior (using undivided time near $x_H$,
even for a turn at $x_H$). Hence $\mathcal D, \mathcal D_y, \mathcal D_{yy},
\mathcal D_{yyy}$ converge locally at both limits, and for $b_* > 0$ the mixed derivatives of
Lemma~\ref{cub:opening} are continuous as well.

\proofstep{6}{Separation of limits and contradiction}
At each limiting launch we have $\mathcal D = 0$ and $\mathcal D' \ge 0$.
By Step~1 and the noncoalescence clause of Lemma~\ref{cub:opening}, the two limits are distinct. If $b_* > 0$,
then Lemma~\ref{cub:opening}(2)--(3) (which handles the case where the larger limit lies on the ceiling $Y$,
since $\mathcal D_a > 0$ and $\partial_y(\mathcal D_s/\mathcal D_a) > 0$ hold on the entire regular interval
between them) produces two simple upward crossings at launches $\le Y$ for some smaller positive $b < b_*$,
contradicting the definition of $b_*$. If $b_* = 0$, then regularity of the limiting affine exterior forces $a_*
> 0$ (Step~1), and the two distinct regular limits with $\mathcal D = 0$,
$\mathcal D' \ge 0$ contradict Lemma~\ref{cub:constant}. This proves the theorem.
\end{proof}


\section{Extremal selection at fixed quadratic part}\label{sec:extremal}

\subsection*{Overview and normalized setup}

In the theory of rotated vector fields introduced by Duff~\cite{Duff} and developed for planar quadratic systems
by Ye~\cite{Ye} and Perko~\cite{PerkoBook,Perko,PerkoMultiple}, varying a rotation parameter can move neighboring
cycles monotonically toward a multiple cycle. For a quadratic field with four hyperbolic limit cycles around one
strong attracting focus, a rotation can change the homogeneous quadratic part and can lose the real directions at
infinity needed for the oblique projections in Part~III. Theorem~\ref{ext:contact} selects a regular multiple
cycle while holding the homogeneous quadratic coefficients $(q,C)$ fixed.
The sign of its third return derivative will contradict the single-orbit theorem in Section~16.
We take the supremum $\bar e$ of the linear coefficient $e$ over all normalized fields~\eqref{ext:eq} in the
strict parameter domain~\eqref{ext:strict} that have at least four hyperbolic cycles around a strong attracting
focus in $y>0$.

The fourth outward sign change of the forward return displacement $D$ is downwards,
so its orbit has multiplier at most one. Lemmas~\ref{ext:pair}--\ref{ext:coefflimit} use this orbit to bound
$\beta/\theta$ from below and identify the possible limiting equilibria.
A lower bound on $e$ bounds the coefficients by~\eqref{ext:I}. The local multiplicity bound of
Lemma~\ref{ext:weaklocal} keeps the fourth orbit from collapsing into the focus.
Poincar\'e compactification then gives a regular limit of this orbit,
excluding escape to infinity and degeneration into a singular graphic (Lemma~\ref{ext:compact}).

At $e=\bar e$, zero trace would let us decrease $j$, split all regular double cycles and create a small Hopf
cycle (Lemma~\ref{ext:boundary}). This argument needs only the single-match conclusions of
Lemmas~\ref{ext:weakregular}(i) and~\ref{ext:weakreturn}(i). The global count in Lemma~\ref{ext:weakregular}(ii)
is used for nonmaximizing sequences and in Section~11. At negative trace,
all four units of multiplicity survive on regular orbits. Lemmas~\ref{ext:variation} and~\ref{ext:rescale} give a
second direction of variation, along which $e$ increases. The ratio of the displacement variation in this
direction to that in $j$ decreases strictly from one neutral orbit to the next.
Unless some orbit has $D=D'=D''=0$ and $D'''\le0$, Lemma~\ref{ext:unfold} recovers four hyperbolic cycles at
$e\ge\bar e$. A further small increase in $e$ contradicts the supremum.

\medskip
\noindent\textbf{Normalized family and parameter notation.}
Write $t=(1+2q)^{-1}$ and use $\tau$ for physical time. Here $P,Q$ are the coordinate velocities.
We use $D=P_{\mathrm{ret}}-\mathrm{id}$ for the displacement of the forward physical return $P_{\mathrm{ret}}$.
Throughout this section we study the normalized planar quadratic vector field $X=(P,Q)$ given by
\begin{equation}\label{ext:eq}
 \dot x = P = qx^2 + (1-A+y)x + Cy^2 + ey + j,\qquad
 \dot y = Q = xy + At.
\end{equation}
We set
\begin{align*}
 k &= 1-q, & \gamma &= q(1+q)t^2, & \theta &= C + \gamma/k,\\
 R(y) &= P(-At/y,y), & \alpha &= -R(A)/(1+A), & \beta &= R(-1)/(1+A),
\end{align*}
with $A>0$, and introduce the fractional position variables
\[
 p = \frac{A}{1+A},\qquad
 p_* = \frac{2(1+k)}{5},\qquad
 f(z) = \frac{(1-z)(k-z)}{k}.
\]
The fixed quadratic coefficients for the extremal selection satisfy
\begin{equation}\label{ext:angular}
 0 < q < \frac{1}{3},\qquad C \neq 0,\qquad \theta > 0,
\end{equation}
and the strict coefficient inequalities defining the selection domain are
\begin{equation}\label{ext:strict}
 \alpha > 0,\qquad \beta > \theta,\qquad p > p_*,\qquad \ell := \frac{\theta}{\beta} > f(p).
\end{equation}
For fixed $q,C$ as in~\eqref{ext:angular}, let $\mathcal A(q,C)$ consist of all triples
$(A,e,j)$ with $A>0$ satisfying~\eqref{ext:strict} for which~\eqref{ext:eq} has at least
four hyperbolic limit cycles in $y>0$ around the same strong attracting focus.
When this class is nonempty, set
\[
  \bar e=\bar e(q,C)=\sup\{e:(A,e,j)\in\mathcal A(q,C)\}.
\]
It is finite. Indeed $p>p_*>2/3$ gives $A>2$, and
$C+(1+q)t^2=\theta+(1+q)t^2(1-q/k)>0$. Thus
$e=(1-A)(C+(1+q)t^2)-\beta-\alpha<0$ by~\eqref{ext:interpolate}.

Some comparison lemmas and the local weak-focus analysis below allow a wider range
of $q,k$, as specified in their statements.

\subsection{Equal heights and two divided differences}

For $y>0$, write $z=y/(1+y)\in(0,1)$ and define the damping factor $h$ and mechanical height $\omega$ by
\[
 h(y) = \frac{(y-A)(1+y)}{y},\qquad \omega(A)=0,\qquad \omega_y = h(y)y^{-1-q}.
\]
As $y$ moves away from $A$ on either side, $\omega(y)$ increases strictly.
Passing to the fractional coordinate $z$ gives
\begin{equation}\label{ext:height}
 \omega_z = (1+A)(z-p)w(z),\qquad w(z) = z^{k-3}(1-z)^{-1-k}.
\end{equation}
For $0<k\le 2$, both wings $0<y<A$ and $y>A$ extend to infinite height.
Throughout this subsection we compare equal-height pairs for arbitrary $A>0$,
with $k$ in the range specified by each lemma. We write $0<l<A<r$ for the two ordinates at a common positive
height $\omega(l)=\omega(r)>0$, and $0<v<p<u<1$ for their corresponding fractions $z=y/(1+y)$.

\begin{lemma}[Position of equal-height pairs]\label{ext:pair}
Let $k>0$, $0<b<\min(k,1)$, $c=1+k-b$, $P_0=bc/k$, and $\sigma=2c/3$. Put
\[
 U(z) = (P_0-z)\left(\frac{z}{1-z}\right)^k,\qquad H(z) = z^2(c-z).
\]
In this lemma, when the argument is a fraction $z$, we write $\omega(z)$ for the height at ordinate $z/(1-z)$.
For pairs $0<a<b<d<1$ with $U(a)=U(d)$, the mean of $z$ with weight $w$ on $[a,d]$ has strictly negative
derivative with respect to the drop from the maximum of $U$ whenever this mean lies below $b$. If $b\le\sigma$,
the mean is always below $b$. Consequently, on the common open height interval the following hold:
\begin{enumerate}
 \item If $p<b$, every zero of $U(v)-U(u)$ is simple with positive height derivative.
 \item If $p\ge b$ and $b\le\sigma$, then $U(v)>U(u)$.
 \item If $p=b>\sigma$, then $U(u)-U(v)$ starts positive and has at most one zero,
 which is a simple downward crossing.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $0<b<\min(k,1)$, we have $P_0-b=b(1-b)/k>0$, $1-P_0=(k-b)(1-b)/k>0$, and $c-1=k-b>0$, so $b<P_0<1<c$.
Direct differentiation yields
\[
 U_z(z) = -(z-b)w(z)H(z).
\]
Thus $U$ attains a strict maximum at $b$ and vanishes at $P_0$, so every equal-value pair satisfies $0<a<b<d<P_0$.

Introduce the increasing separation parameter $s=-\log\bigl(U(a)/U(b)\bigr)>0$.
Dividing the logarithmic derivatives of $H$ and $U$ shows that the derivative of $\log\bigl(H(d)/H(a)\bigr)$ with
respect to $s$ equals the value at $a$ minus the value at $d$ of
\begin{equation}\label{ext:logH}
 3\,\frac{\sigma-z}{b-z}\,\frac{(1-z)(P_0-z)}{(c-z)^2}.
\end{equation}
On $(0,P_0)$, the last fraction is the product of the two positive strictly decreasing ratios $(1-z)/(c-z)$ and
$(P_0-z)/(c-z)$, hence is positive and strictly decreasing. If $b\le\sigma$,
$(\sigma-z)/(b-z)$ is at least $1$ for $z<b$ and at most $1$ for $z>b$,
so the $s$-derivative of $\log\bigl(H(d)/H(a)\bigr)$ is strictly positive throughout.
Therefore $\mathcal H := H(d)/H(a)$ increases strictly from $1$. If instead $b>\sigma$,
then~\eqref{ext:logH} is smaller at $a$ than at $d$ while $a\ge\sigma$, so $\mathcal H$ initially decreases.
Once $a<\sigma$, the left value in~\eqref{ext:logH} is positive and strictly increasing as $a$ decreases,
while the right value is positive and strictly decreasing as $d$ increases.
Since $\mathcal H\to\infty$ as $a\to 0^+$, the ratio $\mathcal H$ first decreases strictly below $1$ and then
increases strictly, crossing $1$ strictly upwards.

Set $m=\int_a^d w(z)\,\dd z$ and $m_1=\int_a^d (z-b)w(z)\,\dd z$. Because $U(a)=U(d)$ implies $(b-a)w(a)H(a)(-\dd
a) = (d-b)w(d)H(d)\,\dd d$, differentiating the two endpoints gives
\[
 \frac{\dd m_1}{\dd m} = \frac{1-\mathcal H}{1/(d-b)+\mathcal H/(b-a)}.
\]
Whenever this derivative is negative, we have $\mathcal H>1$, so $\mathcal H$ and both distances $d-b$ and $b-a$
are strictly increasing with separation; the right-hand side decreases strictly in each of these three variables,
hence decreases strictly wherever it is negative. Moreover, any interval where $\dd m_1/\dd m\ge 0$ precedes the
region where it is negative. Because $m_1/m$ is the average of $\dd m_1/\dd m$ over mass increments starting from
$m=0$, this average decreases with strictly negative derivative whenever $m_1/m<0$. In particular,
for $b\le\sigma$ we always have $m_1/m<0$, whereas for $b>\sigma$ the integral $m_1$ initially increases and then
decreases strictly.

By~\eqref{ext:height}, the right minus left height on equal-$U$ pairs is
\[
 \omega(d)-\omega(a) = (1+A)\bigl(m_1 + (b-p)m\bigr).
\]
At any zero of this height difference with $p<b$, we have $m_1/m = p-b < 0$,
so $m_1/m$ has strictly negative derivative in separation, and hence so does $\omega(d)-\omega(a) =
(1+A)m\bigl(m_1/m + (b-p)\bigr)$. To translate this to equal-height pairs $(v,u)$,
hold the left endpoint $a=v$ fixed and move the right endpoint from $d$ to the equal-height partner $u$.
Near a coincidence $u=d$, the endpoints straddle both $p$ and $b$, so $\omega_z(d)>0$ and $U_z(d)<0$.
Differentiating $U(u)-U(v)=U(u)-U(d)$ at $u=d$ multiplies the separation derivative of $\omega(d)-\omega(a)$ by
$-U_z(d)/\omega_z(d)>0$. Since the common height increases strictly with separation at $a=v<p$,
the height derivative of $U(v)-U(u)$ at every zero is strictly positive, proving~(1).

When $p\ge b$, for any equal-height pair $(v,u)$ one of three cases occurs: $v\ge b$ (so $U(v)>U(u)$ because $U$
decreases strictly on $[b,1)$), or $v<b$ with the equal-$U$ partner $d\le p$ (so $d\le p<u$ and again
$U(u)<U(d)=U(v)$), or $v<b$ and $d>p$, in which case, with $a=v$, $\sgn\bigl(U(u)-U(v)\bigr) =
\sgn\bigl(\omega(d)-\omega(a)\bigr)$ because $U$ decreases on $(p,1)$ and $\omega$ increases on $(p,1)$.
If $b\le\sigma$, then $m_1<0$ and $b-p\le 0$, so $\omega(d)-\omega(a)<0$ in the third case as well,
establishing~(2). Finally, if $p=b>\sigma$, then every equal-height pair has $v<b<u$ and $d>b=p$,
so only the third case occurs. Because $m_1$ starts positive, increases, and then decreases strictly,
$U(u)-U(v)$ starts positive and can have at most one zero, which must be a simple downward crossing. This proves~(3).
\end{proof}

\begin{lemma}[Ratio of paired differences]\label{ext:mean}
Let $0<k<2$ and put $S(y)=y^k$, $J(y)=S(y)/(1+y)$, and $\psi(y)=S(y)/(y-A)$. On equal-height pairs $0<l<A<r$, define
\[
 \mathcal J = \frac{J(r)-J(l)}{S(r)-S(l)},\qquad
 \mathcal T = \frac{\psi(r)-\psi(l)}{S(r)-S(l)}.
\]
Then $\mathcal T>0$ and $\mathcal T'<0$, with derivatives taken with respect to height $\omega$.
For $k\ge 2/3$ and $p\le k$, we have $\mathcal J>0$, with the sole exception $p=k=2/3$,
where $\mathcal J\equiv 0$. At any height where $\mathcal J>0$,
\begin{equation}\label{ext:Ddrop}
 \mathcal J < f(p) \quad\text{or}\quad p\le p_*
 \qquad\Longrightarrow\qquad \mathcal J' < 0.
\end{equation}
\end{lemma}

\begin{proof}
Divide numerator and denominator of $\mathcal T$ by $S(r)$:
\[
 \mathcal T = \frac{\frac{1}{r-A} + \frac{S(l)/S(r)}{A-l}}{1 - S(l)/S(r)}.
\]
As the common height increases, $r$ increases and $l$ decreases, so both positive summands in the numerator
strictly decrease while the denominator strictly increases; hence $\mathcal T>0$ and $\mathcal T'<0$.

Next consider the sign of $\mathcal J$. If $k\ge 1$, then $J$ increases strictly on $(0,\infty)$,
so $\mathcal J>0$. Suppose $2/3\le k<1$. Then $J'(y) = (1-k)y^{k-1}(A_m-y)/(1+y)^2$,
where $A_m = k/(1-k)$ is the unique maximizer of $J$ (corresponding to $p=k$). At $A=A_m$, using $q=1-k$ we obtain
\[
 J_\omega(y) = \frac{J'(y)}{\omega_y(y)} = -\frac{q y^2}{(1+y)^3}.
\]
On any pair $0<l_0<A_m<r_0$ with $J(l_0)=J(r_0)$, the identity $(1+l_0)/(1+r_0)=(l_0/r_0)^k$ gives
\[
 \frac{|J_\omega(l_0)|}{|J_\omega(r_0)|} = \left(\frac{l_0}{r_0}\right)^{2-3k} \ge 1,
\]
with strict inequality whenever $k>2/3$. Equivalently, $|\dd\omega/\dd J|$ is at least as large at $r_0$ as at
$l_0$; integrating in the drop $J(A_m)-J$ yields $\omega(r_0)\ge\omega(l_0)$, strictly when $k>2/3$. Moreover,
since $\partial_A \omega_y(y) = -(1+y)y^{-2-q} < 0$, decreasing $A$ strictly increases $\omega(r_0)-\omega(l_0) =
\int_{l_0}^{r_0}\omega_y(y)\,\dd y$ for any fixed pair $l_0<r_0$. For any $A\le A_m$ and any equal-height pair
$l<A<r$, compare $r$ with the equal-$J$ right partner $r_0>A_m$ of $l$. If $r\le A_m$,
strict increase of $J$ on $(0,A_m]$ gives $J(r)>J(l)$. If $r>A_m$, then $\omega(r)=\omega(l)\le\omega(r_0)$,
so $r\le r_0$ and hence $J(r)\ge J(r_0)=J(l)$, with equality only when $A=A_m$ and $k=2/3$,
in which case $\omega(r_0)=\omega(l_0)$ identically and $\mathcal J\equiv 0$.

Finally, observe that $\dd J/\dd S = f(z)$ with $z=y/(1+y)$. At any height where $d_0 := \mathcal J > 0$,
the mean value theorem gives $0<d_0<1$ because $f(z)<1$ on $(0,1)$. Since $f$ decreases strictly from $1$ to $0$
on $[0,\min(k,1)]$, there is a unique $b\in(0,\min(k,1))$ with $f(b)=d_0$.
Writing $P_0=1-d_0=bc/k$ with $c=1+k-b$, the function
\[
 U(z) := J(y)-d_0 S(y) = (P_0-z)\left(\frac{z}{1-z}\right)^k
\]
has precisely the form in Lemma~\ref{ext:pair}, and the tested equal-height pair satisfies $U(v)=U(u)$.
If $d_0<f(p)$, then $p<b$ by the monotonicity of $f$ on $(0,\min(k,1))$. If instead $p\le p_*$ and $b\le p$, then
\[
 b \le p \le p_* = \frac{2(1+k)}{5} \implies 3b \le 2(1+k-b) = 2c \implies b\le \sigma,
\]
which by Lemma~\ref{ext:pair}(2) would force $U(v)>U(u)$, contradicting $U(v)=U(u)$.
Thus $p<b$ in both cases of~\eqref{ext:Ddrop}. By Lemma~\ref{ext:pair}(1),
the height derivative of $U(v)-U(u) = -(S(r)-S(l))(\mathcal J-d_0)$ is strictly positive at the test height,
whence $\mathcal J'<0$.
\end{proof}

\begin{lemma}[Distance between paired positions]\label{ext:distance}
Let $1/2<k<3/2$, $p>p_*$, and $\alpha,\beta,\theta>0$. Suppose that the function
\[
 -\theta + \beta\mathcal J + \alpha\mathcal T
\]
has a zero with nonnegative height derivative. Put $D_m = 4(1+k-p)^3/27$. Then
\begin{equation}\label{ext:distbound}
 \frac{\beta}{1+A} > \frac{\min(k,1)\,\theta}{D_m}.
\end{equation}
If in addition $p<k<1$, then
\[
 \beta + \alpha < \frac{k\theta(1+A)}{k-p}.
\]
\end{lemma}

\begin{proof}
Multiply $-\theta+\beta\mathcal J+\alpha\mathcal T$ by $S(r)-S(l)>0$ and differentiate with respect to $\omega$
at the zero. Using $\omega_z = (1+A)(z-p)w(z)$ and $S'(y)=k y^{k-1}$,
the rates of increase of $S(r)$ and decrease of $S(l)$ with respect to $\omega$ are $k(1-p)$ times
\[
 a = \frac{u^2}{u-p} > 0,\qquad b = \frac{v^2}{p-v} > 0,
\]
respectively. Denoting $(a,b)$-weighted averages by bars, the nonnegative derivative at the zero gives
\[
 \theta \le \beta\bar f + \alpha\bar g,\qquad
 g(y) := \frac{\dd\psi}{\dd S} = \frac{(1-1/k)y - A}{(y-A)^2}.
\]
If $k\le 1$, then $g(y)<0$ for all $y>0$ with $y\ne A$, so $\bar g<0$ and hence $\beta\bar f > \theta$. If $k>1$,
then $g(l)<0$ and $g(r) < (1-1/k)/(r-A)$; since $\mathcal J>0$ by Lemma~\ref{ext:mean} (as $k>1$ makes $J$
strictly increasing), the zero equation yields
\[
 \frac{1}{r-A} < \frac{\psi(r)-\psi(l)}{S(r)-S(l)} = \mathcal T < \frac{\theta}{\alpha},
\]
so $\alpha\bar g < (1-1/k)\theta$ and therefore $\beta\bar f > \theta/k$. In either case,
\[
 \beta k\bar f > \min(k,1)\,\theta.
\]

Put $c_0 = 1+k-p$. Direct algebraic subtraction gives
\[
 k\bigl(\bar f - f(p)\bigr) = \frac{v^2(c_0-v) - u^2(c_0-u)}{a+b}.
\]
Because $p>p_* = 2(1+k)/5$, we have $2c_0/3 < p$ and $2p > 2p_* > 6/5 > 1$.
The cubic $z^2(c_0-z)$ attains its maximum $D_m = 4c_0^3/27$ at $2c_0/3$ and decreases strictly on $[p,1]$ to
$k-p$, so $D_m > k-p$ and $v^2(c_0-v) - u^2(c_0-u) \le D_m - (k-p)$. Moreover,
$a - 1/(1-p) = (1-u)\bigl(p-(1-p)u\bigr)/\bigl((u-p)(1-p)\bigr) > 0$ since $u<1$ and $p>1-p$.
Hence $a+b > a > 1/(1-p)$, and therefore
\[
 k\bar f \le (1-p)(k-p) + \frac{D_m-(k-p)}{a+b} < (1-p)D_m = \frac{D_m}{1+A}.
\]
Combining this with $\beta k\bar f > \min(k,1)\theta$ proves~\eqref{ext:distbound}.

Now assume $p<k<1$. Since $p>p_*=2(1+k)/5$, we automatically have $k>2/3$. At the zero,
$\mathcal T'<0$ forces $\mathcal J'>0$, so Lemma~\ref{ext:mean} implies $f(p)\le\mathcal J$. On the other hand,
$J(r)-J(l) = \frac{S(r)}{1+r}-\frac{S(l)}{1+l} < \frac{S(r)-S(l)}{1+r}$,
so $0<f(p)\le\mathcal J < 1/(1+r) = 1-u$. Rearranging $(1-p)(k-p)/k < 1/(1+r)$ yields
\[
 1+r < \frac{k}{(1-p)(k-p)} = \frac{k(1+A)}{k-p},\qquad
 r-A < \frac{A}{k-p}.
\]
Using $\mathcal J\ge f(p)$ and $\mathcal T > 1/(r-A) > (k-p)/A$ in the zero equation $\beta\mathcal J +
\alpha\mathcal T = \theta$ gives
\[
 \beta < \frac{\theta}{f(p)},\qquad
 \alpha < \frac{A}{k-p}\bigl(\theta - \beta f(p)\bigr).
\]
Since $Af(p)/(k-p) = p/k < 1$, we obtain
\[
 \beta + \alpha < \frac{A\theta}{k-p} + \beta\left(1-\frac{p}{k}\right)
 < \frac{A\theta}{k-p} + \frac{\theta}{f(p)}\,\frac{k-p}{k}
 = \frac{k\theta(1+A)}{k-p}. \qedhere
\]
\end{proof}

\subsection{Normalized excursions and coefficient limits}

We now connect the normalized quadratic vector field~\eqref{ext:eq} to pairs of damped mechanical excursions via
the excursion calculus of Lemmas~\ref{flight:area}--\ref{flight:regular} and establish uniform a priori bounds
along sequences with four hyperbolic cycles.

\begin{lemma}[The normalized field and its two excursions]\label{ext:fold}
In~\eqref{ext:eq}, let $A>0$ and $q\notin\{-1,-1/2,0,1\}$, with no restrictions on $\alpha,\beta$.
Write $X=(P,Q)$. Then for all $y\neq 0$,
\begin{align}
 R(y) &= Cy^2 + ey + j - At + \frac{(A-1)At}{y} + \frac{qA^2t^2}{y^2}, \label{ext:R}\\
 \diver X &= (1+2q)\frac{\dot y}{y} + h(y), \label{ext:div}\\
 e &= \bigl(C+(1+q)t^2\bigr)(1-A) - \beta - \alpha, \notag\\
 j &= (1+A)\beta - q(At)^2 + A^2t - C + e. \label{ext:interpolate}
\end{align}
On the exterior wing $y>A$ and the interior wing $0<y<A$, set $v_0 = y^{-q}(x+At/y)$ and $\dd s =
-h(y)\,\dd\tau$. Then $\omega_s = -v_0$ and $\omega_{ss}+\omega_s+W(\omega)=0$, where
\begin{align}
 F(y) &= -\frac{y^k}{k} + \frac{(1-A)y^{-q}}{q} - \frac{A y^{-1-q}}{1+q}, \qquad \omega = F(A)-F(y), \label{ext:F}\\
 W &= -\frac{y^{-q}R(y)}{h(y)} = -\gamma F(y) + y^k\!\left(-\theta + \frac{\beta}{1+y} +
 \frac{\alpha}{y-A}\right). \label{ext:W}
\end{align}
Every periodic orbit in $y>0$ crosses $y=A$ transversely twice and determines two regular excursions from the
descending crossing, each with an ordinary turn. Its logarithmic multiplier in forward physical time equals the
exterior duration minus the interior duration. Under~\eqref{ext:angular} and the weak inequalities corresponding
to~\eqref{ext:strict}, the exterior force satisfies
\begin{equation}\label{ext:exteriorslope}
 W_e'(\omega) < \gamma < \frac{1}{4} \qquad (\omega>0).
\end{equation}
\end{lemma}

\begin{proof}
Direct substitution of $x=-At/y$ into $P$ yields~\eqref{ext:R}, and direct differentiation
yields~\eqref{ext:div}. Interpolating $R(y)$ at $y=-1$ and $y=A$ using $\alpha=-R(A)/(1+A)$ and
$\beta=R(-1)/(1+A)$ gives~\eqref{ext:interpolate}, and partial-fraction decomposition of $-y^{-q}R(y)/h(y)$
produces~\eqref{ext:W}. Differentiating along orbits of~\eqref{ext:eq} gives
\[
 \dot y = y^{1+q}v_0,\qquad \dot v_0 = h(y)v_0 + y^{-q}R(y),\qquad \dot\omega = h(y)v_0,
\]
which transforms to $\omega_s = -v_0$ and $\omega_{ss}+\omega_s+W(\omega)=0$ in the clock $\dd s = -h(y)\,\dd\tau$.

By~\eqref{ext:div}, the Dulac rescaling $y^{-1-2q}X$ has divergence $y^{-1-2q}h(y)$. By Green's theorem,
its integral over the periodic disk bounded by any periodic orbit in $y>0$ vanishes,
so the disk must contain interior points on both sides of the line $y=A$.
Because $\omega$ has a nondegenerate minimum at $y=A$, the signed difference $y-A$ is analytic in
$\pm\sqrt\omega$ with nonzero linear term, and this persists smoothly for nearby parameters.
Consequently $\sqrt\omega\,W(\omega)$ extends analytically in $\sqrt\omega$ on each wing,
with limit at $\omega=0$ equal to a positive multiple of $\alpha$ on the exterior and the negative of that
multiple on the interior. By Lemma~\ref{geom:disk}, the periodic orbit crosses $y=A$ transversely twice and
reaches ordinary extrema on both wings. Hence Lemma~\ref{flight:regular} applies to both flights (even as
$\alpha$ passes through zero at a regular orbit). Both flights launch on the descending section $y=A$,
$v_0<0$: on the exterior $y>A$ we have $h>0$, so the mechanical clock $s$ runs backwards relative to physical
time $\tau$, whereas on the interior $0<y<A$ we have $h<0$ and $s$ runs forwards.
Integrating~\eqref{ext:div} over one physical period therefore shows that the logarithmic multiplier $\oint
\diver X\,\dd\tau = \oint h(y)\,\dd\tau$ equals the exterior duration minus the interior duration.

For~\eqref{ext:exteriorslope}, note that $\dd\bigl(y^k/(1+y)\bigr)/\dd(y^k) = f(z)$.
Under~\eqref{ext:angular} and the weak form of~\eqref{ext:strict}, we have $0<q<1/3$ (so $k>2/3$ and
$\gamma=(1-t^2)/4<1/4$) and $f(z)<\ell$ for all $z>p$ because $f$ decreases strictly on $(0,k)$ and is
nonpositive on $[k,1)$. Moreover, $y^k/(y-A)$ decreases strictly on $y>A$. In~\eqref{ext:W},
the term $-\gamma F(y) = \gamma(\omega-F(A))$ has constant slope $\gamma$ in $\omega$,
while the remaining terms have strictly negative combined derivative in $\omega$ for all $\omega>0$.
\certref{cert_05_extremal.py}{verify_normalized_field_and_excursions}
  {Substitute the coefficients~\eqref{ext:interpolate} into~\eqref{ext:eq} and cancel the factor $y^{-q}$ in the
  force. The rational identities require only nonzero denominators.}
  {The checks give~\eqref{ext:R}, $R(-1)=(1+A)\beta$, $R(A)=-(1+A)\alpha$, the nullcline trace and determinant,
  and identities~\eqref{ext:div} and~\eqref{ext:W}. The exterior slope bound follows from monotonicity above.}
\end{proof}

\begin{lemma}[Coefficient limits at four cycles]\label{ext:coefflimit}
Fix $q,C$ satisfying~\eqref{ext:angular}. Consider a sequence of fields~\eqref{ext:eq} with $A>0$
satisfying~\eqref{ext:strict} and with uniformly bounded $A,\alpha,\beta$,
such that each field has at least four hyperbolic cycles surrounding a single strong attracting focus in $y>0$.
Pass to a subsequence along which $(A,\alpha,\beta)$ converge. Then in the limit we have $\beta>\theta$, $e<0$,
and $R'(A)<0$. There is a unique equilibrium of positive determinant in $y>0$,
located at an ordinate $y_0\le A$; it has strictly negative trace unless $\alpha=0$,
in which case $y_0=A$ and the trace vanishes. All other equilibria in $y\ge 0$ have strictly positive trace.
If $\alpha>0$ and a periodic orbit of multiplier at most one surrounds the limiting equilibrium at $y_0$,
then~\eqref{ext:strict} holds strictly in the limit.
\end{lemma}

\begin{proof}
In each field of the sequence, select a hyperbolic cycle enclosing at least three other hyperbolic cycles,
and order the sign changes of the outward radial displacement on the closed radial interval from the strong sink
up to the selected cycle. By analyticity at both endpoints and nonzero trace at the sink,
there are finitely many zeros on this interval, and by the four hyperbolic cycles and Lemma~\ref{geom:disk} there
are at least four sign changes. Because the displacement starts negative at the strong attracting focus,
the fourth sign change is necessarily downwards (from positive to negative,
even if additional periodic zeros intervene), so the corresponding orbit has multiplier at most one (including
when its zero has odd order greater than one).

The negative trace places the focus strictly below $y=A$, while $R(A)=-(1+A)\alpha<0$.
By Lemma~\ref{geom:mechlemma}, $R(y)<0$ throughout $[A,r_{\max}]$ up to the upper turn $r_{\max}$,
so $W_e(\omega)>0$ on the exterior flight. At equal heights, the force difference $W_e-W_i$ starts strictly
positive as $\omega\to 0^+$ because of the opposite signs on the two wings of the pole term $\alpha y^k/(y-A)$
in~\eqref{ext:W}. If $W_e-W_i$ had no zero with nonnegative height derivative,
then it would either stay strictly positive (precluding a match by Lemma~\ref{flight:area}) or switch sign once
downwards; in the latter case~\eqref{ext:exteriorslope} and Lemma~\ref{flight:duration} would give strictly
longer exterior than interior duration, contradicting that the multiplier is at most one.
Hence $W_e-W_i$ must have a zero with nonnegative height derivative. By~\eqref{ext:W},
\[
 W_e(\omega) - W_i(\omega) = \bigl(S(r)-S(l)\bigr)\bigl(-\theta + \beta\mathcal J + \alpha\mathcal T\bigr),
\]
so Lemma~\ref{ext:distance} applies to the bracketed factor. Since $p>p_*$ and $2/3<k<1$,
we have $1+k-p < 1+k-p_* = 3(1+k)/5 < 6/5$, hence $D_m = 4(1+k-p)^3/27 < 32/125$.
Passing to the limit in~\eqref{ext:distbound} gives
\begin{equation}\label{ext:beta}
 \beta \ge (1+A)\,\frac{125k}{32}\,\theta > (1+A)\theta > \theta,
\end{equation}
because $125k/32 > 125/48 > 1$.

In the limit we retain $p\ge p_* > 2/3$, so $A>2$. Moreover,
\[
 C + (1+q)t^2 = \theta + (1+q)t^2\left(1-\frac{q}{k}\right) > 0
\]
since $\theta>0$ and $q<1/3<k$. Equation~\eqref{ext:interpolate} therefore gives $e<0$. For the sign of $R'(A)$,
if $C<0$ then every term of $R'(y)=2Cy+e-(A-1)At/y^2-2qA^2t^2/y^3$ is negative on $y>0$,
so $R'(y)<0$ on $(0,\infty)$. If $C>0$, then $R''(y)>0$ on $(0,\infty)$,
and using~\eqref{ext:interpolate} with $A>2$ and $\alpha\ge 0$ gives
\[
 2CA + e = (1+A)C + (1+q)t^2(1-A) - \beta - \alpha < (1+A)\theta - \beta < 0,
\]
where we used $C<\theta$ and~\eqref{ext:beta}; hence again $R'(A)<0$.

Since $R(0+)=+\infty$ and $R(A)=-(1+A)\alpha\le 0$, and since $R'(y)<0$ on $(0,A]$ in both cases $C<0$ and $C>0$
(by $R''>0$ when $C>0$), there is a unique zero $y_0\in(0,A]$ of $R$, and it is simple with $R'(y_0)<0$.
Any other zero of $R$ in $y>0$ must occur strictly above $A$ with $R'(y)>0$ (when $C>0$,
after the unique minimum of $R$). On the nullcline $Q=0$ (i.e., $x=-At/y$),
direct Jacobian computation gives $\det DX = -yR'(y)$ and $\tr DX = h(y)$; moreover,
the line $y=0$ is everywhere transverse since $Q|_{y=0}=At>0$. Thus $y_0\le A$ is the unique positive-determinant
equilibrium in $y>0$, its trace $h(y_0)$ is strictly negative unless $\alpha=0$ (in which case $y_0=A$ and
$h(A)=0$), and every other equilibrium in $y\ge 0$ lies in $y>A$ and hence has strictly positive trace $h(y)>0$.
The same argument shows uniqueness of the positive-determinant equilibrium in each field of the sequence,
and simplicity of $y_0$ implies that the foci converge to the limiting equilibrium at $y_0$.

Finally, suppose $\alpha>0$ and a periodic orbit of multiplier at most one surrounds the limiting equilibrium at
$y_0$. We already have $\beta>\theta$ by~\eqref{ext:beta}. If either $p=p_*$ or $\ell=f(p)$,
then $p<k$ (for $p=p_*$ because $k>2/3$, and for $\ell=f(p)$ because $\ell>0$). By Lemma~\ref{ext:mean},
$\mathcal J>0$ at all positive heights. At any zero of $W_e-W_i$, the condition $\alpha>0$ forces $\mathcal J <
\ell \le f(p)$ (in the case $\ell=f(p)$), while $p=p_*$ triggers the second clause of~\eqref{ext:Ddrop}.
In either case~\eqref{ext:Ddrop} yields $\mathcal J'<0$, and together with $\mathcal T'<0$ this forces every zero
of $W_e-W_i$ to be a strict downward crossing. As shown above, a periodic orbit of multiplier at most one is then
impossible. Hence both $p>p_*$ and $\ell>f(p)$ hold strictly.
\certref{cert_05_extremal.py}{verify_normalized_field_and_excursions}
  {Write $q=u/(3(1+u))$ and $p=p_*+(1-p_*)w/(1+w)$ with $u,w>0$.
  This covers exactly $0<q<1/3$, $p_*<p<1$, with no cycle or residue hypotheses.}
  {The checks give $p_*>2/3$, $1-q/k>0$, $D_m<32/125$ and $125k/32>1$.
  Passage to the limit and the strict inequalities at a limit orbit use the preceding argument.}
\end{proof}

\subsection{Ordinary returns and shrinking orbits at zero trace}

At the zero-trace boundary $\alpha=0$, we need the curvature and $j$-variation of a neutral return and the number
of cycles that can shrink into the focus. Let $M_a(E)$ be the returned energy for launch energy $E>0$ on wing
$a\in\{e,i\}$ and set $\mathcal D_{ei}(E)=M_e(E)-M_i(E)$. In~\eqref{ext:eq},
$E=v_0^2/2$ increases outwards on the descending section $y=A$, $v_0<0$.
Near a regular periodic orbit the forward return is $P_{\mathrm{ret}}=M_e^{-1}\circ M_i$.
Both maps $M_a$ are analytic with strictly positive derivatives by Lemmas~\ref{flight:energy}
and~\ref{flight:regular}, so $D=P_{\mathrm{ret}}-\mathrm{id}$ has the sign and vanishing order of $-\mathcal D_{ei}$.

\begin{lemma}[Order at a neutral match]\label{ext:weakflight}
Consider two ordinary unit-damping flights with positive forces and $W_e(0)=W_i(0)>0$.
Suppose that $W_e'$ is strictly increasing and satisfies $W_e'<\gamma$ for a constant $\gamma<1/4$,
while $W_i'>\gamma$ near $\omega=0$. Suppose also that along every line of positive slope in the
$(\omega_i,\omega_e)$-plane, traversed in the direction of increasing heights,
after any negative value of $W_i'(\omega_i)-W_e'(\omega_e)$ every subsequent zero is a strict upward crossing.
Then at any neutral match $\mathcal D_{ei}=\mathcal D_{ei}'=0$ we have $\mathcal D_{ei}''<0$.
Here both forces are assumed analytic in $\sqrt\omega$ at the section and analytic in $\omega$ on the open
projections through the turns; a $C^1$ join of two one-sided analytic pieces of $W_i$ is also allowed provided
$W_i'\ge\gamma$ at and beyond the join.
\end{lemma}

\begin{proof}
Work in the partial duration $s$ between the two crossings of a given height and the response variables $(z,b,T)$
of Lemma~\ref{flight:response}. Here $z$ and $b$ are flight variables,
and $T$ is the normalized duration response. At the section, matching equates both endpoint speeds and neutrality
$\mathcal D_{ei}'=0$ equates both durations to a common value $s_0>0$ via $M_a'=e^{-s_a}$
(Lemmas~\ref{flight:energy} and~\ref{flight:regular}). Together with $W_e(0)=W_i(0)>0$,
this gives $z_i(s_0)=z_e(s_0)$ and $b_i(s_0)=b_e(s_0)$. Since $W_i'>\gamma>W_e'$ near the section,
backward cooperativity in Lemma~\ref{flight:response} yields $z_i(s)>z_e(s)$ just before $s_0$ (any
$\omega^{-1/2}$ singularity in $W'$ at $\omega=0$ is integrable in $s$ because the terminal speeds are strictly
positive).

Applying Lemma~\ref{flight:component} with $1=e$ and $2=i$ propagates the strict order $z_i(s)>z_e(s)$ across the
entire open interval $0<s<s_0$: the positive-slope line hypothesis excludes any interval where $W_i'-W_e'=0$
after a negative value, fulfilling hypothesis~(b) of Lemma~\ref{flight:component}.
If the interior turn lies on a $C^1$ join, Lemma~\ref{flight:regular} ensures a continuous second energy
derivative, and both the trajectory and its first variation coincide with those of the analytic extension from
below, so the turn expansion of $T$ remains valid.

By~\eqref{flight:tg} and Lemma~\ref{flight:affine}, the difference $T_i-T_e$ satisfies
\[
 (T_i-T_e)' < \frac{T_i-T_e}{2z_i} \qquad (0<s<s_0),
\]
because at fixed $T=T_e\ge T_{1/4}$ the right-hand side of the $T$-equation is strictly decreasing in $z$.
Since $T_i-T_e=O(s^4)$ as $s\to 0^+$ while the integrating factor has order $s^{-3}$,
multiplying by the integrating factor and integrating from $0$ to $s_0$ yields $T_i(s_0)<T_e(s_0)$.
Using the common positive terminal scale in~\eqref{flight:normalized} gives
\[
 \mathcal D_{ei}'' = e^{-s_0}(\partial_E s_i - \partial_E s_e) < 0. \qedhere
\]
\end{proof}

At a zero-trace limit $\alpha=0$ in Lemma~\ref{ext:coefflimit}, the limiting equilibrium has zero trace and
positive determinant. Equation~\eqref{ext:W} reduces to
\begin{equation}\label{ext:weak}
 W = \gamma\bigl(\omega - F(A)\bigr) + \beta U(z),\qquad
 U(z) = (P_0-z)\left(\frac{z}{1-z}\right)^k,\qquad P_0 = 1-\ell.
\end{equation}
Let $b\in(0,k)$ satisfy $f(b)=\ell$, and set $c=1+k-b$ and $\sigma=2c/3$. Then $P_0=bc/k$ and $p\ge b$.
Because $R'(A)<0$, both wings share a common strictly positive section force $W_0 = -A^{-q}R'(A)/h'(A) > 0$,
and by Lemma~\ref{geom:mechlemma} and continuity both forces stay strictly positive through, and slightly beyond,
the turns of any given periodic orbit.

\begin{lemma}[Two profiles with a common section value]\label{ext:weakregular}
Consider the two force profiles
\[
 W = W_0 + \gamma\omega + \beta\bigl(U(z)-U(p)\bigr),
\]
where $U$ is as in Lemma~\ref{ext:pair}, the height $\omega$ is defined by~\eqref{ext:height} (including $q=0$),
and the parameters satisfy
\[
 -\frac{1}{2} < q < \frac{1}{3},\qquad k=1-q,\qquad 0<b<\min(k,1),\qquad
 b\le p<1,\qquad \gamma<\frac{1}{4},\qquad \beta,W_0>0,
\]
with $\gamma$ independent of $q$. Consider matches with strictly positive forces through both turns.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At any such match, $b>\sigma=2(1+k-b)/3$. If $p=b$, the derivative of $M_e^{-1}\circ M_i$ exceeds one.
If $p>b$ and the match is neutral, then $\mathcal D_{ei}''<0$.
\item If $p>b$, the sum of the match multiplicities is at most two.
\end{enumerate}
\end{lemma}

\begin{proof}
\proofstep{1}{The sign at one match}
If $b\le\sigma$, then Lemma~\ref{ext:pair}(2) gives $U(v)>U(u)$ at all positive heights,
hence $W_i>W_e$ identically and no match exists by Lemma~\ref{flight:area}. If $p=b>\sigma$,
then Lemma~\ref{ext:pair}(3) shows that $W_e-W_i$ starts positive and switches at most once, downwards.
Using $U_z=-(z-b)wH$ and~\eqref{ext:height}, we have $W_e'=\gamma-\beta H(z)/(1+A)<\gamma<1/4$ on the exterior.
By Lemma~\ref{flight:duration}, the exterior duration is strictly longer than the interior duration at every
match, so $M_i'/M_e'>1$ by Lemmas~\ref{flight:energy} and~\ref{flight:regular}.

Assume now that $p>b>\sigma$. On the exterior $z>p$ and on the portion $0<z<b$ of the interior,
the slope deficit below $\gamma$ is
\[
 \gamma - W' = \frac{\beta}{1+A}\,Z_0(z),\qquad
 Z_0(z) = H(z)\,\frac{z-b}{z-p},\qquad H(z)=z^2(c-z),
\]
while on $b\le z<p$ of the interior we have $W_i'\ge\gamma$, with strict inequality near $z=p$.
On the exterior $z>p$, both $H(z)$ (since $p>\sigma=2c/3$) and $(z-b)/(z-p)$ decrease strictly,
so $Z_0$ decreases strictly and $W_e'$ increases strictly below $\gamma$. On $0<z<b$,
$Z_0$ vanishes at both endpoints and is strictly log-concave, so it has a unique maximum.

Set $\eta = (1+q)/2$. Throughout $-1/2<q<1/3$ we have $0<\eta<1$ and $\eta\le 1-q$.
We claim that in the height variable $\omega$:
\begin{itemize}
 \item on the exterior $z>p$, the function $Z_0^{-\eta}$ is strictly increasing and strictly concave;
 \item on the interior $0<z<b$, the function $Z_0^{-\eta}$ first decreases and then increases,
 with strict convexity on the increasing branch.
\end{itemize}
To verify these curvature signs, put
\begin{align*}
 D_0 &= (\log Z_0)_z = h_0 - r_0, & h_0 &= \frac{H_z}{H} = \frac{3(\sigma-z)}{z(c-z)},
 & r_0 &= \frac{p-b}{(z-p)(z-b)},\\
 L &= (\log|\omega_z|)_z = \frac{1}{z-p} - \frac{2+q}{z} + \frac{2-q}{1-z}.
\end{align*}
The second $\omega$-derivative of $Z_0^{-\eta}$ has the sign of $\eta D_0^2 - (D_0)_z + LD_0$.
On the increasing branch of the interior power $Z_0^{-\eta}$ (as $\omega$ increases, so $z$ decreases),
we have $D_0>0$, $z<\sigma$, and $(r_0)_z>0$. Since $h_0$ decreases strictly,
\[
 -\frac{(D_0)_z}{D_0} > -\frac{(h_0)_z}{h_0} = \frac{1}{\sigma-z}+\frac{1}{z}-\frac{1}{c-z},\qquad
 \frac{1}{\sigma-z} - \frac{1}{p-z} > r_0.
\]
Combining these inequalities yields
\begin{equation}\label{ext:power}
 \eta D_0 - \frac{(D_0)_z}{D_0} + L
 > \frac{2\eta-1-q}{z} + \frac{2-q}{1-z} - \frac{1+\eta}{c-z} > 0,
\end{equation}
because $2\eta-1-q=0$, $2-q>1+\eta$ (since $1-q-\eta=(1-3q)/2>0$), and $c>1$.
At the minimum of $Z_0^{-\eta}$ (where $D_0=0$), strict convexity holds because $(D_0)_z<0$.
On the exterior $z>p$, set $E_0 = -D_0 = -h_0 + r_0 > 0$; here $(-h_0)_z>0$ and $(r_0)_z<0$, giving
\[
 \frac{(E_0)_z}{E_0} < \frac{1}{z-\sigma} - \frac{1}{z} + \frac{1}{c-z},\qquad
 \frac{1}{z-p} - \frac{1}{z-\sigma} > r_0.
\]
These inequalities yield the same positive lower bound~\eqref{ext:power} for $L-(E_0)_z/E_0-\eta E_0$,
and multiplying by $-E_0<0$ proves strict concavity of $Z_0^{-\eta}$ on the exterior.

Where $z_i<b$, the sign of $W_i'-W_e'$ is the sign of
\[
 (\gamma-W_i')^{-\eta} - (\gamma-W_e')^{-\eta}.
\]
Along any line of positive slope in $(\omega_i,\omega_e)$, this difference decreases up to the interior power's
minimum and is strictly convex thereafter. Before $z_i$ falls below $b$, we have $W_i'\ge\gamma>W_e'$.
Thus after any negative value of $W_i'-W_e'$, every subsequent zero on the line is a strict upward crossing.
Lemma~\ref{ext:weakflight} gives $\mathcal D_{ei}''<0$ at a neutral match. This proves~(i).

\proofstep{2}{The global multiplicity bound}
Keep $W_i$ fixed and deform the exterior profile along the one-parameter family
\[
 L_a(\omega) = (1-a)W_e(\omega) + a(W_0 + \gamma\omega),\qquad 0\le a\le 1.
\]
For $0\le a<1$, the exterior deficit $\gamma-L_a'$ is the original deficit multiplied by $1-a$.
Its inverse power is multiplied by $(1-a)^{-\eta}$, so the line comparison of Step~1 still holds.
For $\mathcal D_{ei,a}=M_{L_a}-M_i$, Lemma~\ref{ext:weakflight} gives $\mathcal D_{ei,a}''<0$ at every neutral
match for $a<1$.

Fix any finite set of matches at $a=0$ with positive forces through both turns,
and enlarge both projections of the largest selected launch slightly while keeping both forces strictly positive.
For this launch and every smaller positive launch, both flights remain regular for all $a\in[0,1]$: since
$W_e'<\gamma$, $L_a(\omega)$ increases strictly with $a$ for $\omega>0$,
so increasing $a$ or decreasing launch energy brings the outgoing turn strictly earlier by the squared-speed
equation; strict positivity of the force ensures a regular return to the section since the derivative of
$P_-^2/2$ in distance from the turn is $W-P_-$, which is positive at small speeds.
Lemma~\ref{flight:regular} gives smooth dependence of $\mathcal D_{ei,a}$ on $(E,a)$ throughout this launch interval.

By the positive variational kernel of Lemma~\ref{cub:variation}, $\mathcal D_{ei,a}(E)$ increases strictly with
$a$. For sufficiently small launches $E>0$, we have $\mathcal D_{ei,a}(E)<0$ for all $a\in[0,1]$ by interpolating
linearly between $L_a$ and $W_i$, since $U_z(p)<0$ makes $W_i>L_a$ near $\omega=0$. At $a=1$,
the difference $W_i-L_1 = \beta\bigl(U(z_i)-U(p)\bigr)$ starts positive and switches at most once downwards.
If $p\ge P_0$, then $U(p)\le 0$ and $U(z_i)>U(p)$ for all $\omega>0$ because $U$ is positive on $(0,P_0)$ and
strictly decreasing on $[P_0,1)$. Thus $W_i>L_1>W_e$ and no match exists even at $a=0$. Otherwise,
after the single downward switch we have $z_i<b$ and hence $W_i'<\gamma=L_1'$; applying
Lemma~\ref{flight:duration} with the wings interchanged shows that every match at $a=1$ is a strict upward
crossing, $\mathcal D_{ei,1}'>0$.

Suppose for contradiction that the sum of match multiplicities at $a=0$ were at least three.
Increasing $a$ slightly from $0$ opens every selected double maximum (since $\mathcal D_{ei,0}''<0$ and
$\partial_a \mathcal D_{ei,a}>0$) into two simple sign changes while preserving simple crossings.
Because $\mathcal D_{ei,a}<0$ at small launches, we obtain three launches $0<E_1<E_2<E_3$ in the regular interval
where $\mathcal D_{ei,a}$ takes the signs $+,-,+$. Holding $E_1$ and $E_3$ fixed,
their positive signs persist as $a$ increases to $1$. Applying Lemma~\ref{flight:continue}(ii) to $-\mathcal
D_{ei,a}$ on $[E_1,E_3]$ up to $a=1$ (using $-\mathcal D_{ei,a}''>0$ at neutral zeros for $a<1$) forces
$\min_{[E_1,E_3]} \mathcal D_{ei,1} \le 0$. This contradicts that $\mathcal D_{ei,1}(E_1)>0$,
$\mathcal D_{ei,1}(E_3)>0$, and every zero of $\mathcal D_{ei,1}$ is a simple upward crossing.
\end{proof}

\begin{lemma}[Regular cycles at zero trace]\label{ext:weakreturn}
In a zero-trace limit of Lemma~\ref{ext:coefflimit}, let $b\in(0,k)$ satisfy $f(b)=\ell$.
Consider regular periodic orbits surrounding the limiting equilibrium.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If such an orbit has multiplier at most one, then $p>b>p_*$ and $\ell>f(p)$. At any neutral orbit,
$D''>0$ and $D_j>0$ in any outward section coordinate, with $q,C,A,e$ fixed.
\item If $p=b$, every such orbit repels strictly. If $p>b$, the sum of their return multiplicities is at most two.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemmas~\ref{ext:fold},~\ref{ext:coefflimit},~\ref{geom:disk} and~\ref{geom:mechlemma},
the profiles~\eqref{ext:weak} have $W_0>0$ and stay positive through both turns.
By Lemma~\ref{ext:weakregular}(i), a nonrepelling orbit forces $p>b>\sigma$,
where $b>\sigma$ is equivalent to $b>p_*$. Since $f$ decreases on $(0,k)$ and is nonpositive on $[k,1)$,
we have $f(p)<f(b)=\ell$. At a neutral match, twice differentiating $M_e(E+D(E))=M_i(E)$ gives $D''=-\mathcal
D_{ei}''/M_e'>0$.

To compute $D_j$, use the ascending section $y=A$ with outward coordinate $x$.
Let $T_0$ be the physical period and put
\[
 V(\tau)=\exp\!\left(-\int_0^\tau h(y(u))\,\dd u\right),\qquad
 B(y)=\int_A^y \eta^{-1-2q}\,\dd\eta .
\]
By~\eqref{ext:div}, the weight $\exp(-\int_0^\tau\diver X\,\dd u)$ equals $(A/y)^{1+2q}V$ and returns to $1$ at
neutrality. For $\partial_j X=(1,0)$ the first-variation formula (Lemma~\ref{geom:generic},
cf.~\cite[\S4.5]{PerkoBook}) and integration by parts give
\[
 Q(0)D_j=A^{1+2q}\int_0^{T_0} V\,\frac{\dd B(y)}{\dd\tau}\,\dd\tau
 = A^{1+2q}\int_0^{T_0} B(y)h(y)V\,\dd\tau>0.
\]
Indeed $Q(0)>0$, $B(A)=0$, and $B(y)$ and $h(y)$ have the same sign off $y=A$.
At a neutral orbit an outward change of section and coordinate $s=\chi(r,j)$ multiplies $D_j$ by $\chi_r>0$ and
divides $D''$ by $\chi_r$. This follows by differentiating the conjugacy identity
\[
 \widetilde D(\chi(r,j),j)=\chi(r+D(r,j),j)-\chi(r,j).
\]
This proves~(i). Part~(ii) follows from Lemma~\ref{ext:weakregular} and equality of the displacement and match
multiplicities.
\end{proof}

The next local calculation bounds the number of cycles that can shrink into a zero-trace focus under arbitrary
planar quadratic perturbations, using neither~\eqref{ext:angular} nor any global counting theorem.

\begin{lemma}[Cycles shrinking to a zero-trace focus]\label{ext:weaklocal}
In~\eqref{ext:eq}, suppose $-1/2<q<1$, $q\neq 0$, $A>0$, $\alpha=0$, $\beta>0$, and $R'(A)<0$,
and put $\ell=\theta/\beta$. At the zero-trace equilibrium $(-t,A)$, the following table gives the vanishing
order $N$ and the sign at small positive radii of the forward displacement:
\[
\begin{array}{c|c|c}
 \text{condition} & N & \text{sign}\\ \hline
 \ell\neq f(p) & 3 & \sgn(\ell-f(p))\\
 \ell=f(p),\ p\neq p_* & 5 & \sgn(p_*-p)\\
 \ell=f(p),\ p=p_*,\ k\neq 2/3 & 7 & \sgn(3k-2)
\end{array}
\]
In each row, there exist a neighborhood of $(-t,A)$ in $\R^2$ and a neighborhood of the field in the space of all
planar quadratic vector fields such that for any field in the second neighborhood,
the limit cycles contained in the first have total multiplicity at most $(N-1)/2$ (in particular,
all coefficients of~\eqref{ext:eq} may vary, including variations making $\alpha\neq 0$).
In the remaining case $\ell=f(p)$, $p=p_*$, $k=2/3$, the equilibrium $(-t,A)$ is a center.
\end{lemma}

\begin{proof}
At $(-t,A)$, the trace vanishes and the determinant $-AR'(A)$ is strictly positive.
Both wing forces share the positive section value $W_0 = -A^{-q}R'(A)/h'(A) > 0$,
and by~\eqref{ext:W} their difference at equal heights comes solely from $\beta U(z)$ with
$U(z)=(1-\ell-z)[z/(1-z)]^k$. Introduce the analytic local coordinate
\[
 \chi = \sgn(z-p)\sqrt{\frac{2\omega}{(1+A)w(p)}},
\]
so that equal-height pairs have opposite values of $\chi$, with $\chi>0$ on the exterior.
Integrating~\eqref{ext:height} and inverting yields
\[
 z = p + \chi - \frac{w'(p)}{3w(p)}\,\chi^2 + O(\chi^3).
\]
Since $U_z = (f(z)-\ell)(y^k)_z$, the linear coefficient of $U(z(\chi))$ in $\chi$ has the sign of $f(p)-\ell$.
When $\ell=f(p)$, substituting $1-\ell=p(1+k-p)/k$ simplifies the derivative to
\[
 U_\chi = -w(p)\chi H(z),\qquad H(z) = z^2(1+k-p-z).
\]
Hence the cubic coefficient of $U(z(\chi))$ is $-w(p)H'(p)/3$, where $H'(p) = 5p(p_*-p)$. At $p=p_*$,
we have $H'(p)=0$, $H''(p)=-3p$, and $H'''(p)=-6$; expanding $H(z(\chi))$ to order $\chi^3$ shows that its cubic
coefficient is
\[
 H''(p)\left(-\frac{w'(p)}{3w(p)}\right) + \frac{H'''(p)}{6}
 = \frac{p w'(p)}{w(p)} - 1
 = \frac{3k-2}{1-p},
\]
so the degree-five coefficient of $U(z(\chi))$ has the sign of $-(3k-2)$. Thus in the three rows of the table,
the first nonzero odd coefficient of $U(z(\chi))$ has degree $m=1,3,5$, respectively,
and sign opposite to the sign displayed in the table. In the remaining case $k=2/3$, $p=p_*$, $\ell=f(p)$,
we have $p=k=2/3$ and $\ell=0$, so $U=J$ in Lemma~\ref{ext:mean}; that lemma shows $W_e\equiv W_i$,
and since $W_0>0$ all sufficiently small launches close, making $(-t,A)$ a center.

On the exterior $\chi$ is a positive constant times $\sqrt\omega$. Subtracting the two values of the analytic
function $U(z(\chi))$ at opposite $\chi$ cancels all even powers. Thus $W_e-W_i=\omega^{m/2}g(\omega)$ with $g$
analytic and $g(0)$ of the sign of the first nonzero odd coefficient.
On the descending ray to the left of $(-t,A)$, $r=\sqrt{2E}$ is a positive analytic multiple of distance from the
equilibrium. Lemma~\ref{ext:gaporder} therefore gives vanishing order $N=m+2$ and the exact sign displayed in the
table.

For the local bound we use Bautin's signed-radius argument~\cite{Bautin}.
Center polar coordinates at the uniquely continued equilibrium of any nearby planar quadratic field.
Because the base linearization has purely imaginary eigenvalues, angular velocity remains bounded away from zero
on a common punctured neighborhood, and the radial equation $\dd r/\dd\varphi$ extends analytically across signed
radius $r=0$. By analytic dependence over one full revolution, there exist $\epsilon>0$ and a neighborhood of the
field such that the one-turn radial displacement is defined on $(-\epsilon,\epsilon)$, vanishes at $r=0$,
and retains a nonzero $N$-th derivative throughout $(-\epsilon,\epsilon)$.
Choose a spatial neighborhood of $(-t,A)$ whose points lie within distance $\epsilon$ of the continued
equilibrium for every field in the parameter neighborhood. By strict monotonicity of the angle and the winding
number of a simple closed curve, every limit cycle contained in this neighborhood intersects both opposite rays
once, producing one positive and one negative fixed radius. Flow along the half-turn conjugates the two local
return maps by a transverse analytic diffeomorphism, preserving multiplicity.
If the cycles in the neighborhood have total multiplicity $m_0$, the signed displacement on
$(-\epsilon,\epsilon)$ has at least $2m_0+1$ zeros counted with multiplicity (including $r=0$).
Repeated application of Rolle's theorem yields $2m_0+1\le N$, hence $m_0\le(N-1)/2$.
\end{proof}

\subsection{Compactness of the fourth sign-changing orbit}

Here \emph{nonrepelling} means that the Floquet multiplier is at most one.
This condition alone does not determine nonlinear stability when the multiplier is one.
We show that along a convergent coefficient sequence, any sequence of such periodic orbits whose disks contain a
fixed ball around the limiting equilibrium cannot escape to infinity or degenerate into a polycycle: it has a
subsequence converging in the plane to a bounded regular periodic orbit.

\begin{lemma}[Regular limit of nonrepelling orbits]\label{ext:compact}
In the convergent subsequence of Lemma~\ref{ext:coefflimit}, choose one periodic orbit in $y>0$ of multiplier at
most one in each field. Suppose their periodic disks all contain a fixed open ball of positive radius centered at
the limiting equilibrium. Then, after passing to a further subsequence,
these orbits converge uniformly in the plane to a regular periodic orbit surrounding that equilibrium,
of multiplier at most one.
\end{lemma}

\begin{proof}
We compactify the plane on the Poincar\'e hemisphere~\cite[Ch.~5]{DLA},
obtain a uniform length bound for the projected orbits from convexity,
and combine the nonrepelling multiplier with a modified spherical divergence to bound their periods in the
rescaled clock.

\proofstep{1}{Confinement}
By Lemma~\ref{geom:disk}, all the periodic disks are convex, and their boundaries are traversed counterclockwise
because $\partial_x\dot y = y > 0$ along horizontal chords. If $C>0$,
then the directional derivative $\dot x - \dot y = qx^2 + Cy^2 + (1-A)x + ey + j - At$ has positive definite
homogeneous quadratic part $qx^2+Cy^2$. The same holds for two linearly independent linear functionals close to
$x-y$. Because the lower-order coefficients converge, the zero loci of their orbital derivatives lie in a common
bounded ball. Since the extrema of any linear functional on a periodic orbit occur where its orbital derivative
vanishes, all the periodic disks lie in a fixed compact subset of $\R^2$.

Suppose instead that $C<0$. Put $n=k/q$ and let $r$ be the smaller positive root of $kr^2-r=C$.
Since $0<q<1/3$ and $\theta=C+\gamma/k>0$, the quadratic $kr^2-r$ decreases strictly from $0$ to $-\gamma/k$ on
$[0,qt/k]$ and $qt/k = 1/(2k+n)$, whence
\begin{equation}\label{ext:r}
 0 < r < \frac{1}{2k+n}.
\end{equation}
In the sheared coordinates $(z,y)=(x-ry,y)$, orientation is preserved.
On every vertical chord (fixed $z$) intersecting the interior of a periodic disk,
$\dot z$ cannot vanish at either endpoint (otherwise a vertical tangent would support the disk) and by
counterclockwise orientation $\dot z$ is positive at the bottom endpoint and negative at the top endpoint.
By construction $kr^2-r=C$, so at fixed $z$ the $y^2$-coefficient of $\dot z = \dot x - r\dot y$ vanishes,
while the $y$-coefficient is
\[
 \bigl(1+(2q-1)r\bigr)z + e + (1-A)r.
\]
This linear slope in $y$ must therefore be negative on every interior vertical chord.
By~\eqref{ext:r} and $0<q<1/3$, the factor $1+(2q-1)r$ is strictly positive,
giving a uniform upper bound on $z=x-ry$ across all chords (and by continuity at the extreme chords).
Consequently, all periodic disks lie in a fixed translate of the closed sector $y\ge 0$, $x\le ry$,
whose opening angle is strictly less than $\pi$.

\proofstep{2}{Length on the hemisphere}
Consider the central projection onto the open upper hemisphere,
\[
 \mathcal P(x,y) = (u,v,\zeta) = \frac{(x,y,1)}{\sqrt{1+x^2+y^2}}.
\]
Let $K_m$ be the closed periodic disks and $\Gamma_m=\mathcal P(\partial K_m)$.
Write $b_*$ for the limiting equilibrium and $\epsilon>0$ for the radius of the common ball
$B_\epsilon(b_*)\subset K_m$. By convexity, the Minkowski gauge
\[
 g_m(a) = \inf\{b>0 : a\in b(K_m-b_*)\}
\]
is subadditive and positively homogeneous, with $0\le g_m(a)\le |a|/\epsilon$.
Applying subadditivity in both orders gives $|g_m(a_1)-g_m(a_2)|\le |a_1-a_2|/\epsilon$,
so the gauges $g_m$ are uniformly Lipschitz. As $a$ traverses the unit circle once,
$b_* + a/g_m(a)$ parametrizes $\partial K_m$ once, and its hemispherical image is
\[
 \frac{\bigl(a + b_* g_m(a),\, g_m(a)\bigr)}{\sqrt{|a + b_* g_m(a)|^2 + g_m(a)^2}}.
\]
Because $1 = |a| \le |a + b_* g_m(a)| + |b_*|g_m(a)$, the denominator is uniformly bounded below by
$(1+|b_*|^2)^{-1/2}$. Hence these parametrizations of $\Gamma_m$ are uniformly Lipschitz,
and in particular all projected loops $\Gamma_m$ have spherical lengths bounded above by a uniform constant
$L<\infty$.

Let $\mathcal L$ denote the set of all subsequential limit points of points on $\Gamma_m$ as $m\to\infty$.
The common ball $B_\epsilon(b_*)$ excludes $\mathcal P(b_*)$ from $\mathcal L$.
Every finite point of $\mathcal L$ satisfies $y\ge 0$, and by Step~1 equatorial points ($\zeta=0$) can belong to
$\mathcal L$ only when $C<0$, in which case they must lie in the closed arc $v\ge 0$, $u\le rv$.

\proofstep{3}{Divergence at possible singular limits}
Introduce the rescaled clock $s$ with $\dd\tau/\dd s = \zeta$. In this clock,
the projected vector field extends smoothly to the closed hemisphere (including the invariant equator $\zeta=0$) as
\[
 \widehat X = (P_1,P_2,0) - (u,v,\zeta)(uP_1+vP_2),\qquad
 (P_1,P_2) = \zeta^2 X(u/\zeta,v/\zeta).
\]
In particular, $\zeta_s = \zeta N$ where $N = -uP_1 - vP_2$. Denote by $D_{\mathrm{sph}}$ the divergence of
$\widehat X$ with respect to spherical area. We choose a constant $\nu$ so that
\[
 B := D_{\mathrm{sph}} + (\nu-1)N
\]
is strictly positive at every equilibrium of the limiting field $\widehat X$ lying in $\mathcal L$.

At every finite equilibrium in $\mathcal L$, we have $N=0$ and $D_{\mathrm{sph}} = \zeta\diver X > 0$,
since conjugacy by $\mathcal P$ and time rescaling multiply the linearization by $\zeta>0$,
while $b_*$ is excluded from $\mathcal L$ and all other equilibria in $y\ge 0$ have strictly positive trace by
Lemma~\ref{ext:coefflimit}. For $C>0$, $\mathcal L$ contains no equatorial points, so $\nu=1$ suffices.
For $C<0$, the derivative of $u/v$ in rescaled time on the equator for $v>0$ is $v[-k(u/v)^2 + u/v + C]$,
whose larger root lies strictly outside the sector $u\le rv$. Thus the only equilibria of $\widehat X$ on the
equatorial arc $v\ge 0$, $u\le rv$ are $(-1,0,0)$ and $(rv_*,v_*,0)$ with $v_*=(1+r^2)^{-1/2}$,
whose normal and tangential eigenvalues are:
\[
\begin{array}{c|cc}
 (u,v,\zeta) & \text{normal } N & \text{tangential}\\ \hline
 (-1,0,0) & q & -k\\
 (rv_*,v_*,0) & -rv_* & v_*(1-2kr)
\end{array}
\]
(At $(-1,0,0)$, differentiate the equatorial $v$-equation directly.) At any equilibrium,
$D_{\mathrm{sph}}$ equals the sum of its two eigenvalues in any smooth positive area density. By~\eqref{ext:r},
we may pick a constant $\nu$ satisfying $n<\nu<1/r-2k$. At the two equatorial equilibria,
$B = D_{\mathrm{sph}}+(\nu-1)N$ then takes the strictly positive values
\[
 q(\nu-n) > 0,\qquad v_*\bigl(1-(2k+\nu)r\bigr) > 0.
\]
\certref{cert_05_extremal.py}{verify_hemisphere_compactness}
  {The homogeneous field with $C=kr^2-r$ and $v_*^2(1+r^2)=1$ at the two equatorial equilibria.}
  {The checks give their normal and tangential eigenvalues and the two formulas for $B$.
  They also give $1+(2q-1)r>0$ and $1/r-2k>k/q$ on the full region
  $0<q<1/3$, $0<r<qt/k$. Step~1 places the smaller root in this region.}

\proofstep{4}{Bounded periods and a regular orbit}
Define $\widehat X_m, B_m, N_m$ for the approximating fields using the same fixed constant $\nu$.
We claim that there exist constants $c,\eta>0$ such that on all sufficiently late $\Gamma_m$,
\[
 |\widehat X_m| \le \eta \implies B_m \ge c.
\]
Otherwise, a subsequence of points on $\Gamma_m$ would have $|\widehat X_m|\to 0$ and $\limsup B_m\le 0$; by
compactness of the closed hemisphere and smooth convergence $\widehat X_m\to\widehat X$,
any limit point would be an equilibrium of $\widehat X$ in $\mathcal L$ with $B\le 0$, contradicting Step~3.
Moreover, $|B_m|\le K$ uniformly on the closed hemisphere for some constant $K>0$.

Over one least period $T_m$ of $\Gamma_m$ in the clock $s$, periodicity of $\log\zeta$ gives $\int_0^{T_m}
N_m\,\dd s = 0$, while the divergence integral $\int_0^{T_m} D_{\mathrm{sph},m}\,\dd s$ equals the logarithmic
multiplier of the orbit (preserved by diffeomorphic projection and positive time reparametrization).
Thus $\int_0^{T_m} B_m\,\dd s \le 0$. Let $U_m$ be the total $s$-time spent by $\Gamma_m$ where $|\widehat
X_m|>\eta$. By the uniform length bound from Step~2, $U_m \le L/\eta$, whence
\[
 c(T_m-U_m) - KU_m \le \int_0^{T_m} B_m\,\dd s \le 0
 \implies T_m \le \left(1+\frac{K}{c}\right)\frac{L}{\eta}.
\]

Initialize each orbit $\partial K_m$ at its unique intersection point with the vertical ray directly below $b_*$.
Its ordinate lies in $[0,y_0-\epsilon]$. Passing to a subsequence, these starting points converge to a finite
point $(-At/y_0,\tilde y)$ with $0\le\tilde y\le y_0-\epsilon$, and the periods converge to a finite limit
$T_m\to T<\infty$. At this limiting point, $Q = At(1-\tilde y/y_0) > 0$,
so it is a finite regular point of the limiting field. In particular $T>0$,
because near a regular point one coordinate moves strictly monotonically for a uniform positive time.
By smooth dependence of flows on the closed hemisphere, the parametrized loops $s/T_m\in[0,1]$ converge uniformly
to a nonconstant periodic trajectory of $\widehat X$ of period $T$. Because the equator $\zeta=0$ is invariant
and the trajectory passes through a finite point, it stays strictly inside the open hemisphere,
so the loops converge uniformly in $\R^2$. By transversality of $y=0$,
the limiting loop lies in $y>0$; by the common ball $B_\epsilon(b_*)$ and counterclockwise orientation,
its winding number about $b_*$ remains $1$, so it encloses $b_*$ and traverses the periodic orbit exactly once.
Finally, convergence of the divergence integrals over the bounded periods $[0,T_m]$ ensures that the limiting
orbit has multiplier at most one.
\end{proof}

\begin{lemma}[The fourth change of sign]\label{ext:boundary}
Fix $q,C$ as in~\eqref{ext:angular}. Take any sequence $(A_m,e_m,j_m)\in\mathcal A(q,C)$
with $A_m,\alpha_m,\beta_m$ bounded, and pass to a subsequence on which these three
quantities converge, as in Lemma~\ref{ext:coefflimit}. Write $e=\lim_m e_m$.
Whether $e=\bar e(q,C)$ or $e<\bar e(q,C)$, the fourth sign-changing orbit counted
outwards from the focus has, after further extraction, a bounded regular periodic limit in $y>0$.

The limiting equilibrium is a strong attracting focus and~\eqref{ext:strict} holds in the limit.
The sum of the return multiplicities up to and including the limit orbit is at least four.
\end{lemma}

\begin{proof}
Both $e_m$ and $j_m$ converge by~\eqref{ext:interpolate}, and $e_m\le\bar e(q,C)$
gives $e\le\bar e(q,C)$. As shown in the proof of Lemma~\ref{ext:coefflimit},
the fourth sign change of the outward displacement is
downwards, so the fourth orbit has multiplier at most one. We first verify the common-ball hypothesis of
Lemma~\ref{ext:compact}.

If the limiting equilibrium $b_*$ has strictly negative trace, then together with its positive determinant
(Lemma~\ref{ext:coefflimit}) it is a hyperbolic sink (even if its eigenvalues become real).
Choosing a positive definite quadratic Lyapunov function for its linearization and centering it at the continued
equilibrium gives a small punctured ellipsoid on which the orbital derivative remains strictly negative for all
nearby fields. The ellipsoid including its center is positively invariant and,
by strict Lyapunov decrease away from the center, disjoint from all periodic orbits.
It is therefore contained in every periodic disk surrounding the sink. With fixed shape and size,
these ellipsoids contain a common ball about $b_*$ once their centers are sufficiently close to $b_*$.

If instead $b_*$ has zero trace, then $\alpha=0$, $R'(A)<0$, $\beta>\theta>0$,
and $k>2/3$ by Lemma~\ref{ext:coefflimit} and~\eqref{ext:angular}, so one of the three noncenter rows of
Lemma~\ref{ext:weaklocal} applies. Choose a fixed linear frame in which the limiting linear motion is uniform
rotation. With this frame centered at the continued equilibrium, the angular velocity stays uniformly bounded
away from zero on a common punctured ball, and the polar equation obeys $|\dd r/\dd\varphi|\le Kr$ uniformly.
If the minimum radius $r_m$ of a periodic orbit in this sequence tended to zero,
then starting at a point of minimum radius yields $r(\varphi)\le r_m e^{2\pi K}$ up to the first exit from the
ball or the end of one full revolution. For large $m$ the bound precludes an exit,
and by Lemma~\ref{geom:disk} one revolution traces the entire orbit. Consequently,
if the fourth orbits approached $b_*$, then the fourth orbit and all three inner sign-changing orbits would
shrink into an arbitrarily small neighborhood of $b_*$, giving total shrinking multiplicity at least four and
contradicting Lemma~\ref{ext:weaklocal} (which allows at most $(N-1)/2\le 3$). Thus in both trace cases,
discarding finitely many terms, all fourth periodic disks contain a fixed open ball about $b_*$.

Lemma~\ref{ext:compact} therefore extracts a bounded regular periodic limit orbit in $y>0$ of multiplier at most
one. By Lemma~\ref{geom:disk}, the limiting equilibrium $b_*$ has nonreal eigenvalues.
Fix a ray in a frame translated with the continued equilibrium and follow one full revolution along the flow.
For the limiting field, the angular velocity is bounded away from zero throughout the compact periodic disk
(including the directional limits at $r=0$), yielding an analytic radial return map from $r=0$ through the
limiting fourth orbit. By smooth dependence of the polar ODE over one revolution,
on a slightly larger interval of initial radii the approximating return maps exist and converge in $C^m$ for
every $m\ge 1$. By convergence of the fourth boundaries and transversality,
this common radial interval contains the first four sign-changing orbits for all sufficiently late fields.

Pass to a subsequence along which the radii of the first four sign-changing orbits converge.
Any zero limiting radius implies that the corresponding orbit shrinks into $b_*$ by the exponential polar bound
above. At any positive limiting radius where $m$ zeros coalesce, repeated Rolle's theorem and $C^m$-convergence
give limiting return multiplicity at least $m$. The limiting displacement is not identically zero (by negative
trace at a strong sink, or by Lemma~\ref{ext:weaklocal} at zero trace).

Suppose $\alpha=0$ at the limit. By Lemma~\ref{ext:weakreturn}(i) applied to the nonrepelling fourth orbit,
$p>p_*$ and $\ell>f(p)$. Lemma~\ref{ext:weaklocal} gives a positive cubic displacement at the focus and allows at
most one orbit to shrink. Hence the positive limiting radii carry total multiplicity at least three.
Each is simple or a strict double minimum of the displacement, by Lemma~\ref{ext:weakreturn}(i).

If $e=\bar e$, we can rule out zero trace using only part~(i) of Lemma~\ref{ext:weakreturn}.
Replace $j$ by $j-\epsilon$ for $\epsilon>0$.
Then $\alpha=\epsilon/(1+A)$, $\beta$ decreases by the same amount and~\eqref{ext:strict} holds for small
$\epsilon$. Since $R'(A)<0$, the equilibrium moves below $A$ and becomes a strong attracting focus.
In disjoint intervals about the positive limiting radii, simple zeros persist and each double minimum splits into
two simple zeros. Indeed $D_j>0$ at the minimum by Lemma~\ref{ext:weakreturn}(i),
so the displacement becomes negative there while remaining strictly convex on the interval and positive at its
endpoints.

One further simple zero appears near the focus. On the ray based at the continued equilibrium,
$D(r;\epsilon)/r$ extends analytically to $r=0$ and at $\epsilon=0$ equals $a r^2+O(r^3)$ with $a>0$.
Thus it remains strictly convex on a small fixed interval $[0,\delta]$ disjoint from the other intervals and
positive at $\delta$. Its value at $0$ is negative for small $\epsilon>0$ by the negative trace.
Its positive zero is therefore simple. All these cycles stay in $y>0$.
Increasing $e$ slightly now preserves the focus, at least four hyperbolic cycles and~\eqref{ext:strict}.
This gives a triple in $\mathcal A(q,C)$ with coefficient larger than $\bar e(q,C)$, a contradiction.

For a sequence whose limiting $e$ is below $\bar e$, the regular multiplicity of at least three contradicts
Lemma~\ref{ext:weakreturn}(ii). Thus in all cases $\alpha>0$. The limiting equilibrium is a strong attracting
focus, all four limiting radii are positive, and Lemma~\ref{ext:coefflimit} gives~\eqref{ext:strict} in the limit.
\end{proof}

\subsection{Two affine variations, unfolding, and the selection theorem}

To reach a contradiction when maximizing $e$ at fixed $(q,C)$, we need two independent parameter variations at a
limiting field produced by Lemma~\ref{ext:boundary}: the constant horizontal perturbation $\partial_j X=(1,0)$,
and an affine direction $Y$ that separates neutral orbits strictly from inside outwards while increasing $e$
after restoring the normalization~\eqref{ext:eq}.

Take the ascending section $y=A$, $Q>0$, parametrized by $s=x$ increasing outwards.
We use this section locally at each periodic orbit (which suffices because outward displacement has the same sign
and multiplicity as on a radial section at the focus). Write $D(s)$ for the forward displacement on this section,
and $D_{Y_0}$ for its first variation when the vector field is perturbed in the direction $Y_0$,
holding the section ordinate $y=A$ and starting point $(s,A)$ fixed during the unnormalized variation.

\begin{lemma}[Two variations at neutral orbits]\label{ext:variation}
Fix a field~\eqref{ext:eq} with $A>0$ satisfying~\eqref{ext:angular} and~\eqref{ext:strict}.
For periodic orbits in $y>0$ surrounding the same strong attracting focus at $y_0<A$,
let $D$ be the forward return displacement on the ascending section $y=A$ with outward coordinate $s=x$.
For the constant horizontal variation $\partial_j X=(1,0)$ and the affine variation
\begin{equation}\label{ext:Y}
 Y = \bigl(-qx + (1-2q)Cy,\ (1+q)t\bigr),
\end{equation}
we have $D_j>0$ at every neutral orbit, the ratios $D_Y/D_j$ decrease strictly along the neutral orbits ordered
from inside outwards, and at any contact of order at least three we have $\partial_s(D_Y/D_j)<0$.
\end{lemma}

\begin{proof}
\proofstep{1}{Periodic weights}
By~\eqref{ext:div}, every periodic orbit in $y>0$ crosses $y=A$, and Lemma~\ref{ext:fold} provides the exterior
slope bound~\eqref{ext:exteriorslope} directly from the coefficient inequalities.
Let $T_0$ be the physical period of an orbit starting at $(s,A)$ with $Q(0)>0$, and define
\[
 w_0(\tau) = \exp\!\left(-\int_0^\tau \diver X\,\dd\tau'\right),\qquad
 V(\tau) = \exp\!\left(-\int_0^\tau h(y)\,\dd\tau'\right).
\]
By~\eqref{ext:div}, $w_0(\tau)$ is proportional to $y(\tau)^{-1-2q}V(\tau)$.
The first-variation formula~\cite[\S4.5]{PerkoBook}, in the determinant form derived in the proof of
Lemma~\ref{geom:generic}, gives, for any field variation $Y_0$,
\begin{equation}\label{ext:tour}
 w_0(T_0)Q(0)\,D_{Y_0} = -\int_0^{T_0} w_0\det(X,Y_0)\,\dd\tau.
\end{equation}
We retain the factor $w_0(T_0)$ because we will differentiate along nearby nonneutral periodic orbits as well.

On each wing, let $V_+(y)$ and $V_-(y)$ denote the values of $V$ on the ascending and descending branches at
ordinate $y$. Comparing physical time with the flight clock of Lemma~\ref{cub:variation} (where both flights
launch at the descending crossing of $y=A$, at which $V=e^{-t_e}$), we find that $\tau_+<\tau_-$ in the flight
clock correspond to the descending and ascending physical passages, respectively. Thus
\begin{equation}\label{ext:logrho}
 V_+(y) - V_-(y) = e^{-t_e}(e^{\tau_-}-e^{\tau_+}) > 0,
\end{equation}
where $t_e$ and $t_i$ denote the exterior and interior flight durations. In particular, $V_+(A^+)=1$,
$V_+(A^-)=e^{t_i-t_e}$, and $V_-(A^\pm)=e^{-t_e}$. For an orbit with vertical projection $[l,r]$, set
\[
 M = \int_l^r y^{-1-2q}(V_+-V_-)\,\dd y,\qquad
 G(y) = \frac{V_+(y)-V_-(y)}{M},\qquad
 \rho(y) = y^{-1-2q}G(y),
\]
extending $G$ and $\rho$ by zero outside $[l,r]$. Then $\rho$ is a probability density on $(0,\infty)$,
and since $-\det(X,\partial_j X)=Q$, equation~\eqref{ext:tour} yields
\[
 w_0(T_0)Q(0)D_j = \int_0^{T_0} w_0 Q\,\dd\tau = A^{1+2q}M > 0,
\]
so $D_j>0$ at every periodic orbit (and in particular at every neutral orbit).

\proofstep{2}{Order of the densities}
First compare two neutral periodic orbits, labeled $1$ (inner) and $2$ (outer). By nesting and $Q_x=y>0$,
both vertical speed magnitudes increase strictly from orbit~$1$ to orbit~$2$ at every common ordinate. Moreover,
all intervening exterior launches return regularly: their arcs lie in the compact annulus between the two orbits,
where angular velocity about the focus is bounded away from zero by Lemma~\ref{geom:disk},
so each arc must recross $y=A$ (since $y_0<A$); no equilibrium lies in $[A,r_2]$ by the chord property,
and $R<0$ there by Lemma~\ref{geom:mechlemma}, so every turn is a strict maximum and the recrossing is
transverse. By~\eqref{ext:exteriorslope} and Lemma~\ref{flight:dirichlet},
the exterior duration increases strictly with launch energy across this interval.
Since neutrality equates exterior and interior durations, both durations increase strictly from orbit~$1$ to
orbit~$2$. By Lemma~\ref{cub:variation} and~\eqref{ext:logrho}, the ratio $\rho_2/\rho_1$ increases strictly in
height on each wing, and by periodicity of the weights at neutrality it is continuous across $y=A$.

Next consider the infinitesimal comparison at a contact $s_0$ of order at least three. Since $D_j>0$,
the implicit function theorem solves $D(s,j(s))=0$ near $s_0$ with $j'(s_0)=j''(s_0)=0$.
Along this family of periodic orbits, the multiplier differs from $1$ by $O((s-s_0)^2)$,
so each of the weights $V_+$ and $V_-$ has matching one-sided values and first $s$-derivatives across $y=A$ at
$s_0$. To first order at $s_0$, both wings vary solely with the launch energy $E$, since $j'(s_0)=0$.
In particular $E'(s_0)>0$ follows by differentiating $s=-t+A^q\sqrt{2M_e(E)}$ at $s_0$ and using $M_e'>0$ by
Lemmas~\ref{flight:energy} and~\ref{flight:regular}. By~\eqref{ext:exteriorslope} and
Lemma~\ref{flight:dirichlet}, the exterior duration derivative with respect to $E$ is strictly positive,
and because the first variation of the logarithmic multiplier $t_e-t_i$ vanishes at $s_0$,
the interior duration derivative is equally positive. Lemma~\ref{cub:variation} therefore gives strict increase
of $\rho_s/\rho$ in height on each wing at $s_0$.

\proofstep{3}{Differentiation at moving turns}
Near the upper turn $r(s)$ of the continued periodic family, transversality at $\dot y=0$ makes $r(s)$ analytic
in $s$. In physical time, $r(s)-y$ equals the squared time from the turn times a positive analytic function;
taking its signed square root and inverting parametrizes both branches analytically,
and the weight difference $V_+-V_-$ is odd in this variable. Against any smooth test weight and smooth cutoff
supported near $r(s)$, the local integral has the form $\int_0^\infty z^{1/2}F(r(s)-z,s)\,\dd z$ with $F$ smooth
and uniformly compactly supported in $z$. Differentiating under the integral sign and integrating the $r'(s)F_y$
term by parts yields
\[
 \int_0^\infty \left(z^{1/2}F_s(r(s)-z,s) + \frac{r'(s)}{2z^{1/2}}F(r(s)-z,s)\right)\dd z,
\]
with no boundary term at $z=0$. These are precisely the terms obtained by differentiating the integrand at fixed
$y$. The same calculation at the lower turn $l(s)$ (with $l(s)+z$ and $-l'(s)$),
combined with differentiating separately on the two fixed sides of $A$ away from the turns,
establishes differentiability of $M$ and of integrals against the normalized densities,
showing that differentiating the zero-extended density produces no point masses at the turns.

\proofstep{4}{The minimum at the section}
Let $\Delta$ denote either the finite difference (outer minus inner) between two neutral orbits,
or the first $s$-derivative along the continued family at $s_0$, and write $\rho,G$ for the inner or base orbit.
Then $\int_0^\infty \Delta\rho(y)\,\dd y = 0$, and $\Delta G/G = \Delta\rho/\rho$ on the open base projection
$(l,r)$. By Step~2, this ratio achieves its strict minimum at $y=A$. Outside $[l,r]$,
$\Delta G\ge 0$ in the finite-difference case (since the base density vanishes there) and $\Delta G=0$ in the
derivative case (since any fixed $y\notin[l,r]$ stays outside all sufficiently nearby projections).
Because the endpoints have measure zero, $\Delta G\ge 0$ almost everywhere outside $(l,r)$.
Consequently $\Delta G(A)<0$, for otherwise $\Delta\rho>0$ on $(l,r)\setminus\{A\}$ and $\Delta\rho\ge 0$ outside
would contradict $\int\Delta\rho=0$.

Writing $P_+,P_->0$ for the ascending and descending physical speed magnitudes $|\dot y|$,
direct differentiation of $V_\pm$ gives on either wing
\begin{equation}\label{ext:Gprime}
 G'(y) = -\frac{h(y)}{M}\left(\frac{V_+}{P_+} + \frac{V_-}{P_-}\right).
\end{equation}
Thus $G$ increases strictly on $(l,A)$ and decreases strictly on $(A,r)$, attaining its maximum at $y=A$.
For every $y\in(l,r)\setminus\{A\}$ we therefore have
\[
 \Delta G(y) > \frac{\Delta G(A)}{G(A)}\,G(y) \ge \Delta G(A),
\]
and since $\Delta G(A)<0\le \Delta G(y)$ almost everywhere outside $(l,r)$,
the strict inequality $\Delta G(y)>\Delta G(A)$ holds for almost all $y\in(0,\infty)$.

\proofstep{5}{The affine variation}
Set
\[
 \lambda = \frac{(1+q)t^2-j}{A},\qquad
 \mathcal B = xy + Cy^2 + qtx + \lambda y + (1+q)t^2,\qquad
 b_0 = 2q\lambda - (1+q)t.
\]
Expanding in~\eqref{ext:eq} yields the exact polynomial identity
\begin{equation}\label{ext:det}
 -\det(X,Y) = X\cdot\nabla\mathcal B - (\diver X)\mathcal B + b_0 Q - \frac{R(A)}{A}\,y(1+y).
\end{equation}
Indeed, moving the first three terms on the right-hand side to the left yields
\[
 -(1+y)P - \bigl((1+q)x + Cy/t + \lambda + b_0\bigr)Q + (x/t + 1 - A + y)\mathcal B,
\]
in which all $x^2$- and $x$-terms cancel, leaving $(\lambda-CA-e)y(1+y) = -(R(A)/A)\,y(1+y)$.
Because $w_0\bigl(X\cdot\nabla\mathcal B - (\diver X)\mathcal B\bigr) = \frac{\dd}{\dd\tau}(w_0\mathcal B)$,
its integral over $[0,T_0]$ equals the endpoint difference $\bigl(w_0(T_0)-1\bigr)\mathcal B(s,A)$,
which vanishes at neutrality and has vanishing first $s$-derivative at $s_0$ along the continued family. Define
\[
 \mathcal S = \frac{\int_0^{T_0} w_0\,y(1+y)\,\dd\tau}{\int_0^{T_0} w_0 Q\,\dd\tau}.
\]
By~\eqref{ext:tour} and~\eqref{ext:det}, we have $D_Y/D_j = b_0 - \bigl(R(A)/A\bigr)\mathcal S$ at every neutral
orbit and to first order along the continued family at $s_0$. Since $j'(s_0)=0$,
differentiating along the continued family at $s_0$ gives the fixed-field derivative $\partial_s(D_Y/D_j)$ there.

\proofstep{6}{Cancellation of the pole}
Put $B_0(y) = y^{1-2q}/(y-A)$. Rewriting the numerator of $\mathcal S$ as an integral in $y$ using $\dd\tau =
|\dd y|/P_\pm$ and substituting~\eqref{ext:Gprime} yields, for each tour separately,
\[
 \mathcal S = -\left(\int_l^A + \int_A^r\right) B_0(y)G'(y)\,\dd y,
\]
with one-sided values $G(A^-),G(A^+)$ at $A$. As $s$ varies at fixed $A$,
the section speeds stay bounded away from zero on a common neighborhood, so the weights, speeds,
and their first $s$-derivatives are uniformly bounded near $y=A$. Since $M>0$ and $h(A)=0$,
equation~\eqref{ext:Gprime} implies $|\partial_s^j G'(y)|\le K|y-A|$ ($j=0,1$) uniformly on each side of $A$,
and integrating gives quadratic vanishing of $\partial_s^j\bigl(G(y)-G(A^\pm)\bigr)$ at $y=A$.
Subtracting the one-sided value on each side and integrating by parts using the zero extension of $G$ gives
(since $0<q<1/3<1/2$ makes $B_0$ vanish at $0$ and $\infty$, eliminating boundary terms)
\[
 \mathcal S = \int_0^A B_0'(y)\bigl(G(y)-G(A^-)\bigr)\,\dd y
            + \int_A^\infty B_0'(y)\bigl(G(y)-G(A^+)\bigr)\,\dd y.
\]
Here the quadratic vanishing of $G(y)-G(A^\pm)$ cancels the double pole of $B_0'$ at $y=A$,
while the moving endpoints stay away from $A$. Because the one-sided values agree at neutrality and through the
first derivative at $s_0$, applying $\Delta$ gives
\begin{equation}\label{ext:intS}
 \Delta\mathcal S = \int_0^\infty B_0'(y)\bigl(\Delta G(y)-\Delta G(A)\bigr)\,\dd y < 0,
\end{equation}
because $\Delta G(y)-\Delta G(A)>0$ almost everywhere by Step~4 and
\[
 B_0'(y) = -y^{-2q}\,\frac{2qy+(1-2q)A}{(y-A)^2} < 0 \qquad (y>0,\ y\neq A).
\]
Since $-R(A)/A = (1+A)\alpha/A > 0$, both strict ordering conclusions for $D_Y/D_j$ follow.
\certref{cert_05_extremal.py}{verify_separating_variation_and_rescaling}
  {$X,Y,\mathcal B$ and $B_0(y)=y^{1-2q}/(y-A)$ for $y>0$, $y\ne A$.
  The identities impose no orbit hypotheses.}
  {The checks give~\eqref{ext:det} and $y^{2q}B_0^\prime=-(2qy+(1-2q)A)/(y-A)^2$.
  The ordering of the variation ratios uses the argument above.}
\end{proof}

\begin{lemma}[Increasing the coefficient at fixed quadratic part]\label{ext:rescale}
Consider~\eqref{ext:eq} under $A>0$, \eqref{ext:angular}, and~\eqref{ext:strict}. Then $A>2$, $e<0$,
and with $\xi=(1-2q)(1+q)t^2/k>0$,
\begin{equation}\label{ext:I}
 -e = (\theta+\xi)(A-1) + \beta + \alpha.
\end{equation}
Fix $q,C$. Setting $Z=kA-1-q$, define the parameter direction
\begin{equation}\label{ext:restored}
 \delta A = -\frac{Z}{1+A},\qquad
 \delta e = (1-2q)C - \frac{e}{1+A},\qquad
 \delta j = -\frac{2j}{1+A}.
\end{equation}
Then $\delta e > 0$. For periodic orbits in $y>0$ surrounding the same strong attracting focus below $A$,
all three conclusions of Lemma~\ref{ext:variation} hold with the direction~\eqref{ext:restored} in place of $Y$,
in any outward section coordinate (which, together with the section itself,
may depend smoothly on the parameters) using forward physical time. Moreover, at any neutral orbit,
the ratio of the variation in~\eqref{ext:restored} to the $j$-variation of the displacement is independent of the
choice of outward section coordinate.
\end{lemma}

\begin{proof}
Identity~\eqref{ext:I} follows directly from~\eqref{ext:interpolate} by substituting $C=\theta-q(1+q)t^2/k$.
Since $p>p_*>2/3$, we have $A>2$, and every summand on the right-hand side of~\eqref{ext:I} is strictly positive,
so $e<0$.

To restore the normalization~\eqref{ext:eq} along the perturbed family $X+uY+v\,\partial_j X$,
divide both coordinates $(x,y)$ and multiply physical time $\tau$ by the magnitude $D_1>0$ of the negative
damping root. Let $d$ and $g$ denote the coefficient of $x$ in $P$ and the constant term in $Q$ after variation.
Their base values are $1-A$ and $At$. The root $D_1$ satisfies $D_1^2 - dD_1 - (1+2q)g = 0$.
At the base field $u=v=0$, we have $D_1=1$; since $\partial_u d=-q$ and $\partial_u g=(1+q)t$,
differentiating the quadratic gives $\partial_u D_1 = (-q + (1+2q)(1+q)t)/(2-d) = 1/(1+A)$,
while $\partial_v D_1 = 0$. After rescaling, the homogeneous quadratic coefficients $(q,C)$ are unchanged,
the damping coefficients satisfy $g/D_1^2 = t(1-d/D_1)$, and the normalized parameters are $(1-d/D_1,\, e/D_1,\,
j/D_1^2)$ (with $e,j$ denoting the varied coefficients). Differentiating at $u=v=0$ yields
precisely~\eqref{ext:restored} in the $u$-direction and $(0,0,1)$ in the $v$-direction.
This determines the first variations of the normalized return map for any smooth parameter family having these
coefficient derivatives.

Near each periodic orbit, composing the coordinate rescaling with the flow to any smoothly parameter-dependent
transverse section provides a single parameter-dependent conjugacy $s=\phi(r)$ between the fixed-section
coordinate $s$ of Lemma~\ref{ext:variation} and the chosen outward section coordinate $r$,
valid simultaneously for both parameter variations. Because the flow between transverse sections preserves the
two sides of a periodic orbit, $\phi'(r)>0$ whenever both coordinates increase outwards.
Let $\widetilde D$ denote the displacement in the coordinate $r$. Differentiating the conjugacy relation
$\phi(r+\widetilde D) = \phi(r) + D(\phi(r))$ along either parameter variation $\delta$ yields
\[
 \phi'(r+\widetilde D)\,\delta\widetilde D
 = (\delta D)(\phi(r)) + \bigl(1+D'(\phi(r))\bigr)\delta\phi(r) - \delta\phi(r+\widetilde D).
\]
At a base zero of order $m$, Taylor expansion shows that the last two terms together vanish to order at least
$m-1$ in $r$. Hence at any neutral orbit ($m\ge 2$), the last two terms vanish at the orbit,
so both parameter variations acquire the exact same positive factor $1/\phi'(r)$,
leaving their ratio completely unchanged across all outward sections. At a contact of order $m\ge 3$,
the last two terms vanish to order at least two, so differentiating the ratio with respect to $r$ multiplies the
$s$-derivative of $D_Y/D_j$ by $\phi'(r)>0$. Thus all three conclusions of Lemma~\ref{ext:variation} transfer
verbatim to the direction~\eqref{ext:restored} in any smoothly varying outward section coordinate.

Finally, substituting $C=\theta-q(1+q)t^2/k$ and~\eqref{ext:I} into $\delta e$ in~\eqref{ext:restored} yields the
exact decomposition
\[
 \delta e = 2(p-q)\theta + (2p-1-q)\xi + \frac{\beta+\alpha}{1+A}.
\]
Because $p>p_* = 2(2-q)/5$ and $0<q<1/3$, we have $p-q>0$ and
\[
 2p - 1 - q > 2p_* - 1 - q = \frac{3(1-3q)}{5} > 0,
\]
so every term in $\delta e$ is strictly positive.
\certref{cert_05_extremal.py}{verify_separating_variation_and_rescaling}
  {Vary $X$ in direction $Y$ and differentiate the scale at $D_1=1$. For positivity take $0<q<1/3$,
  $p_*<p<1$ and $\theta,\alpha,\beta>0$, without requiring $\beta>\theta$ or $\ell>f(p)$.}
  {The checks give $\partial_uD_1=1/(1+A)$,~\eqref{ext:restored},~\eqref{ext:I} and the decomposition proving
  $\delta e>0$.}
\end{proof}

Multiple-cycle bifurcations were studied by Fran\c{c}oise and Pugh~\cite{FP} and Perko~\cite{PerkoMultiple}.
Here the parameter increasing $e$ must be nonnegative, and the same perturbation must split zeros at several
radii. The order of the variation ratios will ensure this simultaneous splitting.

\begin{lemma}[Splitting zeros with a one-sided parameter]\label{ext:unfold}
Let the displacement $D(r,a,b)$ be real analytic on a neighborhood of $[L,R]\times\{(0,0)\}$. At $a=b=0$,
assume that $D(L)<0$, $D(R)\neq 0$, and that the zeros of $D(\cdot,0,0)$ in $(L,R)$ have total multiplicity at
least four. Suppose that at $a=b=0$:
\begin{enumerate}
 \item $D_b > 0$ at every nonsimple zero;
 \item the values of $D_a/D_b$ at any two nonsimple zeros decrease strictly in their order in $r$;
 \item $\partial_r(D_a/D_b) < 0$ at every upward triple zero.
\end{enumerate}
Then either $D(\cdot,0,0)$ has a downward triple zero or a zero of order at least four in $(L,R)$,
or else there exist arbitrarily small parameters $(a,b)$ with $a\ge 0$ for which $D(\cdot,a,b)$ has at least four
distinct simple zeros in $(L,R)$.
\end{lemma}

\begin{proof}
Assume that every base zero of $D(\cdot,0,0)$ in $(L,R)$ is simple, double,
or an upward triple; we will construct arbitrarily nearby $(a,b)$ with $a\ge 0$ having at least four simple zeros
in $(L,R)$. Isolate the base zeros in pairwise disjoint small closed subintervals of $(L,R)$ on whose endpoints
$D(\cdot,0,0)$ is nonzero. Under any sufficiently small perturbation,
every odd-order zero retains at least one sign change inside its subinterval,
and a double zero opens into two sign changes whenever the perturbation moves its value strictly opposite to the
sign of $D(\cdot,0,0)$ at its subinterval endpoints.

Write $F=D_a/D_b$ near each nonsimple zero. Note that $F$ need not be monotone between nonsimple zeros; its
derivative is tested only at upward triples. To split an upward triple at $r_0$,
take $a>0$ small and solve $D(r_0,a,b(a))=0$ via $D_b(r_0)>0$, which gives $b'(0)=-F(r_0)$.
Along this curve $(a,b(a))$, the slope $D_r(r_0,a,b(a))$ varies at rate $D_b(r_0)F'(r_0)<0$,
turning $r_0$ into a downward crossing and therefore forcing two additional crossings,
one on each side inside its isolating subinterval (three sign changes in all). Simultaneously,
at every other nonsimple base zero $r$, the value $D(r,a,b(a))$ varies at rate $D_b(r)\bigl(F(r)-F(r_0)\bigr)$,
which is strictly positive for $r<r_0$ and strictly negative for $r>r_0$ by hypothesis~(2).

We now classify by the number of odd-order base zeros in $(L,R)$:
\begin{enumerate}
 \item If there are at least four odd base zeros, then four sign changes already exist at $a=b=0$.
 If there are two or three odd base zeros, then the multiplicity bound $\ge 4$ guarantees either a double zero
 (which opens into two sign changes upon shifting $b$ with the appropriate sign at $a=0$) or an upward triple
 (which splits into three sign changes as above at $a>0$, adding two to the remaining odd zeros).
 In every case we obtain at least four sign changes.
 \item Suppose there is exactly one odd base zero $r_*$. Since $D(L)<0$,
 away from double zeros $D(\cdot,0,0)$ is strictly negative on $[L,r_*)$ and strictly positive on $(r_*,R]$.
 If $r_*$ is an upward triple, then the total multiplicity $\ge 4$ requires at least one double zero; splitting
 $r_*$ with $a>0$ raises $D$ at every inner double (where the surrounding sign is negative) and lowers $D$ at
 every outer double (where the surrounding sign is positive), opening every double and giving at least five sign
 changes. If instead $r_*$ is simple, there are at least two doubles.
 If two doubles lie on the same side of $r_*$, varying $b$ alone (at $a=0$) opens both into four sign changes,
 plus one at $r_*$. If one double lies at $r_1<r_*$ and another at $r_2>r_*$,
 choose a constant $c$ strictly between $F(r_2)$ and $F(r_1)$ (possible since $F(r_1)>F(r_2)$) and take $a>0$,
 $b=-ca$; then $D$ increases at $r_1$ and decreases at $r_2$, opening both doubles and giving at least five sign
 changes.
 \item If there are no odd base zeros, then $D(\cdot,0,0)\le 0$ on $[L,R]$ and there are at least two doubles;
 increasing $b>0$ at $a=0$ opens every double, giving at least four sign changes.
\end{enumerate}

It remains to ensure that the four selected sign-changing zeros are simple. Near simple base zeros,
$D_r$ remains nonzero. Near nonsimple base zeros, $D_b>0$ persists. Fixing $a\ge 0$ at the small value just
chosen, at any selected crossing that is still nonsimple we may solve $D(r,a,b)=0$ locally for $b=\beta(r)$ as an
analytic function of $r$. Since $D_b>0$, at a crossing $r_0$ of odd order $m$ we have
$\beta(r)-\beta(r_0)=(r-r_0)^m u(r)$ with $u$ analytic and $u(r_0)\ne 0$.
Hence $\beta$ is strictly monotone near $r_0$ with nonzero derivative off $r_0$.
Every sufficiently small nonzero adjustment of $b$ therefore gives one simple zero near each remaining nonsimple
crossing while preserving all already-simple crossings. One such tiny adjustment of $b$ yields at least four
distinct simple zeros in $(L,R)$ at $a\ge 0$.
\end{proof}

\begin{remark}[Why two variations are useful]\label{rem:variations}
An elementary model of the second splitting case is
\[
 D(r,a,b) = (r-2)\bigl((r-1)^2(r-3)^2 - a\bigr) + b,\qquad 0\le r\le 4.
\]
At $a=b=0$, the displacement is negative on both sides of the inner double $r=1$ and positive on both sides of
the outer double $r=3$, so varying $b$ alone opens only one of the two doubles.
Here $D_a/D_b = 2-r$ decreases strictly, taking the values $1$ and $-1$ at the two doubles.
For $0<a<1$ and $b=0$, both doubles open simultaneously and the simple zero persists,
giving the five simple zeros $2$ and $2\pm\sqrt{1\pm\sqrt{a}}$. In the extremal selection below,
we may only move $a$ in the direction $a\ge 0$ that increases $e$, which is precisely why the sign of the
ordering in Lemma~\ref{ext:variation} is essential.
\end{remark}

The next theorem turns a count of four cycles into a condition at one orbit.
Only the derivative conditions~\eqref{ext:adverse} are needed at that orbit in
Section~\ref{sec:main_proofs}.

\begin{theorem}[Selection at fixed quadratic coefficients]\label{ext:contact}
Fix $q,C$ satisfying~\eqref{ext:angular}. Suppose that for some $A>0$, $e$, $j$ satisfying~\eqref{ext:strict},
the field~\eqref{ext:eq} has at least four hyperbolic limit cycles surrounding a strong attracting focus in
$y>0$. Then for the same $q,C$ there exist coefficients $A>0$, $e$, $j$ still satisfying~\eqref{ext:strict} and a
regular periodic orbit in $y>0$ surrounding a strong attracting focus of ordinate $0<y_0<A$ such that
\begin{equation}\label{ext:adverse}
 D = D' = D'' = 0,\qquad D''' \le 0,
\end{equation}
where $D$ is the forward physical return displacement in a section coordinate increasing outwards.

\emph{Additional multiplicity bound.} Counting outwards from the focus up to and including
the selected orbit, the sum of the regular return multiplicities is at least four.
\end{theorem}

\begin{proof}
The hypothesis gives a triple in $\mathcal A(q,C)$ with coefficient $e_0<0$.
Choose a sequence in this class with $e_m\ge e_0$ and $e_m\to\bar e(q,C)$.
By Lemma~\ref{ext:rescale} and~\eqref{ext:I},
every term of the sequence satisfies
\[
 2 < A_m \le 1 + \frac{|e_0|}{\theta+\xi},\qquad
 0 < \beta_m + \alpha_m \le |e_0|,
\]
and hence $j_m$ is uniformly bounded as well by~\eqref{ext:interpolate} in Lemma~\ref{ext:fold}.
Passing to a convergent subsequence $(A_m,e_m,j_m)\to(\bar A,\bar e,\bar j)$,
Lemma~\ref{ext:boundary} produces a limiting strong attracting focus in $y>0$ and a bounded regular periodic
orbit such that all strict inequalities~\eqref{ext:strict} hold at $(\bar A,\bar e,\bar j)$ and the sum of
regular return multiplicities up to and including this orbit is at least four.

Evaluate the coefficient velocity $(\delta A,\delta e,\delta j)$ of~\eqref{ext:restored} at $(\bar A,\bar e,\bar
j)$ and consider the two-parameter affine family
\[
 (A,e,j) = (\bar A,\bar e,\bar j) + a(\delta A,\delta e,\delta j) + b(0,0,1).
\]
By Lemma~\ref{ext:rescale}, $\delta e>0$, so $e\ge\bar e$ whenever $a\ge 0$. For all sufficiently small $(a,b)$,
the strict inequalities~\eqref{ext:strict} and the strong attracting focus persist.

Centering polar coordinates on the uniquely continued focus, Lemma~\ref{geom:disk} yields a real analytic
one-turn radial displacement $D(r,a,b)$ defined jointly in radius and parameters through the limiting outer
orbit. At $a=b=0$, $D(r,0,0)$ starts strictly negative near $r=0$; by analyticity we may pick $L>0$ strictly
below all positive zeros of $D(\cdot,0,0)$ and $R$ slightly beyond the limiting outer orbit,
before any further zero, so that $D(L,0,0)<0$, $D(R,0,0)\neq 0$, and the zeros in $(L,R)$ have total multiplicity
at least four. By Lemma~\ref{ext:rescale}, the radial displacement $D(r,a,b)$ satisfies all three variation
hypotheses of Lemma~\ref{ext:unfold}.

If arbitrarily small parameters $(a,b)$ with $a\ge 0$ gave four distinct simple zeros of $D(\cdot,a,b)$ in
$(L,R)$, then the corresponding field would lie in the strict domain~\eqref{ext:strict} with $e\ge\bar e$ and
possess four hyperbolic limit cycles surrounding a strong attracting focus in $y>0$.
Increasing $e$ slightly at fixed $A,j$ would then preserve both the four hyperbolic cycles and the strict
inequalities, yielding a field in the admissible class with $e>\bar e$, contradicting the definition of $\bar e$.

Lemma~\ref{ext:unfold} therefore implies that at $(\bar A,\bar e,\bar j)$,
the displacement $D(\cdot,0,0)$ has either a zero of order at least four or a downward triple zero in $(L,R)$,
giving a regular periodic orbit satisfying~\eqref{ext:adverse}. If it is a downward triple zero,
then $D(\cdot,0,0)$ is strictly positive immediately inside it and strictly negative near $L$,
so at least one odd-order zero precedes it; in either case, the sum of regular return multiplicities up to and
including the selected orbit is at least four. The orbit lies on or inside the limiting outer orbit in $y>0$,
and by Lemma~\ref{ext:coefflimit} its focus satisfies $0<y_0<A$. Because $q$ and $C$ are fixed throughout,
any initial quadratic exclusion (such as $C\neq q/(1-2q)^2$) persists automatically. Finally,
rescaling by $D_1>0$ preserves the direction of physical time, and at any zero of order at least three,
changing the section coordinate from $r$ to $\chi(r)$ divides the cubic displacement coefficient by
$\chi'(r)^2>0$ at the zero (even if $\chi$ reverses orientation), so~\eqref{ext:adverse} holds in every outward
section coordinate.
\end{proof}


\partbanner{Reduction to the Extremal Family}{%
Part~II classifies generic planar quadratic systems by the homogeneous quadratic part $Q$ and its Jacobian
determinant $H=\det DQ$. Any nest of four hyperbolic cycles is excluded directly or reduced to the Section~5
extremal family in the positive-definite and indefinite cases. We also prove the distribution law for two
occupied nests.}

\section{Two positive damping zeros and the focus below both roots}\label{sec:twozeros}

Sections~\ref{sec:onedir} and~\ref{sec:posdef_ratios}--\ref{sec:indef_sources} use the one- and two-cycle bounds
proved here. Section~\ref{sec:oblique} uses the residue bounds of Lemma~\ref{two:middle} at a single neutral
orbit. When the mechanical reduction of Lemma~\ref{geom:mechlemma} yields a damping coefficient with two simple
positive zeros, zero divergence flux forces every periodic orbit in $y>0$ to cross at least one of them.
For a strong focus there are three possible positions, between the zeros, above both
or below both. Each estimate also has coefficient restrictions. Earlier uniqueness and two-cycle criteria for
generalized Li\'enard and quadratic systems via width comparisons and rotated vector fields were developed by
Filippov~\cite{Filippov}, Duff~\cite{Duff}, Z.~Zhang~\cite{ZhangZF,ZhangBook}, Cherkas~\cite{Cherkas},
Coppel~\cite{Coppel,CoppelQuadratic}, and Ye~\cite{Ye}.

Subsection~\ref{subsec:two-width} builds the general comparison tools for two positive damping zeros.
Cutting an orbit that crosses both zeros at the unique interior level of equal speed magnitudes splits its log
multiplier into two matched pairs (Lemmas~\ref{two:width}--\ref{two:widthtest}).
When the width comparison does not exclude neutral orbits, we determine the sign of the second return derivative
(Lemma~\ref{two:neutral}) and bound cycles by annular continuation and damping amplification
(Lemmas~\ref{two:annulus}--\ref{two:amplify}), supplemented by an independent comparison for middle damping with
$C^1$ joins (Lemma~\ref{two:independent}) and a deformation for sources with only one active damping zero
(Lemma~\ref{two:nonpositive}).

Subsection~\ref{subsec:two-straddle} applies these tests to foci between the damping zeros or above both
(Propositions~\ref{two:straddle}--\ref{two:positive}) and records necessary coefficient bounds for reversed
damping with two positive residues (Lemma~\ref{two:middle}). Subsection~\ref{sec:below} then settles the
case of a focus below both damping zeros for $q>1$ under the signs in Proposition~\ref{two:below}, combining the projection bound of
Lemma~\ref{two:projection} with unequal-height curvature comparisons
(Lemmas~\ref{below:vtest}--\ref{below:well}), neutral asymmetry ordering (Lemma~\ref{below:order}),
and an exterior variational deformation (Lemma~\ref{below:variation}) to prove Proposition~\ref{two:below}.

The table lists the tests in their respective units. In~\eqref{two:units}, the zeros
are $1,K$ and $L=(1-q)C+\gamma$. In~\eqref{below:eq}, $L=(q-1)c$.
The last row uses the reversed damping sign and rescales the upper zero to $1$.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Index & Other conditions & Conclusion & Result\\
\midrule
$0<q<1$ & $1<m<K$ and ($U,V\ge0$ or $L<0$) & At most one & Prop.~\ref{two:straddle}\\
$0<q<1$ & $L<0$ & At most two distinct & Prop.~\ref{two:negative}\\
$-\tfrac12<q<1$, $q\ne0$ & $L\ge0$ & At most two distinct & Prop.~\ref{two:positive}\\
$q>1$ & $0<m<1$, $c,u,V>0$ & Multiplicity at most two & Prop.~\ref{two:below}\\
$q>1$ & $\max(0,A)<m<1$, $b_1,a,b>0$ & Necessary inequalities & Lemma~\ref{two:middle}\\
\bottomrule
\end{tabular}
\end{center}
The rows can overlap and do not cover arbitrary coefficients.
With one real direction the remaining generic indices $q<0$ and $q>1$
are treated by Proposition~\ref{one:twopos}. With three directions,
Sections~\ref{sec:posdef_ratios}--\ref{sec:indef_sources} choose charts to which these tests apply.

\paragraph{Notation by calculation.}
In Subsection~\ref{subsec:two-width}, $P$ is the forward return, $D=P-\id$,
and $Q,T$ are the responses of Lemma~\ref{flight:response}.
In~\eqref{two:units} and~\eqref{two:rev}, $P=1+2q$ and $\gamma=q(q+1)/P^2$.
The exponent $p=1-q$ of~\eqref{two:units} becomes $p=q-1$ in~\eqref{below:eq}.
In Subsection~\ref{sec:below}, $P,N$ are the speeds and $Z$ their relative difference.
In~\eqref{two:widthformula}, $Z$ is their product.

\subsection{Width comparison, amplification, and middle damping}\label{subsec:two-width}

Consider the damped mechanical system
\begin{equation}\label{two:well}
  \dot\xi = v,\qquad \dot v = a(\xi)v - g(\xi),
\end{equation}
on a position interval in which the restoring term $g$ has a unique zero $m$, which is simple,
and $g(\xi)$ has the sign of $\xi-m$. Take $a$ continuous with $C^1$ extensions from each of finitely many
position intervals. In Lemmas~\ref{two:width}--\ref{two:neutral}, $g$ is continuous and $C^1$ near both turns and
off the active zeros of $a$, with one-sided $C^1$ extensions at those zeros (so $g$ may have different one-sided
derivatives at a damping zero crossed transversely, while remaining $C^1$ near each turn even if a turn lies at a
damping zero). In Lemmas~\ref{two:annulus}, \ref{two:amplify}, \ref{two:independent}, and~\ref{two:nonpositive},
the restoring term $g$ is fixed and $C^1$ throughout the well.

Initially take $a$ positive between two simple zeros and negative outside; a simple zero at a join of position
intervals is understood to have nonzero one-sided slopes of the same sign,
and only one zero need lie in the position interval under consideration.
A zero of $a$ is called \emph{active} for a periodic orbit if it lies strictly between the two turning positions
of the orbit. Reversing position and velocity together interchanges the two ends of the projection,
whereas reversing velocity and time together replaces $a$ by $-a$ while preserving $g$.

\begin{lemma}[Widths at a common area]\label{two:width}
In~\eqref{two:well}, let $g$ be continuous and $C^1$ near both turns and off the active zeros of $a$,
with one-sided $C^1$ extensions at those zeros. Every periodic orbit in the well has at least one active zero.
If both zeros are active, the orbit splits into two pairs, each consisting of an exterior segment and the
adjacent segment between the zeros, with the two middle segments meeting at a common cut of equal speeds.
If only one zero is active, the single pair consists of two full excursions.

On each segment let $u$ denote distance from the active zero measured in $|a(\xi)|\,|\dd\xi|$.
Write $p,n$ for the larger and smaller speed magnitudes, $V=p+n$, $Z=pn$, and $A=\int_0^u V\,\dd u$.
The terminal value $A_*$ is the same on both segments of a pair. On the open segments,
\begin{equation}\label{two:widthformula}
  Z = \frac{V^2}{4} - \frac{(A_*-A)^2}{V^2},\qquad
  u_A = \frac{1}{V},\qquad
  V_A = -\frac{W}{Z},
\end{equation}
where $W = g/u_\xi$ is the force in the unit-damping equation. For this pair,
the contribution to the log multiplier is $\int_0^{A_*}(Z_i^{-1}-Z_e^{-1})\,\dd A$,
where $e$ and $i$ denote the exterior and middle segments respectively.
\end{lemma}

\begin{proof}
On the open rays $v=0$, $\xi\gtrless m$, all crossings of~\eqref{two:well} are transverse,
downwards on $\xi>m$ and upwards on $\xi<m$. Successive crossings of a simple closed curve along each ray
alternate in orientation, so the orbit has exactly two turns, one at each extremum of position.
For the signed velocities $v_+>0>v_-$ at a common position, put $I=(v_+^2-v_-^2)/2$. Then
\[
  I_\xi = a(\xi)(v_+-v_-),\qquad I=0\quad\text{at both turns}.
\]
Because $v_+-v_->0$ on the open projection, $a$ must change sign strictly between the turns,
proving that at least one zero is active. When both zeros are active, $I$ decreases on the lower exterior,
increases strictly on the middle interval where $a>0$, and decreases on the upper exterior,
so $I$ has a unique zero in the middle interval; at the lower active zero $|v_-|>v_+$,
while at the upper active zero $v_+>|v_-|$.

Read the exterior segment in forward time and the middle segment in reverse time,
using elapsed time measured in $|a|\,|\dd t|$. In both cases the larger speed travels away from the active zero,
so $p,n$ obey~\eqref{flight:speeds} and $|I|=A_*-A$ by~\eqref{flight:loss}. In particular,
$A_*$ equals the common value of $|I|$ at the active zero on both segments of the pair. From $p-n=2|I|/V$ we obtain
\[
  Z = pn = \frac{V^2-(p-n)^2}{4} = \frac{V^2}{4}-\frac{(A_*-A)^2}{V^2}.
\]
Since $A_u=V$, we have $u_A=1/V$, and summing the two speed equations in~\eqref{flight:speeds} gives $V_u =
-W(1/p+1/n) = -WV/Z$, hence $V_A = V_u/V = -W/Z$, proving~\eqref{two:widthformula}. Finally,
the integral of $|a|$ along both arcs of a segment in physical time is $\int (p^{-1}+n^{-1})\,\dd u = \int
(V/Z)\,\dd u = \int_0^{A_*} Z^{-1}\,\dd A$, with $+a=|a|$ on the middle and $-a=|a|$ on the exterior.
\end{proof}

\begin{lemma}[Comparison of widths]\label{two:widthtest}
Consider a pair as in Lemma~\ref{two:width}, allowing a cut on the middle segment.
Take $g$ continuous and $C^1$ near both turns and off the active zeros of $a$,
with one-sided $C^1$ extensions at those zeros.
\begin{enumerate}[label=(\roman*)]
\item The strict inequality $W_i>W_e$ at all equal heights on the open common height interval is impossible.
\item Suppose $W_e>0$ and $V_e<V_i$ initially in area. Then $V_e<V_i$ holds throughout the open area interval
$(0,A_*)$ if
\[
  W_i(u_i)\ge W_e(u_e) \quad\Longrightarrow\quad W_i'(u_i) > \max\bigl(0,\,W_e'(u_e)\bigr)
\]
at every two positions on the respective open segments. It suffices to impose this implication for $u_e\ge u_i$
provided $W_i$ continues increasing after any such comparison with $W_i(u_i)\ge W_e(u_e)$.
\end{enumerate}
If both segments end at turns, the roles of $e$ and $i$ may be interchanged.
\end{lemma}

\begin{proof}
In~(i), the two linear energy-difference equations in the proof of Lemma~\ref{flight:area} imply that both
exterior speeds are strictly larger than the corresponding interior speeds at all equal heights on the open
common interval. Since the exterior ends at zero speed, it cannot end earlier than the interior; its swept area
would therefore be strictly larger, contradicting the equality of terminal areas in Lemma~\ref{two:width}.
Note that this argument uses only the strict force order on the open common height interval.

For~(ii), use~\eqref{two:widthformula}. At a first equality $V_e=V_i$ in $(0,A_*)$,
we have $u_e>u_i$ by integrating $u_A=1/V$, and $(V_e-V_i)_A\ge 0$ forces $W_i(u_i)\ge W_e(u_e)$ since
$Z_e=Z_i>0$. Equality $W_i(u_i)=W_e(u_e)$ is impossible there: it gives $(V_e-V_i)_A=0$ and hence
\[
  (V_e-V_i)_{AA} = \frac{W_i'(u_i)-W_e'(u_e)}{V_e Z_e} > 0
\]
by the slope test, contradicting a first contact from below. Thus $W_i>W_e$ at the crossing.
As long as $V_e\ge V_i$ and the slope test applies, $W_i>W_e$ implies
\[
  (W_i-W_e)_A = \frac{W_i'(u_i)}{V_i} - \frac{W_e'(u_e)}{V_e}
  \ge \frac{W_i'(u_i) - \max(0,W_e'(u_e))}{V_i} > 0.
\]
If the test is restricted to $u_e\ge u_i$ and $u_i$ subsequently catches up to $u_e$,
the strict order $W_i>W_e$ persists at equal heights by that test and hence also for $u_i\ge u_e$ because $W_i$
continues increasing. Since $Z$ increases with $V$ at fixed $A$, we have $Z_e\ge Z_i$ whenever $V_e\ge V_i$;
combined with $W_i>W_e>0$, equation~\eqref{two:widthformula} gives
\[
  (V_e-V_i)_A = \frac{W_i}{Z_i} - \frac{W_e}{Z_e} > 0.
\]
Hence $V_e-V_i$ increases strictly up to $A_*$, contradicting $V_e(A_*)=0\le V_i(A_*)$.
\end{proof}

Opposite poles at the active zero, positive on the exterior and negative on the middle,
give the initial width order $V_e<V_i$ in Lemma~\ref{two:widthtest}(ii) directly from~\eqref{two:widthformula}.

To study second-order return derivatives at neutral orbits, choose one active zero as the \emph{primary} zero and
reflect $(\xi,v)\mapsto(-\xi,-v)$ if necessary so that its exterior lies on the right; a second active pair,
if present, is called \emph{secondary}. Write $M_e, M_i$ for the returned-energy maps from the primary section,
read forward and backward in physical time respectively, both starting at positive physical velocity; in
particular, $M_i$ includes the entire excursion to the left of the primary zero,
even when it crosses the secondary zero. By Lemma~\ref{flight:energy} and Convention~\ref{conv:return},
near every match both inverses exist, the forward return map is $M_i^{-1}\circ M_e$,
and its outward launch-energy displacement
\[
  D(y) = (M_i^{-1}\circ M_e)(y) - y
\]
has the sign and zero order of $\mathcal D_{ei}=M_e-M_i$. (Reversing the damping sign and section velocity,
as in~\eqref{two:rev}, yields the local return $M_e^{-1}\circ M_i$ and the sign of $\mathcal D_{ie}=M_i-M_e$.)

Let $t_e$ be the integral of $-a$ over the exterior excursion and $t_i$ the signed integral of $a$ over the whole
interior excursion, using positive physical travel time in both integrals.
At an intermediate position on either primary segment, the same notation denotes the integral from that position
to the far turn and back. On a cycle of unit multiplier, the full durations coincide at a common value $t_0>0$.
We compare the responses $z,\sigma,b,Q,T$ of Lemma~\ref{flight:response} at equal partial duration $t$.
Note that the force regularity assumed in Lemma~\ref{two:neutral} holds in all quadratic charts,
since height has a nondegenerate quadratic zero at each simple damping zero,
and also permits distinct bounded analytic corrections in $r=\sqrt{u}$ to the two section poles; at a transverse
crossing of a damping zero we compose the two one-sided passages of Lemma~\ref{flight:regular} by identifying
kinetic energies at the common position, requiring no common position derivative of $g$ there.

\begin{lemma}[Primary and secondary pairs]\label{two:neutral}
In~\eqref{two:well}, take $g$ continuous and $C^1$ near both turns and off the active zeros of $a$,
with one-sided $C^1$ extensions at those zeros. On each piece of nonzero damping assume the force is analytic up
to an ordinary turn, allowing $C^1$ joins of one-sided analytic pieces. At each active zero, on either side,
require $rW(r^2)$ to be analytic up to $r=0$. Let the cycle have unit multiplier,
and suppose that a secondary pair, if present, contributes strictly negatively to the log multiplier and has
exterior force slope less than $1/4$ (the first condition holds in particular if its exterior force is positive
and its middle force is negative).
\begin{enumerate}[label=(\roman*)]
\item If $z_e<z_i$ on $0<t<t_0$ and the primary exterior satisfies the hypotheses of Lemma~\ref{flight:barrier},
then $D''<0$.
\item Suppose the primary exterior force has $W_e''<0$ throughout and is positive up to a possible final
nonpositive interval in $t$. Suppose $W_i'$ is continuous on the open primary middle segment and $W_i''>0$ at
every equality $W_i'=W_e'$ sampled at a common $0<t<t_0$. Then~(i) applies provided $z_e<z_i$ just before $t_0$;
opposite poles with the negative pole on the primary exterior suffice for this terminal order.
\end{enumerate}
The conclusions remain valid if the interior turn lies at the secondary damping zero. In~(ii),
the interior may have a $C^1$ join provided the sampled slopes at that join are unequal.
\end{lemma}

\begin{proof}
\proofstep{1}{Neutral curvature identity and initialization near $t=0$}
By Lemma~\ref{flight:energy}, $M_j' = \exp(-t_j)$ for $j=e,i$, including the signed interior excursion.
At a neutral match $M_e'=M_i'$, so the full durations agree at $t_0>0$.
Differentiating $M_i(y+D(y)) = M_e(y)$ twice at $D=D'=0$ gives
\begin{equation}\label{two:dd}
  D'' = \frac{M_e''-M_i''}{M_i'} = t_{i,y} - t_{e,y}.
\end{equation}
For the secondary pair, if its exterior force is positive and its middle force is negative,
then~\eqref{two:widthformula} shows that the exterior width decreases with area while the middle width increases
from their common initial value; the smaller exterior product $Z_e<Z_i$ gives the longer duration and hence a
strictly negative contribution to the log multiplier.

On the open primary segments, \eqref{flight:velocity}, \eqref{flight:input},
and the $T$-equation in~\eqref{flight:tg} hold locally with the full signed partial duration $t$. Indeed,
on either primary segment,
\[
  t_u = -\frac{1}{p}-\frac{1}{n},\qquad
  (\delta t)_u = \frac{E_+}{p^3}+\frac{E_-}{n^3},\qquad
  \frac{E_+}{E_-} = e^t.
\]
The first two identities depend only on the two short passages between adjacent fixed positions,
while the third follows by integrating the divergence along the entire arc beyond the position (with $E_+$ on the
outgoing leg and $E_-$ on the returning leg of the primary excursion).
Together they yield the same differential equation for $T=\delta t/Q$ as at an ordinary turn.

When a secondary pair is present, let $u_c$ be the height of the cut on the primary middle segment and $d_2<0$
the secondary contribution to the log multiplier. Then
\[
  t_i(u) = d_2 + \int_u^{u_c}\bigl(p(h)^{-1}+n(h)^{-1}\bigr)\,\dd h.
\]
Moving toward the primary section, $t_i$ increases strictly from $d_2<0$ to $t_0>0$,
so $t_i=0$ occurs at a regular interior point between the cut and the primary section,
where $z_i>0$ and $\sigma_i$ is finite. If instead the interior turn lies exactly at the secondary damping zero
$\xi_{\rm turn}$, put $x=\xi-\xi_{\rm turn}>0$. Since $g(\xi_{\rm turn})\ne 0$ and the zero of $a$ is simple,
there exist constants $c_1,c_2>0$ such that both speeds are asymptotic to $c_1\sqrt{x}$ and $a(\xi)\sim c_2 x$ as
$x\downarrow 0$. Integrating yields
\[
  t_i \sim \frac{4c_2}{3c_1}\,x^{3/2},\qquad
  \frac{p^2-n^2}{2} \sim \frac{4c_1c_2}{5}\,x^{5/2},
\]
and therefore $z_i\sim 3t/10$ and $\sigma_i\sim 1/(3t)$ as $t\downarrow 0$.
Since the ordinary exterior turn satisfies $z_e\sim t/6$ and $\sigma_e\sim 1/t$ by Lemma~\ref{flight:response},
in both non-ordinary cases we obtain $(z_i,-b_i)>(z_e,-b_e)$ in both coordinates for all sufficiently small $t>0$.

\proofstep{2}{Deduction of the strict asymmetry order in~(ii)}
Since both heights $u_e(t), u_i(t)$ decrease strictly in $t$, at any equality $W_i'(u_i(t))=W_e'(u_e(t))$ in
$(0,t_0)$ the time derivative of $W_i'-W_e'$ is
\[
  W_i''\dot u_i - W_e''\dot u_e < 0.
\]
Hence the sampled input difference $W_i'-W_e'$ can change sign only from positive to negative.
If both turns are ordinary, it must be positive near $t=0$, for otherwise cooperation in
Lemma~\ref{flight:response} would give $z_i\le z_e$ throughout, contradicting the terminal order $z_e<z_i$ just
before $t_0$. In the cut and secondary-zero turn cases, the strict initial order $(z_i,-b_i)>(z_e,-b_e)$
established in Step~1 holds for small $t>0$. As long as $W_i'\ge W_e'$,
cooperation preserves $(z_i,-b_i)>(z_e,-b_e)$. Once $W_i'<W_e'$, any first equality $z_e=z_i$ forces $\dot
z_e\ge\dot z_i$ and hence $-b_e\ge -b_i$ by~\eqref{flight:input}; cooperation then preserves
$(z_e,-b_e)\ge(z_i,-b_i)$ to $t_0$, contradicting $z_e<z_i$ just before $t_0$.
Opposite poles with the negative pole on the primary exterior imply $\dot z_e-\dot z_i>0$ near $t_0$ since the
section speeds agree, giving $z_e<z_i$ just before $t_0$. Finally, $W_e''<0$ implies that $W_e'$ increases
strictly in $t$, so the exterior satisfies the hypotheses of Lemma~\ref{flight:barrier}.

\proofstep{3}{Proof of~(i) via the first-variation barrier}
If both turns are ordinary, Lemma~\ref{flight:barrier} directly yields $T_e>T_i$ through the primary section.
In the cut and secondary-zero turn cases, it suffices by Lemma~\ref{flight:barrier} to prove $T_i<0<T_e$ for
small $t>0$.

Recall that under a positive launch-energy variation $\delta y>0$ at the primary section,
both speeds increase strictly at every fixed interior position. Indeed,
in the undivided equation~\eqref{two:well}, the fixed-position energy variation $Y=\delta(v^2/2)$ satisfies
$Y_\xi = (a/v)Y$ on each signed velocity graph; at the moving turn the coefficient $a/v$ is integrable (because
$v$ vanishes to square-root order while $g\ne 0$) and both limiting variations agree with $g(\xi_{\rm
turn})\,\delta\xi_{\rm turn}$ by $(v^2/2)_\xi = av - g$, so both variations are strictly positive everywhere.

In the case of a cut, keep fixed the interior position where $t_i=0$ on the given orbit and vary the primary
launch. Splitting the partial duration at the fixed secondary zero avoids differentiating the cut position: the
integral of $a(|v_+|^{-1}+|v_-|^{-1})$ between the two fixed positions decreases strictly (even where the speeds
exchange order), while the remaining term is minus the duration of the secondary exterior excursion,
whose magnitude increases strictly by Lemma~\ref{flight:dirichlet} because its launch energy increases and its
exterior slope is below $1/4$. Thus $\delta t_i<0$ at $t_i=0$.

In the case of a turn at the secondary zero $\xi_{\rm turn}$, fix an interior position near $\xi_{\rm turn}$.
We claim that the variation of its partial duration is obtained by differentiating $a(\xi)(p^{-1}+n^{-1})$ under
the integral sign with no endpoint term. Since the turn is transverse to $v=0$,
a launch increment $\varepsilon$ shifts the turn by $O(|\varepsilon|)$.
Integrating $(v^2/2)_\xi = av - g$ with $g(\xi_{\rm turn})\ne 0$ shows that both perturbed speeds are bounded
above and below by positive constants times the square root of distance from the moving turn.
On a strip of width $C|\varepsilon|$ about the unperturbed turn (with $C$ more than twice the turn-shift
constant), we have $a(\xi)=O(|\varepsilon|)$, so both the old and new integrals over the strip are
$O(|\varepsilon|^{3/2})$. Outside the strip, the energy variations are uniformly bounded by their linear
equations with integrable coefficients $a/v$; multiplying by $a(\xi)=O(x)$ yields an integrable majorant
$O(x^{-1/2})$ for the difference quotient, where $x$ is distance from the old turn.
By dominated convergence the claim holds (including for continuous piecewise $C^1$ damping coefficients).
Because $a>0$ on the open integration interval and both speed variations are strictly positive,
the derivative is strictly negative.

Hence $T_i<0<T_e$ for small $t>0$ in both non-ordinary cases. Lemma~\ref{flight:barrier} propagates $T_e>T_i$
through the primary section, taking section limits by Lemma~\ref{flight:regular} on the two short passages
composed with the intervening undivided motion (and using the strip estimate above at an exceptional turn).
At the primary section $Q_i=Q_e>0$ for equal launch variations, so $t_{e,y}>t_{i,y}$ and~\eqref{two:dd} gives $D''<0$.

Finally, passing to any other outward section via a $C^1$ map $r=\rho(y)$ with $\rho'(y_0)>0$ at the neutral
launch $y_0$ preserves the sign whenever both second return derivatives exist,
since the new displacement $\widetilde D$ satisfies
\[
  \widetilde D(\rho(y)) = \rho\bigl(y+D(y)\bigr) - \rho(y) = \bigl(\rho'(y_0)+o(1)\bigr)D(y)
\]
and hence $\widetilde D''(\rho(y_0)) = D''(y_0)/\rho'(y_0)$.
\end{proof}

\begin{lemma}[Continuation in an annulus]\label{two:annulus}
Let two periodic orbits at $\lambda=0$ bound a closed annulus $\mathcal A$ in the restoring
well~\eqref{two:well}. Keep $g$ fixed of class $C^1$ and vary $a_\lambda$ on $0\le\lambda\le L$, $L>0$,
starting with $a_0=a$, where $a_\lambda$ is continuous and admits $C^1$ extensions in $(\xi,\lambda)$ from each
of finitely many fixed position intervals. Write $D$ for the forward return minus the identity on an outward
section of coordinate $r$. Fix $\epsilon\in\{1,-1\}$. At \emph{each} $0\le\lambda<L$ require:
\begin{enumerate}[label=(\roman*)]
\item $\epsilon\,\partial_\lambda a_\lambda \ge 0$ on the projection of $\mathcal A$,
with strict inequality on a subarc of every periodic orbit in the closed annulus;
\item $\epsilon\,D_{rr} < 0$ at every neutral periodic orbit in the closed annulus.
\end{enumerate}
At $\lambda=L$, require either the same two conditions using the left parameter derivative,
or that every periodic orbit in $\mathcal A$ be simple.

Then every simple cycle initially in the open annulus continues in the open annulus as a simple cycle of the same
stability through $\lambda=L$, and every initially neutral cycle in the open annulus splits into two simple
cycles for small $\lambda>0$, both continuing through $\lambda=L$.
\end{lemma}

\begin{proof}
Reversing velocity and time replaces $a_\lambda$ by $-a_\lambda$ and inverts the return map,
so we may take $\epsilon=1$. Write $P(r,\lambda)$ for the forward return to the right turning ray $v=0$,
$\xi=r>m$, at return time $T$. Every cycle in the well crosses this ray exactly once.
We first verify that near any cycle, $P$ is $C^1$ and $P_{rr}$ is continuous,
even if a turn occurs at a join of the position intervals.

The only possible jump of the state Jacobian across a position join is $v$ times the jump of $\partial_\xi
a_\lambda$, which vanishes at a turn. Each orbit meets the finitely many joins at finitely many times.
Solution difference quotients are locally uniformly bounded by the Lipschitz estimate,
so dominated convergence in the integral equation gives continuous first variations satisfying the variational
equations almost everywhere. Transversality at $v=0$, $\xi>m$ implies that $T$ is $C^1$.
We use the planar first-variation formula (cf.\ Perko~\cite{PerkoBook}).
For $X=(v,a_\lambda v-g)$ and a variation $Y$, the determinant $\det(X,Y)$ satisfies a scalar linear ODE with
coefficient $a_\lambda$ and source $0$ (for variation in $r$) or $(\partial_\lambda a_\lambda)v^2$ (for variation
in $\lambda$). Shifting the return time adds a multiple of $X$ to $Y$ without changing $\det(X,Y)$. Hence
\begin{align*}
  P_r &= \frac{g(r)}{g(P)}\exp\int_0^T a_\lambda(\xi(t))\,\dd t,\\
  g(P)P_\lambda &= \int_0^T \exp\!\left(\int_s^T a_\lambda(\xi(t))\,\dd t\right)
  (\partial_\lambda a_\lambda)(\xi(s))\,v(s)^2\,\dd s.
\end{align*}
Differentiating the first identity under the integral yields a continuous $P_{rr}$ by dominated convergence: even
if a turn lies on a join, entering the adjacent piece to depth $\Delta$ takes time $O(\sqrt{\Delta})$ because
$\dot v=-g\ne 0$ at the turn, so a jump in $\partial_\xi a_\lambda$ produces at worst a square-root variation in
$P_{rr}$, preserving continuity. The second identity gives $P_\lambda>0$ on every cycle where~(i) holds.
Together with~(ii), this verifies the splitting and non-merger test of Lemma~\ref{flight:continue}(i).

For $\lambda>0$, integrating~(i) gives $a_\lambda-a_0\ge 0$. Along either original clockwise boundary orbit of
$\mathcal A$, the outward determinant is $(a_\lambda-a_0)v^2\ge 0$, strictly positive on a subarc by~(i) at
$\lambda=0$ (the rotated-vector-field direction of Duff~\cite{Duff}).
In local graph coordinates along either boundary, the signed outward distance $d$ satisfies $\dot d\ge -C|d|$ by
local Lipschitz continuity, so strict separation on the outside persists forward in time and on the inside
backward in time. A periodic orbit meeting a boundary of $\mathcal A$ can therefore lie on neither side at any
other time and would have to coincide with that boundary, contradicting strict outward flux on a subarc.

Next we bound the periods in $\mathcal A$. Because $(m,0)\notin\mathcal A$,
for small $\eta>0$ the region $\mathcal A\cap\{|v|\le\eta\}$ stays at a positive distance in $\xi$ from $m$,
so $\dot v$ has the sign of $m-\xi$ and $|\dot v|\ge b>0$ there uniformly in $\lambda$.
On each monotone arc in $\mathcal A$, this strip is visited only adjacent to turns (by the sign of $\dot v$ on
$|v|=\eta$), so the period of any cycle in $\mathcal A$ is at most $4\eta/b + 2\operatorname{diam}(\mathcal
A)/\eta$; it is bounded away from zero by separation of the turns and boundedness of $v$.
The same estimate shows that at any fixed $\lambda$, between two cycles of that field,
the first return exists on the whole intervening section interval, since both cycles are invariant and no
monotone arc can remain in the annulus indefinitely.

Suppose the continuation stops at some $0<b\le L$. Along a subsequence the
right turns converge to $(r_*,0)$ with $r_*>m$ and the periods to $T_*>0$.
By continuous dependence the solution at $b$ stays in the closed annulus
and returns to $(r_*,0)$ at $T_*$. It is nonconstant since $g(r_*)>0$.
The boundary argument puts it in the open annulus. If it returned earlier,
transversality would give an earlier crossing of the ray on the approximating
cycles, contradicting their first-return times. Thus the limit is a regular first return.
Taking as allowed domain the regular first returns whose entire orbits lie in the open annulus (which is
relatively open by compactness and continuous dependence), we have verified all hypotheses of
Lemma~\ref{flight:continue}(i), including the regular-limit condition. At $\lambda=L$,
a neutral limit is either ruled out by assumption or excluded by the maximum test from the left, completing the proof.
\end{proof}

\begin{lemma}[At most two cycles by amplification]\label{two:amplify}
In a restoring well~\eqref{two:well}, let $a$ be continuous and piecewise $C^1$ on finitely many intervals,
with only isolated zeros, and let $g$ be $C^1$. Fix $\epsilon\in\{1,-1\}$ and set $a_\epsilon=\max(\epsilon
a,0)$. For every $c\ge 1$, replace $a$ by $a+\epsilon(c-1)a_\epsilon$.
Suppose $\epsilon\,D_{rr}<0$ at every neutral periodic orbit of each resulting field in the closed annulus
between two specified periodic orbits of the initial field. Then there is no third periodic orbit in the open
annulus. In particular, if this test holds in every such annulus, there are at most two distinct cycles in the well.
\end{lemma}

\begin{proof}
Along any periodic orbit of the varied field, integrating the time derivative of the mechanical energy
$v^2/2+\int_m^\xi g$ gives $\oint \bigl(a+\epsilon(c-1)a_\epsilon\bigr)v^2\,\dd t=0$.
Since the zeros of $a$ are isolated, both signs of $a$ are visited, so the parameter derivative $\epsilon
a_\epsilon$ has the strict sign required in Lemma~\ref{two:annulus}(i) on a subarc of every periodic orbit.
By Lemma~\ref{two:annulus} on every finite interval $[1,C]$, any periodic orbit initially in the open annulus
between the two bounding periodic disks $K_{\rm in}\subset K_{\rm out}$ continues (after splitting if initially
neutral) to supply a periodic disk $K_c$ with $K_{\rm in}\subset K_c\subset K_{\rm out}$ for every $c\ge 1$.
Zero boundary flux in ordinary area measure gives
\[
  c\int_{K_{\rm in}} a_\epsilon \le c\int_{K_c} a_\epsilon = \int_{K_c} a_{-\epsilon} \le \int_{K_{\rm out}}
  a_{-\epsilon}.
\]
Because $\int_{K_{\rm in}} a_\epsilon>0$, this fails for sufficiently large $c$, a contradiction.
Note that on an amplified segment, scaling the height coordinate by $c$ replaces the unit-damping force $W(u)$ by
$W(u/c)/c$.
\end{proof}

For the middle-damping slope conditions used in the one-direction analysis (Lemma~\ref{one:amplify}) and in
Proposition~\ref{two:negative}, the next lemma gives an independent derivation that replaces the sampled-input
argument of Lemma~\ref{two:neutral}(ii) by a direct comparison of remaining excursions and avoids differentiation
in the damping parameter.

\begin{lemma}[A second comparison for middle damping]\label{two:independent}
In the restoring well~\eqref{two:well}, let $g$ be fixed and $C^1$, and let $a$ be continuous with $C^1$
extensions from finitely many position intervals, positive between its two simple zeros and negative outside.
Take the projection of a periodic disk with the mark on the primary exterior.
Assume the force regularity of Lemma~\ref{two:neutral}; in particular,
at any join where $a\ne 0$ the force in height $W$ and its first derivative $W'$ agree from both sides.
At the primary section assume that $\sqrt{u}\,W_e(u)$ and $\sqrt{u}\,W_i(u)$ tend to negative and positive values
respectively as height $u$ decreases to zero. For some $H\ge 0$, suppose that on this projection the primary
exterior and middle forces satisfy
\[
  W_e' > H,\qquad W_e'' < 0,\qquad W_i'' > 0 \quad\text{where } W_i' \ge H.
\]
At any $C^1$ join, require the indicated curvature sign for both one-sided second derivatives.
On any secondary exterior within the projection, require force slope $<1/4$.
Put $a_c = a+(c-1)\max(a,0)$ for $c\ge 1$. Then every neutral orbit of the varied field in the disk has strictly
negative forward outward displacement curvature, and for $c=1$ the disk contains at most two periodic orbits,
including its boundary.
\end{lemma}

\begin{proof}
Every periodic orbit in the disk surrounds the mark and visits both signs of $a_c$ by mechanical energy balance,
so it crosses the primary zero. Scaling the middle height by $c\ge 1$ divides its force, slope,
and curvature by $c$, $c^2$, and $c^3$ respectively; since $H\ge 0$, the condition $W_i'\ge H$ for the scaled
force implies the same inequality for the original force, so all slope and curvature hypotheses persist for every
$c\ge 1$. We work with the varied forces below. The restoring sign gives $W_i>0$,
and if a secondary pair is present its exterior force is positive and its middle force negative,
so its contribution to the log multiplier is strictly negative by Lemma~\ref{two:width}.

\proofstep{1}{Compare the durations remaining at an equal speed ratio}
At a neutral match, synchronize the signed partial durations $t\in(0,t_0)$ as in Lemma~\ref{two:neutral}; the
primary middle covers $0<t<t_0$ even if it ends at a cut. By~\eqref{flight:input},
on both pieces $V=p+n$ and $z=(p-n)/V$ satisfy
\[
  0<z<1,\qquad z_t = \frac{1-z^2}{2} - \frac{2zW}{V}.
\]
The opposite pole signs and equality of speeds at $t_0$ give $z_e<z_i$ just before $t_0$.
Suppose for contradiction that there is a last equality $z_e(t_*)=z_i(t_*)$ in $(0,t_0)$. Write $u_e^*,
u_i^*$ for the heights there and set $\eta = V_e(t_*)/V_i(t_*)>0$. Since $z_{e,t}\le z_{i,t}$ at $t_*$,
we have $W_e(u_e^*)\ge \eta W_i(u_i^*)>0$.

Scale the remaining interior heights and speeds by $\eta$, so that both initial speeds match their exterior
counterparts. Measured from these sections, the remaining forces are
\[
  E(x) = W_e(u_e^*+x),\qquad I(x) = \eta W_i(u_i^*+x/\eta).
\]
Consider the exterior up to its turn and the primary middle up to its end (turn or cut).
Their remaining areas agree by Lemma~\ref{flight:area}. At every stationary point of $I-E$, we have $I'=E'>H$,
hence $W_i'>H$; thus $I''-E''>0$ there (on both sides at a $C^1$ join). Starting nonpositive at $x=0$,
the difference $I-E$ can therefore cross zero only upwards and at most once.
If $I-E>0$ throughout the open overlap, then both exterior speeds would remain strictly larger up to the first
end, contradicting zero exterior end speeds and equal areas. Hence $E>I$ initially.

Let $h_e, h_i$ be the remaining lengths in these rescaled coordinates. Lemma~\ref{flight:area} gives $h_e>h_i$.
If there is a switch at $b\in(0,h_i)$, then $I'(b)>E'(b)>H$; thereafter $I'$ continues increasing (since it stays
above $H$) while $E'$ decreases. Integrating from $I(b)=E(b)>0$ gives
\[
  E(b+kx) < k I(b+x),\qquad k = \frac{h_e-b}{h_i-b} > 1,\quad 0<x<h_i-b.
\]
Whether or not a switch occurs, Lemma~\ref{flight:duration} implies that the exterior duration is strictly
greater than the rescaled interior duration. Because rescaling preserves duration,
the unsigned interior duration up to the primary middle end is at least $t_*$ (any secondary contribution being
negative), whereas the remaining exterior duration equals $t_*$, a contradiction.

Therefore $z_e<z_i$ on $(0,t_0)$. Since $W_e'$ increases in $t$ and $W_e$ is positive from the turn until the
mark is reached, Lemma~\ref{two:neutral}(i) yields strictly negative forward outward displacement curvature
(including when the interior turn lies at the secondary zero).

\proofstep{2}{Compare two damping coefficients in mechanical position}
For $c_2>c_1\ge 1$, let $v_2,v_1$ be velocity graphs of the same sign for $a_{c_2}$ and $a_{c_1}$.
On their common position interval, $Y=(v_2^2-v_1^2)/2$ satisfies
\[
  Y_\xi = \frac{2a_{c_2}}{v_2+v_1}\,Y + (c_2-c_1)\max(a,0)\,v_1.
\]
The coefficient of $Y$ is integrable even at a common turn because $g\ne 0$ there and both speeds vanish to
square-root order in position. The product of $Y$ with the positive integrating factor is nondecreasing along any
forward passage and nonincreasing along any backward passage, strictly so on open subarcs where $a>0$.

Consequently, two nested periodic disks for $c_2>c_1$ cannot touch. If the $c_2$-disk lies inside the $c_1$-disk,
then $Y\le 0$ wherever both graphs exist; from any contact ($Y=0$), forward comparison forces the graphs to
coincide, reaching a common turn if necessary and resuming on the next leg,
which is impossible once a subarc with $a>0$ is traversed. If the $c_2$-disk is the outer one,
apply the same argument backward with $Y\ge 0$.

Near a matched launch on the primary section, both full excursions persist by transversality.
At fixed launch energy, $M_e$ is independent of $c$. On the backward interior excursion, $Y$ starts at $0$,
becomes strictly negative before either turn (since $a>0$ immediately to the left of the primary section),
and stays strictly negative up to the first turn, so the $c_2$-orbit turns strictly earlier.
On the returning leg, $Y$ begins strictly negative at this nearer turn and remains strictly negative to the
section. Hence $M_{i,c_2}<M_{i,c_1}$ (even when the turn passes the secondary zero).

\proofstep{3}{Exclude a largest amplification admitting an intermediate orbit}
Suppose for contradiction that three periodic orbits exist at $c=1$, and let the inner and outer of these bound a
closed annulus between disks $K_{\rm in}\subset K_{\rm out}$. Consider the set of $c\ge 1$ for which the
$a_c$-field has a periodic orbit strictly inside the open annulus. This set contains $1$ and is bounded above,
since zero boundary flux on any intermediate disk $K_c$ gives
\[
  c\int_{K_{\rm in}}\max(a,0) \le \int_{K_{\rm out}}\max(-a,0),
\]
with a strictly positive integral on the left.

Let $c_*$ be the supremum of this set. We claim that $c_*$ belongs to the set.
This is immediate if $c_*=1$; otherwise choose a sequence $c_n\uparrow c_*$ with convergent right turning points
of intermediate orbits. By continuous dependence on each bounded time interval,
the limiting trajectory stays in the closed annulus. It must reach another turn in finite time: otherwise
$\xi(t)$ would converge monotonically, and boundedness of $\dot v$ together with finite $\int |v|\,\dd t$ would
force $v\to 0$, contradicting that the annulus contains no equilibrium so $|\dot v|$ would tend to a positive
limit. Repeating the argument yields a right return; by transversality of both turns,
this return is the limit of the periodic returns and therefore closes up.
Its disk lies between $K_{\rm in}$ and $K_{\rm out}$, and Step~2 forbids contact with either boundary.

Near this interior orbit at $c_*$, write the ordered energy gap as $\mathcal D(y,c) = M_e(y) - M_{i,c}(y)$ on the
primary section. If the zero is simple, it persists for slightly larger $c$ by opposite signs on its two sides.
If it is neutral, Step~1 and~\eqref{two:dd} give $\mathcal D_{yy}<0$,
so $\mathcal D<0$ at two nearby section points bracketing the launch; increasing $c$ slightly preserves both
negative values while making $\mathcal D>0$ at the old launch by Step~2. In either case,
a nearby periodic orbit exists for some $c>c_*$ and stays strictly in the open annulus by continuity,
contradicting the definition of $c_*$.
\end{proof}

\begin{lemma}[One active zero at a source]\label{two:nonpositive}
Consider a full pair with ordinary turns, no other damping zero on the closed projection,
and a repelling strong mark on the middle ($a>0$ on the middle and $a<0$ on the exterior),
so that $W_e>0$ throughout while $W_i$ starts negative and changes sign once to positive at the mark.
Assume $g$ is $C^1$ in the restoring well, the force regularity of Lemma~\ref{two:neutral} holds,
and the original forces extend analytically through the endpoint turns of the tested projection.
Suppose that on the tested projection,
\[
  W_e' < K < \frac{1}{4},\qquad W_e'' > 0,\qquad
  W_i'' < 0 \quad\text{where } W_i\ge 0 \text{ and } W_i'\le K.
\]
Then every neutral cycle has strictly positive forward displacement curvature,
and at most two cycles occur in the tested disk, counting multiplicities.
\end{lemma}

\begin{proof}
\proofstep{1}{Neutral displacement curvature}
At a neutral cycle, synchronize the partial durations $t\in(0,t_0)$. On the final portion where $W_i\le 0 < W_e$,
equation~\eqref{flight:input} allows only upward crossings of $z_i-z_e$.
Because the opposite section poles give $z_i<z_e$ immediately before terminal equality at $t_0$,
we obtain $z_i<z_e$ throughout this final portion. On the preceding portion we have $W_i>0$; at any equality
$W_i'=W_e'$, necessarily $W_i'=W_e'<K$ and hence $W_i''<0<W_e''$, so the sampled difference $W_i'-W_e'$ can cross
zero only upwards in $t$. Cooperation as in Lemma~\ref{two:neutral}(ii),
with the roles of $e$ and $i$ interchanged, gives $z_i<z_e$ on all of $(0,t_0)$.

Since $W_e'<1/4$, Lemma~\ref{flight:affine} gives $T_e\ge T_{1/4}$. By~\eqref{flight:qbracket},
the right-hand side of the $T$-equation in~\eqref{flight:tg} at $T=T_e$ decreases strictly in $z$ on $(0,1)$, so
\[
  (T_i-T_e)^{\displaystyle\cdot} > \frac{T_i-T_e}{2z_i}.
\]
The integrating factor has order $t^{-3}$ at the turn (where $T_i-T_e=O(t^4)$) and a finite positive limit at the
section. Integrating from $0$ to $t_0$ gives $T_i>T_e$ through the section,
hence $t_{i,y}>t_{e,y}$ and $D''>0$ by~\eqref{two:dd}.

\proofstep{2}{Reduction of the count to three simple cycles and the case $K\ge 0$}
Fix once and for all a slightly larger position interval extending beyond both ordinary turns,
retaining the same restoring signs, no extra damping zero, and the same strict derivative inequalities (possible
by continuity, including at a turn where $W_i'=K$). All deformations below are carried out on this enlarged interval.

In each deformation constructed below, the determinant formula in Lemma~\ref{two:annulus} yields a strictly
negative parameter derivative on every initial cycle, and Step~1 excludes return multiplicities above two.
Hence a sufficiently small parameter advance splits all selected double minima into pairs of simple cycles while
preserving all selected simple cycles simultaneously. It therefore suffices to exclude three simple cycles after
this small advance.

If $K\ge 0$, multiply the negative exterior coefficient $a$ by $c\ge 1$.
This divides $W_e'$ by $c^2$ and $W_e''$ by $c^3$, preserving $W_e'<K$ and $W_e''>0$.
Every cycle visits both signs of $a$, so Lemma~\ref{two:amplify} with $\epsilon=-1$ rules out three simple cycles.

\proofstep{3}{Piecewise-linear force deformation when $K<0$}
Suppose now that $K<0$. If $W_i'\ge K$ throughout the segment where $W_i\ge 0$,
then the initially positive force gap $W_e-W_i$ has only strictly downward zeros,
so Lemma~\ref{flight:duration} makes every cycle strictly attracting; two such cycles would force a
non-attracting return zero in between, a contradiction.

Otherwise, since $W_i'>0$ at the simple restoring zero, there is a first height $u_0$ on the positive segment
where $W_i'(u_0)=K$. By concavity, $W_i'$ decreases strictly past $u_0$,
and the tangent line lies strictly above $W_i$ for $z>u_0$. On the portion $z\ge u_0$ of the enlarged interval, define
\[
  W_{i,\lambda}(z) = (1-\lambda)W_i(z) + \lambda\bigl[W_i(u_0)+K(z-u_0)\bigr],\qquad 0\le\lambda\le 1.
\]
Then $W_{i,\lambda}(z)\ge W_i(z)>0$, $W_{i,\lambda}'(z)\le K<0$, and $\partial_\lambda W_{i,\lambda}(z)\ge 0$.
At each position formerly of height $u\ge u_0$, define the new height $z=z(u,\lambda)$ implicitly by
\[
  \int_{u_0}^z W_{i,\lambda}(s)\,\dd s = \int_{u_0}^u W_i(s)\,\dd s.
\]
By positivity of $W_{i,\lambda}$, this defines a unique $z\in[u_0,u]$,
of class $C^2$ in $(u,\lambda)$ and nonincreasing in $\lambda$ (since $W_{i,\lambda}(z)z_\lambda = -\int_{u_0}^z
\partial_\lambda W_{i,\lambda}\,\dd s \le 0$). Moreover,
\[
  \partial_\lambda\bigl(W_{i,\lambda}(z)\bigr) = (\partial_\lambda W_{i,\lambda})(z) + W_{i,\lambda}'(z)z_\lambda
  \ge 0,
\]
so $z_u = W_i(u)/W_{i,\lambda}(z) > 0$ is also nonincreasing in $\lambda$.
Multiply $a$ at that position by $z_u$. Since $W_{i,\lambda}(z)\,\dd z = W_i(u)\,\dd u$,
the restoring term $g$ remains fixed. At $u=u_0$ we have $z_u=1$, $z_{uu}=0$, and $\partial_\lambda z_u=0$,
so $z_u$ joins the unchanged value $1$ with continuous first derivatives; the force slope at the join is $K$,
strictly above every exterior slope.

Simultaneously multiply the negative exterior coefficient $a$ by $1+\delta\lambda$,
choosing $\delta>0$ small enough that $W_e'/(1+\delta)^2 < K$ on the enlarged projection (which has a strict
margin because $W_e'\to-\infty$ at the pole and $W_e'$ is continuous through the turn).
Thus $\partial_\lambda a_\lambda \le 0$ everywhere and strictly negative on the entire exterior arc of every
orbit. For $0\le\lambda<1$, the middle force retains strict concavity where $W_{i,\lambda}\ge 0$ and
$W_{i,\lambda}'\le K$; at the $C^1$ join $u_0$, the strict inequality $W_{i,\lambda}'=K>W_{e,\lambda}'$ forbids
an equality of sampled slopes. The first duration variation and second return derivative remain continuous across
the join by Lemma~\ref{flight:regular}, and the affine and barrier comparisons of Lemmas~\ref{flight:affine}
and~\ref{flight:barrier} still apply, so every neutral cycle on $0\le\lambda<1$ satisfies $D''>0$.
At $\lambda=1$, $W_{i,1}'\ge K > W_{e,1}'$ throughout the positive middle segment,
so every cycle strictly attracts by the downward-crossing test of Lemma~\ref{flight:duration}.

Finally, suppose three simple cycles exist. At least one repeller must lie strictly inside the largest cycle: if
the two smaller cycles both attracted, the return map on the intervening section interval (which exists by the
proof of Lemma~\ref{two:annulus}) would have a repelling crossing because neutral minima cannot change sign.
Because the mark remains a source, both a small neighborhood of the mark and an inner collar of this repeller are
repelling in forward time; a forward trajectory therefore remains in a compact subset of the punctured open disk,
where the Poincar\'e--Bendixson theorem produces a periodic orbit strictly inside the repeller.
Applying Lemma~\ref{two:annulus} with $\epsilon=-1$ between that inner orbit and the largest cycle would continue
the repeller to $\lambda=1$, contradicting that every cycle at $\lambda=1$ strictly attracts.
\end{proof}

\subsection{Foci between the damping zeros or above both}\label{subsec:two-straddle}

We now apply the comparison calculus of Subsection~\ref{subsec:two-width} to normalized planar quadratic vector
fields~\eqref{geom:field} with $B=-b<0$, $g>0$, and $q>-1/2$, $q\ne 0,1$,
whose velocity coefficient $\varphi(y)=d+By-(1+2q)g/y$ has two distinct positive simple zeros $0<r<s$.
Dividing $y$ by $r$, $x$ by $br$, and multiplying time by $br$, we place the two damping zeros at $1$ and
$K=s/r>1$. In these normalized units, set
\begin{gather}
  K = \frac{s}{r} > 1,\quad P = 1+2q,\quad p = 1-q,\quad \gamma = \frac{q(1+q)}{P^2},\notag\\
  b = 1,\quad d = 1+K,\quad g = \frac{K}{P},\quad C = \frac{C_{\rm old}}{b_{\rm old}^2},\qquad
  L = pC + \gamma. \label{two:units}
\end{gather}
(Here $p$ is an exponent, and $K>1$ is the root ratio; whenever Lemma~\ref{two:nonpositive} is invoked below,
its slope threshold will be specified explicitly.) Define
\begin{align}
  R(y) &= Cy^2 + ey + j + g - \frac{(1+K)g}{y} + \frac{qg^2}{y^2},\notag\\
  U &= \frac{R(1)}{K-1},\qquad V = -\frac{R(K)}{K-1},\notag\\
  F(y) &= \frac{y^p}{p} + \frac{(1+K)y^{-q}}{q} - \frac{Ky^{-1-q}}{1+q},\label{two:raw}\\
  N(y) &= \frac{R(y)}{(y-1)(y-K)}
       = C - \frac{(1+q)(1+K)}{P^2 y} + \frac{qK}{P^2 y^2} - \frac{U}{y-1} - \frac{V}{y-K},\notag\\
  G_*(y) &= y^p N(y) = -\gamma F(y) + y^p\!\left[\frac{L}{p} - \frac{U}{y-1} - \frac{V}{y-K}\right].\notag
\end{align}
Here $F_y = -\varphi y^{-1-q}$ (the opposite sign convention to the primitive of $\varphi$ in
Lemma~\ref{geom:mechlemma}). Take $(u,W)=(F(1)-F,G_*)$ on the low pair (about $y=1$) and $(u,W)=(F-F(K),-G_*)$ on
the high pair (about $y=K$). On both pairs, height differentiation yields
\begin{equation}\label{two:slope}
  W' = -\frac{(G_*)_y}{F_y}
     = \gamma - \frac{y^2}{(y-1)(y-K)}\bigl[L + U b_1(y) + V b_K(y)\bigr],\qquad
  b_s(y) = \frac{qy+ps}{(y-s)^2},
\end{equation}
where the partial-fraction identities follow by matching the poles at $1,K$ and the two leading terms at $y=0$.

The next three propositions treat \emph{strong marks}, that is, equilibria of nonzero trace enclosed by the
periodic orbits under study. Write $m>0$ for the ordinate of the mark. The trace has the sign of $-(m-1)(m-K)$,
so $m\ne 1,K$. By Lemmas~\ref{geom:disk} and~\ref{geom:mechlemma}, $R(y)$ has the sign of $m-y$ throughout each
tested closed projection, and $R'(m)<0$. Hence any damping zero in the closed projection has nonzero residue even
if it is a turn; in particular, at an active low root $U$ has the sign of $m-1$,
and at an active high root $V$ has the sign of $K-m$.

\begin{proposition}[A mark between the zeros]\label{two:straddle}
In~\eqref{two:units}, if $0<q<1$, $1<m<K$, and $U,V\ge 0$, then every periodic orbit surrounding the mark
strictly attracts and there is at most one. If $0<q<1$, $1<m<K$, and $L<0$,
the same conclusions hold without restrictions on the residues.
\end{proposition}

\begin{proof}
We split by the sign of $L$. For $L<0$ the second assertion includes the first,
so the residue restrictions are needed only in the case $L\ge0$.
By Lemmas~\ref{geom:disk} and~\ref{geom:mechlemma}, $R(y)$ has the sign of $m-y$ on the closed projection and
$R'(m)<0$. Whenever $L\ge 0$ and $U,V\ge 0$, the active residue is strictly positive and~\eqref{two:slope} gives
$W_i'>\gamma>W_e'$ on each active pair. The exterior force is positive and the two poles have opposite signs,
so Lemma~\ref{two:widthtest}(ii) yields a strictly negative contribution to the log multiplier from each active
pair. Every periodic orbit therefore strictly attracts; two such orbits would force an intervening orbit of
multiplier at least $1$ on the radial return, so there is at most one.

Suppose now that $L=-c<0$, which implies $C<0$. On $y\ge 1$,
\[
  \frac{R''(y)}{2} = C - \frac{K(1+K)}{Py^3} + \frac{3qK^2}{P^2 y^4} < 0,
\]
since $3q<1+2q=P$ for $0<q<1$ and $K/(Py)\le K/P<K$. Together with $R(m)=0$ and $R'(m)<0$,
this forces $R(K)<0$ and hence $V>0$.

If the low pair is active, then $U>0$ as well. Adding $py^2 N/[(y-1)(y-K)]$ to~\eqref{two:slope} gives
\[
  W' + \frac{py^2 N}{(y-1)(y-K)}
  = \frac{[2qK-(1+q)(1+K)y]/P^2 - Uy^3/(y-1)^2 - Vy^3/(y-K)^2}{(y-1)(y-K)}.
\]
Because $2qK-(1+q)(1+K)y - 2q(y-1)(y-K) = -p(1+K)y - 2qy^2 < 0$ and $U,V>0$,
the numerator on the right-hand side is strictly less than $2q(y-1)(y-K)/P^2$.
Since $(y-1)(y-K)$ is positive on the low exterior ($0<y<1$) and negative on the low middle ($1<y<K$),
while $N>0$ whenever $W>0$, dividing by $(y-1)(y-K)$ yields $W_e' < 2q/P^2$ on the low exterior and $W_i' >
2q/P^2$ wherever $W_i>0$ on the low middle. Since $W_i>0$ at any point where $W_i\ge W_e>0$,
Lemma~\ref{two:widthtest}(ii) gives the strict width order and a strictly negative log-multiplier contribution.

On an active high pair,
\[
  W = \gamma F + \frac{c}{p}y^p + \frac{Uy^p}{y-1} + \frac{Vy^p}{y-K}.
\]
If $U\le 0$, then at $u_e\ge u_i$ we have $F_e\ge F_i$ and $y_e>K>y_i>1$; since $y^p$ and $y^p/(y-K)$ give
strictly larger values on the exterior, while $Uy^p/(y-1)$ is nondecreasing because $U\le 0$ and $y^p/(y-1)$
decreases on $y>1$, we obtain $W_e>W_i$ whenever $u_e\ge u_i$, so a first width equality in
Lemma~\ref{two:widthtest}(ii) is impossible.

If $U>0$, set $v=y^{-q}$ and $v_0=K^{-q}\in(0,1)$. Then
\begin{align}
  W &= (\gamma+c)F + \Psi(v) + \frac{Vy^p}{y-K},\label{two:psi}\\
  F(v) &= \frac{v^{1-1/q}}{p} + \frac{(1+K)v}{q} - \frac{Kv^{1+1/q}}{1+q},\notag\\
  \Psi(v) &= \left(U-\frac{c(1+K)}{q}\right)v + \frac{Uv^{1+1/q}}{1-v^{1/q}} + \frac{cK}{1+q}v^{1+1/q}.\notag
\end{align}
On $0<v<1$, since $1/q>1$, direct differentiation and the positive-coefficient geometric series for
$v^{1+1/q}/(1-v^{1/q})$ give $F'''(v)<0$, $\Psi''(v)>0$, and $\Psi'''(v)>0$.
Suppose $u_e\ge u_i$ and $W_i\ge W_e$. Then $v_e<v_0<v_i$, $F(v_e)\ge F(v_i)$,
and the pole signs force $\Psi(v_i)>\Psi(v_e)$. Comparing the averages of $F'$ and $\Psi'$ on $[v_e,v_i]$ against
their respective endpoint averages (using $F'(v_0)=0$, $F'''<0$, and $\Psi''>0,\Psi'''>0$) yields
\[
  |F'(v_e)| > F'(v_i) > 0,\qquad \Psi'(v_i) > \max\bigl(0,\,-\Psi'(v_e)\bigr).
\]
Dividing $\Psi'$ by $F'$ and noting that the pole derivative in height is positive on the middle and negative on
the exterior, we obtain $W_i'>\max(0,W_e')$. Moreover, $\Psi'>0$ persists past $v_i$ by $\Psi''>0$,
so $W_i$ continues increasing by~\eqref{two:psi}. Lemma~\ref{two:widthtest}(ii) for $u_e\ge u_i$ therefore
applies, so every active pair contributes strictly negatively and every cycle strictly attracts.
\end{proof}

\begin{proposition}[Negative corrected coefficient]\label{two:negative}
In~\eqref{two:units}, let $0<q<1$ and $L<0$. Then there are at most two distinct limit cycles surrounding any strong mark,
and every neutral periodic orbit there has strictly negative outward displacement curvature.
\end{proposition}

\begin{proof}
By Lemmas~\ref{geom:disk} and~\ref{geom:mechlemma}, $R(y)$ has the sign of $m-y$ on the closed projection (even
when a turn lies at a damping zero). The case $1<m<K$ is covered by Proposition~\ref{two:straddle}.

If $m<1$, the low root is active, $U<0$, and $W_i>0$. At equal low heights, $F_e=F_i\ge F(K)>0$.
Wherever $W_e>0$, equation~\eqref{two:raw} requires $L/p+V/(K-y_e)>0$, hence $V>0$. Moving from $y_e$ to $y_i$,
both $y^p$ and the positive bracket $L/p+V/(K-y)$ increase, while the $U$-term changes from negative to positive.
Hence $W_i>W_e$ at every equal height, contradicting Lemma~\ref{two:widthtest}(i).
Thus no periodic orbit exists when $m<1$.

Assume now that $m>K$. Then the high pair is active, $V<0$, and $W_i>0$. If $U\le 0$,
the closed projection cannot reach $y=1$, and~\eqref{two:slope} gives $W_e'>\gamma>W_i'$;
Lemma~\ref{two:widthtest}(ii) with the roles of $e$ and $i$ interchanged yields strict repulsion and hence at
most one cycle.

Let $U>0$ and set $c=-L>0$. In the coordinates~\eqref{two:psi} on the high pair,
\[
  \Psi'(v_0) = \frac{K}{q}\bigl[U b_1(K) - c\bigr].
\]
At equal heights, $F'(v_0)=0$ and $F'''<0$ imply $v_i-v_0 > v_0-v_e$. If $\Psi'(v_0)\ge 0$,
then $\Psi''>0$ and $\Psi'''>0$ give $\Psi(v_i)>\Psi(v_e)$; together with the pole signs ($V<0$) this implies
$W_i>W_e$ at all equal heights, excluded by Lemma~\ref{two:widthtest}(i).

It remains to consider $\Psi'(v_0)<0$. Put $H=\gamma+c>0$. On the high exterior ($v<v_0$),
both $F'(v)<0$ and $\Psi'(v)<0$. The ratio $\Psi'/F'$ increases strictly with $v$ (hence decreases with exterior
height $u$), because $\Psi'''>0$ and $F'''<0$ give
\[
  -\Psi'(v) > (v_0-v)\Psi''(v) > 0,\qquad 0 < -F'(v) < (v_0-v)F''(v),
\]
so $\Psi'' F' - \Psi' F'' > 0$. The pole term has height derivative $|V|y^2 b_K(y)/[(y-1)(y-K)]$,
which is positive and strictly decreasing for $y>K$. Consequently $W_e'>H$ and $W_e''<0$ throughout the high exterior.

On the high middle ($v_0<v<1$), the pole term is $J(v) = |V|\sum_{j\ge 1} K^{-j} v^{1-j/q}$,
which satisfies $J'<0$ and $J''>0$. Wherever $W_i'\ge H$, we have $0\le \Psi'(v)+J'(v) < \Psi'(v)$.
The $v$-derivative of $(\Psi'+J')/F'$ is then strictly positive: immediately if $F''(v)\le 0$ (since
$\Psi''+J''>0$ and $F'>0$), and otherwise because $\Psi'(v)<(v-v_0)\Psi''(v)$ and $F'(v)>(v-v_0)F''(v)$ yield
$(\Psi''+J'')F' - (\Psi'+J')F'' > \Psi'' F' - \Psi' F'' > 0$. Thus $W_i''>0$ wherever $W_i'\ge H$.

If the secondary low pair is active, both of its segments lie below $m$,
so its exterior force is positive and its middle force is negative. By the low-pair calculation in the proof of
Proposition~\ref{two:straddle}, its exterior satisfies $W_e'<2q/P^2\le 1/4$ once $U/(1-y)^2 > |V|/(K-y)^2$ on
$0<y<1$. Wherever $F(y)\ge 0$ on $0<y<1$, positivity of $G_*(y)$ in~\eqref{two:raw} gives the stronger inequality
$U/(1-y) > |V|/(K-y)$ (since $L<0$). If the projection includes points with $F<0$,
apply that inequality at the unique zero $Y_*\in(0,1)$ of $F$: indeed,
$y^{1+q}F(y) = y^2/p + (1+K)y/q - K/(1+q)$ is strictly increasing on $y>0$ and strictly positive at $y=K/(1+K)$,
so $Y_* < K/(1+K)$ and hence
\[
  \frac{|V|}{U} < \frac{K-Y_*}{1-Y_*} < K^2 < \left(\frac{K-y}{1-y}\right)^2\qquad (0<y<1).
\]

Lemma~\ref{two:neutral}(ii) therefore gives strictly negative outward displacement curvature at every neutral
periodic orbit. To bound the number of cycles, multiply $a$ on the middle interval $(1,K)$ by $c_1\ge 1$ while
keeping the restoring well fixed. Interior slopes at corresponding positions are divided by $c_1^2$,
so $W_i'\ge H>0$ still forces the original slope to be at least $H$; the curvature signs,
the secondary force signs, and the secondary exterior slope bound all persist.
Every annular cycle crosses $K$ because $m>K$. Thus the neutral curvature inequality persists for all $c_1\ge 1$,
and Lemma~\ref{two:amplify} with $\epsilon=1$ excludes three distinct cycles.
\end{proof}

Note that in the final case $m>K$, $U>0$ of Proposition~\ref{two:negative},
the three primary slope and curvature tests at $H>0$ together with the secondary exterior slope bound also yield
both the curvature sign and the two-cycle bound directly from Lemma~\ref{two:independent}.

\begin{proposition}[Nonnegative corrected coefficient]\label{two:positive}
In~\eqref{two:units}, suppose $-1/2<q<1$, $q\ne 0$, and $L\ge 0$. Then at most two distinct limit cycles can
surround any given strong mark in $y>0$.
\end{proposition}

\begin{proof}
For each orbit, $R(y)$ has the sign of $m-y$ throughout its closed projection by Lemmas~\ref{geom:disk}
and~\ref{geom:mechlemma}.

\proofstep{1}{Reduce $0<q<1$ to a single active root}
Assume first that $0<q<1$. By Proposition~\ref{two:straddle}, we may assume that $1<m<K$ with $U,V\ge 0$ does not
occur. If $m<1$ and $V\ge 0$, then $U<0$ at the active low root and $W_i>W_e$ at every equal distance,
because $y^p[L/p+V/(K-y)]$ is nondecreasing in $y$ while the $U$-pole switches from negative to positive;
Lemma~\ref{two:widthtest}(i) excludes this even with a cut. Similarly, if $m>K$ and $U\ge 0$,
then $V<0$ at the active high root, $-Ly^p/p+Uy^p/(y-1)$ is nonincreasing in $y$,
and the $V$-pole switches from negative to positive, again giving $W_i>W_e$ and contradicting
Lemma~\ref{two:widthtest}(i). If $1<m<K$, every damping zero reached by the disk must have positive residue.
In all remaining cases for $0<q<1$, therefore, the disk has exactly one active root,
the inactive root has negative residue, and the closed disk cannot reach that inactive root.

For this step and Step~2 only, set $\lambda=L/p\ge 0$ and introduce the variables in the table below:
\[
\begin{array}{c|cccccc}
  & z & \alpha & \epsilon & A & s & \text{inactive residue}\\ \hline
  \text{low}  & y/(K-y) & 1/(K-1) & 1  & \lambda K/|V|-1 & U & V<0\\
  \text{high} & y/(y-1) & K/(K-1) & -1 & 1-\lambda/|U|   & V & U<0
\end{array}
\]
In both rows, $z_e<\alpha<z_i$ and $z, z+\epsilon>0$. This substitution isolates the active pole from a single
smooth term: by~\eqref{two:raw}, there exist positive constants $c_1,c_2,c_3>0$ and a constant $c_0$ such that
\begin{align*}
  W &= \gamma u + T(z) + sJ(z),\\
  T(z) &= c_0 + c_1\left(\frac{z}{z+\epsilon}\right)^p (A-z),\qquad
  J(z) = c_2\left(\frac{z}{z+\epsilon}\right)^p \frac{z+\epsilon}{\alpha-z},\\
  u_z &= c_3(z-\alpha)z^{-2-q}(z+\epsilon)^{q-2}.
\end{align*}
In height derivatives, $J_e>0>J_i$ and $J_e'<0<J_i'$. Except in the low case with $A\le 0$ (where $T_z<0$
throughout), let $\beta$ be the larger root of $z^2+\epsilon(1+p)z-\epsilon pA=0$; then $\beta>0$ in the low case
and $\beta\ge 1$ in the high case. With $H(z) = z^2\bigl[z+\epsilon(1+p)+\beta\bigr]$,
which is positive and strictly increasing, we have
\[
  T' = -\frac{c_1 H(z)(z-\beta)}{c_3(z-\alpha)}.
\]
If $\alpha\ge\beta$, then $(z-\beta)/(z-\alpha)\le 1$ on the exterior ($z<\alpha$) and $\ge 1$ on the interior
($z>\alpha$), so $T_e'>T_i'$ at any two positions; the same holds in the exceptional case $A\le 0$.
If $\alpha<\beta$, then $T_e$ decreases strictly and is strictly convex in height,
while $T_i$ increases up to $z=\beta$ and decreases thereafter.
Its height derivative decreases strictly on $z>\beta$.

\proofstep{2}{Use the sign of the active residue for $0<q<1$}
If $s<0$, the mark lies on the exterior and $W_i>0$ throughout. The gap $W_i-W_e$ starts positive,
so a match of two full excursions requires a first force equality at some height $c>0$. We claim that
\[
  W_i'(u_i) < W_e'(u_e)\qquad (u_i,u_e\ge c).
\]
This is immediate when $\alpha\ge\beta$ or in the exceptional case. When $\alpha<\beta$,
the pole signs ($s<0$) give $T_i(c)<T_e(c)<T(\alpha)$, so the interior has passed $\beta$; its slope $T_i'(c)$
lies below its mean slope from $u=0$, whereas $T_e'(c)$ exceeds its mean slope from $u=0$,
giving $T_i'(c)<T_e'(c)$. Thereafter $T_i'$ decreases, $T_e'$ increases,
and the pole terms reinforce the same strict inequality. Thus $W_i-W_e$ crosses zero downwards once;
Lemma~\ref{flight:area} gives $k=(h_i-c)/(h_e-c)>1$, and integrating the slope inequality from the positive
common force yields $W_i(c+k(u-c))/k < W_e(u)$ on $(c,h_e)$. Lemma~\ref{flight:duration} with roles interchanged
implies strict repulsion, so at most one cycle exists.

If $s>0$, both $\alpha\ge\beta$ and the exceptional case yield $W_e>W_i$ at all equal heights by integrating
$T_e'>T_i'$ from $T_e(0)=T_i(0)$ and adding the pole terms, excluding any periodic orbit.
Otherwise $\alpha<\beta$, giving $W_e'<\gamma$ and $W_e''>0$; indeed,
\[
  -J_e' = \frac{y^2(p+qy)}{(1-y)^3(K-y)} \quad\text{(low)}
  \qquad\text{or}\qquad
  -J_e' = \frac{y^2(pK+qy)}{(y-K)^3(y-1)} \quad\text{(high)}
\]
decreases strictly with exterior height. On the middle segment, $(W_i'-\gamma)/H$ decreases strictly: for
$T_i'/H$ this follows from the formula for $T'$, and
\[
  \frac{J_i'}{H} = \frac{c_2}{c_3}\,
  \frac{(z+\epsilon)\bigl[(\alpha+\epsilon q)z + \epsilon p\alpha\bigr]}
       {(z-\alpha)^3\bigl[z+\epsilon(1+p)+\beta\bigr]}
\]
decreases strictly because dividing each positive affine factor in the numerator by $z-\alpha$ decreases.
Hence $W_i''<0$ wherever $W_i'\le\gamma$, and Lemma~\ref{two:nonpositive} applies with slope threshold
$\gamma<1/4$. Within a given nest, the active root is fixed because the inactive root remains outside every disk
up to the largest one.

\proofstep{3}{Weighted means for $-1/2<q<0$}
Now put $q=-a$ with $0<a<1/2$, so $p=1+a$, $\gamma<0$, and $L/p\ge 0$.
At equal heights $l<h$ about either active root, write
\[
  \Delta = h^p - l^p > 0,\qquad
  \phi_s(y) = \frac{y^p}{y-s},\qquad
  H_s = \frac{\phi_s(h)-\phi_s(l)}{\Delta}.
\]
On both pairs, equation~\eqref{two:raw} gives
\begin{equation}\label{two:mean}
  \frac{W_i-W_e}{\Delta} = \frac{L}{p} - U H_1 - V H_K.
\end{equation}
For the active root $s\in(l,h)$, dividing numerator and denominator by $h^p$ shows that $H_s$ is strictly
decreasing in height and satisfies $H_s>1/(h-s)$. For the other root $s\notin[l,h]$,
differentiating $\phi_s$ in $y$ shows that $-pH_s$ is the average of $b_s(y)$ on $[l,h]$ with respect to the
density $y^a\,\dd y$.

We record an elementary fact about averages. Suppose a positive density on a differentiable nested family of
intervals $[l,h]$ growing from $m_0$ has constant mean $m_0$. Then the infinitesimal mass added to the two
endpoints also has mean $m_0$, so the endpoint weights are in the ratio $(h-m_0):(m_0-l)$,
and the average of any strictly convex function strictly increases (by comparison with the secant through
$(l,h)$). If the density is multiplied by a positive increasing weight $T$,
the mean of the infinitesimal endpoint mass exceeds $m_0$ by
\[
  \frac{1 - T(l)/T(h)}{\dfrac{T(l)}{T(h)(m_0-l)} + \dfrac{1}{h-m_0}},
\]
which is nondecreasing as $[l,h]$ grows. Since the tilted interval mean is a weighted average of the preceding
endpoint means, it cannot exceed the current endpoint mean; hence the tilted average of a strictly convex
function still strictly increases wherever the current secant slope is nonnegative.

On the low pair, equality of $F$ means that $y$ has mean $1$ on $[l,h]$ in the density $y^{a-2}(K-y)$.
The tilt $y^2/(K-y)$ is strictly increasing on $(0,K)$, and $b_K$ is strictly increasing and strictly convex on
$(0,K)$. Hence $-pH_K > b_K(1)$ and $-H_K$ increases strictly with height.

On the high pair, set $r=1/K\in(0,1)$, $w=K/y$, $A_1=U/K$, and $A_2=V/K$.
Letting $\langle\cdot\rangle$ denote the average on $[K/h,K/l]$ in the density $w^{-p-1}(1-rw)$, define
\[
  h_s(w) = \frac{w(psw-a)}{(1-sw)^2},\qquad
  B = \frac{\langle h_r/(1-rw)\rangle}{\langle 1/(1-rw)\rangle},\qquad
  T = K H_K.
\]
Equal height gives $\langle w\rangle=1$. Since $Kb_1(y)=h_r(w)$ and $Kb_K(y)=h_1(w)$,
equation~\eqref{two:mean} becomes
\begin{equation}\label{two:highmean}
  \frac{p(W_i-W_e)}{\Delta} = L + A_1 B - p A_2 T.
\end{equation}
Here $B=-pKH_1$ increases strictly from $h_r(1)$: expanding in powers of $w$,
both $h_r(w)$ and $h_r(w)/(1-rw)$ have linear term $-aw$ and degree-$n$ ($n\ge 2$) coefficients
$(n-1-a)r^{n-1}>0$ and $\tfrac{1}{2}n(n-1-2a)r^{n-1}>0$ respectively, so both are strictly convex.
Where $B\le 0$, strict increase of numerator and denominator by convexity makes $B$ strictly increasing; where
$B>0$, the secant slope of $h_r$ is positive (since $h_r(0)=0$ and otherwise both endpoint values would be
negative), so the increasing-weight test with weight $1/(1-rw)$ makes $B$ strictly increasing.

Furthermore, $T>a$. Indeed, $y$ has mean $K$ on $[l,h]$ in the density $y^{a-1}(1-1/y)$,
which exceeds its mean $ah/p$ on $(0,h)$ in the density $y^{a-1}$ by restriction and increasing tilt; hence
$K>ah/p$, giving $T=KH_K>K/(h-K)>a$.

\proofstep{4}{Residues of the same weak sign for $-1/2<q<0$}
Step~3 shows that both $H_1$ and $H_K$ decrease strictly on either active pair. If $U,V\ge 0$,
then by~\eqref{two:mean} the gap $W_i-W_e$ can cross zero only upwards. Here $N_y>0$ by~\eqref{two:raw}.
On the low exterior, $N>0$ so $W_e=y^p N$ decreases with exterior height (decreasing $y$). On the high exterior,
$W_e/y^p=-N>0$ decreases with $y$, and after any switch $c$ at $y_c>K$,
\[
  \frac{u-c}{y^p} = \int_{y_c/y}^1 t^{p-1}\left(1-\frac{1}{yt}\right)\left(1-\frac{K}{yt}\right)\dd t
\]
increases with $y$, so $W_e/(u-c)$ decreases on either exterior after a switch.
By Lemma~\ref{flight:duration} (using the dilation inequality if a switch occurs before the end),
every active pair contributes strictly negatively, so every cycle strictly attracts.

If $U,V\le 0$, only one root is active and the gap $W_i-W_e$ must cross zero downwards.
We verify that the positive middle force decreases past the crossing. On a low pair,
$U<0$ and at the crossing~\eqref{two:mean} gives $V<0$ and $L-|V|b_K(h) < -p|U|H_1$; for every $y\ge h$ on the
middle, $b_1(y) > -p/(y-1) \ge -p/(h-1) > -pH_1$ (with $H_1$ evaluated at the crossing) and $b_K$ increases,
so the bracket in~\eqref{two:slope} remains negative and $W_i'<0$. On a high pair,
$A_2<0$ and the crossing in~\eqref{two:highmean} requires $A_1<0$ and $B>0$; the positive secant slope gives
$h_r(K/l)>B$, so $L-|A_1|h_r<0$ at and beyond $l$, while $h_1>0$ there,
again giving $W_i'<0$ by~\eqref{two:slope}. Lemma~\ref{flight:duration} with roles interchanged implies strict
repulsion.

\proofstep{5}{Opposite residue signs at the lower root for $-1/2<q<0$}
If $U<0<V$, an active low pair has $W_i>W_e$ throughout by~\eqref{two:mean},
contradicting Lemma~\ref{two:widthtest}(i). If $U>0>V$ and $1<m<K$, only the low pair can be active; at its
required crossing, \eqref{two:mean} gives $M=L-|V|b_K(1)>0$. On the exterior ($0<y<1$),
\[
  \gamma - W_e' = \frac{y^2}{K-y}\left[\frac{M+U b_1(y)}{1-y} + |V|\frac{b_K(1)-b_K(y)}{1-y}\right]
\]
is strictly positive and strictly increasing in $y$, so $W_e'<\gamma<0$ and $W_e''>0$. On the middle ($1<y<K$),
set $d_0=(y-1)(K-y)/y^2>0$. Where $d_0'\ge 0$, we have $y\le 2K/(1+K)<2$ and the positive function $b_1(y)$
decreases strictly, so
\[
  W_i' - \gamma = \frac{M+U b_1(y)}{d_0} - |V|\frac{y^2}{K-y}\frac{b_K(y)-b_K(1)}{y-1}
\]
decreases strictly. Where $d_0'<0$, $W_i\ge 0$, and $W_i'\le 0$, use $W_i=y^p N$ and $W_i'=(pN+yN_y)/d_0$: here
$N$ is strictly concave in $y$ (both pole terms and the nonconstant smooth terms have negative second
derivatives), so $N\ge 0$ and $pN+yN_y\le 0$ force $N_y\le 0$, whence the nonpositive numerator $pN+yN_y$
decreases strictly while $d_0$ decreases, giving $W_i''<0$. Lemma~\ref{two:nonpositive} therefore applies with
slope threshold $0$.

\proofstep{6}{Opposite residue signs at the upper root for $-1/2<q<0$}
It remains to treat opposite residues at an active upper root. Setting $M=L+A_1 h_r(1)$,
the required sign change of~\eqref{two:highmean} (using $B>h_r(1)$ and $T>a$) gives
\begin{align*}
  A_1<0<A_2 &\quad\Longrightarrow\quad M > pa A_2,\\
  A_2<0<A_1 &\quad\Longrightarrow\quad M < -pa|A_2|.
\end{align*}
In the first row there is no cut; in the second ($m>K$), a cut is possible,
but the initially positive gap $W_i-W_e$ must attain a nonpositive value,
and $h_r(1)>-a$ together with $L\ge 0$ also yields $r<a/p$ and $|A_2|<A_1/p$. Put
\[
  S(w) = L + A_1 h_r(w) + A_2 h_1(w),\qquad
  B_0(w) = \frac{h_r(w)-h_r(1)}{(w-1)(1-rw)}.
\]
In the power series for $(h_r(w)-h_r(1))/(w-1)$, the only negative term is $-a$ and the next term is
$(1-a)r(1+w)$; multiplying by $(1-rw)^{-1}$ makes the degree-$n$ ($n\ge 1$) coefficient at least $(1-2a)r^n>0$,
so $B_0$ increases strictly on $(0,1/r)$.

On the high exterior ($0<w<1$),
\[
  \gamma - W_e' = \frac{M + A_2 h_1(w)}{(1-rw)(1-w)} - A_1 B_0(w).
\]
Since $(a+h_1(w))/(1-w)$ is positive and strictly increasing by its power series,
the right-hand side increases strictly in $w$ in the first row and decreases strictly in the second,
taking the value $L\ge 0$ at $w=0$. Hence $W_e'<\gamma$ and $W_e''>0$ in the first row, while $W_e''<0$ in the second.

On the high middle ($1<w<1/r$), write $d_0=(1-rw)(w-1)>0$. Then
\[
  W_i' - \gamma = \frac{S(w)}{d_0} = \frac{M+A_2 h_1(w)}{d_0} + A_1 B_0(w).
\]
Here $h_1>0$ decreases in $w$, while $d_0$ increases up to $w_0=(1+r)/(2r)$.
Thus on $(1,w_0]$ the slope $W_i'$ decreases in the first row and increases in the second. Beyond $w_0$,
we have $rw>1/2$ so $h_r$ increases. In the first row $S'<0$ beyond $w_0$,
giving $W_i''<0$ whenever $W_i'\le\gamma$, and Lemma~\ref{two:nonpositive} applies with slope threshold
$\gamma<0$. In the second row, $S'>0$ beyond $w_0$ and $S(w_0)>0$, since
\[
  h_r(w_0) - h_1(w_0) = \frac{2w_0(1-a)(1+r)}{1-r} > 0,\qquad |A_2| < \frac{A_1}{p},
\]
so $W_i''>0$ throughout the middle. A secondary low pair has opposite force signs and negative exterior slope
(since $N,N_y>0$ on $0<y<1$, using $U>|V|$). Lemma~\ref{two:neutral}(ii) therefore gives negative neutral
displacement curvature, and multiplying $a$ on the middle by $c\ge 1$ preserves all signs,
so Lemma~\ref{two:amplify} with $\epsilon=1$ bounds the count by two.

Finally, the conditions distinguishing all cases depend only on the mark and the residues: when $m>K$,
every orbit crosses $K$ even if it loses the secondary pair; when $1<m<K$,
a root of negative residue cannot be reached; and in every case where all cycles have the same strict stability,
two cycles are impossible by the intervening radial return. Thus the two-cycle bound holds for the entire nest.
\end{proof}

We now turn to the reversed damping orientation, where the exterior velocity coefficient is positive.
Let $q=1+h>1$, $P=2h+3$, and $\gamma=(h+1)(h+2)/P^2$, and in~\eqref{geom:field} take the tilt positive,
normalized to $1$, with greater damping zero $1$ and lower root $A<1$ of $y\varphi(y)$. We allow $A\le 0$,
in which case there is no lower damping zero on $y>0$. For the residue representation suppose $b_1=\gamma/h-C\ne
0$. Define the primitive and force quotient by
\begin{align}
  F(y) &= y^{-h}\left[-\frac{1}{h} + \frac{1+A}{(1+h)y} - \frac{A}{(2+h)y^2}\right],\label{two:rev}\\
  R_0(y) &= \gamma F(y) + b_1 y^{-h}\left(1 + \frac{a}{y-A} + \frac{b}{y-1}\right),\notag
\end{align}
where $F_y = (y-A)(y-1)y^{-h-3}$ and $b_1=\gamma/h - C$ in these units.
Here $R_0$ is the restoring term divided by $F_y$ in the mechanical equation in position $y$ with clock $\dd\tau
= y^{1+q}\,\dd t$ and velocity coefficient $F_y$ (for $A>0$, equivalently obtained from~\eqref{two:raw} by
reversing the damping sign and rescaling). For any $A<1$, using $d=-(1+A)$ and $g=-A/P$ gives
$R_0=-y^{-h}R(y)/[(y-A)(y-1)]$. The negative powers cancel in $\mathcal Q(y)=-R(y)-\gamma y^h F(y)(y-A)(y-1)$,
whose quadratic coefficient is $b_1$. For $b_1\ne 0$, partial fractions give $b_1a=\mathcal Q(A)/(A-1)$ and
$b_1b=\mathcal Q(1)/(1-A)$. Take $(u,W)=(F-F(1),R_0)$ on the high pair and $(u,W)=(F(A)-F,-R_0)$ on the low pair
when $A>0$. The interior flight now runs forward in physical time, so the log-multiplier contribution of each
pair is the exterior duration minus the interior duration. In Lemma~\ref{two:middle} and the remark following it,
$a,b$ denote the residue parameters in~\eqref{two:rev} and $j=A/(1-A)$ denotes the root ratio.

\begin{lemma}[Test for two positive residues]\label{two:middle}
In~\eqref{two:rev}, suppose $b_1,a,b>0$ and $\max(0,A)<m<1$ in the positive half-plane.
Whenever the high pair is active, it contributes strictly positively to the log multiplier and its exterior force
slope is less than $\gamma$. For an orbit with multiplier at most $1$,
the low pair must be active and must contain an equal-height pair $l<A<r$ at positive distance with $W_e=W_i$ and
$W_e'\ge W_i'$. Writing $j=A/(1-A)$, $D_0=(1+j)(h-j)/h$, and $\delta=1-bD_0$, we then have
\begin{gather}
  h > 1,\qquad j < \frac{2(h-1)}{5},\qquad 0<\delta<1,\qquad \left(b+\frac{a}{A}\right)D_0 < 1,\qquad a <
  \frac{2A\delta}{P},
  \label{two:middlebounds}\\
  \frac{l}{1-l} + \frac{r}{1-r} > 2j.\notag
\end{gather}
In particular, these inequalities are necessary for two distinct limit cycles to surround the mark $m$.
\end{lemma}

\begin{proof}
Apply the area and multiplier decomposition of Lemma~\ref{two:width} with the damping sign reversed,
using Lemma~\ref{geom:mechlemma} for the restoring signs on the closed projection.

\proofstep{1}{High pair}
On the high pair, write $H=(R_0-\gamma F)/b_1$. Then $H>0$ on the exterior and decreases strictly in $y$ wherever
$H>0$ on either piece. At any equal-height equality $W_e=W_i$, we have $H_i=H_e>0$,
so the initially positive gap $W_e-W_i$ can cross zero only downwards. Moreover,
the exterior slope is strictly less than $\gamma<1/4$. Lemma~\ref{flight:duration} therefore gives a strictly
positive log-multiplier contribution for the high pair (including when $A\le 0$). Henceforth assume $0<A<1$.

\proofstep{2}{Exclusion of downward-only crossings on the low pair}
We next show that an active low pair also contributes strictly positively to the log multiplier if its
equal-height gap $W_e-W_i$ has only strictly downward zeros. Because the poles yield $W_e>W_i$ near $u=0$,
if no switch occurs before the interior end then Lemmas~\ref{flight:area} and~\ref{flight:duration} conclude
immediately. Otherwise let $c>0$ be the unique switch. Putting $N=\lceil h\rceil$, decompose the low force as
\begin{gather*}
  W = -\gamma F + b_1(\Psi+J),\qquad J = \frac{a y^{N-h}}{A^N(A-y)},\\
  \Psi(y) = y^{-h}\left[-1 + \frac{b}{1-y} + \frac{a}{A}\sum_{n=0}^{N-1}\left(\frac{y}{A}\right)^n\right].
\end{gather*}
Since $0\le N-h<1$, height differentiation gives $J_e>0>J_i$ and $J_e'<0<J_i'$. On both pieces,
\begin{align*}
  \Psi' &= \frac{y^2 S(y)}{(1-y)(A-y)},\\
  S(y) &= -h + b\sum_{n\ge 0}(h-n)y^n + \frac{a}{A}\sum_{n=0}^{N-1}(h-n)\left(\frac{y}{A}\right)^n.
\end{align*}
If $\Psi_e'\le 0$ everywhere beyond $c$, then $W_e'<\gamma<1/4$ beyond $c$ and Lemma~\ref{flight:duration} concludes.

Suppose $\Psi_e'>0$ somewhere beyond $c$. Omitting zeros, the Taylor coefficients $S_k$ of $S$ have sign pattern
$(+,-)$ or $(-,+,-)$, and $S(y)\to-\infty$ as $y\uparrow 1$. Thus we can factor $S(y)=(v-y)T(y)$ in the first
case, or $S(y)=(y-w)(v-y)T(y)$ in the second, where $0<v<1$ (and $0<w<\min(A,v)$ when present) bracket a positive
value of $S$ below $A$, and $T$ has nonnegative Taylor coefficients convergent on $|y|<1$. Indeed,
dividing by $y-w$ yields coefficients $-w^{-n-1}\sum_{k=0}^n S_k w^k$,
which have sign pattern $(+,-)$ since $\sum_{k=0}^\infty S_k w^k=0$; dividing a $(+,-)$-series by $v-y$ then
produces coefficients $v^{-n-1}\sum_{k=0}^n \widetilde S_k v^k\ge 0$.

If $v\le A$, then $(v-y)/(A-y)$ is at most $1$ where $S>0$ on the exterior and at least $1$ on the interior,
while $y^2T(y)/(1-y)$ (and $y-w$, if present) is positive and strictly increasing in $y$; hence
$\Psi_i'>\max(0,\Psi_e')$ at every pair of positions. If $v>A$, then the positive part of $\Psi_e'$ decreases
with exterior height (since $y^2T(y)/(1-y)$, $y-w$, and $(v-y)/(A-y)$ increase in $y$) and cannot turn positive
again, while on the interior the positive part of $\Psi_i'$ increases with interior height (using $(y-v)/(y-A)$
for $y>v$). At the switch $c$, the pole signs give $\Psi_i(c)>\Psi_e(c)$ from a common value at $u=0$; since
$\Psi_e'$ has been positive and decreasing up to $c$, comparing means yields $\Psi_i'(c)>\Psi_e'(c)>0$.
In either case, $W_i'(u_i)>W_e'(u_e)$ for all $u_e,u_i\ge c$ on the pair.
Because the common force at $c$ is positive, the alternative dilation inequality of Lemma~\ref{flight:duration}
holds strictly at $c$ and persists by differentiation, proving a strictly positive multiplier contribution
(including with a cut).

\proofstep{3}{Necessary inequalities at the upward equal-height crossing}
Here the upward crossing condition allows a tangency. For an orbit of multiplier at most $1$,
Steps~1 and~2 force the low pair to be active and to admit an equal-height pair $l<A<r$ at positive distance with
$W_e=W_i$ and $W_e'\ge W_i'$. Put $\Delta = l^{-h}-r^{-h}>0$ and
\begin{align*}
  D_* &= \frac{l^{-h}/(1-l) - r^{-h}/(1-r)}{\Delta},\\
  T_* &= \frac{l^{-h}/(A-l) + r^{-h}/(r-A)}{\Delta}.
\end{align*}
Then $(W_e-W_i)/(b_1\Delta) = -1 + bD_* + aT_*$. Comparing the two terms separately gives $AT_*>D_*$,
and dividing numerator and denominator of $T_*$ by $l^{-h}$ shows $T_*'<0$ in height.
Hence $W_e'\ge W_i'$ at the crossing forces $D_*'>0$.

Set $p=l/(1-l)$, $t=r/(1-r)$, $s=p+t$, and $d=(j-p)(t-j)>0$. Equal $F$ expresses $j$ as the mean of $z$ on
$[p,t]$ in the strictly decreasing density $\nu(z)=z^{-h-3}(1+z)^{h-1}$. Consequently $s>2j$,
and moreover $s'>0$ in height: indeed, the mean of $s/2\pm x$ weighted by $\nu$ decreases strictly with $x>0$ (as
$\nu(s/2-x)/\nu(s/2+x)$ increases strictly), so at the endpoints it lies strictly below $j$,
yielding $(j-p)\nu(p)>(t-j)\nu(t)$, and differentiating the mean identity gives $t'>-p'$.

Define $E=(D_*\Delta)'/\Delta'$. Since $\Delta'>0$, $D_*$ is the preceding weighted average of $E$ with weight
$\Delta'$, and $D_*'$ has the sign of $E-D_*$. Evaluating the two branches gives $hE$ as the weighted mean of
$h+(h-1)z-z^2$ at $p$ and $t$ with weights $p^2/(j-p)$ and $t^2/(t-j)$. Algebraic simplification yields
\[
  h(D_0-E) = \frac{sd}{j^2+d}\left[j + s - \frac{pt}{s} - (h-1)\right].
\]
Both factors increase strictly with height, since
\[
  s - \frac{pt}{s} = \frac{3}{4}s + \frac{(t-p)^2}{4s}
\]
increases strictly with both $s$ and $t-p\in(0,s)$. At height zero they start at $0$ and $5j/2-(h-1)$
respectively. Once the second factor becomes nonnegative, $E$ stays strictly below its preceding average $D_*$;
therefore $D_*'>0$ requires $5j/2<h-1$ (hence $h>1$ and $j<2(h-1)/5$) and $D_*>D_0>0$.
From $1=bD_*+aT_*$ and $AT_*>D_*>D_0$ we obtain $(b+a/A)D_0<1$ and $0<\delta=1-bD_0<1$. Finally,
Lemma~\ref{two:projection} gives $l>(P-2)A/P$, so $T_*>1/(A-l)>P/(2A)$ and hence $aT_*=1-bD_*<\delta$ implies
$a<2A\delta/P$, proving~\eqref{two:middlebounds}. Between two strictly repelling cycles,
the annular return would have a fixed point of multiplier at most $1$, giving the final assertion.
\end{proof}

Under the hypotheses of Lemma~\ref{two:middle}, an orbit with multiplier at most $1$ satisfies $2h-2-5j>0$ and,
applying Lemma~\ref{two:projection} at every point of the open lower exterior,
\[
  0 < \eta = \frac{aP}{2A} < \delta < 1,\qquad
  \frac{j(P-2)}{P+2j} < \frac{y}{1-y} < j.
\]
In particular, $1-\delta$, $\delta-\eta$, and $\eta$ form positive weights summing to $1$ (used in
Lemma~\ref{proj:lower}).

\subsection{Focus below both damping zeros}\label{sec:below}

For the remainder of this section take $q>1$. Normalizing the lower damping zero to $1$ and the tilt to $-1$,
we consider the quadratic system and parameters
\begin{align}
  \dot x &= qx^2 + (1+K-y)x + Cy^2 + ey + j,\qquad
  \dot y = xy + g,\quad g = \frac{K}{1+2q},\quad K>1,\label{below:eq}\\
  R(y) &= \dot x\big|_{x=-g/y},\qquad p = q-1,\qquad \gamma = \frac{q(q+1)}{(1+2q)^2},\notag\\
  c &= \frac{\gamma}{p} - C,\qquad u = -\frac{R(1)}{K-1},\qquad V = -\frac{R(K)}{K-1}.\notag
\end{align}
In this clock, a focus with ordinate $0<m<1$ is a strong sink (reversing time preserves the cycle count and
reverses the curvature sign), and $C$ may have either sign. The divergence relative to the density $y^{-1-2q}$ is
$-(y-1)(y-K)/y$. Define
\begin{align}
  F(y) &= -\frac{y^{-p}}{p} + \frac{(1+K)y^{-q}}{q} - \frac{Ky^{-1-q}}{1+q},\label{below:F}\\
  G(y) &= \frac{y^{-p}R(y)}{(y-1)(y-K)}
        = -\gamma F(y) + y^{-p}\!\left[-c + \frac{u}{y-1} + \frac{V}{K-y}\right],\label{below:G}
\end{align}
obtained from~\eqref{two:raw} by setting $U=-u$. With mechanical velocity $v=y^{-q}(x+g/y)$ and time
$\dd\tau=y^{1+q}\,\dd t$, the undivided equations
\[
  \frac{\dd y}{\dd\tau} = v,\qquad \frac{\dd v}{\dd\tau} = -F_y v + y^{-1-2q}R(y)
\]
are regular at both zeros $1,K$ of $F_y$.

Every periodic disk about a focus $0<m<1$ crosses $y=1$ by zero flux. On the lower pair,
use distance $s=F(1)-F(y)$, writing $e$ for the exterior $y<1$ and $i$ for the interior $1<y<K$; the unit-damping
force is $G$, with the exterior running forward and the interior backward in physical time.
By Lemma~\ref{geom:mechlemma}, $G_e$ starts at a negative pole, crosses zero once at $m$,
and stays positive through its turn, while $G_i>0$ starts at a positive pole.
Since $s_y=-F_y$ and $G s_y = -y^{-1-2q}R(y)$, perturbing $G$ by $\phi(s)$ on one side of $1$ changes the
undivided restoring term by $s_y\phi(s)$; in particular, a bounded perturbation analytic in $\sqrt{s}$ on just
one side of $1$ adds a function vanishing at $1$ with a one-sided derivative there,
keeping the restoring term continuous at $1$ while allowing unequal one-sided derivatives.
We identify kinetic energies at the transverse section $y=1$ as in Lemma~\ref{two:neutral}.

Write $M_e,M_i$ for the full energy-return maps from $y=1$ (including any upper excursion past $K$ in $M_i$).
In this subsection put $\mathcal D=\mathcal D_{ei}=M_e-M_i$. In launch energy $E$ the forward displacement is
$D=M_i^{-1}\circ M_e-\id$. By Lemma~\ref{flight:energy} and Convention~\ref{conv:return},
$\mathcal D$ and $D$ have the same sign and zero order near each match (through order two for $C^2$ maps).
At a neutral match $\mathcal D''=M_i'D''$ by~\eqref{two:dd}. At a simple attracting cycle $\mathcal D'(E)<0$,
and at a simple repelling cycle $\mathcal D'(E)>0$. On any secondary pair at $K$,
the force $-G$ (with distance $F(y)-F(K)$) is positive outside and negative in the middle,
so its signed contribution to the log multiplier is strictly negative by Lemma~\ref{two:neutral}.

\begin{lemma}[Residues and upper slope]\label{below:vtest}
In~\eqref{below:eq}, let $c,u,V>0$ and let the focus satisfy $0<m<1$.
Any periodic disk surrounding this focus requires
\begin{equation}\label{below:V}
  V > Ku.
\end{equation}
If~\eqref{below:V} holds, then $c - u/(y-1) + V/(y-K)$ is positive and strictly decreasing on $y>K$,
and the upper exterior force $-G$ has distance slope strictly less than $\gamma<1/4$.
\end{lemma}

\begin{proof}
If $V\le Ku$, then $-u/(1-y)+V/(K-y)\le 0$ on $0<y<1$, whereas both pole terms in~\eqref{below:G} are positive on
$1<y<K$. Since $-cy^{-p}$ increases strictly with $y$, we obtain $G_e<G_i$ at all equal lower distances,
excluding a match by Lemma~\ref{two:widthtest}(i) even with a cut.

Now assume $V>Ku>u$. On $y>K$, we have $V/(y-K)>u/(y-1)$ and $V/(y-K)^2>u/(y-1)^2$,
so $y^{-p}\bigl[c-u/(y-1)+V/(y-K)\bigr]$ is positive and strictly decreasing in $y$,
hence strictly decreasing in the upper distance $F(y)-F(K)$. By~\eqref{below:G},
this expression equals $-G-\gamma F$, so the distance derivative of $-G$ is strictly less than $\gamma<1/4$.
\end{proof}

Fix the outermost periodic disk in any finite collection of cycles about the focus $0<m<1$.
Since neither turn is an equilibrium, the restoring signs of Lemma~\ref{geom:mechlemma} extend slightly beyond
both turns, and by Lemma~\ref{two:projection} we may require $y>(2q-1)/(2q+1)>p/q$ on this enlarged interval as
well. Working on this enlarged interval, put
\[
  d = K-1,\qquad z = \frac{dy}{K-y},\qquad
  \delta = (p-1)d - 1,\qquad J = K(pd-1) - \frac{pcKd^2}{V},
\]
and split the lower force with a common constant $c_0 = -\gamma F(1) - c + V/d$ as
\begin{equation}\label{below:split}
  G_j(s) = c_0 + \gamma s + f_j(s) + R_j(s),\qquad
  R_j(s) = \frac{u y^{-p}}{y-1},\qquad f_j(0) = 0,\quad j=e,i,
\end{equation}
where $f(s)$ is $y^{-p}[-c+V/(K-y)]$ minus its value at $y=1$. Setting $a_0=V/d^4$ and substituting $y=Kz/(d+z)$
gives the distance derivatives
\begin{align}
  f_j' &= a_0 S_0(z),\qquad S_0(z) = z^2\!\left[z - \delta + \frac{J}{1-z}\right],\notag\\
  R_j' &= a_0 z^2 \Phi(z),\qquad
  \Phi(z) = \frac{uKd^2}{V}\,\frac{qy-p}{(1-z)(1-y)^2},\label{below:slope}\\
  s_z &= \frac{c_1(z-1)z}{L(z)},\qquad
  L(z) = \frac{z^{p+4}}{(d+z)^{p-1}},\quad c_1 = \frac{d^3}{K^{p+1}}.\notag
\end{align}
Because $(qy-p)/(1-y)^2$ is positive and strictly increasing on $p/q<y<1$ and positive and strictly decreasing on
$1<y<K$, the function $\Phi(z)$ increases strictly on both pieces, giving $R_e'>0$, $R_e''<0$, and $R_i'<0$.

\begin{lemma}[Exclusion by the lower slopes]\label{below:nodisk}
In~\eqref{below:eq}, let $c,u,V>0$ and $0<m<1$ at the focus. If $J\le 0$ and $\delta\le 3/2$,
then there is no periodic disk surrounding this focus.
\end{lemma}

\begin{proof}
On a putative periodic disk, Lemma~\ref{geom:mechlemma} gives an active lower pair.
Denote temporarily by $x<1<y$ the two $z$-coordinates at equal positive distance $s$.
Since $L(z)/z = z^{p+3}/(d+z)^{p-1}$ is strictly increasing in $z>0$, integrating $s_z$ yields $y-1>1-x$,
so $x+y>2$ and
\[
  \frac{x^2+xy+y^2}{x+y} \ge \frac{3}{4}(x+y) > \frac{3}{2} \ge \delta.
\]
Hence $y^2(y-\delta) > x^2(x-\delta)$, and since $J\le 0$ the pole terms $Jz^2/(1-z)$ preserve this strict order
($S_0(y)>S_0(x)$). Integrating from $s=0$ yields $f_i>f_e$, and since $R_i>0>R_e$ we obtain $G_i>G_e$ at every
equal distance, contradicting Lemma~\ref{two:widthtest}(i).
\end{proof}

\begin{lemma}[Exterior concavity]\label{below:match}
Consider the lower forces~\eqref{below:split} with $c,u,V>0$ on $p/q<y<1$ for the exterior and $1<y<K$ for the
interior. Assume $J\ge 0$. Then $G_e''<0$ wherever $G_e'\ge\gamma$, and $G_i''>0$ wherever $G_i'\ge\gamma$.
Moreover, at arbitrary positive distances $s_e,s_i$ with $G_e'(s_e)=G_i'(s_i)$,
\[
  G_i''(s_i) > \eta\,G_e''(s_e)\qquad\text{for all } 0<\eta\le\min\bigl(1,\,s_e/s_i\bigr).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{two:projection}, these position ranges contain both lower pieces of the enlarged projection since
$(2q-1)/(2q+1)>p/q$. Write $(G'-\gamma)/a_0 = S(z) = z^2[z-\delta+\Psi(z)]$, where $\Psi(z)=J/(1-z)+\Phi(z)$.
Because $J\ge 0$, $\Psi$ is strictly increasing on each piece, positive on the exterior ($z<1$),
and negative on the interior ($z>1$). Thus $S_z>0$ wherever $S\ge 0$,
which gives $G_e''<0$ where $G_e'\ge\gamma$ and $G_i''>0$ where $G_i'\ge\gamma$.

At an equality $G_e'(s_e)=G_i'(s_i)$, let $x<1<y$ denote the corresponding $z$-values.
From $S(x)=S(y)$ and $\Psi(x)>0>\Psi(y)$ we obtain $x^2(x-\delta)<y^2(y-\delta)$,
hence $\delta < w = (x^2+xy+y^2)/(x+y)$. Using $\Psi'>0$ and the signs of $\Psi$, we estimate
\begin{align*}
  -\frac{S_z(x)}{x} &\le 2\delta - 3x < \frac{(2y+x)(y-x)}{x+y},\\
  \frac{S_z(y)}{y} &\ge y + \frac{2S(x)}{y^2} > y + \frac{2x^2(x-w)}{y^2} = \frac{(y+2x)(y-x)}{x+y} > 0.
\end{align*}
In particular $G_i''(s_i)>0$, so the desired inequality is immediate if $G_e''(s_e)\le 0$.
Suppose $G_e''(s_e)>0$, so $-S_z(x)/x>0$. Then the ratio of $-S_z(x)/x$ to $S_z(y)/y$ is strictly less than
$(2y+x)/(y+2x) < y/x$. Putting $\ell=(y-1)/(1-x)$ and using~\eqref{below:slope}, we obtain
\[
  \frac{G_e''(s_e)}{G_i''(s_i)}
  = \frac{-S_z(x)/x}{S_z(y)/y}\,\ell\,\frac{L(x)}{L(y)}
  < \ell\,\frac{y}{x}\,\frac{L(x)}{L(y)}.
\]
On the other hand, integrating $s_z(z)=c_1(z-1)/(L(z)/z)$ and using the strict increase of $L(z)/z$ gives
\[
  s_i \ge c_1\frac{y}{L(y)}\,\frac{(y-1)^2}{2},\qquad
  s_e \le c_1\frac{x}{L(x)}\,\frac{(1-x)^2}{2},
\]
and hence $s_i/s_e \ge \ell^2 (y/x) L(x)/L(y)$. If $\ell\le 1$, then $\ell (y/x) L(x)/L(y) \le (L(x)/x)/(L(y)/y)
< 1$ because $L(z)/z$ increases strictly; if $\ell>1$, then $\ell(y/x)L(x)/L(y) < \ell^2(y/x)L(x)/L(y) \le
s_i/s_e$. Hence
\[
  \frac{G_e''(s_e)}{G_i''(s_i)} < \max\bigl(1,\,s_i/s_e\bigr),
\]
which proves $G_i''(s_i) > \eta\,G_e''(s_e)$ for every $0<\eta\le\min(1,s_e/s_i)$.
\end{proof}

When $J<0$, Lemma~\ref{below:nodisk} leaves only $\delta>3/2$, which forces $p>1$.
Allow the following one-parameter modification of~\eqref{below:split} for $r\in[0,1]$: multiply $f_e$ by $r$,
and multiply $f_i'$ by $r$ for $s>0$ up to the first zero of $f_i'$ or, if none exists,
throughout the interior piece (keeping $f_i(0)=0$ and leaving $f_i'$ unchanged past that zero).
Note that the unmodified $f_i'$ is positive for sufficiently small $s>0$ by~\eqref{below:slope}.
We retain the same symbols $f_e, f_i, G_e, G_i$ for the modified functions.

\begin{lemma}[Modified exterior]\label{below:earlier}
Consider the lower forces~\eqref{below:split} with $c,u,V>0$ on $p/q<y<1$ and $1<y<K$,
allowing the modification above with $r\in[0,1]$. Assume $J<0$ and $\delta>3/2$. Then $f_e'$ is nonpositive,
nondecreasing, and concave in distance, and $G_e''<0$ wherever $G_e'\ge\gamma$.
Suppose $s_e,s_i>0$ satisfy $G_e'(s_e)=G_i'(s_i)$. If there exist $0<h<\min(s_e,s_i)$ and $0<\eta\le 1$ such that
\begin{equation}\label{below:earlierineq}
  f_i'(h) < f_e'(h),\qquad s_e - h \ge \eta(s_i - h),
\end{equation}
then $G_i''(s_i) > \eta\,G_e''(s_e)$. Moreover, past any $h>0$ with $f_i'(h)<0$,
we have $G_i''>0$ whenever $G_i'\ge\gamma$.
\end{lemma}

\begin{proof}
Again these ranges include both lower pieces of the enlarged projection by Lemma~\ref{two:projection}.
Set $\alpha=-J>0$ and $\Delta=\delta-1>1/2$. On the exterior ($z<1$), $S_0(z)<0$,
and its distance derivative multiplied by $c_1$ is
\[
  c_1 S_0'(z)\frac{\dd z}{\dd s}
  = L(z)\left[3 + \frac{2\Delta-1}{1-z} + \frac{\alpha(2-z)}{(1-z)^3}\right],
\]
which is positive and strictly increasing in $z$, hence strictly decreasing in exterior distance $s$.
Thus $f_e'$ is nonpositive, nondecreasing, and concave in distance for every $r\in[0,1]$.
Writing the normalized exterior slope excess as
\[
  \frac{G_e'-\gamma}{a_0 z^2}
  = r(z-\delta) + \frac{rJ + (uKd^2/V)(qy-p)/(1-y)^2}{1-z},
\]
whenever this excess is nonnegative the numerator of the fraction must be positive (as $z-\delta<0$) and strictly
increasing in $z$; hence $G_e'$ increases strictly in $z$, giving $G_e''<0$ wherever $G_e'\ge\gamma$.

On the interior ($z>1$), the distance derivative of $S_0$ multiplied by $c_1$ is $\Xi(z)=L(z)B(v)$, where
\[
  v = z-1 > 0,\qquad B(v) = 3 - \frac{2\Delta-1}{v} + \frac{\alpha(v-1)}{v^3}.
\]
Suppose $S_0<0$ at some preceding $v_0\le v$. Then $v_0-\Delta+\alpha/v_0<0$,
so $\alpha < v_0(\Delta-v_0) < \Delta v$. We claim that $\Xi_z>0$ wherever $B(v)\ge 0$. For $0<v<1$,
direct differentiation gives $B_v>0$ and hence $\Xi_z>0$. For $v\ge 1$, the inequality $B(v)\ge 0$ gives
\[
  2\Delta-1 \le 3v + \frac{\alpha(v-1)}{v^2} \le 3v + \frac{\Delta(v-1)}{v},
\]
whence $\Delta \le v(3v+1)/(v+1) < 3v$ and therefore $\alpha < 3v^2$.
Since $p>1$ implies $zL_z/L = p+4 - (p-1)z/(d+z) > 5$, we obtain
\begin{align*}
  \frac{z\Xi_z}{L}
  &\ge 15 - \frac{(2\Delta-1)(4v-1)}{v^2} + \frac{\alpha(3v^2-4v+3)}{v^4}\\
  &\ge \frac{(v+1)\bigl[3v^3 - \alpha(v-2)\bigr]}{v^4} > 0,
\end{align*}
using $2\Delta-1\le 3v+\alpha(v-1)/v^2$ in the second step and $\alpha<3v^2$ (for $v>2$) in the last. Hence,
after a negative value of $S_0$, its distance derivative increases strictly once nonnegative; by integration,
at any subsequent point with a higher value of $S_0$, its distance derivative exceeds the positive secant slope
from the earlier point. The exact same proof applies if $\delta$ is increased in $S_0$ while keeping the distance
map $s(z)$ fixed.

Now suppose $G_e'(s_e)=G_i'(s_i)$ and~\eqref{below:earlierineq} holds. Since $f_i'(h)<f_e'(h)\le 0$,
the interval $[h,s_i]$ lies strictly past any modification of $f_i'$.
Define $H(s) = f_i'(s) + a_0 z(s)^2\Phi(z(s_i))$ on $[h,s_i]$, which merely replaces $\delta$ by
$\delta-\Phi(z(s_i))>\delta$ in $a_0 S_0$. Since $\Phi<0$ on the interior, $H(h)<f_i'(h)<f_e'(h)\le 0$,
while $H(s_i) = G_i'(s_i)-\gamma = G_e'(s_e)-\gamma > f_e'(s_e)$ (as $R_e'>0$). By strict increase of $\Phi$,
the secant bound for $H$, condition~\eqref{below:earlierineq}, concavity of $f_e'$, and $R_e''<0$, we conclude
\begin{align*}
  G_i''(s_i) &> H'(s_i) > \frac{H(s_i)-H(h)}{s_i-h} > \frac{f_e'(s_e)-f_e'(h)}{s_i-h}\\
  &\ge \eta\,f_e''(s_e) > \eta\,G_e''(s_e).
\end{align*}
Without an equality of slopes, if $G_i'(s_i)\ge\gamma$ past some $h$ with $f_i'(h)<0$,
we still have $H(s_i)\ge 0 > H(h)$, and the same secant bound yields $G_i''(s_i)>0$.
\end{proof}

To compare speeds at a neutral match, write $P,N$ for the outgoing and incoming speed magnitudes on each lower
piece, $V_0=P+N$ for their sum, and $Z=(P-N)/V_0$ for their asymmetry.
Measure signed partial duration $t$ from the turn toward the primary section $y=1$,
so that at a neutral match the full durations agree at $t_0>0$. If an upper pair at $K$ occurs,
its strictly negative signed contribution places the entire interval $0<t<t_0$ of the interior strictly on the
section side of the equal-speed cut, so $0<Z<1$ on both pieces throughout $(0,t_0)$.
From the unit-damping equation and $\dd t/\dd s = -(P^{-1}+N^{-1})$, we have
\begin{align}
  \left(\frac{P^2}{2}\right)_s &= -P - G,\qquad \left(\frac{N^2}{2}\right)_s = N - G,\label{below:kinetic}\\
  s_t &= -\frac{V_0(1-Z^2)}{4},\qquad Z_t = \frac{1-Z^2}{2} - \frac{2ZG}{V_0},\notag\\
  \bigl(\log(V_0\sqrt{Z})\bigr)_t &= \frac{1-Z^2}{4Z}.\label{below:signed}
\end{align}

\begin{lemma}[The restoring zero under a force increase]\label{below:well}
In~\eqref{below:eq}, let $c,u,V>0$ and $0<m<1$ at the focus, and take the enlarged exterior projection
of~\eqref{below:split}. Assume either $J\ge 0$, or $J<0$ and $\delta>3/2$.
Then up to the mark the original exterior slope satisfies $G_e'>1/4$.
Adding to $G_e$ any nonnegative nondecreasing $C^1$ function of positive height $s$ that is bounded as
$s\downarrow 0$ leaves a unique simple restoring zero at or before the original mark,
with the new force negative before this zero and positive afterwards.
\end{lemma}

\begin{proof}
At the mark, the restoring term $s_y G_e$ has position derivative $s_y^2 G_e'$ and the mechanical linearization
has trace $s_y$, so $G_e'$ equals the determinant divided by the squared trace.
Because the equilibrium is a focus (nonreal eigenvalues), $G_e'>1/4$ at the mark. Whenever $G_e'=1/4>\gamma$,
we have $G_e''<0$ by Lemma~\ref{below:match} (for $J\ge 0$) or Lemma~\ref{below:earlier} (for $J<0$).
Hence $G_e'>1/4$ on the entire interval from the section to the mark.
After adding any nonnegative nondecreasing $C^1$ function bounded at zero,
the perturbed force remains strictly increasing on this interval, tends to $-\infty$ at the section,
and is nonnegative at the old mark; beyond the old mark, the original force is already positive.
\end{proof}

\begin{lemma}[Ordering the projections]\label{below:order}
Work on the enlarged lower and upper projections of~\eqref{below:eq} with $c,u,V>0$, focus $0<m<1$,
and residue inequality~\eqref{below:V}, allowing the following lower forces:
\begin{enumerate}[label=(\roman*)]
\item for $J\ge 0$, adding any nonnegative constant to $G_e$ alone;
\item for $J<0$ and $\delta>3/2$, using~\eqref{below:split} with any common constant $c_0$ and the two
modifications with common factor $r\in[0,1]$ in Lemma~\ref{below:earlier}.
\end{enumerate}
Require $G_e$ to have a single simple zero (from negative to positive) and $G_i>0$ on the lower middle piece,
and on any secondary pair require positive exterior force of slope $<1/4$ and negative middle force.
Impose the regularity of Lemma~\ref{two:neutral} (including one-sided section data at $1$) and keep the undivided
equation smooth near $K$ if $K$ is reached. Then at any neutral match with positive section speeds and transverse
turns on $v=0$ (including a possible turn at $K$),
\[
  Z_e < Z_i \quad (0<t<t_0),\qquad \mathcal D''(E) < 0.
\]
\end{lemma}

\begin{proof}
\proofstep{1}{A putative last equality of asymmetries}
At the section $t=t_0$ the two pairs of speeds agree, so $Z_e=Z_i>0$.
By the $Z_t$ equation immediately after~\eqref{below:kinetic}, the opposite force poles give $Z_{e,t}>0>Z_{i,t}$
just before $t_0$. Hence $Z_e<Z_i$ there. Suppose for contradiction that there is a last equality
$Z_e(t_*)=Z_i(t_*)$ in $(0,t_0)$. Put $s_e^*=s_e(t_*)$, $s_i^*=s_i(t_*)$, and $\eta = V_{0,e}(t_*)/V_{0,i}(t_*)$.
We claim that
\[
  0<\eta<1,\qquad s_e^* > \eta s_i^*,\qquad G_e(s_e^*) \ge \eta G_i(s_i^*) > 0.
\]
Indeed, on $(t_*,t_0)$ we have $Z_e<Z_i$, so by~\eqref{below:signed} the ratio
$V_{0,e}\sqrt{Z_e}/(V_{0,i}\sqrt{Z_i})$ increases strictly to $1$. Hence $V_{0,e}/V_{0,i}>\eta$ on $(t_*,t_0)$
(and $\eta<1$ since $Z_e=Z_i$ at $t_*$); since $1-Z_e^2>1-Z_i^2$, we also get $\dd s_e/\dd s_i>\eta$ on
$(t_*,t_0)$, giving $s_e^*>\eta s_i^*$. Finally, $Z_{e,t}\le Z_{i,t}$ at $t_*$ gives $G_e(s_e^*)\ge\eta G_i(s_i^*)>0$.

\proofstep{2}{Existence of an earlier slope comparison point when $J<0$}
In case~(ii) ($J<0$), we claim there exists a height $h$ such that
\begin{equation}\label{below:h}
  0 < h < \min(s_e^*,s_i^*),\qquad f_i'(h) < f_e'(h) \le 0,\qquad s_e^* - \eta s_i^* > (1-\eta)h.
\end{equation}
The single-branch travel times from the section to $s_e^*,s_i^*$ along the $N$-branches are $T_j =
\int_{t_*}^{t_0}\tfrac{1}{2}(1+Z_j)\,\dd t$. Integrating the difference of~\eqref{below:signed} over $(t_*,t_0)$
yields
\begin{equation}\label{below:times}
  \log\frac{1}{\eta}
  = \frac{1}{4}\int_{t_*}^{t_0}(Z_i-Z_e)\left(1+\frac{1}{Z_i Z_e}\right)\dd t
  > \frac{1}{2}\int_{t_*}^{t_0}(Z_i-Z_e)\,\dd t
  = T_i - T_e > 0.
\end{equation}
Suppose first that $f_e\le f_i+R_i$ on $(0,\min(s_e^*,s_i^*)]$. Parametrize both $N$-branches outwards from the
section by their own single-branch time $\tau$, so $x_j'=N_j$ and $x_j''-x_j'+G_j(x_j)=0$ with identical initial
position $0$ and speed $N_e(0)=N_i(0)$. By the opposite poles, $w=x_e-x_i$ satisfies $w>0$ and $w'>0$ for small
$\tau>0$. For $\tau\le T_e$, while $w\ge 0$, we have $x_i\le x_e\le s_e^*$ and $x_i\le s_i^*$ (since $T_e<T_i$),
so $x_i\le\min(s_e^*,s_i^*)$ and
\[
  w'' - w' + \gamma w = f_i(x_i) + R_i(x_i) - f_e(x_e) - R_e(x_e) > 0,
\]
because $R_e<0$ and $f_e$ is nonincreasing. Since $\gamma<1/4$, the function $e^{-\tau/2}w$ has strictly positive
second derivative while nonnegative, so $w>0$ and $w'>0$ persist up to $\tau=T_e$.
Because $G_i>0$ gives $\dd N_i/\dd\tau < N_i$, we deduce from~\eqref{below:times} that
\[
  N_e(T_e) > N_i(T_e) > e^{T_e-T_i} N_i(T_i) > \eta N_i(T_i),
\]
contradicting $Z_e(t_*)=Z_i(t_*)$ and $V_{0,e}(t_*)=\eta V_{0,i}(t_*)$.

Consequently, there is a first equality $f_e = f_i + R_i$ at some height strictly below $\min(s_e^*,s_i^*)$.
Since $R_i>0$ and $f_e(0)=f_i(0)=0$, the mean value theorem produces an earlier height $h$ with
$f_i'(h)<f_e'(h)\le 0$. Up to $h$ we have $G_e<G_i$, so both exterior speeds are strictly larger than the
interior speeds at equal height by~\eqref{below:kinetic}. Measured in common total duration from the section
$t_0$, when the interior reaches $h$ the exterior has already passed $h$, so $s_e-\eta s_i > (1-\eta)h$ there.
Between that duration and $t_*$, $\dd(s_e-\eta s_i)/\dd(-t) = \tfrac{1}{4}[V_{0,e}(1-Z_e^2) - \eta
V_{0,i}(1-Z_i^2)] > 0$, proving~\eqref{below:h}.

\proofstep{3}{Comparison of the remaining lower pieces}
Working now in either case~(i) or~(ii), compare the remaining lower pieces past $s_e^*,s_i^*$ using the rescaled
forces
\[
  E_0(x) = G_e(s_e^*+x),\qquad I_0(x) = \eta\,G_i(s_i^*+x/\eta),
\]
obtained by multiplying both interior speeds by $\eta$ (which matches them to the exterior speeds at $x=0$ and
preserves duration). By~\eqref{below:kinetic} and vanishing of $P^2-N^2$ at the ends of the pieces,
both remaining areas agree. At any stationary point of $I_0-E_0$, the sampled distances $s_e=s_e^*+x$ and
$s_i=s_i^*+x/\eta$ satisfy $G_e'(s_e)=G_i'(s_i)$, and the second derivative $I_0''-E_0'' =
\eta^{-1}G_i''(s_i)-G_e''(s_e)$ is strictly positive: for $J\ge 0$ by Lemma~\ref{below:match} (since $s_e-\eta
s_i = s_e^*-\eta s_i^*>0$), and for $J<0$ by Lemma~\ref{below:earlier} (since~\eqref{below:h}
implies~\eqref{below:earlierineq} at every $x>0$). In both cases, past these points we have $E_0''<0$ wherever
$E_0'\ge 1/4$ and $I_0''>0$ wherever $I_0'\ge 1/4$ (using $f_i'(h)<0$ for $J<0$).

Since $I_0(0)-E_0(0)\le 0$, the difference $I_0-E_0$ can cross zero at most once, strictly upwards.
It cannot remain strictly positive on the entire open overlap (which would make both exterior speeds larger up to
the first end, contradicting zero exterior end speeds and equal areas). Thus $E_0>I_0$ initially,
with at most one strict downward crossing at some $x_0>0$.

Because $G_e(s_e^*)>0$, the exterior force stays positive on its remaining distance; in case~(ii),
$f_i'(h)<0$ also places the entire remaining interior piece past any interior join.
By Lemmas~\ref{flight:area} and~\ref{flight:duration}, the exterior has strictly greater remaining distance,
and also strictly greater unsigned duration if either there is no switch or $E_0'(x_0)<1/4$ (in which case
$E_0'<1/4$ thereafter). If $E_0'(x_0)\ge 1/4$, then $E_0'\le E_0'(x_0)$ thereafter while $I_0'$ increases
strictly from $I_0'(x_0)>E_0'(x_0)$; integrating from the positive common force $E_0(x_0)=I_0(x_0)>0$ gives
\[
  E_0(x_0+ks) < k I_0(x_0+s)
\]
for the ratio $k>1$ of remaining exterior to interior distances past $x_0$,
so the dilation criterion of Lemma~\ref{flight:duration} again gives strictly greater unsigned exterior duration
(including with a cut or a turn at $K$).

This contradicts the fact that the remaining exterior duration equals $t_*$,
whereas the unsigned remaining lower interior duration is at least $t_*$ (any upper pair contributing
negatively). Hence $Z_e<Z_i$ on $(0,t_0)$. Finally, since exterior height decreases in $t$,
the concavity $G_e''<0$ wherever $G_e'\ge 1/4$ implies the upward-crossing hypothesis of
Lemma~\ref{flight:barrier}, and $G_e$ is positive until the restoring zero in $t$.
Lemma~\ref{two:neutral}(i) and~\eqref{two:dd} therefore give $\mathcal D''(E)<0$.
\end{proof}

To count the cycles, we deform the exterior force upwards while holding the interior fixed beyond a height
$s_1\ge 0$. The next variational formula controls both the return map and the exterior turn simultaneously.

\begin{lemma}[Variation of the exterior map]\label{below:variation}
On a returning exterior excursion with turn at height $s_e$, define
\[
  L_e(s) = \exp\int_0^s\frac{\dd v}{P_e(v)},\qquad
  H_e(s) = \exp\!\left(-\int_0^s\frac{\dd v}{N_e(v)}\right).
\]
For any force variation $\phi_e$ as in Lemma~\ref{cub:variation},
\begin{align}
  \delta M_e &= M_e'\,\delta E + \int_0^{s_e}\bigl(H_e - M_e' L_e\bigr)\phi_e\,\dd s,\qquad
  M_e' = \frac{H_e(s_e)}{L_e(s_e)},\label{below:kernel}\\
  H_e(s_e)G_e(s_e)\,\delta s_e &= \delta M_e - \int_0^{s_e} H_e\phi_e\,\dd s.\label{below:turnvar}
\end{align}
The kernel $H_e-M_e'L_e$ in~\eqref{below:kernel} is strictly positive on $0\le s<s_e$.
\end{lemma}

\begin{proof}
At fixed height $s$, let $Y_+,Y_-$ denote the variations of $P_e^2/2$ and $N_e^2/2$. By~\eqref{below:kinetic},
\[
  (L_e Y_+)' = -L_e\phi_e,\qquad (H_e Y_-)' = -H_e\phi_e.
\]
At $s=0$, their values are $\delta E$ and $\delta M_e$, while as $s\uparrow s_e$ both $Y_+$ and $Y_-$ tend to
$G_e(s_e)\,\delta s_e$ by transversality, as in Lemma~\ref{cub:variation}.
Integrating over $[0,s_e]$ yields~\eqref{below:turnvar} and $L_e(s_e)G_e(s_e)\,\delta s_e = \delta E -
\int_0^{s_e} L_e\phi_e\,\dd s$; eliminating $\delta s_e$ gives~\eqref{below:kernel}.
Because $H_e/L_e$ decreases strictly to $M_e'$ on $[0,s_e]$, the kernel $H_e-M_e'L_e$ is strictly positive on
$[0,s_e)$.
\end{proof}

We now assemble Lemmas~\ref{below:vtest}--\ref{below:variation} to prove the main result of this subsection.

\begin{proposition}[Focus below both roots]\label{two:below}
Suppose $c,u,V>0$ and a focus of~\eqref{below:eq} has ordinate $m$ with $0<m<1$.
Then at every neutral periodic orbit surrounding this focus, the forward outward return displacement has strictly
negative second derivative, and at most two cycles surround the focus, counting their return multiplicities.
\end{proposition}

\begin{proof}
\proofstep{1}{Verify the curvature test for the original field}
Given a periodic disk about the focus, Lemmas~\ref{below:vtest} and~\ref{below:nodisk} give~\eqref{below:V} and
either $J\ge 0$ or ($J<0$ and $\delta>3/2$). The restoring signs of Lemma~\ref{geom:mechlemma} applied
to~\eqref{below:G} and the upper exterior slope bound in Lemma~\ref{below:vtest} verify all hypotheses of
Lemma~\ref{below:order} for the original field, establishing the negative second-derivative assertion.

To prove the multiplicity bound, suppose for contradiction that a finite selection of cycles about the focus has
total multiplicity at least three. Work on the enlarged projection introduced before~\eqref{below:split},
and prepare to apply Lemma~\ref{flight:continue}(i) on finite parameter intervals by verifying the neutral
curvature test, the parameter-variation sign, and compactness in turn.

\proofstep{2}{Deform the forces while preserving restoring signs and neutral curvature}
When $J\ge 0$, set $s_1=0$ and add a constant $\lambda\ge 0$ to $G_e$ alone.
By Lemmas~\ref{below:match} and~\ref{below:well}, the unique simple zero of $G_e$ moves toward the section and
$G_e$ stays positive past it, while all other pieces are unchanged. Lemma~\ref{below:order}(i) therefore gives
$\mathcal D''(E)<0$ at every neutral match for all $\lambda\ge 0$.

When $J<0$, we have $\delta>3/2$. Write $f_e,f_i$ for the original functions in~\eqref{below:split}.
Here $f_e'<0$ throughout, and the initially positive $f_i'$ must become negative (otherwise $G_i>G_e$ at equal
heights, excluded by Lemma~\ref{two:widthtest}(i)). Since the sign of $f_i'$ is that of $(z-1)(z-\delta)-J$,
it turns negative at its first zero $s_1>0$. Set $B=f_i(s_1)>0$. On the first stage $0\le\lambda\le 1$, add
\begin{equation}\label{below:change}
  \Delta G_e(s) = \lambda\bigl[B - f_e(s)\bigr],\qquad
  \Delta G_i(s) = \begin{cases}
    \lambda\bigl[B - f_i(s)\bigr], & 0\le s\le s_1,\\
    0, & s\ge s_1.
  \end{cases}
\end{equation}
The interior perturbation is supported in $1<y<K$, adds $\lambda B$ to the common constant $c_0$
in~\eqref{below:split}, and realizes the modification of Lemma~\ref{below:earlier} with $r=1-\lambda$.
Because $\Delta G_e$ is nonnegative and nondecreasing in $s$, Lemma~\ref{below:well} ensures that the unique
simple zero of $G_e$ moves toward the section; on the lower middle, $G_i$ remains positive (hence the upper
middle force $-G_i$ remains negative) and the upper exterior is unchanged. Moreover,
$\Delta G_i$ vanishes together with its first derivative at $s_1$ (away from $K$),
and both changes are analytic in $\sqrt{s}$ near $0$. Lemma~\ref{below:order}(ii) therefore yields $\mathcal
D''(E)<0$ at every neutral match for $0\le\lambda\le 1$.

On the second stage $\lambda\ge 1$, keep the forces at $\lambda=1$ and add $\lambda-1$ to $G_e$ alone.
Since the constants on the two sides now differ, we invoke Lemma~\ref{two:neutral}(ii) directly.
By~\eqref{below:slope}, the exterior force has $G_e'=\gamma+R_e'>\gamma$ and $G_e''=R_e''<0$ everywhere,
and its unique restoring zero continues moving toward the section with positive force past it. On $0<s\le s_1$,
$G_i'=\gamma+R_i'<\gamma$, so no slope equality can occur on or at the join $s_1$.
Immediately past $s_1$ the unmodified $f_i'$ is negative, so at any $s>s_1$ with $G_i'(s)\ge\gamma$ there is an
intervening $h\in(s_1,s)$ with $f_i'(h)<0$, and Lemma~\ref{below:earlier} yields $G_i''(s)>0$.
The section poles and secondary pair retain their signs and slope bound.
Lemma~\ref{two:neutral}(ii) and~\eqref{two:dd} thus give $\mathcal D''(E)<0$ on $\lambda\ge 1$ as well.

\proofstep{3}{Choose the launch coordinate and compute the direction of motion}
During~\eqref{below:change}, at equal heights $0<s\le s_1$ the interior force exceeds the exterior by
$R_i-R_e+(1-\lambda)(f_i-f_e)>0$. Hence both lower pieces of any match pass $s_1$ in their open intervals by
Lemma~\ref{two:widthtest}(i), and~\eqref{below:kinetic} gives
\begin{equation}\label{below:speedorder}
  P_e > P_i,\qquad N_e > N_i\qquad (0<s\le s_1).
\end{equation}

Parametrize continued matches by the outgoing interior kinetic energy $w=P_i(s_1)^2/2$ at $s_1$ (so $w=E$ when
$s_1=0$), where $P_i,N_i$ always label the outgoing and returning legs of the full interior excursion (for
$\lambda>1$ the equal-speed cut may cross $s_1$, so $P_i$ need no longer exceed $N_i$ there,
and~\eqref{below:speedorder} is no longer needed).

Define the allowed domain in $(w,\lambda)$ as the set of pairs for which: (a) the full interior excursion through
$s_1$ exists in the open enlarged position interval with both speeds positive at $s_1$ and at the primary section
$y=1$, producing an outgoing section energy $E=E(w,\lambda)$; and (b) launching the exterior at energy $E$
produces a regular exterior return whose turn lies strictly beyond the current restoring zero inside the enlarged
projection. By strict turning signs and transversality (using the undivided equation at $K$),
this domain is relatively open and permits the exterior turn to retreat below $s_1$ during $\lambda>1$.

Viewing $\mathcal D=M_e-M_i$ as a function of $(w,\lambda)$, both $E_w$ and $(M_i)_w$ are strictly positive by
homogeneous energy variations, so at any neutral zero $\mathcal D_{ww} = \mathcal D''(E)(E_w)^2 < 0$.
At fixed $w$, the entire interior excursion beyond $s_1$ is unchanged.
Writing $\phi_j=\partial_\lambda G_j$ (with one-sided derivatives at $\lambda=1$) and defining $L_i,H_i$ on
$[0,s_1]$ analogously to Lemma~\ref{below:variation}, integrating back from $s_1$ yields
\begin{equation}\label{below:fixedw}
  E_\lambda|_w = \int_0^{s_1} L_i\phi_i\,\dd s,\qquad
  (M_i)_\lambda|_w = \int_0^{s_1} H_i\phi_i\,\dd s.
\end{equation}
Whenever $\phi_i\equiv 0$ (namely $J\ge 0$ or $\lambda\ge 1$), equation~\eqref{below:kernel} gives $\mathcal
D_\lambda|_w>0$ directly. During~\eqref{below:change}, we have $0\le\phi_i\le\phi_e$ on $[0,s_1]$ and $\phi_e>0$
everywhere, so at any match~\eqref{below:kernel}, \eqref{below:speedorder}, and~\eqref{below:fixedw} give
\[
  \mathcal D_\lambda|_w \ge \int_0^{s_1}\bigl[H_e - H_i + M_e'(L_i-L_e)\bigr]\phi_i\,\dd s > 0,
\]
where $M_e'$ is the derivative in $E$ (and $H_e>H_i$, $L_i>L_e$ follow from $N_e>N_i$, $P_e>P_i$).

\proofstep{4}{Select an ordered attracting-repelling pair and keep turns inside}
By the local splitting argument of Lemma~\ref{flight:continue}(i), a small increase of $\lambda$ splits every
selected double maximum into two simple zeros while preserving all simple zeros. At any fixed $\lambda$,
the return maps are regular throughout the interval between any two matched launches in the allowed domain:
indeed, the two cycles bound a compact invariant annulus free of equilibria in the undivided $(y,v)$-plane,
every maximal arc of one velocity sign reaches a turn in finite time (otherwise $y$ would converge and bounded
$\dot v$ with finite $\int|v|\,\dd\tau$ would force $v\to 0$ at a point where $\dot v\ne 0$),
successive turns alternate sides of the equilibrium, and uniqueness orders the speed graphs between the bounding
cycles.

On a slightly enlarged compact launch interval with nonzero endpoint values of $\mathcal D$,
the initial zeros are isolated and finite in number (each being simple or double).
After a sufficiently small parameter advance, all zeros on this interval are simple and at least three remain;
because consecutive simple crossings alternate in sign of $\mathcal D_w$,
some consecutive pair forms an inner attractor ($\mathcal D_w<0$) and an outer repeller ($\mathcal D_w>0$).

Write $w_-<w_+$ for their $w$-values after this small advance. Because $\mathcal D_\lambda|_w>0$,
the attracting branch moves upward ($\dd w/\dd\lambda>0$) and the repelling branch moves downward ($\dd
w/\dd\lambda<0$), so as long as both remain simple and ordered their launches stay in $[w_-,w_+]$. In particular,
$w_-$ provides a uniform positive lower bound on the repeller's launch. Along the repelling branch, $M_e=M_i$,
so~\eqref{below:turnvar} and~\eqref{below:fixedw} give
\[
  H_e(s_e)G_e(s_e)\frac{\dd s_e}{\dd\lambda}
  = (M_i)_w\frac{\dd w}{\dd\lambda}
    + \int_0^{s_1} H_i\phi_i\,\dd s
    - \int_0^{s_e} H_e\phi_e\,\dd s < 0,
\]
using $s_e>s_1$ and $H_e>H_i$ on $(0,s_1]$ during~\eqref{below:change} (and $\phi_i\equiv 0$ otherwise).
At every parameter, the inner attractor turns earlier than the outer repeller by outgoing speed comparison.
Hence neither exterior turn can exit the enlarged projection.

\proofstep{5}{Exclude loss of either branch at finite parameter values}
For every $w\in[w_-,w_+]$, the interior excursion past $s_1$ is independent of $\lambda$; it exists by initial
comparison between the bounding cycles, with both speeds at $s_1$ uniformly bounded above and away from zero.
Thus neither interior turn can reach $s_1$, even for $\lambda>1$. If $s_1>0$,
then on $(0,s_1]$ the interior force $G_i$ has an integrable upper bound and a uniform lower bound $g_0>0$;
integrating~\eqref{below:kinetic} toward $s=0$ increases $P_i$, prevents $N_i$ from falling below
$\min\{N_i(s_1),g_0\}$, and bounds both speeds from above, so both section speeds stay between uniform positive
constants.

On the exterior, up to the current restoring zero we have $N_e'\ge 1$ and hence $P_e>N_e\ge N_e(0)$.
On any finite $\lambda$-interval, the positive part of $G_e$ is bounded,
so $N_e^2/2$ decreases beyond the restoring zero at a bounded rate and the turn stays at a uniform positive
distance past that zero. Moreover,
\[
  \frac{N_e^2}{2} \le \frac{P_e^2}{2} \le E + \int_0^{s_e}(G_e)_-\,\dd s,\qquad (G_e)_- = \max(0,-G_e).
\]
Suppose the interval on which both branches remain simple and ordered has a finite endpoint.
Each launch $w(\lambda)$ then converges monotonically in $[w_-,w_+]$.
Take a subsequence along which the exterior turns converge. Extend the kinetic energies by zero past the turns.
For a common speed bound $B$ and an integrable majorant $g_1$ of $|G_e|$,
the variation of either extended energy over any interval $I$ is at most
$B|I|+\int_I g_1$ by~\eqref{below:kinetic}. The bound tends to zero uniformly
as $|I|\to0$, even across a moving turn. Arzel\`a--Ascoli yields a uniformly
convergent subsequence. The limiting energies vanish at the limiting turn,
and their square roots converge uniformly as well. On intervals ending before
that turn, dominated convergence in the integrated equations gives~\eqref{below:kinetic}
at the endpoint parameter. Up to the limiting restoring zero both energies stay positive by the lower speed bound above.
Between that zero and the limiting turn neither can vanish, since its derivative at an interior zero would be
$-G_e<0$. At the limiting turn both vanish with left derivative $-G_e<0$,
since the turn stays a positive distance past the restoring zero. Inverse speeds are integrable there,
so the limiting legs form a regular return in finite time.

At such a limit, Lemma~\ref{flight:regular} applies at the primary section and across the interior $C^1$ join at
$s_1>0$ (where both interior speeds stay positive, while the exterior has no join there),
and the undivided smooth equations govern any turn or crossing at $K$; solving the two one-sided passages at
$y=1$ separately in $\sqrt{s}$ yields a local return with jointly continuous first two launch derivatives and
continuous parameter derivative on each closed stage (with both one-sided rates $\mathcal D_\lambda|_w>0$ at
$\lambda=1$). Passing to the coordinate $w$ is regular even if the cut crosses $s_1$,
as it uses the outgoing leg throughout. At the putative finite endpoint,
a neutral limit would be a strict local maximum of $\mathcal D$ of value $0$ with $\mathcal D_\lambda|_w>0$ from
the left, forcing $\mathcal D<0$ on a whole neighborhood just before the endpoint, impossible.
Hence both limits are simple, and their opposite crossing signs keep them distinct,
so Lemma~\ref{flight:continue}(i) extends the ordered pair beyond any finite parameter.

\proofstep{6}{Contradiction as the added constant tends to infinity}
In both cases ($J\ge 0$ and $J<0$), the final stage adds an unbounded constant $c'\to+\infty$ to a fixed exterior
force $\widehat G_e$. On the continued repeller, integrating~\eqref{below:kinetic} gives
\[
  c' s_e \le E + \int_0^{s_e}(\widehat G_e)_-\,\dd s.
\]
Hence $s_e\to 0$ as $c'\to\infty$, and the uniform speed bound gives $E-M_e = \int_0^{s_e}(P_e+N_e)\,\dd s \to
0$. Meanwhile, the repelling launch $w$ decreases to a limit in $[w_-,w_+]$,
at which the fixed interior excursion is regular by Step~5 and has equal positive section speeds at $y=1$.
It must cross $K$, since otherwise $a>0$ throughout the excursion would cause a strict loss of energy.

Although this limiting interior arc need not belong to a periodic orbit,
its two segments about $K$ still have equal areas: the energy difference vanishes both at $y=1$ and at the far
turn, so integrating~\eqref{flight:speeds} from either end gives the same value of $|p^2-n^2|/2$ at $K$,
with the primary section $y=1$ serving as an equal-speed cut. Applying~\eqref{two:widthformula} on the two open
segments about $K$, the width decreases on the exterior ($-G>0$) and increases on the middle ($-G<0$) from their
common initial value at $K$, so the full signed interior duration is strictly negative.
Lemma~\ref{flight:energy} therefore gives $M_i'(E)>1$ at the limiting launch. Yet along the continued repeller,
$\mathcal D'(E)=M_e'(E)-M_i'(E)>0$ gives $M_i'(E)<M_e'(E)<1$, contradicting continuity of the fixed interior map
and its derivative.
\end{proof}


\section{One real angular direction}\label{sec:onedir}\label{sec:one}

\subsection*{Overview and angular normalization}

For a field with a single simple real direction at infinity, we exclude four hyperbolic cycles around a strong
mark under the generic hypotheses below, apart from one attracting case.
Section~\ref{sec:posdef_ratios} uses these bounds in Proposition~\ref{one:count}.
The opposite-root uniqueness result also enters Proposition~\ref{intro:dist}.
In the transverse chart \eqref{geom:field} aligned with that direction, with \(b=-B\) and \(j_0=j-Bg\),
the homogeneous angular cubic is \(y\big[(1-q)x^2-Bxy-Cy^2\big]\), so having a unique simple real direction at
infinity is equivalent to the negative-discriminant condition
\begin{equation}\label{one:angle}
 B^2 < 4(q-1)C .
\end{equation}
Throughout this section we set \(P=1+2q\), \(k=1-q\), and, for \(P\ne 0\), \(\gamma=q(q+1)/P^2\), so that
\begin{equation}\label{one:quarter}
 \gamma = \frac{1}{4} - \frac{1}{4P^2} .
\end{equation}
In the mechanical equation \eqref{geom:mech}, we write \(h_b=\varphi=d-by-Pg/y\) for the damping coefficient and
\(G=-y^{-q}R\) for the restoring force on \(y>0\). Stability refers to the time orientation in the current chart.
In~\eqref{one:oppform}, $H$ is a force component and $Q_c$ a scalar quadratic.
In Subsection~\ref{sec:onepositive}, $G$ denotes the folded force of the active pair.
In the opposite-root normalization $A$ is the positive damping root, and
$m=k/q$ is an index. In the two-positive-root normalization $1,K$ are
the damping roots and $U,V$ their residues. We use $w$ for the marked ordinate.

Our analysis applies to a single nest of limit cycles regardless of where the remaining equilibria lie outside
its periodic disk. Uniqueness and cyclicity results for quadratic systems with one real direction at infinity or
an invariant line appear in Coppel~\cite{CoppelQuadratic}, Ye~\cite{Ye}, and Zhang~\cite{ZhangBook},
while local cyclicity at a weak focus goes back to Bautin~\cite{Bautin} and classical $(3,1)$ four-cycle examples
to Chen and Wang~\cite{ChenWang} and Shi~\cite{Shi}. By zero divergence flux (Lemma~\ref{geom:mechlemma}),
the damping \(h_b\) changes sign on the projection of every limit cycle in \(y>0\).
In the presence of such a cycle, and generically (\(BPg\ne 0\)), the quadratic \(yh_b(y)=By^2+dy-Pg\) has two
distinct real nonzero roots, either of opposite signs (\(BPg>0\)) or both positive (\(BPg<0\)).

When using the restoring sign from Lemma~\ref{geom:mechlemma} to compare forces,
we take both positions in the projection of the periodic disk under consideration.
The table assumes a strong mark and \(q\notin\{-1,-1/2,0,1\}\).
With opposite damping roots and \(0<q<1\), if \(Q_c(0)<0\) let \(\rho\)
be the positive corrected root. The trace then has the sign of \(\rho-A\).
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Damping roots & Index & Further condition & Result\\
\midrule
$-1,A$ & $q<0$ or $q>1$ & All & Lemma~\ref{one:opp}\\
 & $0<q<1$ & $Q_c(0)\ge0$ & Lemma~\ref{one:opp}\\
 & $0<q<1$ & $Q_c(0)<0$, $\rho>A$ & Lemma~\ref{one:source}\\
 & $0<q<1$ & $Q_c(0)<0$, $\rho<A$ & Prop.~\ref{pos:stable}\\
\midrule
$1,K$ & $0<q<1$ & $L<0$ by~\eqref{one:angle} & Prop.~\ref{two:negative}\\
 & $q<0$ or $q>1$ & Split by $U,V$ & Prop.~\ref{one:twopos}\\
\bottomrule
\end{tabular}
\end{center}
For $\rho>A$, Lemmas~\ref{one:smallS}--\ref{one:shift} restrict systems with two
orbits to the domain of Lemma~\ref{one:domain}. There the curvature estimates of
Lemmas~\ref{one:leftpower} and~\ref{one:rightpower} allow us to use
Theorem~\ref{cub:continuation}. For $\rho<A$ the needed estimate shares its proof
with the positive-definite case of Section~\ref{sec:posdef_ratios}. This is why
Proposition~\ref{one:count} comes after Proposition~\ref{pos:stable}.
The proof of Proposition~\ref{one:twopos} gives the five residue cases of the last row.

\subsection{Opposite damping zeros}

Assume \(BPg>0\) and \(q\notin\{-1,-1/2,0,1\}\). Reversing \(x\) and time together if necessary makes \(B>0\).
If \(-d_1<0\) is the negative damping zero, rescaling \((y,x,t)\) to \((y/d_1,\, x/(Bd_1),\,
Bd_1 t)\) preserves \eqref{one:angle} and yields \(B=1\), \(d=1-A\), \(g=A/P\) with \(A>0\),
so that the damping zeros are \(-1\) and \(A\). In these normalized units we define
\begin{equation}\label{one:oppform}
\begin{aligned}
 F(y)&=-y^k/k+(1-A)y^{-q}/q-Ay^{-1-q}/(1+q),\\
 \omega&=F(A)-F(y),\qquad \omega_y=(y-A)(1+y)y^{-2-q},\\
 J(y)&=y^k/(1+y),\qquad u=-C-\gamma/k,\\
 W(y)&=G(y)/h_b(y)=-\gamma F(y)+uH(y),\\
 H(y)&=J(y)\big(y-D_c+E/(y-A)\big),\\
 Q_c(y)&=(y-A)(y-D_c)+E .
\end{aligned}
\end{equation}
Direct expansion verifies the identity
\[
 uQ_c(y)=-R(y)+\gamma(y-A)(1+y)
 \left[-\frac{1}{k}+\frac{1-A}{qy}-\frac{A}{(1+q)y^2}\right],
\]
in which the \(1/y\) and \(1/y^2\) terms cancel identically; the leading coefficient is \(u\) and \(uE=-R(A)\),
which uniquely defines \(D_c\) and \(E\). By \eqref{one:angle} and \eqref{one:quarter},
\[
 ku = -kC - \gamma = (q-1)C - \frac{1}{4} + \frac{1}{4P^2} > \frac{1}{4P^2} > 0 .
\]
Adapting the pairing of Filippov~\cite{Filippov} as in Section~\ref{sec:geometry},
we pair positions by the damping primitive. At fixed height \(\omega>0\),
the subscripts \(L\) and \(R\) denote the lower (\(y<A\)) and higher (\(y>A\)) positions,
paired only on the common range of heights when either wing has bounded height; we write
\(W_L(\omega),W_R(\omega)\) and \(H_L(\omega),H_R(\omega)\) for the resulting functions of \(\omega\).

For any periodic orbit surrounding a marked equilibrium at \(y=w\), its projection contains \(A\) in its interior
by Lemma~\ref{geom:mechlemma}, so \(uE=-R(A)\) has the sign of \(A-w\). Within that projection,
Lemma~\ref{geom:mechlemma} gives \(W_R>0\) at positive heights when \(uE\ge 0\) and \(W_L>0\) at positive heights
when \(uE\le 0\). Since \(\omega\) has a nondegenerate quadratic zero at \(y=A\),
position is analytic in \(r=\sqrt{\omega}\) on each side with nonzero derivative at \(r=0\).
The pole of \(W\) in position is at most simple, so both \(rW_L(r^2)\) and \(rW_R(r^2)\) are analytic at \(r=0\),
providing the section regularity of Lemma~\ref{flight:regular}.

To fix the flight orientation, note that \(\omega_y=h_b\xi_y\), so in the rescaled clock \(\dd s=-h_b\,\dd t\)
the height velocity is \(-v\) and \(\omega_{ss}+\omega_s+W(\omega)=0\). Starting at \(y=A\) with \(v<0\),
the left flight runs forward in physical time and the right flight backward,
with matching launch and return speeds on any periodic orbit. Each turn is ordinary because \(h_b\ne 0\) there
and \(R\) has the strict restoring sign of Lemma~\ref{geom:mechlemma}. By Lemma~\ref{flight:energy},
the log multiplier \(\oint h_b\,\dd t\) equals \(t_R-t_L\), where \(t_L,t_R\) are the durations of the two
excursions in the increasing clock \(s\).

\begin{lemma}[Dilation about the damping zero]\label{one:scale}
Let \(h_L,h_R\) be the turning heights of a proposed periodic orbit in the normalized form \eqref{one:oppform}.
Strict order of \(W_L\) and \(W_R\) on \(0<\omega<\min(h_L,h_R)\) excludes the orbit. When \(uE<0\),
suppose that for each \(\mu\ge 1\) the difference
\[
 W_R(\omega) - \frac{1}{\mu}W_L(\mu\omega)
\]
has strictly positive derivative at every zero in \(0<\omega<\min(h_R,h_L/\mu)\).
Then the orbit is hyperbolic attracting. With \(uE>0\) and \(L,R\) interchanged, the orbit is hyperbolic repelling.

More generally, the duration comparison applies to any two ordinary unit-damping flights with common positive
launch and return speeds whose forces are smooth through their turns with at most integrable poles at the initial
section: if for every \(\mu\ge 1\) the displayed difference starts negative near \(\omega=0\) and has strictly
positive derivative at each of its zeros in \(0<\omega<\min(h_R,h_L/\mu)\), then \(h_R<h_L\) and \(t_R<t_L\).
\end{lemma}

\begin{proof}
In increasing \(\omega\), the speed magnitudes \(p,n\) of each flight satisfy \(p'=-1-W/p\) and \(n'=1-W/n\).
Both wings start with the same speeds at \(\omega=0\), and by Lemma~\ref{flight:area} the areas under \(p+n\)
coincide. For the energy differences \(E_p=\tfrac{1}{2}(p_R^2-p_L^2)\) and \(E_n=\tfrac{1}{2}(n_R^2-n_L^2)\),
\[
 E_p' + \frac{2E_p}{p_R+p_L} = W_L - W_R,
 \qquad
 E_n' - \frac{2E_n}{n_R+n_L} = W_L - W_R .
\]
The initial force singularities are integrable, and at any regular turn of height \(h\) both speeds satisfy
\(p,n\sim\sqrt{2W(h)(h-\omega)}\). Consequently the integrating factors of both linear equations remain finite
and strictly positive up to either endpoint, even when the two flights share a turn.
If \(W_L\) and \(W_R\) were strictly ordered on \((0,\min(h_L,h_R))\),
the wing with the smaller force would have strictly larger speeds \(p\) and \(n\) throughout the open overlap.
It could not turn first, since both speeds vanish at its turn. Its area would therefore be strictly larger.

Now assume the hypotheses of the general comparison (for \(uE<0\) in \eqref{one:oppform},
the opposite inverse-square-root poles force the initial negative sign).
At \(\mu=1\) the difference \(W_R(\omega)-W_L(\omega)\) starts negative,
must vanish in \((0,\min(h_L,h_R))\) by the area argument, and can cross zero only once, upwards,
since its derivative is strictly positive at every zero. Multiplying \(E_p\) and \(E_n\) by their respective
positive integrating factors therefore produces functions that increase strictly up to the crossing and decrease
strictly afterwards. If \(h_R\ge h_L\), both weighted energy differences start at \(0\) and are nonnegative at
\(h_L\), hence strictly positive on \((0,h_L)\), again contradicting equal areas. Thus \(h_R<h_L\).

Set \(\mu=h_L/h_R>1\), and define rescaled left speeds \(\tilde{p}_L(\omega)=p_L(\mu\omega)/\mu\) and
\(\tilde{n}_L(\omega)=n_L(\mu\omega)/\mu\) on \([0,h_R]\). They satisfy the unit-damping equations with force
\(W_L(\mu\omega)/\mu\), have strictly smaller initial values than \(p_R(0),n_R(0)\),
and turn at the common height \(h_R\). The weighted differences for \(\tfrac{1}{2}(p_R^2-\tilde{p}_L^2)\) and
\(\tfrac{1}{2}(n_R^2-\tilde{n}_L^2)\) now start strictly positive at \(\omega=0\) and vanish at \(\omega=h_R\).
Because \(W_R(\omega)-W_L(\mu\omega)/\mu\) starts negative and has strictly positive derivative at every zero in
\((0,h_R)\), it changes sign at most once in \((0,h_R)\); hence each weighted energy difference either increases
strictly or increases and then decreases, remaining strictly positive throughout \((0,h_R)\) (this also
accommodates equality of the scaled forces at the common turn \(h_R\)).
Since the duration \(\int(1/p+1/n)\,\dd\omega\) is invariant under the rescaling
\((\omega,p,n)\mapsto(\omega/\mu,p/\mu,n/\mu)\), it follows that \(t_R<t_L\).

In \eqref{one:oppform}, Lemma~\ref{geom:mechlemma} gives \(\oint h_b\,\dd t = t_R - t_L < 0\),
so the periodic orbit is hyperbolic attracting. Interchanging \(L\) and \(R\) for \(uE>0\) reverses the sign of
the log multiplier and yields hyperbolic repulsion.
\end{proof}

We will repeatedly use the following consequence of Lemma~\ref{geom:disk}: the angular Poincar\'e return about
the mark is defined throughout the outer periodic disk. If two distinct periodic orbits around the mark had the
same strict stability, the displacement near the inner and outer boundaries of the intervening annulus would have
opposite signs, forcing an intervening periodic orbit lacking that strict stability. Consequently,
a uniform strict sign of the log multiplier for every periodic orbit in the nest implies uniqueness.

\begin{lemma}[Slope comparison at opposite zeros]\label{one:oppslopes}
Assume \eqref{one:angle} and \eqref{one:oppform} with \(E<0\) and \(q\notin\{-1,-1/2,0,1\}\).
Suppose either that \(q<0\), or that \(0<q<1\) and \(Q_c\) has roots \(0\le\sigma<A<\rho\).
At any positions \(0<x<A<y\) satisfying \(\omega(x)\ge\omega(y)\), \(W>0\) on \([x,A)\), and \(W(y)>0\),
one has \(H_\omega(y)>H_\omega(x)\).
\end{lemma}

\begin{proof}
\proofstep{1}{Bounds on the force slopes}
Set \(p_v=v/(1+v)\), \(t=p_x\), \(z=p_y\), and \(d_v=H_\omega(v)\). Direct differentiation of \eqref{one:oppform}
gives
\begin{equation}\label{one:slope}
 d_v = \frac{v p_v^2}{v-A}
 \left(1 - \frac{E}{(v-A)^2}
       + \frac{k-p_v}{v}\left(v - D_c + \frac{E}{v-A}\right)\right).
\end{equation}
Since \(W(v)>0\) and \(u>0\) (as \(q<1\) gives \(k>0\) and \(ku>1/(4P^2)>0\)), we have
\[
 v - D_c + \frac{E}{v-A} > -fK\Phi_A(v),
 \qquad
 f = \frac{1}{4kuP^2} \in (0,1),\quad K = 4kq(1+q),\quad \Phi_A = -\frac{F}{J},
\]
because \(\gamma/u=fK\). Whenever \(p_v<k\), substituting this lower bound into \eqref{one:slope} and dropping
the positive term \(-E/(v-A)^2\) yields \(d_x < E_f(x)\) (for \(t<k\)) and \(d_y > E_f(y)\) (for \(z<k\)), where
\begin{equation}\label{one:bounds}
\begin{aligned}
 E_f(v) &= (1-f)\frac{v p_v^2}{v-A} + f E_1(v),\\
 E_1(v) &= 4k(k-p_v)(1-k+p_v) + \frac{v}{v-A}(3p_v-2k)^2 .
\end{aligned}
\end{equation}
The identity \(E_1(v) = \frac{p_v^2}{v-A}\big(v - (k-p_v)K\Phi_A(v)\big)\) is verified directly in
\cert{cert_07_one_direction.py} (\cert{verify_chart_identities}). At \(f=0\),
the left bound is strictly negative and the right bound strictly positive. Whenever \(t,z<k\),
it therefore suffices to prove \(E_1(y)\ge E_1(x)\), and linear interpolation in \(f\in(0,1)\) then yields strict
inequality \(d_y>d_x\). When \(t\ge k\) or \(z\ge k\), we bound the corresponding slope directly.

\proofstep{2}{Positive indices \(0<k<1\)}
Assume first that \(0<k<1\) (equivalently \(0<q<1\)), so \(0\le\sigma<A<\rho\) and \(D_c=\sigma+\rho-A>0\).

If \(z\ge k\), then at \(y>A\) we have \(H(y)=J(y)(y-\sigma)(y-\rho)/(y-A)\),
while \(k-z\le 0\) and \(y-D_c+E/(y-A)=H(y)/J(y)<y\) (because \(D_c>0\) and \(E<0\)).
Substituting \(y-D_c+E/(y-A)<y\) into \eqref{one:slope} and dropping \(-E/(y-A)^2>0\) gives
\begin{equation}\label{one:highz}
 d_y > \frac{y}{y-A} z^2 (1+k-z) \ge k\frac{y}{y-A} z > k^2 .
\end{equation}
On the other hand, if \(t\ge k\), then \(d_x<0\): indeed, for \(x\le\sigma\) we have
\(x-D_c+E/(x-A)=(x-\sigma)(x-\rho)/(x-A)\le 0\), so the last product in \eqref{one:slope} is nonnegative and
\(d_x<0\); for \(\sigma<x<A\), we have \(H(x)=J(x)(x-\sigma)\cdot(\rho-x)/(A-x)\),
a product of two strictly positive functions that both increase strictly in \(x\) (since
\(J(x)(x-\sigma)=x^k(x-\sigma)/(1+x)\) has logarithmic derivative \(k/x+1/(x-\sigma)-1/(1+x)>0\) for
\(x>\sigma\), and \((\rho-x)/(A-x)=1+(\rho-A)/(A-x)\) increases strictly with \(x\)),
whence \(H_x(x)>0\) and \(d_x=H_x(x)/\omega_x(x)<0\). This settles all cases with \(t\ge k\).

For \(z<k\), putting \(Z=z/k\in(0,1)\) in \eqref{one:bounds} and using \(y/(y-A)>1\) gives
\[
 \frac{E_1(y)}{k^2} \ge 4(1-Z)(1-k+kZ) + (3Z-2)^2
 = (9-4k)Z^2 - 8(2-k)Z + 4(2-k)
 \ge \frac{4(2-k)}{9-4k} > \frac{4}{5} .
\]
We now consider \(t<k\) in three subcases.

\emph{Subcase~2a: \(0<t\le 4k/9\).} Set \(L=x/(k-t)>0\) and \(v=x+(A-x)L/(A-x+L)\in(x,A)\).
By hypothesis \(W(v)>0\), so \(D_c<v+E/(v-A)+fK\Phi_A(v)\). Because \(1/(A-v)=1/(A-x)+L/(A-x)^2\),
substituting this upper bound for \(D_c\) into \eqref{one:slope} at \(x\) cancels the terms in \(E\) identically,
yielding
\[
 d_x < G_f := \frac{xt^2}{A-x}\left(\frac{v-x+fK\Phi_A(v)}{L}-1\right).
\]
Here \(G_0<0\) because \(v-x<L\). We claim \(G_1<4k^2/5\), which by interpolation in \(f\in(0,1)\) gives \(d_x <
G_f < 4fk^2/5 < d_y\) (for \(z<k\), use \(E_0(y)>0\) and \(E_1(y)>4k^2/5\), and for \(z\ge k\),
use \eqref{one:highz}). Put \(T=t/k\in(0,4/9]\) and \(e=(A-x)/x>0\). Multiplying \(4-5G_1/k^2\) by the strictly
positive factor \(e\big(1+ek(1-T)\big)\big(1+e+ek(1-T)\big)^2\) produces an integer polynomial \(\mathcal
P(k,T,e)\) of degrees \((4,4,4)\). Substituting \(k=u/(1+u)\), \(T=4/\big(9(1+v)\big)\),
and either \(e=w/(1+w)\) (for \(0<e<1\), so \(w>0\)) or \(e=1+w\) (for \(e\ge 1\)) with \(u>0\), \(v\ge 0\),
\(w\ge 0\) clears positive denominators to polynomials with strictly positive integer coefficients---\(125\)
terms (minimum coefficient \(14580\)) and \(120\) terms (minimum coefficient \(7280\)),
respectively---each having a strictly positive constant term covering the closed faces \(v=0\) (\(T=4/9\)) and
\(w=0\) (\(e=1\)).
\certref{cert_07_one_direction.py}{verify_small_positive_slope}{The formula for $G_1$ with $0<k<1$,
$0<T\le4/9$ and $e>0$.}{The scaled polynomial has the stated degrees, counts and coefficient minima.
After substitution, positive constant terms give strict positivity even on the admitted faces.}

\emph{Subcase~2b: \(4k/9<t<z<k\).} It suffices to verify \(E_1(y)\ge E_1(x)\).
Applying Cauchy's inequality to the two squared terms in \(E_1(y)-E_1(x)\) yields
\[
 \frac{y}{y-A}(3z-2k)^2 + \frac{x}{A-x}(3t-2k)^2
 \ge \frac{\big(\sqrt{y}\,|3z-2k|+\sqrt{x}\,|3t-2k|\big)^2}{y-x} .
\]
With \(T=t/k\) and \(Z=z/k\), substituting \(x=kT/(1-kT)\) and \(y=kZ/(1-kZ)\) reduces the sufficient inequality
\(E_1(y)\ge E_1(x)\) to
\[
 \big(\sqrt{Z(1-kT)}\,|3Z-2|+\sqrt{T(1-kZ)}\,|3T-2|\big)^2
 \ge 4(Z-T)^2(1-2k+kZ+kT) .
\]
The left-hand side is concave in \(k\) (since \(\sqrt{(1-kT)(1-kZ)}\) is concave in \(k\) as the geometric mean
of positive affine functions), whereas the right-hand side is affine in \(k\); it therefore suffices to check the
endpoints \(k=0\) and \(k=1\). At \(k=0\), \(\sqrt{T}>2/3\) and the triangle inequality give
\[
 \sqrt{Z}\,|3Z-2|+\sqrt{T}\,|3T-2|
 \ge \sqrt{T}\big(|3Z-2|+|3T-2|\big)
 \ge \tfrac{2}{3}\cdot 3(Z-T) = 2(Z-T) .
\]
At \(k=1\), the inequality actually holds for \emph{all} \(0<T<Z<1\): if \(T+Z\le 1\),
the right-hand side is nonpositive; otherwise set \(r=\sqrt{T/(1-T)}\) and \(s=\sqrt{Z/(1-Z)}\),
so \(0<r<s\) and \(rs>1\). Bounding the sum below by the absolute difference of the signed terms,
clearing positive denominators, and cancelling \((s-r)^2>0\) reduces the claim to
\[
 \big((s+r)^2 + r^2s^2 + rs - 2\big)^2 \ge 4(s+r)^2(r^2s^2-1) .
\]
Writing \(\alpha=(s+r)^2>0\) and \(\beta=r^2s^2-1>0\), the left-hand side exceeds \((\alpha+\beta)^2\) because
\(rs>1\), so the inequality follows immediately from AM--GM.

\emph{Subcase~2c: \(4k/9<t<k\le z\).} If \(A\ge 1\), then \(y/(y-A)=1+A/(y-A)>1+1/y=1/z\),
so \eqref{one:highz} gives \(d_y>k\frac{y}{y-A}z>k\ge 4k(k-t)(1-k+t)\ge E_1(x)\). If \(A<1\),
set \(\alpha=A/(1+A)\in(0,1/2)\). Writing \(z=y/(1+y)\in(\alpha,1)\),
we have \(z\cdot\frac{y}{y-A}=z^2(1-\alpha)/(z-\alpha)\), which attains its minimum \(4\alpha(1-\alpha)\) at
\(z=2\alpha\); hence \eqref{one:highz} yields \(d_y>4k\alpha(1-\alpha)\).
Since \(E_1(x)\le 4k(k-t)(1-k+t)\) and \(t<\alpha\), if \(k-t\le\alpha\) then \(k-t\le\alpha<1/2\) implies
\((k-t)(1-k+t)\le\alpha(1-\alpha)\) and thus \(E_1(x)<d_y\). Otherwise \(k-t>\alpha>t\), so \(t<k/2\),
and exact algebra gives
\[
 (\alpha-t)\big(E_1(x)-4k\alpha(1-\alpha)\big)
 = 4k(k-t-\alpha)(1-k+t-\alpha)(\alpha-t) - (3t-2k)^2 t(1-\alpha) .
\]
Here \((k-t-\alpha)(\alpha-t)\le(k-2t)^2/4\) and \(1-k+t-\alpha<1-\alpha\),
so the first term is at most \(k(k-2t)^2(1-\alpha)\le k^3(1-\alpha)/81\) (as \(4k/9<t<k/2\)),
whereas \(t>4k/9\) and \(2k-3t>k/2\) make the subtracted term at least
\((k/2)^2(4k/9)(1-\alpha)=k^3(1-\alpha)/9\). Hence \(E_1(x)<4k\alpha(1-\alpha)<d_y\).
In this subcase \(E_0(x)<0<d_y\) and \(E_1(x)<d_y\). Interpolating gives \(d_x<E_f(x)<d_y\).
This completes the positive-index proof.

\proofstep{3}{Negative indices \(k>1\)}
Now assume \(q<0\) (\(q\ne -1,-1/2\)), so \(k=1-q>1\). Then \(p_v<1<k\) for all \(v>0\),
and at \(f=1\) the inequality \(E_1(y)\ge E_1(x)\) reads
\begin{equation}\label{one:negindex}
 \frac{y}{y-A}(3z-2k)^2 + \frac{x}{A-x}(3t-2k)^2 \ge 4k(z-t)(1-2k+z+t) .
\end{equation}
For the right-hand side to be positive we must have \(z+t>2k-1\), which forces \(p:=k-1=-q\in(0,1/2)\) (since
\(z,t<1\)) and \(t>2p\), hence \(x>p/(1-p)\). We claim that \(r:=(A-x)/(y-A)\ge p\). Indeed,
\(\omega(x)\ge\omega(y)\) means \(\int_x^y (v-A)(1+v)v^{p-2}\,\dd v \le 0\),
so \(A\) is at least the mean of \(v\) on \([x,y]\) with respect to the density \((1+v)v^{p-2}\).
Setting \(T=y/x>1\), \(M=\int_1^T v^{p-1}\,\dd v\), and \(N=\int_1^T v^{p-2}\,\dd v\),
the difference between this mean and \((py+x)/(1+p)\) has the sign of
\[
 \int_x^y \big((1+p)v - py - x\big)(1+v)v^{p-2}\,\dd v
 = x^p\Big(x(T-1-M) + (1+p)M - (pT+1)N\Big).
\]
For \(p\in(0,1/2)\) and \(T>1\), we have \(T-1-M = \int_1^T (1-v^{p-1})\,\dd v > 0\),
so the parenthetical expression increases strictly with \(x\) at fixed \(T\).
Using the identities \(pM=T^p-1\) and \((1-p)N=1-T^{p-1}\), at \(x=p/(1-p)\) we compute
\[
 \frac{p}{1-p}(T-1)-pT N = \frac{p}{1-p}(T^p-1) = \frac{p^2}{1-p}M,
\]
and therefore the parenthetical expression at \(x=p/(1-p)\) simplifies to
\[
 \left(\frac{p^2-p}{1-p}+1+p\right)M - N = M - N = \int_1^T v^{p-2}(v-1)\,\dd v > 0 .
\]
Thus \(A>(py+x)/(1+p)\), which rearranges to \(r=(A-x)/(y-A)>p\).

Set \(c=1-2p\in(0,1)\), \(t=1-ca\), and \(z=1-cb\), so \(0<b<a\) and \(a+b<1\) (the latter from \(z+t>2k-1\)).
Multiplying \eqref{one:negindex} by \((y-x)(1-z)(1-t)/c^3>0\) yields
\[
 (1+r)a(1-cb)(1-3b)^2 + \left(1+\frac{1}{r}\right)b(1-ca)(1-3a)^2
 \ge 4(1+p)(a-b)^2(1-a-b) .
\]
At fixed \((a,b,r)\) this inequality is affine in \(p\in(0,\min(r,1/2)]\).
At \(p=0\) it reduces to the Cauchy comparison proved at \(k=1\) in Subcase~2b above (with \(T=1-a\) and
\(Z=1-b\)). At the upper endpoint \(p=\min(r,1/2)\), we test both branches \(r\le 1/2\) (where
\(p=r=\frac{1}{2(1+h)}\) with \(h\ge 0\)) and \(r\ge 1/2\) (where \(p=\tfrac{1}{2}\) and \(r=\tfrac{1}{2}+h\)
with \(h\ge 0\)). Partition the triangle \(\{0\le b\le a,\ a+b\le 1\}\) into five subtriangles by joining
\((2,2)\) in the \((6a,6b)\)-plane to consecutive vertices of the boundary chain
\[
 (0,0),\ (2,0),\ (3,0),\ (6,0),\ (4,2),\ (3,3).
\]
On each subtriangle, write \(X(a,b)=w_0(2,2)+w_1 p_i+w_2 p_{i+1}\) in homogeneous barycentric coordinates
\((w_0,w_1,w_2)\ge 0\) with \(X=6(w_0+w_1+w_2)>0\), which includes every edge and face automatically.
After clearing strictly positive denominators, every nonzero integer coefficient in \((h,w_0,w_1,w_2)\) is
strictly positive on all five triangles for both branches.
\certref{cert_07_one_direction.py}{verify_negative_index_slopes}{The three moments on $[x,Tx]$,
the two branches of $p=\min(r,1/2)$ and the five triangles above.}{The scaled moment identity holds,
and the cleared endpoint polynomials have nonnegative coefficients, proving the weak inequalities on the closures.}

This proves \eqref{one:negindex}. Interpolating with the strict bounds at \(f=0\) concludes the proof that
\(d_y>d_x\).
\end{proof}

\begin{lemma}[Uniqueness with opposite damping zeros]\label{one:opp}
Under \eqref{one:angle} with opposite damping zeros and \(q\notin\{-1,-1/2,0,1\}\), suppose that \(q<0\),
or \(q>1\), or \(0<q<1\) and \(Q_c(0)\ge 0\). Then there is at most one periodic orbit in the tested nest,
and any such orbit is hyperbolic.
\end{lemma}

\begin{proof}
The proof allows zero trace at the mark (\(E=0\)). Step~1 treats \(q>1\). For \(q<1\),
Steps~2--3 establish an equal-height mean inequality that eliminates all configurations except two subcases with
\(E<0\), which Step~4 resolves using Lemmas~\ref{one:scale} and~\ref{one:oppslopes}.

\proofstep{1}{Force order for \(q>1\)}
When \(q>1\), we have \(k=1-q<0\), \(u<0\), and \(\gamma>0\). On \(y>A\),
the function \(F\) decreases strictly to \(0\). Write
\[
 H_* = -H = J(y)\!\left(D_c - y - \frac{E}{y-A}\right),
 \qquad W = |u|H_* - \gamma F .
\]
If \(E\ge 0\), compare paired equal-height positions \(l<A<h\). We have \(W(l)>0\).
Since \(F(y)\) decreases strictly to \(0\) on \(y>A\), we have \(F(h)>0\),
so whenever \(W(h)>0\) we must have \(H_*(h)>0\), i.e., the bracket \(D_c-h-E/(h-A)\) is positive.
Because \(D_c-y-E/(y-A)\) is strictly larger at \(l\) than at \(h\) (for \(E\ge 0\),
\(-y\) is larger and \(-E/(y-A)\) is no smaller at \(l<A\) than at \(h>A\)) and \(J(y)=y^k/(1+y)\) decreases
strictly with \(y\), we obtain \(H_*(l)>H_*(h)\) and hence \(W(l)>W(h)\) (which holds trivially if \(W(h)\le
0\)). Lemma~\ref{one:scale} therefore excludes any periodic orbit.

If \(E<0\), then at any zero of \(W_L(\omega)-W_R(\mu\omega)/\mu\) with \(\mu\ge 1\),
both \(W_L\) and \(W_R\) are positive, and \(F(l)\ge F(h)>0\), so the brackets in \(H_*(l)\) and \(H_*(h)\) are
both positive. Since both \(J(y)\) and \(D_c-y-E/(y-A)\) decrease strictly in \(y\) on \((0,A)\) and on
\((A,\infty)\), we have \((H_*)_y<0\) at both sampled positions. Thus \((H_*)_\omega>0\) on the left (where
\(\omega_y<0\)) and \((H_*)_\omega<0\) on the right (where \(\omega_y>0\)).
The common affine slope \(\gamma\) cancels upon differentiation, so
\(\frac{\dd}{\dd\omega}\big(W_L(\omega)-W_R(\mu\omega)/\mu\big) =
|u|\big((H_*)_\omega(l)-(H_*)_\omega(h)\big)>0\). By Lemma~\ref{one:scale} (with \(uE>0\)),
every periodic orbit is hyperbolic repelling, giving uniqueness.

\proofstep{2}{An intermediate position for \(q<1\)}
Now assume \(q<1\), so \(k>0\) and \(u>0\). At paired equal-height positions \(l<A<h\) satisfying \(J(h)>J(l)\),
define
\[
 b_* = \frac{hJ(h)-lJ(l)}{J(h)-J(l)},
 \qquad
 X = A + \frac{J(h)-J(l)}{J(h)/(h-A)+J(l)/(A-l)} .
\]
Then
\[
 b_* - h = \frac{(h-l)J(l)}{J(h)-J(l)} > 0,
 \qquad
 0 < X - A < \frac{J(h)}{J(h)/(h-A)} = h - A,
\]
so \(A<X<h<b_*\), and direct algebra yields
\begin{equation}\label{one:mean}
 X = \frac{Ab_*-lh}{b_*+A-l-h},
 \qquad
 \frac{H(h)-H(l)}{J(h)-J(l)} = b_* - D_c + \frac{E}{X-A} .
\end{equation}
The choice of \(X\) makes the divided difference of the pole term equal to \(1/(X-A)\),
while placing \(X\) strictly between \(A\) and \(h\) where the restoring sign is known. If \(W(X)\ge 0\),
then \(X-D_c+E/(X-A)\ge \gamma F(X)/(uJ(X))\), so the right-hand side of \eqref{one:mean} is at least
\(b_*-X+\gamma F(X)/(uJ(X))\). For \(q<-1\), we have \(\gamma>0\) and \(F\) increases from \(0\) on the left,
so \(F(X)>F(h)=F(l)>0\) and immediately \(H(h)>H(l)\).

For \(-1<q<1\) (\(q\ne 0,-1/2\)), we claim that
\begin{equation}\label{one:shell}
 b_* - X > K\Phi_A(X),
 \qquad K = 4kq(1+q),\quad \Phi_A = -\frac{F}{J} .
\end{equation}
Since \(\gamma/u=fK\) with \(f=1/(4kuP^2)\in(0,1)\), linear interpolation with \(b_*>X\) then gives \(H(h)>H(l)\)
whenever \(W(X)\ge 0\).

The gap in~\eqref{one:shell} can tend to zero. As $l,h\to A$ with $k-qA>0$,
$X\to A$ and $b_*\to A+J(A)/J'(A)$, where here $J'$ denotes the position derivative.
Thus $b_*-X-K\Phi_A(X)$ tends to
\[
 \frac{(1+A)(P A-2k)^2}{A(k-qA)}.
\]
For $P>0$ this vanishes at $A=2k/P$. This boundary equality matters when checking
strict positivity for separated positions.

\proofstep{3}{Proof of the mean inequality \eqref{one:shell}}
Set \(m=k/q\), \(Y=\sqrt{lh}\), \(\theta=(q/2)\log(h/l)\), and
\[
 r = \frac{\sinh(m\theta)}{\sinh\theta},
 \qquad
 s = \frac{\sinh((m+2)\theta)}{\sinh\theta},
 \qquad
 z = \frac{Y}{r},
 \qquad
 M = \frac{ms}{(m+2)r},
 \qquad
 L = \frac{rY}{m} .
\]
Note that \(m>0\) for \(0<q<1\) and \(m<-2\) for \(-1<q<0\) (with \(m\ne -3\) since \(q\ne -1/2\)).
The equal-height condition \(F(l)=F(h)\) reads \(1+rY/m = A\big(1+s/((m+2)Y)\big)\).
Using \(s-r=2\cosh((m+1)\theta)\), we express \(A\), \(S=l+h\), \(T=lh\), and \(b_*\) rationally in \((m,z,L,M)\):
\[
 A = \frac{mz(1+L)}{M+mz},
 \qquad
 S = ((m+2)M-m)L,
 \qquad
 T = mzL,
 \qquad
 b_* = \frac{z+S+T}{1-z} .
\]
Indeed,
\[
 \frac{(1+l)(1+h)\big(J(h)-J(l)\big)}{h^k-l^k} = 1 - z,
 \qquad
 \frac{L}{mz} = \left(\frac{r}{m}\right)^2 .
\]
Hence \(J(h)>J(l)\) implies \(z<1\). Because \(\sinh v/v\) increases strictly with \(|v|>0\),
we obtain \(0<z<1\), \(M>1\), \(L>0\) when \(m>0\), and \(z<0\), \(0<M<1\), \(L>mz>0\) when \(m<-2\).

Dividing both sides of \eqref{one:shell} by \(1+X>0\) gives the two quantities
\[
 D_1 = \frac{b_*-X}{1+X},
 \qquad
 P_1 = \frac{4}{(m+1)^2}\left(m+2+\frac{m(m+2)(A-1)}{X}+\frac{Am}{X^2}\right).
\]
Define
\[
\begin{aligned}
 B_1 &= mL + M + mz + m, \qquad K_1 = 1 + S + T, \\
 R_1 &= (M+mz)(m+1)\big((1+L)(z+S+T)-L(1-z)(M+mz)\big), \\
 N_1 &= R_1^2(1-P_1/D_1), \qquad N_0 = \big(R_1-2(1-z)B_1K_1\big)^2 .
\end{aligned}
\]
By the ordering \(A<h<b_*\) and \(T=lh\), we have \(Ab_*-T = A(b_*-h)+h(A-l)>0\).
Substituting the rational formulas for \(A,b_*,T\) into \(R_1\) gives the physical sign identity
\begin{equation}\label{one:shellsign}
 D_1 = \frac{b_*-X}{1+X} > 0,
 \qquad
 R_1 = \frac{(M+mz)^2(m+1)(1-z)}{mz}(Ab_*-T) \ne 0 ,
\end{equation}
since \(mz>0\), \(M>0\), \(z<1\), and \(m+1=1/q\ne 0\) in both ranges. Hence \(N_1>0\) implies \(D_1>P_1\),
which is \eqref{one:shell}.

For \(m>0\), writing \(v=M-1>0\) yields the exact polynomial identity
\[
 \frac{N_1-N_0}{4B_1(1-z)(m+1)v} = Q_0 + Q_1 v + Q_2 v^2,
\]
where
\[
\begin{aligned}
 Q_0 &= [1+(mz+2)L]\big[m+1+(m+3)z(1+mz)L+(2+m(m+3)z)L^2\big],\\
 Q_1 &= 1 + [2m+4+(m^2+3m+3)z]L\\
     &\quad + [3m+4+(m^3+4m^2+7m+10)z+m(3m+7)z^2]L^2\\
     &\quad + (m+2)[4+m(m+4)z]L^3,\\
 Q_2 &= L(m+2)\big[1+(m+1+2z)L+(m+2)L^2\big].
\end{aligned}
\]
Every factor is strictly positive on \(m,L,v>0\) and \(0<z<1\), so \(N_1>N_0\ge 0\).

For \(m<-2\), substitute \(m=-N\), \(z=-Z\), \(L=NZ(1+v)\), \(M=1/(1+w)\) into \(N_1\) and clear the positive
denominator \((1+w)^4\), where \(N>2\) and \(Z,v,w>0\):
\begin{itemize}
 \item For \(2<N<3\) (\(-1<q<-1/2\)), put \(N=(3+2n)/(1+n)\) (\(n>0\)) and clear \((1+n)^{10}\): all \(1850\)
 nonzero integer coefficients are strictly positive.
 \item For \(N>3\) (\(-1/2<q<0\)), put \(N=3+n\), \(Z=y/n\) (\(n,y>0\)) and clear \(n^8\). At \(w=0\) (\(M=1\)),
 the slice is the corresponding pullback of \(N_0\ge 0\). We collect the remaining terms in powers of \(n,v,w\).
 Among the nonzero coefficient polynomials in \(y\), exactly \(40,26,25,36\) have mixed signs at \(w\)-degrees
 \(1,2,3,4\), respectively. For each of these \(127\) univariate polynomials,
 multiplying by \((1+y)^{24}\) yields strictly positive coefficients across the entire exponent interval from its
 lowest to its highest power of \(y\), while all other coefficient polynomials have only positive terms.
\end{itemize}
The value \(N=3\) corresponds to the excluded index \(q=-1/2\).
\certref{cert_07_one_direction.py}{verify_shell_means}{The shell polynomial $N_1$,
the square $N_0$ and the direct substitutions above.}{The factorization of $N_1-N_0$ and the coefficient tests
for both negative-index ranges verify the stated polynomial signs.}
This proves \eqref{one:shell}.

\proofstep{4}{Application to the corrected roots}
When \(q<0\), the function \(J(y)=y^k/(1+y)\) is strictly increasing on \(y>0\) (since \(k>1\)). If \(E\ge 0\),
then \(W(X)>0\) by Lemma~\ref{geom:mechlemma}, so Step~2 gives \(H(h)>H(l)\) and hence \(W(h)>W(l)\) at every
equal-height pair, excluding an orbit by Lemma~\ref{one:scale}.

When \(0<q<1\) and \(Q_c(0)\ge 0\), either \(Q_c\ge 0\) on \((0,\infty)\) or \(Q_c\) has two real roots
\(0\le\sigma<\rho\). In the first case \(H(l)\le 0\le H(h)\) with at least one strict inequality,
excluding an orbit. In the second case:
\begin{itemize}
 \item If \(\rho\le A\), then \(H(h)\ge J(h)(h-\sigma)>0\); on the left, \(H(l)>0\) requires \(\sigma<l<\rho\),
 where \(H(l)\le J(l)(l-\sigma) < J(h)(h-\sigma) \le H(h)\) because \(J(y)(y-\sigma)\) increases strictly for
 \(y>\sigma\). Thus \(W(h)>W(l)\) always, excluding an orbit.
 \item If \(\sigma\ge A\), then \(E=Q_c(A)\ge 0\) and \(D_c=\sigma+\rho-A>0\). Whenever \(J(h)>J(l)\),
 Step~2 with \(W(X)>0\) gives \(H(h)>H(l)\); whenever \(J(h)\le J(l)\),
 writing \(H(y)=yJ(y)-DJ(y)+EJ(y)/(y-A)\) and using strict increase of \(yJ(y)\) again gives \(H(h)>H(l)\) (as
 \(E\ge 0\) makes \(E/(h-A)\ge 0\ge E/(l-A)\)). Thus no orbit exists.
\end{itemize}
Only two cases remain: \(q<0\) with \(E<0\), and \(0<q<1\) with \(0\le\sigma<A<\rho\) (so \(D_c>0\) and \(E<0\)).
In both cases \(uE<0\). At any zero of \(W_R(\omega)-W_L(\mu\omega)/\mu\) with \(\mu\ge 1\),
the positions \(0<x<A<y\) satisfy \(\omega(x)\ge\omega(y)\), \(W>0\) on \([x,A)\) by Lemma~\ref{geom:mechlemma},
and \(W(y)>0\) by equality. Since the affine slopes \(\gamma\) cancel, Lemma~\ref{one:oppslopes} gives
\[
 \frac{\dd}{\dd\omega}\!\left(W_R(\omega)-\frac{1}{\mu}W_L(\mu\omega)\right)
 = u\big(H_\omega(y)-H_\omega(x)\big) > 0 .
\]
By Lemma~\ref{one:scale}, every periodic orbit is hyperbolic attracting, and Lemma~\ref{geom:disk} yields uniqueness.
\end{proof}

\subsection{Restoring shift and repelling marks}

Throughout this subsection we assume the normalized opposite-root form \eqref{one:oppform} with \(0<q<1\),
\(u>0\), and opposite roots of the corrected quadratic:
\[
 Q_c(y) = (y-\rho)(y+S), \qquad \rho>0,\quad S>0 .
\]
Put \(m=k/q=(1-q)/q>0\). On the projection of a periodic disk, since \(-R(A)=u(A-\rho)(A+S)\),
the trace \(h_b(w)\) at the marked equilibrium \(y=w\) has the sign of \(\rho-A\).
The first five results (Lemmas~\ref{one:smallS}--\ref{one:shift}) do not even use the angular inequality
\eqref{one:angle}; they establish uniqueness criteria that confine any multi-cycle repelling-mark field to a
narrow parameter strip (Lemma~\ref{one:domain}), on which the three-match theorem
(Theorem~\ref{cub:continuation}) applies.

\begin{lemma}[A monotone smooth factor]\label{one:smallS}
Assume \eqref{one:oppform} with \(0<q<1\), \(u>0\), and \(Q_c(y)=(y-\rho)(y+S)\) (\(\rho,S>0\)).
If \(S\le(1+2m)^2\), or more generally if \(P_*(y)=y^k(y+S)/(y+1)\) is strictly increasing on \((0,\infty)\),
then no periodic orbit exists when \(\rho\le A\), and at most one periodic orbit exists when \(\rho>A\); any such
orbit is hyperbolic attracting.
\end{lemma}

\begin{proof}
To see that \(S\le(1+2m)^2\) implies strict monotonicity of \(P_*\), differentiate logarithmically:
\[
 y\big(\log P_*(y)\big)' = k + \frac{y}{y+S} - \frac{y}{y+1} .
\]
For \(S\le 1\) this is trivially positive; for \(S>1\) the subtracted difference \(\frac{y}{y+1}-\frac{y}{y+S}\)
attains its unique maximum \((\sqrt{S}-1)/(\sqrt{S}+1)\) at \(y=\sqrt{S}\),
and \((\sqrt{S}-1)/(\sqrt{S}+1)\le k=(m)/(m+1)\) is equivalent to \(\sqrt{S}\le 1+2m\),
with equality only at the isolated point \(y=\sqrt{S}\). Hence \(P_*\) is strictly increasing on \((0,\infty)\).

For \(\rho\le A\), writing \(H(y)=P_*(y)(y-\rho)/(y-A)\), multiplication by \((y-\rho)/(y-A)\) raises or retains
\(P_*\) on \(y>A\) and lowers or retains \(P_*\) on \(y<A\). Thus \(H(h)>H(l)\) and \(W(h)>W(l)\) at every
equal-height pair \(l<A<h\), excluding any periodic orbit by Lemma~\ref{one:scale}.

For \(\rho>A\), the function \(H(y)=P_*(y)(y-\rho)/(y-A)\) is a product of positive strictly increasing factors
on \((0,A)\) and on \((\rho,\infty)\), and is nonpositive on \((A,\rho]\).
Hence the right-minus-left force gap \(W_R(\omega)-W_L(\omega)=u(H_R(\omega)-H_L(\omega))\) starts negative near
\(\omega=0\) (at \(h\in(A,\rho]\)) and increases strictly once \(h>\rho\). Moreover,
on the left wing \(H_L'(\omega)<0\), so \(W_L'(\omega)=\gamma+uH_L'(\omega)<\gamma<1/4\).
By Lemma~\ref{flight:duration}, every match has strictly longer left duration \(t_L>t_R\),
hence strictly negative log multiplier \(t_R-t_L<0\). Lemma~\ref{geom:disk} yields uniqueness.
\end{proof}

\begin{lemma}[The divided difference at paired heights]\label{one:paired}
For \(0<q<1\), \(m=(1-q)/q\), and paired equal-height positions \(l<A<h\) from \eqref{one:oppform}, define
\[
 D_* = \frac{J(l)-J(h)}{h^k-l^k},
 \qquad
 T_* = \frac{h^k/(h-A)+l^k/(A-l)}{h^k-l^k},
 \qquad
 A_0 = \frac{2(1+2m)}{3+m} .
\]
Then \(D_*(0)=(A-m)/\big(m(1+A)^2\big)\) by continuity and \(D_*(+\infty)=0\). In increasing height \(\omega\),
\begin{equation}\label{one:Dtest}
 D_* > 0 \quad\text{and}\quad \big(A\ge A_0 \text{ or } D_*\le D_*(0)\big)
 \quad\Longrightarrow\quad D_*' < 0 .
\end{equation}
For \(A<A_0\), \(D_*\) increases initially. At all positive heights, \(D_*>0\) if \(m\le 2\) and \(A\ge m\),
whereas \(D_*<0\) if \(m\ge 2\) and \(A\le m\), with the common exception \(m=A=2\), where \(D_*\equiv 0\).
For \(m>2\) and \(A\ge m\), once \(D_*\le 0\) it remains nonpositive, and \(-D_*/T_*\) increases strictly there.
\end{lemma}

\begin{proof}
\proofstep{1}{Limits and global sign of \(D_*\)}
The limit \(D_*(0)=(A-m)/\big(m(1+A)^2\big)\) follows from L'H\^opital's rule at \(l=h=A\),
and \(D_*(+\infty)=0\) follows from \(l\to 0\), \(h\to\infty\). For the sign claims, set \(\theta=J(l)/J(h)\).
At \(A=m\), differentiating \(\log\theta\) with respect to \(\log(-F(l))\) yields \(T(l)-T(h)\), where
\[
 T(x) = \frac{q\big[-x^2/k+(1-m)x/q-m/(1+q)\big]}{(1+x)^2},
 \qquad
 T(x)-T(0) = \frac{1-3q}{k(1+q)}\frac{x(x-m)}{(1+x)^2} .
\]
Since \(1-3q=(m-2)/(m+1)\), we see that \(T(l)-T(h)\) is positive for \(m<2\), negative for \(m>2\),
and identically zero for \(m=2\); hence \(\theta\) increases from \(1\) for \(m<2\),
decreases from \(1\) for \(m>2\), and equals \(1\) identically for \(m=2\). At fixed ratio \(h/l>1\),
the equal-height relation identifies \(A\) as the mean of \(y\) on \([l,h]\) with respect to the density
\((1+y)y^{-2-q}\). This mean increases strictly with \(l\) (at fixed \(h/l\),
scaling \((l,h)\mapsto(\lambda l,\lambda h)\) for \(\lambda>1\) multiplies this mean by more than \(\lambda\),
since the density pulled back to \([l,h]\) is reweighted, up to a constant,
by the strictly increasing factor \((1+\lambda y)/(1+y)\)). Hence increasing \(A\) at fixed \(h/l\) increases
\(l\) and therefore increases \(\theta=(l/h)^k(1+h)/(1+l)\). This proves all global sign claims.

\proofstep{2}{Positive values and \eqref{one:Dtest}}
Introduce \(z=y/(1+y)\in(0,1)\) and write \(v<i<u\) for the values of \(z\) at \(l,A,h\).
Then \(\omega_z=(1+A)(z-i)w(z)\) with \(w(z)=z^{k-3}(1-z)^{-1-k}\), so \(i\) is the mean of \(z\) on \([v,u]\) in
density \(w\). Differentiating numerator and denominator of \(D_*\) with respect to \(\omega\) gives their
derivative ratio as
\[
 D_*(0) - \frac{(i-v)(u-i)}{k}\,\frac{v+u+i-1-k-z_0}{i-z_0},
 \qquad z_0 = \frac{vu}{v+u},
\]
which is the weighted average of \((1-z)(z-k)/k\) at \(v,u\) with endpoint weights \(v^2/(i-v)\) and
\(u^2/(u-i)\). Because \(\omega\) has a nondegenerate quadratic minimum at \(z=i\),
this derivative ratio is analytic in \(\omega\) near \(\omega=0\). The factor \((i-v)(u-i)\) vanishes to first
order in \(\omega\), while the numerator \(v+u+i-1-k-z_0\) tends to \(5i/2-1-k\),
whose sign equals that of \(A-A_0\). Since \(D_*(\omega)\) averages this derivative ratio from \(\omega=0\) with
positive weight \(\dd(h^k-l^k)\), \(D_*\) increases initially whenever \(A<A_0\).

Now fix a height where \(d=D_*>0\) and define
\[
 U(z) = (1+d-z)\!\left(\frac{z}{1-z}\right)^{\!k} .
\]
Then \(U(u)-U(v)=(d-D_*)(h^k-l^k)\), which vanishes at the tested pair,
and we must show that its height derivative is strictly positive there.
Because \(d\) is an average of \((1-z)(z-k)/k\) with respect to \(y^k\),
\(d\) lies strictly below the maximum \((1-k)^2/(4k)\) of that quadratic. Hence
\[
 U_z(z) = w(z)\,z^2(z-b)(z-c),
 \qquad k < b < c < 1,\quad b+c = 1+k .
\]
If \(U_z\ge 0\) at both endpoints \(v,u\), then at least one inequality is strict and
\(\frac{\dd}{\dd\omega}\big(U(u)-U(v)\big) = U_z(u)/\omega_z(u) - U_z(v)/\omega_z(v) > 0\). Otherwise,
since \(U(u)=U(v)\), the pair \((v,u)\) straddles exactly one extremum \(a\in\{b,c\}\): either \(v<b<u<c\) or
\(b<v<c<u\).

For either extremum \(a\in\{b,c\}\), write \(|U_z(z)|=|z-a|w(z)H(z)\),
where \(H(z)=z^2(c-z)\) for \(a=b\) and \(H(z)=z^2(z-b)\) for \(a=c\).
We now vary the pair holding $d$ fixed and requiring equal values of $U$.
Its mean need only be $i$ at the pair being tested.
Move the endpoints \((v,u)\) outwards from \(a\) and put \(M=\int_v^u w(z)\,\dd z\),
\(N=\int_v^u (z-a)w(z)\,\dd z\). Differentiating \(M,N\) with respect to \(|U(v)-U(a)|\) yields
\[
 \frac{\dd N}{\dd M} = \frac{1-\mathcal{H}}{1/(u-a)+\mathcal{H}/(a-v)},
 \qquad \mathcal{H} = \frac{H(u)}{H(v)} .
\]
At the tested pair, \(N/M=i-a\). Substituting \(U_z/\omega_z\) at the two endpoints shows that the desired height
derivative of \(U(u)-U(v)\) is strictly positive precisely when \(\dd N/\dd M > N/M\) (for \(a=b\)) or \(\dd
N/\dd M < N/M\) (for \(a=c\)). When \(a=c\), \(H(z)=z^2(z-b)\) increases strictly on \((b,1)\),
so \(\mathcal{H}\) increases strictly from \(1\). In
\[
 -\frac{\dd N}{\dd M}=
 \frac{1-1/\mathcal H}{1/[\mathcal H(u-a)]+1/(a-v)}
\]
the positive numerator increases and the positive denominator decreases.
Thus \(\dd N/\dd M\) decreases strictly and is smaller than its mean \(N/M\).

When \(a=b\), set \(\sigma=2c/3\). In the increasing parameter \(-\log\big(U(v)/U(b)\big)\),
the derivative of \(\log\mathcal{H}\) equals the value at \(v\) minus the value at \(u\) of
\[
 3\,\frac{\sigma-z}{b-z}\,\frac{(1-z)(1+d-z)}{(c-z)^2} .
\]
The second fraction is positive and strictly increasing on \((0,c)\) since \(c<1\). If \(b\ge\sigma\),
then \((\sigma-z)/(b-z)\) is at most \(1\) on \((0,b)\) and at least \(1\) on \((b,c)\),
so \(\mathcal{H}\) decreases strictly from \(1\). If \(b<\sigma\), then \(\mathcal{H}\) increases while
\(u\le\sigma\); thereafter the positive left value at \(v\) decreases while the positive right value at \(u\)
increases with separation, so wherever \(\mathcal{H}<1\) it decreases strictly,
and this region follows any region with \(\mathcal{H}\ge 1\). Hence \(\dd N/\dd M\) increases strictly on its
positive part, which follows any nonpositive part; consequently \(\dd N/\dd M > N/M\) whenever \(N/M\ge 0\),
i.e., whenever \(i\ge b\).

It remains to verify \(i\ge b\) under the hypotheses of \eqref{one:Dtest}. If \(d\le D_*(0)=(1-i)(i-k)/k\),
then \(b\le i\le c\) immediately. If \(A\ge A_0\) yet \(i<b\), then \(b>i\ge 2(1+k)/5\),
which is equivalent to \(b>\sigma\) (since \(b+c=1+k\)). As just proved,
\(b\ge\sigma\) forces \(\mathcal{H}<1\) and \(\dd N/\dd M>0\) throughout,
so its average \(N/M=i-b\) cannot be negative, a contradiction. This proves \eqref{one:Dtest}.

\proofstep{3}{Nonpositive values for \(m>2\), \(A\ge m\)}
Assume \(m>2\) and \(A\ge m\). Put \(t=(q/2)\log(h/l)>0\) and \(\xi=\sqrt{lh}\sinh t/\sinh(mt)\). Then
\[
 D_* = \frac{\xi-1}{(1+l)(1+h)},
 \qquad
 T_* = \frac{\xi+A}{(h-A)(A-l)} .
\]
To prove the last statement it suffices to show \(\xi'<0\) wherever \(\xi\le 1\).
Set \(B=m(A-1)>0\) and \(C=mA/(m+2)>0\). The equal-height condition \(F(l)=F(h)\) gives \(lh = B\xi +
C\sinh((m+2)t)/\sinh(mt)\). Therefore, for any \(0<L<A/m\), the difference \(L-\xi\) has the sign of
\begin{equation}\label{one:oddsum}
\begin{split}
 &L^2\sinh(3mt) - C\sinh((m+4)t) + (2C-BL)\sinh((m+2)t) \\
 &\qquad + (2BL-C-3L^2)\sinh(mt) - BL\sinh((m-2)t) ,
\end{split}
\end{equation}
which equals \(4\big(L^2\sinh^3(mt)-[BL\sinh(mt)+C\sinh((m+2)t)]\sinh^2 t\big)\),
a quadratic in \(L\) with unique positive root \(\xi\) (this algebraic identity holds for all \(m>0\) and real
\(L\)). Since \(\xi(0)=A/m>L\) and \(3m>m+4\), the sum \eqref{one:oddsum} is negative near \(t=0\) and positive
for large \(t\).

Ordered by decreasing positive frequency \(3m > m+4 > m+2 > m > m-2\),
the five coefficients of \eqref{one:oddsum} have at most three sign changes because the second (\(-C\)) and fifth
(\(-BL\)) are both negative. Expanding each \(\sinh\) into exponentials gives at most seven sign changes in
decreasing order of exponential rate. By Descartes' rule for exponential sums,
the sum has at most seven real zeros counted with multiplicity. (For completeness: dividing by the exponential of
lowest rate and differentiating eliminates the constant term while preserving all remaining coefficient signs; if
the first two nonzero coefficients in increasing rate order have the same sign,
the derivative acquires an extra zero before the first zero of the sum by the behavior at \(-\infty\); induction
and Rolle's theorem yield the bound.) Because \eqref{one:oddsum} is odd and vanishes to at least third order at
\(t=0\), it has at most two positive zeros counted with multiplicity; opposite signs near \(0\) and \(+\infty\)
therefore force a unique simple positive zero. Thus \(\xi'(t)<0\) wherever \(\xi<A/m\),
which covers \(\xi\le 1\) (at \(A=m\), Step~1 already gives \(\xi<1\) for all \(t>0\)).
On the region \(\xi\le 1\), \(-D_*/T_* = \frac{1-\xi}{\xi+A}\cdot\frac{h-A}{1+h}\cdot\frac{A-l}{1+l}\) is a
product of three strictly increasing factors, the first nonnegative and the others positive, completing the proof.
\end{proof}

\subsubsection*{Work comparison and the size of the restoring shift}

For \(\rho>A\) and \(S>1\), define the positive residues and product parameter
\[
 B_1 = \frac{(S-1)(1+\rho)}{1+A},
 \qquad
 B_2 = \frac{(\rho-A)(A+S)}{1+A},
 \qquad
 \Pi = \frac{\rho S}{A} .
\]
Partial fractions give
\begin{equation}\label{one:diff}
 H(y) = y^k + B_1 J(y) - B_2\frac{y^k}{y-A},
 \qquad
 \frac{H(h)-H(l)}{h^k-l^k} = 1 - B_1 D_* - B_2 T_* .
\end{equation}
Dividing numerator and denominator of \(T_*\) by \(h^k\) shows that \(T_*\) decreases strictly from \(+\infty\)
to \(0\) as height increases. Moreover, \(B_1 + B_2/A = \Pi - 1\) and \(T_* > D_*/A\) (grouping the positive
terms at \(l\) and at \(h\) separately in \(AT_* - D_*\)).

\begin{lemma}[Comparison from accumulated work]\label{one:work}
In the setting of \eqref{one:oppform} with \(W_L>0\), a periodic match is hyperbolic attracting if there exists
\(c>0\) such that
\[
 \int_0^\omega (W_R-W_L)\,\dd s < 0 \quad (0<\omega<c),
 \qquad
 W_R(\omega) > W_L(\omega) \quad (\omega>c)
\]
on the common height range (allowing isolated equalities in \(W_R\ge W_L\) for \(\omega>c\)),
and for every \(\mu>1\) and \(\omega>c\) such that \(\xi=c+\mu(\omega-c)\) lies in the left excursion and
\(\omega\) in the right excursion, one has \(W_L(\xi)/\mu < W_R(\omega)\).
\end{lemma}

\begin{proof}
Set \(\Sigma=\tfrac{1}{2}(p^2+n^2)\) and \(\Delta=\tfrac{1}{2}(p^2-n^2)\). In the variables \((\Sigma,-\Delta)\),
the height derivative equals \((-2W+n-p,\, p+n)\). On the convex region \(\Sigma>\Delta>0\) (note \(\Delta>0\)
before any turn because \(\Delta'=-p-n<0\) and \(\Delta=0\) at the turn),
the Jacobian matrix of the speed terms \((n-p,\, p+n)\) with respect to \((\Sigma,-\Delta)\) has diagonal entries
\(\tfrac{1}{2}(1/n-1/p)>0\) and off-diagonal entries \(\tfrac{1}{2}(1/n+1/p)>0\).
Hence the right-minus-left difference \((\Sigma_R-\Sigma_L,\, \Delta_L-\Delta_R)\) satisfies a cooperative linear
integral equation with a strictly positive matrix kernel and inhomogeneous term
\(\big(2\int_0^\omega(W_L-W_R)\,\dd s,\, 0\big)\). By Picard iteration,
both components are strictly positive on \((0,c]\), with margins bounded away from \(0\) at any prospective
earlier turn because the integral contributions are strictly positive and increasing.
Since \(\Sigma=\Delta=0\) at a turn, neither wing can turn on \((0,c]\), so \(c<\min(h_L,h_R)\). Moreover,
on \((0,c]\) the right width \(p_R+n_R\) is strictly larger and the reciprocal-speed sum \(1/p_R+1/n_R\) strictly
smaller, by monotonicity of both in \((\Sigma,-\Delta)\).

If \(h_R\ge h_L\), backward comparison from \(h_L\) to \(c\) on the linear energy-difference equations of
Lemma~\ref{one:scale} (with source \(W_L-W_R\le 0\) and integrable integrating factor at the turn) shows that
both right speeds exceed the left speeds on \([c,h_L)\) (isolated zeros of \(W_R-W_L\) still leave strict
positivity on every positive-length subinterval). Combining \((0,c]\) and \([c,h_L)\) would give a strictly
larger area under \(p_R+n_R\) than under \(p_L+n_L\), contradicting Lemma~\ref{flight:area}. Thus \(h_R<h_L\).

Set \(\mu=(h_L-c)/(h_R-c)>1\) and define rescaled left speeds \(\tilde{p}_L(\omega)=p_L(\xi)/\mu\) and
\(\tilde{n}_L(\omega)=n_L(\xi)/\mu\) for \(\omega\in[c,h_R]\), where \(\xi=c+\mu(\omega-c)\).
They satisfy the unit-damping equations with force \(W_L(\xi)/\mu < W_R(\omega)\) and turn at the common height
\(h_R\). Backward comparison from \(h_R\) to \(c\) gives \(p_R(\omega)>\tilde{p}_L(\omega)\) and
\(n_R(\omega)>\tilde{n}_L(\omega)\) on \([c,h_R)\). Because the duration integral \(\int(1/p+1/n)\,\dd\omega\) is
invariant under the affine dilation \(\omega\mapsto\xi\), the right duration on \([c,h_R]\) is strictly smaller
than the left duration on \([c,h_L]\). Adding the strict duration inequality on \([0,c]\) gives \(t_R<t_L\),
so the match is hyperbolic attracting.
\end{proof}

Observe that whenever \(A\ge m\) and \(\rho\ge A\), the ratio \(W_L(\omega)/\omega\) decreases strictly with
\(\omega>0\). Indeed, \(A^q F(A) = \frac{1-A}{q} - \frac{A}{k} - \frac{1}{1+q} = \frac{m-(m+2)A}{k(1+q)} < 0\)
(since \(A\ge m > m/(m+2)\)), \(H(l)>0\), and \(lH_l/H \ge k-l/(1+l)\).
Whenever \(H_\omega(l)>0\) (equivalently \(H_l<0\), so \(ql>k\)), this yields
\begin{equation}\label{one:dilate}
 \frac{\omega H_\omega}{H}
 \le \frac{(ql-k)\omega l^{1+q}}{(A-l)(1+l)^2}
 \le \frac{(ql-k)\big(l/q+1/(1+q)\big)}{(1+l)^2} < 1 .
\end{equation}
For the middle inequality, integrate \(\omega=\int_l^A (A-y)(1+y)y^{-2-q}\,\dd y\), bound \(A-y\le A-l\),
and extend the upper limit to \(+\infty\). Since \(W_L(\omega)/\omega = \gamma - \gamma F(A)/\omega +
uH_L(\omega)/\omega\) has strictly negative derivative in \(\omega\),
and \(\xi=c+\mu(\omega-c)<\mu\omega\) for \(\mu>1\), we obtain \(W_L(\xi)/\mu < W_L(\omega) \le W_R(\omega)\)
automatically whenever \(W_R>W_L\) for \(\omega>c\).

\begin{corollary}[Uniqueness at large damping ratios]\label{one:ratios}
Assume \eqref{one:oppform} with \(0<q<1\), \(u>0\), \(\rho>A\), and \(S>0\).
Every periodic match is hyperbolic attracting if either \(m\le 2\) and \(A\ge A_0\), or \(m>2\) and \(A\ge m\).
For \(m<2\) and \(m<A<A_0\), the same conclusion holds whenever
\begin{equation}\label{one:pi}
 \Pi \ge \Pi_0 := 1 + \frac{1}{D_*(0)}
 = (1+2m)^2 + \frac{m(A-1-2m)^2}{A-m} .
\end{equation}
In all three cases there is at most one periodic orbit in the nest.
\end{corollary}

\begin{proof}
If \(S\le 1\), Lemma~\ref{one:smallS} applies. Otherwise \(S>1\), and the right-hand side \(1-B_1 D_*-B_2 T_*\)
of \eqref{one:diff} starts at \(-\infty\) near \(\omega=0\) and tends to \(1\) as \(\omega\to\infty\).
It changes sign exactly once:
\begin{itemize}
 \item If \(m\le 2\) and \(A\ge A_0\), then \(D_*>0\) and \(D_*'<0\) everywhere except when \(m=A=2\),
 where \(D_*\equiv 0\), by Lemma~\ref{one:paired}. Since \(T_*'<0\), \(1-B_1 D_*-B_2 T_*\) is strictly increasing.
 \item If \(m>2\) and \(A\ge m\), it increases strictly while \(D_*>0\) by \eqref{one:Dtest} (note \(A\ge
 m>A_0\)), and once \(D_*\le 0\) its ratio to \(T_*\) is \(1/T_* - B_1(D_*/T_*) - B_2\),
 which increases strictly by Lemma~\ref{one:paired}.
 \item If \(m<2\), \(m<A<A_0\), and \(\Pi\ge\Pi_0\), then wherever \(D_*\ge D_*(0)\) we have \(B_1 D_* + B_2 T_*
 > (B_1+B_2/A)D_* = (\Pi-1)D_* \ge (\Pi_0-1)D_*(0) = 1\), so \(1-B_1 D_*-B_2 T_* < 0\). Once \(D_*<D_*(0)\),
 \eqref{one:Dtest} gives \(D_*'<0\), so \(1-B_1 D_*-B_2 T_*\) increases strictly thereafter.
\end{itemize}
In all three cases \(A\ge m\), so \eqref{one:dilate} gives strict decrease of \(W_L(\omega)/\omega\).
Applying Lemma~\ref{one:work} at the unique crossing \(c\) of \(W_R-W_L\) shows that every periodic match is
hyperbolic attracting, whence Lemma~\ref{geom:disk} yields uniqueness.
\end{proof}

\begin{lemma}[Uniqueness from the restoring shift]\label{one:shift}
Assume \eqref{one:oppform} with \(0<q<1\), \(u>0\), \(\rho>A\), and \(S>0\).
Every periodic match is hyperbolic attracting (and hence there is at most one periodic orbit) under any of the
following conditions:
\begin{enumerate}[label=\textup{(\arabic*)}]
 \item \(m\ge 2\), and at least one of \(A\ge m/(m+2)\) or \(\gamma/(uq)\le 6\) holds;
 \item \(m<2\), \(A\le m\), and \(\rho\ge \tfrac{3}{2}\sqrt{mA}\);
 \item \(m<2\), \(A>m\), and \(\rho\ge 2A\).
\end{enumerate}
\end{lemma}

\begin{proof}
\proofstep{1}{Reduction to moments}
By Lemma~\ref{one:smallS}, we may assume \(S>(1+2m)^2\). Define the moments
\[
 I_i = \int_l^h y^{i-1-2q}\,\dd y \quad (i=0,1,2),
 \qquad w = \frac{I_1}{I_0},
 \qquad E = \frac{I_2}{I_0} .
\]
Integrating \eqref{one:oppform} over \([0,\omega]\) gives
\begin{equation}\label{one:workdiff}
 \int_0^\omega (W_R-W_L)\,\dd s = uI_0\big[E + (S-\rho)w - S\rho\big].
\end{equation}
If the bracket \(E+(S-\rho)w-S\rho\) passes through zero just once (at some height \(c>0\)) and has strictly
positive height derivative at and after \(c\), then since \(I_0\) increases strictly with \(\omega\),
the integrand \(W_R-W_L\) is strictly positive for all \(\omega\ge c\).
This reduces the proof to verifying the dilation inequality of Lemma~\ref{one:work} with origin \(c\).

To analyze the moments, set \(t=(q/2)\log(h/l)>0\), \(y=\sqrt{lh}\), \(p_j=\sinh(jt)/j\) for \(j\ne 0\),
and \(p_0=t\). Then \(l=ye^{-t/q}\), \(h=ye^{t/q}\), and \(t\) increases strictly with \(\omega\).
Integrating the powers and subtracting the endpoint values of \(F\) yield
\[
 I_i = \frac{2}{q}\,y^{i-2q} p_{i/q-2},
 \qquad
 p_m y^2 = (A-1)p_1 y + A p_{m+2} .
\]
(Note that these identities depend only on \(A>0\) and \(0<q<1\), not on \(Q_c\).) Taking the unique positive
root for \(y\) gives
\begin{equation}\label{one:moments}
\begin{aligned}
 w &= y\,\frac{p_{m-1}}{p_2},
 \qquad E = y^2\,\frac{p_{2m}}{p_2}, \\
 y &= \sqrt{\frac{mA\sinh((m+2)t)}{(m+2)\sinh(mt)}}\,\exp(\operatorname{arsinh} v), \\
 v &= \frac{\sqrt{m(m+2)}\,(A-1)\sinh t}{2\sqrt{A\sinh(mt)\sinh((m+2)t)}} .
\end{aligned}
\end{equation}
In particular, \(y/\sqrt{A}\) increases with \(A\) at fixed \(t\), and \(E\to\infty\) as \(t\to\infty\).
Put \(a_j=\partial_t\log p_j=j\coth(jt)\) (\(a_0=1/t\)). This even function of \(j\) is increasing and strictly
convex on \(j\ge 0\), with \(\partial_j^2 a_j = 2t(jt\coth(jt)-1)/\sinh^2(jt)>0\) for \(j>0\).
Consequently \(E/w^2=p_{2m}p_2/p_{m-1}^2\) increases strictly with \(t\),
because \(a_{2m}+a_2\ge 2a_{m+1}>2a_{|m-1|}\). Moreover, logarithmic differentiation of \(y\) yields
\begin{equation}\label{one:Y}
 2Y := 2\frac{y_t}{y} = a_{m+2} - a_m - \frac{v}{\sqrt{1+v^2}}D_0,
 \qquad
 D_0 = a_{m+2} + a_m - 2a_1 > 0 ,
\end{equation}
so \(Y\) decreases with \(A\); at \(A\ne 1\), \(\partial_t\log|v|=-D_0/2<0\).

We also record that \((\partial_j a_j)/j\) decreases strictly on \(j>0\). Writing \(x=jt\),
differentiation reduces this to
\[
 \tfrac{1}{4}\big(\cosh(3x)-\cosh x\big) + x\sinh x - 2x^2\cosh x > 0 .
\]
The coefficient of \(x^{2n}/(2n)!\) is \((9^n-1)/4 - 8n^2 + 6n\), which vanishes for \(n\le 2\) and is strictly
positive for all \(n\ge 3\) by successive differences. Furthermore, for \(m\le 2\) and \(A\ge m\) we have \(w\le
A\) because \((I_1-AI_0)_\omega = J(h)-J(l) \le 0\) by Lemma~\ref{one:paired}; for \(m<2\) and \(A\le m\),
monotonicity of \(y/\sqrt{A}\) in \(A\) compared with \(A=m\) gives \(w\le\sqrt{mA}\).

\proofstep{2}{Low indices \(m\ge 2\)}
Assume \(m\ge 2\); by Corollary~\ref{one:ratios} we may restrict to \(A\le m\).
We claim that \(I_1/I_0\) is nondecreasing and \(I_2/I_1\) has strictly positive height derivative.
By \eqref{one:Y}, it suffices to check this at \(A=m\), where \(\theta=J(l)/J(h)\) is nonincreasing from \(1\) by
Step~1 of Lemma~\ref{one:paired}. For \(i=0,1\), the height derivative ratios satisfy
\[
 \frac{I_{i+1}'}{I_i'} - A = \frac{1-\theta_i}{1/(h-A)+\theta_i/(A-l)},
 \qquad \theta_i = (l/h)^i\theta .
\]
Both expressions are nondecreasing in height and the second increases strictly; since \(I_{i+1}/I_i\) averages
\(I_{i+1}'/I_i'\) with positive weights, \(w'= (I_1/I_0)'\ge 0\) and \((E/w)'=(I_2/I_1)'>0\).
Dividing \eqref{one:workdiff} by \(uI_1\) therefore yields \(E/w+(S-\rho)-S\rho/w\),
which has strictly positive height derivative, starts negative, and tends to \(+\infty\) by \eqref{one:moments}.
At and after its unique zero \(c\), we have \(W_R>W_L\).

On the left wing, \(H(l)=J(l)(l+S)\big(1+(\rho-A)/(A-l)\big)\) decreases in height because \(l<A\le m\) makes
\(J(l)\) increase in \(l\). If \(c\ge F(A)\), then \(W_L(\omega)=\gamma(\omega-F(A))+uH_L(\omega)\) satisfies
\(W_L(\xi)/\mu < W_L(\omega) < W_R(\omega)\) for \(\omega>c\) and \(\mu>1\) (since \(c\ge F(A)\) implies
\(\xi-F(A)\le\mu(\omega-F(A))\) and \(H_L(\xi)<H_L(\omega)\)). In particular,
this holds whenever \(A\ge m/(m+2)\), because \(A^q F(A) = \frac{m-(m+2)A}{k(1+q)}\le 0 < c\).

If \(c<F(A)\) (so \(\gamma/(uq)\le 6\)), the initial work comparison in Lemma~\ref{one:work} guarantees that
\(c\) lies strictly before both turns. At the right position \(h_c\) corresponding to height \(c\),
we have \(W_R(c)>W_L(c)>0\), \(F(h_c)=F(A)-c>0\), hence \(\rho<h_c<m\) (as \(F\le 0\) for \(y\ge m\)),
and \(H(h_c)>K_0:=\gamma F(h_c)/u\). We claim \(H(y)>K_0\) for all \(y\ge h_c\). On \([h_c,m]\),
\(H\) increases strictly as a product of increasing factors. For \(y\ge m\),
using \(\gamma/(uq)\le 6\) and \(F(h_c)<(1-h_c/m)h_c^{-q}/q\) gives
\[
 K_0 < 6(1-h_c/m)h_c^{-q},
 \qquad
 \frac{y-\rho}{y-A} > 1 - \frac{h_c}{m},
 \qquad
 P_*(y) \ge k(y+S)y^{-q} \ge m^q S^k,
\]
where the last bound minimizes \(k(y+S)y^{-q}\) at \(y=S/m\). Furthermore,
\[
 \min\big(P_*(h_c),\, 6h_c^{-q}\big)
 \le (S h_c^k)^q (6 h_c^{-q})^k = S^q 6^k \le m^q S^k,
\]
because \(6^m < 2\cdot 25^{m-1} \le m S^{m-1}\) (using \(m\ge 2\) and \(S>(1+2m)^2\ge 25\)).
If \(P_*(y)\ge P_*(h_c)\), increase of \((y-\rho)/(y-A)\) gives \(H(y)>H(h_c)>K_0\); otherwise \(P_*(y)\ge
6h_c^{-q}\) gives \(H(y)>6(1-h_c/m)h_c^{-q}>K_0\). Thus \(W_R(\omega) = \gamma(\omega-c) + u(H(h)-K_0) >
\gamma(\omega-c)\) for all \(\omega>c\), and therefore
\[
 \frac{W_L(\xi)}{\mu}
 \le \gamma(\omega-c) + \frac{W_L(\omega)-\gamma(\omega-c)}{\mu}
 < W_R(\omega),
\]
using \(H_L(\xi)<H_L(\omega)\). Lemma~\ref{one:work} establishes assertion~(1).

\proofstep{3}{Higher indices \(m<2\)}
For assertion~(2) (\(m<2\), \(A\le m\), \(\rho\ge \tfrac{3}{2}\sqrt{mA}\)),
we will prove in Step~4 that \((Ew^2)'>0\). Combined with \((E/w^2)'>0\),
this gives \(E'>0\) and \(|w'|/w < E'/(2E)\). Whenever the bracket \(E+(S-\rho)w-S\rho\) in \eqref{one:workdiff}
is nonnegative, using \(\rho\ge \tfrac{3}{2}\sqrt{mA}\ge \tfrac{3}{2}w\) yields
\[
 E \ge S(\rho-w) + \rho w > \frac{|S-\rho|w}{2},
\]
so the bracket has strictly positive derivative there. Hence it has a unique zero \(c\),
with \(W_R>W_L\) for all \(\omega>c\). Moreover, \(h_c>m\): otherwise \(E\le h_c w\le mw\) would give
\(\rho=(E+Sw)/(w+S)<w(1+m/S)\le \tfrac{9}{8}\sqrt{mA}\) (using \(S>(1+2m)^2\ge 8m\)),
contradicting \(\rho\ge \tfrac{3}{2}\sqrt{mA}\). Thus \(F(h_c)<0\), so \(c>F(A)\),
and decrease of \(H_L\) yields the dilation condition of Lemma~\ref{one:work}.

For assertion~(3) (\(m<2\), \(A>m\), \(\rho\ge 2A\)), by Corollary~\ref{one:ratios} we may assume \(A<A_0\) and
\(\Pi<\Pi_0\). Since \(\Pi=\rho S/A > 2(1+2m)^2\), \eqref{one:pi} gives
\begin{equation}\label{one:Asmall}
 A - m < m\!\left(1-\frac{A}{1+2m}\right)^{\!2},
 \qquad
 A < m\!\left[1+\left(\frac{1+m}{1+2m}\right)^{\!2}\right] < 2m .
\end{equation}
We will prove in Step~5 that \((Ew)'>0\) under \eqref{one:Asmall}, which together with \((E/w^2)'>0\) gives
\(|w'|/w < E'/E\). Since \(\rho\ge 2A\ge 2w\), nonnegativity of the bracket implies \(E\ge S(\rho-w)+\rho w >
|S-\rho|w\), yielding a unique work zero \(c\) followed by \(W_R>W_L\). Because \(A>m\),
\eqref{one:dilate} gives the dilation condition of Lemma~\ref{one:work}.
It remains to prove \((Ew^2)'>0\) and \((Ew)'>0\).

\proofstep{4}{Proof of \((Ew^2)'>0\) for \(m<2\), \(A\le m\)}
By \eqref{one:moments} and \eqref{one:Y} (since \(Y\) decreases in \(A\)), it suffices to prove at \(A=m\) that
\[
 4Y + 2a_{m-1} + a_{2m} - 3a_2 > 0 .
\]
For \(1\le m<2\), bounding \(v/\sqrt{1+v^2}\) above by its initial value \((m-1)/(m+1)\) reduces the inequality to
\[
 4a_{m+2} + 4(m-1)a_1 + 2(m+1)a_{m-1} + (m+1)a_{2m} > 4m a_m + 3(m+1)a_2 .
\]
Both sides have equal total weight \(7m+3\), every argument on the left lies outside \((m,2)\),
and the weighted sum of left arguments exceeds that of the right arguments by \(4(m-1)\ge 0\); replacing \(a_j\)
by its secant line on \([m,2]\) therefore proves strict inequality by strict convexity of \(a_j\).

For \(1/2\le m<1\), we have \(v<0\); dropping the positive term \(-2(v/\sqrt{1+v^2})D_0\) leaves
\(2a_{m+2}+2a_{1-m}+a_{2m} > 2a_m + 3a_2\). The decreasing argument list \((2+m,2+m,2m,1-m,1-m)\) majorizes
\((2,2,2,m,m)\) (with equal sum \(6+2m\)), so strict convexity of \(a_j\) gives the bound.

For \(0<m<1/2\), set \(e=-v/\sqrt{1+v^2}>0\) and \(r=\tanh(mt)\in(0,1)\).
The required inequality is \(X < 2eD_0\), where
\[
 X = 3a_2 - 2a_{1-m} - a_{2m} - 2(a_{m+2}-a_m) .
\]
First, we prove \(X<(1-r)D_0\). Strict convexity gives \(a_{m+2}-a_2 > a_1-a_{1-m}\),
and the double-angle identities \(a_{2m}=a_m+mr=(1+r^2)a_m\) and \(a_2-2a_1=-2/\sinh(2t)\) yield \(X < (1-r^2)a_m
- L\), where \(L=2/\sinh(2t)\). On the other hand, \(D_0 = a_m - L + (a_{m+2}-a_2) > (1+r)(a_m-L)\),
because \(a_{m+2}-a_2 > m\,\partial_j a_j|_{j=2} \ge m\tanh t > m\tanh^2 t \ge m - rL\) (using \(r=\tanh(mt)\ge
m\tanh t\)). Combining these gives \(X<(1-r)D_0\).
\certref{cert_07_one_direction.py}{verify_chart_identities}{Write the hyperbolic functions rationally in
$e^{2mt}$ or $e^{2t}$.}{The three double-angle identities hold. The convexity and derivative bounds are proved in
the text.}

Second, for \(1/3\le m<1/2\), we also prove \(X < 2(1-2m)D_0\). For this and the comparisons in Step~5,
we use the integral representation
\[
 a_j = a_0 + \int_0^\infty (|j|-z)_+\,\partial_z^2 a_z\,\dd z,
\]
valid because \(a_j\) is even with zero derivative at \(j=0\). Putting \(e_0=1-2m\) and replacing each \(a_j\) in
\(2e_0 D_0 - X\) by \((|j|-z)_+\) (\(z\ge 0\)) yields a continuous piecewise-linear function starting at \(4e_0
m>0\), constant on \([0,m]\), decreasing to \(0\) at \(z=1-m\), then having slopes \(2e_0\), \(1+2e_0\),
\(1-2e_0\) on \([1-m,2m]\), \([2m,1]\), \([1,2]\) respectively, and finally decreasing to \(0\) at \(z=2+m\).
Since it is nonnegative and not identically zero, and the total weight sums to zero,
integrating against \(\partial_z^2 a_z>0\) proves \(2e_0 D_0 - X > 0\).

To see that these two bounds imply \(X<2eD_0\), set \(z=r\coth t\le z_0:=m+(1-m)r\) (from \(e^{2mt}-1\le
m(e^{2t}-1)\)). For any \(A<1\), the quantity \(e_A=-v/\sqrt{1+v^2}\) satisfies
\begin{equation}\label{one:eA}
 e_A^{-2} = 1 + \frac{4A(z^2+2z+r^2)}{m(m+2)(1-A)^2(1-r^2)} .
\end{equation}
At \(A=m\), the inequality \(2e\ge 1-r\) follows from
\[
 P_1 := \big[4-(1-r)^2\big](1+r)(m+2)(1-m)^2 - 4(1-r)(z_0^2+2z_0+r^2) \ge 0 .
\]
Because \(P_1\) decreases in \(m\), at \(m\le 1/3\) it is bounded below by its value at \(m=1/3\),
namely \(32r(4r^2+2r+1)/27>0\). For \(1/3<m<1/2\) and \(r\ge 4m-1\), monotonicity in \(m\le(1+r)/4\) yields
\[
 64P_1 \ge 99 - 226r + 153r^2 + r^3(372 - 91r + 14r^2 - r^3) > 0,
\]
since \(99-226r+153r^2\) has negative discriminant and \(r<1\). Thus \(2e\ge 1-r\) whenever \(m\le 1/3\) or
\(r\ge 4m-1\). For \(1/3<m<1/2\) and \(r<4m-1\), because \(e\) decreases in \(t\) (as \(|v|\) decreases),
\(e\) exceeds its value at \(r=4m-1\), where \(2e\ge 1-r=2(1-2m)\) gives \(e\ge 1-2m\).

\proofstep{5}{Proof of \((Ew)'>0\) under \eqref{one:Asmall}}
We require \(3Y + a_{m-1} + a_{2m} - 2a_2 > 0\). For \(1/2\le m<2\), bound \(v/\sqrt{1+v^2}\) above by
\(b=(A_0-1)/(A_0+1)=(3m-1)/\big(5(m+1)\big)\); for \(2/5\le m<1/2\), use \(b=0\) since \(A<2m<1\) by
\eqref{one:Asmall}. The sufficient inequality becomes
\[
 \tfrac{3}{2}(1-b)a_{m+2} + 3b a_1 + a_{|m-1|} + a_{2m} > \tfrac{3}{2}(1+b)a_m + 2a_2 .
\]
For \(1\le m<2\), every left argument lies outside \((m,2)\), the weights balance,
and the weighted argument excess is \(3m(1-b)-2>0\), so the secant on \([m,2]\) proves strict inequality.
For \(1/2\le m<1\), testing on \((j-z)_+\) gives a piecewise-linear function starting at \(m(1-3b)>0\),
constant on \([0,1-m]\), increasing to \(z=m\), decreasing to \((17m^2-3m-2)/\big(5(m+1)\big)>0\) at \(z=2m\),
then increasing to \(z=2\) and decreasing to \(0\) at \(z=2+m\). For \(2/5\le m<1/2\) (\(b=0\)),
it starts at \(m>0\), is constant on \([0,m]\), decreases to \(5m/2-1\ge 0\) at \(z=2m\), increases to \(z=2\),
and decreases to \(0\) at \(z=2+m\). Integration against \(\partial_z^2 a_z>0\) proves the comparison for all
\(2/5\le m<2\).

For \(0<m<2/5\), rewrite the expression to be proved positive as
\[
 \tfrac{3}{4}(2e_A D_0 - X) + \tfrac{1}{4} B_0,
 \qquad B_0 = a_{2m} + a_2 - 2a_{1-m} > D_0 .
\]
Indeed, \(B_0-D_0 = (a_{2m}-a_m) + 2(a_1-a_{1-m}) - (a_{2+m}-a_2) > 0\): the intervals \([m,2m]\) (weight \(1\))
and \([1-m,1]\) (weight \(2\)) lie strictly to the left of \([2,2+m]\) and have the exact same total integral of
\(j\,\dd j\) as \([2,2+m]\), so strict decrease of \((\partial_j a_j)/j\) (Step~1) yields \(B_0>D_0\).
By the two bounds for \(X\) in Step~4, it therefore suffices to show that either \(e_A\ge 1/3-r/2\),
or \(m\ge 1/3\) and \(e_A\ge 1/6\). Take \(r<2/3\) (for \(r\ge 2/3\) the first condition is automatic since
\(e_A>0\)).

If \(m\le 1/3\), \eqref{one:Asmall} implies \(A<2m/(1+m)\) (substituting \(A\ge 2m/(1+m)\) into the first
inequality of \eqref{one:Asmall} would force \(4m^3+4m^2+m-1>0\), impossible for \(m\le 1/3\)).
By \eqref{one:eA} with \(A<2m/(1+m)\) and \(z\le z_0\), the condition \(e_A\ge 1/3-r/2\) follows from
\[
 (m+2)(1-m)^2\big[36-(2-3r)^2\big](1-r^2) - 8(1+m)(2-3r)^2(z_0^2+2z_0+r^2) > 0 .
\]
This decreases with \(m\), and at \(m=1/3\) it equals \(4r(244+329r+12r^2-873r^3)/27>0\) on \((0,2/3)\).

If \(1/3<m<2/5\), \eqref{one:Asmall} gives \(A/m < 41/25\) (since \((1+m)/(1+2m) < 4/5\) for \(m>1/3\)) and
\(A<3/5\) (otherwise \(A-m>1/5\) while the right-hand side of the first inequality in \eqref{one:Asmall} is at
most \((2/5)(2/3)^2 = 8/45 < 1/5\)). Substituting \(A/m<41/25\), \(m+2>7/3\), \(1-A>2/5\),
and \(z_0<2/5+3r/5\) into \eqref{one:eA} gives
\[
 e_A^{-2} < 1 + \frac{123}{7}\,\frac{N(r)}{1-r^2},
 \qquad N(r) = \left(\frac{2+3r}{5}\right)^{\!2} + 2\left(\frac{2+3r}{5}\right) + r^2 .
\]
This upper bound increases strictly with \(r\) and is strictly below \(36\) at \(r=1/3\),
proving \(e_A>1/6\) on \((0,1/3]\). On \([1/3,2/3)\), multiplying this upper bound by \((2-3r)^2\) gives a
function that decreases strictly to \(0\) (since \(N\ge 5/3\), \(N'<7/2\),
and \(2r/(1-r^2)\le 12/5\) on \([1/3,2/3]\), so \(\frac{\dd}{\dd r}\log\big((2-3r)^2 N/(1-r^2)\big) =
-\frac{6}{2-3r}+\frac{N'}{N}+\frac{2r}{1-r^2} < -6 + \frac{21}{10} + \frac{12}{5} < 0\)),
and its value at \(r=1/3\) is below \(36\cdot 1^2 = 36\), proving \(e_A > 1/3-r/2\) on \([1/3,2/3)\).
This completes the proof.
\end{proof}

\subsubsection*{Shape of the two forces at a repelling mark}

For \(0<q<1\), we have \(0<\gamma<2/9\) and the angular inequality \eqref{one:angle} gives
\(\gamma/(uq)=1/(4kuP^2)\cdot 4k(1+q)<4k(1+q)<4\). We first use the uniqueness results above to restrict the
coefficients whenever more than one periodic orbit surrounds the mark.

\begin{lemma}[Necessary bounds for two orbits]\label{one:domain}
Assume \eqref{one:angle} and \eqref{one:oppform} with \(0<q<1\) and \(Q_c(y)=(y-\rho)(y+S)\),
where \(\rho>A\) and \(S>0\). Set
\[
 m = \frac{k}{q},
 \qquad A_0 = \frac{2(1+2m)}{3+m},
 \qquad \Pi = \frac{\rho S}{A},
 \qquad \eta = \frac{1}{S},
 \qquad I = \frac{7m-4}{5},
\]
and let \(D_*,T_*\) be as in Lemma~\ref{one:paired}, with \(D_{00}=D_*(0)=(A-m)/\big(m(1+A)^2\big)\) and
\(\Pi_0=1+1/D_{00}\) for \(A>m\) as in \eqref{one:pi}.

If more than one periodic orbit surrounds the mark in \(y>0\), then
\begin{equation}\label{one:remaining}
\begin{gathered}
 0 < m < 2,\qquad A < A_0 < 2,\qquad S > S_0 := (1+2m)^2,\\
 \rho < \tfrac{3}{2}\sqrt{mA}\quad (A\le m),\qquad
 \rho < 2A,\quad \Pi < \Pi_0\quad (A>m).
\end{gathered}
\end{equation}
Under the same hypothesis of more than one orbit, for \(m\ge 5/3\) and \(A>1/2\) we also have
\begin{equation}\label{one:sharp}
 \rho < \big[1+3(2-m)\big]\max(A,\sqrt{mA}),
 \qquad
 \eta < \frac{3(2-m)}{\rho} .
\end{equation}
For \(3/2<m<2\) and \(I\le A<A_0\), the paired positions satisfy (depending only on \(m,A\))
\begin{equation}\label{one:Tcut}
 D_*'(\omega) \ge 0 \quad\Longrightarrow\quad T_*(\omega) > \frac{1}{100}
 \qquad (\omega>0),
\end{equation}
and whenever more than one periodic orbit surrounds the mark on this strip,
the denominator below is strictly positive and
\begin{equation}\label{one:etazero}
 \eta > \eta_0 :=
 \frac{D_{00}(1+\rho)+(\rho-A)/100}{1+A+D_{00}(1+\rho)-A(\rho-A)/100} .
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{1}{Upper bounds on \(\rho\) and \(\eta\)}
Lemmas~\ref{one:smallS} and~\ref{one:shift} and Corollary~\ref{one:ratios} immediately give \eqref{one:remaining}
(noting \(\gamma/(uq)<4<6\) handles \(m\ge 2\)).

To prove \eqref{one:sharp}, assume \(m\ge 5/3\) and \(A>1/2\), and use \eqref{one:moments} and \eqref{one:Y},
with a dot denoting \(\partial_t\). Write \(f_j=\partial_j a_j\); then \(f_j\) increases and \(f_j/j\) decreases
on \(j>0\). Since \(A<2\), we have \(v/\sqrt{1+v^2}\le 1/3\) (at \(t=0\), \((A-1)/(A+1)<1/3\)), whence
\[
 Y \ge \tfrac{1}{3}(a_{m+2}-2a_m+a_1) \ge \tfrac{1}{3}(3-m)f_m \ge \tfrac{5}{36}f_4,
 \qquad
 a_{2m}-a_2 \ge \tfrac{1}{2}(m^2-1)f_4,
\]
using \(f_m/m\ge f_4/4\) and \(m\ge 5/3\). Thus \(\dot{E}/E = 2Y+a_{2m}-a_2 \ge \tfrac{7}{6}f_4\).
To bound \(-\dot{w}/w = a_2-a_{m-1}-Y\), replace \(Y\) by its smaller value at \(A=2\). At \(m=A=2\),
the mean \(w\equiv 2\) is constant. Lowering \(m\) from \(2\) increases \(a_2-a_{m-1}+\tfrac{1}{2}(a_m-a_{m+2})\)
by at most \(\tfrac{3}{2}(2-m)f_4\), while \(D_0\le 4f_4\) decreases as \(m\) decreases. At \(A=2\), \(v>0\) and
\[
 \left|\partial_m\!\left(\frac{v}{\sqrt{1+v^2}}\right)\right| \le tv \le 1,
\]
because \(|\partial_m\log v|\le t\) (using \(0<\coth x-1/x<1\)) and \(v\le e^{-mt}\) (using \(\sinh
t/\sinh(bt)\le e^{-(b-1)t}\) for \(b>1\)). Consequently,
\[
 -\frac{\dot{w}}{w} \le \frac{7}{2}(2-m)f_4 \le 3(2-m)\frac{\dot{E}}{E} .
\]
Here \(S>\rho\) by \eqref{one:remaining}. If at every height where the bracket \(E+(S-\rho)w-S\rho\) in
\eqref{one:workdiff} is nonnegative its derivative were strictly positive,
then the bracket would cross zero once and \(W_R>W_L\) thereafter; Lemma~\ref{one:work} would then give
uniqueness (since \(A>1/2>m/(m+2)\) ensures \(F(A)<0\), giving the dilation condition from decrease of \(H_L\)
for \(A\le m\) and from \eqref{one:dilate} for \(A>m\)). Therefore, at some height the bracket is nonnegative
with nonpositive derivative, giving
\[
 S(\rho-w)+\rho w \le E \le 3(2-m)(S-\rho)w .
\]
Dividing by \(S\) and using \(w\le\max(A,\sqrt{mA})\) proves the first bound of \eqref{one:sharp}. Moreover,
\(E>\rho w\) (by strict variance \(E>w^2\) if \(w\ge\rho\), and by the left inequality above if \(w<\rho\)),
so \(\rho w < 3(2-m)Sw\), which gives \(\eta=1/S<3(2-m)/\rho\).

\proofstep{2}{Proof of the cutoff \eqref{one:Tcut}}
Assume \(3/2<m<2\) and \(I\le A<A_0\). We show that \(D_*'<0\) for all \(t\ge t_0:=24/\big(5(m+2)\big)\).
Put \(\delta=2-m\in(0,1/2)\), \(B=m(A-1)\), and \(C=mA/(m+2)=1-a\). From \(I\le A<2\) we have
\[
 C > \frac{1}{2},
 \qquad B = 2 - (m+2)a > 0,
 \qquad 0 < a \le \delta b,
 \qquad b = \frac{19-7\delta}{5(4-\delta)} .
\]
For \(t\ge t_0\), we have \(t\ge 6/5\) and \(mt\ge 72/35\), so \(e^{mt}\ge e^{72/35}>39/5\) and \(0<v\le
e^{-mt}<5/39\). By \eqref{one:moments},
\[
 \sqrt{C} \le y e^{-t} \le \frac{\exp\big(\operatorname{arsinh}(e^{-mt})\big)}{\sqrt{1-e^{-2mt}}} < \frac{23}{20} .
\]
Using \(120<e^{24/5}<122\), this gives \(h>80\), \(l<3/20\), and \(h(t_0)<141\).
Since \(0<\partial_j a_j<1\) for \(j>0\), we have \(D_0<2m\), so \eqref{one:Y} gives
\(Y>1-m/(e^{2mt}-1)-me^{-mt}>7/10\). Because \(h/(1+h)>l/(1+l)\),
\[
 \partial_t\log\big((1+l)(1+h)\big)
 > \left(\frac{7}{10}+\frac{5}{2}\right)\frac{80}{81} - \left(\frac{5}{2}-\frac{7}{10}\right)\frac{3}{23}
 > Q_0 := \frac{29}{10} .
\]

For the numerator \(\xi-1\) of \(D_*\), set \(r=\sinh t/\sinh(mt)\), \(\xi=yr\), and \(\psi=\xi-Br^2\).
The quadratic behind \eqref{one:oddsum} gives \(\psi(\psi+Br^2)=Cr^2\sinh((m+2)t)/\sinh(mt)\).
Since \(r\) decreases and the right-hand side has logarithmic derivative \(a_{m+2}+2a_1-3a_m>0\) (by convexity of
\(a_j\) and \(m<2\)), \(\psi>0\) is strictly increasing. Writing \(R_j=\sinh(jt)/\sinh((m+4)t)\),
the identity \eqref{one:oddsum} at \(L=1\) becomes
\[
 Z := \frac{4\sinh^3(mt)}{\sinh((m+4)t)}(\xi-1)(1+\psi)
 = 1 - a - R_{3m} - ma R_{m+2} + (3+2m)a R_m - B R_\delta .
\]
Because \(a_{m+4}-3a_m < 2\delta\) (by decrease of \(a_j-j\)) and \(\psi\) increases,
proving \(Z>0\) and \(Z_t<(Q_0-2\delta)Z\) yields \(\partial_t\log(\xi-1)<Q_0\) and hence \(D_*'<0\).
For \(0<j<m+4\), we have \(R_j\le e^{-(m+4-j)t}\) and \(0<-R_j'\le(m+4-j)R_j\) (with prime denoting
\(\partial_t\)). In particular, for \(t\ge 6/5\),
\[
 R_{m+2} \le e^{-2t} \le e^{-12/5} < \frac{1}{11},
 \qquad
 \frac{BR_\delta}{\delta} \le \frac{4te^{-5t}}{1-e^{-11t}} < \frac{1}{80},
\]
using \(B<2\), \(1-e^{-2\delta t}<2\delta t\), \(m+4-\delta>5\), and decrease of \(te^{-5t}/(1-e^{-11t})\) on
\(t\ge 6/5\). Set \(\alpha=\delta/(4-\delta)\in(0,1/7)\) and \(L=\sum_{n=0}^4 (48\alpha/5)^n/n!\),
so \(R_{3m}\le e^{-2\delta t_0} = e^{-48\alpha/5} < 1/L\). Then
\[
 \frac{Z}{\delta} > E_0 := \frac{1-1/L}{\delta} - b\!\left(1+\frac{m}{11}\right) - \frac{1}{80},
 \qquad
 \frac{Z_t}{\delta} < F_0 := \frac{2}{L} + \frac{2mb}{11} + \frac{6}{80} .
\]
Substituting \(\delta=4\alpha/(1+\alpha)\) and \(b=(19-9\alpha)/20\), and rounding coefficients downwards gives
\[
 L(1+\alpha)^2\big[(Q_0-2\delta)E_0-F_0\big]
 > \frac{6}{5} - 25\alpha^2 - 106\alpha^3 - 732\alpha^4 - 723\alpha^7 > 0
 \qquad \big(\alpha\in(0,1/7)\big),
\]
with value \(308858/4117715>0\) at \(\alpha=1/7\).
\certref{cert_07_one_direction.py}{verify_domain_cutoff}{The exponential arguments,
rational constants and final polynomial estimate in Step~2.}{Rational Taylor bounds and polynomial signs give the
stated enclosures, monotonicity and positive endpoint value.}
Since \(F_0>0\), both \(Z>0\) and \(Z_t<(Q_0-2\delta)Z\) hold for all \(t\ge t_0\),
so \(D_*'<0\) for \(t\ge t_0\). Finally, \(2mt_0<24/5\) gives
\[
 T_*(t_0) > \frac{1}{h(t_0)} + \frac{e^{-2mt_0}}{A} > \frac{1}{141} + \frac{1}{244} > \frac{1}{100},
\]
and strict decrease of \(T_*\) proves \eqref{one:Tcut}.

\proofstep{3}{Proof of the lower bound \eqref{one:etazero} on \(\eta\)}
On the strip \(3/2<m<2\), \(I\le A<A_0\), we have \(A>13/10\) and \(\rho<2A\) by~\eqref{one:remaining},
since \(A\ge I>9m/16\). In \eqref{one:diff}, \(1-B_1 D_*-B_2 T_*\) starts negative and ends positive.
If it changed sign only once (allowing isolated zeros without sign changes),
Lemma~\ref{one:work} would give strict attraction and uniqueness (using \eqref{one:dilate} if \(A\ge m\),
and decrease of \(H_L\) together with \(F(A)<0\) since \(A>m/(m+2)\) if \(A<m\)). Thus,
with more than one periodic orbit, \(1-B_1 D_*-B_2 T_*\) must cross downwards at some height \(\omega>0\).
Since \(T_*'<0\), we must have \(D_*'(\omega)\ge 0\) there, and hence \(T_*(\omega)>1/100\) by \eqref{one:Tcut}.

We claim that \(D_*(\omega)\ge D_{00}\) at this crossing. For \(A\ge m\),
this follows from \eqref{one:Dtest} (since \(D_*'>0\) or \(D_*'\ge 0\) precludes \(0<D_*\le D_{00}\)).
For \(A<m\), we have \(\xi\ge A/m\): indeed \(\xi\ge 1\) at \(A=m\), and by \eqref{one:moments} with \(m>1\),
\[
 2A\,\partial_A\log(y/A) = -1 + \frac{(A+1)p_1}{\sqrt{4Ap_m p_{m+2}+(A-1)^2 p_1^2}} < 0
\]
(because \(p_m p_{m+2}>p_1^2\)). Hence \(y>A\) and \((1+h)(1+l)>(1+A)^2\),
which gives \(D_*=(\xi-1)/((1+l)(1+h)) > (A/m-1)/(1+A)^2 = D_{00}\) (noting \(D_{00}<0\) when \(A<m\)).

At the downward crossing, \eqref{one:diff} and \eqref{one:Tcut} therefore yield
\[
 1 = B_1 D_* + B_2 T_* > B_1 D_{00} + \frac{B_2}{100} .
\]
Multiplying by \((1+A)\eta\) and collecting terms in \(\eta=1/S\) yields \eqref{one:etazero},
once we verify that its denominator is strictly positive.
As $\rho\downarrow A$, the lower bound $\eta_0$ tends to $D_{00}/(1+D_{00})$.
For $A>m$ this is $1/\Pi_0$, the limiting threshold from $\Pi<\Pi_0$
in~\eqref{one:remaining}.

\proofstep{4}{Explicit coefficient bounds on the strip}
All decimal numbers below denote exact rationals. Dividing numerator and denominator of \(\eta_0\) by \(1+A\),
note that \(A\ge I=(7m-4)/5>1.3\) and \(A-m\ge -2(2-m)/5\) imply \(D_{00} > -0.026\) and \((\rho-A)/(1+A) < 2/3\)
(since \(\rho<2A\) and \(A<2\)). Because \((1+\rho)/(1+A)<5/3\), the divided denominator exceeds
\(1-0.026(5/3)-2(2/3)/100 > 0.94 > 0\), and the divided numerator exceeds \(-0.026 - 0.016(2/3) > -0.037\)
(writing \((1+\rho)/(1+A)=1+(\rho-A)/(1+A)\)), giving \(\eta_0 > -0.04 \ge -1/S_0\). For \(m>1.95\),
we have \(A>1.93\) and \(D_{00}>-0.025(2-m)\), giving \(\eta_0>-0.05(2-m)\). Consequently,
on the strip \(\eta-\eta_0<2/S_0\) for all \(m\in(3/2,2)\), and for \(m>1.95\) also \(\eta-\eta_0<2(2-m)\) by
\eqref{one:sharp} (since \(\rho>A>1.93\) gives \(\eta<3(2-m)/1.93\)). Finally, for \(m>1.85\) on the strip,
\(\rho/A < 1+4(2-m)\) by \eqref{one:sharp}, using \(\sqrt{m/A}\le 1+(2-m)/(5A)\) when \(A<m\).
\end{proof}

\begin{lemma}[Concavity on the left wing]\label{one:leftpower}
Assume \eqref{one:angle} and \eqref{one:oppform} with \(0<q<1\) and \(Q_c(y)=(y-\rho)(y+S)\),
where \(\rho>A\) and \(S>0\). Assume the parameter inequalities \eqref{one:remaining},
together with \eqref{one:sharp} for \(m\ge 5/3\), \(A>1/2\), and \(\eta>\eta_0\) in \eqref{one:etazero} for
\(3/2<m<2\), \(I\le A<A_0\). Then on the entire left wing \(\omega>0\) we have \(H_L>0\), \(H_L'<0\),
\(H_L''>0\), and \(\big((-H_L')^{-2/3}\big)''<0\). In particular, \(\big((\delta-W_L')^{-2/3}\big)''<0\) for
every \(\delta\ge\gamma\).
\end{lemma}

\begin{proof}
\proofstep{1}{Reduction to a polynomial positivity criterion}
The coefficient estimates of Step~4 of Lemma~\ref{one:domain} depend only on the stated parameter inequalities.
From \eqref{one:oppform} we have \(H_L(x)=x^k(\rho-x)(x+S)/\big((1+x)(A-x)\big)>0\) for \(0<x<A\).
Writing \(g=-H_L'/S\), we see that for \(g>0\) the inequality \((g^{-2/3})''<0\) is equivalent to
\(3gg''-5(g')^2>0\). Crucially, this differential inequality is preserved under convex combinations with constant
weights: if \(g=\sum_j a_j g_j\) with \(a_j\ge 0\), \(\sum_j a_j=1\),
and each \(g_j>0\) satisfies \(3g_j g_j''>5(g_j')^2\), then Cauchy--Schwarz gives
\[
 3g'' > 5\sum_j a_j\frac{(g_j')^2}{g_j} \ge \frac{5(g')^2}{g} .
\]
In terms of the left position \(x\in(0,A)\), direct differentiation yields
\[
\begin{aligned}
 g &= \frac{x^2 Q}{(m+1)(1+x)^3(A-x)^3},\\
 Q &= m(A-x)(1+x)(\rho-x)(1+\eta x)\\
   &\quad + (m+1)x\big[(\rho-A)(1+x)(1+\eta x) - (1-\eta)(\rho-x)(A-x)\big].
\end{aligned}
\]
At fixed \((m,A)\), the height map \(\omega(x)\) is independent of \((\rho,\eta)\),
and \(g\) is affine separately in \(\rho\) and in \(\eta\); hence bilinear interpolation on any rectangle in
\((\rho,\eta)\) (or linear interpolation in \(\eta\) at fixed \(\rho\)) uses weights independent of \(\omega\). Define
\[
\begin{aligned}
 M &= (1+x)(A-x)Q,\\
 d &= 2M + x\big[(1+x)(A-x)Q_x + 3(1+2x-A)Q\big],\\
 L &= (m+2)M + (m+1)x(1+2x-A)Q,
\end{aligned}
\]
and set \(\mathcal{K}=(m+1)(1+x)^4(A-x)^4/x^2>0\), so that \(M=\mathcal{K}g\) and \(d=x\mathcal{K}g_x\).
For \(M\ne 0\), using \(x(\log|x_\omega|)_x-1 = 1+q - x/(1+x) + x/(A-x) = L/\big((m+1)M\big)\),
we obtain by the chain rule
\[
 \frac{(m+1)x^2\mathcal{K}^2}{x_\omega^2}\big[3gg''-5(g')^2\big]
 = -2(m+1)d^2 + 3Ld + 3(m+1)x(d_x M - d M_x) .
\]
The polynomial identity extends across zeros of \(M\) by continuity. The prefactor on the left is strictly
positive even if \(g=0\); thus strict positivity of the polynomial on the right simultaneously precludes any zero
of \(g\) (since \(g>0\) near \(x=0\)) and proves \(3gg''-5(g')^2>0\).

\proofstep{2}{Covering the admissible parameter domain}
We cover the entire parameter domain by six rectangles (for \(A\le m\) or \(A\le I\)) and four strips (for the
remaining values of \(A\)). Each interval in \(m\) is open on the left and closed on the right,
always excluding \(m=2\). Set \(c_*=1+3(2-m)\).

For the six rectangles, parametrize \(A=J_0/(1+b)^2\) (\(b\ge 0\)) and test the four corners of \([A,\,
cm/(1+b)]\times[0,\eta_{\max}]\) in \((\rho,\eta)\):
\begin{center}
\begin{tabular}{cccc}
\toprule
Range of \(m\) & \(J_0\) & \(c\) & \(\eta_{\max}\)\\
\midrule
\(0\) to \(1.5\) & \(m\) & \(3/2\) & \(1/S_0\)\\
\(1.5\) to \(1.84\) & \(I\) & \(3/2\) & \(1/S_0\)\\
\(1.84\) to \(2\) & \(1/2\) & \(3/2\) & \(1/S_0\)\\
\(1.84\) to \(1.95\) & \(I\) & \(c_*\) & \(1/S_0\)\\
\(1.95\) to \(2\) & \(3/2\) & \(c_*\) & \(1/S_0\)\\
\(1.95\) to \(2\) & \(I\) & \(c_*\) & \(2(2-m)\)\\
\bottomrule
\end{tabular}
\end{center}
Selection rule: for \(m\le 1.5\) and \(A\le m\) use row~1; for \(m>1.5\) restrict this table to \(A\le I<m\),
using row~2 up to \(m=1.84\), row~3 above \(1.84\) when \(A\le 1/2\), row~4 for \(1.84<m\le 1.95\) and \(A>1/2\),
and row~5 or row~6 for \(m>1.95\) according as \(1/2<A\le 3/2\) or \(3/2<A\le I\).
In every row \(A\le J_0\le m\), so \(m/(1+b)\ge\sqrt{mA}\); rows~4--6 invoke \eqref{one:sharp},
and in row~6 \(\rho>A>3/2\) gives \(\eta<3(2-m)/\rho<2(2-m)\).

For the remaining values of \(A\) (\(A>m\) when \(m\le 1.5\), and \(I<A<A_0\) when \(m>1.5\)),
parametrize \(A=(J_0+A_0 b)/(1+b)\) (\(b\ge 0\)) and \(\rho=A\big(1+ec/(1+c)\big)\) (\(c>0\)),
and interpolate linearly in \(\eta\) between the two endpoints \(\eta_{\min}\) and \(\eta_{\min}+\Delta\):
\begin{center}
\begin{tabular}{ccccc}
\toprule
Range of \(m\) & \(J_0\) & \(e\) & \(\eta_{\min}\) & \(\Delta\)\\
\midrule
\(0\) to \(1.5\) & \(m\) & \(1\) & \(\rho/(A\Pi_0)\) & \(1/S_0\)\\
\(1.5\) to \(1.85\) & \(I\) & \(1\) & \(\eta_0\) & \(2/S_0\)\\
\(1.85\) to \(1.95\) & \(I\) & \(4(2-m)\) & \(\eta_0\) & \(2/S_0\)\\
\(1.95\) to \(2\) & \(I\) & \(4(2-m)\) & \(\eta_0\) & \(2(2-m)\)\\
\bottomrule
\end{tabular}
\end{center}
On strip~1 (\(A>m\)), \(\Pi<\Pi_0\) gives \(\eta>\rho/(A\Pi_0)>0\) (with \(1/\Pi_0=0\) at \(A=m\)).
On strips~2--4, \(A\ge I>9m/16\) gives \(\rho<2A\) even when \(A\le m\),
and Step~4 of Lemma~\ref{one:domain} supplies the tightened upper bounds on \(\rho/A\) and \(\eta-\eta_0\).

In all \(24\) rectangle corners and \(8\) strip endpoints, set \(x=Az/(1+z)\) (\(z>0\)) and
\(m=(m_{\mathrm{high}}+m_{\mathrm{low}}s)/(1+s)\) (\(s>0\), with \(s=0\) admitted when \(m_{\mathrm{high}}<2\)).
After certifying every step denominator and original positive factor strictly positive via homogeneous pullback,
clearing denominators, and multiplying by \((1+5z)^4\) (or \((1+8z)^8\) on the fourth strip),
we find that all nonzero coefficients are positive integers, and at least one monomial survives on the
intersection of all admitted closed faces (\(b=0\), and \(s=0\) for \(m_{\mathrm{high}}<2\)).
The \(24\) corner polynomials have between \(380\) and \(4760\) positive terms; the four strip pairs have
\((36620,52015)\), \((50988,68544)\), \((53416,71400)\), and \((68485,94143)\) positive terms.
\certref{cert_07_one_direction.py}{verify_left_concavity}{The polynomial in Step~1,
the 24 rectangle corners and the eight strip endpoints.}{The substitution denominators, listed factors,
coefficient signs and surviving terms on the admitted faces. The text extends the corner and endpoint tests to
the full domain.}

Thus \(g^{-2/3}\) is strictly positive and strictly concave on \((0,\infty)\).
A positive strictly concave function on the entire positive half-line is necessarily strictly increasing,
so \(g'<0\) and hence \(H_L''=-Sg'>0\). Since \(g''>0\) as well, adding any nonnegative constant
\((\delta-\gamma)/(uS)\) to \(g\) preserves \(3gg''-5(g')^2>0\), which yields
\(\big((\delta-W_L')^{-2/3}\big)''<0\) for all \(\delta\ge\gamma\).
\end{proof}

\begin{lemma}[The minimum of the right slope]\label{one:rightpower}
Assume the parameter hypotheses of Lemma~\ref{one:leftpower}, including \eqref{one:sharp} and \eqref{one:etazero}
on the ranges indicated there. If \(H_R'\ge 0\) everywhere on \((0,\infty)\),
there is at most one periodic orbit. Otherwise, \(H_R'\) is negative on a single open height interval
\((B_*,C_*)\), decreases strictly from \(B_*\) to a unique nondegenerate minimum,
and then increases strictly toward \(k\) as \(\omega\to+\infty\), with simple zeros at \(B_*,C_*\).
On the rising branch strictly above the minimum, \(\big((2/9-W_R')^{-2/3}\big)''>0\) wherever \(W_R'<2/9\). Moreover,
\[
 \gamma B_* + W_R(C_*) - \gamma C_* > 0 .
\]
\end{lemma}

\begin{proof}
\proofstep{1}{Locating the interval of negative slopes}
Set \(\Lambda=1+B_1=\Pi-B_2/A\), so \(S<\Lambda<\Pi\). The zeros \(B,C\) of the position derivative of
\(x^k(x+\Lambda)/(1+x)\) satisfy
\[
 m < B < 1+2m < C,
 \qquad C = \frac{mB+1+2m}{B-m},
 \qquad A < B .
\]
Indeed, this derivative has the sign of \(mx^2+(1+2m-\Lambda)x+m\Lambda\),
which is positive at \(x=A\) whenever \(A>m\) because \(\Lambda<\Pi<\Pi_0=A(mA+2m+1)/(A-m)\), and \(A<A_0<C\).
Differentiating \eqref{one:diff} on the right wing gives
\[
 \frac{H_R'}{k} = M + eN,
 \qquad e = \frac{B_2}{m} > 0,
 \qquad M = \frac{x^2(x-B)(x-C)}{(x-A)(1+x)^3},
 \qquad N = \frac{x^2(x+mA)}{(x-A)^3(1+x)} .
\]
If \(H_R'\ge 0\) everywhere, then since \(H_L'<0\) by Lemma~\ref{one:leftpower},
Lemma~\ref{one:scale} gives uniqueness. Otherwise, all negative values of \(H_R'\) occur for \(x\in(B,C)\).
On \((B,C)\), the logarithmic derivative \(d_0=x\partial_x\log|M|\) equals
\[
 d_0 = 2 + \frac{x}{x-B} + \frac{x}{x-C} - \frac{x}{x-A} - \frac{3x}{1+x},
\]
which decreases strictly on \((B,C)\) because the derivative of \(x/(x-B)\) dominates that of \(-x/(x-A)\) in
magnitude (as \(A<B<x\)). Meanwhile, \(v=N/|M|\) has logarithmic derivative
\[
 d_v = \frac{x}{x+mA} + \frac{2x}{1+x} - \frac{x}{x-B} - \frac{x}{x-C} - \frac{2x}{x-A},
\]
which is strictly increasing on \((B,C)\), as all five terms of \(d_v'\) are strictly positive.
Since \(v\to+\infty\) at both \(B\) and \(C\), the inequality \(ev<1\) defines a single open interval of
positions with simple endpoints, corresponding to a height interval \((B_*,C_*)\). On this interval,
\(x\partial_x\log|H_R'|=d_0-evd_v/(1-ev)\) has strictly negative derivative because \(d_0'<0\), \(d_v'>0\), and
\[
 \left(\frac{ev d_v}{1-ev}\right)' = \frac{ev}{1-ev}d_v' + \frac{ev d_v^2}{x(1-ev)^2} > 0 .
\]
Hence \(|H_R'|\) has a unique nondegenerate maximum (equivalently \(H_R'\) has a unique nondegenerate minimum) at
some position \(\theta\in(B,C)\). Because \(N_x<0\), \(\theta\) lies strictly past the maximum of \(|M|\),
and \(d_0>0\) up to \(2C/(3+C)\) whenever \(2C/(3+C)>B\) (as \(2+\frac{x}{x-C}-\frac{3x}{1+x}>0\) for
\(x<2C/(3+C)\) and \(\frac{x}{x-B}-\frac{x}{x-A}>0\)); thus \(\theta>\max\big(B,2C/(3+C)\big)\).

Every position \(x\) in the negative-slope interval satisfies \(x>\rho\): indeed, on \((A,\rho)\),
the logarithmic derivative in \(x\) of \(-H(x)=x^k(\rho-x)(x+S)/\big((1+x)(x-A)\big)\) is
\(k/x-1/(\rho-x)+1/(x+S)-1/(1+x)-1/(x-A) < k/x-1/(\rho-x)-1/(x-A) < 0\) (since \(k<1\) and \(x-A<x\)),
so \(H_x>0\) on \((A,\rho]\). In particular, \(x>B>m\) on the entire negative-slope interval, whence
\[
 x^q F(x) = \frac{1}{q} - \frac{x}{k} - A\!\left(\frac{1}{q}+\frac{1}{(1+q)x}\right) < 0 .
\]
Therefore \(B_*=F(A)-F(x_{B_*})>F(A)\) and \(H_R(C_*)>0\), which yields
\[
 \gamma B_* + W_R(C_*) - \gamma C_* = \gamma(B_*-F(A)) + uH_R(C_*) > 0 .
\]

\proofstep{2}{Growth and inverse-power convexity on the rising branch}
Write \(\ell=x-A\), \(w=1+x\), and \(n=m+1\). Direct differentiation gives \(M_x=xZ/(\ell^2 w^4)\) and
\(N_x=-xJ_0/(\ell^4 w^2)\), where
\[
\begin{aligned}
 Z &= (B+C+3-A)x^3 - 2(2A+BC+B+C)x^2 \\
   &\quad + (ABC+3AB+3AC+BC)x - 2ABC, \\
 J_0 &= x^3 + 2Anx^2 + A(Am+m+3)x + 2A^2 m .
\end{aligned}
\]
The ratio \(R(x)=M_x/(-N_x)=\ell^2 Z/(w^2 J_0)\) equals \(e>0\) at \(x=\theta\) and has strictly positive
derivative for all \(x\ge\theta\). Indeed, \(\ell/w\) increases strictly, \(J_0/x^3\) decreases strictly,
and the derivative of \(Z/x^3\) has the sign of
\[
 (2A+BC+B+C)x^2 - (ABC+3AB+3AC+BC)x + 3ABC .
\]
This quadratic is affine in \(A\): at \(A=0\) it equals \(x\big((BC+B+C)x-BC\big)>0\) for \(x>B\) (since
\((BC+B+C)B-BC = B^2+B^2 C>0\)), and at \(A=B\) it factors as \((x-B)\big[(B(C+3)+C)x-3BC\big]>0\) for
\(x>\max\big(B,2C/(3+C)\big)\) (when \(B\ge 2C/(3+C)\), \((B(C+3)+C)B-3BC = B(B(C+3)-2C)\ge 0\); when
\(B<2C/(3+C)\), \((B(C+3)+C)\frac{2C}{3+C}-3BC = \frac{C}{3+C}(2C-B(C+3))>0\)).
Since \(R(\theta)=e>0\), we have \(Z(\theta)>0\). The increase of \(Z/x^3\)
keeps it positive on \(x\ge\theta\). All factors of \(R\) in this comparison
are therefore positive, proving \(R_x>0\) and \(H_R''>0\) for \(x>\theta\).

At any fixed \(x\ge\theta\) and any \(b\in[0,R(x)]\), the function \(M+bN\) increases strictly beyond \(x\)
toward \(1\). Consider the quadratic in \(b\) formed from height derivatives,
\[
 f(b) = 5(M'+bN')^2 + 3(1-M-bN)(M''+bN'') .
\]
At \(b=R(x)\) we have \(M'+RN'=0\) and \(M''+RN''=-R_\omega N'>0\), while \(1-M-RN>0\) (since \(M+RN<1\)),
so \(f(R)>0\). On \([0,R]\), the middle Bernstein coefficient of \(f\) is \(\tfrac{1}{2}\big[3(1-M)(M''+RN'') +
3(1-M-RN)M''\big]\), which has the sign of
\[
 (1-M)(M''+RN'') + (1-M-RN)M'' .
\]
Define
\[
\begin{aligned}
 Y &= \ell w^3 - x^2(x-B)(x-C),\\
 P_1 &= (3m+4)\ell w Z + n x\ell w Z_x - n x(3w+5\ell)Z,\\
 Q_1 &= (3m+4)\ell w J_0 + n x\ell w (J_0)_x - n x(5w+3\ell)J_0 .
\end{aligned}
\]
Dividing \(M''\) and \(N''\) by \(x_\omega^2\) yields \(P_1/(n\ell^3 w^5)\) and \(-Q_1/(n\ell^5 w^3)\),
respectively. Multiplying \(f(0)\) by the positive factor \(n\ell^4 w^8/x_\omega^2\) and the middle expression
above by the positive factor \(n\ell^4 w^8 J_0/x_\omega^2\) reduces their positivity to the two integer polynomials
\[
 5n x^2 Z^2 + 3 Y P_1,
 \qquad
 Y(P_1 J_0 - Z Q_1) + \big(Y J_0 - Z x^2(x+mA)\big)P_1 .
\]
Because \((B-m)\big[B(3+C)-2C\big]=(1+B)(3+m)(B-A_0)\), the lower threshold \(\max\big(B,2C/(3+C)\big)\) for
\(x\) switches at \(B=A_0\). Using \(C=(mB+1+2m)/(B-m)\) and \(m=2t/(1+t)\) (\(t>0\)),
we test two complementary parametrizations:
\begin{itemize}
 \item For \(B<A_0\): \(x=2C/(3+C)+v\), \(A=B/(1+h)\), \(B=(m+A_0 s)/(1+s)\) with \(v,h,s,t>0\).
 \item For \(B\ge A_0\): \(x=B+v\), \(A=A_0/(1+h)\), \(B=(A_0+(1+2m)s)/(1+s)\) with \(v,h,t>0\) and \(s\ge 0\).
\end{itemize}
We check positivity of the denominators and the factors removed at each step. After clearing denominators,
every nonzero integer coefficient is strictly positive. There are \(20867\) and \(13314\) terms for the first
polynomial and \(63215\) and \(35424\) terms for the second on the two regimes,
with surviving terms on the closed face \(s=0\) (\(B=A_0\)) in the second regime.
\certref{cert_07_one_direction.py}{verify_right_slope_convexity}{$M,N$,
the two Bernstein coefficient polynomials and the substitutions on either side of $B=A_0$.}{The first-derivative
identities and degree bounds at infinity hold. Both polynomials and the listed factors are positive,
including at $B=A_0$.}

Hence \(f(e)>0\) for all \(x\ge\theta\), which translates to
\[
 5(W_R'')^2 + 3(\gamma+uk-W_R')W_R''' > 0 .
\]
Because \(\gamma+uk = -kC_{\mathrm{field}} > 1/4 > 2/9\) by \eqref{one:angle} (writing \(C_{\mathrm{field}}\) for
the normalized quadratic coefficient in \eqref{geom:field}), lowering the shift \(\gamma+uk\) to \(2/9\)
preserves strict positivity wherever \(W_R'<2/9\): if \(W_R'''\le 0\) this strengthens the inequality,
while if \(W_R'''>0\) we have \(2/9-W_R'>0\) and \(W_R''\ge 0\) (strictly positive above the minimum,
and nondegenerate at the minimum). Differentiating \((2/9-W_R')^{-2/3}\) twice proves its strict convexity on the
rising branch where \(W_R'<2/9\).
\end{proof}

\begin{lemma}[Repelling mark and opposite corrected roots]\label{one:source}
Under \eqref{one:angle} and \eqref{one:oppform} with \(0<q<1\) and \(Q_c(y)=(y-\rho)(y+S)\) (\(\rho>A\),
\(S>0\)), there cannot be four distinct hyperbolic limit cycles surrounding the mark.
\end{lemma}

\begin{proof}
Suppose for contradiction that four distinct hyperbolic limit cycles surround the mark.
Near each closed orbit on the negative-velocity section at \(y=A\), the physical return map in launch energy is
\(M_R^{-1}\circ M_L\), where \(M_L,M_R\) are the two excursion maps. By Lemma~\ref{flight:energy}, \(M_R'>0\),
so the local inverse exists and hyperbolicity of each cycle translates to a simple match of \(M_L\) and \(M_R\);
thus we obtain four distinct simple matches.

We verify the hypotheses of Theorem~\ref{cub:continuation} with exterior force \(W_L\), interior force \(W_R\),
\(H=\infty\), and \(0<\gamma<2/9\). Since \(0<q<1\), \(F(y)\to-\infty\) as \(y\to 0^+\) and as \(y\to+\infty\),
so both \(W_L\) and \(W_R\) are analytic on \((0,\infty)\). By \eqref{one:oppform},
their inverse-square-root poles at \(\omega=0\) have opposite signs (positive for \(W_L\), negative for \(W_R\)),
and \(\sqrt{\omega}\,W_L(\omega)\), \(\sqrt{\omega}\,W_R(\omega)\) are analytic in \(\sqrt{\omega}\) at \(0\).
By Lemma~\ref{geom:mechlemma}, \(W_L>0\) on the projection of the outermost orbit.

Because there are at least two periodic orbits, Lemma~\ref{one:domain} supplies all parameter inequalities
required by Lemmas~\ref{one:leftpower} and~\ref{one:rightpower}. Lemma~\ref{one:leftpower} gives \(W_L'<\gamma\),
\(W_L''>0\), and \(\big((2/9-W_L')^{-2/3}\big)''<0\) on \((0,\infty)\). Since uniqueness fails,
the second alternative of Lemma~\ref{one:rightpower} provides the interval \((B_*,C_*)\) on which \(W_R'-\gamma\)
is negative. From \(B_*\) it decreases to a unique nondegenerate minimum and then increases strictly toward
\(uk\) as \(\omega\to\infty\), with \(\big((2/9-W_R')^{-2/3}\big)''>0\) on the rising branch where \(W_R'<2/9\).
Furthermore, on \([B_*,\infty)\) the minimum of \(W_R(\omega)-\gamma\omega\) is attained at \(C_*\),
so by Lemma~\ref{one:rightpower},
\[
 W_R(\omega) \ge \gamma\omega + W_R(C_*) - \gamma C_* > 0 \qquad (\omega\ge B_*).
\]
On \((0,B_*]\), \(W_R\) increases strictly from \(-\infty\) to \(W_R(B_*)>0\).
Hence \(W_R\) has a unique zero on \((0,\infty)\), located at the height \(\omega(w)\) of the marked equilibrium
\(w>A\). Indeed $-R(A)=u(A-\rho)(A+S)<0$ gives $w>A$ by
Lemma~\ref{geom:mechlemma}. Thus the trace $h_b(w)$ is positive, and
Lemma~\ref{geom:disk} gives nonreal eigenvalues. Consequently
\[
 W_R'(\omega(w)) = \frac{-wR'(w)}{h_b(w)^2} = \frac{\det DX}{(\tr DX)^2} > \frac{1}{4} .
\]
Theorem~\ref{cub:continuation} therefore allows at most three matches counted with multiplicity,
contradicting the existence of four distinct simple matches.
\end{proof}

\subsection{Two positive damping zeros at the remaining indices}\label{sec:onepositive}

When the damping has two positive zeros on \(y>0\), Proposition~\ref{two:negative} already treats \(0<q<1\) under
\eqref{one:angle}. This subsection establishes the bound of at most two distinct limit cycles around a strong
mark for the remaining non-unit indices \(q<0\) and \(q>1\) (\(q\ne -1,-1/2\)).

Suppose \(b>0\), \(b^2<4(q-1)C\), \(d>0\), and \(Pg>0\), and assume that \(yh_b=-by^2+dy-Pg\) has two distinct
positive zeros. Writing \(s>0\) for the smaller zero and rescaling \((y,x,t)\) to \((y/s,\, x/(bs),\,
bs t)\) normalizes \(b=1\) and places the damping zeros at \(1\) and \(K>1\), with \(d=1+K\) and \(g=K/P\). We define
\begin{equation}\label{one:twoform}
\begin{aligned}
 R(y) &= Cy^2 + ey + j_0 - \frac{dg}{y} + \frac{qg^2}{y^2},\\
 U &= \frac{R(1)}{K-1}, \qquad V = -\frac{R(K)}{K-1}, \qquad \tau = (q-1)C - \gamma > \frac{1}{4P^2},\\
 F(y) &= \frac{y^{1-q}}{1-q} + \frac{(1+K)y^{-q}}{q} - \frac{K y^{-1-q}}{1+q},\\
 G_*(y) &= \frac{y^{1-q}R(y)}{(y-1)(y-K)}
       = -\gamma F(y) + y^{1-q}\!\left(\frac{\tau}{q-1} + \frac{U}{1-y} + \frac{V}{K-y}\right).
\end{aligned}
\end{equation}
The last equality holds by partial fractions. Throughout this subsection,
the \emph{normalized hypotheses} mean \eqref{one:twoform} with \(K>1\),
\(q\in(-\infty,0)\cup(1,\infty)\setminus\{-1,-1/2\}\), and a fixed strong mark at \(y=w>0\).
By Lemma~\ref{geom:mechlemma}, on every closed periodic-orbit projection around this mark,
\(R(y)\) has the sign of \(w-y\). We call the lower zero \(1\) \emph{primary} for \(q>1\) and the upper zero
\(K\) \emph{primary} for \(q<0\); the other zero is called \emph{secondary}.

Call a damping zero \emph{active} if it lies in the open projection of a periodic orbit.
By Lemma~\ref{two:width}, at least one damping zero is active. A zero residue means that \(R\) vanishes at that
damping zero; since a strong mark cannot lie on a damping zero, Lemma~\ref{geom:mechlemma} places any
zero-residue damping root outside the closed projection. Hence the residue of every active zero is nonzero.

Each active zero gives a pair of segments---primary or secondary according to the zero.
On the lower pair we use distance and force \((\omega,G)=(F(1)-F,\, G_*)\),
and on the upper pair \((\omega,G)=(F-F(K),\, -G_*)\). Because \(F_y=(y-1)(y-K)y^{-2-q}\),
the distance \(\omega\) from either damping zero \(y_0\in\{1,K\}\) equals \((y-y_0)^2\) times a positive analytic
function near \(y_0\), while \(G_*\) has at most a simple pole at \(y_0\); hence \(rG(r^2)\) is analytic down to
\(r=\sqrt{\omega}=0\) on both sides, and both speeds are strictly positive at an active zero,
supplying the section regularity of Lemma~\ref{flight:regular}.

For each active pair, the exterior piece \(e\) ends at a turn, while the interior piece \(i\) ends either at a
turn or, when both zeros are active, at the middle section with equal speeds.
Writing \(X_i,X_e\) for velocity widths at equal swept area \(\mathcal{A}\),
Lemma~\ref{two:width} identifies the interior minus exterior duration as the signed contribution of the pair to
the log multiplier, and \(\dd X/\dd\mathcal{A}=-G/(pn)\), where \(p,n\) are the two speed magnitudes.
Since the initial widths agree, opposite poles with the exterior pole positive yield \(X_e<X_i\) initially,
while reversing the pole signs reverses this order. Strict \(G_i>G_e\) at equal distances excludes a periodic
disk (and the reverse order also excludes it when both pieces end at turns). By Lemma~\ref{two:widthtest},
to prove a strictly negative contribution to the log multiplier it suffices that \(X_e<X_i\) initially, \(G_e>0\), and
\begin{equation}\label{one:width}
 \omega_e \ge \omega_i \quad\text{and}\quad G_i \ge G_e
 \quad\Longrightarrow\quad G_i' > \max(0, G_e'),
\end{equation}
with \(G_i'>0\) retained afterwards on the interior piece (where primes denote distance derivatives).
When both pieces end at turns, interchanging \(e\) and \(i\) reverses the sign of the contribution.

\begin{lemma}[The contribution of the secondary pair]\label{one:secondary}
Under the normalized hypotheses, any periodic orbit about the mark requires \(w<K\) if \(q>1\) and \(w>1\) if
\(q<0\). Every active secondary pair contributes strictly negatively to the log multiplier and satisfies
\(G_e>0\) and \(G_e'<1/4\). The exterior slope bound \(G_e'<1/4\) also holds locally when a periodic disk merely
touches the secondary zero.
\end{lemma}

\begin{proof}
By Lemmas~\ref{geom:disk} and~\ref{geom:mechlemma}, the disk contains the single mark \(w\) and \(R(y)\) has the
sign of \(w-y\) throughout its closed projection.

\proofstep{1}{Upper secondary pair for \(q>1\)}
On the upper pair for \(q>1\), \eqref{one:twoform} gives
\[
 G = \gamma F + y^{1-q}\!\left(-\frac{\tau}{q-1} + \frac{U}{y-1} + \frac{V}{y-K}\right).
\]
On \(y>K\), \(F_y>0\) and \(F(y)\to 0\) as \(y\to\infty\), so \(F<0\) on \(y\ge K\). If \(w\ge K\),
the upper pair is active with \(V=-R(K)/(K-1)\le 0\) and \(G_i>0\). Wherever \(G_e>0\),
the bracket in \(G_e\) must be positive (as \(\gamma F<0\)), which forces \(U>0\).
At any equal-distance pair \(y_i<K<y_e\), both the bracket and the positive factor \(y^{1-q}\) are strictly
larger at \(y_i\) than at \(y_e\) (since \(U>0\), \(V\le 0\), and \(1-q<0\)). Hence \(G_i>G_e\) everywhere,
excluding an orbit by Lemma~\ref{two:widthtest}.

Thus \(w<K\). If the upper pair is active, then \(V>0\) and \(G_e>0\).
The positive exterior bracket decreases strictly in \(y\) (even when \(U<0\),
since positivity of the bracket gives \(V/(y-K) > |U|/(y-1)\) and thus \(-V/(y-K)^2 + |U|/(y-1)^2 < 0\)),
as does \(y^{1-q}\), so \(G_e'<\gamma<1/4\). The opposite pole signs give \(X_e<X_i\) initially.
Under the hypotheses of \eqref{one:width}, \(G_i\ge G_e>0\) forces a positive interior bracket and hence \(U>0\);
as \(y\) decreases (increasing interior distance \(\omega_i\)), both the interior bracket and \(y^{1-q}\)
increase strictly, so \(G_i'>\gamma>G_e'\) there and thereafter. Lemma~\ref{two:widthtest} yields a strictly
negative contribution.

\proofstep{2}{Lower secondary pair for \(q<0\)}
On the lower pair for \(q<0\), \eqref{one:twoform} gives
\[
 G = -\gamma F + y^{1-q}\!\left(-\frac{\tau}{1-q} + \frac{U}{1-y} + \frac{V}{K-y}\right).
\]
On \(0<y\le 1\), we have \(-\gamma F<0\): for \(q<-1\), \(\gamma>0\) and \(F\) increases from \(0\) on \((0,1]\);
for \(-1<q<0\), \(\gamma<0\) and \(F(y) = \frac{y^{1-q}}{1-q} - \frac{(1+K)y^{-q}}{|q|} - \frac{Ky^{-1-q}}{1+q} <
0\) on \((0,K]\) (since \(y^{1-q}/(1-q) < Ky^{-q} < (1+K)y^{-q}/|q|\) for \(y\le K\),
and more simply \(F_y>0\) on \((0,1)\) while \(F(1) = \frac{1}{1-q} - \frac{1+K}{|q|} - \frac{K}{1+q} < 0\)).
If \(w\le 1\), the lower pair is active with \(U=R(1)/(K-1)\le 0\) and \(G_i>0\). Wherever \(G_e>0\),
the exterior bracket must be positive, forcing \(V>0\); at equal distances both the bracket and \(y^{1-q}\) are
strictly larger on the interior \(y_i>1>y_e\), giving \(G_i>G_e\) and excluding an orbit.

Thus \(w>1\). If the lower pair is active, then \(U>0\) and \(G_e>0\). On \(0<y<1\),
the positive exterior bracket increases strictly in \(y\) (even for \(V<0\), since \(U/(1-y)>|V|/(K-y)\)),
as does \(y^{1-q}\); hence \(G_e'<\gamma<1/4\) (since \(\omega_e\) decreases with \(y\)),
and the poles give \(X_e<X_i\) initially. For \(q<-1\), the hypotheses of \eqref{one:width} force a positive
interior bracket and \(V>0\), so both the bracket and \(y^{1-q}\) increase with \(y\) on \((1,K)\),
giving \(G_i'>\gamma>G_e'\) there and thereafter. For \(-1<q<0\), \(G_i>0\) again forces \(V>0\) (since \(-\gamma
F<0\)), and differentiating \(G\) with respect to distance gives
\[
 G' + \frac{(1-q)y^{1+q}G}{(y-1)(y-K)}
 = \frac{\big[2qK-(1+q)(1+K)y\big]/P^2 - Uy^3/(y-1)^2 - Vy^3/(y-K)^2}{(y-1)(y-K)} .
\]
On \((1,K)\), \((y-1)(y-K)<0\) and the numerator on the right is strictly negative (as \(q<0\), \(1+q>0\),
\(U>0\), \(V>0\)), so \(G_i'>0\) whenever \(G_i>0\), and \(G_i\) remains positive and strictly increasing
thereafter. Since \(\gamma<0\) gives \(G_e'<\gamma<0\), \eqref{one:width} holds and Lemma~\ref{two:widthtest}
yields a strictly negative contribution.

Finally, if a periodic disk merely touches the secondary zero at a turn,
Lemma~\ref{geom:mechlemma} gives \(R(K)<0\) (hence \(V>0\)) for \(q>1\) and \(R(1)>0\) (hence \(U>0\)) for
\(q<0\); the exterior bracket remains strictly positive near that zero,
so the same derivative formulas give \(G_e'<\gamma<1/4\) locally.
\end{proof}

If the primary pair is absent, Lemma~\ref{one:secondary} gives strict attraction.
For an active primary pair and a threshold \(H_0\ge 0\), we test the curvature inequalities
\begin{equation}\label{one:curv}
 G_e' > H_0,
 \qquad G_e'' < 0,
 \qquad G_i'' > 0 \quad\text{wherever } G_i' \ge H_0 ,
\end{equation}
where primes denote distance derivatives, the primary exterior domain is \((0,1)\) for \(q>1\) and \((K,\infty)\)
for \(q<0\), and the middle domain is \((1,K)\).

\begin{lemma}[Amplifying the middle damping]\label{one:amplify}
Under the normalized hypotheses, suppose the mark lies on the primary exterior,
the force has opposite poles at the primary zero with the exterior pole negative,
and there exists \(H_0\ge 0\) such that \eqref{one:curv} holds on the entire primary exterior and middle domains.
Then at every neutral periodic orbit around the mark, the forward displacement has strictly negative second
derivative in an outward coordinate, and at most two distinct periodic orbits surround the mark.
\end{lemma}

\begin{proof}
Fix the disk of any periodic orbit around the mark. We verify Lemma~\ref{two:neutral}(ii) for every neutral
periodic orbit contained in this disk after amplifying the positive middle damping by any factor \(c\ge 1\):
\begin{enumerate}[label=\textup{(\arabic*)}]
 \item \emph{Well and orientation.} By Lemma~\ref{geom:mechlemma}, \((\xi,v)\) with \(\xi_y=y^{-1-q}\) and
 \(v=y^{-q}(x+g/y)\) is a diffeomorphism on \(y>0\), and the restoring force \(-y^{-q}R(y)\) has a unique simple
 zero with the sign of \(y-w\) on the closed projection (extending to a slightly larger open interval).
 Holding the restoring force fixed, replace \(\varphi(y)=(y-1)(K-y)/y\) by
 \[
  a_c(y) = \varphi(y) + (c-1)\max\big(\varphi(y),0\big) .
 \]
 This damping is continuous, admits smooth extensions from each of the three intervals \((0,1)\), \((1,K)\),
 \((K,\infty)\), and has simple zeros with nonzero one-sided slopes at \(1\) and \(K\).
 For a lower primary pair (\(q>1\)), reverse both \(\xi\) and \(v\) to place the primary exterior at larger
 position while keeping physical time unchanged.
 \item \emph{Primary segments.} Every periodic orbit in this well encloses the sole equilibrium \(w\) and
 satisfies \(\oint a_c v^2\,\dd t = 0\), so it enters \((1,K)\) and crosses the primary zero.
 Lemma~\ref{two:width} provides its primary exterior and interior segments. By the restoring sign,
 \(G_e\) is positive from the exterior turn to the mark and negative from the mark to the section,
 while \(G_i>0\) throughout the primary interior segment.
 \item \emph{Section regularity and scaled slopes.} Both primary poles persist with the exterior pole negative.
 Writing \(r=\sqrt{\omega}\), amplifying the interior damping by \(c\) scales the interior distance to
 \(\omega_c=c\omega\) and \(r_c=\sqrt{c}\,r\), with \(G_{i,c}(\omega_c)=G_i(\omega)/c\) and
 \[
  r_c G_{i,c}(r_c^2) = \frac{1}{\sqrt{c}}\, r G_i(r^2),
 \]
 which is analytic in \((r_c,c)\) down to \(r_c=0\) by the pole expansions following~\eqref{one:twoform}.
 At \emph{any} pair of positions where \(G_{i,c}'=G_e'\), the unscaled interior slope equals \(G_i'=c^2 G_{i,c}'
 = c^2 G_e' > c^2 H_0 \ge H_0\), so \eqref{one:curv} gives \(G_{i,c}'' = G_i''/c^3 > 0\) there; meanwhile
 \(G_e''<0\) is unchanged.
 \item \emph{Secondary segment or tangency.} If the orbit crosses the secondary zero,
 so does the original disk; on the secondary exterior, Lemma~\ref{one:secondary} gives \(G_e'<1/4\).
 Because both secondary pieces lie on the same side of the mark, their opposite distance orientations give
 \(G_e>0>G_{i,c}\), so the secondary pair contributes strictly negatively to the log multiplier by
 Lemma~\ref{two:neutral}. At a turn touching the secondary zero, \(R\ne 0\),
 the undivided equation has smooth restoring force and continuous damping with one-sided \(C^1\) extensions,
 and Lemma~\ref{one:secondary} still supplies \(G_e'<1/4\) locally.
\end{enumerate}
Lemma~\ref{two:neutral}(ii) therefore shows that every neutral periodic orbit in the disk (for any \(c\ge 1\))
has strictly negative outward second derivative. Setting \(c=1\) yields the first assertion.
If two distinct periodic orbits exist, taking the outer disk above produces a compact equilibrium-free closed
annulus between them; Lemma~\ref{two:amplify} (with \(\epsilon=1\)) rules out a third periodic orbit between
them. (See also Lemma~\ref{two:independent} for a complementary derivation under the same curvature inequalities
\eqref{one:curv}.)
\end{proof}

For the remainder of this subsection we write \(\chi=|1-q|\) and, when \(q<0\), \(\kappa=-q\).

\subsubsection*{Indices of large absolute value}

\begin{lemma}[Large indices with a nonnegative secondary residue]\label{one:large}
Under the normalized hypotheses, assume either \(q>1\) and \(V\ge 0\), or \(q<-1\) and \(U>0\).
Then at most two distinct periodic orbits surround the mark. If the primary residue is nonnegative,
every periodic orbit around the mark is strictly attracting and there is at most one.
\end{lemma}

\begin{proof}
\proofstep{1}{Power-series representation of the smooth slope}
Any periodic orbit without an active primary pair attracts strictly by Lemma~\ref{one:secondary}; if all orbits
are of this type, uniqueness follows. Assume therefore that some periodic orbit has an active primary pair,
and introduce the unified variables:
\begin{center}
\begin{tabular}{ccccccccc}
\toprule
Index & \(z\) & \(\chi\) & \(a\) & \(s\) & \(t\) & \(K_0\) & \(L\) & \(j_*\)\\
\midrule
\(q>1\) & \(y\) & \(q-1\) & \(\tau/\chi\) & \(U\) & \(V\) & \(1\) & \(1\) & \(2\)\\
\(q<-1\) & \(K/y\) & \(1-q\) & \(\tau/\chi-U-V/K\) & \(V/K\) & \(KU\) & \(K^\chi\) & \(K^{\chi-1}\) & \(0\)\\
\bottomrule
\end{tabular}
\end{center}
Then \(0<z<1\) on the primary exterior, \(1<z<K\) on the primary interior, and
\begin{gather*}
 G = \mathrm{const} + \gamma\omega + K_0\phi,
 \qquad
 \phi(z) = z^{-\chi}\!\left(a + \frac{s}{1-z} + \frac{t}{K-z}\right),
 \\
 \omega_z = L(z-1)(K-z)z^{-\chi-1-j_*} .
\end{gather*}
Here \(t\ge 0\). In the second row, \(a+s+t/K=\tau/\chi>0\). In the first row, if \(a+s+t/K\le 0\),
then \(s<0\) and the bracket in \(\phi\) is negative on \((0,1)\) and positive on \((1,K)\) (since
\((1-z)(a+t/(K-z))\) decreases strictly from \(a+t/K\le -s\) to \(0\) as \(z\) increases from \(0\) to \(1\)),
making \(G_i>G_e\) everywhere and excluding an orbit. We may therefore assume \(a+s+t/K>0\) in both rows.

Set \(N=\lfloor\chi\rfloor+1\) and \(r=N-\chi\in(0,1]\), and split \(\phi=\Psi+J\) with \(J(z)=sz^r/(1-z)\).
Expanding the geometric series in \((1-z)^{-1}\) (truncated at \(N\)) and \((K-z)^{-1}\) yields
\[
 L\Psi' = \frac{z^{j_*} S(z)}{(1-z)(K-z)},
 \qquad
 S(z) = \chi a + t\sum_{n\ge 0}(\chi-n)K^{-n-1}z^n + s\sum_{0\le n<N}(\chi-n)z^n .
\]
The constant coefficient of \(S\) is \(\chi(a+s+t/K)>0\). For \(0<n<\chi\),
the \(n\)-th coefficient is \((\chi-n)(tK^{-n-1}+s)\), whose sign is that of the nonincreasing sequence
\(tK^{-n-1}+s\); at \(n=\chi\) (if integral) the coefficient vanishes,
and for \(n>\chi\) every coefficient is nonpositive. If \(t>0\), \(S(z)\to-\infty\) as \(z\to K^-\); if \(t=0\),
\(S\) is a polynomial. Whenever \(S\) has a negative coefficient, let \(j\) be the smallest index of a negative
coefficient; then \(S(z)/z^j\) decreases strictly from \(+\infty\) to a negative (or \(-\infty\)) limit at the
right endpoint of its interval of convergence, giving a unique positive zero \(z_0\). Writing
\[
 S(z) = (z_0-z)T(z),
 \qquad
 L\Psi' = h(z)\frac{z_0-z}{1-z},
 \qquad
 h(z) = \frac{z^{j_*}T(z)}{K-z},
\]
the \(n\)-th coefficient of \(T\) equals \(z_0^{-1-n}\) times the \(n\)-th partial sum of \(S(z_0)=0\); by the
single sign change of the coefficients of \(S\), every coefficient of \(T\) up to its degree is strictly
positive, so \(h(z)\) is positive and strictly increasing on \((0,K)\). (If \(t=0\) and \(z_0>K\),
we restrict this factorization to \((0,K)\); if \(S\) has no negative coefficients,
we use the original positive series directly.)

\proofstep{2}{Applying the sign of the primary residue \(s\)}
Since the primary zero is active and the mark strong, \(s\ne 0\).

If \(s>0\), then \(G_e>0\), \(J_e>0>J_i\), \(J_i'>0>J_e'\) (as \(r+(1-r)z>0\)),
and the opposite poles give \(X_e<X_i\) initially. If \(z_0\le 1\), then \(\Psi_i'>\max(0,\Psi_e')\) at every
pair of positions, directly establishing \eqref{one:width}. If \(z_0>1\),
then on the exterior \(\Psi_e'>0\) and \(\Psi_e''<0\), whereas on the interior \(\Psi_i'\) is negative up to
\(z_0\), then positive and strictly increasing (if \(S\) has no negative coefficients, \(\Psi_e'>0\),
\(\Psi_e''<0\), and \(\Psi_i'<0\) everywhere). Under the hypotheses of \eqref{one:width},
\(G_i\ge G_e\) and \(J_i<0<J_e\) force \(\Psi_i>\Psi_e\); subtracting their common initial value \(\Psi(1)\),
the exterior mean slope \(\big(\Psi_e(\omega_e)-\Psi(1)\big)/\omega_e\) exceeds the final exterior slope
\(\Psi_e'(\omega_e)>0\) (by concavity of \(\Psi_e\)), while \(\omega_i\le\omega_e\) makes the interior mean slope
at least the exterior mean slope. Because \(\Psi_i'\) is negative before \(z_0\) and strictly increasing
thereafter, the final interior slope \(\Psi_i'(\omega_i)\) must be strictly positive,
strictly exceed the interior mean slope (hence exceed \(\Psi_e'(\omega_e)\)), and remain positive thereafter.
Thus \eqref{one:width} holds, Lemma~\ref{two:widthtest} gives a strictly negative primary contribution,
and adding the secondary contribution (if active, Lemma~\ref{one:secondary}) yields strict attraction for every
orbit, hence uniqueness.

If \(s<0\), Lemma~\ref{geom:mechlemma} at the active primary zero gives \(w<1\) for \(q>1\) and \(w>K\) for
\(q<-1\); thus the mark lies on the primary exterior, every periodic orbit crosses the primary zero,
and \(K_0 s z^{-\chi}/(1-z)\) produces opposite poles with the exterior pole negative. If \(z_0\le 1\),
then \(\Psi_i>\Psi_e\) at equal distances and \(J_i>0>J_e\), excluding an orbit.
Otherwise \(z_0>1\) (or \(S\) has no negative coefficients), so on the exterior \(\Psi_e'>0\), \(\Psi_e''<0\), and
\[
 LJ_e' = |s|\frac{z^{N+j_*}\big(r+(1-r)z\big)}{(1-z)^3(K-z)}
\]
is positive and strictly decreasing with exterior distance \(\omega_e\) (i.e., increasing with \(z\in(0,1)\)),
giving \(G_e'>\gamma\) and \(G_e''<0\) on \((0,1)\). On the interior \((1,K)\),
restore the unsplit pole \(sz^{-\chi}/(1-z)\) and let \(S_1\) be the smooth series obtained by setting \(s=0\).
Since \(S_1\ge S\), its positive zero \(z_1\) (if any) satisfies \(z_1>z_0>1\); if \(S_1\) has no zero in
\((1,K)\), both the smooth term and the pole have negative interior distance derivatives,
so \(G_i'<\gamma\) everywhere on \((1,K)\). Otherwise, denoting the corresponding positive factors by \(T_1,h_1\),
\[
 \frac{L\phi_i'}{h_1(z)} = \frac{z-z_1}{z-1} + s\,\frac{(\chi+1)z-\chi}{(z-1)^3 T_1(z)} .
\]
On \((1,K)\), \((z-z_1)/(z-1)=1-(z_1-1)/(z-1)\) increases strictly with \(z\),
while \(s<0\) and \(\big((\chi+1)z-\chi\big)/\big((z-1)^3 T_1(z)\big)\) is positive and strictly decreasing (each
factor \((\chi+1)z-\chi\) divided by \((z-1)\) decreases strictly, as does \((z-1)^{-2}T_1(z)^{-1}\)),
so the second term also increases strictly with \(z\). Hence \(L\phi_i'/h_1(z)\) increases strictly; whenever
\(\phi_i'\ge 0\) (i.e., \(G_i'\ge\gamma\)), multiplying by the positive strictly increasing function \(h_1(z)\)
gives \(\phi_i''>0\). Thus \eqref{one:curv} holds on both full domains with \(H_0=\gamma>0\),
and Lemma~\ref{one:amplify} proves that at most two distinct periodic orbits surround the mark.
\end{proof}

\subsubsection*{Small negative indices with a positive lower residue}

\begin{lemma}[Small negative indices with a positive lower residue]\label{one:small}
Under the normalized hypotheses, assume \(-1<q<0\) (\(q\ne -1/2\)) and \(U>0\).
Then at most two distinct periodic orbits surround the mark. If \(V\ge 0\),
every periodic orbit around the mark attracts strictly and there is at most one.
\end{lemma}

\begin{proof}
By Lemma~\ref{one:secondary}, any orbit without an active upper pair attracts strictly; if only such orbits
exist, uniqueness follows. Assume now that an upper pair is active. Set \(\kappa=-q\in(0,1)\), \(z=y^\kappa\),
\(s=(1-z)/\kappa\), and \(s_0=(1-K^\kappa)/\kappa\), so \(s\) increases from the upper exterior (\(y>K\),
\(s<s_0\)) to the upper interior (\(1<y<K\), \(s_0<s<0\)). With \(H_0=\gamma+\tau>0\) (recall
\(\tau=(q-1)C-\gamma>1/(4P^2)\) and \(\gamma=\tfrac{1}{4}-\tfrac{1}{4P^2}\), so \(\gamma+\tau>\tfrac{1}{4}>0\)),
we decompose the upper-pair force \(G=-G_*\) as
\[
\begin{aligned}
 G &= H_0 F + \Psi(s) + J(s), \qquad J = \frac{KVz}{y-K},\\
 \Psi &= \left(U+V+\frac{\tau(1+K)}{\kappa}\right)z + \frac{Uz}{y-1} + \frac{\tau K}{1-\kappa}\frac{z}{y},
\end{aligned}
\]
where the exterior distance derivative of \(J\) is
\[
 J_\omega = -KV\,\frac{y}{y-1}\,\frac{(1-\kappa)y+\kappa K}{(y-K)^3} .
\]
Both algebraic identities are verified in \cert{cert_07_one_direction.py} (\cert{verify_chart_identities}).

On \(y>1\), \(F\) has a strict minimum at \(s_0\) and satisfies \(F_{sss}<0\), \(\Psi_{ss}>0\),
and \(\Psi_{sss}>0\): indeed,
\[
 F = \frac{z^{1+1/\kappa}}{1+\kappa} - \frac{(1+K)z}{\kappa} - \frac{Kz^{1-1/\kappa}}{1-\kappa},
\]
whose two nonlinear terms both have strictly positive third derivative in \(z\) (since \(\dd/\dd s =
-\kappa\,\dd/\dd z\), this gives \(F_{sss}<0\)), while in \(\Psi\) the expansion \(z/(y-1)=\sum_{n\ge 1}
z^{1-n/\kappa}\) consists of strictly negative powers of \(z\) with locally convergent derivatives,
giving \(\Psi_{zz}>0\) and \(\Psi_{zzz}<0\), hence \(\Psi_{ss}>0\) and \(\Psi_{sss}>0\).
On the exterior (\(y>K\)), both factors after \(-KV\) in \(J_\omega\) are positive and strictly decreasing in
\(y\); on the interior (\(1<y<K\)), we use the convergent expansion
\[
 J = -V\sum_{n\ge 0} K^{-n} z^{1+n/\kappa} .
\]

Since the upper zero is active and the mark strong, \(V\ne 0\).

If \(V>0\), then \(G_e>0\) and the poles give \(X_e<X_i\) initially. For any positions satisfying the hypotheses
of \eqref{one:width}, we have \(F_e\ge F_i\) (from \(\omega_e\ge\omega_i\)), \(J_e>0>J_i\),
and hence \(\Psi_i>\Psi_e\). Because \(F_s\) is strictly concave with \(F_s(s_0)=0\) and \(\Psi_s\) is strictly
convex, comparing the endpoint averages with the integral means over \([s_e,s_i]\) yields
\[
 -F_{s,e} > F_{s,i} > 0,
 \qquad
 \Psi_{s,i} > \max(0, -\Psi_{s,e}) .
\]
Since \(G' = H_0 + \Psi_s/F_s + J_\omega\), combining these inequalities with \(J_{i,\omega}\ge 0\ge
J_{e,\omega}\) establishes \eqref{one:width} and strict increase of \(G_i\) thereafter.
By Lemma~\ref{two:widthtest}, the upper pair contributes strictly negatively,
and adding the secondary contribution (if active) gives strict attraction for every orbit, hence uniqueness.

If \(V<0\), then \(R(K)>0\) gives \(w>K\), so the mark lies on the primary exterior, every orbit crosses \(K\),
and \(J=KVz/(y-K)\) produces opposite poles with the exterior pole negative. If \(\Psi_s(s_0)\ge 0\),
no orbit exists: at equal positive distances \(\omega_i=\omega_e\), strict concavity of \(F_s\) (\(F_{sss}<0\))
makes \(F(s_0+\delta)-F(s_0) < F(s_0-\delta)-F(s_0)\) for every \(0<\delta<-s_0\),
forcing \(s_i-s_0 > s_0-s_e\); by \(\Psi_{sss}>0\) and \(\Psi_s(s_0)\ge 0\),
\(\Psi(s_0+\delta)>\Psi(s_0-\delta)\) and \(\Psi\) increases strictly for \(s>s_0\),
so \(\Psi_i>\Psi_e\) and \(J_i>0>J_e\), giving \(G_i>G_e\) everywhere.

Otherwise \(\Psi_s(s_0)<0\). On the exterior (\(s<s_0\)), we have \(F_s<0\), \(\Psi_s<0\),
and by \(F_{sss}<0\) and \(\Psi_{sss}>0\),
\[
 -F_s < (s_0-s)F_{ss},
 \qquad
 -\Psi_s > (s_0-s)\Psi_{ss} .
\]
Hence \((\Psi_s/F_s)_s = (\Psi_{ss}F_s-\Psi_s F_{ss})/F_s^2 > 0\), meaning \(\Psi_s/F_s>0\) decreases strictly as
exterior distance increases (i.e., as \(s\) decreases). Since \(J_\omega>0\) and \(J_{\omega\omega}<0\) on the
exterior, we obtain \(G_e'>H_0\) and \(G_e''<0\) on the full exterior domain. On the interior (\(s_0<s<0\)),
the series for \(J\) (with \(V<0\)) gives \(J_s<0\) and \(J_{ss}>0\) (as \(1+n/\kappa\ge 1\)).
Whenever \(G_i'\ge H_0\), we have \(0\le\Psi_s+J_s<\Psi_s\). If \(F_{ss}\le 0\),
then \(\big((\Psi_s+J_s)/F_s\big)_s = \big((\Psi_{ss}+J_{ss})F_s - (\Psi_s+J_s)F_{ss}\big)/F_s^2 > 0\)
immediately. If \(F_{ss}>0\), then \(F_{sss}<0\) and \(\Psi_{sss}>0\) give \(F_s>(s-s_0)F_{ss}\) and
\(\Psi_s<(s-s_0)\Psi_{ss}\), which together with \(J_{ss}>0\) and \(J_s<0\) yields \((\Psi_{ss}+J_{ss})F_s >
\Psi_{ss}(s-s_0)F_{ss} > \Psi_s F_{ss} > (\Psi_s+J_s)F_{ss}\), again giving \(G_i''>0\).
Thus \eqref{one:curv} holds on both full domains with \(H_0=\gamma+\tau>0\),
and Lemma~\ref{one:amplify} proves that at most two distinct periodic orbits surround the mark.
\end{proof}

\subsubsection*{Nonpositive lower residue at negative indices}

\begin{lemma}[A nonpositive lower residue for \(q<0\)]\label{one:negres}
Under the normalized hypotheses, assume \(q<0\) (\(q\ne -1,-1/2\)) and \(U\le 0\). If \(V\ge 0\),
no periodic orbit surrounds the mark. If \(V<0\), at most one periodic orbit surrounds the mark,
and any such orbit repels hyperbolically.
\end{lemma}

\begin{proof}
\proofstep{1}{Only the upper pair is active}
For any periodic orbit, Lemma~\ref{one:secondary} gives \(w>1\). By \eqref{one:twoform},
\(U\le 0\) gives \(R(1)\le 0\), whereas Lemma~\ref{geom:mechlemma} gives \(R>0\) on the closed projection below
\(w\). Hence the entire projection lies strictly above \(1\), only the upper pair is active,
and both of its pieces end at turns. Set \(\kappa=-q>0\), \(k=1+\kappa>1\), \(u=\tau/k>0\),
and \(J(y)=y^k/(y-1)\). Then \eqref{one:twoform} takes the reflected form
\begin{equation}\label{one:highref}
\begin{aligned}
 G &= \gamma F + uH,
 \qquad H(y) = J(y)\!\left(y - D_H + \frac{E_H}{y-K}\right),\\
 D_H &= 1 - \frac{U+V}{u},
 \qquad E_H = \frac{(K-1)V}{u} .
\end{aligned}
\end{equation}

\proofstep{2}{Force order when \(V\ge 0\)}
Assume \(V\ge 0\) and let \(1<l<K<h\) in the projection of the disk have equal upper distances \(F(l)=F(h)\).
If \(J(h)\le J(l)\), then since \(y^k\) increases strictly and \(U\le 0\le V\) in \eqref{one:twoform},
we immediately obtain \(G(h)>G(l)\). If \(J(h)>J(l)\), define \(b_*\) and \(X\) by \eqref{one:mean} with \(K\) in
place of \(A\) and the present \(J(y)=y^k/(y-1)\). Then \(K<X<h<b_*\), \(G(X)>0\) by Lemma~\ref{geom:mechlemma}, and
\[
 \frac{H(h)-H(l)}{J(h)-J(l)}
 = b_* - D_H + \frac{E_H}{X-K}
 > b_* - X - \frac{\gamma F(X)}{uJ(X)} .
\]
With \(K_q=4kq(1+q)\) and \(f=1/(4kuP^2)\in(0,1)\), we have \(\gamma/u=fK_q\). We claim the reflected mean inequality
\begin{equation}\label{one:reflect}
 b_* - X > K_q\,\frac{F(X)}{J(X)} .
\end{equation}
Interpolating with \(b_*>X\) then gives \(G(h)>G(l)\) at every equal-distance pair; since both pieces end at
turns, Lemma~\ref{two:widthtest}(i) (with exterior and interior interchanged) excludes any periodic orbit.

\proofstep{3a}{Proof of \eqref{one:reflect} for \(0<\kappa<1\)}
We reuse the integer polynomial \(N_1(m,z,L,M)\) from Step~3 of Lemma~\ref{one:opp}. Set \(m=k/q=-N\) (\(N>1\)),
\(\theta=(q/2)\log(h/l)\), and define \(r,s,M\) as in Lemma~\ref{one:opp}, with \(Y=\sqrt{lh}\), \(z=-Y/r\),
and \(L=-rY/m\). Subtracting \(F(l)\) from \(F(h)\) in \eqref{one:twoform} and forming the divided difference of
\(J\) yield
\[
 1 - \frac{rY}{m} = -K\!\left(1 - \frac{s}{(m+2)Y}\right),
 \qquad
 \frac{(h-1)(l-1)\big(J(h)-J(l)\big)}{h^k-l^k} = z - 1 > 0 .
\]
Together with \(s-r=2\cosh((m+1)\theta)\), this shows that the rational expressions of Step~3 of
Lemma~\ref{one:opp} evaluate to \(-K,-(l+h),lh\) in place of \(A,S,T\),
and to \(-b_*,-X\) in place of \(b_*,X\) (the reflection applies solely to the rational formulas; all powers of
positions are evaluated at \(l,h>1\)). Write \(\widehat{D}_1,\widehat{P}_1,\widehat{R}_1\) for \(D_1,P_1,R_1\)
under this substitution. Since \(|m|>1\), strict increase of \(\sinh v/v\) gives \(r/m>1\),
so \(L<-\sqrt{lh}<-1\), and \(-K(M+mz)=mz(1+L)\) yields \(M+mz<0\). By \(K<h<b_*\),
we have \(Kb_*-lh=K(b_*-h)+h(K-l)>0\), so \eqref{one:shellsign} gives
\begin{equation}\label{one:reflectsign}
 \widehat{D}_1 = \frac{b_*-X}{X-1} > 0,
 \qquad
 \widehat{R}_1 = \frac{(M+mz)^2(m+1)(1-z)}{mz}(Kb_*-lh) \ne 0 .
\end{equation}
Because \(\widehat{P}_1 = K_q F(X)/\big(J(X)(X-1)\big)\), positivity of \(N_1\) again implies \eqref{one:reflect}.

For \(0<\kappa<1\), we have \(N>2\), \(0<M<1\), and \(L/(mz)>1\). Substitute \(z=1+Z\), \(L=-N(1+Z)(1+v)\),
\(M=1/(1+w)\) with \(Z,v,w>0\) and clear \((1+w)^4\):
\begin{itemize}
 \item For \(N=3+n>3\) (\(-1/2<q<0\)), all \(2328\) nonzero integer coefficients are strictly positive.
 \item For \(2<N<3\) (\(-1<q<-1/2\)), put \(N=(3+2n)/(1+n)\) and \(Z=y(1+n)/n\) (\(n,y>0\)),
 clearing \((1+n)^{10}n^8\). At \(w=0\) the slice is the corresponding pullback of \(N_0\ge 0\).
 At \(w\)-degrees \(1,2,3,4\), exactly \(79,56,33,27\) coefficient polynomials in \(y\) have mixed signs,
 and multiplying each of these \(195\) polynomials by \((1+y)^{24}\) yields strictly positive coefficients across
 its full exponent range; all other coefficient polynomials have only positive terms.
\end{itemize}
\certref{cert_07_one_direction.py}{verify_shell_means}{The reflected substitutions into $N_1$ for $2<N<3$ and
$N>3$.}{The positive coefficients and the 195 padded polynomials give the stated signs.
The $w=0$ slice follows from the square identity.}

\proofstep{3b}{Proof of \eqref{one:reflect} for \(\kappa>1\)}
For \(\kappa>1\), we have \(1<N<2\). Set \(a=N-1\in(0,1)\), \(t=-\theta>0\), \(s_0(v)=\sinh v/v\),
and \(T_\pm = s_0((1\pm a)t)/s_0(t)\). Then \(z=\sqrt{lh}/(NT_+)\), \(M=T_-/T_+\), and \(L=-NzT_+^2\).
Putting \(w=1/M-1>0\) and \(v=T_+T_--1>0\), we claim
\begin{equation}\label{one:hyper}
 0 < v < \min\!\left\{\frac{a^2}{1-a^2},\, \frac{aw}{2}\right\}.
\end{equation}
Indeed, \(T_+T_- = \big[1-(\sinh(at)/\sinh t)^2\big]/(1-a^2) < 1/(1-a^2)\) gives the first upper bound.
Also \(\sinh(at)<a\sinh t\) by strict convexity, so \(v>0\). For the second,
\(\log s_0(\sqrt{x})\) is strictly concave on \(x>0\): differentiating reduces this to \(t\coth t + t^2/\sinh^2 t
> 2\), which after multiplying by \(\sinh^2 t\) becomes \(\tfrac{1}{2}t\sinh(2t)+t^2-\cosh(2t)+1 > 0\),
whose even power series has zero coefficients through degree \(4\) and coefficient \(2^{2n-2}(2n-4)>0\) for
\(t^{2n}/(2n)!\) (\(n\ge 3\)). Since \((2-a)(1+a)^2 + (2+a)(1-a)^2 = 4\),
concavity yields \((T_+T_-)^2 < (T_+/T_-)^a = (1+w)^a\), so \(1+v < (1+w)^{a/2} < 1+aw/2\).

Put \(N=(2+n)/(1+n)\), \(z=1+Y/(1+2n)\), \(M=1/(1+w)\), and \(L=-Nz(1+v)(1+w)\) with \(n,Y>0\),
and set \(B=n(2+n)\) and \(W_0=2(1+n)/B\). Two substitutions cover \eqref{one:hyper}:
\begin{center}
\begin{tabular}{ccc}
\toprule
Regime & \(w\) & \(v\)\\
\midrule
\(w<W_0\) & \(W_0 r/(1+r)\) & \(r/\big[(1+r)B(1+d)\big]\)\\
\(w\ge W_0\) & \(W_0(1+r)\) & \(1/\big[B(1+d)\big]\)\\
\bottomrule
\end{tabular}
\end{center}
with \(d>0\), \(r>0\) in the first row and \(d>0\), \(r\ge 0\) in the second. We clear \((1+n)^{10}(1+w)^4\),
\((1+2n)^8 B^{12}(1+d)^4\), and (in the first row) \((1+r)^{12}\). The second row produces \(10989\) strictly
positive integer coefficients including terms on the face \(r=0\) (\(w=W_0\)). In the first row,
the slice at \(r=0\) comes from the nonnegative square \(N_0\), and among the coefficients of \(n^i d^j r^h\)
(\(h>0\)), exactly \(110,115,107\) polynomials in \(Y\) have mixed signs at \(h=1,2,3\); multiplying each of
these \(332\) polynomials by \((1+Y)^{36}\) yields strictly positive coefficients across its full exponent range,
while all remaining coefficient polynomials have only positive terms.
\certref{cert_07_one_direction.py}{verify_shell_means}{The two substitutions above for $1<N<2$ under the bounds
in~\eqref{one:hyper}.}{The denominators, the 332 padded polynomials in the first row and the positive
coefficients in the second, including terms at $r=0$.}
This completes the proof of \eqref{one:reflect} and excludes periodic orbits for \(V\ge 0\).

\proofstep{4}{Reduction to slope order when \(V<0\)}
Now assume \(V<0\), so the marked ordinate satisfies \(w>K\) and \(G_i>0\).
At every zero of \(G_e(\omega)-G_i(\mu\omega)/\mu\) with \(\mu\ge 1\),
the positions \(1<x<K<y\) satisfy \(G(x),G(y)>0\) and \(\omega(x)\ge\omega(y)\).
Because the difference starts negative near \(\omega=0\) by the opposite poles and the affine slope \(\gamma\)
cancels upon differentiation, showing \(H_\omega(y)>H_\omega(x)\) allows Lemma~\ref{one:scale} (with \(R=e\),
\(L=i\)) to give \(t_e<t_i\), hence log multiplier \(t_i-t_e>0\). Thus every periodic orbit repels
hyperbolically, yielding uniqueness.

Put \(\zeta(v)=v/(v-1)\), \(t=\zeta(x)\), and \(z=\zeta(y)\), so \(t>z>1\). Whenever \(\zeta(v)\ge k\),
partial fractions in \eqref{one:twoform} give \(H_v\ge kv^{k-1}>0\), because \(U\le 0\), \(V<0\),
and \(\big(v^k/(v-c)\big)_v\) has the sign of \(\kappa v - kc \le 0\) for \(c=1,K\).

To see how the common slope formula applies here, set
\[
\begin{array}{c|cccc}
 & \epsilon & a & D & E_{\rm pole}\\ \hline
\text{opposite roots} & 1 & A & D_c & E\\
\text{upper pair} & -1 & K & D_H & E_H
\end{array}
\]
In either row put $J_\epsilon=v^k/(v+\epsilon)$ and $p_v=v/(v+\epsilon)$.
Then $\omega_v=(v-a)(v+\epsilon)v^{-2-q}$ and
$v(J_\epsilon)_v/J_\epsilon=k-p_v$.
Differentiating $H=J_\epsilon(v-D+E_{\rm pole}/(v-a))$ therefore gives~\eqref{one:slope}
with $a,D,E_{\rm pole}$ for $A,D_c,E$. Positivity of the force gives
$H/J_\epsilon> f K_q\,\epsilon F/J_\epsilon$ with the primitive $F$ of the corresponding row.
For $p_v<k$, the bounds~\eqref{one:bounds} follow with $A$ replaced by $a$.
The identity for $E_1(v)$ is checked for both signs of $\epsilon$ in
\cert{cert_07_one_direction.py} (\cert{verify_chart_identities}).
In the upper pair $p_v=\zeta(v)$. At \(f=0\) the slope bounds have opposite signs. If \(z\ge k\),
then \(t>z\ge k\) gives \(H_\omega(x)<0<H_\omega(y)\) immediately. It remains to compare the slopes for \(z<k\)
at \(f=1\).

\proofstep{5}{Relative-position bounds}
The height inequality \(\omega(x)\ge\omega(y)\) means \(K\) is at least the mean of \(v\) on \([x,y]\) with
respect to the density \((v-1)v^{\kappa-2}\). Define \(r=(K-x)/(y-K)\) and \(\Delta=1-x/y\).
\begin{itemize}
 \item For \(0<\kappa<1\), the ratio of \((v-1)v^{\kappa-2}\) to \((v-x)^{\kappa-1}\) is
 \((1-1/v)(1-x/v)^{1-\kappa}\), which increases strictly on \((x,y)\).
 Comparing with the mean of \((v-x)^{\kappa-1}\) gives \(K>(\kappa y+x)/(1+\kappa)\), i.e., \(r>\kappa\).
 \item For \(\kappa>1\), both \((v-1)v^{\kappa-2}\) and its ratio \((1-1/v)\) to \(v^{\kappa-1}\) increase
 strictly, yielding \(r\ge 1\) and \(1+r = (y-x)/(y-K) \ge (1+\kappa)\Delta\) (by comparison with the mean of
 \(v^{\kappa-1}\) on \([0,y]\)). Moreover,
 \begin{equation}\label{one:rdelta}
  x \le \frac{\kappa+1}{\kappa-1} \quad\Longrightarrow\quad r \ge \kappa\Delta \qquad (\kappa>1).
 \end{equation}
 Indeed, in units of \(x\) the density on \([1,Y]\) (\(Y=y/x\)) is \((s-1/x)s^{\kappa-2}\),
 whose mean increases with \(1/x\) by the ratio test; at \(1/x=(\kappa-1)/(\kappa+1)\),
 direct integration of \(M_0=\int_1^Y (s-1/x)s^{\kappa-2}\,\dd s\) and \(M_1=\int_1^Y s(s-1/x)s^{\kappa-2}\,\dd
 s\) gives \(Y(M_1-M_0)-\kappa(Y-1)(YM_0-M_1) = (Y-1)^2/(\kappa+1) > 0\), which rearranges to \(r>\kappa\Delta\).
\end{itemize}

\proofstep{6}{Verification of the slope order}
First suppose \(1<z<k\le t\). Then \(H_\omega(x)<0\). For \(0<\kappa<1\),
the lower bound \(E_1(y)\) at \(f=1\) is strictly positive because \(z>1>\kappa\) gives \(1-k+z=z-\kappa>0\).
For \(\kappa>1\), \(t\ge k\) means \(x\le k/\kappa = (\kappa+1)/\kappa < (\kappa+1)/(\kappa-1)\),
so \eqref{one:rdelta} gives \(y/(y-K)=(1+r)/\Delta \ge \kappa+1/\Delta\). Moreover, since \(H_x(x)\ge kx^{k-1}\),
\(\omega_x(x)=-(K-x)(x-1)x^{\kappa-2}\), and \(x/(K-x) > x/(y-x) = t(z-1)/(t-z)\), we obtain
\[
 H_\omega(x) \le -\frac{ktx}{K-x} < -\frac{kt^2(z-1)}{t-z} .
\]
Multiplying the resulting lower bound for \(E_1(y)-H_\omega(x)\) by \(t-z>0\) gives
\[
 4k(k-z)(1-k+z)(t-z) + \big[(k-1)(t-z)+z(t-1)\big](3z-2k)^2 + kt^2(z-1) .
\]
Setting \(a=z-1>0\), \(b=k-z>0\), \(c=t-k\ge 0\) and subtracting \(a(b-c)^2+2ac(a-b)^2\ge 0\) leaves a polynomial
whose nonzero coefficients are all positive integers (with surviving terms at \(c=0\)).

Now suppose \(1<z<t<k\). At \(f=1\), \(E_1(y)\ge E_1(x)\) reads
\[
 \frac{y}{y-K}(3z-2k)^2 + \frac{x}{K-x}(3t-2k)^2 \ge 4k(t-z)(2k-1-z-t) .
\]
If \(\kappa\le 1/2\), then \(2k-1-z-t = 2\kappa+1-z-t < 2\kappa-1 \le 0\), so the inequality holds trivially.
Assume therefore \(\kappa>1/2\), and set \(t=1+(2\kappa-1)a\), \(z=1+(2\kappa-1)b\),
so \(0<b<a\) and \(a+b<1\) (the latter whenever \(2k-1-z-t>0\)). Multiplying by
\((y-x)(z-1)(t-1)/(2\kappa-1)^3>0\) gives
\begin{equation}\label{one:highslope}
 (1+r)I + \left(1+\frac{1}{r}\right)J_* \ge L_*,
 \qquad
 \begin{aligned}
  X &= az, \quad I = X(1-3b)^2, \quad J_* = bt(1-3a)^2,\\
  L_* &= 4(1+\kappa)(a-b)^2(1-a-b).
 \end{aligned}
\end{equation}
For \(1/2<\kappa<1\), the difference \((1+r)I+(1+1/r)J_*-L_*\) is affine in \(\kappa\in[1/2,\min(r,1)]\) at fixed
\((a,b,r)\) (since \(r>\kappa\)). At \(\kappa=1/2\) (with \(r\ge 1/2\)),
the transformed polynomial coincides identically with the \(p=1/2, r\ge 1/2\) endpoint already certified in
Step~3 of Lemma~\ref{one:oppslopes}. At the upper endpoint \(\kappa=\min(r,1)\),
we test both branches \(r\le 1\) (putting \(\kappa=r=(1+2h)/(2(1+h))\) with \(h\ge 0\)) and \(r\ge 1\) (putting
\(\kappa=1\), \(r=1+h\) with \(h\ge 0\)) on the same five-triangle homogeneous barycentric cover of \(\{0\le b\le
a,\, a+b\le 1\}\); every nonzero integer coefficient is strictly positive.

For \(\kappa>1\), note that \(\Delta=(a-b)/X\). If \(a\le 1/4\), then \(1+r\ge(1+\kappa)\Delta\) reduces
\eqref{one:highslope} to
\[
 (1-3b)^2 - 4(a-b)(1-a-b) = (1-2a)^2 - 2b + 5b^2 \ge \frac{1}{4} - \frac{1}{5} > 0 .
\]
If \(a>1/4\), then \(t=1+(2\kappa-1)a > (\kappa+1)/2\), which implies \(x=t/(t-1)<(\kappa+1)/(\kappa-1)\); hence
\eqref{one:rdelta} gives \(r\ge r_0:=\kappa\Delta\). Setting \(h_*=\kappa(a-b)\) and
\(Q(r)=Ir^2+(I+J_*-L_*)r+J_*\), we have \(r\ge 1\) and
\[
\begin{aligned}
 X Q(r_0) &= (1-3b)^2 h_*^2 + (I+J_*-L_*)h_* + J_* X \ge 0,\\
 Q(r)-Q(r_0) &\ge (r-r_0)\big[2I + h_*(1-3b)^2 + J_* - L_*\big] \ge 0 .
\end{aligned}
\]
Setting \(\kappa=1+h\) (\(h\ge 0\)) on the same five-triangle homogeneous barycentric cover shows that both
\(XQ(r_0)\) and \(2I+h_*(1-3b)^2+J_*-L_*\) have only positive nonzero integer coefficients on all five triangles.
\certref{cert_07_one_direction.py}{verify_negative_index_slopes}{The reflected slope bounds on the five triangles
and the two-square decomposition for $\kappa>1$ and $1<z<k\le t$.}{The endpoint and large-index tests have
nonnegative coefficients. The two-square remainder is strictly positive even at $t=k$.}

This proves \eqref{one:highslope} and hence \(H_\omega(y)>H_\omega(x)\) by interpolation with \(f=0\). By Step~4,
every periodic orbit repels hyperbolically, establishing uniqueness.
\end{proof}

\subsubsection*{Negative upper residue at indices above one}

\begin{lemma}[A negative upper residue for \(q>1\)]\label{one:aboveres}
Under the normalized hypotheses, assume \(q>1\) and \(V<0\). If \(U\ge 0\), no periodic orbit surrounds the mark.
If \(U<0\), at most one periodic orbit surrounds the mark, and any such orbit repels hyperbolically.
\end{lemma}

\begin{proof}
\proofstep{1}{Only the lower pair is active}
For any periodic orbit, Lemma~\ref{one:secondary} gives \(w<K\). Now \(V<0\) means \(R(K)>0\),
whereas Lemma~\ref{geom:mechlemma} gives \(R<0\) on the closed projection above \(w\).
Hence the projection lies strictly below \(K\), only the lower pair is active,
and both of its pieces end at turns. Set \(\chi=q-1>0\), \(\Gamma=q(q+1)\), \(M=P^2\tau/\chi>1/(4\chi)\),
\(\nu=-P^2 V>0\), and
\[
 \Lambda(v) = -\Gamma F(v)v^\chi = \frac{\Gamma}{\chi} - \frac{(q+1)(1+K)}{v} + \frac{qK}{v^2},
 \qquad J(v) = \frac{v^{-\chi}}{K-v} .
\]
Then \eqref{one:twoform} takes the form
\begin{equation}\label{one:lowref}
 P^2 G(v) = v^{-\chi}\!\left(\Lambda(v) + M - \frac{\nu}{K-v} + \frac{P^2 U}{1-v}\right).
\end{equation}
In the projection of the assumed periodic disk, write \(0<x<1\) for the exterior position and \(1<y<K\) for the
interior position.

\proofstep{2}{Force order when \(U\ge 0\)}
Assume \(U\ge 0\). Since \(1\) is active, \(U>0\) and \(w>1\). We prove \(G(x)>G(y)\) at every equal-distance
pair \(0<x<1<y<K\) in this projection, which excludes any periodic orbit by Lemma~\ref{two:widthtest}(i) (with
roles interchanged). If \(J(x)\le J(y)\), this follows immediately from \(F(x)=F(y)\) and \eqref{one:lowref}.
Otherwise \(J(x)>J(y)\); define
\[
 b_* = \frac{xJ(x)-yJ(y)}{J(x)-J(y)},
 \qquad
 X = 1 - \frac{J(x)-J(y)}{J(x)/(1-x)+J(y)/(y-1)} .
\]
Then \(b_*<x<X<1\), so \(X\) also belongs to the projection and \(G(X)>0\) by Lemma~\ref{geom:mechlemma},
and \eqref{one:lowref} gives
\[
 \frac{P^2\big(G(x)-G(y)\big)}{J(x)-J(y)}
 = \frac{P^2 G(X)}{J(X)} + M(X-b_*) - (K-X)\Lambda(X) .
\]
Since \(M>1/(4\chi)\), it suffices to show \((K-X)\Lambda(X) \le (X-b_*)/(4\chi)\).
We may assume \(\Lambda(X)>0\) (else this is trivial), which gives \(F(x)<F(X)<0\) and hence
\(\Lambda(x),\Lambda(y)>0\). Write \(D_\Lambda(v)=(K-v)\Lambda(v)\). Since \(J(x)D_\Lambda(x)=J(y)D_\Lambda(y)\),
\(b_*\) is the zero of the secant of \(D_\Lambda\) through \(x,y\); moreover, \(X-b_* = (X-x)(y-X)/(1-X)\).
Putting \(A=1/x\), \(B=1/y\), \(S=A+B\), \(T=AB\), and \(u=1/X\), divided differences give
\[
 \frac{D_\Lambda(X)}{X-b_*} = D_\Lambda[x,y] - (1-X)D_\Lambda[x,y,X]
 = -\frac{\Gamma}{\chi} + uKT\big[P + (P-q(u+S))K\big] .
\]
Because \(\Gamma/\chi + 1/(4\chi) = P^2/(4\chi)\), the required inequality \((K-X)\Lambda(X)\le(X-b_*)/(4\chi)\)
becomes
\[
 E := 1 - \frac{4\chi uKT\big[P+(P-q(u+S))K\big]}{P^2} \ge 0 .
\]

\proofstep{3}{Proof of the reciprocal-position mean inequality \(E\ge 0\)}
Write \(d_n = A^n-B^n\), \(z=d_{\chi+1}/d_\chi\), and \(S_0=d_{\chi+2}/d_{\chi+1}\).
Then \(S_0 = S - T/z < z\) since \(d_{\chi+1}^2 - d_{\chi+2}d_\chi = T^\chi(A-B)^2 > 0\).
The condition \(J(x)>J(y)\) becomes \(C_*:=KT/z > 1\). Equal distances \(F(x)=F(y)\) state that the mean of \(v\)
on \([B,A]\) in density \(v^{\chi-1}(Kv-1)\) equals \(1\); hence in density \(v^{\chi-1}\) the mean is strictly
less than \(1\), so we write \(\chi z/q = 1/(1+c)\) with \(c>0\), while in density \(v^\chi\) the mean is
\(qS_0/(q+1)\). Expanding \(F(x)=F(y)\) gives \(qS_0/(q+1) = 1 - c/K\).
Since \(S=S_0+C_*/K\) and \(qS_0/(q+1)>S/2\) because the density \(v^\chi\) increases,
we have \(C_*/K < \chi S_0/(q+1) = \chi(1-c/K)/q\), hence \(1 < C_* < \chi(K-c)/q\).
Setting \(a=q(C_*-1)>0\) and \(\ell=\chi(K-c)-q=a+b\) with \(b>0\) yields
\[
\begin{aligned}
 C_* &= 1 + \frac{a}{q}, \qquad K = \frac{q+\ell}{\chi} + c, \qquad z = \frac{q}{\chi(1+c)},\\
 S_0 &= \frac{(q+1)(q+\ell)}{q\chi K}, \qquad S = S_0 + \frac{C_*}{K}, \qquad T = \frac{zC_*}{K},\\
 V_0 &= z(C_*-1) - T\big(K(S-z)-1\big), \qquad u = 1 + \frac{(S-T-1)z(C_*-1)}{V_0},
\end{aligned}
\]
where the inequality \(S_0<z\) takes the form
\[
 0 < c < \frac{q+\ell}{\chi\big(q+(q+1)\ell\big)} .
\]
To verify \(V_0>0\) before clearing denominators, note that \(A>1>B>1/K\) gives \(L_0:=(KA-1)(KB-1)/d_\chi > 0\),
\(J(x)=A^{\chi+1}/(KA-1)\), and \(J(y)=B^{\chi+1}/(KB-1)\). Using \(Td_{\chi-1}=Sd_\chi-d_{\chi+1}\),
direct subtraction gives \(L_0(J(x)-J(y)) = KT-z = z(C_*-1)\) and \(L_0(BJ(x)-AJ(y)) = T(K(S-z)-1)\); subtracting
the second from the first yields
\begin{equation}\label{one:Vsign}
 V_0 = L_0\big[(1-B)J(x) + (A-1)J(y)\big] > 0,
\end{equation}
which also confirms the formula for \(u-1 = (A-1)(1-B)(J(x)-J(y))/\big((1-B)J(x)+(A-1)J(y)\big)\).

Writing \(V_0=N_V/D_V\) and \(E=N_E/D_E\) as reduced rational functions in \((\chi,a,b,c)\),
every nonzero coefficient of \(D_V\) is positive, so \eqref{one:Vsign} gives \(N_V>0\) on all admissible pairs.
The reduced denominator is \(D_E=(P N_V)^2>0\), and at \(b=0\) the numerator is a perfect square:
\[
 N_E\big|_{b=0} = q^2(1+a-\chi c)^2\big(2a^2 + ac\chi P + 2a\chi + a - q\big)^2 \ge 0 .
\]
Substituting \(c = \frac{q+\ell}{\chi(q+(q+1)\ell)}\frac{w}{1+w}\) (\(w>0\)) and clearing the positive
denominator to full degree in \(c\), the \(b=0\) part remains nonnegative by the square; in the remainder,
substituting \(a=s/(2+2s)\) (for \(0<a<1/2\)) and \(a=(1+s)/2\) (for \(a>1/2\)) and clearing positive
denominators yields polynomials with \(2921\) and \(2195\) nonzero coefficients,
all strictly positive (continuity covers \(a=1/2\)).
\certref{cert_07_one_direction.py}{verify_above_one_mean}{The reciprocal-position formulas with $V_0>0$
from~\eqref{one:Vsign} and the stated bound on $c$.}{The denominator of $E$, the coefficient signs of $D_V$,
the square at $b=0$ and the positive coefficients of both transformed remainders.}
This proves \(E\ge 0\) and excludes periodic orbits when \(U\ge 0\).

\proofstep{4}{Reduction to slope order when \(U<0\)}
Now assume \(U<0\), so \(w<1\) and \(G_i>0\). Initially \(G_e<0<G_i\) and \(X_e>X_i\).
To apply \eqref{one:width} with exterior and interior interchanged (Lemma~\ref{two:widthtest}(ii)), we prove
\begin{equation}\label{one:lowrule}
 \omega_i \ge \omega_e \quad\text{and}\quad G_e,G_i > 0
 \quad\Longrightarrow\quad G_e' > \max(0, G_i'),
\end{equation}
together with \(G_e'>0\) wherever \(G_e>0\). Set \(u_0=-P^2 U>0\) and \(w_v=v/(K-v)\).
Direct differentiation of \eqref{one:lowref} gives
\[
 P^2 G' = \Gamma + \frac{v^2}{(1-v)(K-v)}Q(v),
 \qquad
 Q(v) = \chi M - \frac{\nu(\chi-w_v)}{K-v} - u_0\,\frac{\chi-v/(1-v)}{1-v} .
\]
Whenever \(w_v\ge\chi\), we have \(Q(v)>\chi M>1/4\): indeed, for \(v<1\) we have \(v/(1-v)>w_v\ge\chi\) so the
\(\nu\)-term is nonnegative and the \(u_0\)-term is positive, while for \(v>1\) the term
\(-u_0(\chi-v/(1-v))/(1-v) = u_0(\chi+v/(v-1))/(v-1)\) is positive regardless of \(w_v\).
Whenever \(w_v<\chi\) and \(G(v)>0\), using \((\chi-v/(1-v))/(1-v) < (\chi-w_v)/(1-v)\) on both sides together
with \eqref{one:lowref} gives
\[
 Q(v) > w_v M - (\chi-w_v)\Lambda(v) \ge \frac{w_v}{4\chi} - (\chi-w_v)\Lambda(v) .
\]
Substituting into \(P^2 G'\) yields \(P^2 G_e' > L(x)\) (for \(w_x<\chi\)) and \(P^2 G_i' < L(y)\) (for
\(w_y<\chi\)), where
\[
 L(v) = \Gamma - (\chi-w_v)(q-w_v) + \frac{v}{\chi(1-v)}\!\left(\frac{3w_v}{2}-\chi\right)^{\!2} .
\]
In particular, \(P^2 G_e' > \Gamma - \chi q = 2q > 0\) wherever \(G_e>0\),
and \(P^2 G_i' < \Gamma\) wherever \(G_i>0\). If \(w_x\ge\chi\) or \(\Lambda(x)\le 0\),
then \(Q(x)>0\) gives \(P^2 G_e'>\Gamma>P^2 G_i'\); we may therefore restrict to \(w_x<\chi\) and \(\Lambda(x)>0\).

\proofstep{5}{Verification of the slope comparison}
Set \(t=w_x/\chi\in(0,1)\), \(z=w_y/\chi>t\), \(h_x=1/x-1>0\), \(h_y=1-1/y>0\), \(r=h_x/h_y>0\),
\(A=t(1+\chi z)\), and \(B=z(1+\chi t)\). Then \(x/y=A/B\) and \(Ah_x+Bh_y=z-t\).
Because \(\omega_i\ge\omega_e\) means \(F(x)\ge F(y)\) and \(v^{-\chi}\) is convex,
\[
 0 < \Lambda(x) \le \left(\frac{x}{y}\right)^{\!\chi}\Lambda(y)
 < \frac{B}{B+\chi(z-t)}\Lambda(y) .
\]
Expressing \(\Lambda\) in the new variables gives
\[
 \chi\Lambda(x) = 2 - \frac{1}{t} + \frac{1+\chi(1-t)}{t}h_x,
 \qquad
 \chi\Lambda(y) = 2 - \frac{1}{z} - \frac{1+\chi(1-z)}{z}h_y,
\]
and the strict inequality above rearranges (as checked in \cert{cert_07_one_direction.py},
\cert{verify_above_one_slopes}) to
\[
 0 < \frac{q(z-t)h_y}{t}\big[1+\chi t - r\big(1+\chi(1-t)\big)\big],
 \qquad\text{hence}\qquad
 0 < r < \frac{1+\chi t}{1+\chi(1-t)} .
\]
Set \(I=(1-3t/2)^2\), and define
\[
 (J,H) =
 \begin{cases}
  \big((1-3z/2)^2,\; (z-t)(1+\chi(2-z-t))\big), & z\le 1,\\[2pt]
  \big(z/4,\; (1-t)(1+\chi(1-t))\big), & z\ge 1 .
 \end{cases}
\]
Using \(L(x),L(y)\) for \(z\le 1\) and \(Q(y)>1/4\) for \(z\ge 1\), the lower bound for \(P^2(G_e'-G_i')\) equals
\(\chi(I/h_x+J/h_y-H)\), whose nonnegativity is equivalent to
\[
 (Ar+B)(I+rJ) \ge r(z-t)H .
\]
For \(3/5\le t<z\le 1\), note \(Ar+B\ge(1+r)t(1+\chi t)\) and \((1+r)(I+rJ)\ge \tfrac{9}{4}r(z-t)^2\) by Cauchy's
inequality, reducing the claim to \(9t(1+\chi t)\ge 4(1+2\chi-2\chi t)\),
which already holds at \(t=3/5\) (where \(27/5+(81/25)\chi > 4+(16/5)\chi\)).

On the complementary domain, write \(r=\frac{1+\chi t}{(1+\chi(1-t))(1+c)}\) (\(c>0\)) and cover it by \(27\) regions:
\begin{itemize}
 \item the open triangle \(0<t<z<2/3\), parametrized by \(t=\frac{2a}{3(1+a+b)}\), \(z=\frac{2(a+b)}{3(1+a+b)}\);
 \item a \(4\times 4\) grid of equal rectangles on \([0,3/5]\times[2/3,1]\);
 \item the strip \([2/3,1]\times[1,\infty)\);
 \item a \(3\times 3\) grid on \([0,2/3]\times[1,\infty)\) splitting the first factor at \(1/4,1/2\) and the
 second at \(3/2,2\).
\end{itemize}
Parametrizing each finite interval \((l,h)\) by \((l+hs)/(1+s)\) and each infinite interval \((l,\infty)\) by
\(l+s\) with independent positive variables, every coordinate denominator is positive and all \(27\) reduced
numerators (totaling \(6748\) nonzero coefficients) and denominators have strictly positive coefficients;
continuity covers all shared boundaries.
\certref{cert_07_one_direction.py}{verify_above_one_slopes}{The reciprocal-distance substitution,
the two formulas for $J,H$ and the 27 regions above.}{The elimination identity holds.
The coordinate denominators and the reduced numerator and denominator of the comparison have positive
coefficients in each open region.}

Together with the strict inequalities in \(Q\), this proves \eqref{one:lowrule}.
By Lemma~\ref{two:widthtest}(ii) with exterior and interior interchanged,
every periodic orbit repels hyperbolically, yielding uniqueness.
\end{proof}

\subsubsection*{Assembly for two positive damping zeros at non-unit indices}

\begin{proposition}[Two positive damping zeros at the remaining indices]\label{one:twopos}
Let \(q\in(-\infty,0)\cup(1,\infty)\setminus\{-1,-1/2\}\), and suppose in \eqref{geom:field} that \(b>0\),
\(b^2<4(q-1)C\), \(d>0\), and \(Pg>0\). Then in \(y>0\), at most two distinct limit cycles can surround the
same strong mark.
\end{proposition}

\begin{proof}
If no periodic orbit surrounds the mark, the bound holds trivially. Suppose a periodic orbit exists.
By Lemma~\ref{geom:mechlemma} and zero flux in the density \(y^{-1-2q}\),
the quadratic \(yh_b=-by^2+dy-Pg\) takes both signs on the disk projection in \(y>0\). Since \(b>0\), \(d>0\),
and \(Pg>0\), this forces \(d^2>4bPg\) and two distinct positive damping zeros.
Rescaling as in \eqref{one:twoform} brings the field into the normalized hypotheses of this subsection.

The five cases in the table below are disjoint and exhaustive, and in every case the cited lemma proves that at
most two distinct periodic orbits surround the mark.
\begin{center}
\begin{tabular}{llll}
\toprule
Index & Primary zero & Secondary residue & Reference\\
\midrule
\(q>1\) & \(1\) & \(V\ge 0\) & Lemma~\ref{one:large}\\
\(q>1\) & \(1\) & \(V<0\) & Lemma~\ref{one:aboveres}\\
\(q<-1\) & \(K\) & \(U>0\) & Lemma~\ref{one:large}\\
\(-1<q<0\) & \(K\) & \(U>0\) & Lemma~\ref{one:small}\\
\(q<0\) & \(K\) & \(U\le 0\) & Lemma~\ref{one:negres}\\
\bottomrule
\end{tabular}
\end{center}
This completes the proof.
\end{proof}


\section{Positive-definite determinant: saddle charts and the middle gate}\label{sec:posdef_middle}

When the Jacobian determinant \(\det DQ\) is positive definite and the angular cubic \(\det(z,Q(z))\) has three
simple real projective zeros, the projective line at infinity carries two saddles separated by a single node
\cite{Markus,Reyn,Artes}. Aligning any one of these three directions with the vertical axis puts the field into
the common form \eqref{pos:frame}, where the zero-divergence line carries a damping polynomial \(N\) and a
corrected restoring polynomial \(Q_*\).

Sections~\ref{sec:posdef_middle} and~\ref{sec:posdef_ratios} combine all three charts to isolate the sole
surviving configuration for a putative nest of four hyperbolic cycles around one focus.
After the generic reduction to unequal absolute saddle ratios \(m>n>0\),
we begin in the chart of the larger saddle, where the leading coefficient \(U\) of \(Q_*\) is positive.
After setting up the chart reduction (Lemma~\ref{pos:chartlemma}), we prove a two-side exclusion and slope test
(Lemma~\ref{pos:two}, compare \cite{ZhangPG,Zegeling}), record the root-transfer identities to the middle node
and smaller saddle charts (Lemma~\ref{pos:transfer}), and derive an angular-wall projection bound in the middle
chart (Lemma~\ref{pos:walllemma}). Proposition~\ref{intro:dist} also uses Lemma~\ref{pos:two} to compare the two
nests.

The second half of the section proves the middle-chart exclusion (Proposition~\ref{pos:middle}).
An attracting focus in the middle node chart with \(q>1\) and \(g,\lambda>0\) cannot be surrounded by four
hyperbolic limit cycles. Because passing from the larger saddle to the middle chart reverses time,
this rules out the repelling-focus branch with opposite corrected roots,
leaving only the attracting-focus branch treated in Section~\ref{sec:posdef_ratios} and the branch with two
positive corrected roots that transfers to the smaller saddle.

\subsection{Saddle and node charts and changes of direction}\label{subsec:posdef_charts}

In~\eqref{pos:frame}, \(x\) is the transverse position and \(y\) the complementary coordinate.
This convention also applies in Section~\ref{sec:posdef_ratios} until we return to~\eqref{geom:field}
or~\eqref{pos:target}. In the chart formulas \(P\) is the nullcline polynomial,
\(Q_*\) is the corrected polynomial, and \(H\) is the correction profile.
We write \(\det DQ\) for the Jacobian determinant of the homogeneous quadratic part.
Each chart has its own \(q\) and affine slope \(\gamma=q(1+q)/(1+2q)^2\). The labels \(L,R\) refer to position.
In the three-direction case the chart parameters and times are as follows
(Lemmas~\ref{pos:chartlemma} and~\ref{pos:transfer}).
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Vertical direction & Exponent $q$ & Sign of $U$ & Time relative to the larger saddle\\
\midrule
Larger saddle & $1/(1+m)$ & $+$ & Forward\\
Middle node & $1+h,\ h=mn/(m+n)$ & $+$ & Reversed\\
Smaller saddle & $1/(1+n)$ & $-$ & Reversed\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}[The two forces and the return in a saddle or node chart]\label{pos:chartlemma}
\emph{Algebra in a fixed chart.} Consider the planar quadratic system
\begin{equation}\label{pos:frame}
 \dot x = g + xy, \qquad
 \dot y = a_0 + a_1 x - x^2 + (b_0 + \lambda x) y + q y^2.
\end{equation}
Take \(q > 0\), \(q \ne 1\), \(k = 1 - q\), \(c = 1 + 2q\), and set
\[
 \gamma = \frac{q(1+q)}{c^2}, \qquad U = 1 - \frac{\gamma \lambda^2}{k}.
\]
Let \(\bar P, \bar R\) denote the two velocity components \((\dot x, \dot y)\) restricted to the zero-divergence
line \(cy = -b_0 - \lambda x\), and set
\[
 N = cg - b_0 x - \lambda x^2, \qquad
 Q_* = \frac{(1+q)\lambda}{kc}\,\bar P - \bar R.
\]
Then \(\bar P = N/c\), and the leading and linear coefficients of \(Q_*\) as a polynomial in \(x\) are \(U\) and
\((1+q)(1-2q)\lambda b_0/(kc^2) - a_1\), respectively. On the nullcline \(\dot x = 0\) let \(P(x) = -x^2 \dot
y\). Then
\begin{equation}\label{pos:correction}
 P = x^2 Q_* + \gamma\left[-\frac{\lambda x^2}{k} + \frac{b_0 x}{q} - \frac{cg}{1+q}\right] N.
\end{equation}
For \(x > 0\), the mechanical velocity is \(v = x^{-q}(y + g/x)\), and the clock \(\dd s = x^{1+q}\,\dd t\) yields
\[
 x_s = v, \qquad v_s = -x^{-2-q} N v - x^{-3-2q} P.
\]

\emph{Choice of chart for three real directions.}
Every planar quadratic field with positive-definite \(\det DQ\) and three simple real angular directions admits
the form~\eqref{pos:frame}. On the projective line at infinity there are two saddles and one node.
If the absolute ratios of tangential to normal eigenvalues at the two saddles are \(m > n > 0\),
taking the saddle with ratio \(m\) vertically yields
\[
 q = \frac{1}{1+m}, \qquad
 |\lambda| = \frac{2k + n}{\sqrt{k + n}}, \qquad
 U = \frac{(1+m)^2 (m-n)(mn + m + 2n)}{m(m+3)^2 (mn + m + n)} > 0.
\]
Taking the other saddle vertically exchanges \(m\) and \(n\) and yields \(U < 0\).
These chart parameters depend only on the homogeneous quadratic part \(Q\).

\emph{Flights with opposite damping roots.}
Return to~\eqref{pos:frame} with \(q>0\), \(q\ne1\), and assume \(\lambda,g>0\) and \(U\ne0\).
These assertions apply regardless of the number of angular directions.
Denote the roots of \(N\) by \(a > 0\) and \(-d < 0\). Set \(A = a/d\), \(z = x/d\), and
\[
 D_0(z) = (z - A)(1 + z), \qquad C_0(z) = \frac{Q_*(dz)}{U d^2}.
\]
Normalize speed by \(\lambda d^k\). Measuring height from the damping root \(z = A\) on the left wing \(L\) (\(0
< z < A\)) and right wing \(R\) (\(z > A\)), define
\begin{equation}\label{pos:profile}
\begin{aligned}
 F(z) &= -\frac{z^k}{k} + \frac{1-A}{q}\,z^{-q} - \frac{A}{1+q}\,z^{-1-q}, \\
 \omega &= F(A) - F(z), \qquad \omega_z = D_0(z)\,z^{-2-q}, \\
 W &= -\gamma F + u H, \qquad u = \frac{U}{\lambda^2}, \qquad
 H = \frac{z^k C_0(z)}{D_0(z)}.
\end{aligned}
\end{equation}
On each wing, the height satisfies \(\omega_{\tau\tau} + \omega_\tau + W = 0\). Write \(M_L,
M_R\) for the two maps from launch energy to returned energy at \(\omega = 0\).
On the decreasing crossing of \(x = a\), in outward launch energy, the forward return near each periodic match in
\(x > 0\) is \(M_R^{-1} \circ M_L\). The sign of the trace at the enclosed equilibrium is \(-\sgn P(a)\).
In the \(z\)-projection of every periodic orbit in \(x > 0\), there exist paired positions \(l < A < r\) of equal
height \(\omega(l) = \omega(r)\) such that
\begin{equation}\label{pos:pair}
 \int_l^r z^{-1-2q} C_0(z)\,\dd z = 0.
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{1}{Choice of vertical direction and homogeneous invariants}
Given three simple real angular directions, place any one of them vertically.
The first homogeneous component takes the form \(x(b_* x + c_* y)\), where \(c_* \ne 0\) because \(\det DQ\) is
positive definite along the vertical axis. Replacing the second coordinate by \(b_* x + c_* y\) reduces the first
homogeneous component to \(xy\). Positive definiteness of \(\det DQ\) along the two coordinate axes then forces
the coefficients of \(x^2\) and \(y^2\) in the second homogeneous component to be strictly negative and strictly
positive, respectively. Scaling \(x\) and translating both coordinates brings the field into the
form~\eqref{pos:frame}.

To classify the equilibria at infinity, pass to the Poincar\'e coordinates \(\hat u = x/y\),
\(\hat v = 1/y\) and divide the velocities by \(y\). Along the equator \(\hat v = 0\),
the tangential component is \(\hat u(1 - q - \lambda \hat u + \hat u^2)\), and the normal eigenvalue at any root \(\hat u\) is \(-(q
+ \lambda \hat u - \hat u^2)\), which equals \(-q\) at \(\hat u = 0\) and \(-1\) at each nonzero root.
Simplicity of the three real angular directions ensures \(q \ne 1\). Ordering the three roots in increasing
\(\hat u\), the tangential eigenvalues have successive signs \(+, -, +\), while all three normal eigenvalues are
negative; consequently the outer two directions are saddles and the middle direction is a node.

If the vertical saddle (\(\hat u = 0\)) has eigenvalue ratio \(-m\), then \(m = (1 - q)/q\), so \(q = 1/(1 + m)\).
At the other saddle root \(\hat u \ne 0\), the relation \(\hat u^2 - \lambda \hat u + k = 0\) gives a tangential-to-normal ratio
of magnitude \(n = \hat u(2\hat u - \lambda) = \hat u^2 - k > 0\). Hence \(\hat u^2 = k + n\) and \(\lambda \hat u = \hat u^2 + k = 2k + n\),
yielding \(|\lambda| = (2k + n)/\sqrt{k + n}\). Substituting \(q = 1/(1 + m)\) and \(\lambda^2 = (2k + n)^2/(k +
n)\) into \(U = 1 - \gamma \lambda^2/k\) gives the stated rational formula for \(U\),
which is strictly positive when \(m > n > 0\) and strictly negative when \(m\) and \(n\) are interchanged.
Since \(m\) and \(n\) are projective invariants of \(Q\), all three chart parameters \(q, |\lambda|,
U\) depend solely on \(Q\).

\proofstep{2}{Profiles, mechanical equation, and physical return}
Evaluating \(\dot x, \dot y\) on \(cy = -b_0 - \lambda x\) gives \(\bar P = N/c\) and the stated leading and
linear coefficients of \(Q_*\). Evaluating at \(y = -g/x\) gives~\eqref{pos:correction},
and differentiating \(v = x^{-q}(y + g/x)\) with respect to \(\dd s = x^{1+q}\,\dd t\) yields \(x_s = v\) and
\(v_s = -x^{-2-q} N v - x^{-3-2q} P\).

Now assume \(\lambda, g > 0\) and \(U \ne 0\). Then \(N(x) = -\lambda(x - a)(x + d)\) has opposite-sign roots \(a
> 0\) and \(-d < 0\). Setting \(z = x/d\), \(v_* = v/(\lambda d^k)\),
and \(\dd s_* = \lambda d^{-q}\,\dd s\) gives \(z_{s_*} = v_*\) and
\[
 (v_*)_{s_*} = \omega_z v_* - \frac{P(dz)}{\lambda^2 d^4 z^{3+2q}}.
\]
By~\eqref{pos:correction}, the final quotient equals \(\omega_z W\), where \(W = -\gamma F + u H\) is given
by~\eqref{pos:profile}. In the clock \(\dd\tau = -\omega_z\,\dd s_*\) we obtain \(\omega_\tau = -v_*\) and
\(\omega_{\tau\tau} + \omega_\tau + W = 0\). Because \(\omega_z < 0\) on \(L\) (\(z < A\)) and \(\omega_z > 0\)
on \(R\) (\(z > A\)), the clock \(\tau\) runs forward in physical time on \(L\) and backward on \(R\).

On any common open interval \(J\) of regular launches, set \(\mathcal D_{LR} = M_L - M_R\); launch energy
increases outward from the zero-speed point \((a,-g/a)\) of the section.
For \(E \in J\) with \(M_L(E) \in M_R(J)\), the forward return map on the decreasing crossing of \(x = a\) is
\(M_R^{-1} \circ M_L\), with forward displacement \(D(E)=M_R^{-1}(M_L(E))-E\).
Thus \(\mathcal D_{LR}(E)=M_R(E+D(E))-M_R(E)\), so the ordered difference and \(D\) have the same sign and
vanishing order at a match. Reversing time interchanges \(L\) and \(R\).
Since \(M_j' = e^{-t_j} > 0\) by Lemma~\ref{flight:energy}, both return expressions are valid near every periodic
match. At \(z = A\), the height \(\omega\) has a nondegenerate minimum,
so each branch \(z(\omega)\) is analytic in \(\sqrt{\omega}\) and \(W\) has at most a simple pole in
\(\sqrt{\omega}\); all launch derivatives at nonzero section speeds therefore follow from Lemma~\ref{flight:regular}.

\proofstep{3}{Trace sign, paired integral, and height differentiation rules}
Evaluating \(\diver X = (b_0 + \lambda x) + (1 + 2q) y\) along the nullcline \(y = -g/x\) gives \(-N(x)/x\),
whose sign on \(x > 0\) is \(\sgn(x - a)\). By \eqref{geom:mech}, the damping coefficient changes sign on the
projection of every periodic disk, so the damping point \((a, -g/a)\) lies in its interior by
Lemma~\ref{geom:disk}. By the restoring-sign property of Lemma~\ref{geom:mechlemma},
the trace at the enclosed equilibrium and \(P(a)\) have opposite signs and vanish simultaneously.

By Lemma~\ref{geom:pair}, the \(z\)-projection of any periodic orbit contains two distinct points \(l,
r\) with equal damping and restoring primitives. Strict monotonicity of \(\omega\) on each wing forces \(l < A <
r\). The common affine part \(-\gamma F\) of \(W\) contributes only an endpoint difference of \(\gamma F^2/2\) to
the restoring integral, which vanishes since \(F(l) = F(r)\). Because \(H \omega_z = z^{-1-2q} C_0(z)\) and \(u
\ne 0\), this proves~\eqref{pos:pair}.

Finally, from \(\omega_z = (z - A)(1 + z) z^{-2-q}\) in~\eqref{pos:profile}, for any smooth functions \(Y(z),
f(z)\) on either wing we have the two differentiation rules
\[
 (z^k Y)_\omega = \frac{z^2 (k Y + z Y_z)}{(z - A)(1 + z)}, \qquad
 \frac{f_{\omega\omega}}{z_\omega^2} = f_{zz} + \left(\frac{2+q}{z} - \frac{1}{z-A} - \frac{1}{1+z}\right) f_z.
\]
The first removes the fractional power \(z^k\) from the height derivative,
while the second preserves the sign of the height curvature on each wing.
\certref{cert_08_posdef_middle.py}{verify_chart_identities}
{\eqref{pos:frame}, the definitions of \(v,N,Q_*\) and the saddle formulas for \(q,\lambda^2\).}
{Restriction and differentiation give \(c\bar P=N\), the quadratic and linear coefficients of \(Q_*\),
the velocity reduction, \eqref{pos:correction}, and the factorization of \(U\) in \(m,n\).}
\end{proof}

When both half-planes \(x > 0\) and \(x < 0\) contain limit cycles, the uniqueness conclusion of the next lemma
is a special case of the two-nest distribution theorem \cite{ZhangPG,Zegeling}.
We require in addition a sharpened slope criterion that enforces a strict multiplier sign in \(x > 0\) even when
\(x < 0\) contains no periodic orbit.

\begin{lemma}[Cycles on both sides of the transverse line]\label{pos:two}
In~\eqref{pos:frame}, let \(0 < q < 1\) and \(g, \lambda, U > 0\). If both half-planes \(x > 0\) and \(x < 0\)
contain periodic orbits, then at least one half-plane contains a unique periodic orbit, and that orbit is hyperbolic.

More generally, if \(C_0(z) = (z - \rho)(z + S)\) with \(S > 0\) and
\[
 \rho > A, \qquad S - 1 \le \max\!\left(\rho - A, \frac{k(A - 1)}{q}\right),
\]
then every periodic orbit in \(x > 0\) is hyperbolic attracting, and consequently there is at most one.
\end{lemma}

\begin{proof}
\proofstep{1}{Factorization of the correction profile and the case \(\delta_S \le 0\)}
For the second assertion, set \(\delta_\rho = \rho - A > 0\) and \(\delta_S = S - 1\), so that
\[
 H(z) = z^k \Psi(z), \qquad
 \Psi(z) = \left(1 + \frac{\delta_S}{1 + z}\right)\left(1 - \frac{\delta_\rho}{z - A}\right).
\]
On the left wing \(0 < z < A\) we always have \(H_L > 0\), whereas on the right wing \(H_R \le 0\) for \(A < z
\le \rho\).

If \(\delta_S \le 0\), then both factors of \(\Psi\) are positive and nondecreasing on \((0, A)\) and on \((\rho,
\infty)\). Hence \(H_L\) decreases strictly in height \(\omega\) (as \(z\) decreases),
while \(H_R\) increases strictly in \(\omega\) for \(z > \rho\). Since the common term \(-\gamma F\) is affine in
height with slope \(\gamma < 1/4\), the difference \(W_L - W_R\) crosses zero at most once, downwards,
and \(W_L' < \gamma < 1/4\) everywhere on \(L\).

\proofstep{2}{The case \(\delta_S > 0\) with \(A \le 1\)}
Assume \(\delta_S > 0\). If \(\delta_S \le \delta_\rho\) (as required by hypothesis when \(A \le 1\)),
then on \(z > \rho\) we have
\[
 \frac{\Psi_z}{\Psi} = \frac{\delta_\rho}{(z - A)(z - \rho)} - \frac{\delta_S}{(1 + z)(1 + z + \delta_S)} > 0,
\]
so \(\Psi\) increases strictly to \(1\) on \((\rho, \infty)\). When \(A \le 1\),
the same inequality holds on \((0, A)\) because \(0 < A - z < 1 + z\) and the map \((s,
\delta) \mapsto \delta / [s(s + \delta)]\) increases in \(\delta > 0\) and decreases in \(s > 0\).
Hence \(H_L\) again decreases strictly in height, \(H_R\) increases strictly past \(\rho\),
and the same crossing and slope properties follow.

\proofstep{3}{The case \(\delta_S > 0\) with \(A > 1\)}
Now suppose \(\delta_S > 0\) and \(A > 1\). Then \(-F(z) > 0\) for all \(z > 0\). Put
\[
 B(z) = \frac{H(z)}{-k F(z)} = \frac{\Psi(z)}{1 + r(z)}, \qquad
 r(z) = \frac{k(A - 1)}{qz} + \frac{kA}{(1 + q) z^2} > 0.
\]
On the left wing, \(B > 0\), and wherever \(B \le 1\) the bound \(\Psi \le 1 + r\) combined with \(1 -
\delta_\rho/(z - A) > 1\) forces \(\delta_S/(1 + z) < r(z)\). Consequently,
\[
 \frac{\dd}{\dd z} \log\!\left(1 + \frac{\delta_S}{1 + z}\right)
  = -\frac{\delta_S}{(1 + z)(1 + z + \delta_S)}
  > -\frac{r}{z(1 + r)}
  \ge \frac{\dd}{\dd z} \log(1 + r),
\]
where the last inequality uses \(z r_z \le -r\). Because \(1 - \delta_\rho/(z - A)\) increases in \(z\) on \((0,
A)\), it follows that \(B_L\) decreases strictly in height whenever \(B_L \le 1\).

On \(z > \rho\), we have \(0 < B_R < 1\) and \(B_R\) increases strictly with \(z\): when \(\delta_S \le
\delta_\rho\) this follows from Step~2 since \(\Psi\) increases and \(1 + r\) decreases; when \(\delta_S \le k(A
- 1)/q\), we have \(\delta_S/(1 + z) < k(A - 1)/(qz) < r(z)\) throughout \(z > \rho\),
so the same logarithmic derivative estimate applies.

Since \(W = -F(\gamma + uk B)\) with \(-F > 0\) and \(uk > 0\), any equality \(W_L = W_R\) occurs at \(z_R >
\rho\) with \(B_L = B_R < 1\) and is therefore a strict downward crossing of \(W_L - W_R\).
Past any crossing at height \(b\), the left ratio \(B_L\) remains strictly below \(1\) and strictly decreasing, so
\[
 \frac{W_L(\omega)}{\omega} = \bigl(\gamma + uk B_L(\omega)\bigr)\!\left(1 - \frac{F(A)}{\omega}\right)
\]
is positive and strictly decreasing (as \(F(A) < 0\)). Thus \(W_L(\omega)/(\omega - b)\) is also strictly
decreasing for \(\omega > b\), so \(W_L(b+\mu(v-b))/\mu<W_L(v)<W_R(v)\) for \(v>b\) on the common projection and
\(\mu>1\) scaling the remaining right height to the left. This is the dilation test of Lemma~\ref{flight:duration}.

\proofstep{4}{Duration comparison and the two-side corollary}
In every case of Steps~1--3, a periodic match requires the downward switch of \(W_L - W_R\) by
Lemma~\ref{flight:area}, and Lemma~\ref{flight:duration} yields \(t_L > t_R\). By Lemma~\ref{flight:energy},
\((M_L - M_R)' = e^{-t_L} - e^{-t_R} < 0\) at every match, so every periodic orbit in \(x > 0\) is hyperbolic
attracting. Since all periodic disks in \(x > 0\) are nested around the common damping point \((a, -g/a)\),
the return displacement between two such orbits would be negative just outside the inner
one and positive just inside the outer one. By Lemma~\ref{geom:disk} it would have an
intervening zero without the strict downward crossing, a contradiction.

Finally, suppose both \(x > 0\) and \(x < 0\) contain periodic orbits. Negating both coordinates \((x,
y) \mapsto (-x, -y)\) and reversing time preserves \(g, q, \lambda, U\) and replaces \(Q_*(x)\) by \(Q_*(-x)\).
Applying~\eqref{pos:pair} on both half-planes shows that \(C_0(z)\) has one positive root and one negative root,
so \(C_0(z) = (z - \rho)(z + S)\) with \(\rho, S > 0\). Passing to the opposite half-plane transforms \((A, \rho,
S)\) to \((1/A, S/A, \rho/A)\), which interchanges \(\delta_\rho\) and \(\delta_S\) up to the common positive
factor \(1/A\). Choose the side with \(\delta_\rho \ge \delta_S\). If \(\delta_\rho \le 0\),
then also \(\delta_S \le 0\), and the auxiliary function \(\phi(z) = z^k (z + S)/(1 + z)\) increases strictly on
\((0, \infty)\); at every equal-height pair \(l < A < r\) we then get \(H_L \le \phi(l) < \phi(r) \le H_R\),
contradicting Lemma~\ref{flight:area}. Thus \(\delta_\rho > 0\), so the second assertion applies on this side,
and hyperbolicity is preserved under time reversal.
\end{proof}

To transfer the damping and corrected roots across all three real directions at infinity,
fix the larger-saddle chart~\eqref{pos:frame} with \(g = 1\), \(0 < q < 1\), \(m = k/q > n > 0\),
\(L_0 = k + n\), and \(\lambda = (2k + n)/\sqrt{L_0}\), so that \(U > 0\) by Lemma~\ref{pos:chartlemma}. Define
\begin{equation}\label{pos:weights}
\begin{gathered}
 M = m + n, \qquad h = \frac{mn}{M}, \qquad
 v_0 = \frac{m - n}{2mn + 3M}, \qquad u_0 = \frac{1 - v_0}{2}, \\
 p_0 = \frac{m u_0}{1 + m v_0}, \qquad P_w = (1 - w) D_0 + w C_0.
\end{gathered}
\end{equation}
Set \(C_1^* = 1 - A - [z] C_0\), where \([z] C_0\) denotes the coefficient of \(z\) in the monic quadratic \(C_0(z)\).

\begin{lemma}[Transfer of the roots]\label{pos:transfer}
In the middle (node) direction and in the alternate saddle direction,
the field can be written in the form~\eqref{pos:frame} with a possibly signed constant \(g'\).
Each change of chart reverses time, has negative spatial determinant,
and maps the zero-divergence line so that the new abscissa \(\xi\) restricted to that line is a positive multiple
of \(z - p\). In those abscissa units, before translating by \(-p\), the monic damping polynomial and monic
corrected polynomial are \(P_e(z)\) and \(P_f(z)\), respectively, with parameters
\[
\begin{array}{c|cc}
 & \mathrm{middle\ (node)} & \mathrm{other\ saddle} \\ \hline
 q' & 1 + h & 1/(1 + n) \\
 \lambda' & (m - n)/\sqrt{M} & (2k' + m)/\sqrt{k' + m} \\
 e & u_0 & (m - n)/[m(n + 3)] \\
 f & v_0 & 1 - 2e \\
 p & p_0 (1 - A + v_0 C_1^*) & (m - n)(1 - A + f C_1^*)/[(m + 3)(1 + n)]
\end{array}
\]
where \(k' = 1 - q'\). Every periodic disk lying in \(x > 0\) remains in \(\xi > 0\) in the new chart; in
particular, if a periodic disk exists in \(x > 0\), then \(A > p\).
\end{lemma}

\begin{proof}
\proofstep{1}{Affine changes of coordinates and quadratic parts}
Set \(e_0 = -(a_1 \sqrt{L_0} + b_0)/(1 + n)\) and \(f_0 = b_0 + 2q e_0\).
In the intermediate coordinates \(X = x/\sqrt{L_0}\) and \(Y = q(y - X - e_0)\),
the quadratic and linear parts of the vector field are
\[
 \bigl(X^2 + (1 + m) XY,\; Y^2 + (1 + n) XY\bigr), \qquad (e_0 X,\; f_0 Y).
\]
Indeed \(x=\sqrt{L_0}X\), \(y=X+Y/q+e_0\), and \(\dot X=1/\sqrt{L_0}+Xy\).
In \(\dot Y=q(\dot y-\dot X)\) the coefficients of \(X^2,XY,X\) are, respectively,
\[
\begin{aligned}
 q(-L_0+\lambda\sqrt{L_0}+q-1)&=0,\\
 \lambda\sqrt{L_0}+2q-1&=1+n,\\
 q\bigl[a_1\sqrt{L_0}+b_0+(1+n)e_0\bigr]&=0.
\end{aligned}
\]
The coefficients of \(Y^2,Y\) are \(1,f_0\). Thus only constant terms remain unspecified.
For the middle (node) chart, define
\[
 \xi = \frac{n X - m Y}{\sqrt{M}} + \frac{mn (e_0 - f_0)}{M^{3/2}}, \qquad
 \eta = -X - Y - \frac{n e_0 + m f_0}{M}.
\]
For the other saddle chart, define
\[
 \xi = -\sqrt{k' + m}\, Y, \qquad \eta = -(1 + n) X - Y - f_0,
\]
which is the inverse saddle transformation applied to \((-Y, -X)\) with the indices \(m, n\) interchanged.
In both charts, reverse time.

Write \(\xi_0, \eta_0\) for the homogeneous linear parts of \(\xi, \eta\). In the middle chart,
the quadratic parts of \((\dot\xi, \dot\eta)\) (after time reversal) are \(\xi_0 \eta_0\) and \((X + Y)^2 + M
XY\). Inverting the linear map gives \(X = \xi_0/\sqrt{M} - m \eta_0/M\) and \(Y = -\xi_0/\sqrt{M} - n \eta_0/M\), so
\[
 (X+Y)^2+MXY=-\xi_0^2+\frac{m-n}{\sqrt M}\xi_0\eta_0+
             \left(1+\frac{mn}{M}\right)\eta_0^2 .
\]
This gives the listed \(q'\) and \(\lambda'\). The linear part \((m f_0 Y - n e_0 X)/\sqrt{M}\) of \(\dot\xi\)
coincides with \(\xi_0(\eta - \eta_0) + \eta_0(\xi - \xi_0)\), so the first equation has the exact form \(\dot\xi
= \xi \eta + g'\).

In the other saddle chart, the first velocity after time reversal is, up to a constant, \(\sqrt{k' + m}\,
Y[(1 + n) X + Y + f_0] = \xi \eta\), and the second quadratic part is
\[
 (1 + n) X^2 + (1 + n)(2 + m) XY + Y^2 = -\xi_0^2 + \lambda' \xi_0 \eta_0 + q' \eta_0^2.
\]
In fact the \(X^2\) coefficient gives \(q'(1+n)^2=1+n\), and the \(XY\) coefficient gives
\(\lambda'\sqrt{k'+m}+2q'=2+m\). Then the \(Y^2\) coefficient is \(-(k'+m)+\lambda'\sqrt{k'+m}+q'=1\).
Hence both target charts have the form~\eqref{pos:frame}.

\proofstep{2}{Restricted velocities, root weights, and shifts}
An invertible affine coordinate change preserves the divergence, and time reversal negates it; thus the
zero-divergence line maps to the new zero-divergence line. Along it, set \(V_X = \bar P/\sqrt{L_0}\) and \(V_Y =
q(\bar R - V_X)\), where
\[
 \bar P = -\frac{\lambda d^2}{c}\, D_0, \qquad
 \bar R = \frac{(1 + q)\lambda}{kc}\,\bar P - U d^2 C_0.
\]
The restricted velocities in the two target charts are
\[
\begin{array}{c|cc}
 & \bar P' & \bar R' \\ \hline
 \mathrm{middle} & (m V_Y - n V_X)/\sqrt{M} & V_X + V_Y \\
 \mathrm{other\ saddle} & \sqrt{k' + m}\, V_Y & V_Y + (1 + n) V_X
\end{array}
\]
For any linear combination \(V = a V_X + b V_Y\) giving one of the new first or corrected velocities,
substitution yields
\[
 -\frac{V}{d^2} = K D_0 + bq U C_0, \qquad
 K = \frac{\lambda}{c}\left(\frac{a - bq}{\sqrt{L_0}} + \frac{bq(1 + q)\lambda}{kc}\right),
\]
so its monic polynomial is \(P_w\) with weight \(w = bq U/(K + bq U)\).
Setting \(V = \bar P'\) gives the row \(e\), and setting \(V = (1 + q')\lambda' \bar P'/[k'(1 + 2q')] - \bar R'\)
gives the row \(f\).

Substituting \(b_0 = \lambda d(1 - A)\) and \(a_1 = (1 + q)(1 - 2q)\lambda b_0/(kc^2) - Ud [z] C_0\) expresses
\(\xi\) on the zero-divergence line as \(z - p\) multiplied, respectively in the middle and other-saddle charts,
by the strictly positive factors
\[
 \frac{d(2mn + 3M)}{(m + 3)\sqrt{M L_0}}, \qquad
 \frac{d(n + 3)\sqrt{k' + m}}{(m + 3)\sqrt{L_0}}.
\]
Writing either factor as \(s>0\), the leading coefficients in \(z\) of the new \(\bar P'\) and \(Q_*'\) are
\(-\lambda's^2/(1+2q')\) and \(U's^2\). Neither vanishes, since \(m>n\) and \(U'\) is positive in the node chart
and negative in the other saddle chart. This justifies the monic normalization in both weight calculations.

\proofstep{3}{Orientation and disk location}
The determinant from \((x,y)\) to \((X,Y)\) is \(q/\sqrt{L_0}>0\). From \((X,Y)\) the two determinants are
\(-\sqrt M\) and \(-(1+n)\sqrt{k'+m}\), respectively. Along vertical chords in \(x > 0\),
we have \(\partial_y \dot x = x > 0\), so any periodic orbit in \(x > 0\) is oriented clockwise.
Spatial reflection and time reversal together preserve clockwise orientation.
Because \(\partial_\eta \dot\xi = \xi\) and the line \(\xi = 0\) is either invariant (if \(g' = 0\)) or crossed
in a single fixed sense (if \(g' \ne 0\)), the transformed periodic disk cannot meet \(\xi = 0\) and must lie in
\(\xi > 0\). Evaluating \(\xi\) at the original damping point \((a, -g/a)\) inside the disk gives \(A > p\).
\certref{cert_08_posdef_middle.py}{verify_transfer_identities}
{The field~\eqref{pos:frame}, both affine maps in Step~1 and reversal of time.}
{Applying the maps gives the target fields with the stated \(q',\lambda'\), the two
negative determinants and the shifts, scales and weights of Step~2. The disk location
follows from the geometric argument in Step~3.}
\end{proof}

\begin{lemma}[Projection bound in the middle chart]\label{pos:walllemma}
Take \(m > n > 0\), \(M = m + n\), \(h = mn/M\), and \(v_0\) as in~\eqref{pos:weights}. In~\eqref{pos:frame},
use coordinates \((\xi, \eta)\) with \(q = 1 + h\), \(\lambda = (m - n)/\sqrt{M}\), and any \(g \in \R\).
Scale \(\xi\) by a positive number \(d\), and denote by \(D_1, C_1\) the linear coefficients of the monic damping
and corrected polynomials in \(\xi/d\). Define
\begin{equation}\label{pos:wall}
\begin{aligned}
 j &= \frac{n}{\sqrt{M}}, \qquad b = j\lambda, \qquad
 B = \frac{j(b_0 - j a_1)}{(1 + n)d}, \\
 d_1 &= \frac{j^2 U}{1 + n}, \qquad
 d_0 = d_1 + \frac{b}{1 + n}\left[1 - \frac{b(1 + q)(1 - 2q)}{(1 - q)(1 + 2q)^2}\right].
\end{aligned}
\end{equation}
Then \(B = d_0 D_1 + d_1 (C_1 - D_1)\). Every projected abscissa \(x = \xi/d\) of a clockwise periodic disk satisfies
\begin{equation}\label{pos:wallineq}
 x^2 + B x - \frac{jg}{d^2} > 0.
\end{equation}
Moreover, setting \(a = h/(1 + h)\) and \(\kappa = d_0 - d_1\), we have \(d_1 > 0\), \(\kappa > 0\), and
\[
 d_0 + a d_1 = a, \qquad
 n v_0 - a\kappa = \frac{b(n + 3)}{(1 + h)(1 + n)(2h + 3)^2} > 0.
\]
\end{lemma}

\begin{proof}
Taking the linear coefficients of \(-N(dx)/(\lambda d^2)\) and \(Q_*(dx)/(Ud^2)\) in
Lemma~\ref{pos:chartlemma} gives
\[
 b_0/d=\lambda D_1,\qquad
 a_1/d=\frac{(1+q)(1-2q)\lambda^2}{(1-q)(1+2q)^2}D_1-U C_1.
\]
Thus \(B=(d_0-d_1)D_1+d_1 C_1\). By the chord-orientation argument of
Lemma~\ref{pos:transfer}, \(\xi > 0\) throughout any clockwise periodic disk.

Introduce the affine coordinate \(X = \xi + j\eta + Bd\). Since \(q + j^2 = 1 + n\),
the homogeneous quadratic part of \(\dot X\) factors as \((\xi + j\eta)(-j\xi + q\eta)\),
and in \((X,\eta)\) the coefficient of \(\eta\) in the linear part of \(\dot X\) is \(j(b_0-ja_1)-(1+n)Bd=0\).
Thus \(\dot X\) is constant along \(X = 0\), and in the \((X, \eta)\) coordinates (which have unit positive
Jacobian determinant) we have \(\partial_\eta \dot X = (1 + n) X\). Because the line \(X = 0\) is either
invariant or transverse in a single sense, it cannot meet the periodic disk; clockwise orientation therefore
forces \(X > 0\) throughout the disk. By Lemma~\ref{geom:disk}, for every projected abscissa \(\xi\) the vertical
nullcline point \((\xi, -g/\xi)\) lies in the closed vertical chord of the disk,
so evaluating \(X > 0\) at \(\eta = -g/\xi\) and multiplying by \(\xi/d^2 > 0\) yields~\eqref{pos:wallineq}.

Finally, \(b = j\lambda = n(m - n)/M = 2h - n \in (0, h)\), \(n v_0 = b/(2h + 3)\), and
\[
 \kappa = \frac{b}{1 + n}\left[1 - \frac{b(h + 2)(2h + 1)}{h(2h + 3)^2}\right] > 0, \qquad
 d_1 = \frac{n - h + \gamma b^2/h}{1 + n} > 0,
\]
since \(n > h\) and \(b < h\). Direct substitution yields \(d_0 + a d_1 = a\) and the stated formula for \(n v_0
- a\kappa\).
\certref{cert_08_posdef_middle.py}{verify_wall_identities}
{The middle chart has \(m>n>0\) and coefficients~\eqref{pos:wall}.}
{Restricting the field to the zero-divergence line gives the coefficients in the formula
for \(B\). The derivative at fixed \(X\), the identities for \(m v_0,n v_0,d_0+a d_1,n v_0-a\kappa\)
and the signs \(\kappa,n-h>0\) are checked.}
\end{proof}

\subsection{The middle-chart profile and curvature}\label{subsec:posdef_middle_curv}

We now turn to the middle (node) chart~\eqref{pos:frame} with \(q = 1 + h > 1\) and \(\lambda, g > 0\),
where \(k = 1 - q = -h < 0\) and therefore \(U = 1 + \gamma \lambda^2/h > 0\) and \(u = U/\lambda^2 > 0\).
For an attracting focus in this chart, we isolate the parameter region where a neutral orbit or two distinct
orbits can exist (Lemma~\ref{pos:midgate}), and prove the inverse-power curvature estimates
(Lemma~\ref{pos:midpowers}) required to invoke the reflected cubic comparison theorem (Theorem~\ref{cub:mirror}).

In~\eqref{pos:profile} with \(q = 1 + h > 1\) and \(\lambda, g > 0\),
write \(x\) for the normalized abscissa previously called \(z\), so that the damping roots are \(A > 0\) and
\(-1\). Define
\[\begin{gathered}
 a = \frac{h}{q} = \frac{h}{1 + h}, \qquad A_* = \frac{2(1 - h)}{3 + 2h} = \frac{2(1 - 2a)}{3 - a}, \qquad
 \phi(x) = \frac{x(1 - 2a - ax)}{x + a}, \\
 \Pi = -\frac{C_0(0)}{A}, \qquad \Lambda = 1 - \frac{C_0(-1)}{1 + A}.
\end{gathered}\]
Here \(a \in (0, 1)\) denotes the ratio \(h/(1 + h)\), distinct from the unnormalized root of
Lemma~\ref{pos:chartlemma}. Set
\[\begin{gathered}
 E = A(\Lambda - \Pi) = \frac{C_0(A)}{1 + A}, \qquad
 H(x) = P_\Lambda(x) + E K(x), \\
 P_\Lambda(x) = x^{-h}\,\frac{x + \Lambda}{1 + x}, \qquad
 K(x) = \frac{x^{-h}}{x - A}.
\end{gathered}\]
The left height \(\omega_L\) ranges over \((0, \infty)\) and the right height \(\omega_R\) over \((0, F(A))\),
where \(F(A) > 0\) since \(k = -h < 0\). On their common range \((0, F(A))\),
let \(l < A < r\) be paired equal-height positions and define the two middle-chart divided differences
\[
 D_{\mathrm m} = \frac{l^{-h}/(1 + l) - r^{-h}/(1 + r)}{l^{-h} - r^{-h}}, \qquad
 T_{\mathrm m} = \frac{l^{-h}/(A - l) + r^{-h}/(r - A)}{l^{-h} - r^{-h}}.
\]
Subtracting numerators shows \(AT_{\mathrm m} > D_{\mathrm m} > 0\). Dividing numerator and denominator of
\(T_{\mathrm m}\) by \(l^{-h}\) shows \(T_{\mathrm m}' < 0\), since \(l\) decreases and \(r\) increases with
height. Because \(u > 0\), the force difference \(W_R - W_L = u(H_R - H_L)\) has the sign of
\begin{equation}\label{pos:midgap}
 -1 + (1 - \Lambda) D_{\mathrm m} + E T_{\mathrm m}.
\end{equation}

\begin{lemma}[Middle divided difference]\label{pos:midmean}
By continuity at height zero, \(D_{\mathrm m}(0) = 1/(1 - \phi(A))\). At every positive height \(\omega \in (0,
F(A))\), we have \(D_{\mathrm m}'(\omega) < 0\) whenever \(A \ge A_*\) or \(D_{\mathrm m}(\omega) \le D_{\mathrm
m}(0)\).
\end{lemma}

\begin{proof}
\proofstep{1}{Separate the equal-height and equal-value conditions}
Under the M\"obius coordinate \(z = x/(1 + x) \in (0, 1)\), let \(0 < v < i < u < 1\) be the images of \(l < A <
r\). For \(k=-h\) we have \(\omega_z = (1 + A)(z - i) w(z)\) with \(w(z) = z^{k-3}(1 - z)^{-1-k} > 0\),
so \(\int_v^u (z - i) w(z)\,\dd z = 0\), meaning that \(i\) is the \(w\)-weighted mean on \([v, u]\).

As \(l,r\to A\), the quotient defining \(D_{\mathrm m}\) tends to the ratio of the
derivatives of \(x^{-h}/(1+x)\) and \(x^{-h}\) at \(A\). This is
\((1-i)(i+h)/h = 1/(1-\phi(A))\).

Fix the height to be tested and hold its value \(d = D_{\mathrm m} > 0\) constant.
For \(V(z) = (1 - d - z)[z/(1 - z)]^{-h}\) we have
\[
 V(u) - V(v) = (d - D_{\mathrm m})(l^{-h} - r^{-h}), \qquad
 V_z(z) = w(z)\, z^2 \bigl[h d - (1 - z)(z + h)\bigr].
\]
At the tested pair \(V(v)=V(u)\). We need to prove that
\[
 \frac{V_z(u)}{(u-i)w(u)}-\frac{V_z(v)}{(v-i)w(v)}>0,
\]
since the left side is \(-(1+A)(l^{-h}-r^{-h})D_{\mathrm m}'\) there.
The quadratic in \(V_z\) takes both signs on \((v,u)\) and is positive at \(1\).
Its roots \(b<c\) satisfy \(b+c=1-h\) and \(0<c<1\). If both endpoint derivatives
are nonnegative, at least one is positive by equality of the endpoint values,
and the desired sign follows. Otherwise either \(b<v<c<u\) or \(v<b<u<c\).

\proofstep{2}{Compare the mean with the contribution of the endpoints}
Let \(\zeta\) be the root between \(v\) and \(u\). As in Lemma~\ref{one:paired},
vary two auxiliary endpoints \(s<\zeta<t\) from \(\zeta\) out to \(v,u\) with \(V(s)=V(t)\).
Only at the final pair do we use the equal-height condition.
On \([v,u]\) write \(|V_z|=|z-\zeta|w(z)H_0(z)\), where
\[
 H_0(z)=
 \begin{cases}
 z^2(z-b),&\zeta=c,\\
 z^2(c-z),&\zeta=b.
 \end{cases}
\]
Put \(M_0=\int_s^t w\), \(N_0=\int_s^t(z-\zeta)w(z)\,\dd z\), and \(R=H_0(t)/H_0(s)\).
As \(|V(s)-V(\zeta)|\) increases, the endpoints move outwards at rates
\(1/|V_z(s)|\) and \(1/|V_z(t)|\). Hence
\[
 B_0=\frac{\dd N_0}{\dd M_0}
 =\frac{1-R}{1/(t-\zeta)+R/(\zeta-s)}.
\]
Both integrals start at zero, so the average of \(B_0\) in \(M_0\) at the final
pair is \(N_0/M_0=i-\zeta\). For \(\zeta=b\) the sign test of Step~1 reads
\((b-v)(u-i)>R(u-b)(i-v)\), or \(B_0>i-b\). For \(\zeta=c\) it reads \(B_0<i-c\).

For \(\zeta=c\), \(H_0\) is positive and strictly increasing even if \(b\le0\).
Thus \(R\) increases strictly from \(1\). Dividing numerator and denominator of
\(-B_0\) by \(R\) gives an increasing positive numerator \(1-1/R\) and a
decreasing positive denominator. Hence \(B_0\) lies strictly below its average.

\proofstep{3}{The lower root and the hypothesis on the divided difference}
Now \(\zeta=b>0\). Since \(bc=h(d-1)>0\), we have \(d>1\) and \(V<0\).
Put \(\sigma=2c/3\). As the endpoints separate, \(\log|V(s)/V(b)|\) increases.
In this parameter the derivative of \(\log R\) is \(K_0(s)-K_0(t)\), where
\[
 K_0(z)=-\frac{V(z)H_0'(z)}{V_z(z)H_0(z)}
 =3\,\frac{\sigma-z}{b-z}\,\frac{1-z}{c-z}\,\frac{z+d-1}{c-z}.
\]
The last two factors are positive and strictly increasing on \((0,c)\).
If \(b\ge\sigma\), the first fraction is at most \(1\) at \(s\) and at least
\(1\) at \(t\). Thus \(R\) decreases strictly from \(1\).
If \(b<\sigma\), \(R\) first increases while \(t\le\sigma\).
Once \(t>\sigma\), the first fraction is positive and increasing in \(z\)
on each of \((0,b)\) and \((\sigma,c)\). Thus \(K_0(s)\) decreases and
\(K_0(t)\) increases, so \(R\) can change only from increasing to decreasing.

In both cases, wherever \(R<1\) it is strictly decreasing and stays below \(1\).
There \(B_0\) is positive and strictly increasing by its displayed formula.
Any earlier part has \(B_0\le0\), with strict inequality near the start if \(b<\sigma\).
Consequently, if \(i-b\ge0\), the final \(B_0\) lies strictly above its average \(i-b\).
Also \(b\ge\sigma\) forces \(i>b\), since then \(B_0>0\) throughout.

If \(d\le D_{\mathrm m}(0)\), then \(V_z(i)\le0\), so \(i\ge b\).
If \(A\ge A_*\) yet \(i<b\), then \(b>i\ge 2(1-h)/5=2(b+c)/5\).
This gives \(b>\sigma\), which would force \(i>b\). Thus both hypotheses
give the required sign.
\end{proof}

We next establish the curvature properties of the middle-chart profile. Note that the first assertion (\(b = 0\),
the base profile \(P_\Lambda\)) will be used immediately in Lemma~\ref{pos:midgate} below.

\begin{lemma}[Curvature in the middle chart]\label{pos:midpowers}
Let \(0 < h < 1\), \(A < A_*\), and \(\phi(A) < \Lambda < (1 - 2a)^2\). Then the left base slope \(P_{\Lambda,
L}'\) decreases strictly in height.

Assume in addition that \(\phi(A) < \Pi < \Lambda\). Then on the left wing, \(W_L' > \gamma\), \(W_L'' < 0\),
and \(((W_L' - 2/9)^{-2/3})'' < 0\). On the right wing, if \(W_R' > \gamma\) somewhere,
then the set \(\{W_R' > \gamma\}\) is a single open interval on which \(W_R'\) increases strictly to a unique
maximum at some abscissa \(\theta\) and decreases strictly thereafter; at every position beyond \(\theta\),
we have \(W_R'' < 0\) and, wherever \(W_R' > 2/9\), \(((W_R' - 2/9)^{-2/3})'' > 0\).
\end{lemma}

\begin{proof}
\proofstep{1}{Polynomial reduction of the profile derivatives}
Since \(A < A_* < 1 - 2a\) and \(\phi(A) < \Lambda < (1 - 2a)^2\), the quadratic equation \(\phi(x) = \Lambda\)
has two roots \(B, C\) satisfying \(A < B < 1 - 2a < C\), with \(C = (1 - 2a - aB)/(B + a)\) and \(BC =
\Lambda\). Set \(l = x - A\), \(w = 1 + x\), \(n_0 = 1 - a\), \(b = E/a\), and write
\[
\begin{gathered}
 f = -\frac{H'}{h} = M + b N, \qquad M = \frac{X}{l w^3}, \qquad N = \frac{Y}{l^3 w}, \\
 X = x^2 (x - B)(x - C), \qquad Y = x^2 (x - a A).
\end{gathered}
\]
Applying the height differentiation rule of Lemma~\ref{pos:chartlemma} with \(\Lambda = BC\) and \(C = (1 - 2a -
aB)/(B + a)\) verifies \(P_\Lambda' = -h M\) and \(K' = -h N/a\). The base assertion corresponds to \(b = 0\).
For the full profile, put \(L = A(B - A)(C - A) > 0\) and \(d = A + a > 0\); factoring the numerator of \(\Lambda
- \phi(x)\) yields
\begin{equation}\label{pos:midpole}
 0 < b = \frac{A(\Lambda - \Pi)}{a} < \frac{A(\Lambda - \phi(A))}{a} = \frac{L}{d}.
\end{equation}

Define the polynomials \(Z, J, P, Q_1\) by
\[
 M_x = \frac{x Z}{l^2 w^4}, \qquad N_x = -\frac{x J}{l^4 w^2}, \qquad
 \frac{M''}{x_\omega^2} = \frac{P}{n_0 l^3 w^5}, \qquad
 \frac{N''}{x_\omega^2} = -\frac{Q_1}{n_0 l^5 w^3},
\]
where \(x_\omega = x^{2+q}/(lw)\) and primes denote height derivatives. Explicitly,
\[\begin{aligned}
 Z &= (B + C + 3 - A) x^3 - 2(2A + BC + B + C) x^2 \\
   &\quad + (ABC + 3AB + 3AC + BC) x - 2ABC, \\
 J &= x^3 + 2 A n_0 x^2 + A(3 - a - aA) x - 2 a A^2, \\
 P &= (4 - 3a) lw Z + n_0 x lw Z_x - n_0 x (3w + 5l) Z, \\
 Q_1 &= (4 - 3a) lw J + n_0 x lw J_x - n_0 x (5w + 3l) J.
\end{aligned}\]

\proofstep{2}{The left profile}
Multiplying \(3 f f'' - 5 (f')^2\) by \(n_0 l^8 w^8 / x_\omega^2 > 0\) produces the quadratic \(F_0 + b F_1 + b^2
F_2\) in \(b\), where
\[\begin{aligned}
 F_0 &= l^4 \bigl(3 X P - 5 n_0 x^2 Z^2\bigr), \\
 F_1 &= w^2 l^2 \bigl[3(Y P - X Q_1) + 10 n_0 x^2 Z J\bigr], \\
 F_2 &= -w^4 \bigl(3 Y Q_1 + 5 n_0 x^2 J^2\bigr).
\end{aligned}\]
The base assertion (\(b = 0\)) uses only \(F_0 > 0\). For the full profile,
the three Bernstein coefficients of \(F_0 + b F_1 + b^2 F_2\) on the closed interval \([0,
L/d]\) from~\eqref{pos:midpole}, scaled by the positive factors \(1, 2d, d^2\), are
\[
 F_0, \qquad 2d F_0 + L F_1, \qquad d^2 F_0 + d L F_1 + L^2 F_2.
\]
All three are strictly positive on \(0 < x < A\) by the exact polynomial certificate in Step~4 below.
Hence \(3 f f'' > 5 (f')^2 \ge 0\) throughout \(0 < x < A\), so \(f\) cannot vanish.
Near \(x = 0\) we have \(f \sim -\Pi x^2/A < 0\) (with \(\Pi\) replaced by \(\Lambda > 0\) when \(b = 0\)),
so \(f < 0\) and \(f'' < 0\) everywhere on \(L\). Consequently \((-f)^{-2/3}\) is strictly concave in height and
tends to \(+\infty\) as \(\omega \to \infty\) (\(x \to 0\)); a strictly concave function diverging to \(+\infty\)
is strictly increasing, so \(f' > 0\). For \(b = 0\) this gives \(P_{\Lambda,
L}' = -h M\) strictly decreasing in height. For the full profile, \(W_L' = \gamma - uh f > \gamma\) and \(W_L'' =
-uh f' < 0\). Writing \(W_L' - 2/9 = uh(r - f)\) with \(r = (\gamma - 2/9)/(uh) \in (0,
1)\) (since \(uh = \gamma + h/\lambda^2 > \gamma > 2/9\) for \(q > 1\)),
the positive constant shift \(r\) preserves strict concavity of \((r - f)^{-2/3}\) because \(f'' < 0\): indeed
\(3(r - f)(-f'') - 5(f')^2 > 3(-f)(-f'') - 5(f')^2 > 0\).

\proofstep{3}{The right profile}
On \(x > A\), we have \(J(A) = 3(1 - a) A^2(1 + A) > 0\), \(J_x > 0\), and \((J/x^3)_x < 0\),
since the numerator polynomial \(n_0 x^2 + (3 - a - aA)x - 3aA\) is increasing on \(x > 0\) and positive at \(x =
A\). Thus \(N > 0\) and \(N_x < 0\) throughout \(x > A\).

Since \(W_R' - \gamma = -uh f\), the inequality \(W_R' > \gamma\) is equivalent to \(f < 0\),
which requires \(M < 0\) and hence \(B < x < C\). On \((B, C)\), the logarithmic derivative of \(\chi_0 = N/|M|\)
with respect to \(\log x\) is
\[
 \frac{x}{x - aA} + \frac{2x}{1 + x} - \frac{x}{x - B} - \frac{x}{x - C} - \frac{2x}{x - A}.
\]
Its derivative in \(x\) is strictly positive: the positive derivative of \(-2x/(x - A)\) dominates the negative
derivative of \(x/(x - aA)\) because \(2A/(x - A)^2 > aA/(x - aA)^2\),
while the remaining three terms all have positive derivatives on \((B, C)\).
Therefore \(\chi_0\) is strictly log-convex---and hence strictly convex---in \(\log x\),
so the set \(\{f < 0\} = \{\chi_0 < 1/b\}\) is a single open interval if nonempty. On that interval,
\(\log(-f) = \log|M| + \log(1 - b \chi_0)\) is strictly concave in \(\log x\) because \((x - B)/(x - A)\),
\(C - x\), and \((1 + x)^{-3}\) are strictly log-concave in \(\log x\) and \(\chi_0\) is strictly convex.
Hence \(f\) attains a unique minimum on \(\{f < 0\}\) at some abscissa \(\theta \in (B, C)\),
corresponding to the unique maximum of \(W_R'\). Because \(N_x < 0\),
\(\theta\) lies strictly to the right of the maximum of \(|M|\), where \(x^2(C - x)/(1 + x)^3\) is decreasing
(its maximum is at \(2C/(3 + C)\)), so \(\theta > \max(B, 2C/(3 + C))\).

For \(x \ge \theta\), define \(R(x) = M_x/(-N_x) = l^2 Z/(w^2 J)\). The derivative \((Z/x^3)_x\) has the sign of
\[
 (2A + BC + B + C) x^2 - (ABC + 3AB + 3AC + BC) x + 3 ABC,
\]
which is affine in \(A\), strictly positive at \(A = 0\) for \(x > B\) (where it reduces to \((BC + B + C)x^2 -
BC x > 0\)), and at \(A = B\) equals \((x - B)\bigl[(B(C + 3) + C)x - 3BC\bigr] > 0\) for \(x > \max(B,
2C/(3 + C))\) because \(B(C + 3)x > 2BC\) and \(Cx > BC\). Since \(f_x(\theta) = 0\) and \(N_x(\theta) < 0\),
we have \(Z(\theta) > 0\); consequently \(Z/x^3 > 0\) is strictly increasing on \(x \ge \theta\),
while \(J/x^3 > 0\) is strictly decreasing and \(l^2/w^2\) is strictly increasing.
Hence \(R(x)\) increases strictly from \(R(\theta) = b\), proving \(f_x = (-N_x)(R - b) > 0\) and \(W_R'' < 0\)
for all \(x > \theta\).

At any fixed \(x \ge \theta\), for \(0 \le e \le R(x)\), the function \(M + eN\) increases on \([x,\infty)\) to
its limit \(1\) since \((M + eN)_x(t) = (-N_x(t))(R(t) - e) > 0\) for \(t > x\), so \(1 - M - eN > 0\).
Consider the quadratic in \(e \in [0, R(x)]\):
\[
 5(M' + e N')^2 + 3(1 - M - e N)(M'' + e N'').
\]
At the right endpoint \(e = R(x)\), we have \(M' + R N' = 0\) and \(M'' + R N'' = -R' N' > 0\),
so the quadratic is strictly positive. At \(e = 0\) and at the middle Bernstein coefficient on \([0, R(x)]\),
clearing positive denominators (noting that the square contributes zero to the middle Bernstein coefficient since
\(M' + R N' = 0\)) reduces strict positivity to that of
\[
 5 n_0 x^2 Z^2 + 3 Y_0 P, \qquad
 Y_0 (P J - Z Q_1) + (Y_0 J - Z Y) P, \qquad Y_0 = l w^3 - X.
\]
Step~4 gives positive lower bounds for both expressions on \(x \ge \theta\).
Hence the quadratic is strictly positive at \(e = b \in (0, R(x)]\), giving \(5(f')^2 + 3(1 - f) f'' > 0\).
Wherever \(W_R' > 2/9\) (equivalently \(f < r < 1\)) on \(x > \theta\), we have \(f' > 0\),
and replacing \(1\) by \(r\) yields \(5(f')^2 + 3(r - f) f'' > 0\) (trivially if \(f'' \ge 0\),
and by \(0 < r - f < 1 - f\) if \(f'' < 0\)). This is equivalent to \(((W_R' - 2/9)^{-2/3})'' > 0\).

\proofstep{4}{Exact polynomial domains}
To certify the three left Bernstein coefficients and the two right expressions,
we subtract the positive quantities \(12 a l Z Y_0\) and \(a l Z Y_0 J\) from the two right expressions,
respectively (valid on \(x \ge \theta\) since \(l, Z, J > 0\) and \(M < 1\), i.e., \(Y_0 > 0\)).

Split the parameter range at \(B = A_*\), noting that \(2C/(3 + C) \ge B\) precisely when \(B \le A_*\).
On the left wing substitute \(x = Av/(1 + v)\). On the right wing substitute \(x = 2C/(3 + C) + v\) when \(B <
A_*\), and \(x = B + (1 - 2a) v\) when \(B \ge A_*\). In both cases set \(A = \min(B, A_*)/(1 + s)\),
insert \(C = (1 - 2a - aB)/(B + a)\), map \(B\) by
\[
 B = \frac{2(1 - 2a) y}{1 + (3 - a) y} \quad (B < A_*), \qquad
 B = \frac{(1 - 2a)(2 + y)}{3 - a + y} \quad (B \ge A_*),
\]
and finally set \(a = t/[2(1 + t)]\). Here \(v, s, t > 0\), and \(y > 0\) except that the closed face \(y = 0\)
in the second regime represents \(B = A_*\). After guarding all step denominators and pre-substitution factors
\((1 - a, A + a, B + a, x, 1 + x, |x - A|)\), and multiplying the first right test for \(B \ge A_*\) by \((1 +
v)^7\), all ten transformed integer polynomials have strictly positive coefficients,
and every test in the \(B \ge A_*\) regime contains a nonzero term independent of \(y\).
\certref{cert_08_posdef_middle.py}{verify_middle_curvature}
{The slope profiles and the substitutions of Step~4. The reduced right expressions give
lower bounds on \(x\ge\theta\) because Step~3 proves \(Z,J,Y_0>0\) there.}
{Differentiation gives \(Z,J,P,Q_1\). The three left Bernstein coefficients and two reduced right expressions are
positive in each range, including \(B=A_*\).}
\end{proof}

\begin{lemma}[Necessary middle inequalities]\label{pos:midgate}
In the middle chart~\eqref{pos:profile} with \(q = 1 + h > 1\) and \(\lambda, g > 0\),
if an equilibrium of negative trace in \(x > 0\) is surrounded by a neutral periodic orbit or by two distinct
periodic orbits, then
\[
 0 < h < 1, \qquad A < A_*, \qquad \phi(A) < \Pi < \Lambda < (1 - 2a)^2.
\]
\end{lemma}

\begin{proof}
\proofstep{1}{Initial signs and reduction to a separated slope inequality}
Because the enclosed equilibrium has negative trace, Lemma~\ref{pos:chartlemma} gives \(P(dA) > 0\) at the
unscaled damping root, hence \(E = C_0(A)/(1 + A) > 0\) and \(\Pi < \Lambda\).
By the restoring sign of Lemma~\ref{geom:mechlemma}, \(W_R > 0\) throughout the right projection of every
periodic orbit. On the common height range \((0, F(A))\), paired positions satisfy \(F(l) = F(r) > 0\).
Since \((aA)^h F(aA) = -1/[h^2(h + 2)A] < 0\), every paired left position obeys \(l > aA\). Consequently,
\[
 K' = -\frac{q x^2 (x - aA)}{(1 + x)(x - A)^3}
\]
is strictly positive on the left wing (for \(x > aA\)) and strictly negative on the right wing.

We prove that whenever any of the stated inequalities fails, the gap expression~\eqref{pos:midgap}---which starts
positive at \(\omega = 0\) since \(E > 0\) and \(T_{\mathrm m} \to +\infty\)---crosses zero at most once,
downwards, and after any crossing at height \(c_0\) satisfies the separated slope inequality
\begin{equation}\label{pos:sep}
 W_R'(j) < W_L'(i), \qquad c_0 \le i \le j < F(A).
\end{equation}

\proofstep{2}{Verification of the single crossing and~\eqref{pos:sep} in all excluded regimes}
The abscissa derivative of \(P_\Lambda\) has the sign of \(\phi(x) - \Lambda\),
where \(\phi_x(x) = a(1 + x)(1 - 2a - x)/(a + x)^2\). If \(h \ge 1\) (equivalently \(a \ge 1/2\)),
then \(\phi(x) < 0\) for all \(x > 0\). If \(0 < h < 1\), then \(\phi\) attains its unique positive maximum \((1
- 2a)^2\) at \(x = 1 - 2a\). Therefore, if \(\Lambda \ge 1\), or if \(0 < h < 1\) and \(\Lambda \ge (1 - 2a)^2\),
the base profile \(P_\Lambda\) is nonincreasing in \(x\) everywhere on \((0, \infty)\).
Adding the strictly ordered pole term \(E K\) immediately yields both the single downward crossing
and~\eqref{pos:sep}.

Assume henceforth that \(\Lambda < 1\) (and \(\Lambda < (1 - 2a)^2\) if \(0 < h < 1\)). If \(h \ge 1\),
then \(A_* \le 0 < A\). When \(A \ge A_*\), Lemma~\ref{pos:midmean} gives \(D_{\mathrm m}' < 0\) at all positive
heights, so~\eqref{pos:midgap} decreases strictly. When \(A < A_*\) and \(\Pi \le \phi(A)\),
the inequality \(AT_{\mathrm m} > D_{\mathrm m}\) gives \(-1 + (1 - \Lambda)D_{\mathrm m} + ET_{\mathrm m} > -1 +
(1 - \Pi)D_{\mathrm m} \ge 0\) wherever \(D_{\mathrm m} \ge D_{\mathrm m}(0)\),
and Lemma~\ref{pos:midmean} gives \(D_{\mathrm m}' < 0\) whenever \(D_{\mathrm m} \le D_{\mathrm m}(0)\);
hence~\eqref{pos:midgap} again crosses zero at most once, downwards. Moreover, at and after any crossing \(c_0\),
we have \(D_{\mathrm m}' < 0\) and \((1 - \Lambda) D_{\mathrm m} < 1\).
Differentiating the base difference \(P_{\Lambda, R} - P_{\Lambda, L} = (l^{-h} - r^{-h})\bigl[(1 - \Lambda)
D_{\mathrm m} - 1\bigr]\) with respect to height shows that \(P_{\Lambda, R}' < P_{\Lambda,
L}'\) at equal heights for \(\omega \ge c_0\).

To pass from equal heights to unequal heights \(c_0 \le i \le j\) in~\eqref{pos:sep},
it suffices that either \(P_{\Lambda, R}'\) decrease in height on \([c_0, F(A))\), or \(P_{\Lambda,
L}'\) decrease in height on \([c_0, F(A))\) (in the latter case, compare \(P_{\Lambda, R}'(j) < P_{\Lambda,
L}'(j) \le P_{\Lambda, L}'(i)\)). Note that increasing \(\Lambda\) decreases \(P_{\Lambda,
R}'\) and increases \(P_{\Lambda, L}'\).
\begin{itemize}
\item If \(A \ge A_*\) and \(\Lambda \ge \phi(A)\), the equal-height slope inequality holds at \(\Lambda =
\phi(A)\) for every positive height, since \(D_{\mathrm m}' < 0\) and \(D_{\mathrm m} < D_{\mathrm m}(0) = 1/(1 -
\phi(A))\). Thus it suffices to check decrease of \(P_{\Lambda, R}'\) at the smaller parameter \(\Lambda =
\phi(A)\), where \(P_{\phi(A), R}' = h x^2 (C_A - x)/(1 + x)^3\) with \(C_A = (1 - 2a - aA)/(A + a) > -a\).
Its \(x\)-derivative has the sign of \(2 C_A - (3 + C_A) x\), which is nonpositive for all \(x > A\) because
\[
 2 C_A - (3 + C_A) A = \frac{(1 + A)(3 - a)}{A + a}(A_* - A) \le 0.
\]
\item If \(\Lambda < \phi(A)\), or if \(\Lambda = \phi(A)\) and \(A < A_*\),
evaluating the cleared quadratic of \(\phi(x) - \Lambda\) at \(x = -1\) and \(x = A\) shows that its roots \(B,
C\) satisfy \(-1 < B \le A < C\). In the equality case \(A<A_*<1-2a\),
so \(\phi\) is increasing at \(A\) and \(B=A<C=C_A\). The base slope is
\begin{equation}\label{pos:midslope}
 P_\Lambda' = h\,\frac{x^2(C - x)}{(1 + x)^3}\,\frac{x - B}{x - A}.
\end{equation}
At any crossing \(c_0\), the right abscissa \(r\) must exceed \(2C/(3 + C)\): otherwise,
at all heights up to \(c_0\), the first fraction in~\eqref{pos:midslope} would be positive and strictly larger on
the right than on the left, while \((x - B)/(x - A)\) is at least \(1\) on the right and at most \(1\) on the
left, forcing \(P_{\Lambda, R}' > P_{\Lambda, L}'\) and contradicting \(P_{\Lambda, R} < P_{\Lambda,
L}\) at \(c_0\). From \(r > 2C/(3 + C)\) onward, \(P_{\Lambda, R}'\) decreases strictly up to \(x = C\) (if \(r <
C\)), and past \(C\) its negative increases strictly by monotonicity of \(x^2(x - B)/(1 + x)^3\) and \((x - C)/(x
- A)\).
\item In the final excluded regime \(A < A_*\) with \(\Pi \le \phi(A) < \Lambda < (1 - 2a)^2\),
the first assertion of Lemma~\ref{pos:midpowers} yields strict decrease of the left base slope \(P_{\Lambda,
L}'\) in height.
\end{itemize}
Both heights in~\eqref{pos:sep} are below \(F(A)\), so the left position exceeds \(aA\)
by Step~1. Hence \(K_R'(j)<0<K_L'(i)\), proving~\eqref{pos:sep} in every excluded case.

\proofstep{3}{Dilation comparison and exclusion}
Suppose a periodic match occurs in one of the excluded regimes. By Lemma~\ref{flight:area},
\(W_R - W_L\) must cross zero at some height \(c_0\), and the turn heights satisfy \(c_0 < h_L < h_R < F(A)\).
Put \(\mu = (h_R - c_0)/(h_L - c_0) > 1\). Since \(W_L(c_0) = W_R(c_0) > 0\),
integrating~\eqref{pos:sep} from \(c_0\) yields
\[
 \frac{W_R\bigl(c_0 + \mu(i - c_0)\bigr)}{\mu} < W_L(i), \qquad c_0 < i \le h_L.
\]
On \((0, c_0)\) we have \(W_L < W_R\), so both left speeds are strictly larger than the right speeds up to
\(c_0\). On \((c_0, h_L)\), comparing backward from the jointly scaled turn by evaluating the right speeds at
\(c_0 + \mu(i - c_0)\) and dividing them by \(\mu\) again keeps both left speeds strictly larger,
while the affine dilation leaves the duration integral over \([c_0, h_R]\) unchanged. Therefore \(t_L < t_R\),
and Lemma~\ref{flight:energy} gives \((M_L - M_R)' = e^{-t_L} - e^{-t_R} > 0\) at every periodic match.
By Lemma~\ref{pos:chartlemma} the forward displacement crosses upwards at every orbit.
This excludes a neutral orbit. Between two nested orbits the displacement would have to
go from positive to negative, contradicting this crossing sign (Lemma~\ref{geom:disk}).
\certref{cert_08_posdef_middle.py}{verify_middle_thresholds}
{The rational formula for \(\phi\) and the definitions of \(A_*,C_A\).}
{The formulas for \(\phi_x,\phi(1-2a)\) and the factorizations of \(\phi(B)-\phi(x)\) and \(2C_A-(3+C_A)A\) hold.}
\end{proof}

\subsection{Exclusion of four hyperbolic cycles in the middle chart}\label{subsec:posdef_middle_excl}

We now prove Proposition~\ref{pos:middle} by deforming the left force linearly to an affine endpoint while
keeping the right force fixed. We first record the third-order contact sign and crossing bound at that affine
endpoint.

\begin{lemma}[The affine endpoint]\label{pos:middleend}
Let \(0 < \gamma < 1/4\). Take \(W_L(\omega) = s + \gamma\omega\) and an analytic force \(W_R > 0\) on \((0,
H_*)\) with \(H_* < \infty\). Assume that \(\sqrt{\omega}\, W_R(\omega)\) is analytic in \(\sqrt{\omega}\) with a
strictly positive value at \(\omega = 0\), and that \(W_R\) admits a Lipschitz extension near \(H_*\) with
\(W_R(H_*) = 0\). Suppose \(W_R' - \gamma\) has successive signs \(-, +,
-\) separated by \(0 < B_\omega < C_\omega < H_*\) (allowing isolated equalities on the outer two intervals),
and that \(W_R'\) decreases strictly on \((C_\omega, H_*)\). Consider ordinary returns with right turn strictly
below \(H_*\), and put \(\mathcal D_{LR} = M_L - M_R\). Then:
\begin{enumerate}[label=(\roman*)]
\item any periodic match requires \(s > 0\);
\item whenever \(\mathcal D_{LR} = \mathcal D_{LR}' = \mathcal D_{LR}'' = 0\), one has \(\mathcal D_{LR}''' > 0\);
\item at most one distinct regular launch satisfies \(\mathcal D_{LR} = 0\) and \(\mathcal D_{LR}' \le 0\).
\end{enumerate}
\end{lemma}

\begin{proof}
With launch speed \(p > 0\), the solution of \(\omega'' + \omega' + \gamma\omega + s = 0\) from \(\omega(0) =
0\), \(\omega'(0) = p\) is
\[
 \omega(t) = p K(t) - s \int_0^t K(v)\,\dd v, \qquad
 K(t) = \frac{e^{r_+ t} - e^{r_- t}}{r_+ - r_-} > 0 \quad (t > 0),
\]
where \(r_\pm = (-1 \pm \sqrt{1 - 4\gamma})/2 < 0\). If \(s \le 0\), then \(\omega(t) > 0\) for all \(t > 0\) and
no return occurs, proving~(i).

For \(s > 0\), apply Proposition~\ref{cub:affine} with \(\epsilon = -1\), \(W = W_R\),
and \(M_{\mathrm{aff}} = M_L\). The positive section pole of \(W_R\) gives \(\epsilon W_R \to -\infty\) at
\(\omega = 0\), guaranteeing the terminal speed-ratio order \(\epsilon(z_{W_R} - z_\gamma) < 0\) just before the
section. Proposition~\ref{cub:affine} then gives \(\epsilon \mathcal D_{LR}''' < 0\), i.e.,
\(\mathcal D_{LR}''' > 0\), proving~(ii). Finally, Lemma~\ref{cub:constant} with \(\epsilon = -1\) gives~(iii).
\end{proof}

\begin{proposition}[Attracting focus in the middle coordinates]\label{pos:middle}
In~\eqref{pos:frame} with \(g, \lambda > 0\) and \(q > 1\), an equilibrium of negative trace in \(x > 0\) cannot
be surrounded by four hyperbolic periodic orbits.
\end{proposition}

\begin{proof}
Suppose for contradiction that four hyperbolic periodic orbits surround a negative-trace focus in \(x > 0\).

\proofstep{1}{Two downward sign changes}
Use the normalized forces~\eqref{pos:profile}, launch energy \(y_0\), and \(\mathcal D_{LR} = M_L - M_R\).
By Lemma~\ref{pos:chartlemma}, near each periodic match \(\mathcal D_{LR}\) has the sign of the outward forward
displacement. On the common open interval of successful launches (verified in Step~3),
four simple zeros of \(\mathcal D_{LR}\) produce at least two downward crossings (since between any two upward
crossings there must lie a downward crossing). We will continue a pair of downward crossings to the affine
endpoint of Lemma~\ref{pos:middleend}.

\proofstep{2}{The fixed right force}
By Lemma~\ref{pos:midgate} and Lemma~\ref{pos:midpowers}, we have \(0 < h < 1\), \(A < A_*\),
and \(\phi(A) < \Pi < \Lambda < (1 - 2a)^2\). The left force \(W_L\) increases strictly from a negative section
pole to \(+\infty\). Stop the right force \(W_R\) at its first zero, or at \(F(A)\) if \(W_R\) has no earlier
zero; call this height \(H_*\). In the latter case, \(F(x)\) and \(H(x)\) in~\eqref{pos:profile} both tend to
\(0\) as \(x \to \infty\), and \(W_R'\) remains bounded because \(f = -H'/h \to 1\) as \(x \to \infty\) in
Lemma~\ref{pos:midpowers}. Thus in both cases \(0 < H_* < \infty\), \(W_R > 0\) on \((0, H_*)\),
and \(W_R\) admits a Lipschitz extension near \(H_*\) with \(W_R(H_*) = 0\). By Lemma~\ref{geom:mechlemma},
the right turn of every periodic orbit lies strictly below \(H_*\).

Let \(z = (p - n)/(p + n)\) be the speed asymmetry. The affine response \(z_\gamma(t)\) increases strictly to
\(1\) (as used in Lemma~\ref{cub:constant}). If \(W_R' \le \gamma\) held up to the right turn of a downward
crossing, the cooperative comparison of Lemma~\ref{flight:response} (strict because of the opposite section
poles) would give \(z_R(t_R) < z_\gamma(t_R)\) and \(z_L(t_L) > z_\gamma(t_L)\); equality \(z_R(t_R) = z_L(t_L)\)
at the match would then force \(t_R > t_L\), whence \(\mathcal D_{LR}' = e^{-t_L} - e^{-t_R} > 0\) by
Lemma~\ref{flight:energy}, contradicting \(\mathcal D_{LR}' \le 0\) at this crossing.
Therefore \(W_R' > \gamma\) somewhere in \((0, H_*)\). By Lemma~\ref{pos:midpowers},
the set \(\{W_R' > \gamma\}\) is a single interval \((B_\omega, C_\omega)\).
The positive section pole forces \(B_\omega > 0\), and the preceding comparison gives \(B_\omega<H_*\).
If \(H_*\le C_\omega\), \(W_R\) would increase from \(W_R(B_\omega)>0\) up to \(H_*\),
contradicting its zero limit there. Thus \(C_\omega<H_*\). By Lemma~\ref{pos:midpowers},
\(W_R'\) decreases strictly on \((C_\omega, H_*)\), and any earlier equalities \(W_R' = \gamma\) are isolated by
analyticity.

\proofstep{3}{The left deformation and cubic contact sign}
Write \(J_L = W_L - \gamma\omega\) and introduce the two-parameter family of left forces
\begin{equation}\label{pos:step1}
 W_{b, s}(\omega) = \gamma\omega + s + b J_L(\omega), \qquad 0 \le b \le 1,\quad s \in \R,
\end{equation}
starting at \((b, s) = (1, 0)\), while holding \(W_R\) fixed. Write \(M_L\) for the deformed left return map.
For every \(b > 0\), the negative section pole persists, \(W_{b, s}' > \gamma\), \(W_{b, s}'' < 0\), and \(W_{b,
s}\) crosses zero once. Setting \(f_1 = W_L' - 2/9\) and \(g_b = W_{b, s}' - 2/9\), we have for \(0 < b \le 1\):
\[
 g_b = b f_1 + (1 - b)\!\left(\gamma - \frac{2}{9}\right), \qquad
 3 g_b g_b'' - 5 (g_b')^2 = b^2\bigl[3 f_1 f_1'' - 5 (f_1')^2\bigr] + 3b(1 - b)\!\left(\gamma -
 \frac{2}{9}\right) f_1'' > 0.
\]
Here \(2/9 < \gamma < 1/4\) because \(q > 1\), and Lemma~\ref{pos:midpowers} yields \(f_1 > 0\) and \(3 f_1 f_1''
> 5 (f_1')^2\), hence \(f_1'' > 0\). Thus \(((W_{b, s}' - 2/9)^{-2/3})'' < 0\) holds strictly on the left.
On the right, Lemma~\ref{pos:midpowers} gives the unique maximum of \(W_R'\) on \((B_\omega, C_\omega)\).
Beyond that maximum \(W_R''<0\), and \(((W_R'-2/9)^{-2/3})''>0\) wherever \(W_R'>2/9\).
Theorem~\ref{cub:mirror} (including truncation at a turn) therefore yields \(\mathcal D_{LR}''' > 0\) at every
contact through order two for all \(b > 0\). In particular, both initial downward crossings at \((1, 0)\) are simple.

Between any two successful launches on a given wing, all intermediate launches succeed: outgoing speeds are
strictly ordered by the scalar energy equation, the force is positive between the two turns (using \(W_R > 0\) on
\((0, H_*)\) and strict increase of \(W_{b, s}\) past its first turn),
so an intermediate launch turns regularly between them, and its returning speed stays strictly above the smaller
returning speed down to the section. On the resulting common open interval of launches,
Lemma~\ref{flight:regular} ensures that \(M_L, M_R\) are jointly analytic in \((y_0, b,
s)\) near every ordinary match; in particular, \(\sqrt{\omega}\, W_{b, s}\) is analytic in \((\sqrt{\omega}, b,
s)\) at \(\omega = 0\), including at \(b = 0\).

\proofstep{4}{Ordering the two parameter variations}
We apply Lemma~\ref{cub:opening} to \(-\mathcal D_{LR}\), advancing \(1 - b\) and adjusting \(-s\).
By Lemma~\ref{cub:variation}, the derivative with respect to the adjustable parameter \(-s\) is strictly
positive, and the ratio of the advancing derivative to the adjustable derivative is
\[
 \frac{\int_0^{h_L} J_L(\omega)\, V(\omega)\,\dd\omega}{\int_0^{h_L} V(\omega)\,\dd\omega}, \qquad
 V(\omega) = e^{\tau_-(\omega)} - e^{\tau_+(\omega)},
\]
where \(\tau_\pm(\omega)\) are the outgoing and returning elapsed times on the deformed left flight.
We show that this weighted mean is strictly increasing in the launch energy \(y_0\) for every \(b > 0\).

At a fixed current height \(\omega\), write \(y = p^2/2\), \(t = \tau_- - \tau_+\),
and let \(T\) be the normalized first response~\eqref{flight:normalized} there.
Since \((\tau_+)_\omega = 1/p\) and \((\tau_-)_\omega = -1/n\), we have
\[
 -\partial_\omega \log V = \frac{e^t / n + 1/p}{e^t - 1},
\]
which depends only on \(\omega\) and \(y\). At fixed \(\omega\), Lemma~\ref{flight:energy} gives \((n^2/2)_y =
e^{-t}\), so differentiating with respect to \(y\) gives
\[
 \partial_y \partial_\omega \log V = \frac{1/n^3 + 1/p^3}{e^t - 1} + \frac{e^t t_y}{(e^t - 1)^2}\left(\frac{1}{n}
 + \frac{1}{p}\right).
\]
Using \(t_y = e^{-t/2} T / (p^2 - n^2)\) and \(z = (p - n)/(p + n)\),
this derivative is strictly positive if and only if
\[
 T > -\frac{4 z (e^{t/2} - e^{-t/2})(1 + 3z^2)}{(1 - z^2)^2}.
\]
Because \(W_{b, s}\) is strictly concave, Lemma~\ref{cub:mirrorfirst} gives \(T > -4 t z / (1 - z^2)\),
which suffices since \(2\sinh(t/2) > t\) and \((1 + 3z^2)/(1 - z^2) > 1\). As \(\partial_{y_0} y > 0\),
we conclude that \(\partial_\omega \partial_{y_0} \log V > 0\).

Now differentiate the ratio \(\int_0^{h_L} J_L V\,\dd\omega / \int_0^{h_L} V\,\dd\omega\) with respect to
\(y_0\). At the ordinary turn \(\omega = h_L\), we have \(V = O(\sqrt{h_L - \omega})\) and \(V_{y_0} = O((h_L -
\omega)^{-1/2})\), while at \(\omega = 0\) both \(V\) and \(V_{y_0}\) are bounded by Lemma~\ref{flight:regular}
and \(J_L = O(\omega^{-1/2})\). Thus there is no boundary contribution from the moving turn \(h_L\),
and the derivative equals the covariance of \(J_L\) and \(\partial_{y_0} \log V\) with respect to the probability
density \(V / \int_0^{h_L} V\,\dd\omega\). Since \(J_L' = W_L' - \gamma > 0\) and \(\partial_\omega
\partial_{y_0} \log V > 0\), both functions are strictly increasing in height; their covariance is strictly
positive (being half the expectation of the product of their pairwise differences for two independent draws from
the density). This verifies both the ratio ordering between distinct neutral launches and the strict derivative
condition at a triple contact in Lemma~\ref{cub:opening}.

\proofstep{5}{Uniform a priori bounds at the two crossings}
Suppose \(b > 0\) and \(\mathcal D_{LR} = 0\), \(\mathcal D_{LR}' \le 0\). Then \(t_R \le t_L\),
and since \(W_{b, s}' > \gamma\),
\begin{equation}\label{pos:downtime}
 z_R(t_R) = z_L(t_L) \ge z_\gamma(t_L) \ge z_\gamma(t_R).
\end{equation}
By the comparison in Step~2, the right turn height satisfies \(h_R > B_\omega\). Write \(p_0,
n_0\) for the common section speeds and \(h_L, h_R\) for the turn heights; all bounds derived below depend only
on the fixed right force \(W_R\) and \(J_L\), not on \(b, s\), or the crossing.

Because \(p_R\) is decreasing in height,
\[
 \frac{p_0^2}{2} = \int_0^{h_R} (p_R + W_R)\,\dd\omega \le H_* p_0 + \int_0^{H_*} W_R\,\dd\omega,
\]
which bounds \(p_0\) from above. Let \(d > 0\) be a lower bound for \(W_R\) on \((0, B_\omega]\).
Starting at \(B_\omega\) with \(n_R(B_\omega) > 0\) and integrating toward the section as
in~\eqref{cub:speedbound} of Lemma~\ref{cub:constant} gives \(n_0 \ge \min(d/2, \sqrt{d B_\omega}) > 0\).
Hence \(z_R(t_R) = (p_0 - n_0)/(p_0 + n_0)\) is bounded uniformly below \(1\),
and~\eqref{pos:downtime} yields a uniform upper bound \(t_R \le t_L \le t_* < \infty\).

The common swept area \(\mathcal A = (p_0^2 - n_0^2)/2\) satisfies, by Cauchy--Schwarz on each wing \(j \in \{L,
R\}\),
\[
 4 h_j^2 \le \left(\int_0^{h_j} (p_j + n_j)\,\dd\omega\right)\left(\int_0^{h_j} \left(\frac{1}{p_j} +
 \frac{1}{n_j}\right)\dd\omega\right) = \mathcal A\, t_j.
\]
Thus \(\mathcal A \ge 4 B_\omega^2 / t_* > 0\), and since \(\mathcal A \le p_0^2/2\),
\(h_L\) has a uniform upper bound \(K\). Positivity of \(W_{b, s}(h_L)\) and increase of \(J_L\) yield \(s >
-\gamma K - \max(0, J_L(K))\). Writing \([f]_- = \max(0, -f)\), the outgoing energy equation gives
\[
 \frac{p_L(\omega)^2}{2} \le \frac{p_0^2}{2} + \int_0^K [W_{b, s}]_-\,\dd\omega
  \le \frac{p_0^2}{2} + K [s]_- + \int_0^K |J_L|\,\dd\omega,
\]
which uniformly bounds \(p_L\) (and hence \(n_L \le p_L\)). From \(\mathcal A \le 2 h_L \sup p_L\),
\(h_L\) is bounded uniformly away from zero. Finally, integrating the outgoing energy equation gives \(s h_L \le
p_0^2/2 + \int_0^K |J_L|\,\dd\omega\), bounding \(s\) from above.

\proofstep{6}{Regularity of subsequential limits}
Consider any sequence of parameter values with paired downward crossings. By Step~5,
pass to a subsequence along which \(b, s\), both launch energies, and all four turn heights converge.
Extend each leg's kinetic energy \(X(\omega)\) by zero past its turn up to the fixed height bound on that wing.
By the uniform speed bounds and the uniform section expansions (using \(n_R \le p_R \le p_0\) on the right),
\(|X'(\omega)| \le K_1(1 + \omega^{-1/2})\) almost everywhere. By Arzel\`a--Ascoli, after a further extraction,
each kinetic energy converges uniformly to a continuous limit \(X\) on \([0, h]\),
starting positive at \(\omega = 0\), vanishing at \(h > 0\), and satisfying
\[
 X' = \pm \sqrt{2 X} - W, \qquad \int_0^h \frac{\dd\omega}{\sqrt{2 X}} \le t_*,
\]
where \(W\) is the limiting force (passing the integral form of the energy equation by dominated convergence,
and the duration bound by Fatou's lemma with the approximating integrands extended by zero past their turns).

At any interior zero \(\omega_0 \in (0, h)\) of \(X\), we have \(X'(\omega_0) = 0\) and hence \(W(\omega_0) =
0\). At any point \(\omega_0 \in (0, h]\) (interior or terminal) where \(X(\omega_0) = W(\omega_0) = 0\),
let \(L_{\mathrm{Lip}}\) be a local Lipschitz constant for \(W\) near \(\omega_0\),
and let \(Q_\delta = \max\{X(\omega) : \omega \in [0, h],\, |\omega - \omega_0| \le \delta\}\).
Integrating from \(\omega_0\) gives \(Q_\delta \le \delta \sqrt{2 Q_\delta} + L_{\mathrm{Lip}} \delta^2 / 2\),
whence \(Q_\delta = O(\delta^2)\) and the reciprocal speed \(1/\sqrt{2X}\) would not be integrable near
\(\omega_0\), contradicting \(\int_0^h (2X)^{-1/2}\,\dd\omega \le t_*\). Thus \(X > 0\) on \([0,
h)\) and \(W(h) > 0\) by the one-sided energy equation. In particular,
the limiting right turn lies strictly below \(H_*\), and both legs join at an ordinary turn.
Fix a positive section below each limiting turn. In elapsed time the turn event \(\dot\omega=0\) is transverse
since \(\ddot\omega=-W(h)<0\), and both crossings of the fixed section are transverse.
The segments down to \(\omega=0\) have speeds bounded away from zero and the joint analyticity in \(\sqrt\omega\)
from Step~3. Lemma~\ref{flight:regular} therefore ensures convergence of all launch derivatives near each
limiting match, including at \(b = 0\).

\proofstep{7}{Continuation to the affine endpoint}
Apply Lemma~\ref{flight:continue}(iii) to \(-\mathcal D_{LR}\) with advancing parameter \(1 - b \in [0,
1]\) and adjustable parameter \(-s\), on the relatively open domain of positive launches producing ordinary
returns on both wings with \(h_R < H_*\) (Step~3). For \(b > 0\), Steps~3 and~4 supply the third-order contact
sign and the variation ordering of Lemma~\ref{cub:opening}(2), so every pair of distinct zeros with \(\mathcal
D_{LR}' \le 0\) continues across all sufficiently small advances into two simple downward crossings.
Steps~5 and~6 provide regular subsequential limits for the pair together with a common limiting \(s\).
At \(b = 0\), Lemma~\ref{pos:middleend}(ii) supplies the same third-order sign \(\mathcal D_{LR}''' > 0\),
preventing coalescence even at the endpoint. Lemma~\ref{flight:continue}(iii) therefore yields two distinct
regular launches with \(\mathcal D_{LR} = 0\) and \(\mathcal D_{LR}' \le 0\) at \(b = 0\),
contradicting Lemma~\ref{pos:middleend}(iii).
\end{proof}


\section{Positive-definite determinant: ratio regimes and reduction theorems}\label{sec:posdef_ratios}

This section closes both the positive-definite single-nest reduction and the one-direction bound left open at the
end of Section~\ref{sec:one}. Our main analytical task is Proposition~\ref{pos:stable},
which proves that at most two limit cycles, counted with return multiplicity,
surround an attracting focus in the chart~\eqref{pos:frame} (\(0 < q < 1\), \(g, \lambda,
U > 0\)) when the corrected polynomial \(C_0\) has opposite-sign roots with \(0 < \rho < A\).

For Proposition~\ref{pos:stable} we prove \(\mathcal D''>0\) at every neutral match,
where \(\mathcal D=\mathcal D_{RL}=M_R-M_L\). This gives positive curvature for the reversed return displacement.
Write $m=(1-q)/q$ and let $A$ be the damping-root ratio. The table describes
the cases after the occupation bounds of Lemma~\ref{pos:occupation}. In particular,
$m\ge2$ requires $A>m$. The cutoff is $A_0=2(2m+1)/(m+3)$.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Index & Range of $A$ & Test & Lemma\\
\midrule
$0<m<2$ & $A<A_0$ & Remove the pole & \ref{pos:tilt}\\
$0<m\le9/5$ & $A\ge A_0$ & Column inequalities & \ref{pos:large1}\\
$9/5<m<2$ & $A_0\le A\le2$ & Column inequalities & \ref{pos:large1}\\
$9/5<m<2$ & $A>2$ & Displaced line & \ref{pos:large2}(1)\\
$m=2$ & $A>m$ & Displaced line & \ref{pos:large2}(2)\\
$m>2$ & $A>m$ & Displaced line if~\eqref{pos:tiltbound} holds & \ref{pos:large2}(2)\\
$m>2$ & $A>m$ & Node chart if~\eqref{pos:tiltbound} fails & \ref{pos:large3}\\
\bottomrule
\end{tabular}
\end{center}
The column and displaced-line tests combine with the slope signs of Lemma~\ref{pos:signs}
and truncation at the last equality of speed asymmetries (Lemma~\ref{pos:lastcomparison}).
We then continue \(\rho\) to the zero-trace endpoint \(A\),
using a second force deformation when \(m<2\) and \(A<\min(B,A_0)\), to bound the total return multiplicity by two.

Only the large-tilt node-chart step uses a second real direction at infinity (\(\lambda^2 > 4k\)).
The same bound therefore applies when the angular cubic has negative discriminant (\(\lambda^2 < 4k\)),
completing Proposition~\ref{one:count} for systems with one real direction at infinity (extending uniqueness
results in \cite{Coppel,Cherkas,Ye}). Combining Section~\ref{sec:posdef_middle} with Proposition~\ref{pos:stable}
then rules out every larger-saddle branch except two positive corrected roots straddling \(A_o\),
forces both saddle ratios above \(2\), and transfers the field to the smaller saddle chart to yield
Proposition~\ref{pos:witness}. The inequalities of Proposition~\ref{pos:witness} are the hypotheses for selection
at fixed quadratic part in Theorem~\ref{ext:contact}.

\subsection{Occupation bounds and truncation at equal speed ratios}\label{subsec:posdef_stable_setup}

Return to~\eqref{pos:frame}, writing \(x\) henceforth for the normalized abscissa in units of
\(d\) (called \(z\) in Lemma~\ref{pos:chartlemma}). Our standing hypotheses and notation throughout
Subsections~\ref{subsec:posdef_stable_setup}--\ref{subsec:posdef_stable_prop} (except when changing charts or
taking limits) are
\begin{equation}\label{pos:stablepar}
\begin{aligned}
 &0 < q < 1, \qquad g, \lambda, U > 0, \\
 C_0(x) &= (x - \rho)(x + S), \qquad 0 < \rho < A, \qquad S > 0, \\
 k &= 1 - q, \qquad m = \frac{k}{q}, \qquad A_0 = \frac{2(2m + 1)}{m + 3}, \\
 \Pi &= \frac{\rho S}{A}, \qquad E = \frac{(A - \rho)(A + S)}{A}, \\
 J &= 1 + \frac{(S - 1)(1 + \rho)}{1 + A}, \qquad c_1 = \frac{(A - \rho)(A + S)}{1 + A}.
\end{aligned}
\end{equation}
In these subsections use \(\mathcal D=\mathcal D_{RL}=M_R-M_L\) on the common launch interval.
By Lemma~\ref{pos:chartlemma}, the forward displacement \(D\) has the sign and zero order of \(-\mathcal D\).
At a neutral match in launch energy,
\[
 D''=-\frac{\mathcal D''}{M_R'}, \qquad
 (M_L^{-1}\circ M_R)''=\frac{\mathcal D''}{M_L'}.
\]
The enclosed focus repels in reversed time since \(C_0(A)>0\) gives \(P(a)>0\) and negative physical trace.
The \(E\) in~\eqref{pos:stablepar} is a residue parameter. When testing the forces we use \(x,y\) for the left
and right abscissas and \(i,j\) for their heights. Primes on profiles denote height derivatives,
and primes on return maps denote launch derivatives. With \(\phi(x; b) = x^k(x + b)/(1 + x)\),
the correction profile \(H\) in~\eqref{pos:profile} admits the two decompositions
\begin{equation}\label{pos:stableH}
 H(x) = \phi(x; J) + \frac{c_1 x^k}{x - A}
      = \phi(x; \Pi) + \frac{E x^{1+k}}{(1 + x)(x - A)}.
\end{equation}

\begin{lemma}[Occupation bounds]\label{pos:occupation}
Under~\eqref{pos:stablepar}, the existence of a periodic orbit in \(x > 0\) requires \(J > (2m + 1)^2\) and \(S >
(2m + 1)^2\). If \(m \ge 2\) or \(A \ge A_0\), it also requires
\[
 A > m, \qquad \Pi > \Pi_0 := 1 + \frac{m(1 + A)^2}{A - m}.
\]
When \(m \ge 2\), it further requires \(E < (\Pi - \Pi_0)\bigl(\sqrt{A/m} - 1\bigr)\).
\end{lemma}

\begin{proof}
For \(0 < b \le (2m + 1)^2\), the derivative \(\phi_x(x; b)\) has the sign of \(m x^2 + (1 + 2m - b) x + m b\),
which is strictly positive at \(b = 0\) and equals \(m(x - 2m - 1)^2 \ge 0\) at \(b = (2m + 1)^2\).
By affine dependence on \(b\) and \(J > 0\), if \(J \le (2m + 1)^2\) then \(\phi(\cdot; J)\) is nondecreasing on
\((0, \infty)\), and the opposite-sign pole term \(c_1 x^k/(x - A)\) in~\eqref{pos:stableH} gives \(W_R > W_L\)
at all equal heights, contradicting Lemma~\ref{flight:area}. Thus \(J > (2m + 1)^2 > 1\),
which in turn implies \(S > J > (2m + 1)^2\) since \(0 < \rho < A\).

For paired equal-height abscissas \(l < A < r\), define
\[
 D_p = \frac{l^k/(1 + l) - r^k/(1 + r)}{r^k - l^k}.
\]
The second decomposition in~\eqref{pos:stableH} has base gap \(\phi(r; \Pi) - \phi(l; \Pi) = (r^k - l^k)[1 - (\Pi
- 1) D_p]\). Because the pole term \(E x^{1+k}/[(1 + x)(x - A)]\) is positive on \(R\) and negative on \(L\),
Lemma~\ref{flight:area} requires this base gap to be strictly negative at some positive height; in particular
\(\Pi > 1\) (by the monotonicity proved above for \(b \le 1\)) and \(D_p > 0\) there.
If \(m \ge 2\) and \(A \le m\), Lemma~\ref{one:paired} yields \(D_p \le 0\) at all positive heights,
which is impossible. Hence in both cases (\(m \ge 2\) or \(A \ge A_0\)) we have \(A > m\) and \(A \ge A_0\),
since \(A_0 - m = (2 - m)(1 + m)/(m + 3)\). Lemma~\ref{one:paired} then gives \(D_p < D_p(0) = 1/(\Pi_0 - 1)\) at
all positive heights, forcing \(\Pi > \Pi_0\).

Now suppose \(m \ge 2\), and write \(I_j = \int_l^r x^{j - 1 - 2q}\,\dd x\).
We claim that \(A I_0 / I_1 \le \sqrt{A/m}\) for every equal-height pair \(l < A < r\). First,
at \(A = m\) we have \(I_1 - A I_0 \ge 0\) because its height derivative is \(-(r^k - l^k) D_p \ge 0\) by
Lemma~\ref{one:paired}. Second, holding the ratio \(r/l\) fixed, the moment identity~\eqref{one:moments} from
Lemma~\ref{one:shift} shows that \(I_1 / (\sqrt{A}\, I_0)\) increases with \(A\) since \(\sqrt{lr/A}\) does.
Thus \(I_1/(\sqrt{A}\, I_0) \ge \sqrt{m}\), proving the claim for all \(A > m\).

Finally, choose the equal-height pair \((l, r)\) from~\eqref{pos:pair}.
Expanding \(C_0(x) = (x - A)(x + \Pi_0) + (\Pi - \Pi_0)(x - A) + E x\) gives
\[
 0 = \int_l^r (x - A)(x + \Pi_0) x^{-1-2q}\,\dd x + (\Pi - \Pi_0)(I_1 - A I_0) + E I_1.
\]
The first integral is strictly positive because its height derivative is the base gap \(\phi(r; \Pi_0) - \phi(l;
\Pi_0) = (r^k - l^k)[1 - (\Pi_0 - 1) D_p] > 0\). Dividing by \(I_1 > 0\) gives \(E < (\Pi - \Pi_0)(A I_0/I_1 - 1)
\le (\Pi - \Pi_0)(\sqrt{A/m} - 1)\).
\end{proof}

\begin{lemma}[Reference curvature]\label{pos:weakpower}
Let \(0 < m < 2\) and \(b > (2m + 1)^2\), and let \(B < C\) be the two stationary abscissas of \(\phi(x; b)\). Then
\[
 m < B < 2m + 1 < C, \qquad C = \frac{m B + 1 + 2m}{B - m}.
\]
For \(0 < A < \min(B, A_0)\), define
\[
 Z(x) = \frac{x^2 |x - B| |x - C|}{|x - A| (1 + x)^3}, \qquad
 \alpha = k\left[1 - \frac{\max(0, B - A_0)}{8}\right], \qquad
 \xi = \frac{2C}{3 + C}.
\]
Then \(\alpha > 0\) (since \(B < 2m + 1 < 5\)) and \(|\phi'| = k Z\). On the left wing \((0, A)\),
\(Z^{-\alpha}\) is strictly increasing and strictly concave in height. On the interval \((B,
C)\) of the right wing, \(Z^{-\alpha}\) decreases strictly to a unique minimum beyond \(\max(B, \xi)\),
and then increases strictly with positive second height derivative. Moreover, \(\max(B, \xi) \ge A_0\).
\end{lemma}

\begin{proof}
The ordering \(m < B < 2m + 1 < C\) and the relation \(C = (m B + 1 + 2m)/(B - m)\) follow from the derivative
quadratic \(m x^2 + (1 + 2m - b) x + m b = 0\) in Lemma~\ref{pos:occupation}. Moreover,
\(2C - (3 + C) B = (1 + B)(m + 3)(A_0 - B)/(B - m)\), so \(\xi \ge B\) precisely when \(B \le A_0\),
and \(\xi\) decreases strictly in \(B\); hence \(\max(B, \xi) \ge A_0\).

Applying the height differentiation rule of Lemma~\ref{pos:chartlemma} to \(\phi(x; BC)\) gives \(|\phi'| = k
Z\). On \((B, C)\), the logarithmic derivative
\[
 D_1 = \frac{x Z_x}{Z} = \frac{2 - x}{1 + x} - \frac{x}{C - x} + \frac{x(B - A)}{(x - B)(x - A)}
\]
decreases strictly from \(+\infty\) to \(-\infty\). Dropping the last positive term leaves \((2 - x)/(1 + x) -
x/(C - x) = [2C - (3 + C)x]/[(1 + x)(C - x)]\), which is positive up to \(\xi\),
so the unique zero of \(D_1\) on \((B, C)\) lies strictly beyond \(\max(B, \xi)\).
By the second differentiation rule of Lemma~\ref{pos:chartlemma}, the second height derivative
\((Z^{-\alpha})''\) has the sign of
\[
 \alpha D_1^2 - L D_1 - x (D_1)_x, \qquad
 L = 1 + q - \frac{x}{1 + x} - \frac{x}{x - A}.
\]

To certify \(D_1 > 0\) on \((0, A)\) (so \(Z^{-\alpha}\) increases in height as \(x\) decreases) and both
curvature signs (negative on \((0, A)\) and positive on \((\max(B, \xi), C)\)),
clear the common denominator \(M = (x - B)(x - C)(x - A)(1 + x)\) for \(D_1\) (strictly negative on \((0,
A)\)) and \(M^2\) for the curvature expression. Split the parameter range into \(B < A_0\) and \(B \ge A_0\).
In each regime, map \(x\) onto \((0, A)\) or \((\max(B, \xi), C)\) via \((l + r v)/(1 + v)\) (\(v > 0\)),
set \(A = \min(B, A_0)/(1 + s)\), substitute \(C = (m B + 1 + 2m)/(B - m)\), map \(B\) onto \((m,
A_0)\) or \([A_0, 2m + 1)\), and set \(m = 2t/(1 + t)\). After guarding all step denominators and
pre-substitution factors \((x, 1 + x, 1 + m, 8(m + 3), C - x, B - m, |x - A|, |x - B|)\),
all six transformed integer polynomials have strictly positive coefficients,
with surviving terms on the closed face \(B = A_0\) in the second regime.
\certref{cert_09_posdef_ratios.py}{verify_reference_curvature}
{\(\phi(x;BC)\) and the formula for \(C\). The two parameter ranges split at \(B=A_0\).}
{The signed height derivative and the factorization of \(2C-(3+C)B\) have the stated forms.
The left slope and both power curvatures have the stated signs in each range.}
\end{proof}

We now establish the truncation criterion for proving \(\mathcal D'' > 0\) at a neutral periodic match.
By Lemma~\ref{pos:chartlemma}, at a neutral match \(\mathcal D'' > 0\) in launch energy gives the same strict
second-derivative sign for the reversed return map.

\begin{lemma}[Truncation at equal speed ratios]\label{pos:lastcomparison}
Consider a neutral periodic match under~\eqref{pos:stablepar}. Pair heights \(i,
j\) on the left and right wings by equal remaining duration \(t\), increasing from \(0\) at the turns to the
common full duration \(t_0\) at the section. Write \(V = p + n\) for the speed sum and \(z = (p - n)/V\) for the
speed asymmetry.
\begin{enumerate}[label=(\roman*)]
\item If \(z_L(t) = z_R(t)\) at some interior time \(t \in (0, t_0)\), there is a last such equality.
At its paired heights \((i_*, j_*)\), put \(\nu = V_L/V_R\). Then
\begin{equation}\label{pos:last}
 0 < \nu < 1, \qquad i_* > \nu j_*, \qquad W_L(i_*) \ge \nu W_R(j_*) > 0, \qquad
 \int_0^{i_*} W_L\,\dd\omega > \nu^2 \int_0^{j_*} W_R\,\dd\omega.
\end{equation}
\item At this last equality, define the displaced height line and force gap
\begin{equation}\label{pos:line}
 i = i_* + \nu(j - j_*), \qquad G(j) = \nu W_R(j) - W_L(i), \qquad j \ge j_*.
\end{equation}
With original turn heights \(h_L, h_R\), define the truncated and rescaled forces
\[
 W_1(v) = W_L(i_* + v), \quad h_1 = h_L - i_*, \qquad
 W_2(v) = \nu W_R(j_* + v/\nu), \quad h_2 = \nu(h_R - j_*).
\]
The two truncated flights have positive forces, equal durations, and identical launch and return speeds.
If \(G\) changes sign only upwards on the common projection, then \(W_2 - W_1\) switches sign once,
from negative to positive, at some \(0 < c < h_2 < h_1\).
\item To rule out an interior equality \(z_L = z_R\), it suffices to verify the upward-only crossing condition
in~(ii) together with
\begin{equation}\label{pos:dilate}
 \frac{W_1\bigl(c + \mu(v - c)\bigr)}{\mu} < W_2(v), \qquad
 \mu = \frac{h_1 - c}{h_2 - c}, \quad c < v \le h_2.
\end{equation}
\item Under~(ii), a sufficient condition for~\eqref{pos:dilate} is
\[
 W_1(v) - (v - c) W_1'(v) > 0, \qquad c < v \le h_1.
\]
This holds whenever \(W_L\) is strictly concave on an initial height interval and satisfies \(W_L >
\gamma\omega\) and \(W_L' \le \gamma\) on the remainder of its projection.
\item If there is no interior equality \(z_L = z_R\), then \(z_L < z_R\) throughout \((0, t_0)\).
If in addition \(W_L'\) can exceed \(\gamma\) only on an initial height interval where \(W_L'\) is strictly
decreasing, then \(\mathcal D'' > 0\) in launch energy for \(\mathcal D = M_R - M_L\).
\end{enumerate}
\end{lemma}

\begin{proof}
\proofstep{1}{Proof of~(i)}
At the section \(t = t_0\), the two wings have equal positive finite speeds and \(0 < z < 1\) by
Lemma~\ref{flight:regular} and strict energy dissipation. By~\eqref{pos:profile} and \(C_0(A) > 0\),
\(W_L \to -\infty\) and \(W_R \to +\infty\) as \(\omega \downarrow 0\).
The response equation \(\dot z = (1 - z^2)/2 - 2z W/V\) from Lemma~\ref{flight:response} therefore gives \(\dot
z_L > 0 > \dot z_R\) near \(t = t_0\), whence \(z_L < z_R\) just before the section. Consequently,
if \(z_L = z_R\) anywhere in \((0, t_0)\), there is a largest such time \(t_* \in (0, t_0)\).

On \((t_*, t_0)\), we have \(z_L < z_R\), and the identity \((\log(V^2 z))^{\displaystyle\cdot} = (1 -
z^2)/(2z)\) from Lemma~\ref{flight:response} shows that \((V_L^2 z_L)/(V_R^2 z_R)\) increases strictly from
\(\nu^2\) at \(t_*\) to \(1\) at \(t_0\). Hence \(0 < \nu < 1\), and for all \(t \in (t_*,
t_0)\) we have \(V_L^2 z_L > \nu^2 V_R^2 z_R\), which combined with \(z_L < z_R\) yields \(V_L > \nu V_R\) and
\(n_L = V_L(1 - z_L)/2 > \nu V_R(1 - z_R)/2 = \nu n_R\). From \(\dot\omega = -V(1 - z^2)/4\) we also obtain \(\dd
i/\dd j = [V_L(1 - z_L^2)]/[V_R(1 - z_R^2)] > \nu\) on \((t_*, t_0)\).
Integrating from \(t_*\) to \(t_0\) gives \(i_* > \nu j_*\), and extending the line~\eqref{pos:line} to \(j <
j_*\) places it strictly above the sampled left height \(i(t)\).

At \(t = t_*\), the order \(z_L < z_R\) for \(t > t_*\) implies \(\dot z_L(t_*) \le \dot z_R(t_*)\),
hence \(W_L(i_*)/V_L \ge W_R(j_*)/V_R\), i.e., \(W_L(i_*) \ge \nu W_R(j_*)\). By Lemma~\ref{geom:mechlemma},
the restoring force vanishes only at the enclosed focus, which lies in \((0,
A)\) because \(C_0(A) > 0\) and \(U > 0\); thus \(W_R > 0\) everywhere on the right projection,
and \(W_L > 0\) on \([i_*, h_L]\) (since \(W_L(i_*) > 0\) and \(W_L\) changes sign only once). Finally,
integrating \(W = n - (n^2/2)'\) from \(0\) to \(i_*\) on the left and from \(0\) to \(j_*\) on the right gives
\[
 \int_0^{i_*} W_L\,\dd\omega - \nu^2 \int_0^{j_*} W_R\,\dd\omega
  = \int_{t_*}^{t_0} \bigl(n_L |\dot i| - \nu^2 n_R |\dot j|\bigr)\,\dd t
    + (1 - \nu^2)\,\frac{n(0)^2}{2} > 0,
\]
using \(n_L(i_*) = \nu n_R(j_*)\), \(n_L(0) = n_R(0) > 0\), \(n_L > \nu n_R\), and \(|\dot i| > \nu |\dot j|\).
This proves~\eqref{pos:last}.

\proofstep{2}{Proof of~(ii), (iii), and~(iv)}
Translate left height to \(v = \omega_L - i_*\) and rescale right height to \(v = \nu(\omega_R - j_*)\) while
leaving the clocks unchanged; the damped equations become \(v'' + v' + W_j(v) = 0\) (\(j = 1, 2\)). At \(v = 0\),
\(p_L(i_*) = \nu p_R(j_*)\) and \(n_L(i_*) = \nu n_R(j_*)\) because \(V_L = \nu V_R\) and \(z_L = z_R\) at
\(t_*\), so both truncated flights share identical launch and return speeds, ordinary turns,
and equal durations \(t_*\). Moreover, \(W_2(v) - W_1(v) = G(j_* + v/\nu)\) on the common projection.
The two analytic profiles cannot coincide on an open interval because extending~\eqref{pos:line} to \(j = 0\)
gives \(i = i_* - \nu j_* > 0\), where \(W_R\) has a pole while \(W_L\) is regular.
Isolated zeros without sign change do not affect area or duration comparisons.

By Lemma~\ref{flight:area}, \(W_2 - W_1\) cannot maintain a single sign on \((0, \min(h_1, h_2))\).
Since \(G(j_*) \le 0\) and \(G\) changes sign only upwards, \(W_2 - W_1\) switches once,
from negative to positive, at some \(0 < c < h_2 < h_1\), proving~(ii). If~\eqref{pos:dilate} holds as well,
Lemma~\ref{flight:duration} (with exterior force \(W_1\)) yields strict duration order,
contradicting equal durations and proving~(iii).

For~(iv), the condition \(W_1(v) - (v - c) W_1'(v) > 0\) on \((c, h_1]\) means that \(W_1(v)/(v - c)\) is
strictly decreasing on \((c, h_1]\); combining this with \(W_1(v) \le W_2(v)\) on \((c,
h_2]\) and \(\mu > 1\) immediately yields~\eqref{pos:dilate}. On any initial strictly concave interval of
\(W_L\), the tangent intercept at \(c\) satisfies \(W_1(v) - (v - c) W_1'(v) \ge W_1(c) > 0\); on the
complementary interval where \(W_L > \gamma\omega\) and \(W_L' \le \gamma\),
it satisfies \(W_1(v) - (v - c) W_1'(v) > \gamma(i_* + v) - \gamma(v - c) = \gamma(i_* + c) > 0\).

\proofstep{3}{Proof of~(v)}
If there is no interior equality \(z_L = z_R\), the terminal order near \(t_0\) forces \(z_L < z_R\) throughout
\((0, t_0)\). Under the slope hypothesis, in partial time \(t\) measured from the turn toward the section (as
height decreases), \(W_L'\) can cross any constant \(\ge 1/4\) only upwards (since \(\gamma < 1/4\)),
and by Lemma~\ref{geom:mechlemma} any negative values of \(W_L\) occur only on the final interval before the
section. Lemma~\ref{flight:barrier} therefore gives \(T_L > T_R\) at the section. Since the section speeds agree,
\eqref{flight:normalized} and Lemma~\ref{flight:energy} yield \(\mathcal D'' = (M_R - M_L)'' = e^{-t_0}(t_{L,
y} - t_{R, y}) > 0\).
\end{proof}

We now verify the hypotheses of Lemma~\ref{pos:lastcomparison} across the parameter space
of~\eqref{pos:stablepar}. For \(m < 2\), we separate \(A < A_0\) (Lemma~\ref{pos:tilt}) from \(A \ge A_0\)
(Lemmas~\ref{pos:signs}, \ref{pos:large1}, \ref{pos:large2}); for \(m \ge 2\),
Lemma~\ref{pos:occupation} automatically forces \(A > m \ge A_0\), leaving Lemma~\ref{pos:large2} and the
large-tilt node-chart Lemma~\ref{pos:large3}.

\subsection{Small ratios: removing the pole before comparing slopes}\label{subsec:posdef_small_ratio}

\begin{lemma}[Small ratio]\label{pos:tilt}
Under~\eqref{pos:stablepar}, if \(m < 2\) and \(A < A_0\), then every neutral periodic match satisfies \(\mathcal
D'' > 0\).
\end{lemma}

\begin{proof}
\proofstep{1}{Monotonicity of the left slope}
We verify the hypotheses of Lemma~\ref{pos:lastcomparison}. Let \(B < C\) be the stationary abscissas of
\(\phi(x; J)\) (which exist by Lemma~\ref{pos:occupation}), and set \(\xi = 2C/(3 + C)\). If \(A \ge B\),
then \(B < A_0 \le \xi\) by Lemma~\ref{pos:weakpower}. Use \(Z\) from Lemma~\ref{pos:weakpower} and define the
pole slope function
\[
 N(x) = \frac{x^2(x + m A)}{|x - A|^3 (1 + x)}.
\]
The pole term \(c_1 x^k/(x - A)\) in~\eqref{pos:stableH} contributes \(+c_1 q N_L\) to \(H_L'\) and \(-c_1 q
N_R\) to \(H_R'\). Both \(N_L\) and \(N_R\) decrease strictly in height. For \(x < \min(A, B)\), the quotient
\[
 \frac{N_L}{Z_L} = \frac{(x + m A)(1 + x)^2}{(A - x)^2 (B - x)(C - x)}
\]
also decreases strictly in height (as \(x\) decreases), because each factor \((x + mA)/(A - x)\), \(1/(A - x)\),
\((1 + x)/(B - x)\), and \((1 + x)/(C - x)\) increases in \(x\) on \((0, \min(A, B))\). On \(x < \min(A,
B)\) we have \(H_L' = N_L(c_1 q - k Z_L/N_L)\), which decreases strictly in height wherever it is nonnegative.
If \(B < A\), then on \(B < x < A\) both terms \(c_1 q N_L\) and \(+k Z_L\) of \(H_L'\) are positive and strictly
decreasing in height, because \(x^2(C - x)/(1 + x)^3\) increases in \(x\) up to \(\xi \ge A_0 > A\) and \((x -
B)/(A - x)\) increases in \(x\). Near \(x = 0\), \(H_L \sim \Pi x^k > 0\).
Therefore \(H_L\) increases strictly and concavely in height to a unique maximum,
and then decreases strictly to \(0\) from above. This verifies the slope hypothesis of
Lemma~\ref{pos:lastcomparison}(v), and Lemma~\ref{geom:mechlemma} confines negative values of \(W_L\) to an
initial height interval.

\proofstep{2}{An upper barrier on the returning speed}
Write \(\beta_\pm = (1 \pm \sqrt{1 - 4\gamma})/2\). If \(W_L(\eta) \le \gamma \eta + M\) holds for all \(\eta\)
from a height \(i \ge 0\) to the left turn \(h_L\), then
\begin{equation}\label{pos:speed}
 n_L(i) < \beta_- i + \frac{M}{\beta_+}.
\end{equation}
Indeed, \(n_{\mathrm{up}}(\eta) = \beta_- \eta + M/\beta_+ = (\gamma \eta + M)/\beta_+\) solves the incoming
speed equation \(n' = 1 - (\gamma\eta + M)/n\) wherever it is positive. At \(\eta = h_L\),
regularity of the turn gives \(\gamma h_L + M \ge W_L(h_L) > 0\), so \(n_{\mathrm{up}}(h_L) > 0 = n_L(h_L)\).
Backward comparison of kinetic energies keeps \(n_{\mathrm{up}}(\eta) > n_L(\eta) > 0\) down to \(\eta = i\),
and the strict inequality persists at \(i = 0\) since \(n_L(0) > 0\) and the section pole is integrable.

\proofstep{3}{Removing the pole and proving upward-only crossings of \(G\)}
Fix a neutral match and suppose there is a last interior equality of the speed ratios.
To verify the crossing condition of Lemma~\ref{pos:lastcomparison}(ii) along the displaced line~\eqref{pos:line}
from this equality (extended to \(j>0\)), we shall establish in Step~4 the two rate bounds at positions \(x <
\min(A, B)\) and \(y > \max(B, \xi)\):
\begin{equation}\label{pos:tiltrate}
 \left(\frac{N_R}{Z_L}\right)_j < 0 \quad (y < C), \qquad
 \left(\frac{N_R}{Z_L + Z_R}\right)_j < 0 \quad (y > C).
\end{equation}
First assume \(A < B\), and consider the pole-free forces \(\Omega = -\gamma F + u \phi(x; J)\),
which agree at \(\omega = 0\) and satisfy \(W_L < \Omega_L\) and \(W_R > \Omega_R\) at all positive heights.
Because \(\phi_L(\cdot; J)\) decreases in height on \((0, A)\), applying~\eqref{pos:speed} with \(M = u \phi_L(i;
J) - \gamma F(A)\) gives \(\Omega_L(i) = \gamma i + M > 0\) on the entire left projection,
including at \(i = 0\). On the right wing, \(\Omega_R\) increases from \(\Omega_R(0) = \Omega_L(0) > 0\) up to
\(x = B\), and remains positive beyond \(B\) because \(F(B) < F(m) < 0\) when \(A < m\) (and \(F(A) < 0\) already
when \(A \ge m\)).

We claim that on the open interval between the supposed last equality \(t_*\) and the section \(t_0\),
there is a sampled pair with \(\Omega_R' < \Omega_L'\). Indeed, in the backward cooperative system of
Lemma~\ref{flight:response}, set \(s = \Omega/[V(1 - z^2)]\), \(b = s + j_0(z)\) with \(j_0(z) = z/4 - (z \log
z)/6\), and \(\delta = (W - \Omega)/[V(1 - z^2)]\). The equations for \((z,
b)\) have input \(\Omega'/4\) plus the additional forcing terms
\[
 2 z (1 - z^2)\,\delta, \qquad \bigl[(1 + 3z^2) s + 2 j_0'(z) z(1 - z^2)\bigr]\,\delta,
\]
which are strictly negative on \(L\) and strictly positive on \(R\), and integrable at the section where the
auxiliary variables agree. If \(\Omega_R' \ge \Omega_L'\) held everywhere on \((t_*, t_0)\),
backward cooperative comparison would force \(z_L < z_R\) at \(t_*\), contradicting \(z_L(t_*) = z_R(t_*)\).
At a sampled pair \((i(t), j(t))\) with \(\Omega_R'(j(t)) < \Omega_L'(i(t))\),
keep \(j = j(t) < j_*\) fixed and move the left height up to \(i = i_* + \nu(j - j_*) > i(t)\) (by Step~1 of
Lemma~\ref{pos:lastcomparison}). Because \(\Omega_L' = \gamma - u k Z_L\) increases in height by
Lemma~\ref{pos:weakpower}, we obtain \(\Omega_R'(j) < \Omega_L'(i)\) at this point of the extended line,
which forces \(B < y < C\) and \(Z_R(y) > Z_L(x)\). In particular, \(j_* > j > \omega(B) > F(A)\).

From this earlier point of the extended line up to \(y = C\), the slope difference \(W_R' - W_L'\) is strictly
negative while \(H_L' \ge 0\). On the tail where \(H_L' < 0\), dividing \(W_R' - W_L'\) by \(u k Z_L > 0\) yields
\begin{equation}\label{pos:tiltsign}
 1 - \frac{Z_R}{Z_L} - \frac{q c_1}{k}\left(\frac{N_R}{Z_L} + \frac{N_L}{Z_L}\right).
\end{equation}
Once \(Z_R/Z_L\) drops below \(1\), it decreases strictly and \(y > \max(B, \xi)\). Indeed,
by Lemma~\ref{pos:weakpower}, \(F_1(j) = Z_R^{-\alpha}\) decreases to its minimum beyond \(\max(B,
\xi)\) and then increases convexly, whereas \(F_2(j) = Z_L^{-\alpha}\) increases concavely along the line.
Since \(F_1 < F_2\) at the earlier point found above, at the first zero of \(F_1 - F_2\) we have \(F_1' > F_2'\)
(and \(y > \max(B, \xi)\)); thereafter \(F_1' F_2 - F_1 F_2'\) starts positive and increases because \((F_1' F_2
- F_1 F_2')' = F_1'' F_2 - F_1 F_2'' > 0\). Hence \(Z_R/Z_L = (F_2/F_1)^{1/\alpha}\) decreases strictly once
below \(1\). Since both pole ratios \(N_R/Z_L\) and \(N_L/Z_L\) also decrease strictly by~\eqref{pos:tiltrate}
and Step~1, expression~\eqref{pos:tiltsign} can cross zero only upwards.

Now assume \(B \le A\) (so \(m < B \le A < A_0 \le \xi\)). The same negative sign of \(W_R' - W_L'\) on \(H_L'
\ge 0\) and formula~\eqref{pos:tiltsign} on the left tail (\(x < B\)) apply without needing the auxiliary
comparison. Put \(Z_*(x) = x^2 (C - x)/(1 + x)^3\). For \(A < y \le \xi\) and \(x < B\),
we have \(Z_R(y) \ge Z_*(y) > Z_*(x) \ge Z_L(x)\). On \(\xi < y < C\) and \(0 < x < A\), \(Z_{*,
R}^{-k}\) is increasing and strictly convex in height while \(Z_{*, L}^{-k}\) is increasing and strictly concave
(certified in Step~5 below). Extending the line back to \(y = \xi\) if necessary (where \(i > 0\)
by~\eqref{pos:last} and \(Z_*(x) < Z_*(\xi)\)), the same ratio argument shows that \(Z_{*, R}/Z_{*,
L}\) decreases strictly once below \(1\). Writing
\[
 \frac{Z_R}{Z_L} = \frac{Z_{*, R}}{Z_{*, L}}\,\frac{y - B}{y - A}\,\frac{A - x}{B - x},
\]
whose last two factors are at least \(1\) and nonincreasing along the line,
shows that \(Z_R/Z_L\) again decreases strictly once below \(1\), giving the upward-only sign change through \(y
= C\).

Past \(y = C\), the right slope \(W_R' = \gamma + u(k Z_R - c_1 q N_R)\) increases strictly (since \(N_R\)
decreases and \(Z_R = [y^2(y - B)/(1 + y)^3][(y - C)/(y - A)]\) increases).
The left slope \(W_L'\) decreases strictly up to the maximum of \(H_L\); afterwards, \(W_R' - W_L'\) has the sign of
\[
 1 - \frac{q c_1}{k}\,\frac{N_L + N_R}{Z_L + Z_R},
\]
which increases strictly by~\eqref{pos:tiltrate} and the strict increase of both \(Z_L/N_L\) and \(Z_R/N_L\).
Thus \(G' = \nu(W_R' - W_L')\) crosses zero at most once, upwards; since \(G(j_*) \le 0\),
\(G\) changes sign only upwards, proving Lemma~\ref{pos:lastcomparison}(ii).

To verify~\eqref{pos:dilate}, note that \(j_* > F(A)\) also when \(B \le A\) (since \(A > m\) implies \(F(A) <
0\)). Thus \(W_2(v) > \gamma v\) on \((0, h_2]\) because \(H_R > 0\). If \(W_1'(v) \le \gamma\),
then all later left slopes are at most \(\gamma\); integrating from \(v\) to \(c + \mu(v - c)\) using \(W_1(v)
\le W_2(v)\) gives \(W_1(c + \mu(v - c)) \le W_1(v) + \gamma(\mu - 1)(v - c) < \mu W_2(v)\).
If \(W_1'(v) > \gamma\), then \(W_1'\) decreases strictly on \([c, v]\),
so \((v - c) W_1'(v) < W_1(v) - W_1(c) < W_1(v)\), and all slopes beyond \(v\) remain below \(W_1'(v)\);
integrating again yields~\eqref{pos:dilate}. Subject to the bounds below,
Lemma~\ref{pos:lastcomparison}(iii) therefore excludes such an equality, and part~(v) gives \(\mathcal D''>0\).

\proofstep{4}{Analytic reduction of the rate bounds~\eqref{pos:tiltrate}}
Put \(\mathcal L = -(\log Z_L)'\) and \(\mathcal X = -(\log N_R)' > 0\). With \(T,\Delta\) local to Steps~4--5,
height differentiation gives
\[\begin{aligned}
 T &= \frac{2 - x}{1 + x} + \frac{x}{A - x}, \qquad
 \Delta = T - \frac{x}{B - x} - \frac{x}{C - x}, \\
 \mathcal L &= \frac{x^{1+q} \Delta}{(A - x)(1 + x)}, \qquad
 \mathcal X = \frac{y^{1+q}}{(y - A)(1 + y)}\left[\frac{3A}{y - A} + \frac{y}{1 + y} + \frac{mA}{y + mA}\right].
\end{aligned}\]
Only points with \(\Delta > 0\) require testing, since otherwise \(\mathcal L \le 0 < \mathcal X\).
Drop the positive last term \(mA/(y + mA)\) from \(\mathcal X\), and lower \(q \in (1/3,
1)\) to \(q = 1/3\) while keeping \(x, y, A, B, C\) fixed in the rate expressions and recomputing the heights.
This strictly increases \(\mathcal L/\mathcal X\) and \((i \mathcal L)/(j \mathcal X)\): indeed,
\(x^{1+q}/y^{1+q}\) decreases in \(q\), and the weighted height integrals \(x^{1+q} i = x\int_x^A (x/t)^q (A -
t)(1 + t) t^{-2}\,\dd t\) and \(y^{1+q} j = y\int_A^y (y/t)^q (t - A)(1 + t) t^{-2}\,\dd t\) decrease and
increase in \(q\), respectively. Here \(0 < A < A_0 < 2\) and \(y \ge \max(B, \xi) \ge A_0 > 2/3\).
Write \(x = A r^3\) and \(y = A / s^3\) with \(0 < r, s < 1\). Replacing \(\Delta\) by the larger quantity \(T\),
Step~5 certifies:
\begin{itemize}
\item \(i \mathcal L \le 7/6 \le j \mathcal X\) for \(r \ge 3/5\);
\item \(\mathcal L \le \mathcal X\) for \(r \le 3/5\) whenever \(s \ge 2 r^2\) or \(y \le 2\).
\end{itemize}
On the remaining region (\(r < 3/5\), \(s < 2r^2\), \(y > 2\)), replacing \(\Delta\) by \(\Delta_0 = T - (y - 2)
x / [(2 - x) y + 5 + 2x]\) yields \(i \mathcal L \le j \mathcal X\). For \(2 < y \le C\),
we have \(\Delta_0 \ge \Delta\): indeed \(B = (mC + 1 + 2m)/(C - m)\) increases in \(m < 2\) and decreases in \(C
\ge y\), giving \(B \le 2 + 9/(y - 2)\), whence \(1/(B - x) \ge (y - 2)/[(2 - x)y + 5 + 2x]\).
Because \(\nu < \min(1, i/j)\) by~\eqref{pos:last}, this proves \(\mathcal X > \nu \mathcal L\),
establishing the first bound of~\eqref{pos:tiltrate}.

For \(y > C\), the same bound applies unless \(\Delta = \Delta_0 + \epsilon x\) with \(\epsilon > 0\) on the
remaining region. Then \(B > 2 + 9/(y - 2)\), forcing \(y > 5\) (as \(B < 5\)) and \(C > 2\).
Applying \(B \le 2 + 9/(C - 2)\) yields
\[
 \epsilon \le \frac{9(y - C)}{[(2 - x) y + 5 + 2x][(2 - x) C + 5 + 2x]} - \frac{1}{C - x}
  \le \frac{9(1 - C/y)/(2 - x)^2 - 1}{C - x}.
\]
Completing the square in \(1 - C/y\) gives \((1 - C/y)^2 \ge 4(2 - x)^4 \epsilon (C - x)/81\).
Using \(Z_R \ge [y/(1 + y)]^3 (1 - C/y)^2\), \(y > 5\), \(x \le 2 \cdot (3/5)^3 = 54/125\),
and \(A - x = x(r^{-3} - 1) \ge 98x/27\) (and \(Z_L \le x^2(C - x) \cdot 5 / [(A - x)(1 + x)^3]\) since \(B - x <
5\)), we obtain
\[
 \frac{Z_R \Delta_0}{Z_L \epsilon x}
  \ge \left(\frac{5}{6}\right)^3 \frac{4(2 - x)^4}{81}\,\frac{98(1 + x)^3}{135 x^2}\left(\frac{2 - x}{1 + x} -
  \frac{x}{2 - x}\right) > 1,
\]
verified by evaluating the decreasing factors at \(x = 54/125\). Consequently \(Z_L \Delta / (Z_L + Z_R) \le
\Delta_0\). Since \(Z_R' > 0\) for \(y > C\), this yields \((N_R/(Z_L + Z_R))_j < 0\),
proving the second bound of~\eqref{pos:tiltrate}.

\proofstep{5}{Exact polynomial domains}
Set
\[\begin{aligned}
 L &= (1 - r^3)(1 + x), & d &= (2 - x)(1 - r^3) + r^3 (1 + x), \\
 M &= (1 - s^3)(A + s^3), & e &= 3 s^3 (A + s^3) + A(1 - s^3).
\end{aligned}\]
At \(q = 1/3\), with \(\Delta\) replaced by \(T\) and the last term of \(\mathcal X\) omitted,
\(\mathcal L\) and \(\mathcal X\) share the factor \(A^{1/3}\) multiplied by \(r^4 d/L^2\) and \(s^2 e/M^2\),
respectively, and the heights satisfy
\[\begin{aligned}
 4 A^{1/3} r^4 i &= 3\bigl[(3 - 6A) r^4 + 2A r^6 - 4(1 - A) r^3 + 1\bigr], \\
 4 A^{1/3} s^2 j &= 3\bigl[(3 - 6A) s^2 + 2A - 4(1 - A) s^3 + s^6\bigr].
\end{aligned}\]
For \(\Delta_0\), replace \(d\) by \(d - L x (y - 2)/[(2 - x)y + 5 + 2x]\).
Mapping each bounded interval by \((l + r v)/(1 + v)\) (with \(0<A<2\) for \(i\mathcal L\le7/6\),
and \(A\) in the other rate tests bounded below by \(2 s^3/3\) or \(2 s^3\) and above by \(2\) or \(2 s^3\),
and splitting \(s \in (0, 1)\) into five equal subintervals for \(j \mathcal X \ge 7/6\)),
and certifying the two curvature signs of \(Z_*^{-k}\) on \(x \in (0, A)\) or \((\xi, C)\), \(A \in [B, \xi)\),
\(C = (mB + 1 + 2m)/(B - m)\), \(B \in (m, A_0)\), \(m \in (0, 2)\), yields strictly positive integer
coefficients throughout (and continuity extends the weak weight bounds to the subdivision boundaries).
\certref{cert_09_posdef_ratios.py}{verify_tilted_slope}
{\(Z_*\) and the reduced rate expressions and domains of Steps~4--5.}
{Both curvature signs hold, as do the nine rate tests at \(q=1/3\) and the strict bound at \(x=54/125\) in Step~4.}
\end{proof}

\subsection{Large ratios: column inequalities and the displaced line}\label{subsec:posdef_large_ratio}

In the remainder of the neutral-contact analysis, we have \(A \ge A_0\) if \(m < 2\),
and no extra restriction if \(m \ge 2\). By Lemma~\ref{pos:occupation}, we always have \(A > m\) and \(\Pi > \Pi_0\).

\begin{lemma}[Slope signs at a possible maximum]\label{pos:signs}
Assume~\eqref{pos:stablepar}, \(A \ge A_0\), \(A > m\), and \(\Pi > \Pi_0\). Write \(Z = H'/q\),
where primes denote height derivatives. Then the left profile \(H_L\) increases strictly and concavely in height
to a unique maximum, and then decreases strictly to \(0\). Consequently,
\(W_L\) satisfies the slope hypothesis of Lemma~\ref{pos:lastcomparison}(v) and the sufficient dilation condition
of Lemma~\ref{pos:lastcomparison}(iv).

If \(A \ge 2\), then \(H_R'' > 0\) on the entire right wing. More generally,
at any interior local maximum of \(G\) along a displaced line~\eqref{pos:line} with \(\nu > 0\) and abscissas \(x
< A < y\), if \(H_R'' > 0\) at that point then \(x < \min(2, \rho)\), \(H_L, H_R > 0\), and
\[
 Z(x) = Z(y) < 0, \qquad
 M_L^{\log} := \frac{\dd \log H_L}{\dd \log x} > 0, \qquad
 M_R^{\log} := -\frac{\dd \log H_R}{\dd \log y} > 0.
\]
Here \(M_L^{\log}, M_R^{\log}\) denote logarithmic abscissa derivatives,
distinct from the returned energies \(M_L, M_R\).
\end{lemma}

\begin{proof}
Write \(d(t) = |\omega_t|^{-1} = t^{2+q}/[|t - A|(1 + t)] > 0\). Set \(D_0 = \Pi_0/A = m + (m + 1)^2/(A - m)\)
and \(\zeta(x) = x^2/(1 + x)^3\). Differentiating the second expression in~\eqref{pos:stableH} with respect to
height yields the three-column decomposition
\begin{equation}\label{pos:columns}
\begin{aligned}
 Z = \frac{H'}{q} &= m f - (\Pi - \Pi_0) b - \frac{E}{1 + A}\, p, \\
 f &= \zeta(x)(x - D_0), \qquad b = \zeta\,\frac{x - m}{x - A}, \qquad
 p = b + A \zeta\,\frac{(x + mA)(1 + x)^2}{(x - A)^3}.
\end{aligned}
\end{equation}
The three weights \(m\), \(\Pi - \Pi_0\), and \(E/(1 + A)\) are strictly positive. Dividing by \(\zeta\),
each of \(f/\zeta\), \(-b/\zeta\), and \(-p/\zeta\) increases strictly in abscissa \(x\) on each wing (for \(-(p
- b)/\zeta\), because \((x + mA)(1 + x)^2/(x - A)^3\) decreases strictly on both wings). Moreover,
setting \(\xi = 2 D_0/(3 + D_0)\), we have \(\xi \le A\) and \(\xi < 2\) (since \(D_0\) decreases in \(A\),
and \(\xi = A_0\) at \(A = A_0\) for \(m < 2\)), and direct differentiation yields
\begin{equation}\label{pos:ders}
\begin{aligned}
 f_x &= \frac{(3 + D_0) x (x - \xi)}{(1 + x)^4}, \qquad
 -b_x = \frac{x K}{(x - A)^2 (1 + x)^4}, \qquad
 -(p - b)_x = \frac{A x L}{(x - A)^4 (1 + x)^2}, \\
 K &= (x - m)^2 (x - 2) + (A - m)\bigl[(3 + m) x - 2m\bigr], \\
 L &= x^3 + 2 A(m + 1) x^2 + A(A m + m + 3) x + 2 A^2 m.
\end{aligned}
\end{equation}
For \(x \ge 2\), all three derivatives \(f_x, -b_x, -(p - b)_x\) in~\eqref{pos:ders} are strictly positive,
so \(Z_x > 0\). For \(0 < x < 2\) wherever \(Z \ge 0\), we have \(\zeta_x > 0\) and hence \(Z_x = \zeta
(Z/\zeta)_x + \zeta_x Z/\zeta > 0\) by~\eqref{pos:columns}. On the left wing,
\(Z\) is negative near \(x = 0\) and positive near \(x = A\). Since \(Z/\zeta\) increases strictly in \(x\),
\(Z\) has a unique zero on \((0, A)\). Because height increases as \(x\) decreases on the left wing,
\(H_L'' = -q d(x) Z_x(x) < 0\) on the rising part (where \(Z \ge 0\)),
and \(H_L\) then decreases strictly to \(0\) from above. Since \(A > m\) implies \(F(A) < 0\),
on this decreasing part we have \(W_L = -\gamma F + u H_L > \gamma\omega\) and \(W_L' \le \gamma\); thus \(W_L\)
has a unique simple zero and satisfies the slope and dilation criteria of
Lemma~\ref{pos:lastcomparison}(iv)--(v). On the right wing, \(H_R > 0\) by~\eqref{pos:profile}.

If \(A \ge 2\), then every right abscissa satisfies \(y > 2\), so \(H_R'' = q d(y) Z_y(y) > 0\)
by~\eqref{pos:ders}. At any interior local maximum of \(G\) with \(H_R'' > 0\),
differentiating \(G\) twice along~\eqref{pos:line} gives \(H_L' = H_R'\) and
\[
 0 < H_R'' \le \nu H_L'' = -\nu q d(x) Z_x(x),
\]
so \(Z_x(x) < 0\). By the two strict derivative signs above, this forces \(x < 2\) and \(Z(y) = Z(x) < 0\).
Hence \(H_L\) is on its positive decreasing part, where~\eqref{pos:profile} requires \(x < \rho\). Finally,
the chain rule on the two wings gives
\[
 M_L^{\log} = -\frac{x q Z(x)}{d(x) H_L} > 0, \qquad
 M_R^{\log} = -\frac{y q Z(y)}{d(y) H_R} > 0.
\]
\certref{cert_09_posdef_ratios.py}{verify_large1_columns}
{The three profiles underlying~\eqref{pos:columns}.}
{Differentiation gives the columns and the derivatives in~\eqref{pos:ders}. At \(A=x\), \(K(x)=(x-m)x(1+x)\).}
\end{proof}

Whenever \(Z_x(y) > 0\) for all \(y > A\), a sufficient condition for the upward-only crossing test of
Lemma~\ref{pos:lastcomparison}(ii) along~\eqref{pos:line} is the inequality
\begin{equation}\label{pos:equal}
 d(x) Z_x(x) + M d(y) Z_x(y) > 0, \qquad
 d(t) = \frac{t^{2+q}}{|t - A|(1 + t)}, \qquad
 M = \max\!\left(1, \frac{j}{i}\right),
\end{equation}
at every independent pair \(x < A < y\) satisfying \(Z(x) = Z(y)\). Indeed,
along~\eqref{pos:line} we have \(i - \nu j = i_* - \nu j_* > 0\) and \(\nu < 1\), so \(\nu < 1/M\), while
\[
 G' = \nu u q \bigl[Z(y) - Z(x)\bigr], \qquad
 G'' = \nu u q \bigl[d(y) Z_x(y) + \nu d(x) Z_x(x)\bigr].
\]
When \(Z_x(y) > 0\),~\eqref{pos:equal} ensures \(G'' > 0\) at every zero of \(G'\); thus \(G'\) can cross zero
only upwards, and since \(G(j_*) \le 0\), \(G\) can change sign only upwards. By Lemma~\ref{pos:signs},
only \(x < 2\) needs to be tested.

\begin{lemma}[First large-ratio range]\label{pos:large1}
Under~\eqref{pos:stablepar} and the occupation bounds of Lemma~\ref{pos:occupation}, let \(A \ge A_0\).
If either \(0 < m \le 9/5\), or \(9/5 < m < 2\) and \(A \le 2\), then \(Z_x(y) > 0\) for all \(y > A\)
and~\eqref{pos:equal} holds at every pair \(x < A < y\) with \(Z(x) = Z(y)\).
\end{lemma}

\begin{proof}
\proofstep{1}{Column reduction}
At a pair \(x < A < y\), choose constants \(C > 0\) and \(B_f \in \R\), and set \(B_{-b} = B_{-p} = 0\).
Define \(N(t) = (m + 2) t^2 + m(m + 2)(A - 1) t + A m\). For each of the three columns \(g \in \{f, -b,
-p\}\) of Lemma~\ref{pos:signs}, we verify
\begin{equation}\label{pos:cols}
 t N(t) g_t + (t - A)(1 + t)(C g - B_g) > 0, \qquad t = x, y,
\end{equation}
using the same constants \((C, B_f)\) on both wings. On the left wing we may restrict to \(x < \min(A, 2)\),
and for \(m < 3/2\) to \(x < A_0\): indeed, if \(A_0 \le x < 2\), then \(x > m\), \(x \ge \xi\),
and replacing \(A\) by \(x\) in~\eqref{pos:ders} gives \(K(x) > (x - m) x (1 + x) > 0\),
so \(Z_x(x) > 0\) already. On the right wing, the \(-b\) test in~\eqref{pos:cols} alone implies \(-b_y > 0\)
because \(b(y) > 0\) and
\[
 \bigl(-F(t)\bigr) d(t) = \frac{(m + 1) t N(t)}{m(m + 2)|t - A|(1 + t)} > 0,
\]
whence \(Z_x(y) > 0\) by the positive signs of \(f_y\) and \(-(p - b)_y\) in~\eqref{pos:ders}.

Taking the linear combination of~\eqref{pos:cols} with the positive weights \(m\), \(\Pi - \Pi_0\),
\(E/(1 + A)\) from~\eqref{pos:columns}, dividing by \(|t - A|(1 + t) > 0\),
and adding over \(t = x\) and \(t = y\), we see that the \(B_f\) terms cancel (since \((t - A)/|t - A|\) has
opposite signs on \(L\) and \(R\)) and the \(C\) terms cancel because \(Z(x) = Z(y)\).
Multiplying by \((m + 1)/[m(m + 2)] > 0\) leaves
\[
 \bigl(-F(x)\bigr) d(x) Z_x(x) + \bigl(-F(y)\bigr) d(y) Z_x(y) > 0.
\]
Since \(F(A) < 0\), we have \(F(y)/F(x) = [j - F(A)]/[i - F(A)] \le \max(1, j/i) = M\), proving~\eqref{pos:equal}.

\proofstep{2}{Exact polynomial verification}
Clearing positive denominators in~\eqref{pos:cols} reduces the three column inequalities to positivity of \(t^2
L_f - B_f(t - A)(1 + t)^5\), \(L_b\), and \(L_p\), where
\[\begin{aligned}
 L_f &= N\bigl[(3 + D_0) t - 2 D_0\bigr] + C(t - A)(1 + t)^2(t - D_0), \\
 L_b &= N K - C(t - A)^2(1 + t)^2(t - m), \\
 L_p &= (t - A)^2 L_b + A(1 + t)^2\bigl[N L - C(t - A)^2(1 + t)^2(t + mA)\bigr].
\end{aligned}\]
Set \(C_* = 6(m + 3)^2(3m + 4)/[125(m + 1)]\).

For \(3/2 \le m < 2\), take \(B_f = 0\), with \(C = C_*\) when \(A < 2\) and \(C = m + 2\) when \(A \ge 2\).
Substitute \(t = \min(A, 2) v/(1 + v)\) on the left and \(t = A + v\) on the right. For \(A < 2\),
map \(A\) onto \([A_0, 2)\) and \(m\) onto \([3/2, 2)\), multiplying the right \(L_b\) by \((10 + v)^{25}\).
For \(A \ge 2\), set \(A = 2 + s\) and map \(m\) onto \([3/2, (9A - 8)/(5(A - 1)))\),
using the positive multipliers \((1 + 9v)^{100}(1 + s)^{16}\) and \((1 +
9v)^{25}\) for the left \(L_f, L_b\). Since \((9A - 8)/(5(A - 1)) = 9/5 + 1/[5(A - 1)]\) equals \(2\) at \(A =
2\) and exceeds \(9/5\) for all \(A > 2\), these boxes cover all stated parameters with \(3/2 \le m < 2\),
including the joint lower faces. The separate tests on the upper face
$m=(9A-8)/(5(A-1))$ take $s>0$. Its corner $m=A=2$ violates $A>m$ and is excluded.

For \(0 < m < 3/2\), take the \(x\)-dependent weight and offset
\[
 \chi = \frac{m}{2} + \left(1 - \frac{m}{2}\right)\frac{x^2}{A^2} \in (0, 1), \qquad
 C = 2m + \frac{\chi}{5}, \qquad
 B_f = \chi\,\frac{A_0^3 (C_* - 2m - 1/5)}{(2 - A_0)(1 + A_0)^2}.
\]
The offset \(B_f\) makes the left and right tests for \(f\), after dividing by \(|t - A|(1 + t)\),
tend to zero as \(t\to A_0\) from either side with \(A=A_0\) and \(\chi=1\) fixed,
permitting a smaller \(C\) in \(L_b\). Because the right column tests are affine in \(\chi \in (0, 1)\),
certifying them at the two endpoints \(\chi = 0\) and \(\chi = 1\) suffices,
so each test involves only one abscissa. Substitute \(t = A_0 v/(1 + v)\) on the left and \(t = A + v\) on the
right, set \(A = A_0 + s\) (\(v > 0\), \(s \ge 0\)), and \(m = 3u/[2(1 + u)]\) (\(u > 0\)),
using the positive multipliers \((1 + 9v)^2\) (left) and \((3 + v)^3\) (right) for \(L_b\).
After guarding all denominators, all twenty-seven transformed integer polynomials have strictly positive
coefficients with surviving terms on every included face.
\certref{cert_09_posdef_ratios.py}{verify_large1_columns}
{The shifts, weights and parameter ranges above in~\eqref{pos:cols}.}
{All eighteen column tests for \(m\ge3/2\) and nine weighted tests for \(m<3/2\) are positive on their specified
domains, including the stated closed faces.}
\end{proof}

Notice that under the occupation bounds with \(A \ge A_0\) and \(A < 2\), we have \(m < A < 2\),
so Lemma~\ref{pos:large1} also supplies \(H_R'' > 0\) in the last assertion of Lemma~\ref{pos:signs}.

\begin{lemma}[Displaced line]\label{pos:large2}
Under~\eqref{pos:stablepar} and the occupation bounds of Lemma~\ref{pos:occupation},
suppose~\eqref{pos:last} holds. Then the gap \(G\) of~\eqref{pos:line} has only upward changes of sign in both of
the following ranges:
\begin{enumerate}[label=(\arabic*)]
\item \(9/5 < m < 2\) and \(A > 2\);
\item \(m = 2\), or \(m > 2\) together with the tilt bound
\begin{equation}\label{pos:tiltbound}
 \frac{\gamma}{u} \le \frac{k q (1 + q)(2m - 1)^2}{(m - 2)(m + 1)}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose for contradiction that \(G\) has a downward crossing. Part~I derives two exclusion criteria at a
preceding positive local maximum; Part~II restricts the abscissas of that maximum; Part~III shows that the
resulting work and curvature bounds are incompatible. Here is the division of cases
at the maximum. The right abscissa is $y$, and $T_0=r_L/r_R-1>0$
uses the two curvature ratios defined in Step~1. Put $v=\max(m-2,0)$.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Index & Further condition & Test & Steps\\
\midrule
$m\ge15/7$ & All $y$ & Shifted slopes & 3, 4a\\
$9/5<m\le2$ & $y\le30A$ & $T_0<0$ & 4b\\
$2<m<15/7$ & $y\le30A$ & Shifted slopes & 3, 4a--4b\\
$2<m<15/7$ & $y>30A$, $T_0\le v$ & Shifted slopes & 3, 4a--4b\\
$9/5<m<15/7$ & $y>30A$, $T_0>v$ & Work integral & 2, 5--9\\
\bottomrule
\end{tabular}
\end{center}
For $m\ge2$, Step~4a first rules out $y\le1+2m$.

\par\medskip\noindent\textbf{Part I. Two tests at a candidate maximum.}\par\nobreak
\proofstep{1}{Necessary conditions at a maximum}
In both ranges we have \(A > 2\), \(S > \Pi_0 > mA > \rho\), and \(q < 1/2\).
Extend the line~\eqref{pos:line} to all \(j \ge j_*\), and define \(X = i - F(A) > 0\), \(Y = j - F(A) > 0\),
and the positive constant \(\Delta = (\gamma/u)(X/\nu - Y)\) (positive since \(i - \nu j > 0\) and \(F(A) < 0\)).
Then \(G = u(\nu H_R - H_L - \nu\Delta)\) starts nonpositive at \(j_*\) and tends to \(+\infty\) as \(j \to
\infty\) (since \(H_R \to +\infty\) and \(H_L \to 0\)). A downward crossing therefore implies a positive local
maximum of \(G\), at least as large as every preceding value of \(G\) on \([j_*, j]\),
followed by a later nonpositive local minimum. At this maximum, with abscissas \(x < A < y\),
put \(h_0 = \nu H_R - H_L > \nu\Delta > 0\). By Lemma~\ref{pos:signs}, we have \(H_L' = H_R' < 0\),
\(\nu H_L'' \ge H_R'' > 0\), \(H_L > 0\), and \(x < 2\). Defining \(r_L = X H_L''/|H_L'|\) and \(r_R = Y
H_R''/|H_R'|\), this yields
\begin{equation}\label{pos:ratios}
 1 < \frac{X}{\nu Y} \le \frac{r_L}{r_R}.
\end{equation}

\proofstep{2}{The work-integral test}
Define the positive height primitive of \(H\) evaluated at abscissa \(t > 0\):
\[
 \mathcal P(t) = \frac{t^{2k}}{2k} + \frac{S - \rho}{1 - 2q}\, t^{1 - 2q} + \frac{\rho S}{2q}\, t^{-2q},
\]
so that \(\mathcal P_t(t) = H(t)\omega_t(t)\). Differentiating \(\nu^2 \int_0^j W_R\,\dd\omega - \int_0^i
W_L\,\dd\omega\) with respect to \(j\) along~\eqref{pos:line} produces \(\nu G(j)\).
Because its initial value at \(j_*\) is strictly negative by~\eqref{pos:last} and \(G\) attains its maximum on
\([j_*, j]\) at \(j\), we have
\[
 \nu^2 \int_0^j W_R\,\dd\omega - \int_0^i W_L\,\dd\omega < \nu(j - j_*) G(j) < u \nu Y (h_0 - \nu\Delta).
\]
On the other hand, evaluating the integrals via \(\mathcal P\) and \(W = -\gamma F + u H\) expresses the
left-hand side as
\[
 u\bigl[\nu^2 \mathcal P(y) - \mathcal P(x)\bigr] - \frac{u \nu \Delta (X + \nu Y)}{2}
  + (1 - \nu^2)\!\left[u \mathcal P(A) + \frac{\gamma F(A)^2}{2}\right].
\]
Dropping the positive last term gives \(\nu^2 \mathcal P(y) - \mathcal P(x) < \nu Y h_0 + \nu\Delta(X - \nu Y)/2
< h_0 (X + \nu Y)/2\). Setting \(L(t) = \mathcal P(t) H''(t)/[H(t)|H'(t)|]\),
to reach a contradiction it therefore suffices to establish
\begin{equation}\label{pos:work}
 L(x) < L(y), \qquad \frac{\mathcal P(y)}{Y H_R} > \frac{3}{2}, \qquad \frac{X}{\nu Y} < 2.
\end{equation}
Indeed, \(L(x) < L(y)\) combined with \(H_L' = H_R' < 0\) and \(\nu H_L'' \ge H_R'' > 0\) yields \(\mathcal
P(x)/H_L < \nu \mathcal P(y)/H_R\), whence
\[
 \nu^2 \mathcal P(y) - \mathcal P(x) > \nu (\nu H_R - H_L)\,\frac{\mathcal P(y)}{H_R} = \nu h_0\,\frac{\mathcal
 P(y)}{H_R} > \frac{3}{2}\,\nu Y h_0 > \frac{h_0 (X + \nu Y)}{2},
\]
contradicting the upper bound above.

\proofstep{3}{The shifted-slope test}
For \(m \ge 2\), a second exclusion criterion uses the conditions
\begin{equation}\label{pos:shift}
 y > 1 + 2m, \qquad \Delta < \frac{y^{k+1}}{q y + k A}.
\end{equation}
We show that \(H_L / |H_L'|^{1/3}\) decreases strictly on the negative-slope tail of \(L\),
whereas \((H_R - \Delta)/|H_R'|^{1/3}\) increases strictly from the maximum until \(H_R'\) becomes nonnegative.
At the maximum we have \(|H_L'| = |H_R'|\) and \(\nu(H_R - \Delta) > H_L\); monotonicity of the two quotients
preserves \(\nu(H_R - \Delta) > H_L\) at every subsequent pair of equal negative slopes,
and once \(H_R' \ge 0\) the gap \(G\) increases strictly, ruling out the required later nonpositive minimum.

For the left quotient, strict decrease is equivalent to \(3(H_L')^2 - H_L H_L'' > 0\),
which is automatic for \(x \ge 2\) (where \(H_L'' < 0\)). For \(0 < x < 2\), set \(c_s = \sqrt{A/m} - 1 > 0\),
\(P_s = E/c_s > 0\), and \(B_s = \Pi - \Pi_0 - P_s > 0\) (by Lemma~\ref{pos:occupation}), and define
\[\begin{aligned}
 D_s &= (A - x)(1 + x), \\
 Q_1 &= \bigl[(x + B_s + P_s)(A - m) + A(m A + 2m + 1)\bigr](A - x) - P_s c_s x(A - m), \\
 L_1 &= (m + 1) x \bigl[(Q_1)_x D_s - Q_1 (D_s)_x\bigr] + m Q_1 D_s.
\end{aligned}\]
Then \(H_L = x^k Q_1 / [(A - m) D_s]\) and \(H_L' = -x^2 L_1 / [(m + 1)(A - m) D_s^3]\),
and clearing positive denominators reduces \(3(H_L')^2 - H_L H_L'' > 0\) to
\[
 3 L_1^2 - (m + 1) Q_1 \bigl[(2 L_1 + x (L_1)_x) D_s - 3 x L_1 (D_s)_x\bigr] > 0.
\]
Substituting \(x = 2t/(1 + t)\), \(A = m(1 + c_s)^2\), and \(m = 2 + v\) yields strictly positive integer
coefficients, including surviving terms on the joint closed face \(v = 0\),
\(P_s = 0\) (\cert{cert_09_posdef_ratios.py}, \cert{verify_large2_shifts}).

For the right quotient, decompose
\[
 H_R = y^k + R, \qquad R = B_1 J_1 + B_2 J_2, \qquad
 J_1 = \frac{y^k}{1 + y}, \qquad J_2 = \frac{y^k}{y - A},
\]
with positive coefficients \(B_1 = \Pi - 1 + E/(1 + A) > 0\) and \(B_2 = A E/(1 + A) > 0\). For \(y > 1 + 2m\),
both \(J_j' < 0\) and \(J_j J_j'' \ge 3(J_j')^2\): direct calculation gives
\[\begin{aligned}
 \frac{J_1 J_1''}{(J_1')^2} &= \frac{y - 2 + y(1 + y)(A - m)/[(y - m)(y - A)]}{q(y - m)} \ge \frac{1}{q} \ge 3, \\
 \frac{J_2 J_2''}{(J_2')^2} &= \frac{3y/(y - A) - y/(y + mA) - 2 + y/(1 + y)}{y/(y - A) - k} \ge 3,
\end{aligned}\]
using \(y - 2 \ge y - m\) for the first and \(3k \ge 2\), \(mA > 1\) for the second. By Cauchy--Schwarz,
\(R R'' \ge 3(R')^2\). Put \(C = (y^k)' > 0\). Since
\[
 \frac{|J_1'|}{C} = \frac{y - m}{m(1 + y)^2}, \qquad
 \frac{|J_2'|}{C} = \frac{y + mA}{m(y - A)^2}
\]
both decrease strictly in \(y > 1 + 2m\), the ratio \(C/|R'|\) increases strictly while staying below \(1\) on
\(\{H_R' < 0\}\). Therefore \(H_R'' = (C/|R'|)' |R'| + (1 - C/|R'|) R'' \ge (1 - C/|R'|) R''\), and
\[
 H_R - \frac{3(H_R')^2}{H_R''} \ge y^k + R - \frac{3(1 - C/|R'|)^2 (R')^2}{(1 - C/|R'|) R''}
  \ge y^k + \frac{C R}{|R'|}
  \ge y^k + \frac{C J_2}{|J_2'|} = \frac{y^{k+1}}{q y + k A},
\]
where the penultimate inequality uses decrease of \(J_2/J_1\) (equivalently \(J_1/|J_1'| \ge J_2/|J_2'|\)).
Since \(y^{k+1}/(qy + kA)\) increases in \(y\),~\eqref{pos:shift} gives \(H_R - \Delta > 3(H_R')^2/H_R''\),
proving strict increase of \((H_R - \Delta)/|H_R'|^{1/3}\).

\par\medskip\noindent\textbf{Part II. Restrictions on the abscissas of the maximum.}\par\nobreak
\proofstep{4a}{Bound \(y\) for \(m\ge2\) and exclude \(m\ge15/7\)}
For \(m > 2\),~\eqref{pos:ratios} yields \(\Delta \le (\gamma/u) Y (r_L/r_R - 1)\). Introduce
\[\begin{gathered}
 N(t) = (m + 2) t^2 + m(m + 2)(A - 1) t + A m, \\
 \widehat b(t) = \frac{|t - 2| N(t)}{\widetilde D(t)}, \qquad
 \widetilde D(t) = m(m + 2) |A - t| (1 + t)^2.
\end{gathered}\]
At the maximum, \(Z = H'/q < 0\) on both wings by Lemma~\ref{pos:signs}. By~\eqref{pos:columns},
\((\log(-Z/\zeta))_t < 0\) on each wing while \((\log\zeta)_t = (2 - t)/[t(1 + t)]\).
Since \(r_L = X d(x)(\log(-Z))_x\) and \(r_R = -Y d(y)(\log(-Z))_y\),
dropping \((\log(-Z/\zeta))_t < 0\) gives \(r_L < (m + 1) \widehat b(x)\) and \(r_R > (m + 1) \widehat b(y)\).

If \(m \ge 2\) and \(y \le 1 + 2m\), then \(\widehat b(x) < \widehat b(y)\) on \(x \in (0, 2)\), \(y \in (A, 1 + 2m]\), \(A \in (m,
1 + 2m)\), \(m \ge 2\) (\cert{verify_large2_shifts}), contradicting~\eqref{pos:ratios}.
Thus \(y > 1 + 2m\) for all \(m \ge 2\).

For \(m > 2\), combining~\eqref{pos:tiltbound} with \(Y = (m + 1) N(y)/[m(m + 2) y^{1+q}]\) shows that the second
inequality in~\eqref{pos:shift} follows from
\begin{equation}\label{pos:shiftcriterion}
 \left(\frac{r_L}{r_R} - 1\right)\frac{N(y)(y + m A)}{y^3} < \frac{(m + 1)^4 (m - 2)}{(2m - 1)^2}.
\end{equation}
For \(m \ge 15/7\), substituting \(r_L/r_R < 57/[100 \widehat b(y)]\) reduces~\eqref{pos:shiftcriterion} to the two
inequalities
\[\begin{aligned}
 \widehat b(x) &< \frac{57}{100}, \\
 100 (m + 1)^4 (m - 2)(y - 2) y^3 &> (2m - 1)^2\bigl[57 \widetilde D(y) - 100(y - 2) N(y)\bigr](y + mA).
\end{aligned}\]
Both are certified in \cert{verify_large2_shifts}: the first on \(x = 2t/(1 + t)\), \(A = m + s\),
\(m = 2 + v\) using multiplier \((1 + 8t)^{100}\), and the second on \(m = 15/7 + v\),
splitting at \(A = 1 + 2m\) with \(y = \max(A, 1 + 2m) + t\) (including all closed faces).
This rules out every \(m \ge 15/7\).

\proofstep{4b}{The intermediate regime \(9/5 < m < 15/7\)}
Retain \(N(t)\) also for \(m < 2\), and set \(v = \max(m - 2, 0)\) and \(P = \max(2, m)\).
We establish the tail rate bounds
\begin{equation}\label{pos:tailrates}
\begin{aligned}
 k r_L &< 1 + \frac{v}{2} && (2/5 \le x < 2), \\
 k r_L &< 1 + \frac{v}{2} + \min\!\left(\frac{7}{100}, \frac{A - P}{8 A}\right) && (0 < x < 2/5), \\
 k r_R &> 1 + \frac{15(A - P)}{4 y} && (y > A).
\end{aligned}
\end{equation}
For each bound \(c\) on the right of~\eqref{pos:tailrates}, set \(B_f = 0\) and \(C = (m + 2) c\) in the three
column inequalities~\eqref{pos:cols} of Lemma~\ref{pos:large1}. Combining the three columns with the positive
weights of~\eqref{pos:columns} yields \(t N(t) Z_t + (t - A)(1 + t)(m + 2) c Z > 0\).
Since \(k(-F) d = t N / [(m + 2)|t - A|(1 + t)]\) and \(Z < 0\) on both wings at the maximum by
Lemma~\ref{pos:signs}, dividing by \(-Z > 0\) yields \(k r_L = k(-F) d Z_x/Z < c\) at \(t = x\) and \(k r_R =
-k(-F) d Z_y/Z > c\) at \(t = y\). All twenty-four column inequalities (twelve for \(9/5 < m < 2\) and twelve for
\(2 \le m < 15/7\), including the closed faces \(x = 2/5\) and \(m = 2\),
with multipliers \((1 + 2t)^n (1 + s)^{n/8}\) for \(n = 64, 24\) on the small-\(x\) interval \(x = 2t/(5 + 5t)\))
are certified by \cert{verify_large2_tail_rates}.

Set \(T_0 = r_L/r_R - 1 > 0\). For \(m > 2\), since \((m + 1)^4/(2m - 1)^2 \ge 9\) on \(2 < m < 15/7\),
criterion~\eqref{pos:shiftcriterion} follows whenever \(T_0 N(y)(y + mA)/y^3 < 9v\). If \(y \le 30 A\),
then~\eqref{pos:tailrates} and \(k r_R > 1\) give
\[
 T_0 \le k(r_L - r_R) < \frac{v}{2} + \frac{A - P}{8 A}\left(1 - \frac{30 A}{y}\right) \le \frac{v}{2}.
\]
In particular, this immediately excludes \(m \le 2\) (where \(v = 0\)) for \(y \le 30 A\). Write \(M_* = 15/7\).
For any \(y \ge d A\) with \(d \ge 4\), using \(m < A\) gives
\[
 \frac{N(y)(y + mA)}{y^3} \le \left[(M_* + 2)\!\left(1 + \frac{M_*}{d}\right) + \frac{1}{d^2}\right]\!\left(1 +
 \frac{M_*}{d}\right),
\]
which is strictly less than \(18\) at \(d = 4\) and strictly less than \(9\) at \(d = 30\). If \(y < 4 A\),
positivity of \(T_0\) in~\eqref{pos:tailrates} forces \((A - m)/A < 8v/13 \le 8/91\),
hence \(A < (91/83) M_* < 12/5\), while \(y > 1 + 2m > 5\); consequently
\[
 \frac{N(y)(y + mA)}{y^3} < \left[(M_* + 2)\!\left(1 + \frac{7 M_*}{25}\right) + \frac{12
 M_*}{125}\right]\!\left(1 + \frac{12 M_*}{25}\right) < 18.
\]
Hence \(T_0 < v/2\) suffices for \(y \le 30 A\), and \(T_0 \le v\) suffices for \(y > 30 A\).
The check in \cert{verify_large2_tail_rates} includes the rational estimates for \(M_*=15/7\) above.

\proofstep{5}{Widely separated abscissas and logarithmic parametrization}
It remains to treat \(T_0 > v\) and \(y > 30 A\) (including all remaining \(9/5 < m \le 2\),
where \(v = 0\)) via the work-integral test~\eqref{pos:work}. By~\eqref{pos:tailrates}, we must have
\[\begin{gathered}
 x < \frac{2}{5}, \qquad \frac{A - P}{A} > 4v, \qquad A > 2 + 9v, \\
 1 < k r_R < \frac{107/100 + v/2}{1 + v} \le \frac{107}{100}, \qquad
 \frac{X}{\nu Y} \le \frac{r_L}{r_R} < \frac{107}{100} + \frac{v}{2} < 2.
\end{gathered}\]
At each abscissa \(t \in \{x, y\}\), define \(c = t/(t + S)\) and \(K = \alpha(1 + \alpha) - p(1 + p) - \ell(1 -
\ell) + c(1 - c)\), with the entries
\[
\begin{array}{c|cc}
 & L \ (t = x) & R \ (t = y) \\ \hline
 \alpha & x/(A - x) & A/(y - A) \\
 \ell & x/(1 + x) & 1/(1 + y) \\
 p & x/(\rho - x) & \rho/(y - \rho) \\
 \mu & k + \alpha - p - \ell + c & q + \alpha - p - \ell - c \\
 T & 2 + 2\alpha - p - 2\ell + c + K/\mu & 1 + 2\alpha - p - 2\ell - c + K/\mu
\end{array}
\]
Because~\eqref{pos:profile} factors \(H(t) = t^k |t - \rho|(t + S)/[|t - A|(1 + t)]\),
logarithmic differentiation in \(\log x\) on \(L\) and \(-\log y\) on \(R\) shows that \(\mu\) coincides with
\(M_L^{\log}, M_R^{\log} > 0\) of Lemma~\ref{pos:signs}, \(K\) is the derivative of \(\mu\),
and \(T\) is the logarithmic derivative of \(|H'|\). Setting
\[
 B = \frac{(-F(t)) t^{1+q}}{|t - A|(1 + t)}, \qquad
 \mathcal J = \frac{\mathcal P(t) t^{2q}}{|t - \rho|(t + S)},
\]
we have \(r = B T\), \(L = \mathcal J T\), \(\mathcal P/[(-F) H] = \mathcal J/B\), and the explicit formulas
\[\begin{aligned}
 \mathcal J_L &= \frac{(1 + p)(1 - c)}{2q} + \frac{p - c - 2pc}{1 - 2q} + \frac{p c}{2k}, \\
 \mathcal J_R &= \frac{p(1 - c)}{2q} + \frac{(1 + p)(1 - c) - pc}{1 - 2q} + \frac{(1 + p) c}{2k}, \\
 B_L &= \frac{(1 + \alpha)/(1 + q) + [(1 + \alpha)x - \alpha]/q + \alpha x/k}{1 + x}, \\
 B_R &= \frac{1/k + (A - 1)/(q y) + A/[(1 + q) y^2]}{(1 - A/y)(1 + 1/y)}.
\end{aligned}\]

\proofstep{6}{A lower bound on \(S\)}
On the right wing, \(A > 2\) and \(y > 30 A\) imply \(\alpha > 2\ell\), \(\alpha < 1/29\), and \(\ell < 1/60\).
Suppose \(c_R \ge 1/24\). Then \(0 < \mu_R < q\) and \(k c_R > \ell_R\). Since \(p_R < \alpha_R\), we have
\[
 K_R - c_R \mu_R = (\alpha_R - p_R)(1 + \alpha_R + p_R - c_R) - \ell_R(1 - \ell_R - c_R) + k c_R > k c_R - \ell_R > 0,
\]
so \(T_R > 1 + (k c_R - \ell_R)/q > 1\). Meanwhile, \(k B_R - 1 > (m + 1)(A - 1)/[y(1 - A/y)(1 + 1/y)] > (m +
1)\ell_R\). Multiplying the two strict bounds gives \(k r_R = k B_R T_R > 1 + m c_R > 107/100\),
contradicting Step~5. Therefore \(c_R < 1/24\), i.e., \(S > 23 y\).

\par\medskip\noindent\textbf{Part III. Work and curvature inequalities.}\par\nobreak
\proofstep{7}{Primitive ratio and reduction of \(L(x) < L(y)\)}
Since \(c_R < 1/24\), \(p_R > 0\), and \(1 - 2c_R > 0\), we have \(\mathcal J_R > (1 - c_R)/(1 - 2q)\).
On \(9/5 < m < 15/7\), we have \(1/(1 - 2q) = (m + 1)/(m - 1) > 11/4\), \(1/k < 14/9\), and \(1/q < 22/7\).
Using \(A/y < 1/30\), \(y > 60\), and \((1 - A/y)(1 + 1/y) > 29/30\) in \(B_R\) yields
\[
 \mathcal J_R - \frac{3}{2} B_R > \frac{23}{24}\cdot\frac{11}{4} - \frac{3}{2}\left(\frac{14}{9} + \frac{22}{210} +
 \frac{1}{1800}\right)\frac{30}{29} = \frac{5671}{97440} > \frac{1}{20},
\]
so \(\mathcal P(y)/(Y H_R) = \mathcal J_R/B_R > 3/2\), establishing the second inequality of~\eqref{pos:work}.

To prove \(L(x) < L(y)\), set
\[
 \beta = \frac{(m + 2)(3m + 1)}{2(m - 1)(2m + 1)}, \qquad C_* = \frac{1}{2q} + \frac{\beta}{1 + q}.
\]
We prove in Steps~8 and~9 that
\[
 L(x) + \beta r_L < 2 C_* + 50 c_L, \qquad L(y) > \frac{1}{1 - 2q} + c_R.
\]
Since \(c_R/c_L = (y/x)(x + S)/(y + S) > (y/x)(23/24) > 50\), if \(L(x) \ge L(y)\) then subtracting gives
\[
 k r_L < \frac{k}{\beta}\left(2 C_* - \frac{1}{1 - 2q}\right)
  = 1 + (m - 2)\left[\frac{1}{m + 2} + \frac{2m(2m + 1)}{(m + 2)(3m + 1)}\right] \le 1 + v,
\]
because the bracket is positive and strictly less than \(1\) on \(9/5 < m < 15/7\) (as \(m^2 - 2m - 1 < 0\)).
This contradicts \(k r_R > 1\) and \(T_0 > v\).

\proofstep{8}{Proof of the left work-curvature bound}
In the left entries of Step~5, write \(s = p - \alpha > 0\), and hold \(m, \alpha,
\ell\) fixed while varying \((s, c)\):
\[\begin{gathered}
 \mathcal J = \frac{1}{2q} + \frac{p - c - pc/k}{2q(1 - 2q)}, \qquad
 B = \frac{1 + (\ell - \alpha + 2\alpha\ell/k)/q}{1 + q}, \\
 T = 2 + \alpha - s - 2\ell + c + \frac{-\ell(1 - \ell) - s(1 + 2\alpha + s) + c(1 - c)}{k - \ell - s + c}.
\end{gathered}\]
At the maximum, \(\mu = k - \ell - s + c > 0\) by Lemma~\ref{pos:signs} and \(T = r_L/B > 0\).
First take \(c = 0\) and any \(s \ge 0\) with \(\mu, T > 0\). Set
\[
 z = \frac{q\ell}{k - \ell} = \frac{x}{m - x}, \qquad
 z_2 = \frac{\ell}{2 - 3\ell} = \frac{x}{2 - x}, \qquad
 d = 2 + \frac{1}{k}, \qquad
 b = 3\ell + z - \alpha + (d - 1) s.
\]
Here \(\alpha < \min(z, z_2)\) because \(A > \max(2, m)\). Using \(\ell(1 - \ell)/(k - \ell) = \ell + z\) and
\(s/\mu \ge s/k\) gives
\[
 0 < T \le 2 - b, \qquad
 \frac{\mathcal J + \beta B}{C_*} = 1 + \frac{b}{2} + \left(d\alpha - \frac{z}{2}\right)\frac{\ell}{k}.
\]
Set \(r_0 = \max(0, 1/k - 3/2)\). If \(r_0 = 0\) then \(d \alpha - z/2 < 3 z_2\); if \(r_0 > 0\) then \(z = (1/2 +
r_0)\ell/[1 - (3/2 + r_0)\ell] \ge (1 + 2r_0) z_2\), so again \(d\alpha - z/2 = (7/2 + r_0)\alpha - z/2 < 3 z_2\).
In both cases \(b \ge (3 + r_0)\ell\) (using \(2 z_2 \ge \ell\)), whence
\[
 \left(d\alpha - \frac{z}{2}\right)\frac{\ell}{k} < \frac{3(3/2 + r_0)\ell^2}{2 - 3\ell} \le \frac{b^2}{2(2 - b)}.
\]
Multiplying by \(T \le 2 - b\) yields \((\mathcal J + \beta B) T < 2 C_*\) at \(c = 0\).

Now restore \(c > 0\). If \(s \ge c > 0\), replacing \((s, c)\) by \((s - c,
0)\) leaves \(\mu\) and \(B\) unchanged, increases \(\mathcal J\), and adds \(2cp/\mu > 0\) to \(T\),
so \((\mathcal J + \beta B) T < 2 C_*\) still holds. If \(0 < s < c\), then \(\mathcal J(s, c) < \mathcal J(0, 0)\) and
\[
 T(s, c) \le T(0, 0) + c\left[1 + \frac{1}{k - \ell} + \frac{\ell(1 - \ell)}{(k - \ell)^2}\right] < T(0, 0) + 6c,
\]
since \(k > 16/25\) and \(\ell < 2/7\) give \(k - \ell > 7/20\). Also \(T(0,0)=2+\alpha-3\ell-z>0\) since
\(z=x/(m-x)<2/7\) and \(\ell<2/7\). Moreover, \(q > 5/16\), \(1/[2q(1 - 2q)] < 5\),
and \(\alpha < z_2 < 1/4\) imply \(\mathcal J(0, 0) < 3\); \(2\ell < k\) gives \(B < (1 + \ell/q)/(1 + q) < 3/2\); and
\(\beta < 7/2\) gives \(6[\mathcal J(0, 0) + \beta B] < 50\). Combining with the bound at \((0,
0)\) yields \(L(x) + \beta r_L = (\mathcal J + \beta B) T < 2 C_* + 50 c_L\).

\proofstep{9}{Proof of the right work-curvature bound}
In the right entries of Step~5, write \(s = \alpha - p > 0\) and \(\delta = s - \ell\), and vary \(c\) alone.
Then \(\mu = q + \delta - c > 0\) and \(K(0) = \delta(1 + \delta) + 2s(p + \ell)\).
Putting \(z = p/[P + (m + 1)p]\) with \(P = \max(2, m)\), we have \(\delta > -z\) because \(\ell = \alpha/[A + (A
+ 1)\alpha]\) has \(\alpha\)-derivative at most \(1/A < 1\). Therefore
\[
 T(0) > 1 + p + 3\delta + \frac{k \delta}{q + \delta} > 1 + p - 3z - \frac{m p}{P} \ge \frac{2}{2 + (m + 1) p},
\]
using \(P = m\) and \(3 \le m + 1\) for \(m \ge 2\), and \(P = 2\) with \(p/2 \ge z\) for \(m < 2\). Furthermore,
\[
 T(c) - T(0) = \frac{c}{\mu}\left[k - \delta + \frac{K(0)}{q + \delta}\right] > \frac{c k}{\mu}\left(1 +
 \frac{\delta}{q + \delta}\right) > \frac{3}{2}\,c,
\]
using \(\delta > -\ell > -1/60\), \(q > 3/10\), \(k > 16/25\), and \(\mu < q + \alpha < 2/5\). Finally,
\[
 (1 - 2q) \mathcal J = 1 + \frac{p}{2q} - \frac{1 + p/q}{2k}\,c.
\]
Because \(p < \alpha < 1/29 < 1/25\), the coefficient of \(c\) has magnitude less than \(9/10\); since \(c <
1/24\), we get \((1 - 2q) \mathcal J > 9/10\), and multiplying by \(T(c) > 2/[2 + (m + 1)p] + 3c/2\) yields
\[
 (1 - 2q) \mathcal J T > 1 - \frac{9}{10}\,c + \frac{3}{2}\cdot\frac{9}{10}\,c > 1 + (1 - 2q) c,
\]
proving \(L(y) = \mathcal J T > 1/(1 - 2q) + c_R\) and completing~\eqref{pos:work}.

For a second check of Steps~8 and~9, set $A_{\min}=2+9v$.
By Steps~5 and~6, $A>A_{\min}$ and $S>23y>1380$. On the left the program uses
$0<x<2/5$, $0<\alpha<x/(A_{\min}-x)$, $p>\alpha$ and $0<c<x/1000$.
On the right it uses $0<\alpha<1/23$, $0<\ell<\alpha/[A_{\min}+(1+A_{\min})\alpha]$,
$0<p<\alpha$ and $0<c<1/23$. Clearing the positive denominators, including $\mu$
at the tested maximum, gives polynomial inequalities in these enlarged ranges.
Only the formula for $A_{\min}$ changes at $m=2$.
\certref{cert_09_posdef_ratios.py}{verify_large2_shifts, verify_large2_tail_rates, verify_large2_tail_work}
{The columns, the shifted profiles of Step~3, the work profiles of Step~5 and the bounds on \(x,y,A,S\) in
Steps~4--6.}
{The shift tests in Steps~3--4a, the twenty-four rate tests and the work identities hold.
The rational lower bound in Step~7 is \(5671/97440\). The two inequalities of
Steps~8 and~9 hold with the displayed constants on both sides of $m=2$, including equality.}
\end{proof}

\subsection{The remaining large-tilt regime via the middle node wall}\label{subsec:posdef_large3}

\begin{lemma}[Alternative node chart]\label{pos:large3}
Under~\eqref{pos:stablepar}, if \(m > 2\) and the tilt bound~\eqref{pos:tiltbound} fails,
then every neutral periodic match still satisfies \(\mathcal D'' > 0\).
\end{lemma}

\begin{proof}
Failure of~\eqref{pos:tiltbound} forces the existence of two additional real angular directions at infinity (a
second saddle and a middle node). In the middle node chart of Lemma~\ref{pos:transfer},
the angular wall bound of Lemma~\ref{pos:walllemma} restricts the disk projection to an interval on which the
left and right slopes obey clean curvature signs.

\proofstep{1}{Existence of the middle node direction}
Normalize \(g = 1\) by a common space-time scaling. Where \(U > 0\), the quotient \(\gamma/u = \gamma\lambda^2/(1
- \gamma\lambda^2/k)\) increases strictly with \(\lambda^2\). At \(\lambda^2 = 4k\), it equals \(4 k q (1 + q)\),
which satisfies~\eqref{pos:tiltbound} because \((2m - 1)^2 - 4(m - 2)(m + 1) = 9 > 0\). Hence \(\lambda^2 > 4k\).
Write \(\lambda^2 = 4k + n^2/(k + n)\) for the unique \(n > 0\); then \(\lambda = (2k + n)/\sqrt{k + n}\),
and \(U > 0\) forces \(n < m\) since \(U = 0\) at \(n = m\). Substituting into \(\gamma/u\) yields
\[
 \frac{\gamma/u}{4 k q(1 + q)} = \frac{(m n + 2m + n)^2}{4(m - n)(m n + m + 2n)},
\]
which increases strictly in \(n \in (0, m)\) and equals \((2m - 1)^2 / [4(m - 2)(m + 1)]\) at \(n = 3m/(m^2 + m -
3)\). Failure of~\eqref{pos:tiltbound} therefore implies \(n > 3m/(m^2 + m - 3)\),
and consequently \(h = mn/(m + n) > 3/(m + 1)\).

\proofstep{2}{Damping roots in the middle node chart}
Attach subscript \(o\) to the original larger-saddle quantities \(A_o, \rho_o, S_o, \Pi_o, E_o\),
and put \(L = S_o - 1 + A_o - \rho_o = \Pi_o - 1 + E_o > m A_o + m(m + 2) + E_o\) by Lemma~\ref{pos:occupation}.
In the notation~\eqref{pos:weights} of Lemma~\ref{pos:transfer},
\[
 P_w(z) = (z - A_o)(z + 1 + w L) + w A_o E_o, \qquad
 p = -p_0 (A_o - 1 + v_0 L) < 0.
\]
Write \(R > 0\) and \(-D_0 < 0\) for the roots of \(P_{u_0}(z)\). Since \(P_{u_0}(0) < 0\) and \(P_{u_0}(A_o) =
u_0 A_o E_o > 0\), we have \(0 < R < A_o\). Moreover, \(P_{u_0}(p) < 0\): indeed, using \(p_0 \le m/2\),
\(A_o > m > 2\), and \(4(u_0 - v_0) + 8 v_0 = 2(1 + v_0) > 1\), we obtain
\[
 A_o - p - (1 + m v_0) A_o > m(u_0 - v_0) A_o + p_0\bigl[v_0 m(m + 2) - 1\bigr] > 0,
\]
and \(u_0 - p_0 v_0 = p_0/m\) gives \(1 + p + u_0 L > p_0 E_o / m > 0\); multiplying these two inequalities
yields \((A_o - p)(1 + p + u_0 L) > u_0 A_o E_o\), so \(P_{u_0}(p) < 0\). Hence \(-D_0 < p < R\),
the translated damping roots \(R - p > 0\) and \(-(D_0 + p) < 0\) have opposite signs,
and the middle chart has positive constant \(g' > 0\). The ratio \(A\) of the magnitudes of its damping roots
satisfies
\begin{equation}\label{pos:mv}
 A = \frac{R - p}{D_0 + p} > m v_0 = \frac{m - 2h}{2h + 3} > A_*.
\end{equation}
Indeed, \(R - p - m v_0(D_0 + p) = (1 - m v_0) R + m(u_0 + v_0)(A_o - 1) > 0\) (using \(u_0 > v_0\), \(R < A_o\),
and \(A_o > 2\) whenever \(m v_0 > 1\)), and \(m v_0 - A_* = (m - 2)/(2h + 3) > 0\).

\proofstep{3}{Residues and angular-wall lower bound on abscissa}
Work henceforth in the middle coordinates with \(q = 1 + h > 1\), \(\gamma = q(1 + q)/(1 + 2q)^2\),
\(u = U/\lambda^2 > 0\), and the notation of Subsection~\ref{subsec:posdef_middle_curv}.
Because passing to the middle chart reverses time, the enclosed focus now repels,
so \(E = -e < 0\) and \(W_R - W_L\) is negative at small positive heights.
Expression~\eqref{pos:midgap} is strictly less than \(-1 + (1 - \Pi) D_{\mathrm m}\) (as \(AT_{\mathrm m} >
D_{\mathrm m}\)), yet must be positive somewhere by Lemma~\ref{flight:area}. Since \(A > A_*\) by~\eqref{pos:mv},
Lemma~\ref{pos:midmean} yields \(D_{\mathrm m} < D_{\mathrm m}(0) = 1/(1 - \phi(A))\) at all positive heights, forcing
\[
 \Lambda < \Pi < \phi(A) = -A\eta, \qquad
 0 < e < A\bigl[\phi(A) - \Lambda\bigr], \qquad
 \eta = \frac{a A + 2a - 1}{A + a}, \qquad a = \frac{h}{1 + h}.
\]
Here \(0 < \eta < a < 1\) because \(A > m v_0\) and \(m v_0 - (1 - h)/h = [h(m + 1) - 3]/[h(2h + 3)] > 0\) by Step~1.

In the angular wall inequality~\eqref{pos:wallineq} of Lemma~\ref{pos:walllemma} (scaled by the magnitude \(d\)
of the negative damping root), we have \(j g/d^2 = n v_0 A\) and
\[
 B = d_0(1 - A) - d_1(1 - \Lambda + e) < d_0(1 - A) - d_1\bigl[1 - \phi(A)\bigr] =: B_*.
\]
Put \(\alpha = [a(2A + 3) - 1]/[2 + (3 - a)A]\); then \(\eta > 0\) implies \(\alpha > 0\).
By Lemma~\ref{pos:walllemma}, \(d_1 < a/(1 + a)\) and \(0 < a\kappa < n v_0\). Moreover,
\[
 \frac{a - \alpha}{a - \eta} = \frac{(1 + aA)(A + a)}{(1 - a)[2 + (3 - a)A]} > \frac{a}{1 + a}:
\]
clearing the positive denominators leaves \(a(1 + a) A^2 + (1 - 2a + 5a^2) A + a(3a - 1)\),
which is positive for \(a \ge 1/3\) term-by-term, and for \(a < 1/3\) (where \(\eta > 0\) forces \(A > 1\))
exceeds its value \(1 - 2a + 9a^2 > 0\) at \(A = 1\). Thus for both \(z = \eta\) and \(z = \alpha\),
we have \(0 < z < a\) and
\[
 z A + B_* = \kappa + A\bigl[d_1(a - \eta) - (a - z)\bigr] < \kappa, \qquad
 z(z A + B_*) < a\kappa < n v_0.
\]
Hence \(z A\) lies strictly below the positive root of \(x^2 + B x - n v_0 A = 0\),
and~\eqref{pos:wallineq} gives \(x > A \max(\eta, \alpha)\) throughout the periodic disk projection.
Both strict inequalities \(n v_0 - z(z A + B_*) > 0\) (\(z = \eta, \alpha\)) are also directly certified on \(m >
2\), \(3m/(m^2 + m - 3) \le n < m\), \(A > m v_0\) by \cert{verify_large3_wall}.

\proofstep{4}{Slope signs and monotonicity on the disk}
Set \(d_* = \phi(A) - \Lambda > e/A > 0\) and \(\zeta(x) = x^2/(1 + x)^3\).
Differentiating \(H = P_\Lambda - e K\) in the middle chart gives
\[
 \frac{H'}{q \zeta} = -a(x + \eta) + d_*\,\frac{x + a}{x - A} + e\,\frac{(x - aA)(1 + x)^2}{(x - A)^3}.
\]
We claim that the right-hand side is strictly negative on the visited left wing \(A \max(\eta, \alpha) < x < A\).
Only \(x < a A\) needs checking. Using \(e < A d_*\) and the identity
\[
 (x + a)(A - x)^2 - A(aA - x)(1 + x)^2 = x(1 + A)\bigl[x^2 + a(1 - A) x + A(1 - 2a)\bigr],
\]
it suffices to show that the quadratic in brackets is positive for \(x > A\eta\). At \(x = A\eta\),
the bracket equals \(A^2 (A + 1)(1 - a)^3 / (A + a)^2 > 0\). If its minimum lies to the right of \(A\eta\),
then \(A > 1\) and \(2 A \eta < a(A - 1)\), which implies \(a A < 2 - 5a + a^2 < 2(1 - 2a)\) and hence \(a^2(A -
1)^2 < 4 A(1 - 2a)\), so the quadratic has negative discriminant and is positive everywhere.

Moreover, \(H'/(q\zeta)\) decreases strictly in abscissa \(x\) on the visited left wing: for \(x < a A\),
the final term decreases because \(x > A\alpha\) is algebraically equivalent to \((aA - x)[3/(A - x) + 2/(1 + x)]
< 1\), and for \(x \ge aA\) its negative increases strictly. Thus \(H'\) decreases strictly in \(x\) up to \(x =
2\). For \(x > 2\), the first two terms multiplied by \(\zeta\) both decrease in \(x\) because \(\bigl[\zeta(x)(x
+ j)\bigr]_x = x[(3 - j)x + 2j]/(1 + x)^4 > 0\) for all \(0 < j < 1\) (and \(1/(A - x)\) increases on \(x < A\)).
The final term multiplied by \(\zeta\) decreases if positive (both the bracket term and \(\zeta(x)\) decrease for
\(x > 2\)), while if negative its magnitude \(e x^2 (x - aA)/[(1 + x)(A - x)^3]\) increases strictly in \(x\).

On the right wing \(x > A\), the last two terms of \(H'/(q\zeta)\) are positive and strictly decreasing (using
\(1/(x - aA) + 2/(1 + x) < 3/(x - A)\)). On \(x \le 2\), wherever \(H' \le 0\),
multiplying by the increasing positive factor \(\zeta\) keeps \(H'\) strictly decreasing; on \(x > 2\),
each term multiplied by \(\zeta\) decreases individually. Since \(x\) decreases with height on \(L\) and
increases with height on \(R\), we conclude that on the disk projection:
\[
 W_L' < \gamma < \frac{1}{4}, \qquad W_L'' > 0, \qquad
 W_R'' < 0 \quad \text{wherever } W_R' \le \gamma.
\]

\proofstep{5}{Curvature comparison and return invariance}
At a neutral periodic match, the two full durations agree. Pair heights by equal partial duration \(t\) measured
from the turns toward the section. At any interior equality \(W_L' = W_R'\),
both slopes are strictly below \(\gamma\); because both heights decrease strictly in open time \(t\),
the curvature signs \(W_L'' > 0 > W_R''\) make every interior zero of \(W_L' - W_R'\) a strict downward crossing.

At the section, \(z_L = z_R\). Just before the section, the opposite section poles (\(W_L \to +\infty\),
\(W_R \to -\infty\) since \(E = -e < 0\)) give \(\dot z_L < 0 < \dot z_R\), hence \(z_L > z_R\).
By forward comparison of \((z, -b)\) in Lemma~\ref{flight:response}, the left input \(W_L'\) must strictly exceed
\(W_R'\) initially, forcing \(z_L > z_R\) at least until the single downward crossing of \(W_L' - W_R'\).
If \(z_L > z_R\) ever failed at some later interior time, then at the first such time we would have \(\dot z_L
\le \dot z_R\) and hence \(-b_L \le -b_R\) by~\eqref{flight:input}; since \(W_L' \le W_R'\) from then on,
forward cooperative comparison would preserve \(z_L \le z_R\) through the section,
contradicting \(z_L > z_R\) just before the section. Thus \(z_L > z_R\) throughout open time \((0, t_0)\).

Because \(W_L' < 1/4\), Lemma~\ref{flight:affine} gives \(T_L \ge T_{1/4}\), so \(v \mapsto T_L/(2v) - B(t,
v)\) decreases strictly on \((0, 1)\) by~\eqref{flight:qbracket}. Hence \(E_T = T_R - T_L\) satisfies \(\dot E_T
- E_T/(2 z_R) > 0\) by~\eqref{flight:tg}. At the turn, \(E_T = O(t^4)\) and \(1/(2 z_R) = 3/t + O(t)\),
so \(E_T\) times the integrating factor vanishes at \(t = 0\) and increases strictly to the section,
yielding \(T_R > T_L\). By Lemma~\ref{flight:energy} and~\eqref{flight:normalized},
\((M_L - M_R)'' > 0\) in the middle chart.

Finally, near the neutral match, both return maps represent the reversed original physical flow in
outward-increasing section coordinates. By Lemma~\ref{pos:chartlemma},
its second derivative is \((M_L - M_R)''/M_R' > 0\) in the middle chart and \(\mathcal D''/M_L'\) in the original
larger-saddle chart. The chart change followed by flow to the new transverse section sends outward to outward.
Conjugating a neutral return by this increasing local diffeomorphism divides its second derivative at the fixed
point by the positive derivative of the coordinate change; therefore \(\mathcal D'' > 0\).
\certref{cert_09_posdef_ratios.py}{verify_large3_wall}
{The tilt ratio, the wall coefficients and the ranges of \(m,n,A\) in Steps~1--3.}
{Substitution gives the tilt endpoint and the three polynomial identities for the slope cutoffs.
Both wall bounds at \(\eta,\alpha\) are strict.}
\end{proof}

\subsection{Bound for an attracting focus with opposite corrected roots}\label{subsec:posdef_stable_prop}

\begin{proposition}[Attracting focus with opposite corrected roots]\label{pos:stable}
In~\eqref{pos:frame} with \(0 < q < 1\), \(\lambda, g, U > 0\), and~\eqref{pos:stablepar},
there are at most two limit cycles in \(x > 0\), counting return multiplicities.
No relation between $\lambda^2$ and $4k$ is assumed.
\end{proposition}

\noindent\emph{Angular directions.}
If $m>2$ and $\lambda^2\le4k$, then $\gamma/u\le4kq(1+q)$ by monotonicity
in $\lambda^2$. This implies~\eqref{pos:tiltbound} since
$(2m-1)^2-4(m-2)(m+1)=9$. Thus a second chart is available whenever the
proof calls for Lemma~\ref{pos:large3}.

\begin{proof}
\proofstep{1}{Every neutral match is a strict double minimum}
All periodic orbits in \(x > 0\) are nested around the common damping point \((a, -g/a)\).
Use \(\mathcal D = M_R - M_L\) in launch energy \(y = p(0)^2/2\); near every match,
\(\mathcal D\) has the sign and zero order of the reversed return displacement.
Across the entire parameter space of~\eqref{pos:stablepar}, every neutral match satisfies \(\mathcal D'' > 0\):
\begin{itemize}
\item if \(m < 2\) and \(A < A_0\), by Lemma~\ref{pos:tilt};
\item if \(m < 2\) and \(A \ge A_0\), by Lemma~\ref{pos:lastcomparison},
whose slope and dilation hypotheses come from Lemma~\ref{pos:signs} and whose upward-only crossing condition
comes from Lemma~\ref{pos:large1} (via~\eqref{pos:equal}) or case~(1) of Lemma~\ref{pos:large2};
\item if \(m \ge 2\), Lemma~\ref{pos:occupation} forces \(A > m \ge A_0\),
and either case~(2) of Lemma~\ref{pos:large2} (with Lemmas~\ref{pos:lastcomparison} and~\ref{pos:signs}) or
Lemma~\ref{pos:large3} (when \(m > 2\) and~\eqref{pos:tiltbound} fails) applies.
\end{itemize}
Thus every nonsimple zero of \(\mathcal D\) is a strict double minimum.

Suppose for contradiction that the total return multiplicity in \(x > 0\) is at least three.
Fix a finite collection of periodic orbits accounting for at least three units of multiplicity.
We will construct a compact launch interval on which \(\mathcal D\) has negative endpoints and a positive
interior maximum, and then apply Lemma~\ref{flight:continue}(ii) twice.

\proofstep{2}{Deforming \(\rho\) up to \(A\) and preserving force signs}
Increase \(\rho\) from its initial value \(\rho_0\) up to \(A\), holding \(g, S, A, q,
\lambda\) fixed (which varies only \(a_0, a_1\) in~\eqref{pos:frame}). Throughout \([\rho_0, A)\),
all occupation bounds of Lemma~\ref{pos:occupation} remain strictly valid: \(S > (2m + 1)^2 > 1\),
\(\partial_\rho J = (S - 1)/(1 + A) > 0\), \(\partial_\rho \Pi = S/A > 0\),
and \(\partial_\rho E = -(A + S)/A < 0\), while \(m, A, \lambda, u\) are unchanged.
Hence the neutral sign \(\mathcal D'' > 0\) applies at every intermediate match on \([\rho_0, A)\).
By~\eqref{pos:profile},
\[
 \partial_\rho W = -u\,\frac{x^k (x + S)}{(x - A)(1 + x)},
\]
so at every fixed positive height, \(W_L\) increases strictly and \(W_R\) decreases strictly with \(\rho\).

We next verify that \(W_R > 0\) everywhere on the right wing and \(W_L\) has a unique simple zero (and stays
positive thereafter) for all \(\rho \in [\rho_0, A)\), with \(W_L > 0\) everywhere at \(\rho = A\).
If \(F(A) < 0\), then \(-\gamma F = \gamma(\omega - F(A)) > 0\); \(H_R > 0\) for all \(\rho \le A\),
\(H_L > 0\) at \(\rho = A\), and for \(\rho < A\) the left profile \(H_L\) increases strictly to its maximum and
stays positive thereafter (by Step~1 of Lemma~\ref{pos:tilt} or Lemma~\ref{pos:signs}),
so \(W_L\) rises through a unique simple zero.

If \(F(A) \ge 0\), then \(A \le m/(m + 2) < m\), so \(m < 2\) by Lemma~\ref{pos:occupation},
and \(A < m < B\) even at the initial value \(J=J(\rho_0)\). As shown in Step~3 of Lemma~\ref{pos:tilt} using
only the regular original orbit and \(A < B\), the barrier~\eqref{pos:speed} gives \(\Omega_L = -\gamma F + u
\phi_L(\cdot; J) > 0\) throughout the original left projection and \(\Omega_R > 0\) everywhere on \(R\).
At \(\rho = A\), the forces use \(S > J(\rho_0)\) in place of \(J(\rho_0)\) and thus dominate \(\Omega_L,
\Omega_R\); hence \(W_R > 0\) throughout \([\rho_0, A]\). For \(\rho < A\),
take any height \(i\) on the decreasing part of the deformed \(H_L\) inside the original left projection.
From \(i\) to the original left turn, the original force \(W_L(\cdot; \rho_0)\) is bounded above by
\(\gamma\omega + u H_L(i; \rho) - \gamma F(A)\), so applying~\eqref{pos:speed} to the original orbit yields
\(W_L(i; \rho) > 0\); strict increase of \(W_L(\cdot; \rho)\) prior to this decreasing part gives a unique simple
zero up to the original turn. Finally, for larger left heights when \(F(A) \ge 0\): on the original orbit,
Lemma~\ref{flight:area} gives a height \(i\) (with paired abscissas \(l < A < r\)) where \(W_R < W_L\),
hence \(H_L > H_R > 0\) and \(l < \rho_0\). Necessarily \(r > m\), because for \(r \le m < B\) the increase of
\(\phi(\cdot; J)\) would give \(W_L < \Omega_L < \Omega_R < W_R\). Thus \(F(r) < F(m) = -m^{-q}[A/q + A/((1 +
q)m)] < 0\). At all greater left heights, both \(-\gamma F > 0\) and \(H_L > 0\),
so \(W_L(\cdot; \rho) > 0\) from \(i\) onwards for every \(\rho \in [\rho_0, A]\).

\proofstep{3}{Persistence of regular excursions across \([\rho_0, A]\)}
At \(\rho_0\), choose a compact launch interval slightly wider than the selected orbits.
All launches in it succeed at \(\rho_0\) by local regularity and the intermediate-launch argument in Step~3 of
Proposition~\ref{pos:middle}. On the right wing, every positive launch succeeds for all \(\rho \in [\rho_0,
A]\): \(p_\omega = -1 - W_R/p < -1\) forces a finite turn at height at most \(p(0)\),
and the positive lower bound on \(W_R(\cdot; A)\) guarantees a positive return speed via~\eqref{cub:speedbound}
of Lemma~\ref{cub:constant}.

Fix any launch \(y\) in the compact interval. While the left flight succeeds as \(\rho\) increases,
strict increase of \(W_L\) moves the left turn \(h_L(\rho)\) monotonically inward and increases the returned
energy \(M_L(y; \rho)\) by Lemma~\ref{cub:variation}. Suppose \(\rho\) approaches the upper endpoint \(\rho_* \le
A\) of the interval of success, with limiting turn height \(h \ge 0\).
Put \(V_\rho(i) = \int_0^i W_L(\omega; \rho)\,\dd\omega\). The uniform integrable bound \(|W_L| \le K(1 +
\omega^{-1/2})\) up to the initial turn gives joint continuity of \(V_\rho\).
Because mechanical energy (kinetic energy plus \(V_\rho\)) decreases along every flight,
\(V_\rho(h_L(\rho)) \ge M_L(y; \rho_0) > 0\). Since \(V_\rho \le 0\) up to the unique restoring zero of \(W_L\)
for \(\rho < A\) and \(W_L(\cdot; A) > 0\) everywhere, in the limit \(h > 0\) and \(W_L(h; \rho_*) > 0\).

On each leg, the kinetic energy is bounded above by \(y - \min V_\rho\) and below by \(M_L(y; \rho_0) -
V_\rho(i)\), which stays uniformly positive wherever \(V_{\rho_*} \le M_L(y;\rho_0)/2\) (in particular near the
section). Choose \(i_0<h\) with \(0<V_{\rho_*}(i_0)<M_L(y;\rho_0)/2\).
By the force signs this lower kinetic bound applies on \([0,i_0]\), and \(W_L(\cdot;\rho_*)>0\) on \([i_0,h]\).
By continuity \(W_L(\cdot;\rho)\) is uniformly positive on \([i_0,h_L(\rho)]\) for \(\rho\) near \(\rho_*\),
giving a positive lower bound on the incoming speed away from the turn via~\eqref{cub:speedbound} (and an
integrable inverse-square-root bound for the reciprocal speed near the turn),
with the outgoing speed at least as large. Passing to a uniform limit of the zero-extended kinetic energies as in
Step~6 of Proposition~\ref{pos:middle} yields a regular limiting left flight with positive speeds up to the
ordinary turn \(h\). Since \(\sqrt{\omega}\, W_L(\omega; \rho)\) is analytic in \((\sqrt{\omega},
\rho)\) through \(\rho = A\), Lemma~\ref{flight:regular} extends success past any interior \(\rho_* < A\) and up
to \(\rho = A\). Hence \(M_L, M_R\) and their launch derivatives are jointly continuous on the entire compact
rectangle of launches and parameters \(\rho \in [\rho_0, A]\).

\proofstep{4}{A persistent positive maximum}
At fixed launch, \(\partial_\rho \mathcal D < 0\) by the strict force variations and Lemma~\ref{cub:variation}.
A slight increase of \(\rho\) from \(\rho_0\) to some \(\rho_1<A\) lowers every selected double minimum below
zero, splitting it into two simple crossings (by \(\mathcal D'' > 0\)), while selected simple crossings persist.
At \(\rho_1\), nonsimple zeros are double minima, so the signs before, between,
and after three consecutive simple crossings contain the pattern \(-, +, -\).
Fix two launches in the two negative intervals as endpoints of a compact subinterval.
Because \(\partial_\rho \mathcal D < 0\), the endpoint values remain strictly negative throughout \([\rho_1,
A]\). By Lemma~\ref{flight:continue}(ii), the interior maximum of \(\mathcal D\) on this subinterval remains
strictly positive for all \(\rho \in [\rho_1, A)\), since a first zero maximum would be a neutral match with
\(\mathcal D'' \le 0\), contradicting Step~1. By continuity, the maximum at \(\rho = A\) is nonnegative.

\proofstep{5}{Exclusion at the zero-trace endpoint \(\rho = A\) when \(m \ge 2\) or \(A \ge \min(B, A_0)\)}
At \(\rho = A\), we have \(H(x) = \phi(x; S)\), and \(W_R - W_L\) has the sign of \(1 - (S - 1) D_p\).
\begin{itemize}
\item If \(m \ge 2\), or if \(m < 2\) and \(A \ge A_0\), then \(S > \Pi_0\); thus \(W_R - W_L\) starts negative
and crosses zero upwards at most once by Lemma~\ref{one:paired} (since \(D_p' < 0\) wherever \(D_p > 0\)).
\item If \(m < 2\) and \(B \le A < A_0\) (where \(B < C\) are the stationary points of \(\phi(x; S)\)),
the initial gap is negative (using the strict initial increase of \(D_p\) if \(A = B\)),
and at any zero we have \(0 < D_p = 1/(S - 1) \le D_p(0)\), so \(D_p' < 0\) by Lemma~\ref{one:paired}.
Again \(W_R - W_L\) can switch only once, upwards.
\end{itemize}
In all these cases \(A > m\), so \(F(A) < 0\), and \(W_L(\omega)/\omega\) decreases strictly in height
by~\eqref{one:dilate} at \(\rho = A\). Past any crossing at height \(c\),
\(W_L(\omega)/(\omega - c)\) also decreases strictly since \(W_L > 0\).
Lemma~\ref{flight:duration} therefore gives \(t_R < t_L\), whence \(\mathcal D' = e^{-t_R} - e^{-t_L} > 0\) at
every periodic match. A zero maximum would be a neutral match, and a positive maximum between negative endpoints
would force a downward crossing; both are impossible.

\proofstep{6}{Joined-force deformation for \(m < 2\) and \(A < \min(B, A_0)\)}
Write \(\phi(x) = \phi(x; S)\). For \(v \in [0, 1]\), retain the common term \(-\gamma F\) and define auxiliary
correction profiles
\[
 H_L(x; v) = (1 - v)\phi(x) + v\phi(A), \qquad
 H_R(x; v) = \begin{cases}
  \phi(x), & A < x \le C, \\
  (1 - v)\phi(x) + v\phi(C), & x \ge C.
 \end{cases}
\]
As \(v\) increases, \(W_L\) increases strictly and \(W_R\) decreases weakly at every positive height.
Both forces remain strictly positive on the tested projections (the left dominates its positive \(v = 0\) force,
the right increases in height beyond \(C\), and their common section value \(-\gamma F(A) + u\phi(A)\) is
strictly positive). All launches in the compact subinterval continue to succeed (on \(L\) turns move inward with
a uniform positive lower force bound; on \(R\), \(p_\omega < -1\) and~\eqref{cub:speedbound} apply).
Both forces are analytic in \(\sqrt{\omega}\) at \(\omega = 0\); the sole interior join is on \(R\) at \(x = C\),
where \(\phi_x(C) = 0\) and \(\omega_x(C) > 0\), so the one-sided analytic pieces match through the first
derivative jointly in \((\omega, v)\). In elapsed time the vector field is \(C^1\) across this join,
and even a turn at the join crosses zero velocity transversely since \(W_R>0\).
The return section is also transverse. By Lemma~\ref{flight:regular},
durations are \(C^1\) in launch even for turns at the join, so by Lemma~\ref{flight:energy} the half-maps are
\(C^2\). By Lemma~\ref{cub:variation}, \(\partial_v \mathcal D < 0\), keeping both endpoint values strictly negative.

For \(v < 1\), apply Lemma~\ref{ext:weakflight} with exterior \(L\), interior \(R\),
and ordered difference \(M_L-M_R=-\mathcal D\). On \(L\), \(W_L' = \gamma - (1 - v) u k Z_L\) increases strictly
below \(\gamma\) by Lemma~\ref{pos:weakpower}. On \(R\), \(W_R' > \gamma\) on \((A, B)\),
\(W_R' = \gamma\) at \(B, C\), and \(W_R' \ge \gamma\) past \(C\) (including at the join).
Hence \(W_R' - W_L' < 0\) can occur only on \(B < x_R < C\), where its sign coincides with that of
\[
 Z_R^{-\alpha} - (1 - v)^{-\alpha} Z_L^{-\alpha}.
\]
Along any positive-slope line in the two heights, this difference decreases strictly up to the right minimum of
\(Z_R^{-\alpha}\) and is strictly convex thereafter by Lemma~\ref{pos:weakpower},
so after taking a negative value any subsequent zero has strictly positive derivative (also when truncated by a
turn). Lemma~\ref{ext:weakflight} therefore gives \(\mathcal D'' > 0\) at every neutral match for \(v \in [0,
1)\), including \(v = 0\). Thus the nonnegative maximum at \(v = 0\) is actually strictly positive,
and Lemma~\ref{flight:continue}(ii) keeps it positive for \(v < 1\) and nonnegative at \(v = 1\).

At \(v = 1\), the force difference \(W_R - W_L\) starts positive off the section,
decreases strictly between \(B\) and \(C\), and is constant thereafter.
A single force order precludes any match by Lemma~\ref{flight:area} (even if the final constant is zero,
since the strict energy order acquired before the constant interval persists across it).
Otherwise \(W_R - W_L\) switches once, downwards, and \(W_R' \le \gamma\) past the switch;
Lemma~\ref{flight:duration} then yields \(t_R > t_L\), whence \(\mathcal D' < 0\) at every match.
A nonnegative maximum between negative endpoints requires either a neutral match or an upward crossing,
a contradiction.
\end{proof}

\subsection{Reduction for one real direction at infinity}\label{subsec:one_count}

We now assemble the results of Section~7 together with Proposition~\ref{pos:stable} to bound the number of limit
cycles around a focus when the homogeneous angular cubic has only one real root.

\begin{proposition}[One real direction]\label{one:count}
If the angular cubic \(\det(z,Q(z))\) has negative discriminant,
then at most three distinct limit cycles surround any given equilibrium.
\end{proposition}

\begin{proof}
\proofstep{1}{Generic reduction to two damping-zero configurations}
Suppose for contradiction that four distinct limit cycles surround a marked equilibrium.
By Lemmas~\ref{geom:generic} and~\ref{geom:density}, perform a small perturbation that retains at least four
hyperbolic limit cycles and preserves the negative angular discriminant.
Place the unique real angular direction horizontally and, if needed, perturb the \(xy\) coefficient in the second
component as in Section~\ref{sec:geometry}, keeping the angular cubic fixed,
to put the field in the chart~\eqref{geom:field} (with \(b = -B\), \(P = 1 + 2q\), \(k = 1 - q\),
\(h_b = \varphi = d + By - Pg/y\), and \(G = -y^{-q} R\)), so that the negative discriminant takes the
form~\eqref{one:angle}, \(B^2 < 4(q - 1) C\).

By independent small variations of \(q, B, g\) in~\eqref{geom:field}, we may arrange \(q \notin \{-1, -1/2, 0,
1\}\) and \(Bg \ne 0\) while preserving~\eqref{one:angle} and the four hyperbolic cycles. Once \(g \ne 0\),
varying \(b = -B\) at fixed \(j_0 = j - Bg\) leaves \(R(y)\) in~\eqref{geom:mech} unchanged (fixing the
equilibrium) while changing its trace at rate \(-y \ne 0\), so we may also ensure that the marked equilibrium has
nonzero trace. Reflecting \((x, y) \mapsto (-x, -y)\) and reversing time if necessary places the nest in \(y >
0\) while leaving \(q, B, C, g\) unchanged.

By the zero-flux identity of Lemma~\ref{geom:mechlemma}, the damping \(\varphi\) changes sign on every disk
projection in \(y > 0\), so \(y\varphi = By^2 + dy - Pg\) has a simple positive zero; its second zero is real,
distinct, and nonzero since the root product is \(-Pg/B \ne 0\). Reversing \(x\) and time together negates \(B,
d, g\) and preserves both zeros. In either case below, rescaling \((y, x, t) \mapsto (y/s, x/(|B| s),
|B| s t)\) for \(s > 0\) transforms \((B, C, d, g)\) to \((\sgn B, C/B^2, d/(|B| s),
g/(|B| s^2))\) at fixed \(q\), preserving both~\eqref{one:angle} and hyperbolicity.

\proofstep{2}{Damping zeros of opposite signs (\(B P g > 0\))}
Normalize as in~\eqref{one:oppform} with \(B = 1\) and damping zeros \(A > 0, -1\). By Lemma~\ref{one:opp},
there is at most one periodic orbit unless \(0 < q < 1\) and \(Q_c(0) < 0\).
In that case \(Q_c(y) = (y - \rho)(y + S)\) has opposite-sign roots \(\rho > 0\), \(-S < 0\), and \(u > 0\).
All four periodic projections contain \(A\) in their interior; since \(-R(A) = u(A - \rho)(A + S)\) has the sign
of \(A - w\) at the marked ordinate \(w\), the trace \(\varphi(w)\) has the sign of \(\rho - A \ne 0\).
If \(\rho > A\), Lemma~\ref{one:source} excludes four hyperbolic cycles.

If \(0 < \rho < A\), put \(\lambda = 1/\sqrt{-C} > 0\) (note \(C < 0\) by~\eqref{one:angle} and \(q < 1\)) and
pass to \((X, Y, \tau) = (y, \lambda x, t/\lambda)\). This preserves time orientation and puts the field into the
form~\eqref{pos:frame}:
\[
 X_\tau = XY + \lambda g, \qquad
 Y_\tau = q Y^2 + \lambda(1 - A + X) Y - X^2 + \lambda^2(e X + j).
\]
In the notation of Lemma~\ref{pos:chartlemma}, we have \(U = \lambda^2 u > 0\),
positive transverse constant \(\lambda g > 0\), and \(N(X) = -\lambda(X - A)(1 + X)\). On \(X_\tau = 0\),
\(Y_\tau = \lambda^2 R(X)\), and substituting into~\eqref{pos:correction} yields
\[
 Q_*(X) = \lambda^2\bigl[-R(X) + \gamma(X - A)(1 + X) F(X)/X^k\bigr] = U Q_c(X).
\]
Since the negative damping root still has magnitude \(1\), the monic polynomial \(C_0\) in~\eqref{pos:stablepar}
coincides with \(Q_c\), with the identical parameters \(\rho, S, A\).
All hypotheses of Proposition~\ref{pos:stable} now hold, also in this case where
\(\lambda^2 = -1/C < 4k\). Its two-cycle bound is a contradiction.

\proofstep{3}{Two positive damping zeros (\(B P g < 0\))}
Reversing \(x\) and time together if necessary, assume \(B = -b < 0\); then \(Pg > 0\) and two positive damping
zeros require \(d > 0\). If \(0 < q < 1\), then \(g > 0\); taking \(s\) equal to the smaller damping root gives
the normalized coefficient \(L = \gamma + (1 - q) C / b^2 < -1/(4 P^2) < 0\) by~\eqref{one:angle}
and~\eqref{one:quarter}, so Proposition~\ref{two:negative} bounds the cycle count around the strong mark by two.
If \(q < 0\) or \(q > 1\), Proposition~\ref{one:twopos} excludes four hyperbolic cycles.
All cases lead to a contradiction.
\end{proof}

\subsection{Selection of the smaller saddle chart}\label{subsec:posdef_witness}

We now assemble Section~\ref{sec:posdef_middle} and Proposition~\ref{pos:stable} to obtain the exact coefficient
inequalities in the smaller saddle chart for any positive-definite field with four hyperbolic cycles around one focus.

\begin{proposition}[Necessary conditions in the smaller saddle chart]\label{pos:witness}
Suppose \(\det DQ\) is positive definite, the homogeneous angular cubic has three distinct real zeros,
and four hyperbolic periodic orbits surround one marked equilibrium. Apply the generic perturbations of
Lemmas~\ref{geom:generic} and~\ref{geom:density}, taking unequal saddle eigenvalue ratios and nonzero trace at
the mark; require also \(g \ne 0\) and \(Q_*(0) \ne 0\) in each saddle chart.
(In the larger saddle chart with opposite damping roots, neither corrected root equals \(A_o\)
in~\eqref{pos:profile}, and in the middle chart the damping roots are distinct; both properties follow
automatically from nonzero trace and the existence of the orbits.)

Order the two saddles by the absolute ratio of tangential to normal eigenvalue.
Passing from the larger saddle to the smaller and normalizing coordinates and time puts the field into the form
\begin{equation}\label{pos:target}
 \dot x = q x^2 + (1 - A + y) x + C y^2 + e y + j, \qquad
 \dot y = x y + \frac{A}{1 + 2q},
\end{equation}
where \(0 < q < 1/3\), \(A > 0\), and \(C < 0\). In the time of~\eqref{pos:target},
the four continued hyperbolic orbits surround a strong attracting focus in \(y > 0\).
Write \(R(y)\) for \(\dot x\) evaluated on \(\dot y = 0\), and set \(k = 1 - q\),
\(\gamma = q(1 + q)/(1 + 2q)^2\), and
\[
 \theta = C + \frac{\gamma}{k}, \qquad
 \alpha = -\frac{R(A)}{1 + A}, \qquad
 \beta = \frac{R(-1)}{1 + A}, \qquad
 p = \frac{A}{1 + A}.
\]
Then
\begin{equation}\label{pos:targetineq}
 \alpha > 0, \qquad \beta > \theta > 0, \qquad
 p > \frac{2(1 + k)}{5}, \qquad
 \frac{\theta}{\beta} > \frac{(1 - p)(k - p)}{k}.
\end{equation}
\end{proposition}

\begin{proof}
Part~I analyzes the field in the larger-saddle chart and excludes every corrected-root configuration except two
positive roots straddling \(A_o\). Part~II uses the middle-chart wall bound to prove \(m > n > 2\),
and transfers to the smaller saddle to derive~\eqref{pos:target}--\eqref{pos:targetineq}.

The following table tracks the cases across the three charts. In the larger saddle
chart with positive tilt, $A_o$ is the positive damping root. Write $\rho$ for a
single positive corrected root and $\sigma_o<\rho_o$ for two positive corrected roots.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Chart & Case & Conclusion or test\\
\midrule
Larger saddle & $\lambda<0$ & Prop.~\ref{two:negative}\\
 & $\rho<A_o$ & Prop.~\ref{pos:stable}\\
 & $\rho>A_o$ & Lemma~\ref{pos:two}, then Prop.~\ref{pos:middle}\\
 & $\rho_o<A_o$ & Paired integral~\eqref{pos:pair}\\
 & $A_o<\sigma_o$ & Lemma~\ref{two:widthtest}(i) or Prop.~\ref{two:below}\\
 & $\sigma_o<A_o<\rho_o$ & Pass to the middle chart\\
\midrule
Middle node & Positive residues & Lemmas~\ref{two:middle}, \ref{pos:walllemma} give $m>n>2$\\
\midrule
Smaller saddle & Two positive damping roots & Prop.~\ref{two:straddle}\\
 & A negative corrected root & Lemmas~\ref{flight:area}, \ref{flight:duration}\\
 & Two positive corrected roots & Lemma~\ref{ext:mean} gives~\eqref{pos:targetineq}\\
\bottomrule
\end{tabular}
\end{center}
In the smaller chart the last two rows assume opposite damping roots.

\par\medskip\noindent\textbf{Part I. Restrictions from the larger saddle.}\par\nobreak
\proofstep{1}{Normalization and genericity in the larger saddle chart}
Write the two saddle eigenvalue ratios as \(-m, -n\) with \(m > n > 0\). By Lemma~\ref{pos:chartlemma},
placing the saddle of ratio \(-m\) vertically gives~\eqref{pos:frame} with \(q_o = 1/(1 + m)\),
\(k_o = 1 - q_o\), \(\gamma_o=q_o(1+q_o)/(1+2q_o)^2\), \(|\lambda| = (2k_o + n)/\sqrt{k_o + n} > 0\),
and \(U > 0\). First arrange \(g Q_*(0)\ne0\) in both saddle charts as justified below.
Negating \(y\) and reversing time if necessary makes \(g > 0\), a common rescaling sets \(g = 1\),
and applying \((x, y, t) \mapsto (-x, -y, -t)\) if necessary preserves \(g\) and places the nest in \(x > 0\).

To verify the genericity conditions: at fixed homogeneous quadratic part \(Q\), translating \((x,
y)\) removes the linear terms of \(\dot x\) independently of its constant term \(g\),
so \(g\) varies freely; with \(g, b_0\) fixed, varying \(a_0, a_1\) changes the constant and linear coefficients
of \(Q_*\) independently. Hence \(g Q_*(0) \ne 0\) is open and dense in the lower-degree coefficients for each
saddle chart, and their finite intersection holds after an arbitrarily small perturbation preserving the four
hyperbolic cycles. In every occupied chart, the damping polynomial changes sign on the open disk projection
by~\eqref{geom:mech}; in the middle chart its leading coefficient is nonzero since \(m \ne n\),
so its two roots are simple. At an active damping root, the two restricted velocities cannot vanish
simultaneously, for otherwise the damping point inside the disk would be the unique enclosed equilibrium and
would have zero trace; in particular, \(C_0(A_o) \ne 0\) whenever the damping roots have opposite signs.

If \(\lambda < 0\), the damping polynomial \(N(x) = c - b_0 x - \lambda x^2\) is positive at \(x = 0\) and as \(x
\to +\infty\), so its sign change on \(x > 0\) forces two distinct positive damping zeros.
Relabeling position as \(y\) with \(b = |\lambda|\) in~\eqref{two:units} gives \(C = -1/\lambda^2\) and \(L =
\gamma_o - k_o/\lambda^2 = -k_o U/\lambda^2 < 0\); since \(0 < q_o < 1\) and the mark is strong,
Proposition~\ref{two:negative} bounds the cycle count by two, a contradiction. Hence \(\lambda > 0\).
Write \(A_o > 0\) for the ratio of the positive damping root to the magnitude of the negative root
in~\eqref{pos:profile}. By~\eqref{pos:pair}, \(C_0\) changes sign on a positive interval.
Thus the quadratic has two distinct real roots, at least one positive.
The conditions \(Q_*(0)\ne0\) and \(C_0(A_o)\ne0\) exclude roots at $0$ and $A_o$.

\proofstep{2}{Exclusion of opposite-sign corrected roots}
Suppose \(C_0(z) = (z - \rho)(z + S)\) with \(\rho, S > 0\). If \(\rho < A_o\),
Proposition~\ref{pos:stable} bounds the number of cycles by two. If \(\rho > A_o\),
then Lemma~\ref{pos:two} forces \(J := S - 1 > \max(\rho - A_o, m(A_o - 1))\), whence \(1 - A_o + J/m > 0\).
In Lemma~\ref{pos:transfer},
\[
 P_w(z) = \bigl(z - A_o - w(\rho - A_o)\bigr)(z + 1 + w J) - w(1 - w)(\rho - A_o) J,
\]
so the roots \(R, -D_{\mathrm n}\) of \(P_{u_0}\) satisfy \(R > A_o\) and \(D_{\mathrm n} \ge 1 + u_0 J\).
Using \(u_0 - p_0 v_0 = p_0/m\), the middle shift \(p\) obeys
\[
 D_{\mathrm n} + p \ge 1 + p_0\bigl[1 - A_o + J/m + v_0(\rho - A_o)\bigr] > 0.
\]
Since also \(A_o > p\), we have \(R - p > 0 > -D_{\mathrm n} - p\): the middle chart has positive constant \(g' >
0\), and because the transfer reverses time, the mark (originally repelling since \(C_0(A_o) < 0\)) now attracts.
Proposition~\ref{pos:middle} excludes four hyperbolic orbits.

\proofstep{3}{Localization of two positive corrected roots}
Therefore \(C_0(z) = (z - \sigma_o)(z - \rho_o)\) with \(0 < \sigma_o < \rho_o\).
For the probability measure proportional to \(z^{-1-2q_o}\,\dd z\) on the paired interval \([l,
r]\) of~\eqref{pos:pair}, its mean \(\bar z\) satisfies \((\bar z - \sigma_o)(\bar z - \rho_o) =
-\operatorname{Var}(z) < 0\), so \(\sigma_o < \bar z < \rho_o\). If \(\rho_o \le A_o\),
replacing \(\rho_o\) by \(A_o\) makes the integrand \(\omega_z z^{k_o}(z - \sigma_o)/(1 + z)\); subtracting the
value of \(z^{k_o}(z - \sigma_o)/(1 + z)\) at \(A_o\) leaves the integral over \([l,
r]\) unchanged (as \(\int_l^r \omega_z\,\dd z = 0\)) and yields an integrand strictly positive almost everywhere
(since \(z^{k_o}(z - \sigma_o)/(1 + z)\) increases strictly above \(\sigma_o\) and is nonpositive below
\(\sigma_o\)). Restoring \(\rho_o\) adds \((A_o - \rho_o)\int_l^r (z - \sigma_o) z^{-1-2q_o}\,\dd z \ge 0\) (as
\(\bar z > \sigma_o\)), contradicting~\eqref{pos:pair}. Thus \(\rho_o > A_o\).

Pass to the middle chart via Lemma~\ref{pos:transfer}, with translated damping roots \(\alpha_N < \beta_N\) (real
and simple, with \(\beta_N > 0\) by energy balance) and residues \(a, b\) defined by
\[
 \frac{P_{v_0}(x + p)}{P_{u_0}(x + p)} = 1 + \frac{a}{x - \alpha_N} + \frac{b}{x - \beta_N}.
\]
At either root of \(P_{u_0}\), we have \(P_{v_0} = (1 - v_0/u_0) D_0\) with \(1 - v_0/u_0 > 0\),
and by~\eqref{pos:correction} with \(U' > 0\), the restoring term at any positive damping root has the sign of
\(P_{v_0}\). Let \(d\) here denote the positive factor relating \(\xi\) to \(z-p\) on the zero-divergence line.
Using \(x=\xi/d\), velocity \(v/(\lambda' d^{1-q'})\), and clock \(\dd s_* = \lambda' d^{-q'}\,\dd s\) as
in~\eqref{pos:profile} gives the velocity coefficient \(F_x\) and quotient \(W\):
\[
 F_x = (x - \alpha_N)(x - \beta_N) x^{-3-h}, \qquad
 W = \gamma' F + u' H, \qquad
 H = x^{-h}\!\left(1 + \frac{a}{x - \alpha_N} + \frac{b}{x - \beta_N}\right),
\]
with \(F(\infty) = 0\) and \(u' = U'/(\lambda')^2 > 0\). In this clock,
the outer regions have positive trace at a mark. Scaling a positive damping root \(r_0\) to \(1\) via \(y =
x/r_0\) replaces \(F, W, a, b\) by \(r_0^h F(r_0 y)\), \(r_0^h W(r_0 y)\), \(a/r_0\),
\(b/r_0\); reversing time and velocity negates \(F_x\) and preserves the restoring term.

Suppose \(A_o < \sigma_o\). Then \(P_{u_0}(A_o) > 0\) puts both pre-translation roots of \(P_{u_0}\) on the same
side of \(A_o\), and both exceed \(-1\) because \(P_{u_0}(-1) > 0\) and their sum \(A_o - 1 + u_0(1 + \sigma_o +
\rho_o - A_o)\) exceeds \(-2\). Because \(C_0(A_o) > 0\), the original mark attracts, so the middle mark repels.
\begin{itemize}
\item If both pre-translation roots lie below \(A_o\), then \(D_0 < 0\) at both,
so \(a > 0 > b\) and the restoring term is negative at each active root, placing each active root below the mark.
Since the mark has positive trace, it must lie above both roots, so every orbit crosses \(\beta_N > 0\).
On the upper pair with height \(d = F - F(\beta_N)\), at equal heights \(W_i > W_e\) because \(x^{-h}(1 + a/(x -
\alpha_N))\) decreases strictly on \(x > \max(\alpha_N, 0)\) while \(b x^{-h}/(x - \beta_N)\) is positive on the
interior and negative on the exterior. Reversing time and velocity puts this into the convention of
Lemma~\ref{two:width}, and Lemma~\ref{two:widthtest}(i) excludes the pair (including when its middle segment ends
at an equal-speed cut).
\item If both pre-translation roots lie above \(A_o\), then \(0 < \alpha_N < \beta_N\) (since \(p < A_o\)) and
\(D_0 > 0\) at both, giving \(a < 0 < b\). The restoring term is positive at any active root,
which together with positive trace places the mark below \(\alpha_N\). Reversing time and negating velocity,
setting \(y = x/\alpha_N\), \(K = \beta_N/\alpha_N\), and scaling the tilt to \(-1\) as in~\eqref{below:eq}
yields the lower quotient~\eqref{below:G}:
\[
 G(y) = -\alpha_N^h W(\alpha_N y), \qquad
 c = u' > 0, \qquad u = -\frac{u' a}{\alpha_N} > 0, \qquad V = \frac{u' b}{\alpha_N} > 0.
\]
Proposition~\ref{two:below} then bounds the number of cycles by two, a contradiction.
\end{itemize}

\par\medskip\noindent\textbf{Part II. Restrictions from both saddles.}\par\nobreak
\proofstep{4}{Both saddle ratios exceed \(2\)}
Part~I forces \(\sigma_o < A_o < \rho_o\). The mark repels in the larger-saddle chart and therefore attracts in
the middle chart, lying strictly between the two damping roots. Before translation,
the roots of \(P_{u_0}\) straddle \(A_o\), with the lower root strictly above \(-1\) since \(P_{u_0}(-1) > 0\);
hence \(a, b > 0\). Scale \(\beta_N\) to \(1\), put \(A = \alpha_N/\beta_N\), and divide \(a,
b\) by \(\beta_N\) (retaining the names \(a, b\)). The quotient \(\beta_N^h W(\beta_N y)\) now has the
form~\eqref{two:rev} with \(b_1 = u' > 0\) and the mark in \((\max(A, 0), 1)\).

Since the nest contains four periodic orbits, it contains an orbit with multiplier \(\le 1\) (otherwise two
repelling orbits would force an intervening orbit with multiplier \(\le 1\) by the radial return).
Lemma~\ref{two:middle} therefore yields \(A > 0\), \(h > 1\), and
\[
 A < \frac{2(h - 1)}{2h + 3}, \qquad
 a + b < b + \frac{a}{A} < b_D := \frac{h(1 - A)^2}{h - (1 + h) A}.
\]
Using the unscaled larger damping root \(d\beta_N\) as the length unit in~\eqref{pos:wall} of
Lemma~\ref{pos:walllemma} with middle-chart constant \(g'\) gives \(j g'/(d\beta_N)^2 = -n v_0 A\) and \(B =
-d_0(1 + A) + d_1(a + b)\). By Lemma~\ref{two:middle}, the orbit with multiplier
\(\le1\) crosses the lower damping root \(x=A\). Hence
evaluating~\eqref{pos:wallineq} at \(x = A\) and dividing by \(A > 0\) gives
\[
 0 < A + n v_0 + B < A + n v_0 - d_0(1 + A) + d_1 b_D = (A - n v_0)\,\frac{A - t}{(1 + h) A - h},
\]
where \(t = 1 - (n + 3)/[(1 + n)(2h + 3)]\). Here clearing the denominator and applying Lemma~\ref{pos:walllemma}
produces the monic quadratic with linear coefficient \(-(n v_0 + t)\) and constant term \(h(\kappa - n v_0) = n
v_0 t\) (verified in \cert{verify_large3_wall}). Furthermore,
\[
 t - \frac{h}{1 + h} = \frac{n(2 + h) - h}{(1 + n)(1 + h)(2h + 3)} > 0
\]
since \(n > h\). Because \(A < 2(h - 1)/(2h + 3) < h/(1 + h) < t\), both factors \(A - t\) and \((1 + h) A - h\)
are negative; hence \(n v_0 < A < 2(h - 1)/(2h + 3)\), and consequently \(n = 2h - (2h + 3) n v_0 > 2\).
Since \(m > n\), both saddle ratios exceed \(2\).

\proofstep{5}{Transfer to the smaller saddle and proof of~\eqref{pos:targetineq}}
Return to the larger saddle chart and pass directly to the smaller saddle via Lemma~\ref{pos:transfer},
with weights \(e, f\) and shift \(p_s\). We have \(0 < e < 1/3\), \(e < f = 1 - 2e < 1\), and \(A_o > p_s\).
Both \(P_e\) and \(P_f\) are positive at \(-1\) and negative at \(A_o\); at either root of \(P_e\),
\(P_f = (1 - f/e) D_0\), which is positive at the lower root and negative at the upper root.
After translation by \(-p_s\), the damping roots \(a_- < a_+\) and corrected roots \(r_- < r_+\) therefore satisfy
\[
 a_- < r_- < A_o - p_s < a_+ < r_+.
\]
The mark attracts, \(\lambda' > 0\), and the corrected leading coefficient \(U'\) is negative (by
Lemma~\ref{pos:chartlemma}, since \(m\) and \(n\) have exchanged places).

Write \(\xi=\kappa(z-p_s)\) on the zero-divergence line, with \(\kappa>0\) as in Lemma~\ref{pos:transfer}.
If \(a_->0\), then \(g'<0\) (since \(\kappa^2 a_- a_+ = -(1+2q') g'/\lambda'\)).
Negating the velocity coordinate and reversing time restores positive constant and negative tilt: the mark now
repels between two positive damping roots, while on the first nullcline the unchanged second velocity has signs
\(+, -\) at the lower and upper roots by~\eqref{pos:correction}. In the normalization~\eqref{two:raw},
this yields \(R(1) > 0 > R(K)\) with both residues positive, whence Proposition~\ref{two:straddle} gives
uniqueness, a contradiction.

Since \(g' \ne 0\) by hypothesis, \(a_- \ne 0\), so \(a_- < 0 < a_+\) and \(g' > 0\). Put \(A=a_+/|a_-|>0\),
\(\sigma=r_-/|a_-|\), \(\rho=r_+/|a_-|\). Scale \(g'\) to \(1\) and let \(d>0\) be the magnitude of the negative
damping root in the rescaled \(\xi\) coordinate. The three ratios are unchanged. Define
\[
 q = \frac{1}{1 + n}, \qquad k = 1 - q, \qquad
 \lambda_s = \frac{2k + m}{\sqrt{k + m}}, \qquad
 C = -\frac{1}{\lambda_s^2} < 0.
\]
Since \(n > 2\), we have \(0 < q < 1/3\), and \(\theta = C + \gamma/k = -U'/\lambda_s^2 > 0\).
Changing to coordinates \((\xi, \eta) = (d y, \lambda_s d x)\) and multiplying time by \(\lambda_s d\) uses
\(\lambda_s A d^2 = 1 + 2q\) to put the field into the exact form~\eqref{pos:target}.
By Lemma~\ref{pos:transfer}, the four orbits lie in \(y > 0\). Because the mark had positive trace in the larger
saddle chart (Step~4), time reversal makes its trace strictly negative in~\eqref{pos:target}; its eigenvalues are
nonreal by Lemma~\ref{geom:disk}, so it is a strong attracting focus.

At the damping roots \(y \in \{-1, A\}\), the correction in~\eqref{pos:correction} vanishes,
so \(R(y) = \theta(y - \sigma)(y - \rho)\) there, giving
\[
 \beta = \frac{\theta(1 + \sigma)(1 + \rho)}{1 + A}, \qquad
 \alpha = \frac{\theta(A - \sigma)(\rho - A)}{1 + A} > 0.
\]
Suppose \(-1<\sigma<0\) and set \(S=-\sigma\). Here the profile of Lemma~\ref{pos:two} enters with a negative
coefficient. By~\eqref{ext:W} and the two residue formulas above,
\[
 W=-\gamma F-\theta H,\qquad
 H(y)=y^k\left(1-\frac{1-S}{1+y}\right)
           \left(1-\frac{\rho-A}{y-A}\right).
\]
The two factors in parentheses are positive and strictly increasing in \(y\) on \((0,A)\) and on
\((\rho,\infty)\). Hence \(H_L>0\) decreases with height, whereas \(H_R\le0\) for \(A<y\le\rho\) and \(H_R'>0\)
for \(y>\rho\). At equal heights \(W_R-W_L=\theta(H_L-H_R)\). This gap starts positive and can cross only
downwards, past \(y=\rho\) on the right. There and thereafter \(W_R'=\gamma-\theta H_R'<\gamma<1/4\).
At a match Lemma~\ref{flight:area} forces a switch, and Lemma~\ref{flight:duration} gives \(t_R>t_L\).
Thus the forward multiplier \(e^{t_R-t_L}\) exceeds one at every match.
Two such repellers would force an intervening orbit of multiplier at most one, by Lemma~\ref{geom:disk}.
This excludes \(\sigma<0\). Since \(Q_*(0)\ne0\) excludes \(\sigma=0\), we have \(0<\sigma<A<\rho\),
whence \(\beta>\theta>0\).

Finally, put \(\ell = \theta/\beta \in (0, 1)\) and \(f(v) = (1 - v)(k - v)/k\).
Suppose for contradiction that \(p \le 2(1 + k)/5\) or \(\ell \le f(p)\).
Either inequality implies \(p \le k\) (since \(k > 2/3\) and \(\ell > 0\)). In~\eqref{pos:profile},
the normalized force is
\[
 W(y) = -\gamma F(y) + y^k\!\left(-\theta + \frac{\beta}{1 + y} + \frac{\alpha}{y - A}\right).
\]
As in Lemma~\ref{ext:mean}, let \(\mathcal J, \mathcal T\) denote the divided differences in \(y^k\) of \(y^k/(1
+ y)\) and \(y^k/(y - A)\) across an equal-height pair \(l < A < r\).
Then \(\mathcal T > 0\) and \(\mathcal T' < 0\) (dividing numerator and denominator by \(r^k\)),
and \(\mathcal J > 0\) by Lemma~\ref{ext:mean}. The force difference \(W_R - W_L\) has the sign of \(-\theta +
\beta \mathcal J + \alpha \mathcal T\). At any zero, \(0 < \mathcal J < \ell\),
so either \(p \le 2(1 + k)/5\) or \(\mathcal J < \ell \le f(p)\); in both cases Lemma~\ref{ext:mean} yields
\(\mathcal J' < 0\) (including at equality). Thus \(W_R - W_L\), initially positive, crosses zero at most once,
downwards. At the crossing, the derivative in \(y^k\) of \(y^k/(1 + y)\) on the right is \(f(y/(1 + y)) < \ell\)
(since \(f\) decreases on \((0, k]\), so its right endpoint value is strictly below its mean \(\mathcal J <
\ell\), while \(f \le 0\) past \(k\)). Hence both the smooth remainder and the pole term of \(W_R\) decrease
thereafter, keeping \(W_R' < \gamma\) past the switch. Since a periodic match requires such a switch by
Lemma~\ref{flight:area}, Lemma~\ref{flight:duration} yields \(t_R > t_L\) and Lemma~\ref{flight:energy} gives
\((M_L - M_R)' > 0\) at every match, excluding two distinct orbits by Lemma~\ref{geom:disk}.
This proves~\eqref{pos:targetineq}.
\certref{cert_09_posdef_ratios.py}{verify_large3_wall}
{The wall expression of Step~4 uses \(b_D\) in place of the residue sum.}
{The expression factors as stated, and the identities for \(h(\kappa-nv_0)\) and \(t-h/(1+h)\) hold.}
\end{proof}

\begin{remark}[Oblique direction after extremal selection]\label{rem:pos_after_selection}
By Proposition~\ref{pos:witness}, the enclosed equilibrium is a strong attracting focus in~\eqref{pos:target}.
Extremal selection (Theorem~\ref{ext:contact}) holds the homogeneous parameters \(q = 1/(1 + n)\) and \(C = -(k +
m)/(2k + m)^2\) fixed. Consequently, the larger root \(r_+\) of \(k r^2 - r = C\) and its coefficient \(c_+\)
used in the oblique projection of Part~III remain
\[
 r_+ = \frac{k + m}{k(2k + m)}, \qquad
 c_+ = 1 - (1 - 2q) r_+ = \frac{k + m q}{k(2k + m)} > 0,
\]
with \(r_+/c_+ = 1 + mn/(m + n) = 1 + h\). Thus the selected neutral orbit uses the lower oblique section with
the same exponent as in the middle chart, although its damping zeros and residues are recomputed since \(A, e,
j\) may change during the selection.
\end{remark}


\section{Indefinite and negative-definite determinants: sinks and the reference slope}\label{sec:indef_sinks}

The sink estimates here enter Proposition~\ref{neg:witness}, which Section~\ref{sec:assembly} uses to reduce the
single-nest problem to the extremal family. We examine planar quadratic vector fields whose angular cubic has
three simple real directions at infinity and whose homogeneous Jacobian determinant $H=\det DQ$ is negative
definite or indefinite. In the positive-definite case of Sections~8--9,
two relative-angle crossings are upward and one is downward. When $H$ is indefinite,
the homogeneous image of the unit circle cannot enclose the origin, which singles out a unique real direction
where $\arg Q(v)-\arg v$ crosses upward. When $H$ is negative definite,
all three crossings are downward and we choose the direction of smallest projective index.
Aligning the chosen direction with the horizontal axis either yields two positive damping zeros,
already bounded by Proposition~\ref{two:positive}, or normalizes the field to the opposite-root chart
\eqref{neg:chart}.

This section sets up the normalization and comparison tools for \eqref{neg:chart},
resolves the sink branch for both signatures, and proves the neutral-flight and negative-index profile estimates
needed for sources in Section~\ref{sec:indef_sources}. A key standalone step is Lemma~\ref{neg:unit},
which analyzes the two-positive-root reference slope for exponents $-a<-1/2$ directly across $a=1$.
Its proof uses only Sections~2, 3, and~6 (through Lemma~\ref{two:width}) and is independent of the rest of
Part~II and all of Part~III, so both the oblique sink reductions here and the oblique projections of Section~12
can invoke it without circularity. Combining Lemma~\ref{neg:unit} with Theorem~\ref{cub:continuation} rules out
four hyperbolic cycles around a negative-definite sink (Lemma~\ref{neg:sink}),
while the residue test of Lemma~\ref{neg:pi} and two oblique-chart reductions restrict any indefinite sink with
two hyperbolic cycles to $0<q<1/3$ and the inequalities \eqref{neg:required} (Lemma~\ref{neg:sinkind}).

\paragraph{Normalized opposite-root chart.}
Throughout Sections~\ref{sec:indef_sinks} and~\ref{sec:indef_sources},
the chart with opposite damping zeros $-1$ and $A>0$ is
\begin{equation}\label{neg:chart}
  \dot x = qx^2+(1-A+y)x+Cy^2+ey+j, \qquad \dot y = xy+At,
  \qquad t=(1+2q)^{-1}.
\end{equation}
For $A>0$ and $q\notin\{-1/2,1\}$, we set
\begin{equation*}
  \begin{gathered}
    k = 1-q, \qquad p = \frac{A}{1+A}, \qquad \gamma = q(1+q)t^2, \qquad
    \theta = C + \frac{\gamma}{k}, \\
    R(y) = \dot x\big|_{x=-At/y}, \qquad
    \alpha = -\frac{R(A)}{1+A}, \qquad \beta = \frac{R(-1)}{1+A}.
  \end{gathered}
\end{equation*}
In the indefinite sink reduction of Lemma~\ref{neg:sinkind} (and later in Proposition~\ref{neg:witness} and
Part~III), the four structural inequalities are
\begin{equation}\label{neg:required}
  \alpha > 0, \qquad \beta > \theta, \qquad
  p > \frac{2(1+k)}{5}, \qquad
  \frac{\theta}{\beta} > \frac{(1-p)(k-p)}{k}.
\end{equation}
Throughout this section and the next, \emph{sink} and \emph{source} always refer to the time orientation
displayed in \eqref{neg:chart}, which may reverse the original time of the vector field.
In each chart $R$ denotes the first velocity along the nullcline of the second and $m$ denotes the ordinate of
the enclosed equilibrium (the mark). The parameter $t$ in \eqref{neg:chart} is constant.
In flight comparisons $t_L,t_R$ denote durations and $t$ may denote elapsed flight time.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning in the sink comparisons\\
\midrule
$P(Y)$ & Forward return in the section coordinate $Y$\\
$P=2a-1$ & Reference chart of Lemma~\ref{neg:unit}\\
$P_{\rm pole}(w)$ & Pole term in the negative-index curvature test\\
$\Pi=1-\beta/\theta,\ P_\beta=1-\theta/\beta$ & Residue tests in the original chart\\
$P_a=2a-1,\ P_h=2h+3$ & Scalars of the two oblique charts in Lemma~\ref{neg:sinkind}\\
\bottomrule
\end{tabular}
\end{center}

The two wings exchange roles when the mark moves across the damping zero.
In both panels the clock of Lemma~\ref{neg:profiletest} runs forward below $A$
and backward above it. The wing containing the mark $m$ is the interior one.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \dx/\name/\pt/\leftname/\rightname in {
 0/Sink/1.4/Interior/Exterior,7.45/Source/4.6/Exterior/Interior}{
 \begin{scope}[xshift=\dx cm]
 \node[ink,font=\small\bfseries] at (3,1.05) {\name};
 \draw[-{Latex},ink] (0,0) -- (6.2,0) node[right] {$y$};
 \foreach \x/\lab in {0/0,3/A} {
  \draw[ink] (\x,.09)--(\x,-.09) node[below] {$\lab$};
 }
 \fill[accent] (\pt,0) circle (2pt) node[below=3pt] {$m$};
 \node[ink] at (1.4,.43) {\leftname\ $W_L$};
 \node[ink] at (4.6,.43) {\rightname\ $W_R$};
 \end{scope}}
\end{tikzpicture}
\end{center}

\subsection{Choosing the horizontal direction and physical profiles}

\begin{lemma}[Choice of chart]\label{neg:direction}
Suppose that the angular cubic of a planar quadratic vector field has three simple real directions,
$H=\det DQ$ is negative definite or indefinite, and a nest contains a nonempty finite selection of hyperbolic
cycles. After arbitrarily small perturbations retaining the selection and making the mark strong,
either the selected count is at most two or the nest lies in $y>0$ in \eqref{neg:chart} with $A,C>0$ and
$\theta>0$. For negative-definite $H$ one has $-1/2<q<0$; for indefinite $H$ one has $0<q<1$.
The chart may reverse the original time. In the displayed time, a source has $m>A$ and $\alpha<0$,
whereas a sink has $m<A$ and $\alpha>0$, where $m$ is the marked ordinate.

For indefinite $H$, the angular choice itself requires no orbit hypothesis: at exactly one of the three angular
zeros the angle of $Q(v)$ relative to $v$ has positive derivative with respect to the angle of $v$,
and placing this direction horizontal in units giving $\dot y=xy+g$ yields $0<q<1$ and positive $y^2$-coefficient
in $\dot x$.
\end{lemma}

\begin{proof}
\proofstep{1}{Choosing a direction from the homogeneous part}
Let $Q$ be the homogeneous quadratic part, $H=\det DQ$, and $v=(\cos u,\sin u)$.
The two components of $Q$ have no common real zero away from the origin: otherwise they would share a real linear
factor $\ell$, and writing $Q(z)=\ell(z)Mz$ gives $H(z)=2\det(M)\ell(z)^2$,
which cannot be negative definite or indefinite. By homogeneity, the derivative of $\arg Q(v)$ with respect to
$u$ is $H(v)/(2|Q(v)|^2)$. As $v$ completes a half-turn, $Q(v)$ traces an ellipse or a line segment.
For indefinite $H$, the angle derivative takes both signs, so the image cannot wind around the origin (a
nondegenerate ellipse enclosing the origin crosses every ray once and transversally because its tangent lines
avoid the interior). Thus the relative angle $\arg Q(v)-u$ changes by $-\pi$ over a half-turn.
Of its three simple crossings of $0\bmod\pi$, the number of upward crossings minus the number of downward
crossings is $-1$, so exactly one crossing is upward. We select that direction. For negative-definite $H$,
all three crossings are downward; we select a direction of smallest index,
where the index at a crossing is defined as minus the reciprocal of the derivative of the relative angle.
This derivative is invariant under linear coordinate changes by conjugacy of the induced projective maps at their
fixed points.

Rotate coordinates so that the chosen direction is horizontal. In the second velocity,
the quadratic term has the form $y(sx+vy)$, with $s\ne 0$ because the projective image map has nonzero derivative
at the horizontal direction. Replacing the first coordinate by $sx+vy$ turns this quadratic term into $xy$,
and translating both coordinates removes the linear terms in $\dot y$. This brings the field to
\begin{equation}\label{neg:raw}
  \dot x = qx^2+(d+By)x+C_0y^2+ey+j, \qquad \dot y = xy+g.
\end{equation}
Here $H=2(qx^2-C_0y^2)$ and the relative-angle derivative at the horizontal direction is $1/q-1$.
In both signatures $C_0>0$; in the indefinite case $0<q<1$ (and this construction uses only $Q$,
proving the final orbit-independent statement of the lemma), whereas in the negative-definite case $q<0$.

Writing $k=1-q$, the other two real directions have slopes $x/y=r$ and $x/y=-s$ with $r,s>0$, $B=k(r-s)$,
and $C_0=krs$. In the projective coordinate $u=x/y$, the map induced by $Q$ is $u\mapsto qu+B+C_0/u$; subtracting
$1$ from its derivative at each fixed point gives the relative-angle derivative there.
The three indices in the order horizontal, $r$, $-s$ are therefore
\[
  -\frac{q}{k}, \qquad \frac{r}{k(r+s)}, \qquad \frac{s}{k(r+s)}.
\]
When $q<0$, minimality of the horizontal index gives $-q(r+s)\le\min(r,s)$,
hence $-q\le 1/2$ and $|r-s|\le (1+2q)(r+s)$. Both inequalities hold automatically when $q>0$.
Equality $q=-1/2$ would force $B=0$ and constant divergence, whose integral over any periodic disk vanishes; the
divergence would then vanish identically and every periodic orbit would have multiplier $1$,
contradicting hyperbolicity. Thus $-1/2<q<1$ and $q\ne 0$. With $t=(1+2q)^{-1}$ and $\gamma=q(1+q)t^2$, we compute
\[
  C_0 + \frac{\gamma B^2}{k} = \frac{k}{4}\bigl[(r+s)^2 - t^2(r-s)^2\bigr] \ge 0.
\]

\proofstep{2}{Normalizing an occupied chart}
We arrange by arbitrarily small perturbations that $Bg\ne 0$ and the trace at the mark is nonzero,
while retaining the hyperbolic selection. First, for negative-definite $H$,
any ties among the three indices can be broken by adding $\ell(z)z$ to $Q(z)$ for a small linear form $\ell$: at
each fixed direction $v$, the index equals
\[
  -\frac{v\cdot Q(v)}{\partial_u\det(v,Q(v))},
\]
whose nonzero denominator is unchanged by adding $\ell(z)z$, while the numerators vary independently at any two
distinct directions. Thus index ties lie on finitely many lines in the two coefficients of $\ell$.
After separating the indices and choosing the unique smallest index, the strict choice persists under further
small perturbations. Once the horizontal direction is fixed, the coefficients of \eqref{neg:raw} are locally
free; in particular we may make $B$ and $g$ nonzero, and a linear perturbation vanishing at the mark makes its
trace nonzero.

By Lemma~\ref{geom:disk}, the periodic disk avoids the line $y=0$. Reflecting $y$ if needed puts the disk in
$y>0$, and then negating $x$ and reversing time together if needed makes $g>0$.
On every interior horizontal chord of fixed ordinate $y$, the two values of $\dot y$ have opposite signs,
so the disk contains $(-g/y,y)$. Letting $m$ be the marked ordinate, Lemma~\ref{geom:mechlemma} shows that
$R(y)=\dot x|_{x=-g/y}$ has the strict sign of $m-y$ on the projection away from $m$,
with $-mR_y(m)>0$ equal to the Jacobian determinant at the unique equilibrium in the disk.

Relative to the density $y^{-1-2q}$, the reduced divergence is $\varphi(y)=d+By-(1+2q)g/y$.
By the divergence theorem it takes both signs on every periodic disk, and its value at $m$ is the trace of the mark.
\begin{itemize}
  \item If $B<0$, then $y\varphi(y)$ is negative at $y=0$ and as $y\to+\infty$,
  so its sign change yields two simple positive zeros. Let $h$ be the smaller zero. Dividing $y$ by $h$,
  dividing $x$ by $|B|h$, and multiplying time by $|B|h$ brings the field to \eqref{two:units} with coefficient
  $L=\gamma+kC_0/B^2\ge 0$ by Step~1. Since the mark is strong and $-1/2<q<1$, $q\ne 0$,
  Proposition~\ref{two:positive} bounds the count by at most two cycles.
  \item If $B>0$, then $\varphi$ has two simple zeros of opposite sign. Let $-h<0$ be the negative zero.
  Dividing $y$ by $h$, dividing $x$ by $Bh$, and multiplying time by $Bh$ yields \eqref{neg:chart} with
  $C=C_0/B^2>0$, $\theta=C+\gamma/k>0$, and damping zeros $-1$ and $A>0$.
  For $q>0$ both summands in $\theta$ are positive. For $q<0$ the horizontal index is
  now the unique minimum. Thus $-q(r+s)<\min(r,s)$ in Step~1, and the bound on
  $|r-s|$ there is strict. Dividing the last identity of Step~1 by $B^2$ gives
  strict positivity also in this case. In these units,
  \[
    \varphi(y) = \frac{(y-A)(1+y)}{y}, \qquad
    R(y) = Cy^2 + ey + j - At + \frac{(A-1)At}{y} + \frac{qA^2t^2}{y^2}.
  \]
\end{itemize}
In the second case every periodic disk in $y>0$ crosses $y=A$. Since $\varphi(m)$ is the trace at the mark and
$R(A)$ has the sign of $m-A$, a sink satisfies $m<A$ and $\alpha=-R(A)/(1+A)>0$,
whereas a source satisfies $m>A$ and $\alpha<0$.
\end{proof}

\begin{lemma}[Physical return and comparison of durations]\label{neg:profiletest}
In \eqref{neg:chart}, take $A>0$ and $q\notin\{-1,-1/2,0,1\}$. Here $F_y=-\varphi\xi_y$,
the opposite sign convention to that in Section~2. Define $\omega(y)=F(A)-F(y)$ with $\omega(A)=0$ and
\begin{align}
  \omega_y &= (y-A)(1+y)y^{k-3}, \qquad
  F(y) = -\frac{y^k}{k} + \frac{(1-A)y^{-q}}{q} - \frac{Ay^{-1-q}}{1+q}, \notag\\
  W &= -\frac{y^k R(y)}{(y-A)(1+y)}
    = -\gamma F + y^k\left[-\theta + \frac{\beta}{1+y} + \frac{\alpha}{y-A}\right].
  \label{neg:profiles}
\end{align}
Write $W_L$ and $W_R$ for $W$ expressed as a function of height $\omega>0$ on $0<y<A$ and $y>A$, respectively.
For every periodic orbit in $y>0$, these profiles define two ordinary flights with energy-return maps $M_L,M_R$
and durations $t_L,t_R$. In launch energy $Y$ on the descending section $y=A$,
the forward return near each periodic match is $P=M_R^{-1}\circ M_L$,
its displacement $D=P-\mathrm{id}$ has the sign and zero order of the energy difference $\mathcal
D_{LR}=M_L-M_R$, and at the match the log multiplier is $t_R-t_L$.

More generally, consider two flights with common section speeds, the exterior ending at a turn and the interior
ending at a turn or at an equal-speed cut. If $W_e-W_i$ starts positive and switches sign at most once
(downward), then $h_e>h_i$. Moreover, $t_e>t_i$ holds whenever there is no switch before $h_i$,
or whenever at a switch $c<h_i$ either $W_e'<1/4$ on $(c,h_e)$ or
\begin{equation}\label{neg:dilate}
  \frac{W_e(c+bv)}{b} < W_i(c+v), \qquad
  b = \frac{h_e-c}{h_i-c} > 1, \quad 0 < v < h_i-c.
\end{equation}
\end{lemma}

\begin{proof}
Since $\omega_y$ has the sign of $y-A$ on $y>0$, the height $\omega$ is strictly positive on both sides of $A$.
The partial-fraction decomposition in \eqref{neg:profiles} follows directly from the residues at $y=A$ and $y=-1$
together with the leading and trailing coefficients of $R(y)$. Setting $v=y^{-q}(x+At/y)$ and $\dd\xi/\dd
y=y^{-1-q}$, Lemma~\ref{geom:mechlemma} gives the mechanical system
\[
  \dot\xi = v, \qquad \dot v = y^{-q}R(y) + \varphi(y)v
\]
in physical time $t_{\mathrm{phys}}$. Because $\omega_y=\varphi\,\dd\xi/\dd y$,
introducing the clock $\dd s=-\varphi\,\dd t_{\mathrm{phys}}$ yields $\dd\omega/\dd s=-v$ and $\dd^2\omega/\dd
s^2+\dd\omega/\dd s+W=0$. This clock runs forward on $0<y<A$ and backward on $y>A$.
Since the ordinary planar divergence is $(1+2q)\dot y/y+\varphi$, integrating around a closed orbit yields the
physical log multiplier $t_R-t_L$. Throughout, a prime on a force denotes differentiation with respect to height
$\omega$.

The two inverse branches of $\omega(y)$ move outward from $A$, where $\omega$ has a nondegenerate minimum and the
positional force has at worst a simple pole. Regularity of the two section maps and their duration variations
therefore follows from Lemma~\ref{flight:regular}. Every periodic orbit crosses $y=A$ by zero divergence flux,
and the chord property of Lemma~\ref{geom:disk} yields two ordinary turns.
At a periodic match the launch speeds coincide across the two wings, as do the return speeds.
Since $v<0$ increases with $x$ on the descending section, $Y=v^2/2$ increases outwards.
On a common open launch interval $J$ about the match, Lemma~\ref{flight:energy} gives $M_j'(Y)=\exp(-t_j(Y))>0$.
Near the match $M_L(Y)\in M_R(J)$, so $P=M_R^{-1}\circ M_L$ is well defined and satisfies
\[
  \mathcal D_{LR}(Y) = D(Y)\int_0^1 M_R'\bigl(Y+uD(Y)\bigr)\,\dd u,
\]
with a strictly positive integral factor. In particular, $P''=t_{R,Y}-t_{L,Y}$ at any neutral match.

The general comparison statement follows from Lemmas~\ref{flight:area} and~\ref{flight:duration}.
Notice that \eqref{neg:dilate} is automatic whenever $W_e>0$ and $W_e(\omega)/(\omega-c)$ decreases strictly
through the exterior turn (in particular whenever $W_e(\omega)/\omega$ decreases),
because then $W_e(c+bv)/b<W_e(c+v)\le W_i(c+v)$ on $(0,h_i-c)$. It also holds if $W_e(c)>0$ and every subsequent
interior slope exceeds every subsequent exterior slope, as seen by differentiating $W_i(c+v)-W_e(c+bv)/b$ with
respect to $v$.
\end{proof}

By Lemma~\ref{geom:disk}, a continuous return map exists between any two orbits of a nest; consequently,
a common strict sign of the log multiplier for all orbits in a nest implies uniqueness.

\subsection{The reference slope for exponents below minus one half}

In the oblique-chart reductions of Lemmas~\ref{neg:sink} and~\ref{neg:sinkind} (and again in Part~III),
the quadratic exponent shifts into the range $-a<-1/2$ with two positive damping zeros.
The following standalone lemma handles this range directly; its proof is regular across $a=1$ and uses only
Lemmas~\ref{geom:mechlemma}, \ref{flight:area}, \ref{flight:duration}, and~\ref{two:width}.

\begin{lemma}[Reference slope]\label{neg:unit}
Consider the planar quadratic vector field
\[
  \dot x = -ax^2+(1+K-y)x+C_*y^2+e_*y+j_*, \qquad
  \dot y = xy - \frac{K}{P}, \qquad a > \frac{1}{2}, \quad P = 2a-1, \quad K > 1.
\]
Write $R(y)=\dot x|_{x=K/(Py)}$, $p_1=1+a$, and $\gamma_1=a(a-1)/P^2$, and assume
\[
  L = C_* + \frac{\gamma_1}{p_1} > 0, \qquad
  U = \frac{R(1)}{K-1} > 0, \qquad V = -\frac{R(K)}{K-1} > 0.
\]
Suppose that the mark lies strictly between the two damping zeros $1$ and $K$.
Then every active lower pair gives a strictly negative contribution to the log multiplier,
including the case of a cut at equal speeds, and the lower exterior force slope is strictly negative up to the
first restoring zero. Writing $F_y=(y-1)(y-K)y^{a-2}$, take heights $F(1)-F(y)$ for the lower pair and
$F(y)-F(K)$ for the upper pair. In either pair the force slope in height is
\begin{equation}\label{neg:unitslope}
  W' = \gamma_1 - \frac{y^2}{(y-1)(y-K)}\bigl[p_1 L + U B_1 + V B_K\bigr], \qquad
  B_s = \frac{p_1 s - ay}{(y-s)^2}.
\end{equation}

At equal upper heights $1<l<K<n$, set
\[
  T_s = \frac{n^{p_1}/(n-s) - l^{p_1}/(l-s)}{n^{p_1}-l^{p_1}}, \qquad
  b = \frac{1}{K-1}, \qquad s_0(z) = \frac{z(a-z)}{p_1}.
\]
Then $l/(l-1)+n/(n-1)>2(1+b)$, and $T_K>1/(n-K)$ decreases strictly in height.
The upper interior minus exterior force starts negative; at any zero of this gap with nonpositive derivative,
\begin{equation}\label{neg:unitbound}
  \begin{gathered}
    b < \frac{P}{5}, \qquad T_1 > s_0(b) > 0, \qquad n-K < \frac{K}{a-b}, \\
    \Delta = L - U s_0(b) > 0, \qquad V < \frac{K\Delta}{a-b}.
  \end{gathered}
\end{equation}
In particular, all upper gap zeros cross strictly upward whenever $b\ge P/5$.
\end{lemma}

\begin{proof}
\proofstep{1}{Mechanical profiles and regularity at $a=1$}
Apply Lemma~\ref{geom:mechlemma} on $y>0$. In the displayed time $t$ we have
\[
  \xi_y = y^{a-1}, \qquad v = \dot\xi = y^a\left(x - \frac{K}{Py}\right), \qquad
  \dot v = \varphi v + y^a R, \qquad \varphi = -\frac{(y-1)(y-K)}{y}.
\]
On the visited projection, $y^a R$ points toward the mark. Since $F_y=-\varphi\xi_y$,
we introduce the clock $\dd s=-\varphi\,\dd t$ on each open wing; it runs forward on the exterior wings ($y<1$
and $y>K$) and backward on the interior ($1<y<K$). For the lower pair, $\omega=F(1)-F(y)$ gives $\omega_s=-v$,
while for the upper pair, $\omega=F(y)-F(K)$ gives $\omega_s=v$. In both pairs,
$\omega_{ss}+\omega_s+W=0$ with $W=G_*$ on both wings of the lower pair and $W=-G_*$ on both wings of the upper
pair, where $G_*=-y^a R/\varphi$.

Partial fractions yield
\[
  G_* = \frac{y^{p_1}R(y)}{(y-1)(y-K)} = -\gamma_1 F + J + \mathrm{const}, \qquad
  J = y^{p_1}\left[L - \frac{U}{y-1} - \frac{V}{y-K}\right].
\]
Indeed, the residues of $R(y)/[(y-1)(y-K)]$ at $y=1$ and $y=K$ are $-U$ and $-V$,
and the remaining rational terms satisfy
\[
  G_* - J = y^{p_1}\left[-\frac{\gamma_1}{p_1} + \frac{(a-1)(1+K)}{P^2 y} - \frac{aK}{P^2 y^2}\right].
\]
Direct differentiation gives $(G_*-J)_y=-\gamma_1 F_y$ for all $a>1/2$, including at $a=1$,
where $G_*-J=-K$ is constant and $\gamma_1=0$. In both pairs $W'=-(G_*)_y/F_y$,
which gives \eqref{neg:unitslope}. In $(\xi,v)$-coordinates the divergence is $\varphi$, positive on $(1,K)$.
Lemma~\ref{two:width} guarantees at least one active damping root; when both are active we split the middle at
the equal-speed cut, and each active pair contributes its interior duration minus its exterior duration to the
log multiplier.

A turn landing exactly on the opposite damping zero also obeys the area and duration comparison tests: the
remaining height there is quadratic in position distance while the undivided speed vanishes to square-root order
because $R\ne 0$. Hence the two speeds vanish to order $1/4$ in remaining height,
their reciprocals are integrable, and the folded trajectory has continuous zero velocity at the turn,
so the energy comparison and convexity argument of Lemmas~\ref{flight:area} and~\ref{flight:duration} apply up to
and across it.

\proofstep{2}{Lower-pair sign and exterior slope}
For $0<y<1$, we have $J>0$ and $J_y>0$. On $1<y<K$, the bracket in $J$ increases strictly with $y$. Consequently,
at any lower equal-height equality of forces, the interior $J$ is positive and increasing while the exterior $J$
decreases with height. The lower interior minus exterior gap therefore starts negative and can cross zero only
upward. Moreover, the exterior slope \eqref{neg:unitslope} increases strictly in height on $0<y<1$ because the
positive prefactor $y^2/[(y-1)(y-K)]$ and both positive terms $B_1,B_K$ increase with $y<1$.
Since $R(y)\sim -aK^2/(P^2 y^2)$ as $y\to 0^+$, the exterior force becomes negative near $y=0$; because its slope
increases strictly with height, that slope must stay strictly negative on the entire restoring interval from the
pole at $y=1$ through the first restoring zero (otherwise the force could never turn negative).
Lemma~\ref{flight:duration} therefore gives a strictly negative contribution from every active lower pair.

\proofstep{3}{Upper-pair shell mean and bounds \eqref{neg:unitbound}}
At equal upper heights $1<l<K<n$, the upper interior minus exterior gap divided by $n^{p_1}-l^{p_1}>0$ equals
$L-U T_1-V T_K$. Dividing numerator and denominator of $T_K$ by $n^{p_1}$ shows immediately that $T_K>1/(n-K)$
and that $T_K$ decreases strictly as height increases. A gap zero with nonpositive derivative therefore requires
$T_1'>0$.

Introduce $z=1/(y-1)$ and write the equal-height positions $n>K>l>1$ as $z(n)=b-X$ and $z(l)=b+Y$ with $0<X<b$
and $Y>0$. The height derivative in $z$ is $(z-b)w(z)/b$, where $w(z)=z^{-a-2}(1+z)^{a-2}$ is strictly decreasing
on $z>0$. Equal upper heights mean
\[
  \int_0^X u w(b-u)\,\dd u = \int_0^Y u w(b+u)\,\dd u.
\]
Strict decrease of $w$ implies $Y>X$, which rearranges to $l/(l-1)+n/(n-1)>2(1+b)$. Moreover,
the common integral is strictly less than $\tfrac{1}{2}X^2 w(b-X)$ and strictly greater than $\tfrac{1}{2}Y^2
w(b+Y)$; differentiating the equality gives $\dd Y/\dd X > Y/X$, so $Y-X$ and $XY$ both increase strictly with $X$.

Differentiating $y^{p_1}/(y-1)$ with respect to $y^{p_1}$ shows that $T_1$ is the weighted mean of $s_0(z)$
against the positive measure $(1+z)^2 w(z)\,\dd z$ over $[b-X,b+Y]$. As height increases,
the two added infinitesimal shells at $b-X$ and $b+Y$ carry relative weights $Y(1+b-X)^2$ and $X(1+b+Y)^2$.
Their shell mean minus $s_0(b)$ equals
\begin{multline}\label{neg:shell}
  \frac{XY}{p_1\bigl[(1+b)^2+XY\bigr]}
  \Bigl[(1+b)(P-5b) + (a-2-4b)(Y-X) \\
    - (Y-X)^2 - XY\Bigr].
\end{multline}
This shell excess decreases strictly whenever it is nonpositive. Indeed, set $u=a-2-4b$. If $u>0$ and $Y-X\le u$,
then $a>2+4b$ and $X<b$ yield
\[
  (1+b)(P-5b) + (Y-X)(u-(Y-X)) - XY > (1+b)(P-5b) - b(b+u) > 0.
\]
For $Y-X>u$ (and automatically for all $Y>X$ when $u\le 0$), the bracket in \eqref{neg:shell} decreases strictly
because $Y-X$ and $XY$ increase strictly.

If $b\ge P/5$, the shell excess \eqref{neg:shell} is nonpositive at $X=0$ and strictly negative for all $X>0$,
so $T_1$ decreases strictly everywhere. Otherwise ($b<P/5$), whenever $T_1\le s_0(b)$ the shell mean must already
have dropped below $s_0(b)$ and hence below $T_1$, forcing $T_1'<0$. Consequently,
$T_1'>0$ implies $b<P/5$ and $T_1>s_0(b)>0$. Since $T_1<1/(n-1)$, we deduce $n-K<1/s_0(b)-1/b=K/(a-b)$.
Substituting $T_1>s_0(b)$ and $T_K>1/(n-K)>(a-b)/K$ into $L-U T_1-V T_K=0$ yields $\Delta=L-U s_0(b)>0$ and
$V<K\Delta/(a-b)$, establishing \eqref{neg:unitbound}.
\certref{cert_10_indef_sinks.py}{verify_unit_shell_and_slope_identities}
  {The two values of $s_0$ at $b-X,b+Y$ with weights $Y(1+b-X)^2,X(1+b+Y)^2$.}
  {The weighted mean minus $s_0(b)$ factors as in \eqref{neg:shell}.}
\end{proof}

\subsection{Negative-definite determinant at a sink}

\begin{lemma}[Negative-index sink]\label{neg:sink}
Consider \eqref{neg:chart} with $-1/2<q<0$, $A,C>0$, $\theta\ge 0$, and a strong sink in $y>0$.
Four hyperbolic periodic orbits cannot surround this sink. In fact, the existence of two distinct periodic orbits
around the sink already requires $\theta>0$, $\beta>0$, $A>2(2-q)t$, and $\beta+\alpha<k\theta(1+A)^2/(k-qA)$.
\end{lemma}

\begin{proof}
Steps~1--2 bound the residues and give an oblique chart. Step~3 settles the
case of opposite roots. In the other case, Step~4 gives bounds at the upper
root, Step~5 compares the two powers, and Step~6 counts orbits reaching
either root. Step~7 verifies the polynomial signs used in Step~5.

\proofstep{1}{Bounds on the residues}
Use the profiles of Lemma~\ref{neg:profiletest}, setting $S(y)=y^k$, $J(y)=S(y)/(1+y)$, and $\psi(y)=S(y)/(y-A)$.
For equal-height positions $0<l<A<n$, define
\[
  \mathcal J = \frac{J(n)-J(l)}{S(n)-S(l)}, \qquad
  \mathcal T = \frac{\psi(n)-\psi(l)}{S(n)-S(l)}, \qquad
  \mathcal B = -\theta + \beta\mathcal J + \alpha\mathcal T.
\]
The right minus left force has the sign of $\mathcal B$, which starts positive near $\omega=0$ since $\alpha>0$.
Both divided differences $\mathcal J$ and $\mathcal T$ are positive. Dividing numerator and denominator of
$\mathcal T$ by $S(n)$ shows that $\mathcal T$ decreases strictly as $n$ increases or $l$ decreases. Likewise,
$\mathcal J/\mathcal T$ increases strictly in both motions because, after dividing by $J(n)$,
its numerator and denominator are
\[
  1 - \frac{J(l)}{J(n)}, \qquad
  \frac{1+n}{n-A} + \frac{J(l)}{J(n)}\frac{1+l}{A-l},
\]
and $J$ increases strictly while $J_S=(k+(k-1)y)/(k(1+y)^2)$ decreases strictly ($k=1-q>1$).

If $\beta\le 0$, then $\mathcal B/\mathcal T$ decreases strictly unless $\theta=\beta=0$; if $\beta>0,\theta=0$
or $\theta=\beta=0$, then $\mathcal B>0$ everywhere. Wherever $\mathcal B\le 0$,
the nonlinear right force decreases strictly with $n$: for $\beta>0$,
fixing $l$ and differentiating $[S(n)-S(l)]\mathcal B$ in $n$ uses $\partial_n\mathcal J<0$ (by strict concavity
of $J$ in $S$) and $\partial_n\mathcal T<0$; for $\beta\le 0$, the derivative in $S(n)$ is $-\theta+\beta
J_S(n)+\alpha\psi_S(n)$, which is immediate if $\psi_S(n)\le 0$, while if $\psi_S(n)>0$ we substitute
$\alpha\le(\theta-\beta\mathcal J)/\mathcal T$ together with $\psi_S(n)<\mathcal T$ and $\psi_S(n)\mathcal
J/\mathcal T<J_S(n)$ (from the two strict partial-derivative signs). Adding the affine slope $\gamma<0$
strengthens the decrease.

If every zero of $\mathcal B$ crosses strictly downward, then Lemma~\ref{flight:duration} shows that every orbit
repels (both height ranges extend to infinity, so after a switch we may test the right slope through its turn
even if the paired left position has passed its turn, since the algebraic derivative check above uses no
restoring sign on the left). Because two nested orbits cannot both repel without an intervening nonrepelling
return, two distinct periodic orbits require $\beta>0$, $\theta>0$, and a zero of $\mathcal B$ with $\mathcal
B'\ge 0$. At that zero $\mathcal J'>0$, so Lemma~\ref{ext:mean} yields $p>2(1+k)/5$ and $\mathcal J\ge f(p)$,
where $f(z)=(1-z)(k-z)/k$. Since $\mathcal J<1/(1+n)$ and $\mathcal T>1/(n-A)$, we obtain
\[
  n-A < \frac{1}{f(p)} - 1 - A = \frac{A}{k-p}, \qquad
  \alpha < \frac{A}{k-p}\bigl[\theta - \beta f(p)\bigr].
\]
Setting $h=-q\in(0,1/2)$, these bounds imply
\begin{equation}\label{neg:smallbound}
  A > 2(2+h)t, \qquad
  \beta + \alpha < M := \frac{k\theta(1+A)^2}{k+hA},
\end{equation}
because $\alpha<A(M-\beta)/[k(1+A)]$. This proves the necessary conditions for two distinct orbits.

\proofstep{2}{The oblique chart and its damping roots}
Now suppose that four hyperbolic orbits surround the sink. We record the following oblique change of coordinates
in general form so that it also applies for $q>0$ in the indefinite-sink reduction below whenever its determinant
$c$ is positive. Set $d=1-A$ and
\[
  r = \frac{1+\sqrt{1+4kC}}{2k}, \qquad c = (1-2q)r - 1, \qquad
  f = \frac{dr+e}{c}, \qquad a = \frac{r}{c}, \qquad P = 2a-1.
\]
Assuming $c>0$, define
\[
  X = qx - (kr-1)y + d + qf, \qquad Y = x - ry - f.
\]
The Jacobian determinant of $(x,y)\mapsto(X,Y)$ is $c>0$, and direct substitution yields
\begin{align}
  \dot X &= -aX^2 + (d_1+BY)X + C_1Y^2 + e_1Y + j_1, \qquad
  \dot Y = XY + G, \notag\\
  B &= 1+q+2aq, \qquad C_1 = -q(1+aq), \notag\\
  d_1 &= 2ad + (1+4aq)f, \qquad G = f(d+qf) + j - rAt.
  \label{neg:transform}
\end{align}
Along the ordinary divergence line $x=-t(d+y)$, we have
\begin{equation}\label{neg:line}
  Y = -td - f - (r+t)y, \qquad
  P\dot Y = BY^2 + d_1Y + PG, \qquad
  \dot y = -t(y-A)(1+y).
\end{equation}
Because $c>0$ preserves the sense of rotation, the periodic disk lies in $Y>0$: by Lemma~\ref{geom:disk} it
avoids $Y=0$, and on any horizontal chord the difference of $\dot Y$ between the right and left endpoints equals
$Y$ times the chord length, so the sign of $Y$ matches the sense of rotation. When $\alpha,\beta>0$,
the values of $\dot Y$ at $y=A$ and $y=-1$ are $R(A)<0$ and $R(-1)>0$, with $y=A$ interior by the chord property.
Whenever $B,P>0$, the larger new damping zero therefore lies between $Y(A)>0$ and $Y(-1)$,
and the smaller lies below $Y(A)$; both roots are simple. On the divergence line,
the smaller root corresponds to an old ordinate above $A$ and the larger to an old ordinate in $(-1,A)$.
At either root, $XY+G=0$ and $\dot X=-c\dot y$, so the restoring values at the smaller and larger nonzero roots
are positive and negative, respectively.

Returning to $q=-h<0$, the inequality $\theta>0$ gives $r>(1-h)t/k$ and $r>1/k$. Hence $c>0$, $a>1/2$,
$cB=k(1-2h)r-(1-h)>0$, and $c(1-ah)=kr-1>0$. Set
\[
  p_1 = 1+a, \qquad \gamma_1 = \frac{a(a-1)}{P^2}, \qquad
  C_* = \frac{C_1}{B^2}, \qquad L = C_* + \frac{\gamma_1}{p_1}.
\]
We have $C_*>0$ and $L>0$, since $4(p_1C_1+\gamma_1B^2)=k^2-B^2/P^2$ and $kP-B=2/c$. Furthermore,
$e=[C+(1+q)t^2]d-\beta-\alpha<0$, so $f<0$. If $4ah\le 1$, then $d_1=2ad+(1-4ah)f<0$ immediately; if $4ah>1$,
replacing $\beta+\alpha$ by its upper bound $M$ from \eqref{neg:smallbound} increases $d_1$ to
\[
  \frac{[A(1-2h)r-1]Bt^2}{(k+hA)c}\Bigl[-A(1-2h)c + (4h^2+4h-3)r - 2h - 1\Bigr] < 0,
\]
using \eqref{neg:smallbound}. If $G=0$, decreasing $j$ slightly changes $G$ at rate $1$ and moves us into $G<0$
while preserving the strict inequalities and the four hyperbolic orbits.

\proofstep{3}{Opposite roots in the new chart ($G<0$)}
If $G<0$, normalize the two opposite damping zeros to $-1$ and $A_1>0$ and the mixed coefficient to $1$,
keeping positive time. Because $d_1<0$, we have $A_1>1$, and negative trace places the mark below $A_1$.
The exponent $q$ in~\eqref{neg:chart} is now $-a<-1/2$.
Provided $a\ne 1$, formula \eqref{neg:profiles} holds with $k=p_1$, $\gamma=\gamma_1$, $\theta=L$,
and positive residues by Step~2. Varying $C$ slightly if necessary avoids $a=1$,
since $r$ increases strictly with $C$ and $\dd a/\dd r=-1/c^2$; this perturbation (like avoiding $G=0$ above) is
performed on the open set where $\theta>0$ and four hyperbolic orbits persist.

On the common height range, the divided difference $\mathcal J$ for $J(y)=y^{p_1}/(1+y)$ decreases strictly.
Indeed, at any tested pair $d_0=\mathcal J\in(0,1)$ (as $0<J_{y^{p_1}}<1$),
the endpoints share the value of $J-d_0y^{p_1}$. Applying Lemma~\ref{ext:pair} with $k=p_1$, $b+c=1+p_1$,
$bc=p_1(1-d_0)$, and $b<1<c$ gives $c>p_1>3/2$, hence $b<2c/3$. By the second assertion of Lemma~\ref{ext:pair},
equality forces $A_1/(1+A_1)<b$, and the first assertion yields $(n^{p_1}-l^{p_1})\mathcal J'<0$.
Since $\mathcal T$ also decreases, the force gap crosses only downward.

The restoring quartic $y^2R(y)$ in the new units has roots $-v,m_-,m,m_+$ with $v>0$ and $0<m_-<m<A_1<m_+$,
by its negative constant term, positive leading coefficient, the simple restoring zero at $m$
(Lemma~\ref{geom:mechlemma}), and the strict restoring sign at $A_1$ (Step~2). On the exterior $y>A_1>1$,
the positive force divided by height is proportional to
\[
  \frac{y\omega_y}{\omega}\cdot\frac{y+v}{(1+y)^2}\cdot\frac{y-m_-}{y-A_1}\cdot\frac{y-m}{y-A_1}\cdot(m_+-y).
\]
All factors are positive on the visited projection and the last four decrease strictly. For the first factor,
the derivative of $\log(y\omega_y)$ in $\log y$ is $a-1+y/(1+y)+y/(y-A_1)$,
which decreases strictly since $A_1>1$; its weighted mean over $[\log A_1,\log y]$ against $y\omega_y$ is
$y\omega_y/\omega$, which therefore decreases strictly as well. This decrease holds through the exterior turn
even if the left wing has smaller maximum height, so \eqref{neg:dilate} yields strict repulsion and uniqueness.

\proofstep{4}{Two positive roots in the new chart ($G>0$)}
If $G>0$, negate $X$ and reverse time, normalize the smaller damping zero to $1$ and the mixed coefficient to
$-1$, and denote the larger damping zero by $K>1$. The mark now repels between $1$ and $K$,
and all hypotheses of Lemma~\ref{neg:unit} hold with $C_*>0$. The restoring quartic has simple roots
$-v,m_-,m,m_+$ satisfying $v>0$ and $0<m_-<1<m<K<m_+$ by its signs at $0$, $1$, $K$, and $+\infty$.
On the positive part of the upper exterior ($y>K$), the force divided by height is proportional to
\[
  \frac{y\omega_y}{\omega}\cdot\frac{y+v}{y-1}\cdot\frac{y-m_-}{y-1}\cdot\frac{y-m}{y-K}\cdot\frac{m_+-y}{y-K}.
\]
Every factor decreases strictly (for the first, apply the same weighted-mean argument with logarithmic derivative
$a-1+y/(y-1)+y/(y-K)$). If every zero of the upper interior minus exterior gap had strictly positive derivative,
there would be at most one switch, and \eqref{neg:dilate} together with the lower-pair sign of
Lemma~\ref{neg:unit} would give strict attraction and uniqueness. Otherwise Lemma~\ref{neg:unit} supplies
\eqref{neg:unitbound} at a gap zero; in particular, $b<P/5$, $\Delta>0$,
and $V<K\Delta/(a-b)$ hold globally for the field.

\proofstep{5}{Curvature of the two powers}
Assume \eqref{neg:unitbound} and denote the upper exterior and interior forces by $W_e$ and $W_i$.
With $z=1/(y-1)$, the slope formula \eqref{neg:unitslope} becomes
\begin{align}
  \gamma_1 - W' &= b\bigl[U D_0 + p_1\Delta T + b V M_0\bigr], \notag\\
  D_0 &= (1+z)^2(a-b-z), \qquad T = \frac{(1+z)^2}{b-z}, \notag\\
  M_0 &= \frac{(1+z)^2 z\bigl[(p_1+b)z - ab\bigr]}{(b-z)^3}.
  \label{neg:cubicforce}
\end{align}
Because $bV<(1+b)\Delta/(a-b)$, the right-hand side is a strictly positive linear combination of $D_0$, $T$,
and $N:=p_1(a-b)T+(1+b)M_0$.

Define
\[
  H = \frac{1}{z-b} - \frac{a+2}{z} + \frac{a-2}{1+z}, \qquad
  \mathcal L f = f_{zz} - H f_z = \omega_z^2 f'', \qquad
  \mathcal P(f) = 3f\,\mathcal L f - 5 f_z^2.
\]
On $0<z<b$, the exact polynomial tests of Step~7 prove that for $f\in\{D_0,T,N\}$,
\begin{equation}\label{neg:powertest}
  f_z > 0, \qquad \mathcal P\bigl(f - f(0)/9\bigr) > 0.
\end{equation}
All three functions are positive at $z=0$, where $\gamma_1-W_e'=p_1L$, so $W_e'<-p_1C_*<0$ and $W_e''>0$.
Setting $d_*=2/9$, we have $d_*-\gamma_1+p_1L/9=(2-8\gamma_1+p_1C_*)/9>0$ because $\gamma_1<1/4$.
Hence $d_*-W_e'$ is a positive linear combination of the three shifted functions $f-f(0)/9$ and a positive
constant. Since $\mathcal P(f)/f$ is positively homogeneous of degree~$1$ and superadditive on positive functions
by Cauchy's inequality, $(d_*-W_e')^{-2/3}$ is strictly concave in height,
and this strict concavity persists under multiplying $W_e$ by any constant in $(0,1]$ and adding any constant.

On the interior $z>b$, put $u=z-b>0$ and write $\gamma_1-W_i'=bUZ$, where
\[
  Z = (1+z)^2 Y, \qquad
  Y = a - 2b - u - \sum_{j=1}^3 \frac{c_j}{u^j}, \qquad c_j > 0.
\]
The strict positivity of $c_1,c_2,c_3$ follows by expanding $(u+b)[(p_1+b)u+b(1+b)]$ in \eqref{neg:cubicforce}.
If $Z\le 0$ throughout the interior, then $W_i'\ge\gamma_1>W_e'$, so every upper gap zero crosses strictly upward
and every orbit attracts strictly. Otherwise $Y$ is strictly concave, tends to $-\infty$ at both ends,
and is positive on a single bounded interval. On that interval $Z$ has a unique nondegenerate maximum,
since at any stationary point $Z_{zz}=2Y+4(1+z)Y_z+(1+z)^2Y_{zz}<0$. Strictly past this maximum,
$Z_z<0$ and $Z_{zz}<0$ (on the descending positive part $Y_z<-2Y/(1+z)$, and thereafter $Y\le 0$ and $Y_z<0$).

In fact $\mathcal L Z<0$ on the entire descending branch past the maximum. This is immediate where $H\le 0$.
Where $H>0$, we have $1/u>(a+2+4z)/[z(1+z)]>2/(1+z)$, so each function $(1+z)^2/u^j$ ($j=1,2,3$) decreases and
has positive second $z$-derivative, whence $\mathcal L((1+z)^2/u^j)>0$. The remaining term in $Z$ is $D_0$,
which satisfies $D_{0,z}<0$ since $Z_z<0$ and the subtracted terms are decreasing. Thus $z>(2a-2b-1)/3$; Step~7 verifies $\mathcal L D_0<0$ on this ray.
Therefore $W_i'$ increases and is strictly convex in height past its unique minimum,
and in particular $(d_*-W_i')^{-2/3}$ is strictly convex wherever $W_i'<d_*$ on that branch.

Before the maximum of $Z$, the slope $W_i'$ decreases strictly wherever $Y\ge 0$.
Where $Y<0$ and $\gamma_1\ge 0$, we have $W_i'>\gamma_1\ge 0$. When $\gamma_1<0$ (so $a<1$),
we also have $Z_z>0$ before the first zero of $Y$: here $u<r_0:=a-2b<1$; for $u\le r_0/2$ we have
$Y+uY_z=r_0-2u+\sum_{j=1}^3(j-1)c_j/u^j>0$ and $1/u>2/(1+z)$, while for $u>r_0/2$ the first zero of $Y$ lies at
distance less than $r_0/2<1/2$ from $u$, so concavity yields $Y_z>-2Y$.

\proofstep{6}{Counting orbits reaching either damping root}
By Step~5, $W_i'<0$ on at most one open interval. If that interval is empty,
or if the unique interior restoring zero at the mark lies after it, then $W_i$ increases on its positive part
while $W_e$ is positive and decreasing on its restoring interval (Lemma~\ref{geom:mechlemma} and Step~4); every
upper gap zero then crosses strictly upward, giving strict attraction and uniqueness.

In the remaining case, we track the full interior return from $y=K$, including any passage across $y=1$.
With $\xi_y=y^{a-1}$ and $\varphi=-(y-1)(y-K)/y$, set $x=\xi(K)-\xi(y)$ and reverse the time of
Lemma~\ref{neg:unit}. Then $\ddot x+f\dot x+g=0$ with $f=\varphi$, $g=y^a R$,
$\omega=\int_0^x f(s)\,\dd s=F(y)-F(K)$, and $W_i=g/f$ on $1<y<K$. At $w=F(m)-F(K)$,
the nonreal eigenvalues of Lemma~\ref{geom:disk} give
\[
  W_i'(w) = \frac{g_x}{f^2} = -\frac{mR_y(m)}{\varphi(m)^2} > \frac{1}{4},
\]
so $w$ lies strictly outside the closed interval where $W_i'$ drops below $0$ and returns to $0$.
Thus $w$ lies strictly before that interval, and $W_i$ stays positive from its local maximum onward.

Apply Theorem~\ref{cub:continuation} with comparison level $\gamma=0$ (distinct from $\gamma_1$).
The interior slope $W_i'$ has sign pattern $+,-,+$, with the first switch past the restoring zero; it decreases
strictly to a nondegenerate minimum on the negative interval and increases strictly thereafter,
and at that minimum the second height derivative of $W_i'$ is strictly positive.
The chain rule then gives strict convexity of $(2/9-W_i')^{-2/3}$ there too.
The exterior height extends to $+\infty$ and Step~5 verifies all three exterior hypotheses on $(0,\infty)$.
At $y=K$ the two forces have opposite poles analytic in $\sqrt\omega$ after multiplication by $\sqrt\omega$,
since $f$ vanishes simply and $g\ne 0$. At $x_H=\xi(K)-\xi(1)$ the interior height terminates at $H=F(1)-F(K)$ in
a positive pole where $f$ vanishes simply and $g>0$, so an undivided turn there is regular.
Every turn past $x_H$ has $m_-<y<1$ by Lemma~\ref{geom:disk}, where $f<0$, $g>0$, $\omega_2=F(1)-F(y)$,
and $g/(-f)=G_*$ has strictly negative slope in $\omega_2$ by Lemma~\ref{neg:unit}.
Launching at $y=K$ with $\dot\xi>0$, the exterior runs forward and the full interior backward from the same
speed; returning energies match precisely on periodic orbits, and distinct orbits give distinct regular launches.
Theorem~\ref{cub:continuation} bounds the upper-active orbits by three,
of which at most two reach or cross $y=1$. Any orbit for which only $y=1$ is active attracts strictly by
Lemma~\ref{neg:unit} (even if it touches $y=K$), and every orbit nested inside it is also lower-only.
Two nested attracting orbits would require an intervening non-attracting return
zero. Hence at most one orbit is active only at the lower root. If there is none,
the upper count is at most three. If there is one, every upper-active orbit
encloses it and crosses $y=1$, leaving at most two such orbits. Again the total
is at most three.

\proofstep{7}{Exact polynomial verification}
The algebraic chart identities of Step~2 and the slope decomposition \eqref{neg:cubicforce} of Step~5 (including
its direct rederivation from $J=y^{1+a}[L-U/(y-1)-V/(y-K)]$ at $(L,U,V)=(s_0(b),1,0)$, $(1/p_1,0,0)$,
and $(a-b,0,K)$) are verified symbolically. For the nine rational sign tests of \eqref{neg:powertest} and
$-\mathcal L D_0>0$, we parameterize the region $b<P/5$ by $b=s>0$ and $a=(1+5s+j)/2$ with $j>0$.
We substitute $z=st/(1+t)$ ($t>0$) for $D_0$ and $T$ in \eqref{neg:powertest}; we split $0<z<b$ for $N$ into the
two subintervals with a common closed endpoint
\[
  z = \frac{ba}{2(1+b)(1+t)+a} \quad \text{and} \quad
  z = \frac{ba(1+t)}{2(1+b)+a(1+t)}, \qquad t \ge 0;
\]
and for $-\mathcal L D_0>0$ we set $z=(2a-2b-1)/3+t$ with $t\ge 0$. In all nine tests,
every substitution denominator and domain factor is strictly positive on the stated domain,
including $t=0$ where allowed, and both the reduced numerator and denominator polynomials have strictly nonzero
coefficients of a common sign, including terms of degree zero in $t$ at every closed endpoint.
Exact cancellation matters at the open end $z=b$. For $N$, the leading pole
has order three and $H\sim-1/(b-z)$. In the power test the leading coefficient
is proportional to $3(12+3)-5\cdot 3^2=0$. The lower powers decide the sign.
\certref{cert_10_indef_sinks.py}{verify_oblique_chart_identities, verify_unit_shell_and_slope_identities,
verify_power_concavity_signs}
  {The oblique substitution in Step~2, the slope in \eqref{neg:unitslope} and the substitutions of Step~7 with
  $0<5b<2a-1$.}
  {The chart identities and \eqref{neg:cubicforce} hold. The nine sign checks give \eqref{neg:powertest} and
  $-\mathcal L D_0>0$ on the indicated intervals, including their closed endpoints.}
\end{proof}

\subsection{Synchronized speeds and negative-index source profiles}

The next three lemmas prepare the neutral-flight synchronization and negative-index curvature bounds used for
sources in Section~\ref{sec:indef_sources}. For a strong source in \eqref{neg:chart},
set $I=W_R$ and $E=W_L$; then on the projection of any periodic orbit $E>0$ on the left wing,
$I$ is positive past the mark, and their opposite section poles at $\omega=0$ have order $\omega^{-1/2}$.

\begin{lemma}[Last equality of speeds]\label{neg:last}
Synchronize two such flights $I=W_R$ and $E=W_L$ at a neutral periodic orbit by increasing partial duration from
their respective turns, and write $Z,V$ for the speed asymmetry and speed sum of Lemma~\ref{flight:response}.
Then $Z_I<Z_E$ near the section. If the asymmetries agree at an interior time,
let $i_*,j_*$ be the right and left heights at the last such equality. At that time,
\[
  \nu = \frac{V_I}{V_E} < 1, \qquad I(i_*) \ge \nu E(j_*) > 0.
\]
Between this last equality and the section, the synchronized heights satisfy $V_I/V_E>\nu$ and $\dd i/\dd j>\nu$.
Consequently, the line
\[
  i = i_0 + \nu j, \qquad i_0 = i_* - \nu j_* > 0,
\]
lies strictly above the sampled right heights there, and at some point of this open interval we have $i>j$ and
$I(i)>E(j)$.

Furthermore, from the last equality to the turns, the profiles $I(i_*+v)$ and $\nu E(j_*+v/\nu)$ define
positive-force flights of equal duration with common launch and return speeds.
\end{lemma}

\begin{proof}
On each wing, Lemma~\ref{flight:response} gives
\[
  \dot V = W, \qquad \dot Z = \frac{1-Z^2}{2} - \frac{2ZW}{V}, \qquad
  \dot\omega = -\frac{V(1-Z^2)}{4}.
\]
At the section, $V$ and $Z$ match with $Z>0$. Because $I\to-\infty$ and $E\to+\infty$ as $\omega\to 0^+$,
we have $\dot V_I<\dot V_E$ and $\dot Z_I>\dot Z_E$ near the section.
Thus $V_I>V_E$ and $Z_I<Z_E$ just before the section, so if an interior equality of asymmetries occurs then a
last one exists.

Because $(\log(V^2Z))^{\displaystyle\cdot}=(1-Z^2)/(2Z)$ is strictly decreasing in $Z\in(0,1)$,
the ratio $V_I^2Z_I/(V_E^2Z_E)$ increases strictly from $\nu^2$ at the last equality to $1$ at the section.
This yields $\nu<1$ and $V_I/V_E>\nu$ throughout the open interval in between. At the equality itself,
$\dot Z_I\le\dot Z_E$ gives $I(i_*)\ge\nu E(j_*)>0$. Along the synchronized heights between the equality and the
section,
\[
  \frac{\dd i}{\dd j} = \frac{V_I}{V_E}\frac{1-Z_I^2}{1-Z_E^2} > \nu,
\]
and integrating from $0$ to $j_*$ gives $i_0=i_*-\nu j_*>0$ and $i<i_0+\nu j$ on $(0,j_*)$.
Moving backward from the section until the first interior equality of $V_I$ and $V_E$,
we have $V_I>V_E$ and $Z_I<Z_E$, so $\dd i/\dd j>1$ and hence $i>j$; since $V_I-V_E$ vanishes at both ends of
this subinterval, $\dot V_I>\dot V_E$, i.e., $I(i)>E(j)$, holds at some interior point. Finally,
scaling both left speeds and the remaining left height by $\nu$ leaves the flight equation invariant and produces
the stated pair of equal-duration positive-force flights.
\end{proof}

\begin{lemma}[Source profiles at negative index]\label{neg:negativeprofile}
In \eqref{neg:chart}, let $q=-a$ with $0<a<1/2$, and assume $A,C,\theta>0$.
Suppose that a periodic orbit surrounds a strong source in $y>0$. Then $\beta>\theta$ and $0<-\alpha<\beta$.
On the right wing at $y\ge kA/a$, the conditions $W_R\ge 0$ and $W_R'\le\gamma$ imply $W_R''<0$. If $A\le 1$,
then at most two cycles surround the source in the periodic disk, counted with multiplicity. If $A>1$,
then $W_R''<0$ wherever $W_R'\ge 0$. The residue bound $\beta>\theta$ and both right curvature assertions remain
valid at a weak focus with $\alpha=0$ surrounded by a periodic orbit.
\end{lemma}

\begin{proof}
Use \eqref{neg:profiles} with $k=1+a$ and $\gamma=-a(1-a)/(1-2a)^2<0$. At a strong source $\alpha<0$.
By Lemma~\ref{flight:area}, the forces agree at an equal-height pair $0<l<A<h$.
Letting $\mathcal J$ and $\mathcal T$ be the divided differences of $y^k/(1+y)$ and $y^k/(y-A)$ with respect to
$y^k$ at $(l,h)$, Lemma~\ref{neg:profiletest} gives $\theta=\beta\mathcal J+\alpha\mathcal T$.
Since $0<\mathcal J<1/(1+h)<1/(h-A)<\mathcal T$ and $\theta>0$, we obtain $\beta>\theta$ and $-\alpha<\beta$.
The same argument gives $\beta>\theta$ at a weak focus with $\alpha=0$ and a periodic orbit.

Set $s=-\alpha/\beta\in[0,1)$, $c_0=k\theta/\beta$, and
\[
  Y = y^k\left[-\frac{c_0}{k} + \frac{1}{1+y} - \frac{s}{y-A}\right], \qquad
  W = -\gamma F + \beta Y.
\]
Define
\[
  \begin{aligned}
    U &= \frac{y^2}{(y-A)(1+y)}, &
    r &= \frac{k+ay}{(1+y)^2}, &
    b &= \frac{a}{y-A} - \frac{A}{(y-A)^2}, \\
    G &= r - c_0 - sb, &
    T &= r(A) - c_0, &
    D_0 &= \frac{y^2[(k+aA)y+2+a+kA]}{(1+y)^3}.
  \end{aligned}
\]
Direct differentiation gives
\begin{equation}\label{neg:s2}
  Y_y = y^a G, \qquad
  \frac{W'-\gamma}{\beta} = UG = TU - \frac{D_0}{(1+A)^2} - sUb.
\end{equation}
The derivative of the right pole $y^k/(y-A)$ changes sign at $y=kA/a$. We first prove that at every $y\ge kA/a$,
\begin{equation}\label{neg:right}
  W \ge 0, \quad W' \le \gamma \quad \Longrightarrow \quad W'' < 0.
\end{equation}
Indeed, $-F=y^a[y/k+(1-A)/a+A/((1-a)y)]>0$ for $y\ge kA/a$ (using $y/k-A/a\ge 0$ and $A/((1-a)y)>0$),
so $W\ge 0$ forces $Y\ge 0$ (since $\gamma<0$) and $W'\le\gamma$ forces $G\le 0$. From
\[
  G = \frac{kY}{y^k} - \frac{y}{(1+y)^2} + \frac{sy}{(y-A)^2} \le 0
\]
we deduce $s\le(y-A)^2/(1+y)^2$. Computing $r_y=-[a+2/(1+y)]/(1+y)^2$ and $b_y=[2A/(y-A)-a]/(y-A)^2$ gives
$G_y<0$. If $U_y\ge 0$, then $(UG)_y<0$ immediately. If $U_y<0$, then
\[
  (UG)_y \le U_y\left[-\frac{y}{(1+y)^2} + \frac{sy}{(y-A)^2}\right] + U(r_y - sb_y).
\]
This expression is affine in $s$: at $s=(y-A)^2/(1+y)^2$ it reduces to $U G_y<0$,
and at $s=0$ its sign is that of $-ay^2+kAy-(a+3)y+(a+4)A$, which is strictly negative for $y\ge kA/a$ (since
$kA/a>(a+4)A/(a+3)$). Hence $(UG)_y<0$, proving \eqref{neg:right}.

Next suppose $A\le 1$ at a strong source. Then $p\le 1/2<2(1+k)/5$, so Lemma~\ref{ext:mean} implies that the
positive divided difference $\mathcal J$ decreases strictly from $f(p)=r(A)/k$.
At the equal-force pair this yields $c_0<k\mathcal J<r(A)$, hence $T>0$. Moreover,
\[
  (D_0)_y = \frac{y\bigl[2(2+a+kA)+(1+2a-(1-2a)A)y\bigr]}{(1+y)^4} > 0.
\]
On the left wing ($0<y<A$) we have $U,b,U_y,b_y<0$, so $W_L'<\gamma$ and $W_L''>0$.
On the right wing below $kA/a$, we have $b<0<b_y$; wherever $W_R'\le\gamma$,
using $G\le 0$ and $G_y<0$ when $U_y\ge 0$, and the last form of \eqref{neg:s2} when $U_y<0$, gives $W_R''<0$.
Combined with \eqref{neg:right}, this verifies the hypotheses of Lemma~\ref{two:nonpositive} with threshold
$\gamma$ in the reflected mechanical position $X=\xi(A)-\xi(y)$: only $y=A$ is active,
the exterior $y<A$ has negative velocity coefficient and positive force,
the interior $y>A$ has positive velocity coefficient and a single restoring sign change at $m$
(Lemma~\ref{geom:mechlemma}), the restoring force $y^{-q}R$ is smooth in $X$,
and both folded forces are analytic through their turns by Lemma~\ref{neg:profiletest}.
Thus at most two cycles exist in the disk, counted with multiplicity.

Finally, for $A>1$ we verify that
\begin{equation}\label{neg:positivepart}
  W_R'' < 0 \quad \text{wherever } W_R' \ge 0.
\end{equation}
Since $A>1$, we have $U_y<0$ throughout $y>A$. We also have $G_y<0$ on the whole right wing: for $A<y\le kA/a$
because $b_y>0$, and for $y>kA/a>3$ because clearing denominators shows $-r_y>a/y^2>-b_y$ while $s<1$.
Since $W_R'\ge 0>\gamma$ implies $G>0$, formula \eqref{neg:s2} gives $(UG)_y=U_y G+U G_y<0$,
proving \eqref{neg:positivepart}.
\end{proof}

\begin{lemma}[Location on opposite sides]\label{neg:sourcepair}
Under the hypotheses of Lemma~\ref{neg:negativeprofile}, suppose $A>1$ and a strong source admitting a periodic
orbit has a pair $0<l_0<A<h_0$ satisfying
\begin{equation}\label{neg:s3}
  \omega(h_0) > \omega(l_0), \qquad W(h_0) > W(l_0).
\end{equation}
Then at any positions $0<l<l_0$ and $h>h_0$ with equal force slopes $W_L'(\omega(l))=W_R'(\omega(h))$,
$h\ge kA/a$, and $W(h)\ge 0$, we have $W_L''>0>W_R''$.
\end{lemma}

\begin{proof}
Since $\gamma<0$, \eqref{neg:s3} implies $Y(h_0)>Y(l_0)$. Dropping the pole term $-s y^k/(y-A)$ (which is
negative at $h_0$ and positive at $l_0$) increases this difference. Because $r(y)/k$,
the derivative of $y^k/(1+y)$ in $y^k$, decreases strictly, we must have $r(l_0)>c_0$. Hence $r(l)>r(l_0)>c_0$,
so $G(l)>0$ (since $b(l)<0$ on $l<A$), and the common slope takes the form $\gamma-\beta(1-p)\sigma$ with
$\sigma>0$ and $p=A/(1+A)$. By \eqref{neg:right} in Lemma~\ref{neg:negativeprofile},
the right curvature satisfies $W_R''<0$.

To determine the left curvature, set $w=y/(1+y)$ and $\varrho=w^{a-2}(1-w)^{-2-a}$,
and denote the $w$-coordinates of $l,h$ by $v,z$. Using $\omega_w=(w-p)\varrho/(1-p)$, we compute
\[
  \frac{\dd}{\dd w}\bigl[Y + (1-p)\sigma\omega\bigr] = \varrho\bigl(N + s w^2 P_{\rm pole}\bigr),
\]
where
\begin{align*}
  N(w) &= w^2\bigl[(1-w)(k-w) - c_0\bigr] + \sigma(w-p) - asw(1-w), \\
  P_{\rm pole}(w) &= \frac{p(1-p)(1-w)^2}{(w-p)^2}\left[1 + \frac{a}{1-p}\left(\frac{p}{w}-1\right)\right] > 0.
\end{align*}
Indeed, decomposing $-s y^k/(y-A)=-s y^a - s A y^a/(y-A)$ yields $\varrho s w^2 P_{\rm pole}$ as the derivative of the
second term, and the bracket in $P_{\rm pole}$ exceeds $1-a>0$ on $(0,1)$. The matched slopes give $N(v)+sv^2P_{\rm pole}(v)=0$ and
$N(z)+sz^2P_{\rm pole}(z)=0$, so $N(v)<0$ and $N(z)<0$. On the other hand, $N$ must be positive somewhere between $v$ and
$z$, because $\varrho N$ integrates over $[w(l_0),w(h_0)]$ to a strictly positive value by \eqref{neg:s3} after
removing $-s A y^a/(y-A)$. Since $N$ is a monic quartic with $N(0)=-\sigma p<0$, its four real roots are ordered as
\[
  -\xi < 0 < v < u_1 < u_2 < z < u_3.
\]
Evaluating the logarithmic derivative at $v$ gives
\[
  -\bigl(\log|N/w^2|\bigr)_w\big|_{w=v}
  = \sum_{j=1}^3 \frac{1}{u_j-v} + \frac{2}{v} - \frac{1}{v+\xi}
  > \frac{1}{1-v} + \frac{1}{v}.
\]
At the same time, $(\log P_{\rm pole})_w>-1/v-1/(1-v)$ at $w=v$, because $(1-w)/(p-w)$ increases on $(0,p)$ and the bracket
in $P_{\rm pole}$ is a positive affine numerator divided by $w$ whose numerator remains positive at $w=1$.
Since $N(v)/v^2=-sP_{\rm pole}(v)<0$, it follows that $(N/w^2+sP_{\rm pole})_w>0$ at $w=v$.
Differentiating at the stationary point of $Y+(1-p)\sigma\omega$ shows that $W_L''>0$.
\end{proof}

\subsection{Indefinite determinants at a sink}\label{neg:indefinite}

We now take $0<q<1$, $k=1-q$, $C>0$, and $\theta=C+\gamma/k>0$ in \eqref{neg:chart}. Introduce
\[
  \Pi = 1 - \frac{\beta}{\theta}, \qquad J(y) = \frac{y^k}{1+y}, \qquad
  \psi(y) = \frac{y^k}{y-A}, \qquad z = \frac{y}{1+y},
\]
so that the profile \eqref{neg:profiles} takes the form $W=-\gamma F-\theta J(y)(y+\Pi)+\alpha\psi$.
We first rule out small values of the residue $\beta$ for sinks and sources alike.

\begin{lemma}[Uniqueness test]\label{neg:pi}
In \eqref{neg:chart}, let $0<q<1$, $A,C>0$, and $\Pi\ge 0$. Then a strong source in $y>0$ cannot be surrounded by
any periodic orbit, and a strong sink in $y>0$ can be surrounded by at most one periodic orbit,
which is hyperbolic. The nonexistence conclusion for sources holds also at a weak focus with $\alpha=0$.
\end{lemma}

\begin{proof}
First suppose $\alpha\le 0$. Positivity of $W$ at some point $y>A$ on the right wing requires $-\gamma
F(y)>\theta J(y)(y+\Pi)$. Using $\theta>\gamma/k$ yields
\[
  \Pi < 1 + (A-1)\frac{k}{q}\left(1+\frac{1}{y}\right)
        + \frac{Ak}{1+q}\left(\frac{1}{y}+\frac{1}{y^2}\right).
\]
The right-hand side is convex in $1/y$, and at both endpoints $1/y=0$ and $1/y=1/A$ it is strictly less than
$1+(k/q)(1+A)$. Now compare $y^k+(\Pi-1)J(y)=J(y)(y+\Pi)$ at any equal-height pair $0<l<A<n$. If $0\le\Pi\le 1$,
then $J(y)(y+\Pi)$ increases strictly on $y>0$. If $\Pi>1$, then on $[l,n]$,
\[
  \frac{J(l)-J(n)}{n^k-l^k}
  = \frac{\int_l^n y^{k-1}(qy-k)(1+y)^{-2}\,\dd y}{k\int_l^n y^{k-1}\,\dd y}
  < \frac{q}{k}\frac{\int_l^n y^{k-1}(1+y)^{-1}\,\dd y}{\int_l^n y^{k-1}\,\dd y}
  < \frac{q}{k(1+A)}.
\]
Indeed, the equal-height condition says that the mean of $y$ in density $y^{k-3}(1+y)$ over $[l,n]$ equals $A$;
multiplying the density by the strictly increasing factor $y^2/(1+y)^2$ yields the density $y^{k-1}/(1+y)$ and
strictly increases the mean above $A$, and the final integral ratio above is the reciprocal of one plus that new
mean. Hence $y^k+(\Pi-1)J(y)$ is strictly larger at $n$ than at $l$ in both cases.
Since $\alpha\le 0$ reinforces $W_L>W_R$, Lemma~\ref{flight:area} excludes any periodic orbit.

Now suppose $\alpha>0$, and compare $W_L'$ and $W_R'$ at any two positions where the forces are positive.
Where $z\le k$, we have $J_y\ge 0$ and $\psi_y<0$, so $(W+\gamma F)_y<0$,
giving $W_L'>\gamma$ on the left and $W_R'<\gamma$ on the right. Where $z>k$, we have $J_y<0$ and $W>0$, so
\[
  (W+\gamma F)_y
  < -\theta J + \frac{\gamma F J_y}{J} + \alpha\left(\psi_y - \frac{\psi J_y}{J}\right)
  < -\frac{\gamma J}{k} + \frac{\gamma F J_y}{J},
\]
because $\psi/J=(1+y)/(y-A)$ decreases strictly on each wing. Dividing the right-hand side by $t^2\omega_y$
yields a lower bound on $(W_L'-\gamma)/t^2$ and an upper bound on $(W_R'-\gamma)/t^2$, namely
\[
  k - z - (k-z)^2 + \frac{z(1-z)[k-(3-k)z]}{(1+A)z-A}.
\]
For $z>k$, the polynomial $k-z-(k-z)^2$ is negative and strictly decreasing,
while the fractional term is strictly positive on the left ($z<p$) and strictly negative on the right ($z>p$).
Thus $W_L'>W_R'$ holds whenever both positions satisfy $z>k$; if only the right position does,
or if both satisfy $z\le k$, the slopes strictly straddle $\gamma$. Since $W_R-W_L$ starts positive and every
equal-height crossing on the projection occurs at positive force (as $W_R>0$ throughout the right excursion),
every crossing is strictly downward and \eqref{neg:dilate} in Lemma~\ref{neg:profiletest} yields hyperbolic
repulsion, hence uniqueness.
\end{proof}

\begin{lemma}[Indefinite sink]\label{neg:sinkind}
In \eqref{neg:chart}, let $0<q<1$ and $A,C>0$. Suppose that two distinct hyperbolic periodic orbits surround a
strong sink in $y>0$. Then $q<1/3$ and \eqref{neg:required} holds.
\end{lemma}

\begin{proof}
Steps~2--4 exclude $q>1/3$ without using equality $q=1/3$. If $q=1/3$,
increasing $q$ slightly while holding $A,C,e,j$ fixed and updating $t=(1+2q)^{-1}$ preserves \eqref{neg:chart},
leaves the damping $(y-A)(1+y)/y$ unchanged, and retains the strong sink and both hyperbolic orbits in $y>0$,
reducing $q=1/3$ to the excluded case $q>1/3$.

\proofstep{1}{The force gap at low indices}
Use Lemma~\ref{neg:profiletest}. By Lemma~\ref{neg:pi}, $\Pi<0$, i.e., $\beta>\theta$. Define
\[
  P_\beta = 1 - \frac{\theta}{\beta}, \qquad b+c = 1+k, \qquad bc = kP_\beta, \qquad
  0 < b < k < 1 < c, \qquad H(z) = z^2(c-z),
\]
so that $b<P_\beta$ and $f(b)=\theta/\beta$, where $f(z)=(1-z)(k-z)/k$. Write
\begin{align}
  T(z) &= (P_\beta-z)\left(\frac{z}{1-z}\right)^k, \qquad
  W = -\gamma F + \beta T + \alpha\psi, \notag\\
  T' &= -Z, \qquad Z = (1-p)H(z)\frac{z-b}{z-p}, \notag\\
  \omega_z &= (1+A)(z-p)z^{k-3}(1-z)^{-1-k}.
  \label{neg:smooth}
\end{align}
Here $\alpha>0$. We first verify that a single downward crossing of $W_R-W_L$ forces strict repulsion.
\begin{itemize}
  \item If $p\ge b$ and $H(p)\ge H(1)$, then $H(z)\ge H(1)$ for all $z>p$ by unimodality of $H$,
  and $(z-b)/(z-p)$ is nonincreasing on $z>p$; hence $Z_R\ge Z(1)$ and $W_R'\le\gamma-\beta Z(1)=-kC<0$.
  \item If $p\ge b$ and $H(p)<H(1)$, then $H_R>H_L$ at every pair of right and left positions,
  while $(z-b)/(z-p)$ is at least $1$ on the right and at most $1$ on the left; since pole slopes also favor
  $W_L'>W_R'$, we get $W_L'>W_R'$ everywhere.
  \item Suppose $p<b$. At a gap crossing we have $T_R<T_L<T(p)$, forcing $z_R>b$. On $z>b$,
  the right function $Z$ is strictly log-concave in $z$ by \eqref{neg:smooth} because $-(z-b)^{-2}+(z-p)^{-2}<0$;
  it starts at $0$ at $z=b$, and $\beta Z(1)=\gamma+kC$. If $q\ge 1/3$, then $b<2c/3$,
  so $T_L'<0$ increases strictly in height. If $Z_R\ge Z(1)$ at the crossing,
  then $W_R'<0$ thereafter; otherwise $Z_R$ increases strictly from $b$ to the crossing and stays at least its
  crossing value thereafter, while $T_L'$ exceeds its mean over $[0,\omega]$ and $T_R'$ lies below its mean,
  yielding $T_L'>T_R'$ at the crossing and at all subsequent pairs.
\end{itemize}
For all $0<q<1$, define the divided differences $\mathcal J$ and $\mathcal T$ exactly as in Step~1 of
Lemma~\ref{neg:sink}; the proof that $\mathcal T'<0$ on the common height range works for any $k>0$.
Suppose $q<1/3$ and $p<b$. By Lemma~\ref{ext:mean}, $\mathcal J>0$ throughout,
and at a crossing $\mathcal J<\theta/\beta<f(p)$ forces $\mathcal J'<0$.
Hence the smooth gap $(n^k-l^k)(\beta\mathcal J-\theta)$ has strictly negative derivative there,
giving $Z_R>Z_L>0$. This forces $z_L<2c/3$: otherwise $H_L>H_R$ (since $H$ decreases past $2c/3$) and
$(b-z_L)/(p-z_L)>1>(z_R-b)/(z_R-p)$ would give $Z_L>Z_R$. Thus $Z_L$ decreases strictly thereafter,
and the same log-concavity argument yields either $W_R'<0$ or $T_L'>T_R'$ at all subsequent positions.

In every case the pole term decreases $W_R'$ and increases $W_L'$, so a single downward crossing implies strict
repulsion by \eqref{neg:dilate} or Lemma~\ref{flight:duration}, while no crossing excludes a cycle by
Lemma~\ref{flight:area}. Now let $q<1/3$. If either of the last two inequalities in \eqref{neg:required} failed,
then $p\le k$ (since $2(1+k)/5<k$ and $f(p)\le 0$ for $p\ge k$), so $\mathcal J>0$.
At every zero of $-\theta+\beta\mathcal J+\alpha\mathcal T$ we have $\mathcal J<\theta/\beta$;
Lemma~\ref{ext:mean} then yields $\mathcal J'<0$ whether $p\le 2(1+k)/5$ or $\theta/\beta\le f(p)$.
Together with $\mathcal T'<0$, every gap zero crosses strictly downward, contradicting two orbits.
Thus \eqref{neg:required} holds whenever $q<1/3$.

\proofstep{2}{The divided difference at higher indices}
Assume now that $q>1/3$. At any gap zero with $\mathcal J>0$, we have $\mathcal J'<0$: indeed $0<\mathcal J<1$
(as $y^k-J(y)$ increases), and at $d_0=\mathcal J$ the function $J-d_0y^k$ takes equal values at $l$ and $n$; its
maximum $b_0<k<2/3$ and companion root $c_0=1+k-b_0>1$ satisfy $b_0<2c_0/3$,
so Lemma~\ref{ext:pair} gives $p<b_0$ and strictly positive height derivative of the left minus right value,
i.e., $\mathcal J'<0$. For $\mathcal J\le 0$, it suffices to show that $j:=J(l)/J(n)$ increases strictly wherever
$j\ge 1$, because
\[
  -\frac{\mathcal J}{\mathcal T}
  = \frac{j-1}{(1+n)/(n-A) + j(1+l)/(A-l)}
\]
then increases strictly there, making $\mathcal B/\mathcal T$ strictly decreasing at every such zero.

Set $x=(q/2)\log(n/l)>0$, $y=\sqrt{ln}$, $m=k/q$, and
\[
  R = \frac{\sinh(mx)}{\sinh x}, \qquad S = \frac{\sinh((m+2)x)}{\sinh x}.
\]
The equal-height equation and definition of $j$ become
\[
  R y^2 = m(A-1)y + \frac{mA}{m+2}S, \qquad
  j - 1 = \frac{(y/R-1)(1-e^{-2mx})}{1+l},
\]
so it suffices that $\xi:=y/R$ increase strictly. When $m\le 1$ (i.e., $q\ge 1/2$),
$R$ is nonincreasing and $S$ is strictly increasing, so the positive root $y$ above increases strictly.
Hence the positive root $\xi=y/R$ of $R^3\xi^2-m(A-1)R\xi-\frac{mA}{m+2}S=0$ increases strictly.

When $1<m<2$ (i.e., $1/3<q<1/2$) and $A\le 2$, the quadratic evaluated at $\xi=A/m$ vanishes at $x=0$ with
quadratic coefficient $Am(m+1)[A(m-1)-2]/3<0$, so $\xi>A/m$ for small $x>0$.
Fixing any $L>A/m$ and multiplying the quadratic at $\xi=L$ by $4\sinh^3 x$ produces the odd hyperbolic sum
\eqref{one:oddsum} with $t=x$ and local coefficients $B=m(A-1)$ and $C=mA/(m+2)$.
The sum is positive near $0$ and negative as $x\to+\infty$. In decreasing order its positive frequencies are
$m+4, 3m, m+2, m, 2-m$. If $A>1$, the first coefficient is negative and the last positive,
giving at most three sign changes; if $A\le 1$, the signs are $-,+,+,-,-$ (with the last possibly zero).
As in Lemma~\ref{one:paired}, oddness, the zero of order at least $3$ at $x=0$,
and the sign-change bound allow at most two positive zeros counted with multiplicity; the opposite endpoint signs
therefore force a unique simple positive zero. Thus $\xi$ crosses every level $L>A/m$ strictly upward and hence
increases strictly throughout $x>0$.

In both ranges ($q\ge 1/2$, or $1/3<q<1/2$ with $A\le 2$), every gap zero crosses strictly downward,
giving uniqueness by Step~1. This leaves only $1/3<q<1/2$ and $A>2$. Here $r=(1+\sqrt{1+4kC})/(2k)$ increases
strictly with $C$ and satisfies $r=1/(1-2q)$ precisely at $C=q/(1-2q)^2$; if equality holds,
increasing $C$ slightly preserves the strict inequalities and both hyperbolic orbits.
Note that $p>2/3>k$ and $p>2(1+k)/5$.

\proofstep{3}{Negative oblique index ($C>q/(1-2q)^2$)}
Assume $1/3<q<1/2$, $A>2$, and $C>q/(1-2q)^2$, and apply \eqref{neg:transform}. Here $c=(1-2q)r-1>0$, $a=r/c>1$,
$P_{a}=2a-1$, $B=1+q+2aq>0$, and $e=[C+(1+q)t^2](1-A)-\beta-\alpha<0$, so the shift $f=(dr+e)/c$ is negative.
At the mark $X<0$, whence $G>0$. Set $w=1/c=(1-2q)a-1>0$, $p_1=1+a$, $\gamma_1=a(a-1)/P_{a}^2$,
and $L=C_1/B^2+\gamma_1/p_1$; exact algebra gives $p_1L=(a+q)w/(B^2P_{a}^2)>0$. By \eqref{neg:line},
both new damping roots are positive, corresponding to old ordinates $l>A>v>-1$ with $Y_l<Y_v$.
Since $(BY^2+d_1Y+P_{a}G)/Y$ equals the trace at the mark, which is negative,
the mark lies strictly between $Y_l$ and $Y_v$. Taking coordinates $-X/(BY_l),
Y/Y_l$ and multiplying time by $-BY_l$ puts the field into the form of Lemma~\ref{neg:unit} with $K=Y_v/Y_l$ and
$b=1/(K-1)$. We show $b>P_{a}/5$ and $W_e'<1/4$ on the upper exterior.

Introduce
\[
  \tilde x = \frac{1+v}{l-v} > 0, \qquad \tilde y = \frac{A-v}{l-v} \in (0,1), \qquad
  S = \frac{P_{a}t}{1+A}, \qquad H_1 = t(a+q), \qquad b_0 = tqP_{a}.
\]
Along the divergence line, the coefficient of $y^2$ in $\dot Y$ is $t^2P_{a}B/w^2$ (since $r+t=tP_{a}/w$).
Evaluating this quadratic at $y=-1$ and $y=A$ gives
\[
  (\beta,\alpha) = \frac{t^2P_{a}B(1+A)}{w^2(\tilde x+\tilde y)^2}
                   \bigl(\tilde x(1+\tilde x),\,\tilde y(1-\tilde y)\bigr).
\]
Writing $\tau=r+t$ and $\Delta_{lv}=l-v=(1+A)/(\tilde x+\tilde y)$, we have $w(\alpha+\beta)=\tau
tB\Delta_{lv}(1+\tilde x-\tilde y)$, $t+w[r+C+(1+q)t^2]=\tau H_1$, $tB=1+b_0$, and $2H_1=1+P_{a}t$.
Substituting $Y_l=b\tau \Delta_{lv}$ into \eqref{neg:line} and dividing the restoring values
$ct(l-A)(1+l)=ct\Delta_{lv}^2(1-\tilde y)(1+\tilde x)$ and $-ct\Delta_{lv}^2\tilde x\tilde y$ by $(BY_l)^2(K-1)$
(using $ct/(B^2\tau^2)=p_1L/H_1$) yields
\begin{align}
  b &= b_0 + (a-S)\tilde x + (tw-S)\tilde y, \qquad H_1 + b_0 = a, \qquad a + tw = P_{a}t, \notag\\
  (U,V) &= \frac{p_1L}{bH_1}\bigl((1+\tilde x)(1-\tilde y),\,\tilde x\tilde y\bigr), \qquad
  k\theta = \frac{(a+q)t^2B}{w^2}.
  \label{neg:residues}
\end{align}

In the original chart, $W_R'<\gamma<1/4$ because both $J$ and $\psi$ decrease for $z>p>k$.
Thus two orbits require a zero of $W_R-W_L$ with nonnegative height derivative by Lemma~\ref{flight:duration}.
Here $f(z)=(1-z)(k-z)/k$ as in Step~1. Overbars denote weighted means with weights $z^2/|z-p|$ at the
equal-height pair $z_L<p<z_R$. Differentiating the gap in height, using $(y^k)_\omega=k(1-p)z^2/(z-p)$ on each
wing, gives
\[
  \beta\overline f \ge \theta + \frac{\alpha}{A}\overline g, \qquad
  g(z) = \frac{p(1-z)[kp-(k+p-1)z]}{k(z-p)^2}.
\]
Here $g>f$ everywhere on $(0,1)\setminus\{p\}$: for $z\ge k$ because $g>0\ge f$,
and for $z<k$ because $g-f$ has the sign of $z^2-(k+2p)z+p(1+k)$, which decreases to $p(1-k)>0$ at $z=k$.
As in Lemma~\ref{ext:distance}, setting $H_0(z)=z^2(1+k-p-z)$ and $D_m=4(1+k-p)^3/27<4/27$ yields
\[
  k\bigl[\overline f - f(p)\bigr]
  = \frac{H_0(z_L)-H_0(z_R)}{z_L^2/(p-z_L) + z_R^2/(z_R-p)}
  < (1-p)\bigl(D_m + p - k\bigr),
\]
using $p>2/3$ to bound the denominator below by $1/(1-p)$, whence $\overline f<(1-p)D_m/k$. Consequently,
\[
  1 > \frac{\theta}{\beta\overline f}
    > \frac{a+q}{P_{a}D_m}\frac{(\tilde x+\tilde y)^2}{\tilde x(1+\tilde x)}
    > \frac{\tilde x+\tilde y}{1+\tilde x},
\]
Since $(a+q)/P_{a}>1/2$ and $D_m<4/27$, the middle bound gives
$\tilde x/(1+\tilde x)<8/27$. Also $\overline g>\overline f>0$, so
\[
 \frac{\alpha}{A\beta}<1-\frac{\theta}{\beta\overline f}
 <\frac{1-\tilde y}{1+\tilde x}.
\]
Insert the displayed ratio $\alpha/\beta=
\tilde y(1-\tilde y)/[\tilde x(1+\tilde x)]$ and cancel to obtain
$\tilde y<A\tilde x$. If $\tilde y\ge\tilde x$, then $S<P_{a}t\tilde x/(\tilde x+\tilde y)$ in \eqref{neg:residues}
gives $b>b_0+tw(\tilde y-\tilde x)\ge b_0$; if $\tilde y<\tilde x$, then $a-S>0$ and $P_{a}t-2S>0$ give $b>b_0$.
Hence $b>b_0=tqP_{a}\ge P_{a}/5$.

Before splitting the range, use $S<P_{a}/5$ and $P_{a}t>2P_{a}/5$ in~\eqref{neg:residues}
to get $b\ge b_0+(a-P_{a}/5)(\tilde x-\tilde y)$.
Now bound $W_e'$ using \eqref{neg:unitslope}, where $B_s\ge -a^2/(4s)$.
\begin{itemize}
  \item If $b\ge a/2$, \eqref{neg:residues} implies
  \[
    \frac{U+V}{p_1L} = \frac{1+\tilde x-\tilde y}{bH_1}
    \le \frac{b+H_1-P_{a}/5}{bH_1(a-P_{a}/5)} < \frac{4}{a^2},
  \]
  since the middle expression decreases in $b$ and at $b=a/2$ the strict bound reduces to $(H_1-a/2)(a-2P_{a}/5)>0$.
  \item If $b<a/2$, then $B_1\ge -b(a-b)$ on the upper exterior. Set $\varepsilon=(1-2q)^2/(8q)$ and
  $\xi=a^2/[4(1+b)(a-b)]$. The denominator $(1+b)(a-b)$ is concave in $b$, exceeds $a^2/4$ at $b=a/2$,
  and satisfies $(1+b_0)(a-b_0)=t^2(1+q+2aq)(a+q)>2a^2qt^2$, giving $\xi<1+\varepsilon$.
  Setting $N=\tilde x-\tilde y+\varepsilon\tilde x\tilde y$, we have $b-b_0>H_1(\tilde x-\tilde y)+P_{a}t(1-2q)\tilde
  y>H_1 N$ (using $S<b_0$, $P_{a}>a$, $a+q<2a$, $\tilde x<1$, $1-2q<4q$),
  so $a-b<H_1$ when $N\le 0$ and $a-b<H_1(1-N)$ when $N>0$. Hence
  \[
    -\frac{UB_1+VB_K}{p_1L}
    \le \frac{a-b}{H_1}\bigl[(1+\tilde x)(1-\tilde y) + \xi\tilde x\tilde y\bigr] < 1.
  \]
\end{itemize}
In both cases $W_e'<\gamma_1<1/4$. By Lemma~\ref{neg:unit} and Lemma~\ref{flight:duration},
every active pair contributes to strict attraction in the reversed clock, contradicting two orbits.

\proofstep{4}{Positive oblique index ($C<q/(1-2q)^2$)}
Assume finally $1/3<q<1/2$, $A>2$, and $C<q/(1-2q)^2$. We record the positive oblique transformation in general
form for later reuse in the positive-primitive source analysis of Section~\ref{sec:indef_sources}.
With $d=1-A$ and $r=(1+\sqrt{1+4kC})/(2k)$, put
\[
  c = 1 + (2q-1)r > 0, \qquad \tilde b = \frac{dr+e}{c}, \qquad
  Y = -x + ry - \tilde b, \qquad X = qx + (1-kr)y + d - q\tilde b.
\]
The Jacobian determinant $c>0$ preserves the sense of rotation.
Direct substitution yields
\begin{align}
  \dot Y &= XY + \hat g, \qquad \hat g = \tilde b(d-q\tilde b) - j + rAt, \notag\\
  \dot X &= QX^2 + (\hat d + BY)X + \hat C Y^2 + \hat e Y + \hat j, \notag\\
  Q &= \frac{r}{c} > \frac{1}{q}, \qquad B = 2qQ - q - 1 > 0, \qquad \hat C = q(qQ-1) > 0,
  \label{neg:plus}
\end{align}
where $Q>1/q$ follows from $kr>1$. A periodic disk cannot meet $Y=0$,
since $\dot Y=\hat g$ there. In the original chart on $y>0$ the orbit runs
counterclockwise, as $\dot y$ increases with $x$ along a horizontal chord.
In the new chart $\partial_X\dot Y=Y$, so the same orientation gives $Y>0$.
Along the divergence line, $Y$ increases with $y$ and
\begin{equation}\label{neg:plusline}
  -(1+2Q)\dot Y = BY^2 + \hat d Y - (1+2Q)\hat g.
\end{equation}
Since $\dot Y=-R$ at $y=-1$ and $y=A$, the smaller damping root lies between $Y(-1)$ and $Y(A)$ and the larger
above $Y(A)>0$. At the roots, $\dot X=c\dot y$ is positive at the smaller and negative at the larger,
and negative trace places the mark strictly between them. Perturbing $j$ slightly avoids $\hat g=0$ (as
$\partial_j\hat g=-1$).

Normalize the larger damping root to $1$ and the mixed coefficient to $1$,
and denote the smaller normalized root by $A_1<1$. Set
\[
  h = Q-1 > 1, \qquad P_{h} = 2h+3, \qquad \gamma_1 = \frac{(h+1)(h+2)}{P_{h}^2}, \qquad
  u = \frac{hq}{2hq+q-1}.
\]
Then $C_*=\hat C/B^2=u(1-u)/h$ and $b_1=\gamma_1/h-C_*>0$ (since $u<1$ and
$P_{h}u-h-2=[(1-2q)h+2(1-q)]/(2hq+q-1)>0$). The normalized field is $\dot y=xy-A_1/P_{h}$,
$\dot x=Qx^2+(y-1-A_1)x+C_*y^2+e_*y+j_*$, which has form \eqref{two:rev} with positive residues $a_1,b_2>0$.
Lemma~\ref{two:middle} (which allows $A_1<0$ initially) shows that two orbits require a crossing of the lower
zero, hence $A_1>0$, together with
\[
  A_1 < \frac{2(h-1)}{P_{h}} < \frac{h}{h+1}, \qquad
  a_1 + b_2 < b_2 + \frac{a_1}{A_1} < b_D := \frac{h(1-A_1)^2}{h-(h+1)A_1}.
\]
Here $e_*=-(1+A_1)(C_*+\gamma_1/(h+1))-b_1(a_1+b_2)$. Applying the oblique change once more at the negative root
$r_*=-u/h$ has negative determinant $c_*=1+(2h+1)r_*<0$; because orientation reverses,
$c_*(r_*y-x)+(1+A_1)r_*-e_*>0$ throughout the disk. Evaluating at the interior point $(1/P_{h},A_1)$ gives
\begin{align*}
  0 &< (1+A_1)\left(\frac{\gamma_1}{h+1} - \frac{u^2}{h}\right) + b_1 b_D - c_*\left(\frac{A_1
  u}{h}+\frac{1}{P_{h}}\right) \\
    &= \frac{(P_{h}A_1 u - h)\bigl[P_{h}((2h+1)u-h)A_1 - 2h(P_{h}u-h-1)\bigr]}{h^2 P_{h}^2\bigl((h+1)A_1 - h\bigr)}.
\end{align*}
The algebraic identity is checked by setting $v=P_{h}u$, $w=P_{h}[(2h+1)u-h]$, using $hP_{h}^2b_1=(v-h-1)(v-h-2)$,
and comparing coefficients of $1,A_1,A_1^2$. Since the second bracket in the numerator increases in $A_1$ and
equals $h(h+2-P_{h}u)/(h+1)<0$ at $A_1=h/(h+1)$, positivity of the quotient forces $h/(P_{h}u)<A_1<2(h-1)/P_{h}$.
This is impossible because $2(h-1)u-h=h(1-3q)/(2hq+q-1)<0$.
\certref{cert_10_indef_sinks.py}{verify_oblique_chart_identities}
  {The two oblique changes of Steps~3--4 and the expression above in $A_1,h,u$.}
  {The coefficient identities for the charts, the expression for $b$ in \eqref{neg:residues} and the final
  factorization hold identically wherever their denominators are nonzero.}
\end{proof}


\section{Indefinite and negative-definite determinants: sources and two occupied nests}\label{sec:indef_sources}

With the sink branch settled in Section~\ref{sec:indef_sinks}, this section bounds the limit cycles surrounding a
strong source in the opposite-root chart \eqref{neg:chart} for negative-definite or indefinite $H$,
assembles the four-cycle reduction for negative-definite and indefinite determinants
(Proposition~\ref{neg:witness}), and proves the distribution law for two occupied nests
(Proposition~\ref{intro:dist}). Section~\ref{sec:assembly} uses the first proposition for the single-nest bound
and the second to pass to the whole plane.

For a source the right wing contains the mark. We use the following notation.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning in the source comparisons\\
\midrule
$E(j)=W_L(j)$ & Exterior force at height $j$ on $0<y<A$\\
$I(i)=W_R(i)$ & Interior force at height $i$ on $y>A$\\
$K_W(x)$ & Accumulated potential $\int_0^x W(v)\,\dd v$\\
$d_1=\beta,\ e_1=-\alpha$ & Positive residues in the source estimates\\
$D=P-\id$ & Displacement in the time of~\eqref{neg:chart}\\
\bottomrule
\end{tabular}
\end{center}
Equal-slope comparison between the two forces can fail,
so we split the argument by the damping ratio $A$. For $q\ge 1/3$ and for low indices $0<q<1/3$ with $A<(1+q)/k$,
Lemma~\ref{neg:weighted} brings in the height ratio $i/I(i)$ and the accumulated-potential ratio $K_I(i)/I(i)^2$
to exclude neutral concavity and obtain a two-cycle bound through the monotone compression deformation
\eqref{neg:compress}. Lemmas~\ref{neg:sourceprofile}--\ref{neg:lowsources} establish the two-cycle bound in these
ranges. One small-$A$ subcase passes to an oblique chart with two positive damping zeros,
where Proposition~\ref{two:below} gives the bound directly. For negative $q$ and $A\le 1$,
we use Lemma~\ref{neg:negativeprofile}.

For large damping ratios \eqref{neg:bothlarge}, Lemmas~\ref{neg:lineorder}--\ref{neg:neutralcurve} compare slopes
along displaced lines $i=i_0+\nu j$ to prove $D_{rr}>0$ at every neutral cycle,
where $D(r)=P(r)-r$ for the forward return in an outward section coordinate $r$.
Lemma~\ref{neg:shearlimit} then continues a putative triple of hyperbolic cycles inside quadratic fields down to
a weak focus, where Lemmas~\ref{ext:gaporder} and~\ref{ext:weakregular} give a contradiction.
Together these cases establish the two-cycle bound for sources in normalized time (Lemmas~\ref{neg:allsources}
and~\ref{neg:source}) and prove Proposition~\ref{neg:witness}.

Subsection~\ref{sec:dist} proves Proposition~\ref{intro:dist}. Whenever two nests are occupied,
at least one contains a single limit cycle, and when $H=\det DQ$ is not positive definite,
both nests are singletons. The proof uses Sections~2--3 and~7--10 and is independent of the single-nest bound.

\subsection{A weighted height-and-potential comparison}

\begin{lemma}[A comparison using heights and potentials]\label{neg:weighted}
Take \eqref{neg:chart} with $0<q<1$, $C>0$, $A>0$, and a periodic orbit around a strong source in $y>0$.
Use the section $y=A$ and the profiles $I=W_R$ and $E=W_L$ of \eqref{neg:profiles},
and let $h_I,h_E$ be the respective turn heights of this orbit. Suppose that on enlarged intervals
$0<i<h_I+\epsilon$ and $0<j<h_E+\epsilon$ (for some $\epsilon>0$) the following hold:
\begin{enumerate}
  \item $E$ and $-I$ have positive inverse-square-root poles at $0$ as in Lemma~\ref{flight:regular}; both
  profiles are analytic in positive height through their ordinary turns; $I$ changes sign exactly once,
  from negative to positive at the mark; and $I(h_I)>0$.
  \item $E>0$, $E''\ge 0$, and $E'\le\gamma$ with $0<\gamma<1/4$; whenever $I>0$ and $0\le I'\le\gamma$,
  one has $I''<0$.
  \item Writing $K_W(x)=\int_0^x W(v)\,\dd v$, no pair $(i,j)\in(0,h_I+\epsilon)\times(0,h_E+\epsilon)$ satisfies
  all five conditions
  \begin{equation}\label{neg:badpair}
    \begin{gathered}
      0 < I(i) < E(j), \qquad I'(i) = E'(j) < 0, \qquad
      E(j)E''(j) \le I(i)I''(i), \\
      \frac{i}{I(i)} > \frac{j}{E(j)}, \qquad
      \frac{K_I(i)}{I(i)^2} > \frac{K_E(j)}{E(j)^2}.
    \end{gathered}
  \end{equation}
\end{enumerate}
Then at most two distinct periodic orbits lie in this closed periodic disk,
and at every neutral match in the disk the physical displacement has strictly positive second derivative in an
outward section coordinate. The curvature assertion also holds when $E$ is $C^1$ on positive heights with
analytic extensions from each of finitely many pieces, provided the curvature hypotheses and the exclusion of
\eqref{neg:badpair} hold for both one-sided second derivatives at every join.
\end{lemma}

\begin{proof}
\proofstep{1}{Restrictions at a neutral orbit}
By Lemma~\ref{neg:profiletest}, the physical multiplier is $\exp(t_I-t_E)$,
so the two durations agree at a neutral match. Suppose for contradiction that the two speed asymmetries agree at
some open partial time, and let $i_*,j_*,\nu,i_0$ be given by Lemma~\ref{neg:last}.
Between the last equality and the section we have $Z_I<Z_E$ and $V_I/V_E>\nu$,
so the smaller speeds $N=V(1-Z)/2$ satisfy $N_I>\nu N_E$. Since $\dd i/\dd j>\nu$ as well,
we obtain $\int_0^{i_*}N_I\,\dd i>\nu^2\int_0^{j_*}N_E\,\dd j$. At the equality $N_I(i_*)=\nu N_E(j_*)$.
Writing $N_0$ for their common section speed and integrating $NN'=N-W$ gives
\begin{equation}\label{neg:earlierpotential}
  K_I(i_*) - \nu^2 K_E(j_*)
  = \frac{1-\nu^2}{2}N_0^2 + \int_0^{i_*} N_I\,\dd i - \nu^2\int_0^{j_*} N_E\,\dd j > 0.
\end{equation}

From the last equality to the turns, compare for $v\ge\nu j_*$ the shifted and dilated profiles
\[
  U(v) = I(i_0+v), \qquad Y(v) = \nu E(v/\nu).
\]
Their speeds match at $v=\nu j_*$, their durations agree, and $Y-U$ starts nonpositive.
Suppose $Y-U$ has a first positive component starting at $d\ge\nu j_*$. Then $U'(d)\le Y'(d)\le\gamma$.
By hypothesis~2, $U'$ remains below $\gamma$ from just after $d$ through its own turn; it decreases strictly
while nonnegative and cannot cross back upward through $0$. Consequently $U(v)/(v-d)$ decreases strictly past
$d$: where $U'(v)>0$ this follows by integrating $U'(s)\ge U'(v)$ from $d$ to $v$ and using $U(d)>0$,
and where $U'(v)\le 0$ positivity of $U(v)$ suffices.

If $Y-U$ never turns positive (up to isolated zeros), strict order contradicts equal areas
(Lemma~\ref{flight:area}). If the positive component begins at $d=\nu j_*$, it must end at a zero,
since a weak order in either direction forces equality throughout the common interval.
Step~2 excludes an initial interval of equality. If $Y-U$ switches upward at $d>\nu j_*$ and stays positive,
the strict decrease of $U(v)/(v-d)$ implies \eqref{neg:dilate} with $U$ exterior,
contradicting equal durations (Lemma~\ref{neg:profiletest}). Therefore the first positive component $(d,e)$ must
return to $0$ at some $e$. Since $Y'\ge 0$ at $d$ would keep $Y'$ nondecreasing and strictly above $U'$,
we must have $Y'(d)<0$, hence $U'(d)<0$, so $U'$ stays negative on $[d,e]$; likewise $Y'$ stays negative through
$e$ because $Y'(e)\le U'(e)<0$ and $Y''\ge 0$.

\proofstep{2}{A second dilation and strict curvature at neutrality}
On the closed interval $[d,e]$, both $U$ and $Y$ are positive and decreasing,
so $U(v)/v$ and $Y(v)/v$ have strictly negative derivatives through both endpoints.
Let $u(h)$ and $y(h)$ be their respective inverse functions on their common value interval.
Then $y(h)/u(h)>1$ inside the interval and equals $1$ at both ends. Let $r>1$ be the maximum of $y(h)/u(h)$,
attained at arguments $v_1$ and $rv_1$. For all $v\in[d,v_1]$ and in an open neighborhood of $v_1$,
we have $d<rv<e$; setting $h=U(v)/v$ gives $y(h)\le rv$, hence $Y(rv)/r\le U(v)$ with equality at $v_1$.

Set $\lambda=\nu/r<1$, $i=i_0+v_1$, and $j=v_1/\lambda$. Then $I(i)=\lambda E(j)$ and $I'(i)=E'(j)<0$,
while the second-derivative test at the local minimum of $U(v)-Y(rv)/r$ gives $E''(j)/\lambda\le I''(i)$ (for
both one-sided second derivatives if $j$ is a join of $E$), i.e., $E(j)E''(j)\le I(i)I''(i)$.
The height inequality $i/I(i)>j/E(j)$ holds because $i_0>0$. Moreover, for $0<v\le d$,
decrease and positivity of $E$ up to $j$ yield $\lambda E(v/\lambda)\le\nu E(v/\nu)$,
and on $[\nu j_*,d]$ we have $Y\le U$. Combining these inequalities with \eqref{neg:earlierpotential} gives
\[
  K_I(i) > \int_0^{v_1} \lambda E(v/\lambda)\,\dd v = \lambda^2 K_E(j),
\]
producing a pair satisfying \eqref{neg:badpair}, a contradiction. An interval on which $U\equiv Y$ at the start
or before any positive component is similarly impossible: at nonnegative equal slopes the curvatures satisfy
$Y''\ge 0>U''$, and at negative slopes the same argument applies directly with $\lambda=\nu$ at any interior
point of the interval. Because the profiles are piecewise analytic, a first positive component exists whenever
$Y-U$ takes positive values.

Hence $Z_I<Z_E$ throughout open partial time. Since $E'\le\gamma<1/4$,
Lemma~\ref{flight:affine} gives $Z_I<Z_E\le Z_{1/4}$ and $T_E\ge T_{1/4}$.
The affine divided-difference bound \eqref{flight:divdiff}, \eqref{flight:tg},
and \eqref{flight:qbracket} show that the right-hand side of the $T$-equation decreases strictly in $Z$ at fixed
$T_E$, yielding
\[
  (T_I - T_E)^{\displaystyle\cdot} > \frac{T_I - T_E}{2Z_I}.
\]
If the turn lies at a $C^1$ join, the analytic extension from the visited side gives the same trajectory and
first variation, since the slopes agree. The integrating factor has order $t^{-3}$ near the turn,
where $T_I-T_E=O(t^4)$ by Lemma~\ref{flight:response}, and has a finite positive limit at the section.
Thus $T_I>T_E$ at the section. Because the terminal normalization at the common section is identical and positive
on both wings, this establishes $P''>0$ at every neutral match.

\proofstep{3}{Compression deformation of the exterior profile}
To deduce the two-cycle bound from this curvature sign, extend $E$ starting just beyond the tested projection
$h_E$: if its final slope is negative, append a quadratic of constant curvature $M>0$ until the slope reaches $0$
and then continue as a constant, choosing $M$ so large that $E$ remains above half its join value and
$EM>\sup_{I\ge 0}I I''$ on the enlarged interior projection (on a slightly smaller enlargement this supremum is
finite because $I<0$ near $0$); if the final slope is nonnegative, continue affinely with that slope.
Thus $E>0$ is $C^1$, piecewise analytic, and convex on $(0,\infty)$, achieving a minimum at some $d>0$ with
$E'(d)=0$. For $b\ge 1$, define
\begin{equation}\label{neg:compress}
  E_b(v) = \frac{E(\min(bv,d))}{b} + E(\max(v,d)) - E(d).
\end{equation}
Then $E_1=E$, $\partial_b E_b<0$ on $(0,\infty)$, and $E_b$ is $C^1$ in both $(v,b)$ at positive heights (the
derivatives match at $bv=d$ and $v=d$ because $E'(d)=0$). Whenever $E_b'(v)<0$, we have $v<d/b$ and,
for every $0<w\le v$,
\[
  E_b(w) = \frac{E(bw)}{b}, \qquad K_{E_b}(w) = \frac{K_E(bw)}{b^2}.
\]
Hence the slope, curvature product $E_b E_b''$, height ratio $v/E_b(v)$,
and potential ratio $K_{E_b}(v)/E_b(v)^2$ equal the corresponding undilated values at $bv$,
while $I(i)<E_b(v)$ implies $I(i)<E(bv)$. On the appended quadratic arc,
$E_b E_b''$ already exceeds $\sup_{I\ge 0} I I''$. Therefore hypothesis~3 (including both one-sided curvatures at
any join with negative slope) holds for $E_b$ at every $b\ge 1$, and Lemma~\ref{flight:regular} applies to the
compressed pole at $v=0$.

Realize this deformation on the fixed slightly enlarged mechanical projection by setting $X=\xi(A)-\xi(y)$ as in
Lemma~\ref{neg:profiletest}. Then $\ddot X=-g_0(X)-f_0(X)\dot X$ with $g_0=y^{-q}R$ and
$f_0=-\varphi=\dd\omega/\dd X$, both positive on the exterior $X>0$. Keep $g_0$ and the interior primitive
($X<0$) fixed, and on $X>0$ define $\omega_b(X)$ implicitly by
\[
  \int_0^{\omega_b(X)} E_b(v)\,\dd v = \int_0^X g_0(v)\,\dd v.
\]
The left-hand integral increases strictly to $+\infty$ since $E_b\ge E(d)/b$,
and yields exterior force $g_0/(\dd\omega_b/\dd X)=E_b$. Because $\partial_b E_b<0$,
implicit differentiation gives $\partial_b\omega_b>0$ for all $X>0$. Near $0$,
the left-hand integral is analytic in $\sqrt{\omega_b}$ with positive derivative locally uniformly in $b$,
so $\omega_b$ vanishes quadratically at $X=0$ and extends analytically from $X>0$.
In Li\'enard coordinates $(X,Y)=(X,\dot X+\omega_b(X))$, the vector field is $(Y-\omega_b(X),-g_0(X))$,
which rotates clockwise on every periodic orbit; the outward normal is a positive multiple of $(g_0,\dot X)$,
so the variation $(-\partial_b\omega_b,0)$ points strictly inward on the open exterior arc and vanishes on the
interior arc. Consequently, the parameter derivative of the outward return displacement is strictly negative,
and by the boundary comparison of Lemma~\ref{two:annulus} no periodic orbit at a larger parameter can touch a
fixed earlier periodic boundary without coinciding with it. Strict inward motion on the exterior arc excludes
coincidence.

\proofstep{4}{Counting by continuation}
Near any regular periodic orbit, the return map on the fixed section $X=0,
Y>0$ is $C^2$ in launch and $C^1$ in $b$ (since $E_b\in C^1$ implies $\omega_b\in C^2$ on $X>0$,
both sides extend analytically to $X=0$, and the crossings of $X=0$ are transverse). In $(X,\dot X)$,
the deformed field satisfies \eqref{two:well} with $a=-\partial_X\omega_b$ and $g=g_0$,
having a unique damping zero at $X=0$ and strict restoring sign on either side of the mark
(Lemma~\ref{geom:mechlemma}). By Lemma~\ref{two:width}, every periodic orbit in the enlarged projection has two
ordinary turns and crosses $X=0$ twice with forces $E_b,I$. The forward return in launch energy $Y^2/2$ near a
match is $M_I^{-1}\circ M_{E_b}$. Write $D(Y,b)$ for the forward displacement in the section speed $Y>0$.
Since Steps~1--2 use only this composition and the flight and profile hypotheses,
by Lemma~\ref{flight:energy} every neutral match satisfies $D_{YY}>0$ (changing from launch energy to $Y>0$
preserves the sign), while Step~3 gives $D_b<0$.

If three distinct periodic orbits lay in the closed disk at $b=1$, Lemma~\ref{flight:continue}(i) would split any
neutral orbits under a small increase of $b$ to $b_1>1$, producing at least three simple periodic orbits in the
enlarged projection. Fix the innermost and outermost of these simple boundaries; the inner disk contains an open
interval around $Y=0$ on $X=0$, and by the planar index theorem every periodic orbit in the annulus encloses the
inner disk, since the sole equilibrium stays inside it. This keeps $|Y|$ uniformly bounded away from $0$ at its
unique crossing of each ray $X=0,\pm Y>0$. Take the relatively open domain of transverse returns staying in the
open annulus. On every bounded parameter interval, the total variation of $X$ along any periodic orbit in the
annulus is at most twice the horizontal width (as $\dot X=Y-\omega_b(X)$ changes sign only at the two turns) and
$\dot Y=-g_0(X)$ changes sign only at the two crossings of the marked abscissa.
These variation bounds and enclosure of the inner disk bound the perimeters above and away from $0$.
The speed on the closed annulus is bounded above and away from $0$, giving the same bounds on periods.
Subsequential limits of initial points and periods therefore yield regular periodic orbits.
Uniform convergence with time rescaled by period preserves winding number $-1$, excluding repeated traversal.
Step~3 keeps each limit for $b>b_1$ in the open annulus, and the unique positive section crossing identifies the
first return, verifying compactness in Lemma~\ref{flight:continue}(i) and continuing an intermediate simple
periodic orbit to all finite $b\ge b_1$.

However, the smaller exterior section speed $N(0)$ of the intermediate orbit is bounded below by a constant
$c_0>0$ from the inner disk. Choosing $\delta>0$ small, $(N^2)'\ge -2E_b\ge -2E$ keeps $N(\delta)>c_0/2>\delta/2$
uniformly in $b$ and prevents a turn before $\delta$. For $b\delta\ge d$ and $v\ge\delta$,
\eqref{neg:compress} gives $E_b(v)\le E(d)/b+\gamma v<v/4$ once $b$ is sufficiently large.
The strict lower barrier $N=v/2$ in $N'=1-E_b/N$ then prevents any turn at all,
contradicting the existence of the intermediate periodic orbit.
\end{proof}

\subsection{Profile derivatives and source regimes for \texorpdfstring{$q\ge 1/3$}{q at least 1/3}}

For the source comparisons in this subsection and the next, we retain $k,p,\theta,\alpha,\beta$ from
\eqref{neg:chart}--\eqref{neg:required}, write $d_1=\beta$ and $e_1=-\alpha$,
and denote by $b_0$ the smaller root of $X^2-(1+k)X+kP=0$ when $d_1>\theta>0$:
\begin{equation}\label{neg:srcpar}
  \begin{gathered}
    k = 1-q, \qquad p = \frac{A}{1+A}, \qquad
    d_1 = \frac{R(-1)}{1+A}, \qquad e_1 = \frac{R(A)}{1+A}, \\
    \theta = C + \frac{\gamma}{k}, \qquad n = k\theta, \qquad
    P = 1 - \frac{\theta}{d_1}, \qquad c = 1+k-b_0, \qquad b_0 c = kP.
  \end{gathered}
\end{equation}
Set $z=y/(1+y)$, $\sigma=2c/3$, and $\Phi=-F$. Substituting \eqref{neg:srcpar} into \eqref{neg:profiles} and
differentiating in height ($\partial_\omega=\omega_y^{-1}\partial_y$) with $M=\psi'$ on the left and $M=-\psi'$
on the right yields
\begin{align}
  W &= \gamma\Phi + d_1 T - e_1\psi, \qquad
  T = J - \frac{\theta}{d_1}y^k = (P-z)y^k, \notag\\
  J &= \frac{y^k}{1+y}, \qquad \psi = \frac{y^k}{y-A}, \qquad
  \omega = \Phi(y) - \Phi(A), \notag\\
  Z &= -T' = (1-p)z^2(c-z)\frac{z-b_0}{z-p}, \notag\\
  M &= (1-p)^2 z^2(1-z)\frac{\Lambda}{|z-p|^3}, \qquad \Lambda = kp + (q-p)z.
  \label{neg:srcprofile}
\end{align}
In these profile formulas $P$ is a scalar, $M_L,M_R$ are the signed pole slopes,
and $Z$ denotes the smooth slope factor (distinct from the speed asymmetry in Lemma~\ref{neg:last}).
For $0<q<1$ we have $M=|\psi'|>0$, and the signed formulas also apply for negative $q$ in
Subsection~\ref{neg:largesource}.

\begin{lemma}[Slope restrictions at a source]\label{neg:sourceprofile}
In \eqref{neg:chart}, let $A,C>0$ and $0<q<1$, and suppose that a periodic orbit surrounds a strong source in
$y>0$. Then $e_1>0$, $d_1>\theta$, and $0<b_0<k<1<c$. If $q\ge 1/3$ or $A<(1+q)/k$, then
\[
  p < b_0, \qquad p < \frac{2}{3}, \qquad
  E'' > 0, \qquad E' < \gamma, \qquad
  \bigl(I'\le\gamma,\ I''\ge 0\bigr) \Longrightarrow \bigl(I'<-kC,\ y_R>2\bigr),
\]
where $E=W_L$ and $I=W_R$. In this range the first two hypotheses of Lemma~\ref{neg:weighted} hold on slightly
enlarged projections of the orbit.

Moreover, for any $0<q<1$ and $p\ge q$, the right slope bound $I'<-kC$ holds whenever $I''\ge 0$,
$z_R>\max(b_0,\sigma)$, $Z_R>n/d_1$, and $Z_R'<0$.
\end{lemma}

\begin{proof}
At a strong source $R(A)>0$, giving $e_1>0$, and Lemma~\ref{neg:pi} gives $d_1>\theta>0$,
so $0<P<1$ and $0<b_0<k<1<c$. From \eqref{neg:srcprofile},
\[
  E' = \gamma - d_1 Z_L - e_1 M_L, \qquad I' = \gamma - d_1 Z_R + e_1 M_R,
\]
where $\Lambda>0$ and $M=y^2(kA+qy)/[(1+y)|y-A|^3]$ decreases strictly in height on both wings.

By Lemma~\ref{ext:pair}, whenever $p\ge b_0$ and $b_0\le\sigma$, we have $T_L>T_R$ at all positive heights,
which the pole reinforces, excluding any periodic orbit. For $q\ge 1/3$ we have $k\le 2/3<\sigma$,
leaving only $p<b_0<k\le 2/3$. For $q<1/3$ and $A<(1+q)/k$ we have $p<(1+q)/2<2/3<\sigma$,
again excluding $b_0\le p$. In both cases $p<b_0$ and $p<2/3$, which implies
\begin{equation}\label{neg:nam}
  \frac{n}{d_1} = (1-b_0)(k-b_0) < n_A := (1-p)(k-p).
\end{equation}

On the left wing ($0<z<p$), $T>0$ and $Z>0$ increases strictly in $z$ because $z<p<\sigma$ and $(b_0-z)/(p-z)$
increases. Thus $E''>0$ and $E'<\gamma$. The same monotonicity and convexity hold for the two limiting smooth
profiles $J$ (at $b_0=k$) and $T_A=J-(n_A/k)y^k$ (at $b_0=p$). On the right wing,
$I'\le\gamma$ and $I''\ge 0$ force $Z_R>0$ and $Z_R'<0$, hence $z>b_0$ and $z>\sigma>2/3$ (since $(z-b_0)/(z-p)$
increases). Strict log-concavity of $Z_R$ on $z>b_0$ then gives $Z_R>Z(1)=n/d_1$. We claim that
\begin{equation}\label{neg:marked}
  I' < -kC < 0, \qquad y > 2.
\end{equation}
Setting $n_0=n/d_1$, direct division yields
\[
  \frac{Z-n_0}{M} = \frac{(z-p)^2}{(1-p)^2 z^2}\frac{B(z)}{\Lambda}, \qquad
  B(z) = (1-p)z^2(z-k) - n_0\bigl[(1-p)z - p\bigr] > 0.
\]
This ratio increases strictly in $z$: if $p\ge q$, then $\Lambda_z\le 0$ and $B_z=(1-p)[z(3z-2k)-n_0]>0$ since
$3\sigma-2k=2(1-b_0)$ and $2z>k-b_0$; if $p<q$, then $z\Lambda_z<\Lambda$ and
\[
  zB_z - B = (1-p)z^2(2z-k) - n_0 p > 0,
\]
using $z>2/3$ and $p(k-p)\le k^2/4$ for $k\le 2/3$, and $z^2(2z-k)>4/27>1/8\ge q(1-2q)\ge p(k-p)$ for $k>2/3$.
Now $I''\ge 0$ implies $e_1|M'|\le d_1|Z'|$; combining this with $((Z-n_0)/M)'>0$ gives $e_1 M<d_1(Z-n_0)$,
which rearranges to $I'=\gamma-d_1 Z+e_1 M<\gamma-n=-kC$, proving \eqref{neg:marked}.

For $p\ge q$, the ratio argument uses only the right-wing hypotheses listed in the final statement,
proving that assertion as well. In the stated regimes, this gives the $I''$-condition of
Lemma~\ref{neg:weighted}, while the pole signs, restoring signs, and ordinary turns follow from
Lemmas~\ref{geom:disk}, \ref{geom:mechlemma}, and~\ref{neg:profiletest} and persist on slightly enlarged
projections by analyticity and strict positivity at the turns.
\end{proof}

We treat three regimes that imply $p<b_0$, $p<2/3$:
\begin{enumerate}
  \item $1/3\le q<1$ with $F(A)\le 0$ (Lemma~\ref{neg:highnonpositive});
  \item $1/3\le q<1$ with $F(A)>0$ (Lemmas~\ref{neg:highpositive} and~\ref{neg:highlarge});
  \item $0<q<1/3$ with $A<(1+q)/k$ (Lemma~\ref{neg:lowsources}).
\end{enumerate}

\begin{lemma}[Nonpositive section primitive]\label{neg:highnonpositive}
In \eqref{neg:chart}, let $A,C>0$ and $1/3\le q<1$, and suppose that a periodic orbit surrounds a strong source
in $y>0$. For every $A>0$, on the left wing $0<z<p$, take $T,\Lambda,\psi$ from \eqref{neg:srcprofile} and set
$f=|\psi_L|$. In height derivatives,
\begin{equation}\label{neg:ratio}
  \frac{TT''}{(T')^2} > \frac{2-3z}{k-z} \ge \frac{2}{k} \ge \frac{1}{q},
\end{equation}
\begin{equation}\label{neg:poleratio}
  \left(\frac{ff''}{(f')^2} - 3\right)\Lambda^2
  = (p-z)\bigl[(3q-1)\Lambda + (q-p)z(1-z)\bigr].
\end{equation}
The bound $TT''/(T')^2\ge 2/k$ holds also for the limiting profiles $J$ ($b_0=k$) and $T_A$ ($b_0=p$).
If in addition $F(A)\le 0$, then no pair satisfies \eqref{neg:badpair},
and at most two distinct periodic orbits surround the source.
\end{lemma}

\begin{proof}
\proofstep{1}{Left-wing curvature bounds for every section}
By Lemma~\ref{neg:sourceprofile}, $p<b_0<k\le 2/3$. For any positive decreasing function $f$ of height,
$ff''/(f')^2=(\log|f'|)_z/(\log f)_z$. For $T=J[1-(1-P)/(1-z)]$, we have
\[
  0 < (\log T)_z < (\log J)_z = \frac{k-z}{z(1-z)}, \qquad
  (\log Z)_z > \frac{2-3z}{z(1-z)},
\]
using $c>1$ and $(p-z)^{-1}-(b_0-z)^{-1}>0$. Dividing yields \eqref{neg:ratio},
with the weak inequality holding also for the limits $J$ and $T_A$. Applying the same logarithmic identity to
$f=|\psi_L|$ with $|f'|=M$ in \eqref{neg:srcprofile} gives \eqref{neg:poleratio}. In particular,
$p\le q$ implies $ff''\ge 3(f')^2$.

\proofstep{2}{Right curvature and the case $p\le q$}
Assume now $F(A)\le 0$, equivalently $A\ge k/(1+q)$ or $p\ge k/2$. When $p\le q$,
Cauchy's inequality applied to the positive sum $E=\gamma\Phi+d_1 T_L+e_1|\psi_L|$ (with $\gamma\Phi\ge 0$) gives
$EE''>(\gamma-E')^2/q$ via \eqref{neg:ratio} and \eqref{neg:poleratio}.

On the right wing, put $W_0=\gamma\Phi+d_1 T$ and $P_0=1+2q$. We show that at every position with $I>0$, $I'<0$,
and $I''>0$,
\begin{equation}\label{neg:w5}
  I I'' < \frac{(\gamma-I')^2}{q}.
\end{equation}
By \eqref{neg:marked}, $z>2/3\ge k$, $y>2$, $W_0>e_1\psi>0$, and $W_0''>e_1\psi''>0$.
Put $\chi_0=(3z-2)/(z-k)\in(0,1/q]$. From \eqref{neg:srcprofile},
\[
  -(\log Z)_z < \frac{1}{1-z} - \frac{2}{z} = \chi_0\bigl|(\log J)_z\bigr|.
\]
Furthermore, $W_0<d_1 Z J/|J'|$. Indeed, $d_1 Z J/|J'|=d_1 J+\theta k y^k/(z-k)$, whereas partial fractions give
\[
  W_0 = d_1 J + y^k\left[-C + \frac{(1+q)(A-1)}{P_0^2 y} + \frac{qA}{P_0^2 y^2}\right].
\]
Using $A<k/q\le 2$, $y>2$, $\theta k\ge\gamma$, and $\gamma/(z-k)\ge(1+q)/P_0^2$ yields $W_0<d_1 Z J/|J'|$,
whence $W_0 W_0''<\chi_0(d_1 Z)^2$. For the pole term, \eqref{neg:srcprofile} gives
\[
  \frac{\psi\psi''}{(\psi')^2} - \chi_0
  = \frac{z(1-z)}{(z-k)\Lambda^2}\bigl[(2-3k)\Lambda - (q-p)(z-k)(z-p)\bigr] \ge 0:
\]
this is immediate when $q\le p$, and otherwise $(z-k)(z-p)/\Lambda$ increases to $1$ at $z=1$ (since
$\Lambda_z/\Lambda<1/z$) while $2-3k\ge q-p$ by $p\ge k/2$ and $k\le 2/3$.
Applying the difference form of Cauchy's inequality,
\[
  \sqrt{(W_0-e_1\psi)(W_0''-e_1\psi'')}
  \le \sqrt{W_0 W_0''} - e_1\sqrt{\psi\psi''},
\]
yields $\sqrt{I I''}<\sqrt{\chi_0}(d_1 Z-e_1 M)$, proving \eqref{neg:w5}.
Since a pair in \eqref{neg:badpair} requires $I''>0$, this settles $p\le q$.

\proofstep{3}{Using the height ratio when $p>q$}
For the remainder of the proof, $1/3\le q<1/2$ and $q<p<b_0<k$. Set $b=2/5$, $\chi=1/q+b/k$,
$\Phi=\omega-F(A)>0$, and $S=\gamma-W'$. We prove that at any negative slope,
\begin{equation}\label{neg:w9}
  (E + b\Phi S)E'' > \chi S^2, \qquad
  (I + b\Phi S)I'' < \chi S^2 \quad \text{if } I>0,\ I''>0.
\end{equation}
At matching negative slopes $S>0$ is common, so \eqref{neg:w9} forces either $EE''>II''$ or $\Phi_L E''>\Phi_R
I''$. Both exclude \eqref{neg:badpair}: since $I<E$ and $-F(A)\ge 0$,
adding $-F(A)$ to both heights preserves $\Phi_R/I>\Phi_L/E$, so $I I''\ge E E''>0$ would imply $\Phi_R
I''>\Phi_L E''$ as well.

Set $c_0=1+k-p$, $P_1=pc_0/k$, and $T_1=(P_1-z)[z/(1-z)]^k$. On the left ($0<z<p$),
each $f\in\{J,|\psi|,T_1\}$ is positive with $f'<0$, and we show
\begin{equation}\label{neg:w10}
  (f + b\Phi|f'|)f'' > \chi(f')^2.
\end{equation}
On the right ($2/3<z<1$, sufficient by \eqref{neg:marked}), \eqref{neg:w10} holds for $f=\psi$,
while for $f\in\{J,T_1\}$ we have $f'<0$ and
\begin{equation}\label{neg:w11}
  \left(\frac{J}{|J'|} + b\Phi\right)\frac{f''}{|f'|} < \chi.
\end{equation}

\proofstep{4}{Exact polynomial verification and assembly}
Put $R=z(1-z)$, $u=p-z$, $v=k-z$, and $h=(1-p)z^2/k+(2p-1)R/q+p(1-z)^2/(1+q)$, so that $\Phi/\omega_z=-Rh/u$.
Writing $L_f=R f_z/f$ where $f\ne 0$ and $M_f=R(\log|f'|)_z$, the left-hand side of \eqref{neg:w10} divided by
$(f')^2$ equals $M_f(1/L_f+bh/u)$, and in \eqref{neg:w11} we use $L_J$ in place of $L_f$ even at a zero of $T_1$:
\[
  \begin{array}{c|c|c}
    f & L_f & M_f \\ \hline
    J & v & 2-3z + R(k-p)/(uv) \\
    |\psi| & \Lambda/u & 2-3z + R\bigl((q-p)/\Lambda + 3/u\bigr) \\
    T_1 & u(c_0-z)/(P_1-z) & (1-z)(2c_0-3z)/(c_0-z)
  \end{array}
\]
Subtracting $\chi$ and clearing positive denominators produces the numerators
\begin{align*}
  N_J &= \bigl((2-3z)uv + R(k-p)\bigr)(u + bhv) - \chi u^2 v^2, \\
  N_\psi &= \bigl((2-3z)\Lambda u + R((q-p)u + 3\Lambda)\bigr)(u^2 + bh\Lambda) - \chi \Lambda^2 u^2, \\
  N_L &= (1-z)(2c_0-3z)\bigl(P_1-z + bh(c_0-z)\bigr) - \chi(c_0-z)^2 u, \\
  N_R &= (1-z)(2c_0-3z)(u + bhv) - \chi(c_0-z)uv.
\end{align*}
Parameterize the domain by $q=(2+3x)/(6+6x)$ ($x\ge 0$), $p=(q+yk)/(1+y)$ ($y>0$),
and $z=pt/(1+t)$ on the left or $z=(2+3t)/(3+3t)$ on the right ($t>0$). After reduction in $\Q(x,y,t)$,
all six expressions $N_J,N_\psi,N_L$ (left) and $-N_J,N_\psi,-N_R$ (right),
together with every denominator and domain factor, have strictly positive coefficients and retain terms of
degree~$0$ in $x$.

Since $P_1<P<1$, $T$ is a convex combination of $J$ and $T_1$. On the left,
\eqref{neg:w10} is preserved under positive sums by Cauchy's inequality; applying it to $E-\gamma\Phi=d_1
T_L+e_1|\psi_L|$ and adding back $\gamma\Phi\ge 0$ yields the first bound in \eqref{neg:w9}.
On the right at $I''>0$, multiplying \eqref{neg:w11} by $|f'|$ preserves the inequality under positive sums;
applying it to $T$ and using $W_0<d_1 Z J/|J'|$ gives $(W_0+b\Phi d_1 Z)W_0''<\chi(d_1 Z)^2$.
Subtracting $e_1\psi$ (which satisfies \eqref{neg:w10}) via the difference form of Cauchy's inequality yields the
second bound in \eqref{neg:w9}. Hence \eqref{neg:badpair} is excluded,
and Lemma~\ref{neg:weighted} bounds every periodic disk (hence the nest) by at most two distinct cycles.
\certref{cert_11_indef_sources.py}{verify_shifted_curvature_signs}
  {$1/3\le q<1/2$, $q<p<1-q$, and either $0<z<p$ or $2/3<z<1$ in the table and numerators of Step~4.}
  {The derivative identities hold. The triples $(N_J,N_\psi,N_L)$ on the left and $(-N_J,N_\psi,-N_R)$ on the
  right are strictly positive, including at $q=1/3$.}
\end{proof}

\begin{lemma}[Positive section primitive]\label{neg:highpositive}
In \eqref{neg:chart}, let $A,C>0$, $1/3\le q<1$, and $F(A)>0$, and suppose that a periodic orbit surrounds a
strong source in $y>0$. At every right position with $I>0$, $I''>0$, and $I'\le\gamma$, we have
\begin{equation}\label{neg:u1}
  q I I'' < (I'+kC)^2, \qquad \frac{1}{y} < \frac{q}{2-q}.
\end{equation}
Set $r_+=(1+\sqrt{1+4kC})/(2k)$ and $c_+=1+(2q-1)r_+$. If $c_+>0$, then at most two distinct limit cycles
surround the source.
\end{lemma}

\begin{proof}
\proofstep{1}{Partition by the oblique direction}
The condition $F(A)>0$ is equivalent to $A<k/(1+q)$, whence $p<k/2\le q$. Applying Lemma~\ref{neg:sourceprofile},
we split into three regimes:
\begin{enumerate}
  \item $c_+>0$ and $Ar_+\ge t$: then $p>1/2-q$ (automatic for $q\ge 1/2$,
  while for $q<1/2$ we have $r_+<1/(1-2q)$ and hence $A>t(1-2q)$); we compare curvatures directly in Step~3.
  \item $c_+>0$ and $Ar_+<t$: we pass to the positive oblique chart in Step~4.
  \item $c_+\le 0$ (which forces $q<1/2$ and $C\ge q/(1-2q)^2$): only \eqref{neg:u1} is claimed here; the
  remaining large-$C$ count is handled separately in the next lemma.
\end{enumerate}

\proofstep{2}{Interior curvature bound \eqref{neg:u1}}
Rescale by $d_1$, putting $c=C/d_1$, $\ell=\gamma/d_1$, $n_0=kc+\ell<n_A$ (by \eqref{neg:nam}), and $r=e_1/d_1$.
At a right position with $I>0$, $I''>0$, and $I'\le\gamma$, \eqref{neg:marked} gives $x:=1/y<1/2$.
Set $\Delta=(1+x)(1-Ax)$ and use subscripts for $x$-derivatives:
\begin{align*}
  \frac{I}{d_1} &= x^{-k}(-c + xK), \qquad \omega_x = -\Delta x^{-1-k}, \\
  K &= \frac{1}{1+x} - \frac{r}{1-Ax} - \frac{\ell(1-A)}{q} + \frac{\ell Ax}{1+q}, \\
  a &= -\frac{I'}{d_1} - kc = \frac{xB}{\Delta} > 0, \\
  B &= qK + xK_x - kc(1-A-Ax)
     = \frac{q-kx}{(1+x)^2} - r\frac{q+kAx}{(1-Ax)^2} - n_0(1-A-Ax).
\end{align*}
Because $A<1/2$ and $\Delta_x=1-A-2Ax>0$, convexity ($I''>0$) yields $a_x>0$ and $B+xB_x>0$.
Dropping the negative pole contribution gives
\[
  \frac{q-(2-q)x}{(1+x)^3} > n_0(1-A-2Ax),
\]
so in particular $x<q/(2-q)$, and $I>0$ with $K<1/(1+x)$ gives $c<x/(1+x)<q/2$. Moreover,
\[
  qK_x + xK_{xx} \le -\frac{q-(2-q)x}{(1+x)^3} + \frac{\ell Aq}{1+q} < 0,
\]
because $A<k/(1+q)$ and $x<q/(2-q)$ imply $1-A-2Ax>Aq/(1+q)$ via the exact positive margin
$1-\frac{k}{1+q}(\frac{2+q}{2-q}+\frac{q}{1+q})>0$ on $1/3\le q<1$. Therefore
\[
  B - xB_x - q\left(K-\frac{c}{x}\right)
  = -x(qK_x+xK_{xx}) + c\left[\frac{q}{x} - k(1-A)\right] > 0.
\]
Setting $\chi_1=xB_x/B-x\Delta_x/\Delta$ (with $1+\chi_1>0$ by convexity) yields
\[
  \frac{q I I''}{(d_1 a)^2} = \frac{q(K-c/x)}{B}(1+\chi_1) < (1-\chi_1)(1+\chi_1) \le 1,
\]
proving \eqref{neg:u1}.

\proofstep{3}{Exterior curvature when $Ar_+\ge t$ and $p\ge 1/2-q$}
By \eqref{neg:u1}, to exclude \eqref{neg:badpair} (where $I''>0$ and $I'=E'<-kC$ by \eqref{neg:marked}) it
suffices to prove
\begin{equation}\label{neg:u2}
  q E E'' \ge (-E'-kC)_+^2, \qquad u_+ = \max(u,0).
\end{equation}
For nonnegative convex profiles with assigned real constants $C$, inequality \eqref{neg:u2} is preserved under
positive linear combinations of profiles and constants by Cauchy's inequality and subadditivity of $(\cdot)_+$.
By Lemma~\ref{neg:highnonpositive} (whose left bounds require no sign on $F(A)$),
\eqref{neg:u2} holds with assigned constant $0$ for $|\psi_L|$, $J$, and $T_A$ via
\eqref{neg:ratio}--\eqref{neg:poleratio}.

Because $r_+$ solves $kr^2-r-C=0$, the assumption $Ar_+\ge t$ gives $C\ge C_b:=k(t/A)^2-t/A$.
Define the critical smooth profile
\[
  d_b = \frac{t^2[k-(1+q)A](1+A)^2}{A^2}, \qquad W_b = -\gamma F + d_b T_A.
\]
Algebraically $kC_b+\gamma=d_b n_A$, so the smooth part of $E$ minus $W_b$ equals $(d_1-d_b)J-(C-C_b)y^k$,
a positive multiple of a convex combination of $J$ and $T_A$ (since $0\le k(C-C_b)<(d_1-d_b)n_A$),
to which we assign the nonnegative constant $C-C_b$. At height $\omega=0$ ($y=A$),
\[
  W_b(0) = 0, \qquad
  W_b'(0) = t^2\bigl[q(1+q) - (k-2p)(1+k-2p)\bigr] \ge 0
\]
precisely because $p\ge 1/2-q$; strict convexity then gives $W_b>0$ on the exterior. Moreover,
\[
  W_b'(0) + kC_b = d_b(1-p)\bigl[k - p - p^2(1+k-2p)\bigr] > 0
\]
since $p<k/2$ and $k\le 2/3$, so $W_b'+kC_b>0$ throughout the exterior and \eqref{neg:u2} holds trivially for
$W_b$ with assigned constant $C_b$ (even if $C_b<0$). Summing proves \eqref{neg:u2},
excluding \eqref{neg:badpair} and yielding the two-cycle bound via Lemma~\ref{neg:weighted}.

\proofstep{4}{Two positive damping roots when $c_+>0$ and $Ar_+<t$}
Apply the positive oblique chart \eqref{neg:plus} directly to the quadratic field. Here $Q>1/q>1$, $B,\hat C>0$,
and since $(1+2Q)k-B=2/c_+$,
\[
  4(Q-1)\left[\frac{Q(Q+1)B^2}{(1+2Q)^2(Q-1)} - \hat C\right]
  = k^2 - \frac{B^2}{(1+2Q)^2} > 0.
\]
With $r=r_+$, $\tilde b=(dr+e)/c_+$, $d=1-A$, and $y_0=(\tilde b-td)/(r+t)$,
the divergence line $x=-t(d+y)$ has $Y=(r+t)(y-y_0)$. At $y=A$
this line meets the nullcline $\dot y=0$ at $x=-t$. This point lies strictly
inside the disk by the chord argument in Lemma~\ref{neg:direction}. Since the
whole disk has $Y>0$, we get $y_0<A$.
Set $J_1=kr-qt$ and $H_1=J_1-t>0$. On the line, compute
$-\dot Y=\dot x-r\dot y$ using $C=kr^2-r$. Its values at $-1$ and $A$
are $R(-1)$ and $R(A)$, and its leading coefficient is $(r+t)H_1$.
Interpolation and differentiation give
\begin{align*}
  d_1 - e_1 &= (r+t)(dJ_1 - c_+ y_0), \\
  -\dot Y &= D_0(y) := (r+t)H_1(y-A)(1+y) - (d_1-e_1)(y-A) + e_1(1+A), \\
  \frac{D_0'(A)}{r+t} &= c_+(y_0-A) + Ar - t < 0.
\end{align*}
By \eqref{neg:plusline}, $(1+2Q)D_0$ equals $Y$ times the relative divergence on $Y>0$.
By zero divergence flux it takes both signs on the periodic disk; since its leading coefficient is positive while
$D_0(A)>0$ and $D_0'(A)<0$, it has two simple real roots above $A$, giving positive new ordinates $0<Y_u<Y_v$ and
$\hat g<0$. At both roots $\dot X=c_+\dot y=-c_+ t(y-A)(1+y)<0$. Lemma~\ref{geom:mechlemma} places the mark below
any crossed root, and its positive trace puts the mark strictly below $Y_u$. Negating $X$, reversing time,
dividing $(X,Y)$ by $(BY_u,Y_u)$, and multiplying time by $BY_u$ puts the field into the form \eqref{below:eq}
with exponent $Q>1$, $K=Y_v/Y_u>1$, quadratic coefficient $\hat C/B^2$,
positive corrected coefficient $\frac{Q(Q+1)}{(1+2Q)^2(Q-1)}-\frac{\hat C}{B^2}>0$,
positive restoring parameters $u,V>0$, and sink ordinate in $(0,1)$. Proposition~\ref{two:below} therefore bounds
the nest by at most two cycles.
\certref{cert_11_indef_sources.py}{verify_high_positive_and_large_bounds}
  {$1/3\le q<1$, $0<A<k/(1+q)$ and the boundary and oblique coefficients in Steps~3--4.}
  {The Step~2 margin $1-\frac{k}{1+q}(\frac{2+q}{2-q}+\frac{q}{1+q})$ is positive.
  The identities for $k C_b+\gamma$, the section slope $W_b^{\prime}(0)$ and the corrected oblique coefficient hold.
  Restricting the vector field to the divergence line verifies the formulas for
  $d_1-e_1$, $D_0(y)$ and $D_0'(A)$.}
\end{proof}

\begin{lemma}[Large quadratic coefficient]\label{neg:highlarge}
In \eqref{neg:chart}, assume $1/3\le q<1/2$, $0<A<k/(1+q)$, and $C\ge q/(1-2q)^2$.
Then a strong source in $y>0$ is surrounded by at most two distinct limit cycles.
\end{lemma}

\begin{proof}
Take a periodic orbit about the source and set $s=1-2q\in(0,1/3]$. We apply Lemmas~\ref{neg:sourceprofile},
\ref{neg:highnonpositive}, and~\ref{neg:highpositive} to exclude \eqref{neg:badpair} and conclude by
Lemma~\ref{neg:weighted}.

\proofstep{1}{Consequences of the curvature comparison}
At a putative pair in \eqref{neg:badpair}, put
\[
  b = 1 - \frac{(1+q)A}{k} > 0, \qquad S = -I' - kC > 0, \qquad
  h = \frac{n}{S}, \qquad x = \frac{1}{y_R}, \qquad L = y_L = Au.
\]
Here $\gamma F(A)=t^2 b A^{-q}$. Set $R_0=I''/(S x^k)>0$ and $V=\gamma F(A)x^k R_0$. On the left,
$H=E+\gamma F=d_1 T_L+e_1|\psi_L|$ satisfies $HH''\ge 3(H')^2$ by \eqref{neg:ratio}--\eqref{neg:poleratio} (since
$2/k\ge 3$), whereas \eqref{neg:u1} gives $EE''\le II''<S^2/q$. Thus $F(L)>0$, and since $E''<I''$,
\begin{equation}\label{neg:vlarge}
  VS > \gamma F(L)E'' > 3(S+n)^2 - \frac{S^2}{q}, \qquad
  s\sqrt{V} > \sqrt{6kq} > 1.
\end{equation}
The second bound uses $V>6n$ together with $C\ge q/s^2$ (giving $n=kC+\gamma>kq/s^2$) and $6kq\ge 4/3>1$ on
$1/3\le q<1/2$. Dropping the negative leading term in $F(L)>0$ gives $u>q/(1+q)\ge 1/4$.

\proofstep{2}{Bounding the section ordinate}
Set $\Delta=(1+x)(1-Ax)$, $f=(q-kx)/(1+x)^2$, and $B=d_1 f-e_1(q+kAx)/(1-Ax)^2-n(1-A-Ax)$.
As in the proof of \eqref{neg:u1}, $S=xB/\Delta$, $0<x<q/(2-q)<1/3$, $\Delta>1$, and $B>0$.
Both subtracted terms divided by $f$ increase strictly in $x$ (for the last term,
$A<1/2$ and $x<1/3$ give $A/(1-A-Ax)<3/2<k/(q-kx)+2/(1+x)$). Hence
\begin{align}
  0 < R_0 &= \frac{1 + xB_x/B - x\Delta_x/\Delta}{\Delta} \notag\\
          &< \frac{1 - kx/(q-kx) - 3x/(1+x) + Ax/(1-Ax)}{\Delta}
           \le \frac{f}{q\Delta} < 1,
  \label{neg:rlarge}
\end{align}
using $Ax/(1-Ax)<x/(1+x)$ and $(1+x)^{-2}\ge 1-2x/(1+x)$. Writing $\kappa=t^2 b/V$,
we have $\kappa<t^2 s^2\le 1/25$ (since $s/(1+2q)\le 1/5$ on $[1/3,1/2)$), whence
\begin{equation}\label{neg:alarge}
  \frac{A}{x} = \kappa^{1/q} x^{s/q} R_0^{1/q} < \frac{R_0^2}{625}, \qquad
  (Ax)^{2q} = \kappa^2 x^2 R_0^2 < \frac{1}{75^2}.
\end{equation}

\proofstep{3}{Lower bound on the distance from the section}
Set $\delta=1-u$ and $a(y)=(k-qy)/(1+y)^2$. From \eqref{neg:srcprofile} and the matched slopes,
\begin{align*}
  S + n &= d_1 Z_L + e_1 M_L = d_1 Z_R - e_1 M_R, \\
  Z_L &= \frac{A u^2[a(L)-n/d_1]}{(1+L)\delta}, &
  Z_R &= \frac{xf + n/d_1}{\Delta} > qxR_0, \\
  M_L &= \frac{u^2(k+qu)}{(1+L)\delta^3}, &
  M_R &= \frac{x(q+kAx)}{(1+x)(1-Ax)^3}.
\end{align*}
Because $u>q/(1+q)$, both $u/\delta>q$ and $(k+qu)/\delta>1$, so $(1+L)M_L>q^2$. By \eqref{neg:alarge},
$A<1/1875$ and $k/q\le 2$, which gives $M_R/M_L<11x/(10q)$. Combining \eqref{neg:rlarge} with
$(1-kx/q)(1+11x/(10q))\le 1+13x/10<(1+x)^2$ yields $R_0(1+M_R/M_L)<1$,
and therefore $S+n\ge d_1 Z_R/(1+M_R/M_L)>d_1 qxR_0^2$.

Put $\eta=d_1 Z_L/(S+n)\in(0,1)$. Logarithmic differentiation gives
\begin{align*}
  \frac{E''}{S+n} &= \frac{A^q u^{1+q}}{(1+L)\delta^2}\bar B, \qquad
  \bar B = \eta B_Z + (1-\eta)B_M, \\
  B_Z &= 2 - u - L\delta\left(\frac{1}{1+L} - \frac{a_y(L)}{a(L)-n/d_1}\right), \\
  B_M &= 2 + u + u\delta\left(\frac{q}{k+qu} - \frac{A}{1+L}\right).
\end{align*}
Immediately $B_M>2+u$. Also $B_Z>1$: indeed $B>0$ gives $n/d_1<f/(1-A-Ax)\le q-kx$ (as $A<x/625$),
$|a_y|\le 2-q$, and $a(L)-n/d_1>s+kx-(2-q)A>9x/20$, so the entire term subtracted from $2-u$ is less than
$\delta$. Now $E''<I''$ yields
\[
  \delta^2 > \frac{\kappa(1+h)u^{1+q}\bar B}{1+L}.
\]
Using \eqref{neg:alarge} and $Z_L<Au^2k/[(1+L)\delta]$ gives
\[
  f_0 := \frac{Z_L}{qxR_0}
  < \frac{(k/q)\kappa^{1/q-1/2} x^{s/q} R_0^{1/q-1} u^{(3-q)/2}}{\sqrt{(1+L)(1+h)\bar B}}
  < \frac{2R_0}{125},
\]
whence $\eta<f_0/R_0<2/125$ and $\bar B>\eta+(1-\eta)(2+u)>2$ (using $u>1/4$).

\proofstep{4}{Contradiction from the interior potential}
Since $y_R>(2-q)/q>3$ and $A<1/1875$, we have $0<-F(y_R)<y_R^k/k$ and $|F(y_R)|/F(A)<\gamma R_0/(kV)<1$.
Hence the primitive of $-\gamma F$ from the section has negative value $\tfrac{1}{2}\gamma[F(y_R)^2-F(A)^2]<0$ at
$y_R$. On the right wing $T\omega_y\le J\omega_y\le y^{-2q}$ and $\psi\omega_y=(1+y)y^{-1-2q}$; integrating from
$A$ to $y_R$ and using $K_I(i)>0$ from \eqref{neg:badpair} gives
\[
  0 < K_I(i) < d_1\frac{x^{-s}}{s} - e_1\frac{A^{-2q}[1-(Ax)^{2q}]}{2q}.
\]
On the other hand, $e_1/d_1=(Z_R-Z_L)/(M_L+M_R)>(1-f_0)qxR_0/(M_L+M_R)$.
Dividing the subtracted term by the first term and using $A^q=\kappa x^k R_0$ and $s+1=2k$, the ratio exceeds
\[
  \frac{s(1-f_0)[1-(Ax)^{2q}]}{2\kappa^2 R_0(1+M_R/M_L)}\frac{(1+L)\delta^3}{u^2(k+qu)}
  > s\sqrt{V}(1+h)^{3/2}
    \frac{(1-f_0)[1-(Ax)^{2q}]\bar B^{3/2} u^{(3q-1)/2}}{2t\sqrt{b(1+L)}R_0(1+M_R/M_L)(k+qu)}.
\]
Since $b(1+L)<1$, $u^{(3q-1)/2}\ge(1/4)^{1/4}=1/\sqrt{2}$, $2t\le 6/5$, and $k+qu<1$,
combining \eqref{neg:vlarge}, \eqref{neg:alarge}, and Step~3 bounds this ratio below by $(123/125)(1-1/75^2)\cdot
2/(6/5)>1$, contradicting $K_I(i)>0$. Thus \eqref{neg:badpair} is impossible,
and Lemma~\ref{neg:weighted} gives the two-cycle bound.
\certref{cert_11_indef_sources.py}{verify_high_positive_and_large_bounds}
  {The rational endpoint values in Steps~1--4 for $1/3\le q<1/2$.}
  {The two factorizations in $q$ and the numerical comparisons hold, including $(123/125)(1-1/75^2)\,2/(6/5)>1$.}
\end{proof}

\subsection{Repelling equilibria at lower indefinite indices}

\begin{lemma}[Low index and small or intermediate damping ratio]\label{neg:lowsources}
In \eqref{neg:chart}, let $0<q<1/3$, $C>0$, and $0<A<(1+q)/k$. Then a strong source in $y>0$ is surrounded by at
most two distinct limit cycles.
\end{lemma}

\begin{proof}
\proofstep{1}{Potentials and shifted consequences of a bad pair}
Take a periodic orbit in the nest and put $s=1-2q\in(1/3,1)$. Lemma~\ref{neg:sourceprofile} gives
\eqref{neg:nam}, $E''>0$, $E'<\gamma$, and \eqref{neg:marked}. Suppose there is a pair $(i,j)$ satisfying
\eqref{neg:badpair}, and write $T=\gamma-W'>0$ for the common slope deficit.
Direct differentiation shows that the primitive
\begin{equation}\label{neg:primitive}
  \widehat K(y)
  = \frac{\gamma F(y)^2}{2}
    + \frac{A(d_1-\theta)+e_1}{2q}y^{-2q}
    + \frac{d_1-e_1-\theta(1-A)}{s}y^s
    - \frac{\theta}{2k}y^{2k}
\end{equation}
satisfies $\dd\widehat K/\dd\omega=W$, so $K_E=\widehat K(y_L)-\widehat K(A)$ and $K_I=\widehat K(y_R)-\widehat
K(A)$. Because $0<I<E$, adding any common positive constant to $K_I,K_E$ or to $i,j$ preserves the strict ratio
inequalities in \eqref{neg:badpair}. Multiplying them by the ordered positive quantities $(II'')^2\ge(EE'')^2$ gives
\begin{equation}\label{neg:m2}
  \begin{aligned}
    \widehat K(y_R)(I'')^2 &> \widehat K(y_L)(E'')^2 && \text{if } \widehat K(A)>0, \\
    \Phi(y_R)I(I'')^2 &> \Phi(y_L)E(E'')^2 && \text{if } \Phi(A)>0.
  \end{aligned}
\end{equation}
We contradict the first inequality when $A\le 1$ (Steps~2--3) and a positive linear combination of both when
$1<A<(1+q)/k$ (Steps~4--5), concluding by Lemma~\ref{neg:weighted}.

\proofstep{2}{Case $A\le 1$: right-position and left-potential bounds}
Suppose $A\le 1$. At any right position with $I'\le\gamma$ and $I''\ge 0$, we claim
\begin{equation}\label{neg:l1}
  x := \frac{1}{y} < \frac{2q}{3-2q} \le \frac{2}{7}.
\end{equation}
Write $Z$ as a convex combination of the negative height derivatives of $J$ and $J-(n_A/k)y^k$.
On $2/3<z\le 1-2q/3$, the latter negative height derivative $(1-p)z^2(1+k-p-z)$ is nondecreasing in $z$ since
$2(1+k-p)/3\ge 1-2q/3$. For $J$, the expression $(1-p)z^2(1-z)(z-k)/(z-p)$ increases strictly on $2/3<z\le k$
(product of positive strictly decreasing and nonpositive strictly increasing factors) and also on $k<z\le 1-2q/3$
(where its logarithmic derivative exceeds $2-3/(2q)+3/q-1/(k-1/2)>0$). Hence $Z'<0$ requires $z>1-2q/3$,
proving \eqref{neg:l1}.

Moreover, if $I>0$ at a right position satisfying \eqref{neg:l1}, then for all $0<y\le A$,
\begin{equation}\label{neg:l2}
  \widehat K(y) > \frac{A(d_1-\theta)+e_1}{2q}y^{-2q} > 0.
\end{equation}
Indeed, $I>0$ yields $d_1-e_1>(1+1/x)C+\gamma(1-A)/q-\gamma Ax(1+x)/(1+q)$.
Expanding $F^2$ and dropping the squared remainder after the leading term gives
\[
  \theta(1-A) + \frac{s\theta y}{2k} - \frac{s\gamma F(y)^2}{2y^s}
  \le C + \frac{\gamma(1-A)}{q} - \frac{s\gamma A}{k(1+q)y}
  < d_1 - e_1,
\]
using $s/k\ge 1/2$ and $Ax(1+x)\le 18/49<1/2$, which establishes \eqref{neg:l2}.

\proofstep{3}{Case $A\le 1$: comparison of the two potentials}
By \eqref{neg:l2}, $\widehat K(A)>0$. We contradict the first inequality of \eqref{neg:m2} by proving
\begin{equation}\label{neg:l3}
  qs\,\widehat K(y_L)(E'')^2 > T^3, \qquad qs\,\widehat K(y_R)(I'')^2 < T^3.
\end{equation}
On the left, assign $K_f=A(1-v/k)y^{-2q}/(2q)$ to $f=J-vy^k/k$ ($v\in\{0,n_A\}$) and $K_f=y^{-2q}/(2q)$ to
$f=|\psi_L|$. We prove $qsK_f(f'')^2>(-f')^3$ for all three; since H\"older's inequality with exponents $3$ and
$3/2$ preserves this bound under positive sums, applying it to $E+\gamma F$ (whose assigned sum is the right-hand
side of \eqref{neg:l2}) proves the first inequality in \eqref{neg:l3}. Writing $y=Au$, $\delta=1-u$,
and $a(y)=(k-qy)/(1+y)^2$, direct differentiation reduces the three inequalities to
\[
  s\left(1-\frac{v}{k}\right)B^2 > 2(1+y)\delta^3\bigl(a(y)-v\bigr), \qquad
  B = 2 - u - y\delta\left(\frac{1}{1+y} - \frac{a_y(y)}{a(y)-v}\right)
\]
for $v\in\{0,n_A\}$, and, for the pole,
\[
  sB_{\psi}^2 > 2(1+y)\delta(k+qu), \qquad
  B_{\psi} = 2 + u + u\delta\left(\frac{q}{k+qu} - \frac{A}{1+y}\right).
\]

On the right, use \eqref{neg:l1} and set $\Delta=(1+x)(1-Ax)$, $f=(q-kx)/(1+x)^2$, $g=(q+kAx)/(1-Ax)^2$,
and $T=[n+x(d_1 f-e_1 g)]/\Delta$, so $I''=x^{1+k}T_x/\Delta>0$. Since $0<-x^k F(y_R)\le 1/k+Ax^2/(1+q)$ and
$\gamma<k\theta$,
\[
  \frac{\gamma x^{2k}F(y_R)^2}{2} - \frac{\theta}{2k}
  < \theta Ax^2\left[\frac{1}{1+q} + \frac{kAx^2}{2(1+q)^2}\right]
  < \frac{\theta Ax^2}{2q},
\]
and dropping the nonpositive term $-\theta(1-A)/s$ gives
\begin{equation}\label{neg:l4}
  qs\,x^{2k-1}\widehat K(y_R) < H := q(d_1-e_1) + \tfrac{1}{2}sx(Ad_1+e_1).
\end{equation}
With $Y=T\Delta/x>0$ and $Z=\Delta^2 T_x>0$ (and $H>0$ by $K_I>0$ and \eqref{neg:l2}),
\eqref{neg:l4} reduces the second inequality of \eqref{neg:l3} to $HZ^2<\Delta^3 Y^3$,
which follows by the AM--GM inequality from the stronger linear bound $H+2Z<3\Delta Y$. Setting
\[
  m = \bigl[3q(1-A) + \tfrac{1}{2} + q\bigr]\frac{x}{q}\left(1+\frac{17x}{12}\right) > 0,
\]
the three coefficients of $3\Delta Y-H-(2+m)Z$ in $d_1,n,e_1$ are
\begin{align*}
  &(\Delta+2x\Delta_x)f - 2x\Delta f_x - q - \tfrac{1}{2}sxA - m\bigl[(f+xf_x)\Delta - x\Delta_x f\bigr], \\
  &\frac{3\Delta}{x} + (2+m)\Delta_x, \\
  &-(\Delta+2x\Delta_x)g + 2x\Delta g_x + q - \tfrac{1}{2}sx + m\bigl[(g+xg_x)\Delta - x\Delta_x g\bigr].
\end{align*}
Substituting $q=1/[3(1+j)]$ and $A=1/(1+\chi)$ ($j,\chi\ge 0$), with $u=t/(1+t)$ on the left and
$x=2q/[(3-2q)(1+t)]$ on the right ($t>0$), all six reduced numerators and denominators (as well as every domain
factor) have strictly positive rational coefficients, including terms of degree~$0$ in both $j$ and $\chi$
(covering $q=1/3$ and $A=1$). This proves \eqref{neg:l3}.

\proofstep{4}{Case $1<A<(1+q)/k$: positivity of the two shifts}
Now assume $1<A<(1+q)/k$, and put $d=1-A$, $\Omega=(1+y)(y-A)$, $G=y^2/k-dy/q+A/(1+q)$, $\Phi=y^{-1-q}G>0$,
and $\omega_y=y^{-2-q}\Omega$. By \eqref{neg:nam},
\begin{equation}\label{neg:m1}
  0 < \frac{\theta}{d_1} < v_* := \frac{k-qA}{k(1+A)^2}.
\end{equation}
We verify $\widehat K(A)>0$: at the right position, $y>2$ and $A<(1+q)/k$ in
\[
  0 < y^{1-k}I = \frac{d_1 y}{1+y} - \frac{e_1 y}{y-A} - Cy - (1+q)dt^2 + \frac{qAt^2}{y}
\]
give $e_1-d_1<(5/2)\gamma/k<(5/2)\theta$, while \eqref{neg:m1} gives $d_1/\theta>4k/s$ (since $A>1$).
Dividing the last three terms of \eqref{neg:primitive} at $y=A$ by $\theta A^{1-2q}/(2s)$ therefore yields more
than $(4k-s)/q-5-sA/k>7-5-2=0$. Hence both inequalities in \eqref{neg:m2} apply.
We contradict their positive weighted sum by showing that
\[
  \mathcal V = qk\bigl[(1+q)\Phi W + s\widehat K\bigr]\frac{(W'')^2}{(\gamma-W')^3}
\]
satisfies $\mathcal V_L>2>\mathcal V_R$.

\proofstep{5}{Case $1<A<(1+q)/k$: opposite inequalities for the weighted sum}
Replace $(d_1,\theta,e_1,\gamma)$ by linear parameters $(u,v,r,g)$ at fixed $q,A$, and define
\begin{align*}
  f &= \frac{u}{1+y} - v - \frac{r}{y-A}, \\
  \widetilde K &= \frac{A(u-v)+r}{2q} + \frac{u-r-vd}{s}y - \frac{v}{2k}y^2, \\
  P &= \frac{qk}{2}\left[(1+q)Gf + s\widetilde K + \frac{3gG^2}{2y^2}\right], \\
  T &= -\frac{y^2(kf+yf_y)}{\Omega}, \qquad X = -\frac{y^2 T_y}{\Omega}.
\end{align*}
At the true parameters $(d_1,\theta,e_1,\gamma)$, we have $T=\gamma-W'$, $W''=y^q X$,
and $\mathcal V=2PX^2/T^3$; note that $P$ increases with $g$ while $T,X$ do not depend on $g$.

On the left ($0<y<A$), each of the three extreme rows $(1,0,0,0)$, $(1,v_*,0,0)$,
and $(0,0,1,0)$ has $T>0$, $X>0$ and $PX^2>T^3$.
The calculation below checks all three signs separately. They imply $P>0$. By H\"older's inequality,
$T<P^{1/3}X^{2/3}$ is preserved under positive linear combinations; taking weights $d_1-\theta/v_*$,
$\theta/v_*$, $e_1$ (positive by \eqref{neg:m1}) and adding back $g=\gamma>0$ proves $\mathcal V_L>2$.

On the right ($y>2$), put $\rho=kG/y>0$. Each of the three rows $(1,0,0,0)$, $(1,v_*,0,kv_*)$,
and $(0,0,1,0)$ satisfies $P<3\rho^2 T-2\rho^3 X$. Taking the same positive weights gives $g=k\theta>\gamma$,
so the inequality holds at the true parameters too. Since $T,X>0$ at the tested right position, the exact identity
\[
  T^3 - (3\rho^2 T - 2\rho^3 X)X^2 = (T-\rho X)^2(T+2\rho X) \ge 0
\]
yields $2PX^2<2T^3$, i.e., $\mathcal V_R<2$, contradicting \eqref{neg:m2}.

The six row inequalities and the six additional signs on the left are checked in FLINT integer arithmetic using the parameterization
\[
  q = \frac{a}{3(1+a)}, \qquad
  A = \frac{k+(1+q)b}{k(1+b)}, \qquad
  y = \begin{cases} Ac/(1+c) & \text{on the left}, \\ 2+c & \text{on the right}, \end{cases}
  \qquad a,c>0,\ b\ge 0.
\]
All substitution denominators and domain factors are strictly positive on $b\ge 0$,
and in all twelve tests the reduced numerators and denominators have a common strict coefficient sign with nonzero
terms of degree~$0$ in $b$ (for the six row inequalities the term counts are $(2028,6912)$, $(2614,6072)$,
$(2489,5887)$ on the left and $(396,242)$, $(484,251)$, $(540,451)$ on the right).
\certref{cert_11_indef_sources.py}{verify_low_source_small_A, verify_low_source_intermediate_A}
  {\eqref{neg:primitive}, the left profile tests and right coefficients of Step~3 for $0<q\le 1/3$, $0<A\le 1$,
  and the three rows on each wing in Step~5 for $0<q<1/3$, $1\le A<(1+q)/k$.}
  {The force obtained from the nullcline in~\eqref{neg:chart} agrees with
  \eqref{neg:profiles} for the specified $\gamma$. The primitive differentiates
  to $W\omega_y$. The six small-$A$ and six intermediate-$A$ inequalities hold,
  as do $T>0$ and $X>0$ on each left row, including the allowed endpoints.}
\end{proof}

\subsection{Large damping ratios and continuation to zero trace}\label{neg:largesource}

The two remaining source parameter regimes are
\begin{equation}\label{neg:bothlarge}
  -\frac{1}{2} < q < 0, \quad A > 1,
  \qquad\text{or}\qquad
  0 < q < \frac{1}{3}, \quad A \ge \frac{1+q}{1-q}.
\end{equation}
We use \eqref{neg:srcpar}--\eqref{neg:srcprofile} with $k=1-q$, $p=A/(1+A)$, and $b_0$ the smaller root.
Assume $C,\theta>0$ throughout the comparison. Whenever a periodic orbit surrounds a strong source or weak focus,
Lemmas~\ref{neg:negativeprofile} (for $q<0$) and~\ref{neg:pi} (for $q>0$) give $d_1>\theta>0$ (and $0\le e_1<d_1$
for $q<0$). Thus $0<b_0<\min(k,1)$, $c>1$, and setting $\eta=(1+q)/2$ gives $0<\eta\le k$ and $p\ge\eta>q$.
As in Lemma~\ref{neg:sourceprofile}, Lemma~\ref{ext:pair} and Lemma~\ref{flight:area} exclude $p>b_0$ with
$b_0\le\sigma=2c/3$. Only two cases remain:
\[
  \text{(a)}\quad p > b_0 > \sigma, \qquad
  \text{(b)}\quad b_0 \ge p.
\]
We keep $Z=-T'$ as the smooth slope factor and write $\zeta$ for the speed asymmetry.
On the left $M_L=\psi_L'>0$; on the right we retain the rational formula for $M_R=-\psi_R'$ even where it turns
negative (for $q<0$, $M_R>0$ precisely on $y<kA/|q|$), so that $W_L'=\gamma-d_1 Z_L-e_1 M_L$ and $W_R'=\gamma-d_1
Z_R+e_1 M_R$ hold globally.

\begin{lemma}[Order along a line]\label{neg:lineorder}
In \eqref{neg:chart}, assume $C,\theta>0$, \eqref{neg:bothlarge}, $d_1>\theta$, and $e_1\ge 0$.
Consider the slope difference $W_L'(j)-W_R'(i)$ along a line $i=i_0+\nu j$ with $i_0\ge 0$ and $0<\nu\le 1$,
as the left height $j>0$ increases. In case~(b), this difference can change sign only upward. In case~(a),
the same holds past any point on the line where $Z_L>Z_R$. When $q<0$ and $e_1>0$,
both statements are restricted to the portion $y_R<kA/|q|$.
\end{lemma}

\begin{proof}
Wherever $Z_L,Z_R>0$, we write
\[
  \frac{W_L'-W_R'}{Z_R}
  = d_1\left(1-\frac{Z_L}{Z_R}\right)
    - e_1\left[\frac{M_R}{Z_R} + \frac{M_L}{Z_L}\frac{Z_L}{Z_R}\right].
\]
When $e_1>0$, both $M_L/Z_L$ and $M_R/Z_R$ are positive and strictly decreasing in height on the stated domain:
up to a common positive factor they equal $(1-z)\Lambda/[(c-z)|z-p|^2|z-b_0|]$ with $\Lambda=kp+(q-p)z$; on the
right beyond $\max(p,b_0)$ both $\Lambda$ and $(1-z)/(c-z)$ decrease,
while on the left below $\min(p,b_0)$ both $(1-z)/(p-z)$ and $\Lambda/(p-z)$ increase in $z$.
It therefore suffices to show that $Z_L/Z_R$ decreases strictly once it drops to or below $1$.

In case~(a), $Z_R>0$ decreases strictly, and $Z_L>Z_R$ puts $z_L<b_0$, so $Z_L>0$ thereafter.
By the inverse-power calculation \eqref{ext:power} in the proof of Lemma~\ref{ext:weakregular} (which depends
only on the smooth profile $T$), $Z_R^{-\eta}$ is increasing and concave in height,
while $Z_L^{-\eta}$ first decreases and then increases strictly convexly. Along the line,
$f=Z_L^{-\eta}$ and $h=Z_R^{-\eta}$ satisfy $(f'h-fh')'>0$ on the convex branch,
and $f'h-fh'>0$ whenever $f=h$ after $f<h$, proving strict decrease of $Z_L/Z_R$.

In case~(b), $Z_L>0$ throughout, and $W_L'-W_R'<0$ up to $z_R=b_0$. Past $z_R=b_0$,
\[
  \frac{Z_L}{Z_R} = \frac{H(z_L)}{H(z_R)}\frac{b_0-z_L}{p-z_L}\frac{z_R-p}{z_R-b_0},
  \qquad H(z) = z^2(c-z),
\]
where the last two factors are at least $1$ and nonincreasing in height.
\begin{itemize}
  \item If $p\ge\sigma$, then $H_L>H_R$ while $z_L\ge\sigma$. From $z_L=\sigma$ onward,
  $H_L^{-\eta}$ is strictly increasing and convex and $H_R^{-\eta}$ is increasing and concave. Indeed,
  putting $D_0=(\log H)_z$, the curvature sign of $H^{-\eta}$ is that of $D_0$ times
  \[
    \eta D_0 - \frac{(D_0)_z}{D_0} + (\log|\omega_z|)_z
    = \frac{1}{\sigma-z} - \frac{1}{p-z} + \frac{2\eta-1-q}{z} + \frac{2-q}{1-z} - \frac{1+\eta}{c-z} > 0,
  \]
  since $\eta\le 1-q$, $c>1$, and $(\sigma-z)^{-1}-(p-z)^{-1}\ge 0$. The comparison starts with $H_L^{-\eta}\le
  H_R^{-\eta}$ (if $p=\sigma$ and $i_0=0$, their initial height derivatives before dilation agree,
  so $\nu\le 1$ gives the required derivative order), so the same Wronskian argument proves strict decrease of
  $H_L/H_R$ once it falls below $1$.
  \item If $p<\sigma$, replace $H$ temporarily by $\widehat H(z)=z^2(c_0-z)^u$,
  where $(c_0,u)=(1,2(1-p)/p)$ if $p\le 2/3$ and $(c_0,u)=(3p/2,1)$ if $p\ge 2/3$. Then $1\le c_0\le c$,
  $u\ge 1$, $u\eta\le 1-q$, $\widehat H$ achieves its maximum at $z=p$,
  and $H/\widehat H$ increases strictly in $z$. The corresponding logarithmic curvature expression is
  \[
    \frac{2\eta-1-q}{z} + \frac{2-q}{1-z} - \frac{1+u\eta}{c_0-z} \ge 0,
  \]
  so $\widehat H_L^{-\eta}$ increases convexly and $\widehat H_R^{-\eta}$ increases concavely,
  starting at equal positive values with identical finite positive height derivatives at $z=p$.
  Along $i=i_0+\nu j$ with $\nu\le 1$, $f=\widehat H_L^{-\eta}$ and $h=\widehat H_R^{-\eta}$ satisfy $f(0)\le
  h(0)$ and $f'(0)\ge h'(0)>0$, so $f'h-fh'\ge 0$ is nondecreasing and $\widehat H_L/\widehat H_R$ is
  nonincreasing. Restoring the monotone factors $H/\widehat H$ gives strict decrease of $H_L/H_R$,
  hence of $Z_L/Z_R$. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Curvature at a source with large damping ratio]\label{neg:neutralcurve}
In \eqref{neg:chart}, take $C,\theta>0$ and either range of \eqref{neg:bothlarge}.
At any neutral periodic orbit surrounding a strong source in $y>0$, the forward return displacement satisfies
$D_{rr}>0$ in every regular outward section coordinate $r$.

Moreover, for either a strong source or a weak focus surrounded by a periodic orbit,
in case~(a) the right slope $W_R'$ decreases strictly wherever $W_R'\ge 0$,
while in case~(b) we have $W_L'<\gamma$ and, once $W_R'<\gamma$, the slope $W_R'$ decreases strictly while
nonnegative and cannot cross back upward through $0$.
\end{lemma}

\begin{proof}
As noted above, Lemmas~\ref{neg:negativeprofile}, \ref{neg:pi}, \ref{ext:pair},
and~\ref{flight:area} imply $d_1>\theta$ and reduce to cases~(a) and~(b).

For $q<0$, \eqref{neg:positivepart} gives $W_R''<0$ wherever $W_R'\ge 0$. For $q>0$,
on $z_R>\max(p,b_0)$ we have $W_R''\ge 0\Rightarrow W_R'<0$: if $e_1>0$, then $Z_R'<0$ there. In case~(a),
$z_R>p>\sigma$ and both $z_R^2(c-z_R)$ and $(z_R-b_0)/(z_R-p)$ decrease strictly, giving $Z_R>Z(1)=n/d_1$.
In case~(b), strict log-concavity of $Z_R$ in $z_R$ (or $Z_R=(1-p)H$ when $p=b_0$) and the nondecreasing quotient
$(z_R-b_0)/(z_R-p)$ give $Z_R>n/d_1$ and $z_R>\sigma$. Thus the final assertion of Lemma~\ref{neg:sourceprofile}
(since $p\ge q$) gives $W_R'<-kC$; if $e_1=0$, this is immediate wherever $Z_R'\le 0$. In case~(a),
the smooth right force $W_{R0}=\gamma\Phi+d_1 T_R$ decreases strictly with strictly increasing slope (as $Z_R$
decreases to $n/d_1$), and $W_R'$ decreases wherever $W_R'\ge 0$ for both signs of $q$. In case~(b),
$W_L'<\gamma$, and for $q>0$ any point with $W_R'<\gamma$ has $z_R>b_0$. Thus in both cases, once $W_R'<\gamma$,
$W_R'$ decreases strictly while nonnegative and cannot cross back up through $0$.

Now consider a neutral periodic orbit around a strong source, and suppose for contradiction that there is a last
interior equality of speed asymmetries with $i_*,j_*,\nu,i_0$ as in Lemma~\ref{neg:last}. In case~(a),
Lemma~\ref{neg:last} supplies an earlier pair $i>j$ with $W_R(i)>W_L(j)$; dropping the pole and using the
decrease of $W_{R0}$ gives $W_{R0}(j)>W_{L0}(j)$, hence $W_{R0}'(v)>W_{L0}'(v)$ at some $v<j$ (since
$W_{R0}(0)=W_{L0}(0)$). Because $i_0+\nu v>v$ (as $i_0+\nu j>i>j$ and $\nu<1$) and $W_{R0}'$ increases,
we obtain $Z_L>Z_R$ at left height $v$ on the line.

From the last equality to the turns, compare
\[
  G(v) = \nu W_L(j_* + v/\nu) - W_R(i_* + v).
\]
We have $G(0)\le 0$. By Lemma~\ref{neg:lineorder}, $G'$ can switch sign only upward on the portion where
Lemma~\ref{neg:lineorder} applies. When $q<0$, the remaining portion $y_R\ge kA/|q|$ satisfies the same
conclusion: the earlier pair of Lemma~\ref{neg:last} verifies \eqref{neg:s3},
both line heights from $(i_*,j_*)$ onward strictly exceed that pair's heights,
and $W_R>0$ through the right turn, so every zero of $G'$ there has $G''=W_L''/\nu-W_R''>0$ by
Lemma~\ref{neg:sourcepair} (which also rules out a downward crossing at the join $y_R=kA/|q|$).

Therefore $G$ can switch sign only upward. Moreover $G$ cannot vanish identically on an interval,
since analytic continuation back along the line to $j=0$ would match the left pole against the finite value
$W_R(i_0)$. If $G$ never switches, Lemma~\ref{flight:area} excludes a match. At an upward switch,
$W_R'\le W_L'$ (so $W_R'<\gamma$ in case~(b)); in either case the right force divided by distance from the switch
decreases strictly thereafter (by the slope monotonicity proved above while $W_R'\ge 0$,
and by $W_R>0$ once $W_R'\le 0$). Applying \eqref{neg:dilate} in Lemma~\ref{neg:profiletest} with $R$ exterior
yields a strictly longer remaining right duration, contradicting Lemma~\ref{neg:last}.

Hence $\zeta_R<\zeta_L$ throughout open partial time. In case~(a), $W_R'$ crosses every level $\ge 1/4$ only
upward in partial time and $W_R>0$ until near the section, so Lemma~\ref{flight:barrier} (with the right wing
first) gives $T_R>T_L$ at the section. In case~(b), $W_L'<\gamma<1/4$ gives $T_L\ge T_{1/4}$ by
Lemma~\ref{flight:affine}, and \eqref{flight:qbracket} yields $T_R>T_L$ as in Step~2 of Lemma~\ref{neg:weighted}.
Since the terminal normalization of Lemma~\ref{flight:response} is identical on both wings at neutrality,
$t_{R,Y}>t_{L,Y}$ in launch energy $Y$, giving $D_{rr}>0$ by Lemma~\ref{neg:profiletest} and invariance of the
sign of $D_{rr}$ at a neutral fixed point under smooth orientation-preserving changes of section coordinate.
\end{proof}

\begin{lemma}[Source orbits at large damping ratios]\label{neg:shearlimit}
In \eqref{neg:chart}, assume $C>0$, $\theta>0$, and either range of \eqref{neg:bothlarge}.
Then at most two hyperbolic limit cycles surround a strong source in $y>0$.
\end{lemma}

\begin{proof}
\proofstep{1}{Decreasing the trace while preserving the hypotheses}
Suppose three hyperbolic cycles surround a strong source at ordinate $m>A$.
Add $(b-1)(xy+At)$ to $\dot x$ in \eqref{neg:chart}, decreasing $b$ from $1$ to $b_*=(A/m+A-1)/m\in(0,1)$ (as
$m>A>1$). This shear perturbation vanishes identically on the nullcline $\dot y=0$,
fixing $R(y)$ and the mark $(x,y)=(-At/m,m)$. The reduced divergence is $1-A+by-A/y$,
which takes the value $m(b-b_*)$ at $m$ and has two simple opposite zeros throughout $[b_*,1]$.
Re-normalizing the chart gives
\[
  A_{\mathrm{new}}
  = \frac{\sqrt{(A-1)^2+4Ab}+A-1}{\sqrt{(A-1)^2+4Ab}-A+1}, \qquad
  \theta_{\mathrm{new}} = \frac{C}{b^2} + \frac{\gamma}{k}.
\]
Both increase strictly as $b$ decreases (since $A>1$ and $C>0$), so \eqref{neg:bothlarge} persists; the time
rescaling is positive and the trace stays positive for $b>b_*$, so Lemma~\ref{neg:neutralcurve} applies on $(b_*,1]$.

We arrange beforehand that the terminal force at $b=b_*$ satisfies $W_y(m)\ne 0$. In the original units at $b_*$,
the damping is $\varphi=b_*(y-m)(y+h)/y$ with $h>0$, and $W=-y^{1-q}R/[b_*(y-m)(y+h)]$ extends smoothly and
positively across $m$ since $R'(m)<0$. Adding $\delta(y-m)$ to the starting $\dot x$ fixes $m,b_*,h$ and varies
$W_y(m)$ at rate $m^{-q}[qm-(1-q)h]/[b_*(m+h)^2]$. If this rate vanishes,
first perturbing the constant term $j$ slightly moves $m$ (by $R'(m)<0$) and hence strictly varies
$m/h=1+(A-1)m/A$. Both perturbations can be chosen arbitrarily small,
keeping $A$ fixed and retaining the three hyperbolic cycles.

\proofstep{2}{Moving the third orbit into a fixed annulus}
Select the first three sign changes of the outward return displacement up to the outermost of the three
hyperbolic orbits (this displacement exists by Lemma~\ref{geom:disk} and starts positive at the source).
Because every neutral zero is a strict minimum by Lemma~\ref{neg:neutralcurve},
all three sign changes are simple and the third orbit attracts.

In the mechanical coordinates of Lemma~\ref{geom:mechlemma}, write $\lambda=1-b\in[0,1-b_*]$ so that $\dot\xi=v$
and $\dot v=a_\lambda(\xi)v-g(\xi)$ with $g=-y^{-q}R$ fixed and $\partial_\lambda a_\lambda=-y<0$.
On the outward turn section $v=0$, $\xi>\xi(m)$ with coordinate $r=\xi$,
the determinant identity from Lemma~\ref{two:annulus} gives, for any periodic orbit of period $T$,
\[
  g(r)D_\lambda
  = -\int_0^T \exp\!\left(\int_s^T a_\lambda(\xi(u))\,\dd u\right) y(s)v(s)^2\,\dd s < 0,
\]
with $g(r)>0$. At the attracting third orbit $D_r<0$, so its section point moves inward at rate
$-D_\lambda/D_r<0$. On both fixed clockwise original boundaries (first and third orbits),
the outward normal component at $\lambda>0$ is $-\lambda y v^2$, strictly negative except at the two turns; by
the boundary comparison of Lemma~\ref{two:annulus}, no periodic orbit at $\lambda>0$ can touch either fixed
boundary. For small $\lambda>0$, both the second and third simple periodic orbits therefore lie strictly inside
the open annulus bounded by the original first and third orbits.

\proofstep{3}{Keeping combined multiplicity at least two up to $b_*$}
Throughout $\lambda\in[0,1-b_*]$, the unique equilibrium of the third disk lies inside the fixed first disk.
By the uniform period estimates of Lemma~\ref{two:annulus} (near $v=0$ in the compact annulus $|g|$ is bounded
below, away from $v=0$ the speed $|\dot\xi|$ is bounded below, and the two turns are separated),
any sequence of periodic orbits in the open annulus has bounded periods separated from $0$,
so subsequential limits yield regular periodic orbits of winding number $-1$ (hence traversed once) crossing the
section $v=0,\xi>\xi(m)$ once and staying off both fixed boundaries for $\lambda>0$.

Starting from a small $\lambda_0>0$, Lemma~\ref{neg:neutralcurve} and the determinant identity give $D_\lambda<0$
and $D_{rr}>0$ at every neutral zero on $[\lambda_0,1-b_*)$. Applying Lemma~\ref{flight:continue}(i) (omitting
the neutral test at the terminal parameter $\lambda=1-b_*$) keeps the two orbits simple and distinct for
$\lambda<1-b_*$ and provides regular limits along a common subsequence as $\lambda\to 1-b_*$.
If the two limits are distinct they contribute at least two to the multiplicity; if they coincide,
the analytic return maps converge in $C^1$ near the limit and Rolle's theorem yields $D_r=0$ there.
In either case, the terminal field at $b=b_*$ has periodic orbits in the open annulus of combined multiplicity at
least two.

\proofstep{4}{Contradiction at zero trace}
Pass to normalized units for the terminal field at $b_*$. Now the positive damping zero coincides with the mark,
so $e_1=0$, and the linearization has zero trace and positive determinant. Since $W_y(m)\ne 0$,
the two profiles are strictly ordered near the section, ruling out a center by Lemma~\ref{flight:area}.
Lemmas~\ref{neg:negativeprofile} and~\ref{neg:pi} still give $d_1>\theta$, defining $b_0$,
and $W_y(m)\ne 0$ excludes $p=b_0$ (as $\Phi_y(A)=0$ and $T_z$ vanishes only at $b_0$).
Lemma~\ref{ext:pair} leaves only cases~(a) and~(b):
\begin{itemize}
  \item In case~(b), $p<b_0$, so $T_z(p)>0$. By Lemma~\ref{neg:lineorder} on the diagonal $i=j$ (valid globally
  since $e_1=0$), $W_L'-W_R'$ starts negative and switches only upward. Because $W_L(0)=W_R(0)$,
  at any subsequent equality of forces the right force divided by distance from the switch decreases strictly
  thereafter by Lemma~\ref{neg:neutralcurve}. Thus \eqref{neg:dilate} in Lemma~\ref{neg:profiletest} implies
  strict repulsion of every periodic orbit, allowing at most one simple orbit and contradicting combined
  multiplicity at least two.
  \item In case~(a), $W_L$ and $W_R$ share a common positive value $W_0>0$ at the section and are analytic in
  $\sqrt\omega$ (since $e_1=0$ and $\Phi$ has a nondegenerate minimum at $A$). Because $T_z(p)<0$,
  the leading term of $W_L-W_R$ is a positive multiple of $\sqrt\omega$. By Lemma~\ref{ext:gaporder},
  the forward energy return $M_R^{-1}\circ M_L$ exists and has strictly positive displacement for all
  sufficiently small positive launches, so the weak focus repels. Inside the fixed first disk (whose boundary at
  $b_*$ admits no outward crossing and has strictly inward motion away from the turns and whose sole equilibrium
  is the repelling mark), the Poincar\'e--Bendixson theorem produces a periodic orbit strictly inside the first
  disk. On the other hand, $W=W_0+\gamma\omega+d_1[T(z)-T(p)]$ with $W_0,d_1>0$, $-1/2<q<1/3$, $\gamma<1/4$,
  and $0<b_0<\min(k,1)$, $b_0<p<1$, with positive forces through all tested turns by Lemma~\ref{geom:mechlemma}.
  At zero trace the mark is on the section. We apply the regular-force comparison
  in its stated subtraction order, so its exterior label now refers to the
  right wing. Exchanging the two energy maps negates their difference and
  preserves every zero order. Applying Lemma~\ref{ext:weakregular} (with $b=b_0$, $\beta=d_1$, exterior $R$,
  interior $L$) bounds the total match multiplicity by at most two; by Lemma~\ref{neg:profiletest} (and local
  analytic conjugacy between the turn section and the section $y=A$),
  these match multiplicities coincide with the physical return multiplicities.
  This contradicts the presence of combined multiplicity at least two in the open annulus together with the
  additional periodic orbit inside the first disk. \qedhere
\end{itemize}
\end{proof}

\subsection{The source bound and the non-positive-definite reduction}

\begin{lemma}[Two-cycle bound for sources in the normalized time]\label{neg:allsources}
In \eqref{neg:chart}, let $A,C>0$, $\theta\ge 0$, and $-1/2<q<1$ with $q\ne 0$.
For both negative-definite and indefinite $H=\det DQ$, a strong source in $y>0$ (in the time orientation
displayed in \eqref{neg:chart}) is surrounded by at most two distinct limit cycles.
\end{lemma}

\begin{proof}
First assume $\theta>0$ and count hyperbolic cycles. If any cycle exists,
Lemmas~\ref{neg:negativeprofile} and~\ref{neg:pi} give $\beta>\theta$ for $q<0$ and $q>0$, respectively.
Whenever an argument applies to a periodic disk, apply it to the disk bounded by the outermost cycle of a finite
selection. The following four regimes are disjoint and exhaust the parameter space:
\begin{enumerate}
  \item $-1/2<q<0$: apply Lemma~\ref{neg:negativeprofile} for $A\le 1$ and Lemma~\ref{neg:shearlimit} for $A>1$.
  \item $0<q<1/3$: apply Lemma~\ref{neg:lowsources} for $A<(1+q)/k$ and Lemma~\ref{neg:shearlimit} for $A\ge(1+q)/k$.
  \item $1/3\le q<1$ and $A\ge k/(1+q)$ (so $F(A)\le 0$): apply Lemma~\ref{neg:highnonpositive}.
  \item $1/3\le q<1$ and $A<k/(1+q)$ (so $F(A)>0$): take $r_+,c_+$ from Lemma~\ref{neg:highpositive}; apply
  Lemma~\ref{neg:highpositive} when $c_+>0$ and Lemma~\ref{neg:highlarge} when $c_+\le 0$ (which implies $q<1/2$
  and $C\ge q/(1-2q)^2$).
\end{enumerate}

To handle arbitrary multiplicities and allow $\theta=0$, suppose three distinct limit cycles surround the source.
The one-nest perturbation of Lemma~\ref{geom:generic} adds a small constant vector and produces at least three
hyperbolic cycles around the continued strong source. In the perturbed chart \eqref{neg:raw} we still have $B=1$,
$C_0=C$, $g>0$, and two simple opposite damping zeros $-h<0<a$. Dividing both coordinates by $h$ and multiplying
time by $h$ restores \eqref{neg:chart} with $A=a/h$ and unchanged $q,C,\theta$. If $\theta=0$,
increasing $C$ slightly retains the three hyperbolic cycles and strong source while making $\theta>0$.
The exhaustive partition above then gives a contradiction.
\end{proof}

\begin{remark}\label{rem:orientation}
The time convention in Lemma~\ref{neg:allsources} is essential: reversing time preserves $\det DQ$ and all limit
cycles while exchanging sources and sinks. The bound of two applies specifically to equilibria that are sources
in the normalized orientation of \eqref{neg:chart}.
\end{remark}

\begin{lemma}[Negative-index source]\label{neg:source}
In \eqref{neg:chart} with $-1/2<q<0$, $A,C>0$, and $\theta\ge 0$, a strong source in $y>0$ is surrounded by at
most two distinct limit cycles.
\end{lemma}

\begin{proof}
This is the $q<0$ case of Lemma~\ref{neg:allsources}.
\end{proof}

\begin{proposition}[Indefinite or negative determinant]\label{neg:witness}
Suppose that four hyperbolic periodic orbits surround one equilibrium of a planar quadratic vector field,
the angular cubic has three simple real directions, and the Jacobian determinant $H=\det DQ$ of the homogeneous
quadratic part is negative definite or indefinite. Then the negative-definite case is impossible.
In the indefinite case, after arbitrarily small generic perturbations preserving these four orbits,
the field has the form \eqref{neg:chart} in adapted coordinates and time units, satisfies $0<q<1/3$, $C>0$,
$A>0$, and \eqref{neg:required}, and the four orbits lie in $y>0$ surrounding a strong sink in the displayed time.
\end{proposition}

\begin{proof}
Because four hyperbolic cycles surround the mark, Lemma~\ref{neg:direction} brings the field (after arbitrarily
small perturbations preserving the four cycles and making the mark strong) to \eqref{neg:chart}
with $A,C,\theta>0$ and the nest in $y>0$. These are all the possibilities in the
displayed time.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
$H$ & Index $q$ & Mark & Consequence for four cycles\\
\midrule
Negative definite & $-1/2<q<0$ & Sink & Excluded by Lemma~\ref{neg:sink}\\
                  &              & Source & Excluded by Lemma~\ref{neg:source}\\
Indefinite & $0<q<1$ & Source & Excluded by Lemma~\ref{neg:allsources}\\
           &         & Sink & Lemma~\ref{neg:sinkind} gives $q<1/3$ and~\eqref{neg:required}\\
\bottomrule
\end{tabular}
\end{center}
Only the last row survives, with the required strong sink in the normalized time.
\end{proof}

\subsection{Two occupied nests}\label{sec:dist}

The first assertion of Proposition~\ref{intro:dist} is the known $(n,1)$ distribution law.
P.~Zhang~\cite{ZhangPG} treated the general case and Zegeling~\cite[Proposition~6.7]{Zegeling} the case of two or
three finite equilibria. For four distinct real finite equilibria, Zegeling and Kooij~\cite{ZegelingKooij} proved
the stronger $(1,1)$ law. Step~1 shows that their hypothesis holds whenever $H$ is indefinite and both nests are
occupied. We give an independent proof. The positive-definite case reduces to Lemma~\ref{pos:two},
whose uniqueness conclusion for two occupied sides is itself a special case of the distribution law.
Its additional slope criterion applies even when only one side is occupied.

Step~2 extends the $(1,1)$ conclusion to singular positive semidefinite $H$ by perturbation.
For related results when the homogeneous components have a common linear factor,
see Coppel~\cite[Theorem~3]{CoppelNon}. For the history of the distribution problem,
see also~\cite{Coppel,Ye,ZhangBook,HuangReyn,Llibre}. Theorem~\ref{intro:main}(ii) follows from part~(i),
Lemma~\ref{geom:nests} and the first assertion below.

\begin{proposition}[Distribution]\label{intro:dist}
If two nests of a planar quadratic vector field are occupied by limit cycles,
then at least one nest contains exactly one limit cycle. If in addition $H=\det DQ$ is not positive definite,
then both nests contain exactly one limit cycle.
\end{proposition}

\begin{proof}
\proofstep{1}{Two nests and opposite damping roots}
By Lemma~\ref{geom:nests}, the two occupied periodic disks rotate in opposite senses.
Place any real direction of the angular cubic horizontally, so $\dot y$ has no $x^2$-term and its $x$-coefficient
is affine in $y$. On each interior horizontal chord of either disk, the two endpoint values of $\dot y$ have
opposite signs by Lemma~\ref{geom:disk}, and their left-to-right difference has the sign of that affine
coefficient. Because the two disks rotate in opposite senses, the affine coefficient cannot be constant.
The affine coordinate change leading to \eqref{geom:field} therefore succeeds prior to any perturbation,
and puts the two disks on opposite sides of $y=0$.

In each half-plane, the density $|y|^{-1-2q}$ gives reduced divergence $d+By-(1+2q)g/y$,
which takes both signs on each disk by zero divergence flux (identical vanishing would make the rescaled field
Hamiltonian and preclude isolated cycles). Thus there are two simple opposite damping roots,
forcing $B(1+2q)g>0$. The same observation holds with the coordinates exchanged in \eqref{pos:frame}.
Note that when $H=2(qx^2-Cy^2)$ is indefinite ($qC>0$), all finite equilibria lie on $x=-g/y$ ($g\ne 0$),
and $y^2R(y)$ is a quartic with same-sign constant term $qg^2$ and leading term $C$ and a simple zero at each
focus. On each half-line the quartic therefore has another distinct zero, giving four distinct real finite equilibria.

\proofstep{2}{Perturbing into generic hyperbolic selections}
To prove the first assertion, suppose both nests contain at least two limit cycles and select two in each.
To prove the second assertion (when $H$ is not positive definite), suppose one nest contains at least two cycles
and the other at least one, and select two in the first and one in the second. By Lemma~\ref{geom:generic},
we may perturb the field while keeping $Q$ fixed so that each nest contains at least its selected count of
hyperbolic orbits.

Lemma~\ref{geom:nests} ensures that $H>0$ at some direction. If $H$ is positive semidefinite and singular,
choose $v\ne 0$ with $H(v)=0$. Since every singular real $2\times 2$ matrix is a limit of matrices with negative
determinant, and in coordinates with $v=(1,0)$ the vector coefficients of $x^2$ and $xy$ in $Q$ vary the two
columns of $DQ(v)$ independently, an arbitrarily small variation of $Q$ makes $\det DQ(v)<0$ while keeping $H>0$
at another direction and retaining the selected hyperbolic orbits. Thus $H$ becomes indefinite in the second
test, and indefinite or positive definite in the first. Within the resulting open set of signatures,
Lemma~\ref{geom:density} makes all angular directions simple, both marks strong,
and (when $H$ is positive definite with three real directions) the two saddle ratios unequal.

\proofstep{3}{Indefinite determinant with one real direction}
In the chart \eqref{one:angle}, indefiniteness of $H=2(qx^2-Cy^2)$ gives $qC>0$,
while the one-real-direction condition gives $(q-1)C>0$, so $q<0$ or $q>1$.
Opposite damping roots already exclude $q=-1/2$; varying $q$ slightly if needed avoids $q=-1$ while retaining all
strict inequalities and selected hyperbolic orbits. Reflecting both coordinates and reversing time if necessary
puts the nest with two selected cycles in $y>0$, where Lemma~\ref{one:opp} allows at most one periodic orbit,
a contradiction.

\proofstep{4}{Indefinite determinant with three real directions}
By the orbit-independent angular clause of Lemma~\ref{neg:direction},
placing the unique direction with increasing relative angle horizontally and normalizing the opposite damping
roots from Step~1 brings the field to \eqref{neg:chart} with $0<q<1$ and $C>0$ (and $\theta=C+\gamma/k>0$).
Apply the involution
\[
  (\widehat x,\widehat y) = \left(-\frac{x}{A},-\frac{y}{A}\right), \qquad
  \widehat\tau = -A\tau,
\]
where $\tau$ is the physical time of \eqref{neg:chart}. This puts the second nest into the positive half-plane of
a chart of the exact same form \eqref{neg:chart}, with unchanged $q,C,\theta$ and parameters
\[
  \widehat A = \frac{1}{A}, \qquad \widehat R(y) = \frac{R(-Ay)}{A^2}, \qquad
  \widehat\alpha = -\frac{\beta}{A}, \qquad \widehat\beta = -\frac{\alpha}{A}.
\]
In either chart the trace at the mark has the sign of $m-A$. Since the orbit crosses $y=A$,
the restoring sign of Lemma~\ref{geom:mechlemma} gives $\alpha<0$ for a source and $\alpha>0$ for a sink.
If the first equilibrium is a source in its chart, then $\alpha<0$ and Lemma~\ref{neg:pi} forces
$\beta>\theta>0$, so $\widehat\alpha=-\beta/A<0$ and the second equilibrium is also a source in its chart.
The change of charts is an involution, so a source in the second chart likewise forces a source in the first.
This excludes a mixed pair in the respective chart times.

Suppose both marks are sources. In the first chart, Lemma~\ref{flight:area} and \eqref{neg:profiles} give an
equal-height pair $0<l<A<n$ at which
\[
  \theta = \beta \mathcal J + \alpha \mathcal T, \qquad
  \mathcal J = \frac{n^k/(1+n)-l^k/(1+l)}{n^k-l^k}, \qquad
  \mathcal T = \frac{n^k/(n-A)+l^k/(A-l)}{n^k-l^k}.
\]
Since $\mathcal J<1/(1+n)<1/(n-A)<\mathcal T$, we get $0<\theta<(\beta+\alpha)\mathcal T$,
hence $\beta+\alpha>0$. Repeating the same argument in the second chart gives
$0<\widehat\beta+\widehat\alpha=-(\alpha+\beta)/A$, a contradiction. Therefore both equilibria must be sinks in
their respective charts, so $\alpha,\widehat\alpha>0$ and $\beta,\widehat\beta<0$.
Lemma~\ref{neg:pi} (since $\Pi=1-\beta/\theta>1>0$ in both charts) then gives uniqueness in both nests,
contradicting the selection of two cycles in one nest.

\proofstep{5}{Positive-definite determinant}
Pass to the chart \eqref{pos:frame}. If there is one real direction, start from \eqref{geom:field}, where $q>0$,
$C<0$, and $B^2<4(q-1)C$ (so $0<q<1$). Taking new position $\sqrt{-C}\,y$ and second coordinate $x$ produces
\eqref{pos:frame} with $\lambda^2=B^2/(-C)<4(1-q)$ and $U=1-\gamma\lambda^2/(1-q)>0$.
If there are three real directions, choose the saddle with the larger absolute ratio $m>n$ from Step~2;
Lemma~\ref{pos:chartlemma} gives $q=1/(1+m)\in(0,1)$ and $U>0$ from $Q$ alone. In both cases,
opposite damping roots imply $\lambda g>0$; negating the second coordinate and reversing time if necessary makes
$\lambda,g>0$. Lemma~\ref{pos:two} then allows at most one periodic orbit in one of the two occupied half-planes,
contradicting the selection of two in each.

Every case contradicts the corresponding selection, so both assertions hold for the original field without any
genericity or multiplicity assumption.
\end{proof}


\partbanner{The Single-Orbit Sign Theorem and Proof of \texorpdfstring{$H(2)=4$}{H(2)=4}}{%
Part~III proves that no regular periodic orbit satisfying the hypotheses of Theorem~\ref{intro:single} can
satisfy $D=D'=D''=0$ and $D'''\le 0$. Freezing the field and the orbit,
we project along an oblique direction at infinity and obtain $D'''>0$ through cubic comparisons,
quadratic fits at or below the turn slope $1/4$, or Jacobi coordinates above $1/4$.
Section~16 then assembles Parts~I--III to conclude $H(2)=4$.}

\section{Oblique projections of a single neutral orbit}\label{sec:oblique}

Parts~I and~II reduce the four-cycle contradiction around a single equilibrium to a single regular periodic orbit
in $y>0$ of the normalized saddle chart~\eqref{ext:eq}, surrounding a strong attracting focus and satisfying the
parameter inequalities~\eqref{ext:angular}, \eqref{ext:strict}, and $C\ne q/(1-2q)^2$.
Writing $D=P-\id$ for the forward physical Poincar\'e return minus the identity on a smooth transverse section,
Theorem~\ref{ext:contact} produces an orbit with $D=D'=D''=0$ and $D'''\le 0$.
Our objective across Part~III is to prove the opposite strict sign $D'''>0$ at this single orbit.

To extract $D'''>0$ without perturbing the field or the orbit, we project the periodic disk along the two oblique
real directions $r_+>r_-$ at infinity~\cite{Tung,Coppel}, reducing the fixed orbit to damped mechanical flights
in the spirit of~\cite{CherkasZhilevich,CoppelQuadratic} (see also~\cite{Filippov,ZhangZF}).
We begin with $r_+$ and switch to $r_-$ if the exponent of $r_-$ satisfies the reflected test.
The sign of the pre-rescaling determinant $c_+=1-(1-2q)r_+$ separates the lower damping zero ($c_+>0$,
equivalently $C<C_{\rm crit}:=q/(1-2q)^2$) from the upper damping zero ($c_+<0$, equivalently $C>C_{\rm crit}$).

Together with $r_-$, this partitions the noncritical parameter range into five ordered cases summarized in
Subsection~\ref{proj:cases}. In three of them, Proposition~\ref{proj:flights} already concludes $D'''>0$ from the
ordinary and reflected cubic comparison theorems (Theorems~\ref{cub:ordinary} and~\ref{cub:mirror}),
with Lemma~\ref{proj:shift} supplying the launch-speed and height bounds in the shifted range at reference slope
$2/9$. In the two remaining cases, namely the lower pair and the restricted upper range~\eqref{proj:remain},
Proposition~\ref{proj:flights} produces two ordinary flights whose interior turn slope $W_i'(h_i)$ determines the
next method. Turn slopes $W_i'(h_i)\le 1/4$ go to the quadratic comparison of Section~\ref{sec:quarter}
(Theorem~\ref{quart:sign}), while turn slopes $W_i'(h_i)>1/4$ go to the curvature and Jacobi-coordinate analysis
of Sections~\ref{sec:curvature} and~\ref{sec:jacobi} (Theorem~\ref{jac:sign}).

\begin{center}\small
\begin{tabular}{@{}ll@{}}
$Q=r/c$ & exponent in the new chart \\
$P$ & $2h+3$ in the lower pair, $2a-1$ in an upper pair \\
$\gamma,\mu$ & affine force slope and comparison level of Lemma~\ref{proj:valley} \\
$\mathcal D_{ab}=M_a-M_b$ & ordered energy difference, with $\mathcal D=\mathcal D_{ei}$
\end{tabular}
\end{center}
We specify the threshold of each cubic comparison theorem separately from the chart slope $\gamma$.
In both $r_+$ charts the interior flight follows physical time and the exterior flight reverses it.
The sign table in Step~1 of Proposition~\ref{proj:flights} also gives the orientation for $r_-$.

At a contact through order two, the sign of the cubic return coefficient is independent of the section
coordinate. If $D(r)=b(r-r_0)^3+o(|r-r_0|^3)$ and $u=\chi(r)$ is a smooth local section coordinate with
$\chi'(r_0)\ne 0$, then the transformed displacement is $\chi(r+D(r))-\chi(r)=\chi'(r_0)D(r)+o(|r-r_0|^3)$,
which has cubic coefficient $b/\chi'(r_0)^2$ in $u$. Likewise, the local inverse of $\id+D$ has displacement
$-D\circ(\id+D)^{-1}$, whose cubic coefficient is $-b$ because the inverse has derivative one at $r_0$.
In our arguments below we first use neutrality ($D'=0$) to locate the active damping zero and establish
coefficient and slope bounds, and then use agreement through order two ($D'=D''=0$) to exclude contact with a
second damping zero and determine the sign of $D'''$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  >=Stealth,
  font=\footnotesize,
  line cap=round,
  line join=round
]

\begin{scope}[shift={(-3.95, 0)}]
  \node[font=\footnotesize\bfseries\color{ink}] at (0, 3.95) {(a) Oblique directions and sections (\S\,12)};

  \begin{scope}[shift={(0, 2.11)}]
    \draw[muted!85, line width=0.75pt] (0,0) circle (0.98cm);
    \fill[panelbg!70] (0,0) circle (0.96cm);
    \draw[muted!85, line width=0.75pt] (0,0) circle (0.98cm);

    \draw[ink!60, densely dashed, line width=0.65pt] (-1.22, 0) -- (1.22, 0);
    \fill[ink] (0.98, 0) circle (1.7pt);
    \fill[ink] (-0.98, 0) circle (1.7pt);
    \node[font=\scriptsize\color{muted}, anchor=west] at (1.25, 0) {saddle direction};

    \draw[accent, line width=0.95pt] (210:1.12) -- (30:1.12);
    \fill[accent] (30:0.98) circle (2pt);
    \fill[accent] (210:0.98) circle (2pt);
    \node[font=\scriptsize\color{accent}, anchor=south west] at (30:1.07) {$r_+$};
    \draw[ink!80, line width=0.8pt] (120:1.12) -- (300:1.12);
    \fill[ink!85] (120:0.98) circle (1.8pt);
    \fill[ink!85] (300:0.98) circle (1.8pt);
    \node[font=\scriptsize\color{ink}, anchor=south east] at (120:1.05) {$r_-$};
    \node[font=\scriptsize\color{ink}, anchor=east] at (-1.27,0) {$r=x/y$};

    \draw[accent!80, fill=accent!12, line width=0.65pt] (0,0) ellipse (0.28cm and 0.19cm);
    \fill[ink] (0.04,-0.02) circle (1.1pt);
  \end{scope}

  \node[font=\scriptsize\color{muted}] at (0, 0.53) {Rescaled ordinate in the $r_+$ chart};

  \begin{scope}[shift={(0, -0.73)}]
    \node[font=\scriptsize\bfseries\color{ink}, anchor=west] at (-3.25, 0.78) {Lower section ($c_+>0$)};
    \draw[->, muted, line width=0.75pt] (-3.15, 0) -- (3.15, 0);
    \draw[ink!80, line width=0.9pt] (2.15, -0.18) -- (2.15, 0.18);
    \node[font=\scriptsize\color{ink}, anchor=north] at (2.15, -0.22) {$1$};
    \node[font=\scriptsize\color{muted}, anchor=south] at (2.32, 0.16) {other zero};
    \fill[accent] (-0.25, 0) circle (2.2pt);
    \node[font=\scriptsize\color{accent}, anchor=north] at (-0.25, -0.20) {$A$};
    \draw[->, accent, line width=0.95pt] (-0.35, 0) -- (-2.25, 0);
    \draw[->, accent, line width=0.95pt] (-0.15, 0) -- (1.65, 0);
    \node[font=\scriptsize\color{muted}, anchor=south] at (-1.45, 0.08) {exterior};
    \node[font=\scriptsize\color{accent}, anchor=south] at (0.82, 0.08) {interior};
  \end{scope}

  \begin{scope}[shift={(0, -2.60)}]
    \node[font=\scriptsize\bfseries\color{ink}, anchor=west] at (-3.25, 0.78) {Upper section ($c_+<0$)};
    \draw[->, muted, line width=0.75pt] (-3.15, 0) -- (3.15, 0);
    \draw[ink!80, line width=0.9pt] (-2.15, -0.18) -- (-2.15, 0.18);
    \node[font=\scriptsize\color{ink}, anchor=north] at (-2.15, -0.22) {$1$};
    \node[font=\scriptsize\color{muted}, anchor=south] at (-2.32, 0.16) {other zero};
    \fill[accent] (0.55, 0) circle (2.2pt);
    \node[font=\scriptsize\color{accent}, anchor=north] at (0.55, -0.20) {$K$};
    \draw[->, accent, line width=0.95pt] (0.45, 0) -- (-1.65, 0);
    \draw[->, accent, line width=0.95pt] (0.65, 0) -- (2.55, 0);
    \node[font=\scriptsize\color{accent}, anchor=south] at (-0.65, 0.08) {interior};
    \node[font=\scriptsize\color{muted}, anchor=south] at (1.70, 0.08) {exterior};
  \end{scope}
\end{scope}

\node[font=\scriptsize\color{muted}] at (-3.95,-3.60) {Arrows from the section show increasing height.};

\draw[rulecol, line width=0.55pt] (-0.35, -3.60) -- (-0.35, 4.10);

\begin{scope}[shift={(0.45, -1.20)}]
  \node[font=\footnotesize\bfseries\color{ink}] at (3.04, 5.15) {(b) Interior turn slope $\lambda_i = W_i'(h_i)$};

  \draw[->, muted, line width=0.75pt] (0, 0) -- (6.35, 0) node[right, font=\scriptsize\color{ink}] {$\omega$};
  \draw[->, muted, line width=0.75pt] (0, -0.20) -- (0, 4.25) node[right, font=\scriptsize\color{ink}] {$W'(\omega)$};

  \draw[dashed, accent, line width=0.85pt] (0, 2.55) -- (6.10, 2.55);
  \node[font=\scriptsize\bfseries\color{accent}, anchor=east] at (-0.06, 2.55) {$\tfrac{1}{4}$};

  \draw[densely dotted, muted, line width=0.75pt] (0, 1.95) -- (6.10, 1.95);
  \node[font=\scriptsize\color{muted}, anchor=east] at (-0.06, 1.95) {$\mu$};

  \draw[ink!75, line width=1.05pt]
    (0.25, 0.40) .. controls (1.25, 1.15) and (2.65, 1.62) .. (3.85, 1.78);
  \fill[ink!75] (3.85, 1.78) circle (1.7pt);
  \node[font=\scriptsize\color{ink!85}, inner sep=1pt] at (0.71, 1.47) {$W_e'<\mu$};

  \draw[accent, line width=1.15pt]
    (0.35, 3.55) .. controls (0.85, 2.60) and (1.18, 2.18) .. (1.42, 1.95)
    .. controls (1.92, 1.45) and (2.35, 0.88) .. (2.80, 0.88)
    .. controls (3.35, 0.88) and (3.95, 1.55) .. (4.42, 2.25);

  \draw[accent, line width=1.15pt, densely dashed]
    (4.42, 2.25) .. controls (4.85, 2.90) and (5.12, 3.40) .. (5.38, 3.85);

  \draw[muted!65, dotted, line width=0.6pt] (1.42, 0) -- (1.42, 1.95);
  \draw[muted!65, dotted, line width=0.6pt] (2.80, 0) -- (2.80, 0.88);
  \node[font=\scriptsize\color{muted}, anchor=north] at (1.42, -0.05) {$b_\mu$};
  \node[font=\scriptsize\color{muted}, anchor=north] at (2.80, -0.05) {$\theta_\mu$};
  \fill[accent] (1.42, 1.95) circle (1.5pt);
  \fill[accent] (2.80, 0.88) circle (1.5pt);

  \fill[ink] (4.42,2.25) circle (2.2pt);
  \node[font=\scriptsize\color{ink}, anchor=west, inner sep=1pt]
    at (4.60,2.25) {\S\,13};
  \fill[accent] (5.38,3.85) circle (2.2pt);
  \node[font=\scriptsize\color{accent}, anchor=east]
    at (5.25,3.92) {\S\S\,14--15};
  \node[font=\scriptsize\color{accent}, anchor=west] at (0.45,3.45)
    {$W_i'(\omega)$};

  \node[draw=ink!70, fill=panelbg, rounded corners=2pt, inner sep=3pt,
        font=\scriptsize\color{ink}, align=center, text width=3.03cm,
        minimum height=1.75cm, anchor=north] at (1.21,-0.71) {%
    \S\,13\quad $\lambda_i\le\tfrac14$\\[2pt]
    Quadratic fits and\\
    adjoint estimate\\
    $G_i<\Gamma<G_e$};
  \node[draw=accent, fill=accent!8, rounded corners=2pt, inner sep=3pt,
        font=\scriptsize\color{ink}, align=center, text width=3.03cm,
        minimum height=1.75cm, anchor=north] at (4.77,-0.71) {%
    \S\S\,14--15\quad $\lambda_i>\tfrac14$\\[2pt]
    Jacobi coordinate\\
    $r\in[0,1]$, both\\
    turns at $c=\tfrac12$};
\end{scope}

\end{tikzpicture}
\caption{Oblique projections along $r_\pm$ and the turn-slope dichotomy $W_i'(h_i)\le 1/4$
(Section~\ref{sec:small_slope}) versus $W_i'(h_i)>1/4$ (Sections~\ref{sec:curvature}--\ref{sec:jacobi}).
The directions are schematic for $C>0$. The slopes are sketched away from launch,
omitting possible stationary points before $b_\mu$. The two interior turns are alternatives.}
\label{fig:oblique_jacobi}
\end{figure}

\subsection{Changing the angular direction}

To distinguish the parameters of the original saddle chart~\eqref{ext:eq} from those of the rescaled oblique
charts below, we write the starting vector field in physical time $\tau$ as
\begin{equation}\label{proj:saddle}
 \dot x=q x^2+(d+y)x+C y^2+e y+j_o,\qquad \dot y=xy+g,
 \qquad d=1-A_o,\quad g=A_o t_s,
\end{equation}
where $t_s=(1+2q)^{-1}$ and $k=1-q$. Write $R_o(y)=\dot x|_{x=-g/y}$ for the horizontal velocity on the vertical
nullcline and set
\begin{align*}
 \theta&=C+q(1+q)t_s^2/k, & p_0&=A_o/(1+A_o),\\
 \beta&=R_o(-1)/(1+A_o), &\alpha&=-R_o(A_o)/(1+A_o).
\end{align*}
By~\eqref{ext:angular} and~\eqref{ext:strict}, we have $0<q<1/3$, $\theta,\alpha>0$, $\beta>\theta$,
$p_0>2(1+k)/5$, and $\theta/\beta>(1-p_0)(k-p_0)/k$. We also assume $C\ne q/(1-2q)^2$.
The two nullcline evaluations yield $e=[C+(1+q)t_s^2]d-\beta-\alpha$. By Lemma~\ref{ext:fold},
the negative trace places the strong attracting focus at $0<m_o<A_o$,
and zero flux across the periodic orbit forces a strict crossing of $y=A_o$. Consequently,
the periodic disk contains $(-t_s,A_o)$ in its interior by the chord property in Lemma~\ref{geom:disk}.

In every chart of the form $\dot y=xy+g$ with $y>0$, we use the restoring sign of Lemma~\ref{geom:mechlemma} and
the convexity and chord properties of Lemma~\ref{geom:disk}. Writing $R(y)=\dot x|_{x=-g/y}$,
its only zero on the closed vertical projection of the periodic disk is the focus ordinate $m$: at every interior
ordinate the nullcline point $(-g/y,y)$ lies inside the disk, while at either endpoint it is the vertical turn
itself. The Jacobian determinant at the focus is $-mR'(m)>0$, so $R>0$ below $m$ and $R<0$ above $m$ throughout
the projection. Every interior ordinate is crossed exactly twice, with opposite nonzero vertical speeds.
These geometric properties hold in either orientation of time.

Throughout this section, upper-case $X,Y$ denote oblique coordinates prior to rescaling.
We reuse $x,y$ after each rescaling and retain the subscript $o$ on original parameters that might otherwise
collide with rescaled ones: $A_o$ is the original section, $A$ the lower section in~\eqref{proj:node},
and $K$ the upper section in~\eqref{proj:neg}. The upper slope profiles $D_0,T,N$ are defined
in~\eqref{proj:highG}. Local ratios $u,v_1,\rho,J_r,\xi$ and parameters $S,H$ appear in Lemma~\ref{proj:plus};
in~\eqref{proj:density}--\eqref{proj:R}, $s=Z-j$ measures shifted position and $H$ denotes a slope profile; in
Lemma~\ref{proj:shift}, $u$ is an angular parameter, $s=a(y/K-1)$ is scaled distance above $K$,
$H_b$ is scaled height, and $J$ is scaled launch speed. The symbols $L,d,\kappa,\nu$ in that lemma are local to
the launch and height bounds.

In any chart with $\dot Y=XY+G$ and quadratic coefficient $Q$ of $X^2$ in $\dot X$,
the divergence relative to the Dulac density $Y^{-1-2Q}$ is the ordinary divergence minus $(1+2Q)\dot Y/Y$.
Denote this relative divergence by $\varphi$. Its numerator $Y\varphi(Y)$ is a polynomial of degree at most two
in $Y$, which we evaluate also outside the disk, including at $Y=0$.

\begin{lemma}[Oblique coordinates]\label{proj:units}
Let $r$ be either root of $kr^2-r=C$, suppose $c=1-(1-2q)r\ne0$, and put
\[
  f=-(dr+e)/c,\qquad
  X=qx+(1-kr)y+d+qf,\qquad Y=\sgn(c)(ry-x+f).
\]
Then the change of coordinates has determinant $|c|$, the entire closed periodic disk lies in $Y>0$, and
\begin{align*}
 \dot Y&=XY+\sgn(c)[rg-j_o-f(d+qf)],\\
 (\dot X)_2&=QX^2+\sgn(c)(2qQ-1-q)XY+q(qQ-1)Y^2,\qquad Q=r/c,
\end{align*}
where $(\dot X)_2$ denotes the quadratic homogeneous part of $\dot X$.
On the line of zero ordinary divergence $x=-t_s(d+y)$ we have $Y\varphi(Y)=-(1+2Q)\dot Y$.
At a zero of this polynomial on the line, if $Q\ne-1/2$, then $\dot Y=0$ and $\dot X=c\dot y=-ct_s(y-A_o)(1+y)$.
\end{lemma}

\begin{proof}
Direct substitution into~\eqref{proj:saddle} using $kr^2-r=C$ yields the determinant $|c|$ and the two
differential equations for $\dot Y$ and $(\dot X)_2$. By Lemma~\ref{geom:disk},
the original periodic orbit is oriented counterclockwise because $\partial_x\dot y=y>0$ on every horizontal
chord. Since the affine map $(x,y)\mapsto(X,Y)$ has positive determinant $|c|$,
it preserves orientation; hence along every open horizontal chord in the $(X,Y)$-plane,
the vertical velocity $\dot Y$ is positive at the right endpoint and negative at the left endpoint.
Their difference equals $Y$ times the positive chord length, so $Y>0$ on the interior of the disk.
At a vertical endpoint of the projection, $Y=0$ would force $\dot Y=0$ there and hence the constant term
$G=\sgn(c)[rg-j_o-f(d+qf)]$ to vanish; by uniqueness of solutions, the orbit would then be confined to the
invariant line $Y=0$, a contradiction. Therefore $Y>0$ on the entire closed disk.

Because ordinary divergence is invariant under affine conjugacy, it vanishes along $x=-t_s(d+y)$,
giving $Y\varphi(Y)=-(1+2Q)\dot Y$ there. At any zero of $Y\varphi(Y)$ on this line with $Q\ne -1/2$,
we have $\dot Y=0$, hence $\dot x=r\dot y$. Substituting $\dot x=r\dot y$ into $\dot X=q\dot x+(1-kr)\dot y$
gives $\dot X=(1-(1-2q)r)\dot y=c\dot y$. Evaluating $\dot y=xy+A_o t_s$ along $x=-t_s(d+y)=-t_s(1-A_o+y)$ yields
$\dot y=-t_s(y-A_o)(1+y)$, proving the final formula.
\certref{cert_12_oblique.py}{check_oblique_identities_and_residues}%
  {The affine map below with $kr^2-B_0r=C$ and $c\ne0$.}%
  {The determinant, $\dot Y-XY$, and the quadratic coefficients of $\dot X$ at $B_0=1$,
  before the ordinate sign change.}
\end{proof}

For later wall bounds in rescaled charts, the same computation prior to the ordinate sign change applies with an
arbitrary mixed coefficient $B_0$ in place of $1$ in $\dot x=qx^2+(d+B_0 y)x+Cy^2+ey+j_o$.
Replacing the direction equation by $kr^2-B_0 r=C$, setting $c=B_0+(2q-1)r$, and defining
\[
 X=qx+(B_0-kr)y+d+qf,\qquad Y=ry-x+f,\qquad f=-(dr+e)/c,
\]
we obtain an affine change of coordinates of determinant $c$ with $\dot Y-XY$ constant (also verified in
\cert{cert_12_oblique.py}). Whenever $c\ne 0$, the orientation changes with $\sgn(c)$,
so the chord argument of Lemma~\ref{proj:units} gives $cY>0$ throughout the closed periodic disk, or equivalently
\begin{equation}\label{proj:wall}
 c(ry-x)-dr-e>0.
\end{equation}
This inequality applies equally to each rescaled system below, since every rescaled system has $\partial_x\dot
y=y>0$ in its own time, regardless of whether that time is reversed relative to $\tau$.

Because $\theta=C+q(1+q)t_s^2/k>0$, the discriminant of $kr^2-r-C=0$ satisfies $1+4kC>t_s^2>0$.
Denote its two distinct real roots by $r_+>r_-$ and set $c_\pm=1-(1-2q)r_\pm$.
The excluded value $C_{\rm crit}=q/(1-2q)^2$ is precisely $c_+=0$, which is avoided in
Subsection~\ref{sec:main_proofs} by a small perturbation of $C$ while the four limit cycles remain hyperbolic,
before Theorem~\ref{ext:contact} fixes $q,C$. The sign of $c_+$ splits the analysis cleanly: when $c_+>0$ the
lower damping zero in the $r_+$ chart serves as the section, whereas when $c_+<0$ the upper damping zero serves
as the section and the complementary direction $r_-$ can supply an additional comparison.

\subsection{The lower pair of the positive oblique direction}

Suppose $c_+>0$ and apply Lemma~\ref{proj:units} with $r=r_+$. Write
\[
 Q=1+h,\qquad B=2hq+q-1,\qquad P=2h+3,\qquad
 u_N=\frac{hq}{B},\qquad \gamma=\frac{(h+1)(h+2)}{P^2}.
\]
At $\theta=0$ one has $r_+=(1+t_s)/(2k)$ and $h=k/(2q)$. Since $r/c$ increases strictly with $r$ up to the pole
$c=0$, the condition $\theta>0$ gives $h>k/(2q)>1$ (using $0<q<1/3$) and hence $B>0$. Moreover,
\[
 Pu_N-h-2=\frac{(1-2q)h+2k}{B}>0,\qquad
 b_1=\frac{\gamma-u_N(1-u_N)}{h}>0.
\]
Here $b_1>0$ follows from $u_N>(h+2)/P>1/2$ and $\gamma=\frac{h+1}{P}\frac{h+2}{P}$,
since $u(1-u)$ decreases strictly for $u>1/2$.

Along the line of zero ordinary divergence $x=-t_s(d+y)$, the coordinate $Y(y)=(r_++t_s)y+t_s d+f$ increases
strictly with $y$. By Lemma~\ref{proj:units}, the new damping numerator $Y\varphi(Y)=-(1+2Q)\dot Y$ has leading
coefficient $B>0$ in $Y$ (since $2qQ-1-q=B$ in $(\dot X)_2$) and takes positive and negative signs at old
ordinates $y=-1$ and $y=A_o$, respectively. Its smaller root therefore lies between $Y(-1)$ and $Y(A_o)$,
while its larger root $Y_2$ satisfies $Y_2>Y(A_o)>0$. Rescaling via $x=X/(BY_2)$, $y=Y/Y_2$,
and time $BY_2\tau$ puts the system and its damping primitive into the form
\begin{align}
 \dot x&=(1+h)x^2+(y-1-A)x+C_*y^2+e_*y+j_*,
 &\dot y&=xy-A/P,\label{proj:node}\\
 C_*&=u_N(1-u_N)/h,\qquad
 F(y)=y^{-h}\left[-\frac1h+\frac{1+A}{(h+1)y}
                         -\frac{A}{(h+2)y^2}\right],\notag
\end{align}
where $A<1$ is the smaller damping zero after rescaling. Away from the damping zeros on $y>0$,
partial fractions yield the mechanical force
\begin{equation}\label{proj:nodeforce}
 W=\frac{y^{-h}\dot x|_{x=A/(Py)}}{(y-A)(y-1)}
   =-\gamma F+b_1 y^{-h}\left[-1+\frac a{A-y}+\frac b{1-y}\right].
\end{equation}
When $A>0$, the lower pair at $y=A$ has force $W$ and height $F(A)-F(y)$. For any $A<1$,
the upper pair at $y=1$ has force $-W$ and height $F(y)-F(1)$. Both residues satisfy $a,b>0$: the old ordinates
of the two damping zeros lie in $(-1,A_o)$ and $(A_o,\infty)$, respectively,
so Lemma~\ref{proj:units} assigns positive and negative horizontal velocities $\dot X$ there;
multiplying~\eqref{proj:nodeforce} by $y^h$ and taking residues at $y=A$ (when $A\ne 0$) and $y=1$ yields
$a,b>0$. In the boundary case $A=0$, the old divergence line maps to a line meeting $y=0$ at $x=1/P$,
and equating coefficients of $1/y$ in $y^h W$ gives $b_1 a=j_*-(h+2)/P^2=\dot x(1/P,0)>0$.
Because the focus has negative trace and $Y\varphi(Y)=B(Y-AY_2)(Y-Y_2)$ is negative between the roots,
the focus lies between $\max(0,A)$ and $1$.

\begin{lemma}[Lower section]\label{proj:lower}
For $c_+>0$, if the given periodic orbit is neutral, then it crosses the lower damping zero, so $A>0$.
In the lower pair set $j=A/(1-A)$, $\ell=(1+j)bb_1$, and $\delta=1-b(1+j)(h-j)/h$ (keeping $\ell$ local to this
chart, while writing the original saddle coefficient ratio as $\theta/\beta$). Then
\begin{gather}
 0<j<2(h-1)/5,\qquad 0<\delta<1,\qquad
 a<2A\delta/P,\qquad a/A+b<h/[(1+j)(h-j)],\label{proj:lres}\\
 A>h/(Pu_N).\label{proj:lwall}
\end{gather}
At positive heights on the visited lower exterior, the coordinate $Z=y/(1-y)$ satisfies
\begin{equation}\label{proj:lclip}
 j(P-2)/(P+2j)<Z<j.
\end{equation}
Furthermore, there exist two visited positions $Z_e<j<Z_i$ on this lower pair at the same positive height such
that $Z_e+Z_i>2j$, $W_i=W_e$, and $W_i'\le W_e'$, where derivatives are taken with respect to height.
\end{lemma}

\begin{proof}
By Lemmas~\ref{ext:fold} and~\ref{geom:disk}, the original disk contains $(-t_s,A_o)$,
so $Y(A_o)>0$ by Lemma~\ref{proj:units}; hence $Y_2>Y(A_o)>0$ and the rescaling in~\eqref{proj:node} preserves
time orientation. The focus lies in $(\max(0,A),1)$ and both residues $a,b$ are positive,
so Lemma~\ref{two:middle} applies to this orbit. Any active upper pair contributes strictly positively to the log
multiplier and has exterior slope below $\gamma$. Neutrality therefore forces the lower pair to be active,
ruling out $A\le 0$. Lemma~\ref{two:middle} simultaneously yields~\eqref{proj:lres} and the visited equal-height
pair $Z_e<j<Z_i$ with $Z_e+Z_i>2j$, $W_i=W_e$, and $W_i'\le W_e'$ (including when an equal-speed cut separates
the orbit between the two damping zeros).

Applying Lemma~\ref{two:projection} to the lower pair gives $y>A(2Q-1)/(2Q+1)=A(P-2)/P$ on the visited exterior
$y<A$. Substituting $y=Z/(1+Z)$ and $A=j/(1+j)$ yields~\eqref{proj:lclip}.

To prove~\eqref{proj:lwall}, consider the singular direction $r_*=-u_N/h$ of~\eqref{proj:node} (which satisfies
$-hr_*^2-r_*=C_*$). Prior to any ordinate sign change, its determinant is $c_*=1+(2h+1)r_*=1-(2h+1)u_N/h<0$,
since $u_N>(h+2)/P>h/(2h+1)$. The wall inequality~\eqref{proj:wall} (with $B_0=1$ and $d=-(1+A)$) then gives
\[
 c_*(r_* y-x)+(1+A)r_*-e_*>0
\]
throughout the closed disk. From~\eqref{proj:nodeforce} we have $e_*=-(1+A)(C_*+\gamma/(h+1))-b_1(a+b)$.
Because the orbit crosses $y=A$ strictly, the nullcline point $(1/P,A)$ lies in the interior of the disk by
Lemma~\ref{geom:disk}. Evaluating the wall inequality at $(1/P,A)$ yields
\begin{equation}\label{proj:wall0}
 b_1(a+b)>c_*(Au_N/h+1/P)-(1+A)\big(\gamma/(h+1)-u_N^2/h\big).
\end{equation}
Subtracting the right-hand side of~\eqref{proj:wall0} from $b_1 h/[(1+j)(h-j)]$,
which strictly exceeds $b_1(a+b)$ by $a/A+b<h/[(1+j)(h-j)]$ in~\eqref{proj:lres} and $A<1$,
produces the positive rational expression
\[
 \frac{(PAu_N-h)\,[P((2h+1)u_N-h)A-2h(Pu_N-h-1)]}
      {h^2 P^2((h+1)A-h)}.
\]
Since $j<2(h-1)/5<h$, we have $A<h/(h+1)$, so the denominator is strictly negative.
The second bracket in the numerator increases linearly in $A$ (as $(2h+1)u_N>h$) and at $A=h/(h+1)$ equals
$h(h+2-Pu_N)/(h+1)<0$; thus that bracket is also strictly negative. Consequently $PAu_N-h>0$,
proving~\eqref{proj:lwall}.
\certref{cert_12_oblique.py}{check_oblique_identities_and_residues}%
  {The lower-chart constants and the wall expression at $(1/P,A)$.}%
  {The program factors the difference in the wall estimate. The disk argument supplies the signs.}
\end{proof}

\subsection{Oblique directions of negative exponent}

Suppose now that $c_+<0$, i.e., $C>q/(1-2q)^2>0$. We use $r=r_+$ and, under one additional threshold below,
the complementary root $r=r_-$. Since $C>0$, the smaller root satisfies $r_-<0<c_-$,
so both directions produce a negative quadratic exponent $Q=r/c<0$. Set $Q=-a$, $P=2a-1$, $p=a+1$, and
\[
 \begin{aligned} w&=(1-2q)a-1=-1/c, & B&=1+(1+2a)q,\\
 \gamma&=\frac{a(a-1)}{P^2}, &
 \mu&=\frac{pq(1+aq)}{B^2}=\frac14-\frac{k^2}{4B^2}. \end{aligned}
\]
For $r_+$ we have $w>0$ and $a>1/(1-2q)>1$. For $r_-$ we have $w<0$ and $0<a<1/(1-2q)$; we employ $r_-$ only when
$aq\ge 1-2q$, which is equivalent to $\mu\ge 2/9$ and forces $q>(1-2q)^2$, hence $q>1/4$ and $1<a<3$.
In both cases $P=2a-1>0$. Put $\varepsilon=\sgn(w)\in\{\pm 1\}$. In either upper chart,
we define the local coefficient $\ell$ by
\[
 p\ell=|\gamma-\mu|=\frac{(a+q)|w|}{P^2 B^2}.
\]

Let $Y(y)$ be the oblique ordinate along the original divergence line $x=-t_s(d+y)$. Since $r+t_s=Pt_s/w$,
we have $Y'(y)=-Pt_s/|w|<0$. By Lemma~\ref{proj:units}, $Y\varphi(Y)=P\dot Y$ on this line; its leading
coefficient in $Y$ is $\varepsilon B$, and its values at old ordinates $y=-1$ and $y=A_o$ have signs
$\varepsilon$ and $-\varepsilon$, respectively. Hence its two real zeros have old ordinates satisfying
$l>A_o>v>-1$, with $Y_l=Y(l)<Y_v=Y(v)$, and the corresponding horizontal velocities $\dot X$ have signs
$\varepsilon$ and $-\varepsilon$.

Before bounding the rescaled upper coefficients, we record that neutrality in the original saddle chart already
forces a visited zero of the saddle force gap.

\begin{lemma}[Force equality in the original saddle chart]\label{proj:saddlegap}
Take~\eqref{proj:saddle} with $A_o>0$, \eqref{ext:angular}, and~\eqref{ext:strict}.
Suppose a regular periodic orbit in $y>0$ is neutral. Then at some positive height strictly below both turns,
the forces of~\eqref{ext:W} satisfy $W_e=W_i$ and $W_e'\ge W_i'$. Consequently,
the divided difference of Lemma~\ref{ext:distance} has a zero with nonnegative derivative.
\end{lemma}

\begin{proof}
By Lemma~\ref{ext:fold}, both flights launch from the descending crossing of $y=A_o$ and terminate at the
ascending crossing; they share the same launch and return speeds, and neutrality gives equal durations $t_e=t_i$.
At equal positive height write $y_i<A_o<y_e$. In~\eqref{ext:W}, the pole term $\alpha y^k/(y-A_o)$ tends to
$+\infty$ on the exterior and to $-\infty$ on the interior as height approaches zero,
while all other terms remain bounded; hence $W_e-W_i>0$ at small positive heights.

Suppose for contradiction that every zero of $W_e-W_i$ on the common open height interval had strictly negative
derivative. Then $W_e-W_i$ would either stay strictly positive or cross zero once downwards.
Because both flights turn, Lemma~\ref{flight:area} excludes a fixed strict force order.
With a single downward crossing, Lemma~\ref{flight:area} places the exterior turn strictly farther in height than
the interior turn. Since the exterior slope stays below $1/4$ up to that turn by~\eqref{ext:exteriorslope},
Lemma~\ref{flight:duration} yields $t_e>t_i$, contradicting $t_e=t_i$.

Therefore there exists a positive height strictly below both turns at which $W_e=W_i$ and $W_e'\ge W_i'$.
Dividing $W_e-W_i$ by $y_e^k-y_i^k>0$ preserves the zero and the sign of its derivative. By~\eqref{ext:W},
this quotient is precisely $-\theta+\beta\mathcal J+\alpha\mathcal T$ in the notation of Lemma~\ref{ext:distance}.
\end{proof}

\begin{lemma}[Upper coefficient bounds]\label{proj:plus}
Take $c_+<0$ and either $r=r_+$, or $r=r_-$ when $aq\ge 1-2q$ in that chart.
Suppose the forces of Lemma~\ref{ext:fold} satisfy $W_e=W_i$ and $W_e'\ge W_i'$ at some positive height in the
common open projection of the given orbit. Then $Y_l>0$. Set
\[
 \begin{aligned} x_0&=\frac{1+v}{l-v}, & y_0&=\frac{A_o-v}{l-v}, &
 b&=\frac{Y_l}{Y_v-Y_l},\\ b_0&=t_s qP, & H&=t_s(a+q), &
 S&=\frac{Pt_s}{1+A_o}. \end{aligned}
\]
Then $y_0<A_o x_0$; moreover, $b>b_0$ if $w>0$, and $P/8<b<a$ if $w<0$.
In the rescaled variables $x=-\varepsilon X/(BY_l)$, $y=Y/Y_l$, and time $-\varepsilon BY_l\tau$,
the vector field becomes
\begin{equation}\label{proj:neg}
 \dot x=-a x^2+(1+K-y)x+C_*y^2+e_*y+j_*,
 \qquad \dot y=xy-K/P,\qquad K=1+1/b,\qquad C_*=-\mu/p.
\end{equation}
Writing $R(y)=\dot x|_{x=K/(Py)}$, the scaled residues $U=\varepsilon R(1)/(K-1)$ and $V=-\varepsilon R(K)/(K-1)$
are both strictly positive. Whenever $b<a$, they satisfy
\begin{equation}\label{proj:pole}
 p\ell>b(a-b)(U+V).
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{1}{Locate the damping zeros}
Along the original divergence line, $P\dot Y=\varepsilon B(Y-Y_l)(Y-Y_v)$. Evaluating at $y=-1$ and $y=A_o$,
using $r=a/w$, and substituting $e=[C+(1+q)t_s^2]d-\beta-\alpha$ into the formula for $Y_l$ gives the exact identities
\begin{align}
 (\beta,\alpha)&=\frac{t_s^2 PB(1+A_o)}{w^2(x_0+y_0)^2}
         \big(x_0(1+x_0),\,y_0(1-y_0)\big),\label{proj:ab}\\
 b&=b_0+(a-S)x_0+(t_s w-S)y_0,\qquad
 k\theta=(a+q)t_s^2 B/w^2.\label{proj:b}
\end{align}
Note that $H+b_0=a$ and $a+t_s w=Pt_s$. From $p_0>2(1+k)/5$ we obtain $S=Pt_s(1-p_0)<P/5$ (since
$1-p_0<(3-2k)/5=(1+2q)/5=1/(5t_s)$). We also have
\[
 S<b_0+\frac{H(x_0+y_0)}{1+x_0-y_0}.
\]
Indeed, $S-b_0=Pt_s(k-p_0)$; this is nonpositive if $p_0\ge k$, while for $p_0<k$ the second estimate of
Lemma~\ref{ext:distance} gives $\theta/(\alpha+\beta)>(1-p_0)(k-p_0)/k$,
which yields the displayed bound upon substituting~\eqref{proj:ab} and~\eqref{proj:b}.

To sharpen this bound, let $z_1<p_0<z_2$ be the positions corresponding to the assumed zero of the saddle force
gap. Write bars for weighted means with weights $z_\nu^2/|z_\nu-p_0|$ as in Lemma~\ref{ext:distance},
and let $g_m(z)$ denote $-A_o$ times the derivative of $y^k/(y-A_o)$ with respect to $y^k$, where $y=z/(1-z)$.
Differentiating the force gap in height at the zero yields
\[
 \beta\bar f\ge\theta+(\alpha/A_o)\bar g_m,\qquad
 f(z)=\frac{(1-z)(k-z)}{k},\qquad
 g_m(z)=\frac{p_0(1-z)[kp_0-(k+p_0-1)z]}{k(z-p_0)^2}.
\]
We claim $g_m>0$ and $g_m>f$ for $0<z<1$ ($z\ne p_0$). The linear factor in the numerator of $g_m$ has positive
endpoint values $kp_0$ and $(1-k)(1-p_0)$, so $g_m>0$ throughout, and $f\le0$ for $z\ge k$. For $0<z<k$,
$g_m-f$ has the sign of $z^2-(k+2p_0)z+p_0(1+k)$, which decreases on $(0,k)$ because $2p_0>4(1+k)/5>k$ and
evaluates to $p_0(1-k)>0$ at $z=k$. Setting $D_m=4(1+k-p_0)^3/27<1/2$,
the mean estimate in the proof of Lemma~\ref{ext:distance} yields $0<\bar f<(1-p_0)D_m/k$.
Combining this with~\eqref{proj:ab}, \eqref{proj:b}, and $2(a+q)>P$ gives
\[
 1>\frac{\theta}{\beta\bar f}>
 \frac{a+q}{PD_m}\frac{(x_0+y_0)^2}{x_0(1+x_0)}
 >\frac{x_0+y_0}{1+x_0},
\]
using $1/(2D_m)>1$ and $x_0+y_0>x_0$. Using $\bar g_m>\bar f$ in $\beta\bar f\ge\theta+(\alpha/A_o)\bar g_m$
gives $\alpha/(A_o\beta)<1-\theta/(\beta\bar f)<(1-y_0)/(1+x_0)$. By~\eqref{proj:ab},
$\alpha/\beta=y_0(1-y_0)/[x_0(1+x_0)]$, so this implies $y_0<A_o x_0$. Equivalently $1+A_o>(x_0+y_0)/x_0$,
so $S<Pt_s x_0/(x_0+y_0)$. Substituting this into~\eqref{proj:b} gives
\[
 b>b_0+t_s w(y_0-x_0).
\]
For $w>0$, this immediately gives $b>b_0$ whenever $y_0\ge x_0$. If instead $y_0<x_0$,
then~\eqref{proj:b} gives $b-b_0=(a-S)(x_0-y_0)+(Pt_s-2S)y_0>0$, because $S<P/5$ implies $a-S>0$ and
$Pt_s-2S=Pt_s(2p_0-1)>0$ (as $p_0>2(1+k)/5>1/2$).

For $w<0$ (where $q>1/4$ and $1<a<3$), put $D_b=PD_m/(a+q)$. We have $P/(a+q)<35/22$, $D_m<5/24$,
and hence $D_b<1/3$. From $D_b x_0(1+x_0)>(x_0+y_0)^2>x_0^2$ we obtain $x_0<D_b/(1-D_b)<1/2$,
and maximizing $\sqrt{D_b x_0(1+x_0)}-x_0$ over $x_0>0$ gives
\[
 y_0<\frac{1-\sqrt{1-D_b}}{2}
     =\frac{PD_m}{2(a+q)(1+\sqrt{1-D_b})}
     <\frac{3P}{50(a+q)}.
\]
Since $b>b_0+t_s w(y_0-x_0)>b_0-t_s|w|y_0$ and $|w|=1-(1-2q)a<2/3$, we deduce
\[
 \frac{b}{P}>t_s\left(q-\frac{3|w|}{50(a+q)}\right)
 >\frac35\left(\frac14-\frac{3}{50}\cdot\frac{2/3}{5/4}\right)>\frac18,
 \qquad b<b_0+a x_0<a.
\]
In particular $b>0$ in both directions, and since $Y_v-Y_l=Pt_s(l-v)/|w|>0$, we conclude $Y_l>0$.

\proofstep{2}{Bound the residues}
The rescaling in~\eqref{proj:neg} divides the restoring values at $y=1$ and $y=K$ by $(BY_l)^2$.
Using Lemma~\ref{proj:units}, $Y_v-Y_l=Pt_s(l-v)/|w|$, and the factorizations
$(l-A_o)(1+l)=(l-v)^2(1-y_0)(1+x_0)$ and $(A_o-v)(1+v)=(l-v)^2 x_0 y_0$, we obtain
\begin{equation}\label{proj:UV}
 (U,V)=\frac{p\ell}{bH}\big((1+x_0)(1-y_0),\,x_0 y_0\big).
\end{equation}
Both components are strictly positive because $x_0>0$ and $0<y_0<1$. Thus~\eqref{proj:pole} reduces to
$H>(a-b)(1+x_0-y_0)$. Set
\[
 D_r=1+x_0-y_0,\qquad u=\frac{x_0}{D_r},\qquad v_1=\frac{y_0}{D_r},\qquad
 J_r=\frac{P(1-2q)}{a+q},\qquad \rho=\frac{P(1-3q)}{5(a+q)}.
\]
Then $D_r,u,v_1>0$ and $J_r>5\rho>0$. Since $\rho=(P/5-b_0)/H$, Step~1 gives
\[
 \xi:=\frac{S-b_0}{H}<\min\{\rho,\,u+v_1\}.
\]
Using~\eqref{proj:b} to express $(b-b_0)/H$ yields the exact identity
\[
 \frac{H-(a-b)D_r}{HD_r^2}=(u-v_1)^2+J_r v_1-\xi(u+v_1).
\]
If $u\le\rho$, replacing $\xi$ by $u+v_1$ shows that the right-hand side strictly exceeds $(J_r-4u)v_1>0$.
If $u=\rho+d$ with $d\ge 0$, replacing $\xi$ by $\rho$ shows that it strictly exceeds $(d-v_1)^2+\rho
d+(J_r-3\rho)v_1>0$. This proves~\eqref{proj:pole} in both directions.
\certref{cert_12_oblique.py}{check_oblique_identities_and_residues}%
  {The two root ordinates and the displayed expressions for $\alpha,\beta$ in terms of them.}%
  {The identities for $b,\theta,\gamma-\mu$, the factorizations for the two means and the algebra in both
  branches of the residue bound.}
\end{proof}

Notice that the rescaling in~\eqref{proj:neg} reverses physical time for $r_+$ ($w>0$) and preserves physical
time for $r_-$ ($w<0$). Accordingly, the marked side of the upper damping zero $y=K$ switches between the two
directions. The next lemma works in the normalized time of~\eqref{proj:neg}.

\begin{lemma}[Upper section]\label{proj:upper}
Assume the hypotheses of Lemma~\ref{proj:plus}. In particular, at some common
positive height in the saddle chart we have $W_e=W_i$ and $W_e'\ge W_i'$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For $w>0$, the focus in~\eqref{proj:neg} lies in $(1,K)$. The lower pair at $y=1$, if active,
contributes strictly negatively to the log multiplier in normalized time and has exterior slope less than $1/4$.
On the visited upper exterior $y>K$, the force slope satisfies $W_e'<\gamma$.
\item For $w<0$, the focus lies strictly above $K$, and the orbit crosses $y=K$ while staying strictly above
$y=1$. On the unmarked piece $1<y<K$, the force slope satisfies $W_R'<1/4$.
\item Throughout the periodic disk in either direction,
\begin{equation}\label{proj:ucap}
 y<K(1+1/a).
\end{equation}
\end{enumerate}
If the orbit is neutral, then the upper zero $y=K$ is active, $b<P/5$, and $\Delta:=\ell-b(a-b)U/p>0$. Moreover,
there exist visited positions $1<l<K<n$ at equal upper heights such that
\[
 W(l)=W(n),\qquad \varepsilon[W'(l)-W'(n)]\le 0,\qquad
 \frac{l}{l-1}+\frac{n}{n-1}>2(1+b),
\]
with derivatives taken in height. In particular, $V<(n-K)\Delta<K\Delta/a$.
\end{lemma}

\begin{proof}
\proofstep{1}{Locate the mark and bound the projection}
In~\eqref{proj:neg}, the relative divergence is $\varphi(y)=-(y-1)(y-K)/y$. For $w>0$,
time reversal turns the attracting focus into a source (positive trace), so the focus lies in $(1,K)$. For $w<0$,
time is preserved and the focus remains a sink. Its original abscissa $-A_o t_s/m_o$ lies strictly below
$-t_s(d+m_o)$ (because $m_o<A_o$ and $m_o>0$), so its oblique ordinate $Y=r_- m_o-x+f$ strictly exceeds the
divergence-line ordinate $Y(m_o)>Y(A_o)>Y_l$, placing the scaled focus ordinate strictly above $1$.
Since $\varphi<0$ at the sink, it cannot lie in $[1,K]$ and must therefore lie strictly above $K$.
By Lemma~\ref{geom:mechlemma}, the orbit cannot reach $y=1$ because that would require $R(1)>0$,
contradicting $U=-R(1)/(K-1)>0$. Zero flux across the periodic disk therefore forces the orbit to cross $y=K$.

To prove~\eqref{proj:ucap}, let $Y_t$ be the maximum ordinate of the disk; we may assume $Y_t>K$.
By Lemma~\ref{geom:disk}, the horizontal chord length $L_c(y)$ is concave on the vertical projection.
Zero flux of the vector field with respect to the Dulac density $y^{2a-1}$ gives
\[
 \int L_c(y)(y-K)(y-1)y^{2a-2}\,\dd y=0.
\]
Discard the nonnegative contribution from $y<1$. Because $L_c(Y_t)=0$ and $L_c$ is concave,
$L_c(y)/(Y_t-y)$ is nondecreasing on the projection, so $L_c(y)(1-1/y)/(Y_t-y)$ is strictly increasing on $y>1$
inside the projection. Since $Y_t>K$, zero flux forces the disk to meet $(1,K)$ in ordinate.
Extending this factor by zero to $(0,1]$ and below the projection and replacing it on $(0,Y_t)$ by its positive
value at $y=K$ strictly decreases the integral against $(Y_t-y)(y-K)y^{2a-1}\,\dd y$ (which has the same sign as
$y-K$). Hence
\[
 0>\int_0^{Y_t}(Y_t-y)(y-K)y^{2a-1}\,\dd y
 =\frac{2Y_t^{2a+1}}{2a(2a+1)(2a+2)}\big(aY_t-(1+a)K\big),
\]
proving $aY_t<(1+a)K$, which is~\eqref{proj:ucap}.

\proofstep{2}{Bound the slope on the unmarked side in each direction}
For the upper pair, take $F_y=(y-1)(y-K)y^{a-2}$, height $\omega=F(y)-F(K)$, and partial fractions
\begin{equation}\label{proj:upperW}
 W=-\frac{y^p R(y)}{(y-1)(y-K)}
 =\gamma F+\varepsilon y^p
   \left[-\ell+\frac{U}{y-1}+\frac{V}{y-K}\right]+\mathrm{const},
\end{equation}
where the additive constant depends on the choice of primitive $F$. Differentiating in height yields
\[
 \gamma-W'=\varepsilon\frac{y^2}{(y-1)(y-K)}[p\ell+UB_1+VB_K],\qquad
 B_s=\frac{ps-ay}{(y-s)^2}.
\]
For $w>0$, the assertions for the lower pair at $y=1$ follow directly from Lemma~\ref{neg:unit}.
On the visited upper exterior $K<y<K(1+1/a)$, \eqref{proj:ucap} gives $pK-ay>0$, so $B_K>0$.
Setting $z=1/(y-1)\in(0,b)$, we have $B_1=z(z-a)$. If $b<a/2$, then $B_1\ge -b(a-b)$,
so~\eqref{proj:pole} renders the bracket $p\ell+UB_1+VB_K$ strictly positive. If $b\ge a/2$,
then $B_1\ge -a^2/4$. Using~\eqref{proj:UV}, \eqref{proj:b}, $S<P/5$, and $Pt_s>2P/5$, we have
\[
 \frac{U+V}{p\ell}=\frac{1+x_0-y_0}{bH}
 \le\frac{b+H-P/5}{bH(a-P/5)}<\frac{4}{a^2},
\]
since the middle expression decreases in $b$ and at $b=a/2$ the strict inequality reduces to $(H-a/2)(a-2P/5)>0$
(as $H=t_s(a+q)>a/2$ and $a>2P/5$). Thus $W_e'<\gamma$ for $w>0$.

In either direction, set $z=1/(y-1)$, $Z=1+z=y/(y-1)$, and $j=1+b$. With $\Delta=\ell-b(a-b)U/p$,
the slope formula transforms identically into
\begin{align}
 \varepsilon(\gamma-W')&=b[UD_0+p\Delta T+bVM],\label{proj:highG}\\
 D_0&=Z^2(a-b-z),\qquad T=\frac{Z^2}{b-z},\notag\\
 M&=\frac{Z^2 z[(p+b)z-ab]}{(b-z)^3},\qquad N=p(a-b)T+jM.\notag
\end{align}
Whenever $b<a$, inequality~\eqref{proj:pole} gives $\Delta>0$; this holds in particular throughout $w<0$.

For $w<0$, denote the unmarked force on $1<y<K$ by $W_R$. Here $z>b$,
so $T<0$ and $M<0$ (since $(p+b)z-ab>(p+b)b-ab=b(1+b)>0$). If $b\ge a/2$, then $D_0<0$ as well,
whence $W_R'<\gamma<1/4$. Otherwise $P/8<b<a/2$ by Lemma~\ref{proj:plus}; set $u=a-P/8>a-b>1/2$.
Maximizing $D_0=(1+z)^2(a-b-z)$ over $z>-1$ gives $D_0\le \frac{4}{27}(a+1-b)^3$, so~\eqref{proj:highG} implies
\[
 W_R'<\gamma+\frac{4}{27}bU(a+1-b)^3.
\]
Since $\mu$ increases in $q$ at fixed $a$, evaluating at $q=1/3$ gives $P^2 p\ell=P^2(\mu-\gamma)\le
(3a+1)(3-a)/[4(a+2)^2]$. Because $(x+1)^3/x$ increases for $x>1/2$ and $bU<p\ell/(a-b)$ by~\eqref{proj:pole},
we obtain $W_R'<\gamma+1/(4P^2)=1/4$ once we verify
\[
 27u(a+2)^2>4(3a+1)(3-a)(u+1)^3.
\]
Writing $a=1+v$ ($v>0$), multiplying the difference by $128$ yields the strictly positive polynomial
$216+2322v+7641v^2+9774v^3+4428v^4+648v^5$.

\proofstep{3}{Use neutrality to obtain a visited force equality}
Assume now that the orbit is neutral. For $w>0$, any active lower pair contributes strictly negatively to the log
multiplier by Step~2, so the upper zero $y=K$ must be active; for $w<0$, $y=K$ is the only active zero.
At equal upper heights $1<l<K<n$, dividing the marked minus unmarked force gap by $n^p-l^p>0$ gives,
in the notation of Lemma~\ref{neg:unit},
\[
 \ell-UT_1-VT_K
\]
in both directions, because switching which side is marked cancels $\varepsilon$ in~\eqref{proj:upperW}.
Since $V>0$, the pole at $K$ is negative on the marked side and positive on the unmarked side,
and the two segments share both section speeds (even if the marked segment terminates at the equal-speed cut of
Lemma~\ref{two:width}).

If every zero of this force gap on the common open height interval had strictly positive derivative,
then the gap would either stay negative or cross zero once upwards. With two turns,
Lemma~\ref{flight:area} excludes a fixed force order; in the remaining cases (including a fixed order with a
cut), Lemma~\ref{flight:area} places the unmarked turn strictly farther in height than the marked endpoint.
Applying Lemma~\ref{flight:duration} with the unmarked slope bound ($<1/4$) of Step~2 from any switch to that
turn yields a strictly longer unmarked duration. For $w>0$ this makes the upper pair contribute negatively in
normalized time (just as any active lower pair does), while for $w<0$ it contradicts equality of the two
durations. Hence there exists a visited zero with nonpositive derivative on this orbit.

The proof of~\eqref{neg:unitbound} uses only the expression $\ell-UT_1-VT_K$, positivity of $\ell,U,V$,
and the upper height density, so it applies to this zero in both directions and yields $b<P/5$ together with
$l/(l-1)+n/(n-1)>2(1+b)$. At that zero, $\ell=UT_1+VT_K$ with $T_1>b(a-b)/p$ and $T_K>1/(n-K)$, whence
\[
 V<(n-K)\Delta<K\Delta/a
\]
by~\eqref{proj:ucap}. In particular $b<P/5<a$ implies $\Delta>0$, and $bV<j\Delta/a$ ensures that
\[
 p\Delta T+bVM=p\big[\Delta-(a-b)bV/j\big]T+(bV/j)N
\]
expresses~\eqref{proj:highG} as a strictly positive linear combination of $D_0,T,N$.
\certref{cert_12_oblique.py}{check_oblique_identities_and_residues}%
  {The chord integral of Step~1 and the slope formula of Step~2.}%
  {The program evaluates the normalized moment, expands the reflected slope polynomial and
  verifies~\eqref{proj:highG}. The flux and neutrality arguments are given above.}
\end{proof}

\subsection{The shapes of the force derivatives}

We refer to the pair at $y=A$ in~\eqref{proj:node} as the \emph{lower pair} and to the pair at $y=K$
in~\eqref{proj:neg} with $w>0$ as the \emph{positive upper pair}. For these two pairs we write $W_e,W_i$ for the
forces on the unmarked and marked sides, respectively. For the upper pair with $w<0$ we denote the marked and
unmarked forces by $W_L$ and $W_R$. In all three cases, the first subscript in this ordering corresponds to
$Z<j$, where
\[
\begin{array}{c|ccc}
 & Z & j & s_0 \\ \hline
 \text{lower} & y/(1-y) & A/(1-A) & h-1-2j \\
 \text{upper} & y/(y-1) & 1+b & a+2-2j
\end{array}
\qquad\text{and}\qquad s=Z-j.
\]
Here $P=2h+3$ in the lower pair and $P=2a-1$ in the upper pairs. The parameter $\ell$ retains its local
definition in each chart, and $D_0$ in~\eqref{proj:highG} is a slope profile distinct from the return
displacement $D$. The neutral-orbit bounds $j<2(h-1)/5$ (Lemma~\ref{proj:lower}) and $b<P/5$
(Lemma~\ref{proj:upper}) give $s_0>j/2$ in both charts. On the open branches,
the height derivative with respect to $Z$ is
\begin{equation}\label{proj:density}
 \omega_Z=\begin{cases}
  s(1+Z)^{h-1}Z^{-h-3}/(1+j), & \text{lower},\\
  s(Z-1)^{-a-2}Z^{a-2}/b, & \text{upper}.
 \end{cases}
\end{equation}
Define the height second-derivative operator $\mathcal L f:=f_{ZZ}-(\log|\omega_Z|)_Z f_Z=\omega_Z^2 f''$ and the
inverse-power curvature functional $\mathcal P(f):=3f\mathcal L f-5f_Z^2$. For $f>0$,
the inequality $\mathcal P(f)>0$ is equivalent to $(f^{-2/3})''<0$ in height. By Cauchy--Schwarz,
$f\mapsto\mathcal P(f)/f$ is superadditive and positively homogeneous,
so strict positivity of $\mathcal P$ is preserved by positive linear combinations and by adding nonnegative constants.

\begin{lemma}[Shape of the slopes]\label{proj:valley}
Assume the neutral-orbit bounds of Lemma~\ref{proj:lower} or Lemmas~\ref{proj:plus} and~\ref{proj:upper},
respectively.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For the lower pair (taking $\mu:=\gamma$) and the positive upper pair,
at all positive heights on the visited exterior $Z<j$,
\[
 W_e'<\mu,\qquad W_e''>0,\qquad W_e'''<0,\qquad
 \big((\mu-W_e')^{-2/3}\big)''<0.
\]
On the interior $Z>j$, the sublevel set $\{W_i'<\mu\}$ is either empty or a single open interval containing a
unique, nondegenerate slope minimum; $W_i'$ decreases strictly to this minimum on that interval and increases
strictly from the minimum to the other damping zero, with $W_i'''>0$ throughout this rising part.
If $\{W_i'<\mu\}$ is nonempty and $s_0\le 18j$, then $W_i'$ has no other stationary points on $Z>j$.
\item For the negative upper pair ($w<0$), on $1<Z<j$ we have
\[
 W_L'>\mu,\qquad W_L''<0,\qquad \big((W_L'-\mu)^{-2/3}\big)''<0.
\]
On $Z>j$, the slope $W_R'$ increases strictly to a unique maximum and then decreases strictly,
with $W_R'''<0$ throughout the falling part.
\end{enumerate}
\end{lemma}

\begin{proof}
\proofstep{1}{Exterior derivatives and inverse-power curvature}
For the lower pair, define the three profiles
\begin{align}
 f_1&=\frac{Z^2(h-1-j-Z)}{h-j},\qquad f_2=\frac{(1+j)Z^2}{j-Z},\notag\\
 f_3&=f_2+\frac{2j(1+j)}{hP}\,
 \frac{(1+Z)Z^2[(h+1+j)Z-hj]}{(j-Z)^3}.\label{proj:f123}
\end{align}
Setting $\eta=aP/(2A)$, differentiating~\eqref{proj:nodeforce} in height yields the exact decomposition
\begin{equation}\label{proj:lowG}
 \frac{\gamma-W'}{hb_1}=(1-\delta)f_1+(\delta-\eta)f_2+\eta f_3,
\end{equation}
whose three coefficients are strictly positive by~\eqref{proj:lres}. On the visited exterior
interval~\eqref{proj:lclip}, we verify the stronger inequalities $f>\sigma_f$, $f_Z>0$,
and $3(f-\sigma_f)\mathcal L f>5f_Z^2$ with
$\sigma_{f_1}=\frac{7h-1}{9h+4}f_1$ and $\sigma_{f_2}=\sigma_{f_3}=\frac{j(1+j)}{5}$.
The first lower bound varies with $Z$. In all three tests the derivatives act on $f$ alone.
Substituting $2h=2+5j+u$ and $Z=j(P-2+v)/(P+2j+v)$ with $u,j>0$ and
$v\ge 0$, every substitution denominator is positive and, after clearing these positive denominators,
all nonzero numerator and denominator coefficients share the same strict sign,
with a term independent of $v$ surviving on the lower boundary $v=0$. These inequalities imply $f>0$, $f_Z>0$,
$\mathcal L f>0$, and $\mathcal P(f)>0$ for $f=f_1,f_2,f_3$, hence the asserted exterior signs for the lower pair
(noting $\omega_Z<0$ on $Z<j$).

For either upper pair on $0<z<b$ (corresponding to $1<Z<j$), we use~\eqref{proj:highG},
where the coefficients of $D_0,T,N$ are strictly positive by Lemma~\ref{proj:upper}.
Writing $f(0)$ for the value at $z=0$, the exact polynomial certificate verifies $f_z>0$ and $\mathcal
P(f-f(0))>0$ for $f=D_0,T,N$ on $2a=1+5b+u$ ($u,b>0$), $0<z<b$, using $z=bv/(1+v)$ ($v>0$) for $D_0,T$ and
splitting $N$ at $z=ab/[a+2(1+b)]$ via $z=ab/[a+2(1+b)(1+v)]$ and $z=ab(1+v)/[a(1+v)+2(1+b)]$ ($v\ge 0$,
including the shared boundary $v=0$). Because the combination in~\eqref{proj:highG} evaluates at $z=0$ to
$p\ell=|\gamma-\mu|$, the corresponding combination of $f-f(0)$ equals $\mu-W_e'$ for $w>0$ and $W_L'-\mu$ for
$w<0$. Each summand is positive with positive second derivative in height,
so superadditivity of $\mathcal P(f)/f$ and $\omega_Z<0$ yield all stated signs on $1<Z<j$.
For these six profiles the argument needs strict signs at finite parameters only.
Clearing denominators gives no uniform margin near the excluded endpoints.
\certref{cert_12_oblique.py}{check_valley_slopes}%
  {The lower interval~\eqref{proj:lclip} and the upper range $0<z<b<P/5$, both containing the visited exterior.}%
  {The program checks~\eqref{proj:lowG}, the three lower bounds, and the derivative and power inequalities on the
  exterior intervals of Step~1.}

\proofstep{2}{Interior slope profile and stationary points}
On $s=Z-j>0$, define
\begin{equation}\label{proj:R}
 H=Z^2[s_0-s-\mathcal R],\qquad
 \mathcal R=\sum_{d=1}^3\frac{c_d}{s^d},\qquad c_d>0,
\end{equation}
so that $\gamma-W_i'=\ell H$ in the lower pair by~\eqref{proj:lowG}, and $\varepsilon(\gamma-W')=bUH$ in the
upper pairs by~\eqref{proj:highG}. Strict positivity of $c_1,c_2,c_3$ follows immediately from expanding the pole
numerators $(1+Z)[(h+1+j)Z-hj]$ and $z[(p+b)z-ab]$ in powers of $s=Z-j$ at $s=0$.

The quotient $Y:=H/Z^2=s_0-s-\mathcal R$ is strictly concave on $s>0$ and tends to $-\infty$ at both ends
$s\downarrow 0$ and $s\to\infty$. At any stationary point of $H$ where $Y\ge 0$,
differentiating $H=Z^2 Y$ gives $H_Z=2ZY+Z^2 Y_Z=0$, hence $Y_Z=-2Y/Z$ and $H_{ZZ}=-6Y+Z^2 Y_{ZZ}<0$. Therefore,
whenever $\{H>0\}$ is nonempty, $H$ has a unique maximum on $\{H>0\}$, which is nondegenerate. Past this maximum,
$H_Z<0$ and $H_{ZZ}<0$ persist for all larger $s$: while $Y\ge 0$, $H_Z<0$ gives $Y_Z<-2Y/Z$ and hence
$H_{ZZ}=2Y+4ZY_Z+Z^2Y_{ZZ}<-6Y+Z^2Y_{ZZ}<0$; once $Y<0$, both $Y<0$ and $Y_Z<0$ persist,
keeping $H_Z<0$ and $H_{ZZ}<0$. In the negative upper direction ($w<0$),
$H_{ZZ}<0$ holds on all of $s>0$: the smooth part $Z^2(s_0-s)$ has second derivative $2(a-2-4b)-6s<0$ because
$b>P/8$ implies $a-2-4b<a-2-(a-1/2)<0$, while each pole term $Z^2/s^d=(s+j)^2/s^d$ is strictly convex.

On the falling part of $H$ just identified ($H_Z<0$, $H_{ZZ}<0$), we claim $\mathcal L H<0$.
If $(\log\omega_Z)_Z\le 0$, this is immediate from $\mathcal L H=H_{ZZ}-(\log\omega_Z)_Z H_Z$.
If $(\log\omega_Z)_Z>0$, then~\eqref{proj:density} yields $0<(\log\omega_Z)_Z<1/s-4/Z$, which forces $s<j$.
On $0<s<j$, the smooth part of $sH_{ZZ}-H_Z$ equals $-3s^2-j(2s_0-j)<0$ (using $s_0>j/2$),
while each term $Z^2/s^d$ satisfies $s(Z^2/s^d)_{ZZ}-(Z^2/s^d)_Z>0$ because $Z^2/s^d$ is decreasing and strictly
convex for $s<j$. Thus $sH_{ZZ}-H_Z<0$, which implies $\mathcal L H<H_{ZZ}-(1/s)H_Z<0$.
Since $\mu\le\gamma$ in both the lower and positive upper pairs, $\{W_i'<\mu\}$ is a strict superlevel set of $H$
at a nonnegative level, so when this set is nonempty, the unique minimum of $W_i'$ on it corresponds to the
maximum of $H$ and $W_i'''>0$ on the entire rising part; for $w<0$, the reversed sign $\varepsilon=-1$ flips the
maximum of $H$ into the unique maximum of $W_R'$ with $W_R'''<0$ on the falling part.

Finally, if $H>0$ somewhere on $s>0$, then $c_1<s(s_0-s)\le s_0^2/4$. Differentiating~\eqref{proj:R} gives
\[
 \frac{H_Z}{Z}=2s_0-j-3s+\frac{c_1(j-s)}{s^2}
         +\sum_{d=2}^3\frac{c_d[dj+(d-2)s]}{s^{d+1}}.
\]
The final sum is strictly decreasing in $s>0$, so
\[
 \left(\frac{H_Z}{Z}\right)_Z<-3+\frac{c_1(s-2j)}{s^3}
 \le -3+\frac{c_1}{27j^2}< -3+\frac{s_0^2}{108j^2},
\]
so the derivative on the left is strictly negative whenever $s_0\le 18j$.
Hence $H_Z/Z$ can vanish at most once on $s>0$, precluding any earlier stationary point of $W_i'$ (in particular
throughout the positive upper range $b>P/7$, where $s_0=a-2b<(3b+1)/2<3j/2$).
\end{proof}

\begin{remark}[Earlier stationary points under the lower residue bounds]\label{proj:extra_stationary_rem}
Under the algebraic residue bounds~\eqref{proj:lres} alone, earlier stationary points of $W_i'$ are not excluded.
Taking $h=101/100$, $j=(h-1)/100$, $A=j/(1+j)$, and
\[
 \delta=\frac{1000j^2}{(1+j)(h-j)+1000j^2},\qquad
 b=\frac{(1-\delta)h}{(1+j)(h-j)},
\]
setting first $a=0$ gives $\mathcal R=h\delta/(bs)=1000j^2/s$ by~\eqref{proj:lowG}. In $u=s/j$,
\[
 \frac{H}{jZ^2}=98-u-\frac{1000}{u},\qquad
 \frac{H_Z}{jZ}=195-3u+\frac{1000(1-u)}{u^2}.
\]
The first expression is negative through $u=10$ and positive at $u=20$,
whereas the second takes signs $+,-,+$ at $u=1,2,10$. For small $a>0$ satisfying~\eqref{proj:lres},
the correction $\eta(f_3-f_2)$ in~\eqref{proj:lowG} is negative on $Z>j$ by~\eqref{proj:f123},
so $H<0$ persists up to $u=10$, and by continuity the four test signs survive,
producing at least two stationary points of $W_i'$ prior to its minimum.
Although no periodic orbit with such an extra stationary point is known,
the algebraic hypotheses alone do not rule it out; Lemma~\ref{curv:bump} in Section~\ref{sec:curvature} handles
any such earlier stationary points.
\end{remark}

\subsection{The reference slope at the upper zero}

We now specialize to the $r_+$ chart with $c_+<0$ for a neutral orbit satisfying the saddle gap condition of
Lemma~\ref{proj:plus}, and suppose $\mu>2/9$. Since $\gamma>\mu>2/9$, we have $aq>1-2q$ and $a>2$. Put
\[
 u=\frac{1+k/B}{2}=\frac{P+(a-2)b_0}{P(1+b_0)}.
\]
Then $\mu=u(1-u)$ and $u>a/P$ (since $u-a/P=(a-1-2b_0)/[P(1+b_0)]=t_s w/[P(1+b_0)]>0$). Moreover,
\begin{equation}\label{proj:angle}
 \gamma-\mu=\frac{(a-b_0)(a-1-2b_0)}{P^2(1+b_0)^2},
 \qquad \frac{P}{a+4}<b_0<b<\frac{P}{5}.
\end{equation}
Here $P/(a+4)<b_0=t_s qP$ is equivalent to $aq>1-2q$, while $b_0<b<P/5$ combines Lemmas~\ref{proj:plus}
and~\ref{proj:upper}.

\begin{lemma}[Reference slope for a neutral upper pair]\label{proj:shift}
Assume~\eqref{proj:saddle}, \eqref{ext:angular}, \eqref{ext:strict}, and $c_+<0$.
Take a regular neutral orbit around a strong attracting focus in $y>0$,
with a zero of the saddle force gap as in Lemma~\ref{proj:plus}. In its positive upper pair,
if $b\le P/7$ and $\mu>2/9$, then $W_e'<2/9$ and $\big((2/9-W_e')^{-2/3}\big)''<0$ throughout the visited
exterior.
\end{lemma}

\begin{proof}
Steps~1 and~2 reduce the desired signs to three polynomial tests. The projection bound suffices except when
\[
 a\ge 10,\qquad \frac{3}{16}<q<\frac{1}{5},\qquad b_0<b\le \frac{P}{7}.
\]
Here the $D_0$ test can fail near the outer end of that projection, as the limiting polynomial in Step~6 shows.
In Steps~3--5 we bound the launch speed by a barrier in the periodic disk and use the impulse response
of an affine force to show that the turn occurs before the certified cutoff.
Step~6 checks the rational inequalities used in this argument. The orbit comparison in Steps~3--5
is proved here and is bypassed by the different cutoff in Lean.

\proofstep{1}{Express the shifted slope in three profiles}
From~\eqref{proj:angle} and $b\le P/7$, we have $P/(a+4)<b_0=qP/(1+2q)<P/7$, which yields $a>3$ and $q<1/5$. Define
\[
 d_*(s)=\frac{(a-2)p(1+s)^2}{9(a-s)(a-1-2s)},\qquad\text{so that}\qquad
 d_*(b_0)=\frac{\gamma-2/9}{\gamma-\mu}.
\]
By~\eqref{proj:highG} and Lemma~\ref{proj:upper}, $(2/9-W_e')/(\gamma-\mu)$ is a convex combination of
$f/f(0)-d_*(b_0)$ for $f\in\{D_0,T,N\}$. Since $\mathcal L f>0$ by Lemma~\ref{proj:valley},
proving $\mathcal P(f/f(0)-d_*(b_0))>0$ for each $f\in\{D_0,T,N\}$ automatically implies $f/f(0)-d_*(b_0)>0$,
hence both $W_e'<2/9$ and $\big((2/9-W_e')^{-2/3}\big)''<0$ by superadditivity.

By the projection bound~\eqref{proj:ucap}, every visited exterior point satisfies $y=K(1+s/a)$ with $0<s<1$,
i.e., $z=b/[1+(1+b)s/a]$. To test $\mathcal P$ polynomially, set $w_1=b-z$, $s_1=z(1+z)$, $Y=w_1^3 f/f(0)$,
and $d=w_1 Y_z+3Y$. Then
\[
 \frac{f_z}{f(0)}=\frac{d}{w_1^4},\qquad
 \frac{\mathcal L f}{f(0)}=\frac{s_1(w_1 d_z+4d)-H_1 d}{s_1 w_1^5},\qquad
 H_1=s_1 w_1(\log|\omega_z|)_z.
\]
For a constant shift $d_*$, multiplying $\mathcal P(f/f(0)-d_*)$ by $s_1w_1^8>0$ gives
\[
 3(Y-d_* w_1^3)\big[s_1(w_1 d_z+4d)-H_1 d\big]-5s_1 d^2.
\]
After we clear the remaining positive denominators, the removable factors are powers of
$b-z,z,1+z,b,1+b,a,p,a-b$, all strictly positive on the visited exterior; moreover,
the denominator of $d_*(s)$ stays positive even up to $s=P/5$ because $a-1-2P/5=(a-3)/5>0$.

\proofstep{2}{Identify the range requiring a speed estimate}
For $q\le 3/16$, we split into two subranges with parameters
\[
\begin{array}{c|cc}
 & Q & \lambda \\ \hline
 q\le 9/50 & 9/50 & (2a-b+1)/[2a(a-b)] \\
 9/50<q\le 3/16 & 3/16 & (43a+35b+25)/(50a^2)
\end{array}
\]
Because $d_*(s)$ increases with $s$ up to $b$, we test $\mathcal P>0$ on $0<s<a\lambda$ at the larger shift
$d_*(\min(b,PQ/(1+2Q)))\ge d_*(b_0)$. Both intervals contain $0<s<1$: in the first,
$a\lambda-1=(b+1)/[2(a-b)]>0$; in the second, $50a(a\lambda-1)=35b+25-7a>0$ since $b>9P/68$.
The condition $aq>1-2q$ gives $a>32/9$ and $a>10/3$ in the respective subranges.
Splitting $b$ at $PQ/(1+2Q)$ (with lower bounds $P/(a+4)$ and $9P/68$, respectively,
and upper part extending from equality at the cut to $P/5$, thereby covering $b=P/7$) and parametrizing
$s=a\lambda/(1+t)$ ($t>0$), all three shifted power tests are certified positive by \cert{cert_12_oblique.py}
(\cert{check_shift_low_q}).

For $3/16<q<1/5$, the certificate (\cert{check_shift_high_q_and_height}) verifies the shifted power tests for $T$
and $N$ on $0<s<1$ for all $a>3$, and for $D_0$ on $0<s<1$ for $3<a<10$. For $a\ge 10$,
it certifies the $D_0$ power test on $0<s<S_b+1/300$, where
\[
 \chi=\frac{b-b_0}{a},\qquad c_0=\frac{23}{30},\qquad S_b=c_0+4\chi.
\]
Here $3P/22<b_0<b\le P/7$, so $0<\chi<(P/7-3P/22)/a=P/(154a)<1/77$. We prove that the exterior turn lies below
$37/50+4\chi$, more than $3/100$ below the power cutoff $S_b+1/300=77/100+4\chi$.

In the restricted range it remains to prove the shifted $D_0$ test on the visited exterior.
We bound the launch speed and hence the turn height before testing the sign on the resulting interval.

\proofstep{3}{Bound the speed at launch by a sloping line}
Assume now $a\ge 10$ and $3/16<q<1/5$. In~\eqref{proj:neg}, the singular direction $r_*=-u/p$ has determinant
\[
 m_r=-1-(2a+1)r_*=\frac{(2a+1)u}{p}-1>0
\]
because $u>a/P$. By~\eqref{proj:wall}, every point of the closed disk satisfies $m_r(x-r_* y)+(1+K)r_*+e_*<0$.
Partial fractions and~\eqref{proj:pole} give
\[
 e_*=(1+K)\big[(a-1)/P^2-C_*\big]-U-V,\qquad
 U+V<\frac{\gamma-\mu}{b(a-b)}.
\]
Hence $a^2 b[x-1/P-r_*(y-K)]<J_0$ throughout the disk, where
\begin{equation}\label{proj:J}
 J_0=\frac{a^2 b}{m_r}\left[
  (1+K)\left(\frac{u^2}{p}-\frac{a-1}{P^2}\right)
  +\frac{\gamma-\mu}{b(a-b)}-m_r\left(\frac1P+\frac{uK}{p}\right)
 \right].
\end{equation}
At the outgoing crossing $(x_K,K)$, let $J=a^2b(x_K-1/P)>0$. We sharpen the wall bound $J<J_0$ by following the
orbit in the time of~\eqref{proj:neg} from the incoming crossing of $y=K$ to the outgoing one.
Throughout this arc $y\le K$. Set
\[
 L=a^2b[x-1/P-r_*(y-K)],\quad d=b(K-y),\quad
 A_*=ab(uK/p-1/P).
\]
Thus $d\ge0$ and $L$ starts negative and ends at $J$. Let $\kappa=13/15$, $\nu=1/6$,
and $\mathcal B=L-J_0(\kappa+\nu d)$. We show that $\dot{\mathcal B}<0$ wherever $\mathcal B=0$ and $d\ge0$.

For fixed $L$, the normal velocity $N_r=\dot x-r_*\dot y$ is affine in $y$ because $r_*$ is an angular direction.
Its value at $K$ and slope on this line are
\[
 N_r(K)=-V/b-L(L-A_*)/(a^3b^2),\qquad
 N_r'=m_r(L-J_0)/(a^2b)+\Lambda,
\]
where $\Lambda=(\gamma-\mu)/[b(a-b)]-U-V>0$ by~\eqref{proj:pole}. Since $\dot L=a^2b N_r$ and $\dot
d=-b(xy-K/P)$, substitution on $\mathcal B=0$ gives
\[
 -ab\dot{\mathcal B}
 =a^3b(V+d\Lambda)+J_0(R_0+R_1d+R_2d^2),
\]
where
\begin{align*}
 R_0&=\kappa[J_0(\kappa-\nu bK/a)-A_*],\\
 R_1&=\nu[(2+1/a)\kappa J_0-2A_*-\nu bKJ_0/a]-am_r(1-\kappa),\\
 R_2&=\nu[\nu J_0(1+1/a)+a(m_r-r_*)].
\end{align*}
Here $R_2>0$ since $J_0>J>0$, $m_r>0$ and $r_*<0$. Step~6 verifies $4R_0R_2-R_1^2>1/100$.
Thus the quadratic is positive on the whole line. A first zero of $\mathcal B$ on the arc would have
$\dot{\mathcal B}\ge0$, which is impossible. At the outgoing crossing $d=0$, giving $J<\kappa J_0$.
This argument allows the orbit to reach or cross $y=1$.

\proofstep{4}{Compare the exterior force with an affine force}
Rescale height, speed, and force by $a^2 b/K^a$. In the unit-damping clock,
the scaled height and outgoing launch speed become
\[
 H_b(s)=\int_0^s v[1+(1+b)v/a](1+v/a)^{a-2}\,\dd v,\qquad
 \frac{a^2 b}{K^a}\,K^a(x_K-1/P)=J.
\]
Put $\rho_b=2b_0/P$. We claim that the scaled exterior force satisfies
\begin{equation}\label{proj:forceest}
 W(s)>\rho_b(1-\rho_b)H_b(s)-\frac{9\chi}{4},\qquad 0<s<1.
\end{equation}
Indeed, combining $b-b_0>t_s w(y_0-x_0)$ from the proof of Lemma~\ref{proj:plus}, $t_s w=a-1-2b_0$,
and~\eqref{proj:UV} yields
\[
 b(U+V)>\frac{a-1-b_0-b}{P^2(1+b_0)^2}.
\]
Choosing $F(y)=y^p[1/p-(1+K)/(ay)+K/((a-1)y^2)]$ makes the additive constant in~\eqref{proj:upperW} vanish,
since both sides of the rational identity vanish as $y\downarrow 0$. Putting $X=s/a$ and replacing $V/(y-K)$ by
the smaller quantity $V/(y-1)$ gives $W(s)>(1+X)^{a-1}Y_b(s)$, where
\begin{align*}
 \frac{P^2}{a^2}Y_B(s)={}&
 \frac{\mu P^2(1+B)}{p}(1+X)^2-(a-1)(2B+1)(1+X)+aB\\
 &+\frac{(a-1-b_0-B)(1+B)(1+X)^2}{(1+b_0)^2[1+(1+B)X]}.
\end{align*}
The polynomial test in Step~6 verifies $Y_b-Y_{b_0}>-3\chi/4$ on $0<s<1$. At $B=b_0$,
the auxiliary force $(1+X)^{a-1}Y_{b_0}(s)$ vanishes at $s=0$, and by~\eqref{proj:highG} its derivative with
respect to $H_{b_0}$ is
\[
 \gamma-\frac{\gamma-\mu}{a-b_0}(1+z)^2(a-b_0-z),\qquad
 z=\frac{b_0}{1+(1+b_0)X},
\]
which starts at $\rho_b(1-\rho_b)$ at $s=0$ and increases strictly with $s$ since $b_0<P/5$
(Lemma~\ref{proj:valley}). Hence $(1+X)^{a-1}Y_{b_0}(s)>\rho_b(1-\rho_b)H_{b_0}(s)$.
Since $0\le H_b(s)-H_{b_0}(s)=\chi\int_0^s v^2(1+v/a)^{a-2}\,\dd v<e\chi/3$, $(1+X)^{a-1}<e$,
$\rho_b(1-\rho_b)\le 10/49$ (as $\rho_b<2/7$), and $e(3/4+10/147)<(11/4)(3/4+10/147)<9/4$,
inequality~\eqref{proj:forceest} follows.

\proofstep{5}{Locate the turn}
The polynomial test in Step~6 yields $J_0>2/3$, hence $\kappa J_0>26/45>1/2$.
Set $\delta_b=1-2\rho_b\ge 3/7$ (since $3/11<\rho_b<2/7$). The impulse response $g_b(t)=[e^{-\rho_b
t}-e^{-(1-\rho_b)t}]/\delta_b$ of $\ddot H+\dot H+\rho_b(1-\rho_b)H=0$ is positive for $t>0$.
Since the initial launch speed is positive, $H_b(s(t))\sim Jt$ and $H_b(s)\sim s^2/2$ at launch.
Thus the simple pole of $W$ at $s=0$ is integrable in clock time ($W(s(t))=O(t^{-1/2})$),
and convolution against~\eqref{proj:forceest} bounds the scaled height at positive clock times up to the turn by
\[
 H_b(s(t))<\kappa J_0 g_b(t)+\frac{9\chi}{4}\int_0^t g_b(v)\,\dd v.
\]
The right-hand side attains its unique maximum before $t=3$: its derivative vanishes when $(\log
g_b)'(t)=-9\chi/(4\kappa J_0)$, and $(\log g_b)'(t)=-\rho_b+\delta_b/(e^{\delta_b t}-1)$ decreases strictly and
at $t=3$ is bounded above by $-3/11+1/6<-9/(4\cdot(1/2)\cdot 77)<-9\chi/(4\kappa J_0)$,
using $\delta_b\ge 3/7$ and $e^{9/7}>1+18/7$. Furthermore,
\[
 \max_{t>0} g_b(t)=\frac{1}{1-\rho_b}\left(\frac{\rho_b}{1-\rho_b}\right)^{\rho_b/(1-2\rho_b)}
 <\frac{11}{8}\left(\frac38\right)^{3/5}<\frac{23}{30}=c_0,
\]
where the first inequality substitutes $\rho_b=3/11$ (the logarithmic derivative of $\max g_b$ in $\rho_b$ is
$-2(\operatorname{artanh}\delta_b-\delta_b)/\delta_b^2<0$) and the second follows by taking fifth powers.
Consequently, the scaled height at the turn is strictly less than $c_0(\kappa J_0+27\chi/4)$.

For $a\ge10$, let $h(s)$ be the integral defining $H_b(s)$ with $(1+v/a)^{a-2}$ replaced by its Taylor polynomial
of degree four at zero. The coefficients are nonnegative and the fifth derivative is positive on $v\ge0$,
so $h$ is convex and $h\le H_b$. Put $s_*=37/50$. The rational height test in Step~6 gives
\[
 H_b(s_*+4\chi)\ge h(s_*)+4\chi h'(s_*)>
 c_0(\kappa J_0+27\chi/4)+1/500.
\]
Since $H_b$ increases strictly, the turn occurs at $s<s_*+4\chi$, as required.

\proofstep{6}{Exact verification of the rational inequalities}
For the shifted powers, the certificate uses the substitutions of Step~2.
In the high-$q$ tests it permits $b_0<b<P/5$. For $J_0>2/3$ and $Y_b-Y_{b_0}>-3\chi/4$ it permits
$b_0<b<b_0+a/50$. It checks the signs of substitution denominators and removed factors and verifies that positive
coefficients survive on the admitted closed faces and their intersections.

For the sloping line and the height bound, use the closed unit cube $(X_c,Y_c,Z_c)\in[0,1]^3$ defined by
\[
 \frac{10}{a}=X_c,\qquad \frac{b_0}{P}=\frac{21+Y_c}{154},\qquad
 \frac{b}{P}=\frac{b_0}{P}+\left(\frac17-\frac{b_0}{P}\right)Z_c,
\]
where reduced expressions extend continuously to $X_c=0$ ($a\to\infty$).
Express the numerator and denominator of each rational test in a common tensor-product Bernstein basis.
All denominator weights have the same strict sign. Since the basis functions are nonnegative and sum to one,
the rational function is a weighted average of the corresponding numerator-to-denominator weight ratios.
The minimum ratios give the bounds
\begin{align*}
 4R_0R_2-R_1^2 &\ \ge\ \frac{443827027}{37949472000}>\frac{1}{100},\\
 h(s_*)+4\chi h'(s_*)-c_0(\kappa J_0+27\chi/4)
 &\ \ge\ \frac{3729378164394829621}{1650515625000000000000}>\frac{1}{500}.
\end{align*}
Adding the coordinate $s\in[0,1]$ gives $(Y_b-Y_{b_0})/\chi+3/4\ge49/648$ by continuous extension at $\chi=0$.
Using $s/(77/100+4\chi)\in[0,1]$ as the fourth coordinate verifies positivity of the reduced shifted $D_0$ power
directly in $s$. At the limiting corner $(X_c,Y_c,Z_c)=(0,1,0)$, the bound on the turn tends to $0.74$.
The reduced test there has the sign of $56+24s-71s^2-67s^3-5s^4$, which is positive at $0.7701$ and negative at
$0.7702$. By continuity the negative sign persists for nearby finite parameters of the cube.
Thus one cannot extend this test to all $s<1$ on the whole parameter range.
The uniform gap of $3/100$ between the turn bound and the certified cutoff suffices.
\certref{cert_12_oblique.py}{check_shift_low_q}%
  {The two $q\le3/16$ ranges, the enlarged shifts and the intervals $0<s<a\lambda$ in Step~2.}%
  {The program verifies all three shifted power tests on both sides of each split in $b$.}
\certref{cert_12_oblique.py}{check_shift_high_q_and_height}%
  {The enlarged parameter ranges of Steps~2 and~6, the field~\eqref{proj:neg} and the closed cube above.}%
  {The shifted powers, the algebra of the sloping line, the force and height inequalities,
  the Bernstein bounds and the corner polynomial. Steps~3--5 supply the orbit and impulse comparisons.}
\end{proof}

\subsection{Ordinary flights at the selected orbit}

We now assemble the oblique projections for a single orbit with second-order contact $D=D'=D''=0$.

\begin{proposition}[Oblique flights of a single orbit]\label{proj:flights}
Assume~\eqref{proj:saddle}, \eqref{ext:angular}, \eqref{ext:strict}, and $C\ne q/(1-2q)^2$.
Suppose a regular periodic orbit in $y>0$ surrounds a strong attracting focus and its forward physical return
displacement satisfies $D=D'=D''=0$.

In the direction $r_+$, this orbit defines two ordinary flights at the lower zero of Lemma~\ref{proj:lower} if
$c_+>0$, or at the upper zero of Lemma~\ref{proj:upper} if $c_+<0$. The coefficient, position,
and equal-height bounds of Lemma~\ref{proj:lower} or of Lemmas~\ref{proj:plus} and~\ref{proj:upper},
respectively, hold on this periodic disk. The interior flight runs forward and the exterior flight runs backward
in physical time. Their launch and return speeds are strictly positive and equal in magnitude across the two
flights. In launch energy $E$, the return difference $\mathcal D=M_e-M_i$ satisfies $\mathcal D=\mathcal
D'=\mathcal D''=0$.

Both forces are analytic at all positive heights through their ordinary turns $h_i,h_e$,
and at zero height they are meromorphic in $\sqrt{\omega}$ with simple poles of opposite signs, positive for $e$.
Neither arc reaches the other damping zero. On $0<\omega\le h_e$ we have $W_e>0$ and the derivative and curvature
signs of Lemma~\ref{proj:valley}, with $W_e'<\mu<1/4$. On the interior there exist heights
\[
 0<\omega_{\rm focus}<b_\mu<\theta_\mu<h_i
\]
such that $\omega_{\rm focus}$ is the unique restoring zero of $W_i$, $W_i'\ge\mu$ on $(0,b_\mu]$,
$W_i'(b_\mu)=\mu$, and $W_i'$ decreases strictly on $[b_\mu,\theta_\mu]$ to its minimum at $\theta_\mu$ and
satisfies $W_i'',W_i'''>0$ on $(\theta_\mu,h_i]$. Both partial-duration orders and both strict turn comparisons
of Lemma~\ref{flight:orders} hold.

In the upper case ($c_+<0$), either $D'''>0$ or the coefficients satisfy
\begin{equation}\label{proj:remain}
 \mu>\frac29,\qquad q<\frac{a}{3a+2},\qquad
 \max\left(\frac{P}{7},\,\frac{P}{a+4}\right)<b<\frac{P}{5}.
\end{equation}
\end{proposition}

\begin{proof}
\proofstep{1}{Orient the two flights and choose the launch coordinate}
Neutrality ($D'=0$) supplies the hypotheses of Lemma~\ref{proj:lower} when $c_+>0$,
and by Lemma~\ref{proj:saddlegap} supplies the hypotheses of Lemmas~\ref{proj:plus} and~\ref{proj:upper} when
$c_+<0$. In either case the orbit crosses the designated damping zero $y_0$ transversely,
so launch energy is a regular local coordinate by Convention~\ref{conv:return} and Lemma~\ref{flight:regular}.
We record the mechanical reduction in a unified form covering also the reflected $r_-$ chart used in Step~4.

In any rescaled system with scaled time $s$, let $Q$ be the coefficient of $x^2$ in $\dot x$ and $\varphi$ the
relative divergence. Differentiating $\dot y=xy+g$ gives
\[
 \ddot y-(1+Q)\frac{\dot y^2}{y}=\varphi(y)\dot y+yR(y).
\]
Let $\eta\in\{\pm 1\}$ be the sign of the change in ordinate from $y_0$ toward the focus (the marked side) and
$\epsilon_t\in\{\pm 1\}$ the sign of scaled time $s$ relative to physical time $\tau$.
The chart definitions and focus locations give the table:
\[
\begin{array}{c|c|cc|c}
 & y_0 & \eta & \epsilon_t & y\varphi(y) \\ \hline
 r_+,\ c_+>0 & A & +1 & +1 & (y-A)(y-1) \\
 r_+,\ c_+<0 & K & -1 & -1 & -(y-1)(y-K) \\
 r_-,\ a_-q\ge 1-2q & K & +1 & +1 & -(y-1)(y-K)
\end{array}
\]
In time $s_*=\epsilon_t s$ (which agrees with physical time up to a positive constant factor),
define the monotone position $\xi(y)=\eta\int_{y_0}^y u^{-1-Q}\,\dd u$ and velocity $v=\dd\xi/\dd s_*$. Then
\[
 \frac{\dd v}{\dd s_*}=-fv-g_*,\qquad
 f=-\epsilon_t\varphi(y),\qquad g_*=-\eta y^{-Q}R(y).
\]
On the marked side up to any second damping zero, $f>0$. Passing to height $\omega=\int_0^\xi f\,\dd\xi$ with
clock rate $f$ leaves the velocity $v$ unchanged and gives force $g_*/f$. On the unmarked side,
negating both $\eta$ and $\epsilon_t$ preserves $v$, the height primitive,
and the force formula while reversing the clock relative to physical time. In particular,
$v$ has the same magnitude at each common section crossing in both descriptions,
recovering~\eqref{proj:nodeforce} and~\eqref{proj:upperW} with launch energy
\[
 E=\tfrac12 y_0^{-2Q}(x+g/y_0)^2,
\]
whose horizontal derivative is nonzero at the transverse crossing. For $r_+$,
the forward physical return starting toward the focus is locally $P_E=M_e^{-1}\circ M_i$ (continuing $M_i$ in the
undivided $(\xi,v)$-equation if a second damping zero were met). Because height vanishes quadratically and
nondegenerately at $y_0$ while $R(y_0)\ne 0$, inverting height on each side separately shows that both forces are
meromorphic in $\sqrt{\omega}$ at $\omega=0$ with simple poles of opposite signs (positive on the unmarked side
$e$ where $R$ has the restoring sign). Lemma~\ref{flight:regular} gives regularity of the section derivatives.

\proofstep{2}{Transfer agreement and the derivative sign between sections}
Let $\chi$ denote passage along the flow from the original transverse section (at $r_0$) to the launch section of
the oblique chart, measured in launch energy $E$, with $E_0=\chi(r_0)$.
Transversality of both sections gives $\chi'(r_0)\ne 0$. Write $I,O$ for the marked and unmarked arcs in any row
of the table above. Both start at the same crossing. Following $I$ and then the inverse of the backward arc $O$
completes one forward circuit, so $M_I\circ\chi=M_O\circ\chi\circ(\id+D)$ near $r_0$.
The ordered gap $\mathcal D_{IO}=M_I-M_O$ satisfies the exact integral factorization
\[
 \mathcal D_{IO}(\chi(r))=D(r)\int_0^1 (M_O\circ\chi)'\big(r+uD(r)\big)\,\dd u.
\]
At $r=r_0$, the integral equals $M_O'(E_0)\chi'(r_0)\ne 0$, since in the undivided equation
$M_O'(E_0)=\exp(-t_O)>0$ by Lemma~\ref{flight:energy}. Hence $\mathcal D_{IO}$ and $D$ vanish to the same order
at $E_0$ and $r_0$; when $D=D'=D''=0$, we obtain $\mathcal D_{IO}=\mathcal D_{IO}'=\mathcal D_{IO}''=0$ and
\[
 D'''(r_0)=\frac{\chi'(r_0)^2}{M_O'(E_0)}\,\mathcal D_{IO}'''(E_0),
\]
including when $D'''(r_0)=0$. For $r_+$, $\mathcal D_{IO}=\mathcal D_{ie}=-\mathcal D_{ei}$. For $r_-$,
$\mathcal D_{IO}=\mathcal D_{LR}$.

\proofstep{3}{Exclude a second damping zero and order the responses}
On every visited unmarked exterior, $W>0$ by Lemma~\ref{geom:mechlemma}. At the selected damping zero,
the exterior slope stays below $1/4$ by Lemma~\ref{proj:valley}; at the other damping zero,
the exterior slope stays below $1/4$ by Lemma~\ref{two:middle} (for $c_+>0$) or Lemma~\ref{neg:unit} (for
$c_+<0$). In the first two rows of the table, the focus lies between the two damping zeros.
If the marked arc touched or crossed the second damping zero, then $g_*>0$ at that zero and up to any crossing
turn by the restoring sign, while beyond that zero $f<0$ and $g_*/(-f)$ is precisely the other exterior force; by
continuity, these strict signs persist slightly past a regular turn. Lemma~\ref{cub:secondzero} then forces
$\mathcal D''<0$, contradicting $\mathcal D''=0$. Therefore neither arc reaches the other damping zero,
both turns are ordinary with nonzero height derivative $\omega_y$, both forces are analytic through their turns,
and the two flights remain on their single branches throughout.

The restoring sign and positive residues produce opposite section poles and a unique interior zero $\omega_{\rm
focus}\in(0,h_i)$ of $W_i$. At $\omega_{\rm focus}$, where $g_*=0$, the slope $W_i'=g_{*,\xi}/f^2$ equals the
Jacobian determinant divided by the squared trace of the undivided system at the focus,
which strictly exceeds $1/4>\mu$ because the focus has nonreal eigenvalues.
At the visited force-gap zero supplied by Lemma~\ref{proj:lower} or~\ref{proj:upper},
the common force is positive (since $W_e>0$) and $W_i'\le W_e'<\mu$; thus this zero lies strictly past
$\omega_{\rm focus}$ and the sublevel $\{W_i'<\mu\}$ is nonempty. By Lemma~\ref{proj:valley} and connectedness,
its left endpoint $b_\mu$ satisfies $\omega_{\rm focus}<b_\mu<h_i$, with $W_i'\ge\mu$ on $(0,b_\mu]$ and
$W_i'(b_\mu)=\mu$.

Since $W_i'''>0$ on the rising part after the unique minimum $\theta_\mu$ and $W_e'''<0$ on the exterior
(Lemma~\ref{proj:valley}), the slope difference along any increasing affine line is strictly convex past
$\theta_\mu$. Before $\theta_\mu$, a negative slope difference $W_i'-W_e'<0$ requires $W_i'<\mu$,
where $W_i'$ decreases strictly while $W_e'$ increases strictly. These signs verify the line test of
Lemma~\ref{flight:orders}, which places $\theta_\mu<h_i$ strictly before the interior turn and yields both
partial-duration orders and both strict turn inequalities
\[
 W_i'(h_i)>W_e'(h_e),\qquad W_i(h_i)W_i''(h_i)>W_e(h_e)W_e''(h_e).
\]
Since $M_j'=\exp(-t_j)$ by Lemma~\ref{flight:energy}, $\mathcal D'=\mathcal D''=0$ implies $t_i=t_e$ and
$t_i'=t_e'$ at $E_0$; differentiating once more gives $D'''(r_0)=\chi'(r_0)^2(t_e''-t_i'')(E_0)$.

\proofstep{4}{Check the ordinary and reflected cubic comparisons}
Suppose now that $c_+<0$. We test the parameters of the same orbit in sequence.

First, if $\mu\le 2/9$, then the inverse-power concavity at $2/9$ on the visited exterior follows from that at
$\mu$ (Lemma~\ref{proj:valley}) by adding the nonnegative constant $2/9-\mu$. If $\mu>2/9$ and $b\le P/7$,
Lemma~\ref{proj:shift} directly establishes $W_e'<2/9$ and $\big((2/9-W_e')^{-2/3}\big)''<0$ on the visited
exterior. In both cases, using the common threshold $\min(\mu,2/9)$ (whose interior sublevel contains the visited
gap zero and retains the same shape), the power at $2/9$ on the rising interior branch is strictly convex
wherever defined (since $W_i'',W_i'''>0$). Theorem~\ref{cub:ordinary} therefore yields $\mathcal D'''<0$,
hence $D'''>0$. We are thus left with $\mu>2/9$ and $b>P/7$.

Next, write $a_+,a_-$ for the exponent magnitudes of $r_+,r_-$, and suppose $a_- q\ge 1-2q$.
Applying Lemmas~\ref{proj:plus}, \ref{proj:upper}, and~\ref{proj:valley} afresh to the same orbit in the $r_-$
chart gives $\mu\ge 2/9$ and two ordinary flights at $y=K$ (because the disk stays strictly above $y=1$).
The marked side $L$ has a negative section pole, $W_L'>\mu\ge 2/9$, and inverse-power concavity at $2/9$ (from
Lemma~\ref{proj:valley} plus the nonnegative constant $\mu-2/9$). The unmarked force $W_R$ is positive,
with slope rising to a unique maximum and then falling strictly (with truncation at the turn permitted) and
inverse-power convexity at $2/9$ past the maximum wherever defined. Scaled time preserves physical time,
the relative divergence is negative on the marked side, and locally the forward physical return is $M_R^{-1}\circ
M_L$, so Step~2 gives agreement through order two for $\mathcal D_{LR}=M_L-M_R$.
Applying Theorem~\ref{cub:mirror} with $\gamma=2/9$ (including when $\mu=2/9$) yields $\mathcal D_{LR}'''>0$,
whence $D'''>0$ by Step~2.

Finally, setting $a=a_+$, Vieta's relation $r_-+r_+=1/k$ yields $a_-=(1+qa)/[(1-2q)a-q]$ (verified in
\cert{cert_12_oblique.py}, \cert{check_oblique_identities_and_residues}),
with positive denominator because $a_+>1/(1-2q)$ and $a_->0$. The remaining condition $a_- q<1-2q$ therefore becomes
\[
 2q(1-q)<(1-q)(1-3q)a,\qquad\text{i.e.,}\qquad q<\frac{a}{3a+2}.
\]
Combining this with $\mu>2/9$, $b>P/7$, and~\eqref{proj:angle} yields~\eqref{proj:remain}.
\end{proof}

\subsection{Which comparison proves the sign?}\label{proj:cases}

Table~\ref{tab:single_cases} lists all five cases in the order of the tests.
The curve $C=q/(1-2q)^2$ distinguishes the two sections in the $r_+$ direction.
Above the curve we also need the chart tests of Proposition~\ref{proj:flights}.
The following diagram shows which cases still need Sections~13--15.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 box/.style={draw=rulecol,fill=panelbg,align=center,text=ink,inner sep=5pt},
 link/.style={-{Latex},accent,semithick}]
 \node[box,text width=4cm] (lo) at (0,0) {Below the curve\\Lower section};
 \node[box,text width=6.2cm] (hi) at (6.9,0) {Above the curve\\Upper section};
 \node[box,text width=4.2cm] (turn) at (1.9,-2.1)
   {Test the slope $W_i'(h_i)$\\at the interior turn};
 \node[box,text width=3.5cm] (cubic) at (9.1,-2.1)
   {Cubic comparison\\Theorems~\ref{cub:ordinary}, \ref{cub:mirror}};
 \draw[link] (lo.south) -- node[left]{Case 1} ([xshift=-1.0cm]turn.north);
 \draw[link] ([xshift=-1.5cm]hi.south) --node[left]{Case 5} ([xshift=1cm]turn.north);
 \draw[link] ([xshift=1.8cm]hi.south) --node[right]{Cases 2--4} (cubic.north);
 \node[box,text width=3.4cm] (fit) at (-.65,-4.15)
   {Quadratic fits\\Theorem~\ref{quart:sign}};
 \node[box,text width=3.8cm] (jac) at (4.5,-4.15)
   {Jacobi comparison\\Theorem~\ref{jac:sign}};
 \draw[link] ([xshift=-.9cm]turn.south) --node[left]{$\le1/4$} (fit.north);
 \draw[link] ([xshift=.9cm]turn.south) --node[right]{$>1/4$} (jac.north);
 \node[align=center,text width=3.9cm,ink] at (9.1,-4.15)
   {The cubic cases already give $D'''>0$.};
\end{tikzpicture}
\end{center}

In cases 1 and 5 we keep the field, orbit and two flights fixed.
In either slope range we obtain $\mathcal D_{ei}'''<0$. The minus sign in the
change of section~\eqref{intro:sign} then gives $D'''>0$.


\section{Small interior turn slopes via quadratic and adjoint comparison}
\label{sec:small_slope}\label{sec:quarter}

\subsection*{Overview}

In the two residual cases of Proposition~\ref{proj:flights}, an oblique projection of an orbit with $D=D'=D''=0$
produces an interior flight $i$ and an exterior flight $e$ whose energy-return maps agree through order two at
launch energy $y=p^2/2$,
\[
  M_e=M_i,\qquad M_e'=M_i',\qquad M_e''=M_i'',
\]
with exterior turn slope $W_e'(h_e)<\mu<\tfrac{1}{4}$. Write $\mathcal D_{ei}=M_e-M_i$. By~\eqref{flight:third},
it suffices to prove $G_i<G_e$ at the common full duration $t_0$. This gives $\mathcal D_{ei}'''<0$ and hence
$D'''>0$ for the forward physical displacement by Step~2 of Proposition~\ref{proj:flights}.
This section resolves the case at or below the critical turn slope, $W_i'(h_i)\le\tfrac{1}{4}$.
Theorem~\ref{quart:sign} uses only hypotheses on the two flights. The chart restrictions of
Proposition~\ref{proj:flights} enter when we apply it in Theorem~\ref{intro:single}.
The complementary case $W_i'(h_i)>\tfrac{1}{4}$ is handled by Jacobi coordinates in Theorem~\ref{jac:sign}.
Subsection~\ref{sec:roadmap} explains the role of this threshold.

Because the speed asymmetries $z_i$ and $z_e$ change order along the flight (Lemma~\ref{flight:orders}),
direct integration of $G_i-G_e$ does not determine the sign. We turn instead to a family of convex quadratic
comparison forces whose turn slope satisfies $\lambda=W'(h)\le\tfrac{1}{4}$. For every such model force,
the conjugated Jacobi operator $-\partial_s^2+\tfrac{1}{4}-W'(x(s))$ has nonnegative potential on the flight,
so Sturm comparison~\cite{Sturm} and the maximum principle keep its Dirichlet Green function positive on every
subinterval. The tested interior force itself need not satisfy $W_i'\le\tfrac{1}{4}$ near its section pole.

At each moving section of a tested excursion, we fit a convex quadratic model matching $(t,z,T)$,
obtaining a fitted turn slope $\Lambda(t,z,T)$ and fitted second variation $\Gamma(t,z,T)$.
After establishing uniqueness, smoothness, and compactness when $t$ stays in a compact subinterval of
$(0,\infty)$ and $z$ stays bounded away from zero (Lemma~\ref{quart:jacobi} and Proposition~\ref{quart:surface}),
we prove
\[
  \Lambda_z<0\qquad\text{and}\qquad \Gamma_z>0
\]
on $\Lambda\le\tfrac{1}{4}$ (Lemma~\ref{quart:lower} and Proposition~\ref{quart:comparison}).
Proving $\Gamma_z>0$ is the main work of the section. Differentiating the transport equation reduces it to
endpoint variations (Lemma~\ref{quart:variation}), algebraic bounds (Lemma~\ref{quart:algebra}),
and an impulse estimate (Lemma~\ref{quart:impulse}) built on an adjoint mean identity comparing the quadratic
flight with its matching affine flight (Lemma~\ref{quart:adjoint}). Integrating the transport comparison forward
from the interior turn to the pole and backward from the pole to the exterior turn keeps both fits in
$\Lambda\le\tfrac{1}{4}$ and yields $G_i(t_0)<\Gamma(t_0)<G_e(t_0)$, proving Theorem~\ref{quart:sign}.

\medskip
\noindent\textbf{Transport setup.}
\begin{center}\small
\begin{tabular}{@{}ll@{}}
$x,\ell,h$ & mechanical height, section and turn \\
$\xi,X$ & position in the turn chart and the scalar $X=G/T^2+N/T$ \\
$s,t$ & elapsed time and duration from the moving section back to itself \\
$y=p^2/2,\ E=e^{t/2}$ & launch energy and exponential of half the duration \\
$z,T,G$ & normalized speed difference and duration derivatives \\
$\Lambda,\Gamma$ & turn slope and $G$ of the quadratic fit to $(t,z,T)$ \\
$r_*,T_*$ & affine responses $r_{1/4},T_{1/4}$ at slope $1/4$ \\
$D_u$ & Jacobi scale of Lemma~\ref{quart:jacobi}
\end{tabular}
\end{center}
In Lemmas~\ref{quart:adjoint} and~\ref{quart:impulse}, $y(s)=x(s)-\ell$ denotes displacement above the section.
At a moving section of duration $t$ with outgoing and returning speeds
$p>n>0$, set
\[
  V=p+n,\qquad z=\frac{p-n}{V},\qquad y=\frac{p^2}{2},\qquad
  Q=\frac{e^{-t/2}}{p^2-n^2},\qquad T=\frac{t_y}{Q},\qquad
  G=\frac{t_{yy}+t_y^2/2}{Q^2}.
\]
A dot denotes differentiation with respect to increasing duration $t$ along a flight with fixed force and turn.
By Lemma~\ref{flight:response},
\begin{equation}\label{quart:transport}
  \dot z=\frac{1-z^2}{2}-\frac{2zW}{V},\qquad
  \dot T=\frac{T}{2z}-B(t,z),\qquad
  \dot G=\frac{G}{z}+C(t,z).
\end{equation}

\subsection{Coordinates and continuation for subcritical and critical quadratic flights}

We identify regular mechanical flights that differ by a translation of position and a common positive scaling of
position, speeds, and force. These transformations preserve $t$, $z$, $T$, $G$, and the dimensionless turn data
\[
  \lambda=W'(h),\qquad \eta=W(h)W''(h).
\]
For any convex quadratic force with $\lambda\le\tfrac{1}{4}$, the slope satisfies
$W'(x)\le\lambda\le\tfrac{1}{4}$ on the entire half-line $(-\infty,h]$ containing the projection.
In elapsed time $s\in[0,t]$, the Dirichlet Jacobi operator
\[
  L=-\partial_s^2-\partial_s-W'(x(s))
\]
conjugates via $w(s)=e^{-s/2}\tilde w(s)$ to $e^{s/2}L(e^{-s/2}\tilde
w)=(-\partial_s^2+\tfrac{1}{4}-W'(x(s)))\tilde w$, whose potential $q(s)=\tfrac{1}{4}-W'(x(s))$ is nonnegative.
Hence the principal Dirichlet eigenvalue of $L$ is strictly positive on $[0,t]$ and on every subinterval,
and the Dirichlet inverse $L^{-1}$ is strictly positive by the maximum principle.

\begin{lemma}[Jacobi columns]\label{quart:jacobi}
For a regular convex quadratic flight with $W'(h)\le\tfrac{1}{4}$, the force satisfies $W>0$ from the section
through the turn. Write $u,v$ for the two solutions of $Lw=0$ with boundary data $(u(0),u(t))=(0,1)$ and
$(v(0),v(t))=(1,0)$, and set $D_u=1/u_s(0)$, $E=e^{t/2}$, and $r=p/n$.
Both columns are strictly positive on $0<s<t$, and $D_u>0$. Moreover,
\begin{equation}\label{quart:dirichlet}
  x_s=pv-nu,\quad x_p=D_u u,\quad t_p=\frac{D_u}{n},\qquad
  T=ED_u\left(r-\frac{1}{r}\right),\qquad g(s)=D_u e^s u(s)v(s),
\end{equation}
where $x_p$ denotes the variation in launch speed at fixed section and elapsed time,
and $g$ is the diagonal of the Dirichlet Green kernel. For any variation of the quadratic force at fixed duration,
\begin{equation}\label{quart:logD}
  \delta\log D_u=-\int_0^t g(s)\,\delta[W'(x(s))]\,\dd s.
\end{equation}
\end{lemma}

\begin{proof}
At the ordinary turn $h$, $W(h)=-x_{ss}>0$. If $W(b)\le 0$ at the section or at any height $b<h$,
then on the open interval between the two passages through $b$ convexity gives
\[
  L(x-b)=W(x)-(x-b)W'(x)\le W(b)\le 0,
\]
contradicting $x>b$ inside by the maximum principle for $L$. Thus $W>0$ from the section through the turn.

The same maximum principle yields $u,v\ge 0$ on $[0,t]$. An interior zero of $u$ or $v$ would be a local minimum
and therefore also have vanishing derivative, forcing the column to vanish identically by uniqueness of
initial-value problems. Likewise $u(0)=0$ forces $u_s(0)>0$, so $D_u=1/u_s(0)>0$.

Differentiating $x_{ss}+x_s+W(x)=0$ with respect to $s$ and with respect to launch speed $p$ shows that both
$x_s$ and $x_p$ solve $Lw=0$. Matching boundary values $x_s(0)=p$, $x_s(t)=-n$ and initial values $x_p(0)=0$,
$(x_p)_s(0)=1$ gives $x_s=pv-nu$ and $x_p=D_u u$. Differentiating the return condition $x(t(p);p)=x(0)$ gives $-n
t_p+D_u=0$, whence $t_p=D_u/n$. Substituting $t_y=t_p/p=D_u/(pn)$ and $Q=E^{-1}/(p^2-n^2)$ into $T=t_y/Q$ yields
$T=ED_u(r-1/r)$.

Since $L=-\partial_s^2-\partial_s-W'(x)$, the weighted Wronskian $e^s(v u_s-v_s u)$ is constant and equals
$u_s(0)=1/D_u$ at $s=0$. Therefore the Dirichlet Green kernel of $L$ with respect to Lebesgue measure is
\begin{equation}\label{quart:green}
  G_L(s,w)=D_u e^w u(\min(s,w))v(\max(s,w)).
\end{equation}
Conjugation leaves its diagonal $g(s)=G_L(s,s)=D_u e^s u(s)v(s)$ unchanged. By the same Wronskian,
the causal kernel for the forward initial-value problem $-L\psi=f$ with $\psi(0)=\psi_s(0)=0$ evaluated at the
terminal time $s=t$ is $D_u e^w v(w)$. Applying this terminal kernel to the variation $\delta(D_u u)$ at fixed
duration $t$---which satisfies $-L(\delta(D_u u))=-\delta[W'(x)]D_u u$ with zero initial data and terminal value
$\delta(D_u u(t))=\delta D_u$---gives
\[
  \delta D_u=-\int_0^t D_u e^w v(w)\,\delta[W'(x(w))]\,D_u u(w)\,\dd w
          =-D_u\int_0^t g(w)\,\delta[W'(x(w))]\,\dd w,
\]
which is~\eqref{quart:logD}.
\end{proof}

Two convenient normalizations will be used for quadratic flights.
\begin{itemize}
  \item \emph{Section normalization:} translate the section to $x=0$ and rescale so that $W(0)=1$,
  writing $W(x)=1+ax+cx^2$ with $c\ge 0$. At fixed duration $t$, invertibility of $L$ implies that the flight
  depends smoothly on $(a,c)$ locally.
  \item \emph{Turn normalization:} translate the turn to $\xi=0$ and rescale so that $W(0)=1$. Explicitly,
  for arbitrary real $(\lambda,\eta)$, let $\xi_{\lambda,\eta}(s)$ solve
  \[
    \xi_{ss}+\xi_s+1+\lambda \xi+\frac{\eta}{2}\xi^2=0,\qquad \xi(0)=\xi_s(0)=0,
  \]
  and take section cuts at $l<0<l+t$ satisfying $\xi_{\lambda,\eta}(l)=\xi_{\lambda,\eta}(l+t)$.
\end{itemize}
At any ordinary flight, $\partial_l[\xi_{\lambda,\eta}(l+t)-\xi_{\lambda,\eta}(l)]=-n-p<0$, so the cut time $l$,
the data $z,T,G$, and all return derivatives vary analytically in an open neighborhood in $(t,\lambda,\eta)$ for
$t>0$. At a convex quadratic with $\lambda\le\tfrac14$, the section force remains strictly positive on a
sufficiently small such neighborhood by Lemma~\ref{quart:jacobi} and continuity.
Translating to the section and dividing position and force by the section force recovers the section
normalization; conversely, translating to the turn and dividing by the turn force recovers the turn
normalization. This analytic extension allows local differentiation across the boundaries $\eta=0$ (affine
flights) and $\lambda=\tfrac{1}{4}$, whereas global uniqueness in Proposition~\ref{quart:surface} is asserted on
the domain $\eta\ge 0$, $\lambda\le\tfrac{1}{4}$.

\begin{proposition}[Uniqueness and continuation]\label{quart:surface}
On the domain of convex quadratic flights with $\lambda\le\tfrac{1}{4}$,
the triple $(t,z,T)$ determines the normalized flight uniquely. The local inverse map
$(t,z,T)\mapsto(\lambda,\eta)$ is smooth, including smooth extension across the boundaries $\eta=0$ and
$\lambda=\tfrac{1}{4}$. Moreover, if $t$ remains in a compact subinterval of $(0,\infty)$ and $z$ remains bounded
away from zero, every sequence of such normalized flights has a regular subsequential limit in the same domain.
\end{proposition}

\begin{proof}
\proofstep{1}{Global uniqueness}
For any two convex quadratic flights with $\lambda\le\tfrac{1}{4}$, the slope difference $W_2'(x_2)-W_1'(x_1)$
along any positive-slope dilation line $x_1=i+(x_2-j)/\nu$ is affine in height, so it changes sign at most once.
Moreover, $T_1,T_2>0$ by Lemma~\ref{flight:affine}. Lemma~\ref{flight:component}(b) therefore applies in both
orders: if $z_1(t)=z_2(t)$, then either $z_1\equiv z_2$ on $[0,t]$ or the difference $d=z_2-z_1$ has a single
strict sign on $(0,t)$, because any component of either sign ending in equality must start at zero.

For later reference as well, put $d=z_2-z_1$ and $U=T_2-T_1$. Subtracting the $T$-equations
in~\eqref{quart:transport} at running partial duration $\tau$ yields
\begin{equation}\label{quart:difference}
  \dot U-\frac{U}{2z_2}
  =-d\left(B(\tau,\cdot)[z_1,z_2]+\frac{T_1}{2z_1z_2}\right),
\end{equation}
where $B(\tau,\cdot)[z_1,z_2]$ is the divided difference in $z$. Whenever flight~$1$ has slopes at most
$\tfrac{1}{4}$, the bracket in~\eqref{quart:difference} is strictly positive by~\eqref{flight:divdiff} in
Lemma~\ref{flight:affine}. Multiplying by the positive integrating factor $I(\tau)$ solving $\dot
I/I=-1/(2z_2)$---which has order $\tau^{-3}$ as $\tau\downarrow 0$, whereas $U=O(\tau^4)$ by
Lemma~\ref{flight:response}---eliminates the boundary term at $\tau=0$.
Thus $U(t)=0$ rules out $d$ having a single strict sign on $(0,t)$, forcing $z_1\equiv z_2$ on $[0,t]$.
By~\eqref{quart:transport}, identical $z$ gives identical $W/V$, hence proportional $V$ via $\dot V=W$,
and proportional height increments via $\dot x=-V(1-z^2)/4$. The normalized forces coincide.

\proofstep{2}{Increasing the sampled slopes}
For $c>0$, shift the section height $\ell$ upward at fixed force $W$ and fixed duration $t$.
The resulting position variation $x_\ell$ at fixed elapsed time satisfies $Lx_\ell=0$ with boundary values
$x_\ell(0)=x_\ell(t)=1$, so $x_\ell=v+u>0$ on $[0,t]$ by Lemma~\ref{quart:jacobi}.
For any shorter fixed partial duration $\tau\in(0,t)$, let $s_+<s_-$ be the two passages through the sampled
height $H_0$. Varying the trajectory at fixed $t$ and $\tau$ yields
\[
  \delta H_0\left(\frac{1}{p(H_0)}+\frac{1}{n(H_0)}\right)
  =\frac{\delta x(s_+)}{p(H_0)}+\frac{\delta x(s_-)}{n(H_0)}>0,
\]
and the turn height $h$ likewise increases. Because $W$ is strictly convex,
raising $h$ at fixed force strictly increases the sampled slope $W'(H_0)$ at every partial duration
$\tau\in[0,t]$. Denote this variation by $H=\partial_h$ when $c>0$; on the affine boundary $c=0$,
set $H=\partial_\lambda$ within the affine family. In both cases the sampled slope increases, with $H\lambda>0$.
The order from the turn in Lemma~\ref{flight:response} gives $Hz\ge0$ and $-Hb\ge0$ by taking difference
quotients. On every compact interval of positive partial durations the linearized system has strictly positive
off-diagonal entries, and the equation for $-Hb$ has the positive source $H(W'(H_0))/4$.
Integrating first this equation and then that for $Hz$, with their scalar integrating factors, gives
$Hz>0$ at every $\tau\in(0,t]$. Linearizing~\eqref{quart:difference} and using the same zero boundary term
as in Step~1 now gives $HT<0$.

By the same argument in section coordinates $W(x)=1+ax+cx^2$ at fixed $(a,t)$,
the curvature variation solves $Lx_c=x^2$, so $x_c=L^{-1}(x^2)>0$ on $(0,t)$. Consequently, for $\tau<t$,
$\partial_c H_0>0$ and the sampled slope variation $2H_0+2c\,\partial_c H_0$ is strictly positive.
At $\tau=t$ that variation vanishes, but strict comparison from the turn still gives $z_c>0$ and $T_c<0$.

\proofstep{3}{Local invertibility}
At an ordinary turn of any analytic force normalized to $W(h)=1$ with $\lambda=W'(h)$ and $\eta=W(h)W''(h)$,
substituting the power series into~\eqref{quart:transport} yields
\begin{equation}\label{quart:expansion}
\begin{aligned}
  z={}&\frac{t}{6}+\frac{2\lambda-1}{360}t^3
       +\frac{6\lambda^2-8\lambda+2-9\eta}{30240}t^5+O(t^7),\\
  T={}&\frac{2}{3}t^2+\frac{19-48\lambda}{540}t^4
       +\frac{1440\lambda^2-1248\lambda+277+864\eta}{544320}t^6+O(t^8),\\
  G={}&-\frac{4}{9}t^3-\frac{2(12\lambda-1)}{135}t^5+O(t^7).
\end{aligned}
\end{equation}
The parity of the remainders follows from time reversal at the turn: replacing $t$ by $-t$ interchanges the cuts
$l$ and $l+t$, mapping $(p,n)\mapsto(-n,-p)$, so the cut height is even while $V$ and $z$ are odd.
At a fixed section, the reversed launch energy is $\hat y=M(y)$ with $\hat t(\hat y)=-t(y)$.
Using $M'=e^{-t}$ (Lemma~\ref{flight:energy}), we find
\[
  \hat Q=-e^t Q,\qquad \hat t_{\hat y}=-e^t t_y,\qquad
  \hat t_{\hat y\hat y}=-e^{2t}(t_{yy}+t_y^2),
\]
so $T$ is even and $G$ is odd. For the quadratic family, the signed turn coordinate of
Lemma~\ref{flight:response} makes these series jointly analytic in $(t,\lambda,\eta)$.

Write $J_\eta=\partial_\eta$ at fixed $\lambda$ in the turn chart. We claim that the ratio $k(\tau)=(J_\eta
z)/(Hz)$ is strictly decreasing in partial duration $\tau\in(0,t]$. By~\eqref{quart:expansion},
\[
  J_\eta z=-\frac{1}{3360}\tau^5+O(\tau^7),\qquad
  Hz=\frac{H\lambda}{180}\tau^3+O(\tau^5),
\]
so $k(\tau)\sim -\frac{3}{56H\lambda}\tau^2$ decreases strictly near $\tau=0$. If $k$ ever increased,
there would exist a level $a_2$ (just above a local minimum and below the values on either side) and three
ordered times $0<\tau_1<\tau_2<\tau_3\le t$ at which $k-a_2$ has signs $(+,-,+)$.
Perturb the turn parameters $(\lambda,\eta)$ in the fixed direction $J_\eta-a_2 H$ by a small positive step
$\varepsilon>0$. At each $\tau_j$, the finite difference $(z_\varepsilon-z)/\varepsilon$ converges to
$(Hz)(k-a_2)$ and therefore takes the signs $(+,-,+)$ for small $\varepsilon>0$.

For $\varepsilon>0$ small, both quadratic forces are convex: if $\eta>0$ this is immediate,
while at the affine boundary $\eta=0$ we have $H=\partial_\lambda$, so the perturbation increases $\eta$ to
$\varepsilon>0$. At $\tau_3$, the extended turn chart supplies a regular flight for all small $\varepsilon>0$,
and by continuity $T_\varepsilon(\tau_3)>0$ even if the perturbed turn slope slightly exceeds $\tfrac{1}{4}$.
Moving the section toward the turn generates all shorter partial durations $\tau\in(0,\tau_3]$,
along which $T_\varepsilon$ remains positive because $\dot T_\varepsilon-T_\varepsilon/(2z_\varepsilon)=-B<0$.
Hence the negative component of $z_\varepsilon-z$ containing $\tau_2$ begins and ends at strictly positive times
inside $(0,\tau_3)$. Take the perturbed flight first in Lemma~\ref{flight:component}(b).
It has $T_\varepsilon>0$, and the slope difference on every dilation line is affine.
The lemma requires the positive component of $z-z_\varepsilon$ containing $\tau_2$ to begin at zero,
contradicting its sign at $\tau_1$. Thus $k$ is nonincreasing,
and by analyticity and its initial strict decrease it is strictly decreasing on $(0,t]$.
In particular $J_\eta z<0$ on $(0,t]$, and linearizing~\eqref{quart:difference} gives $J_\eta T>0$.

With the integrating factor $I>0$ solving $\dot I/I=-1/(2z)$, differentiating the second equation
of~\eqref{quart:transport} along $J_\eta$ and $H$, forming $J_\eta T-k(t)HT$, and integrating by parts yields
\begin{equation}\label{quart:det}
  I(t)[J_\eta T-k(t)HT](t)=-\int_0^t \dot k(\tau)\,I(\tau)(HT)(\tau)\,\dd\tau<0,
\end{equation}
because $\dot k\le0$ with strict inequality near zero, $HT<0$, and the boundary term at $\tau=0$ vanishes
by~\eqref{quart:expansion} (since $I=O(\tau^{-3})$, $J_\eta T=O(\tau^6)$, and $kHT=O(\tau^6)$).
Since $H\lambda>0$, the vector fields $H$ and $J_\eta$ are linearly independent,
so $\det\partial_{(\lambda,\eta)}(z,T)\ne 0$. By the implicit function theorem,
the inverse map $(t,z,T)\mapsto(\lambda,\eta)$ is smooth locally, including across the boundaries via the
analytic turn chart.

\proofstep{4}{Compactness}
Take a sequence of convex quadratic flights with $\lambda\le\tfrac{1}{4}$,
duration $t$ in a compact subset of $(0,\infty)$, and $z$ bounded away from zero.
Work in section coordinates $W(x)=1+ax+cx^2$ ($c\ge 0$). By Lemma~\ref{quart:jacobi}, $W>0$ throughout $[0,h]$,
while $a+2ch=\lambda\le\tfrac{1}{4}$ and $0<W(h)=1+(a+\lambda)h/2$.

If $a\to-\infty$ along a subsequence, then $h\to 0$ and $|a|h\le 3$ eventually.
On $[0,h]$ we have $0<W(x)\le 1+x/4$, and on $[0,h/6]$ convexity and $W(0)=1$ give $W(x)\ge 1+ax\ge\tfrac{1}{2}$.
Because the outgoing speed $p(x)$ is strictly decreasing and satisfies $p^2/2=\int_0^h[p(x)+W(x)]\,\dd x$,
$p^2$ is bounded above and below by positive constant multiples of $h$.
The energy-loss identity~\eqref{flight:loss} then yields $p^2-n^2=O(h^{3/2})$,
whence $z=(p-n)/(p+n)=O(h^{1/2})\to 0$, contradicting the uniform lower bound on $z$.

Hence $a$ stays bounded below by some constant $a_-$ along the sequence, and $a\le\lambda\le\tfrac{1}{4}$.
Thus $1+a_- x\le W(x)\le 1+x/4$ on $[0,h]$. Comparing via the positive Dirichlet inverses for the two
constant-slope operators with slopes $a_-$ and $\tfrac{1}{4}$ sandwiches $x(s)$ between the two positive affine
solutions, uniformly after rescaling elapsed time to $[0,1]$. Therefore $h$ is bounded above and bounded away
from zero, and $0\le 2ch\le\tfrac{1}{4}-a$ bounds $c$ uniformly. The differential equation $x_{ss}+x_s=-W(x)$ and
the Dirichlet inverse of $-\partial_s^2-\partial_s$ then give $C^2$-compactness of the rescaled trajectories,
so a subsequence converges to a limiting convex quadratic flight with $W\ge 0$ on $[0,h]$ and
$\lambda\le\tfrac{1}{4}$. At the maximum, $W(h)>0$ (otherwise $x\equiv h$ by uniqueness),
so the turn is ordinary; since $(e^s x_s)_s=-e^s W\le 0$ and $W(h)>0$, both endpoint speeds are strictly nonzero.

\certref{cert_13_small_slope.py}{verify_turn_expansions}%
  {The normalized quadratic force, the first terms of $V$, $z$ and the cut height, and~\eqref{quart:transport}.}%
  {The program computes the coefficients of $z,T,G$ in~\eqref{quart:expansion}.
  Local invertibility at positive duration and continuation are proved above.}
\end{proof}

\begin{lemma}[Slope of the fit]\label{quart:lower}
On the domain of Proposition~\ref{quart:surface}, at fixed $(t,T)$, the inverse turn slope satisfies
$\Lambda_z<0$. Furthermore, for every compact set $K\subset\R^2$ of extended turn parameters $(\lambda,\eta)$,
there exist constants $t_K,C_K>0$ such that the local inverse exists for all $0<t\le t_K$ and satisfies
\[
  \bigl|t^3\Lambda_z+90\bigr|+\left|\frac{\Gamma_z}{t^2}-64\right|\le C_K t^2.
\]
\end{lemma}

\begin{proof}
Consider the tangent direction $H-(HT/J_\eta T)J_\eta$ at fixed $t$. By construction it holds $T$ fixed and
strictly increases $\lambda$ (since $H\lambda>0$ and $J_\eta\lambda=0$). Its effect on $z$ is
\[
  Hz-\frac{HT}{J_\eta T}J_\eta z
  =\frac{Hz}{J_\eta T}\bigl(J_\eta T-k(t)HT\bigr)<0
\]
by~\eqref{quart:det}, since $Hz>0$ and $J_\eta T>0$. Hence $\Lambda_z<0$ on the entire domain of
Proposition~\ref{quart:surface}.

For the short-duration asymptotics, divide $\xi_{\lambda,\eta}(l+t)-\xi_{\lambda,\eta}(l)=0$ by $t$ and extend
smoothly to $t=0$ via $\int_0^1 \xi_{\lambda,\eta,s}(l+\theta t)\,\dd\theta=0$.
At $t=l=0$ the $l$-derivative is $\xi_{\lambda,\eta,ss}(0)=-1$, so the implicit solution
$l(t,\lambda,\eta)=-t/2+O(t^2)$ is jointly analytic on a common neighborhood of $\{0\}\times K$ by compactness of
$K$. Uniqueness gives the symmetry $l(-t)=l(t)+t$ used in~\eqref{quart:expansion}.
Joint analyticity and parity ensure uniform remainder bounds over $K$ after differentiation in $(\lambda,\eta)$.

By~\eqref{quart:expansion}, at fixed $T$ we have
\[
  \Lambda_z^{-1}=z_\lambda-z_\eta\frac{T_\lambda}{T_\eta}=-\frac{t^3}{90}+O_K(t^5),\qquad
  T_\eta=\frac{t^6}{630}+O_K(t^8).
\]
More generally, consider any variation or difference of flights whose asymmetry difference $\delta z$ starts with
$c_j t^j$ for an odd integer $j\ge 3$. In the linearized or difference equations derived
from~\eqref{quart:transport}, the diagonal coefficients are $3/t+O(t)$ for $T$ and $6/t+O(t)$ for $G$,
while the coefficients multiplying $\delta z$ are $-16+O(t^2)$ and $32t+O(t^3)$ by~\eqref{flight:tg}.
Because parity excludes homogeneous terms of degrees $3$ and $6$, the resulting leading terms in $\delta T$ and
$\delta G$ are
\[
  \delta T=-\frac{16c_j}{j-2}t^{j+1}+O(t^{j+3}),\qquad
  \delta G=\frac{32c_j}{j-4}t^{j+2}+O(t^{j+4}).
\]
Applying this formula to $\partial_\lambda$ ($j=3$) and $\partial_\eta$ ($j=5$),
holding $T$ fixed to leading order requires the slope contribution to $\delta z$ to equal $-\tfrac{1}{3}$ times
the curvature contribution to $\delta z$. Their multipliers in $\delta G$ are $-32t^2$ and $+32t^2$ respectively;
dividing the combined $\delta G$ by the combined $\delta z$ yields
\[
  \Gamma_z=\frac{(-32t^2)(-\tfrac{1}{3})+(32t^2)(1)}{-\tfrac{1}{3}+1}+O_K(t^4)=64t^2+O_K(t^4).
\]
Specifically, these factorizations show that $t^3\Lambda_z$ and $\Gamma_z/t^2$ are jointly analytic functions of
$(s,\lambda,\eta)$ with $s=t^2$ on $[0,t_K^2]\times K$, once $t_K>0$ is chosen small enough that neither
$t^{-6}T_\eta$ nor $t^{-3}\Lambda_z^{-1}$ vanishes on $[0,t_K^2]\times K$.
Taking $C_K$ to be the sum of the suprema of the absolute $s$-derivatives of $t^3\Lambda_z$ and $\Gamma_z/t^2$ on
$[0,t_K^2]\times K$ completes the proof.

\certref{cert_13_small_slope.py}{verify_turn_expansions}%
  {The regularized turn coordinates and the linear response to a leading difference in $z$.}%
  {The triangular Jacobian at $t=0$ and the leading constants $-90$ and $64$ for $t^3\Lambda_z$ and $\Gamma_z/t^2$.}
\end{proof}

\subsection{Endpoint variations, algebraic bounds, and the adjoint mean identity}

To prove $\Gamma_z>0$ in Proposition~\ref{quart:comparison}, we track $\Gamma_z$ along a fixed quadratic flight
and show that $\frac{\dd}{\dd t}\Gamma_z>0$ at any putative zero. Retain the notation $p,n,D_u,E=e^{t/2},r=p/n$
of Lemma~\ref{quart:jacobi}. For the next four results, introduce the shorthand
\begin{equation}\label{quart:notation}
\begin{aligned}
  f&=\frac{E}{r}, & N&=(r^2-1)\left(E^{-1}+\frac{E}{r^2}\right), & X&=\frac{G}{T^2}+\frac{N}{T},\\
  A&=z^2 B_z, & F&=z^2 C_z, & J&=B+2(E-E^{-1}).
\end{aligned}
\end{equation}
Here $A$ and $F$ are the exact coefficients appearing when~\eqref{quart:transport} is differentiated with respect
to $z$ at fixed $t$. By Lemma~\ref{flight:affine}, any flight with slopes at most $\tfrac{1}{4}$ satisfies $r\le
r_*<E$ and $T\ge T_*$, where the reference slope $\lambda=\tfrac{1}{4}$ values are
\begin{equation}\label{quart:ref}
  r_*=\frac{E(E-1-t/2)}{1+(t/2-1)E},\qquad T_*=t\left(r_*-\frac{1}{r_*}\right).
\end{equation}

For any convex quadratic force with strictly positive curvature, rescaling to unit curvature $W''\equiv 1$ and
translating so that $W'(x)=x$ puts the force in the normal form
\[
  W(x)=b_1+\frac{1}{2}x^2
\]
on an excursion from section height $\ell$ to turn height $h=\Lambda\le\tfrac{1}{4}$.
The conjugated Jacobi potential is then $q(s)=\tfrac{1}{4}-x(s)\ge 0$. In these unit-curvature coordinates,
subscripts $b_1$ denote partial differentiation with respect to $b_1$ at fixed $(t,\ell)$.
Using the Jacobi columns $u,v$ and Green diagonal $g$ of~\eqref{quart:dirichlet},
define the endpoint constants and impulse integrals
\[
  c_0=-v_s(0)-\frac{1}{2},\qquad d_0=u_s(t)+\frac{1}{2},\qquad
  H_1=\int_0^t gu\,\dd s,\qquad K_1=\int_0^t gv\,\dd s.
\]

\begin{lemma}[Endpoint variations]\label{quart:variation}
For a convex quadratic flight with $\Lambda\le\tfrac{1}{4}$ and positive curvature in unit-curvature normalization,
\begin{gather}
  X=c_0-pK_1=d_0-nH_1,\qquad r_{b_1}>0,\qquad T_{b_1}<0,\label{quart:ends}\\
  \frac{G_{b_1}}{T_{b_1}}>2TX+T\max\left(0,-\frac{X}{2},\frac{1-f^{-2}}{rD_u}\right).
  \label{quart:ratio}
\end{gather}
In the section chart $W(x)=1+ax+cx^2$, at an affine flight ($c=0$) with $a\le\tfrac{1}{4}$, one has $X=d_0>0$,
$T_c<0$, and $G_c/T_c\ge 2TX$. In both cases,
\begin{equation}\label{quart:upper}
  G\le T\left(\frac{T}{2z}-J\right).
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{1}{Endpoint formulas for $X$}
Differentiating $x_{ss}+x_s+b_1+x^2/2=0$ twice with respect to launch speed $p$ at fixed elapsed time $s$,
force and section $\ell$ gives $Lx_{pp}=(x_p)^2=D_u^2u^2$ with zero initial data.
Applying the terminal forward kernel $D_u e^w v(w)$ from Lemma~\ref{quart:jacobi} yields
$x_{pp}(t)=-D_u^2\int_0^t D_u e^w u(w)^2 v(w)\,\dd w=-D_u^2 H_1$. Differentiating the return condition
$x(t(p);p)=\ell$ twice in $p$ and using $x_s(t)=-n$, $x_{ss}(t)=n-W(\ell)$, and $x_{ps}(t)=D_u u_s(t)$ gives
\[
  n t_{pp}=-D_u^2 H_1+2D_u u_s(t)t_p+[n-W(\ell)]t_p^2.
\]
From $G=(t_{yy}+t_y^2/2)/Q^2$ and $t_y=t_p/p$ we have $G/T^2=\tfrac{1}{2}+t_{pp}/t_p^2-1/(pt_p)$.
Substituting $t_p=D_u/n$ together with the identity
\[
  u_s(t)=\frac{W(\ell)}{n}-1-\frac{re^{-t}}{D_u}
\]
(obtained by differentiating $x_s=pv-nu$ at $s=t$ and using $v_s(t)=-e^{-t}/D_u$ from the Wronskian) cancels
$W(\ell)$ and yields $X=d_0-nH_1$. On the affine boundary $c=0$, $x_{pp}\equiv 0$ and the same algebra gives
$X=d_0>0$.

On the open interval $(0,t)$, define
\[
  a_2=\frac{u_s}{u}+\frac{1}{2},\qquad d_2=-\frac{v_s}{v}-\frac{1}{2},\qquad
  P=\frac{q+a_2 d_2}{a_2+d_2}.
\]
Because $e^{s/2}u$ and $e^{s/2}v$ solve $w''=qw$ with $q\ge 0$, they are convex and monotone away from their
respective zeros, so $a_2,d_2>0$. The Wronskian gives $a_2+d_2=e^{-s}/(D_u uv)=1/g$.
Differentiating using $a_{2,s}=q-a_2^2$, $d_{2,s}=d_2^2-q$, and $q_s=-x_s$ yields
\[
  P_s=\frac{-x_s+(d_2-a_2)(q+a_2 d_2)}{a_2+d_2}-\frac{(q+a_2 d_2)(d_2^2-a_2^2)}{(a_2+d_2)^2}=-gx_s.
\]
As $s\downarrow 0$, $a_2\to+\infty$ and $d_2\to c_0$, so $P(0)=c_0$; as $s\uparrow t$,
$d_2\to+\infty$ and $a_2\to d_0$, so $P(t)=d_0$. Integrating $P_s=-g(pv-nu)$ over $[0,t]$ proves $X=c_0-pK_1$.
At the turn time $s_m\in(0,t)$ where $x_s(s_m)=0$, we have $pv>nu$ on $(0,s_m)$ and $pv<nu$ on $(s_m,t)$,
so integrating $P_s=-g(pv-nu)$ from $0$ to $s_m$ gives
\begin{equation}\label{quart:min}
  P(s_m)>0,\qquad P(s_m)-X=\int_0^t g\min(pv,nu)\,\dd s.
\end{equation}

\proofstep{2}{Response to vertical translation of the force}
Let $S=x_{b_1}=L^{-1}1$, $s_0=p_{b_1}=S_s(0)$, and $s_1=n_{b_1}=-S_s(t)$. By Lemma~\ref{quart:jacobi},
$S>0$ on $(0,t)$ and $s_0,s_1>0$. Consequently the sampled height---and hence the sampled slope
$W'(x)=x$---strictly increases at every partial duration $\tau\in(0,t)$.
By the argument of Proposition~\ref{quart:surface} (Step~2), this yields $z_{b_1}>0$, hence $r_{b_1}>0$,
and integrating the linearized response equation with positive coefficient $B_z+T/(2z^2)$ yields $T_{b_1}<0$.

Define $J_S=\int_0^t gS\,\dd s$ and $(I_0,I_1)=\int_0^t e^s(v^2,u^2)S\,\dd s$.
Since $\delta[W'(x)]=x_{b_1}=S$,~\eqref{quart:logD} gives $-(D_u)_{b_1}/D_u=J_S$,
and differentiating $T=ED_u(r-1/r)$ gives the formula for $T_{b_1}/T$. Likewise,
$Lv_{b_1}=Sv$ and $Lu_{b_1}=Su$ with zero boundary data; multiplying by $e^s v$ and $e^s u$ and integrating by
parts gives
\begin{equation}\label{quart:diff}
\begin{gathered}
  -\frac{(D_u)_{b_1}}{D_u}=J_S,\qquad
  -\frac{T_{b_1}}{T}=J_S-\frac{r^2+1}{r(r^2-1)}r_{b_1},\\
  -\partial_{b_1}c_0=I_0,\qquad -\partial_{b_1}d_0=e^{-t}I_1.
\end{gathered}
\end{equation}
We claim the chain of inequalities
\begin{equation}\label{quart:jacbounds}
\begin{aligned}
  s_0 K_1&>I_0>\frac{J_S}{rD_u}-\frac{r_{b_1}}{r^2 D_u},\\
  s_1 H_1&>e^{-t}I_1>\frac{e^{-t}(rJ_S+r_{b_1})}{D_u}.
\end{aligned}
\end{equation}
Indeed, $(e^s(S_s u-S u_s))_s=-e^s u<0$ with $S(0)=u(0)=0$, so $(S/u)_s<0$ on $(0,t)$ and $S/u$ decreases
strictly from its initial limit $S_s(0)/u_s(0)=s_0 D_u$. Similarly, $S/v$ increases strictly on $(0,t)$ to its
terminal limit $e^t s_1 D_u$. Substituting $S<s_0 D_u u$ into $I_0=\int_0^t e^s v^2 S\,\dd s$ and $S<e^t s_1 D_u
v$ into $e^{-t}I_1=\int_0^t e^{s-t}u^2 S\,\dd s$ yields the left inequalities of~\eqref{quart:jacbounds}.

For the right inequalities, note that $L(x-\ell)=W(\ell)-(x-\ell)^2/2<W(\ell)$ on $(0,t)$,
so $W(\ell)S>x-\ell$ on $(0,t)$, and by~\eqref{quart:green} the inward endpoint derivatives satisfy the strict
inequalities $W(\ell)s_0>p$ and $W(\ell)s_1>n$. Differentiating $LS=1$ gives $LS_s=x_s S=(pv-nu)S$.
Pairing with $e^s v$ and $e^s u$ via Green's identity, using $v_s(0)=-1-W(\ell)/p+1/(rD_u)$,
$u_s(t)=W(\ell)/n-1-re^{-t}/D_u$, and $s_0-rs_1=nr_{b_1}$, gives
\begin{align*}
  pI_0-\frac{nJ_S}{D_u}&=\frac{W(\ell)s_0}{p}-1-\frac{n r_{b_1}}{rD_u},\\
  \frac{pJ_S}{D_u}-nI_1&=e^t\left(1-\frac{W(\ell)s_1}{n}\right)-\frac{n r_{b_1}}{D_u}.
\end{align*}
Since $W(\ell)s_0/p>1$ and $W(\ell)s_1/n>1$, dividing by $p$ and $ne^t$ respectively proves the right
inequalities of~\eqref{quart:jacbounds}.

\proofstep{3}{Lower bounds for the derivative ratio $G_{b_1}/T_{b_1}$}
Increasing $b_1$ decreases the conjugated potential $q(s)=\tfrac{1}{4}-x(s)$ pointwise (since $S>0$),
so the resolvent identity $\delta\mathcal G_q=\mathcal G_q(-\delta q)\mathcal G_q$ and positivity of the Green
kernel imply $\partial_{b_1}g>0$ on $(0,t)$. From $Lv_{b_1}=Sv$, $Lu_{b_1}=Su$, and~\eqref{quart:green},
dropping the complementary half of the interval gives
\[
  \frac{v_{b_1}(s)}{v(s)}\ge\int_0^s gS\,\dd w,\qquad
  \frac{u_{b_1}(s)}{u(s)}\ge\int_s^t gS\,\dd w.
\]
Multiply the first inequality by $pgv$, the second by $ngu$, and add.
Since both weights dominate $g\min(pv,nu)$ and the two inner integrals sum to $J_S$,
integrating in $s$ and applying~\eqref{quart:min} and $\partial_{b_1}g>0$ yields
\[
  p\,\partial_{b_1}K_1+n\,\partial_{b_1}H_1
  \ge \int_0^t (p g v_{b_1}+n g u_{b_1})\,\dd s
  \ge J_S[P(s_m)-X].
\]
Adding the $b_1$-derivatives of both expressions for $X$ in~\eqref{quart:ends} and
inserting~\eqref{quart:diff}--\eqref{quart:jacbounds} gives
\[
  -2X_{b_1}>2J_S\frac{N}{T}-\frac{2r_{b_1}}{D_u}(r^{-2}-e^{-t})+J_S[P(s_m)-X],
\]
using $N/T=(1/r+re^{-t})/D_u$. Since
\[
  \left(\frac{1}{r}+re^{-t}\right)\frac{r^2+1}{r(r^2-1)}>\frac{1}{r^2}-e^{-t}
\]
for $r>1$ and $r_{b_1}>0$, combining this with~\eqref{quart:diff}, $P(s_m)>0$, and $0<-T_{b_1}/T<J_S$ yields
\[
  \frac{X_{b_1}}{T_{b_1}/T}>\frac{N}{T}+\max\left(0,-\frac{X}{2}\right).
\]
Alternatively, differentiating only $X=c_0-pK_1$ and using~\eqref{quart:jacbounds} with $\partial_{b_1}K_1>0$ gives
\[
  -X_{b_1}>2\left(\frac{J_S}{rD_u}-\frac{r_{b_1}}{r^2 D_u}\right)>\frac{2}{rD_u}\left(-\frac{T_{b_1}}{T}\right),
\]
because $(r^2+1)/(r(r^2-1))>1/r$. Now differentiate $G=T^2 X-TN$ with respect to $b_1$:
\[
  \frac{G_{b_1}}{T_{b_1}}=2TX+T\frac{X_{b_1}}{T_{b_1}/T}-N-TN_r\frac{r_{b_1}}{T_{b_1}}.
\]
Here $N_r=2rE^{-1}+2Er^{-3}>0$, $r_{b_1}>0$, and $T_{b_1}<0$, so the final term $-TN_r r_{b_1}/T_{b_1}$ is
strictly positive. Substituting the first lower bound for $X_{b_1}/(T_{b_1}/T)$ leaves an excess of
$T\max(0,-X/2)$ after subtracting $N$. Substituting the second lower bound leaves
$T(2/(rD_u)-N/T)=T(1/r-re^{-t})/D_u=T(1-f^{-2})/(rD_u)$. This proves~\eqref{quart:ratio}.

\proofstep{4}{Affine boundary and upper bound~\eqref{quart:upper}}
For $c>0$, converting from section coordinates $W=1+ax+cx^2$ to unit curvature gives $\ell=a$ and $b_1=2c-a^2/2$,
so $G_c/T_c=G_{b_1}/T_{b_1}$. On the affine boundary $c=0$, $T_c<0$ was established in
Proposition~\ref{quart:surface} (Step~2). Approaching an affine flight with $a\le\tfrac{1}{4}$ through positive
curvatures at fixed turn slope (using the smooth turn chart) and passing to the limit in~\eqref{quart:ratio}
yields $G_c/T_c\ge 2TX$.

Finally, by Lemma~\ref{flight:energy}, $M'=e^{-t}$, so differentiating $Q=e^{-t/2}/(p^2-n^2)$ with respect to
launch energy $y=p^2/2$ at fixed section and force gives
\[
  (\log Q)_y=-\frac{t_y}{2}-\frac{2(1-e^{-t})}{p^2-n^2}.
\]
Hence $T_y/Q=(t_{yy}-t_y(\log Q)_y)/Q^2=G+2T(E-E^{-1})$, i.e., $G=T_y/Q-2T(E-E^{-1})$. On the other hand,
holding the section and force fixed while expressing $T$ in terms of $(t,h)$ gives $T_y=\dot T\,t_y+T_h h_y$,
where $T_h$ holds duration $t$ fixed. Since $h_y>0$ and $T_h\le 0$ (strictly negative for $c>0$ by Step~2 of
Proposition~\ref{quart:surface}, and $0$ for affine profiles), we conclude $T_y/Q\le \dot T\,T=T[T/(2z)-B]$,
which gives~\eqref{quart:upper}.
\end{proof}

\begin{lemma}[Algebraic bounds]\label{quart:algebra}
On the domain $\Lambda\le\tfrac{1}{4}$, the quantities in~\eqref{quart:notation} satisfy
\begin{equation}\label{quart:alg}
  F+TN>0,\qquad F+T\left(\frac{A}{z}+N\right)+2A(N-J)>0.
\end{equation}
If in addition $6A>T$, then $\Lambda>\tfrac{2}{9}$, $81r^3>64E^2$, and $r>R_0:=\tfrac{23}{25}e^{t/3}$. Moreover,
at fixed $E>1$, the function
\begin{equation}\label{quart:Y}
  Y(r,E)=\frac{6A}{r-1/r}=\frac{3(r-1)\bigl[f^2(2-r)+r(2r-1)\bigr]}{fr(r+1)}
\end{equation}
is strictly increasing in $r$ on the region where $r>1$ and $81r^3>64E^2$.
\end{lemma}

\begin{proof}
Because $(E-1)^2>E(t/2)^2$ for all $t>0$,~\eqref{quart:ref} implies $tr_*>2(E-1)$,
and $1<r\le r_*$ gives
\[
 T\ge T_*=tr_*(1-r_*^{-2})\ge tr_*(1-r^{-2})>2(E-1)(1-r^{-2}).
\]
Substituting $z=(r-1)/(r+1)$ and $E=fr$ gives the identity
\[
  \frac{A}{z}+\frac{N}{2}=\frac{(f^2+r^2)(r^2-1)}{fr^2}>0,
\]
so both left-hand sides of~\eqref{quart:alg} are strictly increasing in $T$ (as $N>0$ and $A/z+N>0$).
Evaluating both expressions at the lower bound $T=2(E-1)(1-r^{-2})$ with $z=(r-1)/(r+1)$ and $E=fr$,
and shifting to the positive orthant $(r,f)\mapsto(1+r,1+f)$, produces rational functions whose reduced
numerators have respectively $20$ and $25$ nonzero integer coefficients---every one strictly positive---and whose
reduced denominators have strictly positive integer coefficients as well. This proves~\eqref{quart:alg}.

Next, dividing $2(E-1)(1-r^{-2})-6A$ by $(r-1)/(fr^2)>0$ produces the polynomial
\[
  P_{\mathrm{erg}}(r,f)=f^2(5r^2-7r+6)-2f(r+1)-6r^3+9r^2-3r.
\]
For $r>1$, $\partial_f^2 P_{\mathrm{erg}}=2(5r^2-7r+6)>0$ and $\partial_f P_{\mathrm{erg}}(r,1)>0$,
so $P_{\mathrm{erg}}$ is strictly increasing in $f\ge 1$. Substituting $f=\tfrac{9}{8}\sqrt{r}$ and $r=(1+x)^2$
($x>0$) yields a polynomial in $x$ with all positive coefficients. Hence $6A>T>2(E-1)(1-r^{-2})$ forces
$f<\tfrac{9}{8}\sqrt{r}$, i.e., $81r^3>64E^2$. Since $81\cdot 23^3=985527<10^6=64\cdot 25^3$,
this implies $r>\tfrac{23}{25}E^{2/3}=R_0$.

Differentiating~\eqref{quart:Y} with respect to $r$ at fixed $E$ and then substituting $E=fr$ yields
\[
  \frac{fr^2(r+1)^2}{3}Y_r(r,E)=f^2(r^3-6r^2+3r+4)+4r^4+3r^3-6r^2+r.
\]
This expression is affine in $f^2$. Substituting $f^2=0$ and $f^2=\tfrac{81}{64}r$ with $r=1+x$ ($x>0$) gives two
polynomials in $x$ with strictly positive coefficients, so by linear interpolation $Y_r(r,E)>0$ whenever $r>1$
and $81r^3>64E^2$. Consequently $6A=Y(r,E)(r-1/r)$ increases strictly with $r$ from any point where $6A>T$.

Finally, if $\Lambda\le\tfrac{2}{9}$, comparison with the constant affine slope $\tfrac{2}{9}$ via
Lemma~\ref{flight:affine} gives $r\le r_{2/9}=e^{t/3}$ and $T\ge T_{2/9}$. At $r=e^{t/3}$ (so $E=s^3$,
$r=s^2$ with $s=e^{t/6}$), exact substitution gives
\[
  6A\big|_{r=e^{t/3}}=3(e^{t/6}-e^{-t/6})(e^{t/3}-e^{-t/3})=T_{2/9}.
\]
If $6A>T$ held, monotonicity from $r$ to $e^{t/3}$ would give $6A\le T_{2/9}\le T$.
This contradiction proves that $6A>T$ forces $\Lambda>\tfrac{2}{9}$.

\certref{cert_13_small_slope.py}{verify_algebraic_bounds}%
  {The enlarged range $r,f>1$ with $E=fr$, $z=(r-1)/(r+1)$ and the lower bound on $T$ in the proof.}%
  {Both inequalities at this lower bound, the polynomial tests for $81r^3>64E^2$ and $Y_r>0$,
  and the affine equality at slope $2/9$.}
\end{proof}

Before proving the impulse bound (Lemma~\ref{quart:impulse}), we establish the adjoint mean identity that
translates a prescribed section slope into an explicit lower bound on the matching affine potential
$\kappa^2=\tfrac{1}{4}-\lambda_a$.

\begin{lemma}[Two means for the matching affine slope]\label{quart:adjoint}
Consider an ordinary unit-damping flight for $W(x)=b_1+\tfrac{1}{2}x^2$ from section $\ell$ to turn
$h\le\tfrac{1}{4}$ and back in duration $t>0$, with positive section speeds $p,n$. Set $y(s)=x(s)-\ell$,
$m=h-\ell$, and $q_0=\tfrac{1}{4}-\ell$, and assume $q_0<1$. Then among slopes at most $\tfrac14$ there is a
unique affine flight of section force~$1$ matching $(t,p/n)$ up to translation; its slope is
$\lambda_a=\tfrac{1}{4}-\kappa^2$ with $0\le\kappa\le\sqrt{q_0}$. Let $P_a(s)$ be the displacement of this affine
flight from its section in reversed time, attaining its maximum at $s_a\in(0,t)$. Then
\begin{equation}\label{quart:legs}
  (q_0-\kappa^2)\int_0^t y\,P_a'\,\dd s=\frac{1}{2}\int_0^t y^2 P_a'\,\dd s,
\end{equation}
and consequently
\begin{equation}\label{quart:env}
  \kappa^2>\frac{q_0}{3},\qquad \kappa^2>\frac{q_0-y(s_a)}{2}.
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{1}{Match the speed ratio and derive the adjoint identity}
Along the quadratic flight, the force slope $W'(x(s))=x(s)$ lies in $[\tfrac{1}{4}-q_0,\tfrac{1}{4}]$.
Forward comparison from the turn (Lemma~\ref{flight:response}) brackets $(p-n)/(p+n)$ between the affine
responses at slopes $\tfrac{1}{4}-q_0$ and $\tfrac{1}{4}$. By Lemma~\ref{flight:affine},
there is a unique matching affine slope $\lambda_a=\tfrac{1}{4}-\kappa^2$ with $0\le\kappa\le\sqrt{q_0}$.
By Lemma~\ref{quart:jacobi} its section force is strictly positive, so rescaling normalizes it to~$1$.

In reversed time, the displacement $P_a$ solves the adjoint Dirichlet problem
\[
  -P_a''+P_a'-\lambda_a P_a=1,\qquad P_a(0)=P_a(t)=0,
\]
which has a unique solution because its conjugated potential is $\kappa^2\ge 0$.
Let $v_a$ be the forward velocity of this affine flight, scaled so that $v_a(0)=p$ and $v_a(t)=-n$.
Then $y'-v_a$ vanishes at $s=0,t$ and has zero integral over $[0,t]$.
Applying the forward operator $-\partial_s^2-\partial_s-\lambda_a$ to $y'-v_a$ annihilates $v_a$ and produces
\[
  (-\partial_s^2-\partial_s-\lambda_a)(y'-v_a)
  =\bigl(x(s)-\lambda_a\bigr)y'=(\kappa^2-q_0+y)y'.
\]
Pairing with $P_a$ over $[0,t]$ and integrating by parts twice annihilates the left-hand side via the adjoint
equation and $\int_0^t(y'-v_a)\,\dd s=0$, giving
\[
  0=\int_0^t P_a(\kappa^2-q_0+y)y'\,\dd s.
\]
A further integration by parts using $y(0)=y(t)=0$ yields~\eqref{quart:legs}.

\proofstep{2}{Strict monotonicity of $P_a/y$}
Set $q(s)=\tfrac{1}{4}-W'(x(s))=q_0-y(s)\in[0,q_0]$. By Lemma~\ref{flight:area},
in forward time $p(x)>n(x)$ at every height below the turn, so both forward turns occur strictly before half-time
$t/2$. Hence $y$ attains its maximum at $s_m<t/2$, while the time-reversed displacement $P_a$ attains its maximum
at $s_a>t/2$.

On $[s_m,s_a]$, $P_a'\ge 0$ and $y'\le 0$ (not both zero), so $P_a/y$ is strictly increasing there.
On each outer interval $(0,s_m)$ and $(s_a,t)$, $P_a'$ and $y'$ have the same strict sign,
and we claim that $P_a'/y'$ is strictly increasing. Indeed, $e^{-s/2}P_a'$ and $e^{s/2}y'$ solve $w''=\kappa^2 w$
and $w''=q(s)w$, vanishing at $s_a$ and $s_m$ respectively. Measured away from its zero at distance $\Delta>0$,
the logarithmic derivative of the absolute value of a solution of $w''=\tilde q w$ with $0\le\tilde q\le q_0$
lies between $1/\Delta$ and $\sqrt{q_0}\coth(\Delta\sqrt{q_0})$ by Wronskian comparison with the constant
potentials $0$ and $q_0$. Using the strict inequality
\[
  \xi(\coth\xi-1)=\frac{2\xi}{e^{2\xi}-1}<1\qquad(\xi>0),
\]
we have $\sqrt{q_0}\coth(\Delta\sqrt{q_0})<1/\Delta+\sqrt{q_0}$. On $(0,s_m)$, where $s-s_a<s-s_m<0$, we obtain
\[
  \frac{\dd}{\dd s}\log\left(\frac{P_a'}{y'}\right)
  =\frac{1}{2}+\frac{(e^{-s/2}P_a')'}{e^{-s/2}P_a'}+\frac{1}{2}-\frac{(e^{s/2}y')'}{e^{s/2}y'}
  >1-\sqrt{q_0}+\frac{1}{s-s_a}-\frac{1}{s-s_m}>0,
\]
because $q_0<1$ and $(s-s_a)^{-1}-(s-s_m)^{-1}=(s_a-s_m)/[(s-s_a)(s-s_m)]>0$.
The exact same inequality holds on $(s_a,t)$, where $0<s-s_a<s-s_m$.

For $s\in(0,s_m)$, $P_a(s)/y(s)=\bigl(\int_0^s (P_a'/y')\,y'\,\dd\tau\bigr)/\bigl(\int_0^s y'\,\dd\tau\bigr)$ is
a weighted mean of the strictly increasing function $P_a'/y'$ with positive weight $y'$,
so $P_a/y$ increases strictly on $(0,s_m)$. Similarly, on $(s_a,t)$, integrating from $s$ to $t$ with positive
weight $-y'$ shows that $P_a/y$ increases strictly on $(s_a,t)$ as well.
Thus $P_a/y$ is strictly increasing on the entire open interval $(0,t)$.

\proofstep{3}{Two weighted means from~\eqref{quart:legs}}
First, average over the height $\xi\in(0,m)$ of the quadratic flight.
Let $s_+(\xi)<s_-(\xi)$ be the two passages through $y=\xi$, and set
\[
  w(\xi)=P_a(s_-(\xi))-P_a(s_+(\xi)).
\]
Then $w(\xi)/\xi=P_a(s_-(\xi))/y(s_-(\xi))-P_a(s_+(\xi))/y(s_+(\xi))$ is the increment of the strictly increasing
function $P_a/y$ over the nested interval $[s_+(\xi),s_-(\xi)]$, so $w(\xi)>0$ and $w(\xi)/\xi$ decreases
strictly as $\xi$ increases. Writing $y^j=\int_0^y j\xi^{j-1}\,\dd\xi$ for $j=1,2$ and integrating first in $s$
between $s_+(\xi)$ and $s_-(\xi)$ yields
\[
  \int_0^t y^j P_a'\,\dd s=j\int_0^m \xi^{j-1}w(\xi)\,\dd\xi\qquad(j=1,2).
\]
By~\eqref{quart:legs}, $q_0-\kappa^2$ is the mean of $\xi$ with respect to the positive density $w(\xi)\,\dd\xi$
on $(0,m)$. Since
\[
  \left(\xi-\frac{2m}{3}\right)\left(\frac{w(\xi)}{\xi}-\frac{w(2m/3)}{2m/3}\right)<0
  \qquad\text{for all }\xi\in(0,m)\setminus\{2m/3\},
\]
integrating against $\xi\,\dd\xi$ shows that $q_0-\kappa^2<\tfrac{2}{3}m\le\tfrac{2}{3}q_0$, giving $\kappa^2>q_0/3$.

Second, average over the height $u\in(0,P_a(s_a))$ of the affine flight.
Let $s_1(u)<s_a<s_2(u)$ be the two passages through $P_a=u$, and write $y_1(u)=y(s_1(u))$, $y_2(u)=y(s_2(u))$.
The strict increase of $P_a/y$ implies $y_1(u)>y_2(u)$ on $(0,P_a(s_a))$.
Changing variable to $u=P_a(s)$ separately on $(0,s_a)$ and $(s_a,t)$ gives
\[
  \int_0^t y^j P_a'\,\dd s=\int_0^{P_a(s_a)}\bigl(y_1(u)^j-y_2(u)^j\bigr)\,\dd u\qquad(j=1,2).
\]
By~\eqref{quart:legs}, $2(q_0-\kappa^2)$ is the mean of $y_1+y_2$ with respect to the strictly positive weight
$y_1-y_2$. Since $y_1\le m\le q_0$ and $y_2(u)=y(s_2(u))<y(s_a)$ (as $s_2(u)>s_a>s_m$),
we obtain $2(q_0-\kappa^2)<q_0+y(s_a)$, i.e., $\kappa^2>(q_0-y(s_a))/2$. This proves~\eqref{quart:env}.

\certref{cert_13_small_slope.py}{verify_short_and_long_analytic_bounds}%
  {Write $\coth x=(e^{2x}+1)/(e^{2x}-1)$ for $x>0$.}%
  {The program reduces $1+x-x\coth x$ to $(e^{2x}-1-2x)/(e^{2x}-1)$. The adjoint identities and the comparison of
  means are proved above.}
\end{proof}

\subsection{Control of the Jacobi potential and comparison of fits}

We now prove the impulse bound needed to close the differential inequality for $\Gamma_z$.

\begin{lemma}[Impulse bounds]\label{quart:impulse}
For any convex quadratic flight with positive curvature and $\Lambda\le\tfrac{1}{4}$,
\[
  6A>T\quad\Longrightarrow\quad X+\frac{1-f^{-2}}{2rD_u}>0.
\]
\end{lemma}

\begin{proof}
Work in unit-curvature normalization $W(x)=b_1+\tfrac{1}{2}x^2$, and set $y(s)=x(s)-\ell$, $m=h-\ell$,
and $q_0=\tfrac{1}{4}-\ell$, so $0\le q(s)=q_0-y(s)\le q_0$ and $m\le q_0$. Assume $6A>T$.
Recall $R_0=\tfrac{23}{25}e^{t/3}$, and assign to each duration $t>0$ the threshold pair $(Q_0(t),k(t)^2)$ from
the following table (allowing either formula at a shared endpoint):
\[
\begin{array}{c|cc}
  t & Q_0 & k^2 \\ \hline
  (0,3/2] & 3/4 & 1/4 \\
  {[3/2,9]} & (t+2)(t+5)/(15t^2) & Q_0/3 \\
  {[9,30]} & 1/20+3/(10t)+3/t^2 & Q_0(1/2-3/R_0) \\
  {[30,\infty)} & 1/16 & (7/40)^2
\end{array}
\]
Fix one row throughout, including at $t=3/2,9,30$. Continuity of the thresholds across rows is unnecessary.

\smallskip\noindent\emph{Intermediate claim.}
If $6A>T$, then $q_0<Q_0(t)$. Step~1 reduces this claim to excluding $q_0=Q_0(t)$.
Steps~3 and~4 exclude equality using an affine comparison and the second test in~\eqref{quart:test} on the middle rows.
Step~2 supplies column bounds needed in Step~4 and bounds the impulse $pK_1$ in $X=c_0-pK_1$
in terms of $m\le q_0$, independently of the claim.
The claim and the first test in~\eqref{quart:test} then suffice on the middle rows.
Step~5 completes the two outer rows analytically. Step~6 verifies both scalar tests.

\proofstep{1}{Reduction to the prescribed section slope $q_0=Q_0$}
We claim it suffices to exclude $6A>T$ under the extremal condition
\begin{equation}\label{quart:extrema}
  q_0=Q_0,\qquad W'(h)\le\frac{1}{4}.
\end{equation}
Indeed, suppose a flight satisfies $6A>T$, $\Lambda\le\tfrac{1}{4}$, and $q_0>Q_0$. Holding $(t,T)$ fixed,
increase $z$ along the surface of Proposition~\ref{quart:surface} as long as the flight retains positive
curvature and $\Lambda\le\tfrac{1}{4}$. Along this path, $\Lambda$ strictly decreases by Lemma~\ref{quart:lower}
(so the path moves immediately into $\Lambda<\tfrac{1}{4}$ even if it starts at $\Lambda=\tfrac{1}{4}$),
and $6A=Y(r,E)(r-1/r)$ strictly increases by Lemma~\ref{quart:algebra} (preserving $6A>T$).
Since $z$ stays in $[z_{\mathrm{init}},z_{1/4}(t)]\subset(0,1)$, Proposition~\ref{quart:surface} guarantees a
regular subsequential limit as $z$ approaches the maximal right endpoint $z_{\mathrm{end}}$.
By uniqueness at $(t,z_{\mathrm{end}},T)$, the entire path converges to that limit.
Its turn slope is strictly below $\tfrac{1}{4}$, so if $c>0$ the local inverse would extend the path past
$z_{\mathrm{end}}$. Hence $c=0$ at $z_{\mathrm{end}}$, where $6A>T$ still holds,
forcing the affine slope $a$ to exceed $\tfrac{2}{9}$ by Lemma~\ref{quart:algebra}.
Since rescaling position and force by $W(\ell)>0$ preserves the section slope $W'(\ell)=a$,
the quantity $q_0=\tfrac{1}{4}-a$ extends continuously to $c=0$, where $q_0<\tfrac{1}{36}<Q_0(t)$ in every row of
the table. By continuity, the path must cross~\eqref{quart:extrema} with $6A>T$.

\proofstep{2}{Bounding the impulse by the turn height}
Conjugating $Lw=0$ gives $w''=qw$. For $q\equiv 0$, the physical Dirichlet columns are $v_*(s)=e^{-s/2}(1-s/t)$
and $u_*(s)=Ee^{-s/2}s/t$. Because $q\ge 0$, the Wronskian derivative $(w'w_*-ww_*')'=qww_*\ge 0$ for the
conjugated columns vanishing at a common endpoint shows that $v/v_*$ is nonincreasing and $u/u_*$ is
nondecreasing on $(0,t)$. Matching values at their nonzero endpoints gives $u\le u_*$ and $v\le v_*$,
and comparing one-sided endpoint derivatives gives $c_0,d_0\ge 1/t$. Moreover,
the conjugated solution $D_u e^{s/2}u(s)$ starts at $0$ with slope $1$, is convex, and ends at $ED_u$,
so $ED_u\ge t$. For the Dirichlet inverse $\mathcal G_q=(-\partial_s^2+q)^{-1}$,
the resolvent identity $\mathcal G_0-\mathcal G_q=\mathcal G_0 q\,\mathcal G_q$ shows that the kernel difference
is nonnegative, giving $g(s)\le s(1-s/t)$ on the diagonal.

Set $V_c=\int_0^t v\,\dd s$ and $U_c=\int_0^t u\,\dd s$. Since $\int_0^t(pv-nu)\,\dd s=y(t)-y(0)=0$,
we have $r=U_c/V_c$, and integrating $y'=pv-nu$ gives
\begin{equation}\label{quart:amplitude}
  \frac{y(s)}{pV_c}=H(s):=\frac{\int_0^s v}{V_c}-\frac{\int_0^s u}{U_c}\ge H_*(s),
\end{equation}
where $H_*$ is formed from $v_*,u_*$. To verify the inequality, note that $\Delta_v=v/V_c-v_*/\int_0^t v_*$
integrates to zero over $[0,t]$; because $v/v_*$ is nonincreasing, $\Delta_v$ is nonnegative up to some point
$s_c$ and nonpositive thereafter, so $\int_0^s\Delta_v\ge 0$ for every $s\in[0,t]$.
The analogous difference for $u$ has opposite signs, proving~\eqref{quart:amplitude}. Moreover,
for any nondecreasing function $\phi$ on $[0,t]$,
\[
  \int_0^t \phi\Delta_v\,\dd s=\int_0^t\bigl(\phi(s)-\phi(s_c)\bigr)\Delta_v(s)\,\dd s\le 0.
\]
Choose the nondecreasing upper bound $\phi(s)=s(1-s/t)$ on $[0,t/2]$ and $\phi(s)=t/4$ on $[t/2,t]$,
so $g\le\phi$ on $[0,t]$. Set
\[
  s_*=\frac{t}{1+E/r_*}=2-\frac{t}{E-1},\qquad
  J_0=\int_0^{s_*}\left(v_*-\frac{u_*}{r_*}\right)\dd s,\qquad
  L_0=\int_0^t \phi v_*\,\dd s.
\]
The integrand of $J_0$ changes sign once on $(0,t)$, from positive to negative at $s_*$,
so $H_*$ attains its maximum $J_0/\int_0^t v_*>0$ at $s_*$. Evaluating~\eqref{quart:amplitude} at $s_*$ and using
$y(s_*)\le m$ gives $pV_c\le m\int_0^t v_*/J_0$. Combining this with $K_1\le\int_0^t\phi v\,\dd s\le
(V_c/\int_0^t v_*)L_0$ yields $pK_1\le m L_0/J_0$.

For the lower bound on $c_0+(1-f^{-2})/(2rD_u)$, put
\[
  B_0=\frac{1}{t}+\frac{1-(r_*/E)^2}{4}\max\left(0,1+\frac{1}{r_*}-\frac{2}{t}\right).
\]
The endpoint identities for $v_s(0)$ and $u_s(t)$ from Lemma~\ref{quart:variation} read
\[
  \frac{1}{rD_u}=\frac{1}{2}-c_0+\frac{W(\ell)}{p},\qquad
  \frac{W(\ell)}{p}=\frac{d_0+1/2}{r}+\frac{1}{E^2 D_u}>\frac{1}{2r}.
\]
Substituting the first identity into $c_0+(1-f^{-2})/(2rD_u)$ leaves a positive coefficient $(1+f^{-2})/2$ on
$c_0$. Since $c_0\ge1/t$ and $W(\ell)/p>1/(2r)$, we obtain
\[
  c_0+\frac{1-f^{-2}}{2rD_u}
  \ge \frac1t+\frac{1-(r/E)^2}{4}\left(1+\frac1r-\frac2t\right).
\]
When $1+1/r_*-2/t>0$, both factors in the product are positive and decrease with $r\le r_*$,
so the right side is at least $B_0$. Otherwise $B_0=1/t$ and $c_0\ge1/t$ suffices.

Writing $r_\lambda(t)=(1+z_\lambda(t))/(1-z_\lambda(t))$ for the affine speed ratio at slope $\lambda$,
the two scalar inequalities that we verify on the two middle rows $[3/2,9]$ and $[9,30]$ are
\begin{equation}\label{quart:test}
  Q_0 L_0<\frac{99}{100}B_0 J_0,\qquad Y\bigl(r_{1/4-k^2}(t),E\bigr)<\frac{99}{100}t.
\end{equation}
The factor $99/100$ records a certified relative margin of one percent. A factor of $1$ would suffice.
Once $q_0<Q_0$ is established, $m\le q_0<Q_0$ and the first inequality of~\eqref{quart:test} immediately yield
$pK_1<B_0\le c_0+(1-f^{-2})/(2rD_u)$, proving the lemma on the two middle rows.

\proofstep{3}{Matching the affine slope}
Under~\eqref{quart:extrema}, $q_0=Q_0<1$ in every row of the table. Lemma~\ref{quart:adjoint} therefore yields
the matching affine slope $\lambda_a=\tfrac{1}{4}-\kappa^2$ with $0\le\kappa\le\sqrt{Q_0}$,
and if the reversed affine displacement $P_a$ peaks at $s_a$,~\eqref{quart:env} supplies both lower bounds
\[
  \kappa^2>\frac{Q_0}{3}\qquad\text{and}\qquad \kappa^2>\frac{Q_0-y(s_a)}{2}.
\]

\proofstep{4}{Excluding the prescribed slope $q_0=Q_0$}
We show that $\kappa^2>k^2$ in all four rows, and deduce a contradiction with $6A>T$.
On the first two rows ($t\le 9$), $k^2=Q_0/3$ (or $k^2=1/4=Q_0/3$ on $(0,3/2]$),
so $\kappa^2>k^2$ is immediate from $\kappa^2>Q_0/3$.

On the last two rows ($t\ge 9$), we have $Q_0\le\tfrac{1}{8}$. We first bound $p$ for any flight satisfying
$q_0\le Q_0$ and $6A>T$ (used again in Step~5). By comparison with the constant potential $Q_0$,
\[
  d_0\le\sqrt{Q_0}\coth(t\sqrt{Q_0})<\sqrt{Q_0}+\frac{1}{t}\le\sqrt{\frac{1}{8}}+\frac{1}{9}<\frac{1}{2}.
\]
Combining this with $W(\ell)/p=(d_0+\tfrac{1}{2})/r+1/(E^2 D_u)$, $ED_u\ge t$ (Step~2),
and $r>R_0$ (Lemma~\ref{quart:algebra}) gives
\[
  \frac{W(\ell)}{p}<U_0(t):=\frac{1}{R_0}+\frac{1}{Et}.
\]
Rewrite the trajectory equation as $y''+y'+\tfrac{1}{4}y=-W(\ell)+[\tfrac{1}{4}y-(W(\ell+y)-W(\ell))]$.
Since $W'\le\tfrac{1}{4}$, the bracketed term is nonnegative. As $y(0)=0$, $y'(0)=p$,
and $se^{-s/2}$ is the impulse response of $\partial_s^2+\partial_s+\tfrac{1}{4}$, variation of constants gives
\[
  y(s)\ge p s e^{-s/2}-W(\ell)\int_0^s \tau e^{-\tau/2}\,\dd\tau.
\]
Evaluating at $s=2$ (which lies inside $(0,t)$ since $t\ge 9$) yields
\[
  q_0\ge y(2)\ge p\left[\frac{2}{e}-4U_0(t)\left(1-\frac{2}{e}\right)\right].
\]
Since $U_0(t)$ strictly decreases in $t$ and $2.718<e<2.719$, the bracket exceeds $\tfrac{2}{3}$ for $t\ge 9$ and
$\tfrac{5}{7}$ for $t\ge 30$, giving $p<\tfrac{3}{2}q_0$ for $t\ge 9$ and $p<\tfrac{7}{5}q_0$ for $t\ge 30$.

Now assume~\eqref{quart:extrema} with $t\ge 9$, and suppose for contradiction that $\kappa\le k$.
In the last two rows $k\le\tfrac{1}{4}$. The forward affine velocity has the form $p_a K_\kappa'-K_\kappa$ with
$p_a>0$ and $K_\kappa(s)=e^{-s/2}\sinh(\kappa s)/\kappa$, so the forward affine turn occurs strictly before the
maximum of $K_\kappa$, giving
\[
  t-s_a\le\frac{\operatorname{artanh}(2\kappa)}{\kappa}\le 2\log 3
\]
(with the continuous limit $2$ at $\kappa=0$). Integrating $y'=pv-nu\ge -nu_*$ backwards from $t$ to $s_a$ and
using $u_*(s)=e^{(t-s)/2}s/t\le e^{(t-s)/2}$ yields
\[
  y(s_a)\le n\int_{s_a}^t u_*(s)\,\dd s\le 2n\bigl(e^{(t-s_a)/2}-1\bigr)\le 4n=\frac{4p}{r}<\frac{6Q_0}{R_0}.
\]
Substituting this into $\kappa^2>(Q_0-y(s_a))/2$ gives $\kappa^2>Q_0(\tfrac{1}{2}-3/R_0)$,
contradicting $\kappa\le k$ on $[9,30]$, and also on $[30,\infty)$ because $R_0(30)>300$ gives
$\tfrac{1}{16}(\tfrac{1}{2}-\tfrac{3}{300})=(\tfrac{7}{40})^2=k^2$.

Thus $\kappa^2>k^2$ in all four rows, whence $r=r_{1/4-\kappa^2}(t)<r_{1/4-k^2}(t)$ by Lemma~\ref{flight:affine}.
On the other hand, $6A>T=ED_u(r-1/r)$ together with $ED_u\ge t$ and Lemma~\ref{quart:algebra} requires
\[
  t\le ED_u<Y(r,E)<Y\bigl(r_{1/4-k^2}(t),E\bigr).
\]
On the two middle rows this directly contradicts the second inequality of~\eqref{quart:test}.

For the long range $t\ge 30$, set $\alpha=\tfrac{1}{2}-k=\tfrac{13}{40}$ and
$\beta=\tfrac{1}{2}+k=\tfrac{27}{40}$. Using $\beta/\alpha<3$ and $(e^{\alpha t}-1)/(e^{\beta t}-1)<e^{-2kt}$ in
Lemma~\ref{flight:affine} gives
\[
  r_{1/4-k^2}(t)+1
  =\frac{2k}{\alpha/(e^{\alpha t}-1)-\beta/(e^{\beta t}-1)}
  <\frac{(14/13)e^{13t/40}}{1-3e^{-7t/20}}<R_0.
\]
Indeed, the ratio of the middle expression to $R_0$ is $(350/299)e^{-t/120}/(1-3e^{-7t/20})$,
whose numerator decreases and positive denominator increases for $t\ge 30$,
and at $t=30$ it is strictly less than $1$ by $e^{1/4}>\tfrac{5}{4}$ and
$e^{21/2}>1+\tfrac{21}{2}+\tfrac{441}{8}$. This contradicts $r>R_0$.

For the short range $0<t\le\tfrac{3}{2}$, we have $k=\tfrac{1}{2}$, so $z<z_{\lambda=0}(t)=\coth(t/2)-2/t$.
Set $b=t^2\in(0,\tfrac{9}{4}]$, $d=6+b/11$, and $\bar z=t/d$. Then $z_{\lambda=0}$ solves $\dot
z=(1-z^2)/2-2z/t$, whereas the residual of $\bar z$ is
\[
  \dot{\bar z}-\frac{1-\bar z^2}{2}+\frac{2\bar z}{t}=\frac{b(11-b)}{242d^2}>0,
\]
and $\bar z-z_{\lambda=0}$ starts positive by comparing cubic coefficients ($-\tfrac{1}{396}>-\tfrac{1}{360}$).
Hence $z<\bar z$ and $r<\bar r:=(1+\bar z)/(1-\bar z)$. By Lemma~\ref{quart:algebra}, $t<Y(\bar r,E)$.
Direct substitution gives
\[
  \frac{Y(\bar r,E)}{t}
  =\frac{6\bigl[(d^4+12bd^2+3b^2)\cosh(t/2)-(6td^3+10t^3 d)\sinh(t/2)\bigr]}{d(d^2-b)^2}.
\]
For $0<b\le\tfrac{9}{4}$, a geometric series tail from degree four gives $\cosh(t/2)\le 1+b/8+b^2/360$,
while $\sinh(t/2)\ge (t/2)(1+b/24)$. Substituting these bounds into the numerator (noting that the coefficient of
$\cosh$ is positive and that of $\sinh$ is negative) and subtracting from the denominator yields a polynomial in
$b$ bounded below coefficient by coefficient by
\[
  9b+11b^2-3b^3-\frac{b^4}{5}-\frac{b^5}{500}-\frac{b^6}{500000}>0\qquad\left(0<b\le\frac{9}{4}\right),
\]
contradicting $t<Y(\bar r,E)$. Step~1 now yields $q_0<Q_0(t)$ on every duration range.

\proofstep{5}{Completing the impulse estimate on the short and long ranges}
On the two middle rows, the result follows from Step~2 and~\eqref{quart:test}.

For $0<t\le\tfrac{3}{2}$, we claim $H_*(t/2)\ge\tfrac{4}{9}$. Let $\hat s=s/t\in[0,1]$ carry the probability
density proportional to $e^{-t\hat s/2}$, with mean $\bar s$. The upper half $[\tfrac{1}{2},1]$ has probability
mass $\pi_+=1/(1+e^{t/4})\in(\tfrac{1}{3},\tfrac{1}{2})$ (as $e^{3/8}<2$),
and its conditional mean exceeds the conditional mean on $[0,\tfrac{1}{2}]$ by exactly $\tfrac{1}{2}$.
By~\eqref{quart:amplitude} for $v_*,u_*$,
\[
  H_*(t/2)=\frac{\pi_+(1-\pi_+)}{2\bar s(1-\bar s)}\ge\frac{(1/3)(2/3)}{2(1/4)}=\frac{4}{9}.
\]
Using $g\le t/4$, $pV_c\le m/H_*(t/2)\le\tfrac{9}{4}m$, and $m\le q_0<\tfrac{3}{4}$ gives
\[
  pK_1\le\frac{t}{4}pV_c\le\frac{9}{16}mt<\frac{27}{64}t<\frac{1}{t}\le c_0,
\]
since $t^2\le\tfrac{9}{4}<\tfrac{64}{27}$. This yields $X+(1-f^{-2})/(2rD_u)>0$.

For $t\ge 30$, Step~4 gives $p<\tfrac{7}{5}q_0<\tfrac{7}{80}$. Since $E/r_*=t/s_*-1>t/2-1\ge 14$ (as
$s_*=2-t/(E-1)<2$), we have $f\ge E/r_*>14$, so the endpoint identity of Step~2 gives
\[
  c_0+\frac{1-f^{-2}}{2rD_u}>\frac{c_0}{2}+\frac{1-1/14^2}{4}.
\]
If $q_0\le\tfrac{1}{25}$, bound $K_1\le\int_0^\infty s e^{-s/2}\,\dd s=4$ (using $g\le s$ and $v\le e^{-s/2}$),
whence $pK_1<\tfrac{7}{5}\cdot\tfrac{1}{25}\cdot 4=\tfrac{28}{125}<(1-1/14^2)/4$, proving the claim.

If instead $\tfrac{1}{25}<q_0<\tfrac{1}{16}$, then $W(\ell+y)\ge W(\ell)+(\tfrac{1}{4}-q_0)y>\tfrac{3}{16}y$ on
$[0,t]$. Comparing $y''+y'+\tfrac{3}{16}y<0$ with the impulse solution $2(e^{-s/4}-e^{-3s/4})$ of slope
$\tfrac{3}{16}$ yields $y(s)\le 2p(e^{-s/4}-e^{-3s/4})<2pe^{-s/4}$. For all $s\in[8,t]$,
using $p<\tfrac{7}{5}q_0$ gives
\[
  q(s)=q_0-y(s)\ge q_0\left(1-\frac{14}{5}e^{-2}\right)>\frac{9}{400}=\left(\frac{3}{20}\right)^2.
\]
Hence the Riccati function $d_2=-v_s/v-\tfrac{1}{2}$ of Lemma~\ref{quart:variation} (solving $d_2'=d_2^2-q$ with
$d_2(t)=+\infty$) exceeds $\tfrac{3}{20}$ on $[8,t)$ by comparison from $s=t$. On $[0,8]$,
$d_2'\le d_2^2$ gives $(1/d_2)'\ge -1$, so $d_2(s)\ge(8+\tfrac{20}{3})^{-1}>\tfrac{1}{15}$ for all $s\in[0,8]$.
Thus $c_0=d_2(0)>\tfrac{1}{15}$ and $v(s)\le e^{-(\frac{1}{2}+\frac{1}{15})s}=e^{-17s/30}$ throughout $[0,t]$.
Using $g\le s$ yields
\[
  pK_1<\frac{7}{80}\int_0^\infty s e^{-17s/30}\,\dd
  s=\frac{7}{80}\cdot\frac{900}{289}<\frac{1}{30}+\frac{1-1/14^2}{4}<c_0+\frac{1-f^{-2}}{2rD_u}.
\]
This completes the analytic bounds.

\proofstep{6}{Verification of the two scalar inequalities~\eqref{quart:test}}
Direct integration gives the closed forms
\[
  J_0=2-\frac{4}{s_*}\bigl(1-e^{-s_*/2}\bigr),\qquad
  L_0=4-\frac{32}{t}+\frac{96}{t^2}+e^{-t/2}+\left(\frac{8}{t}-\frac{96}{t^2}\right)e^{-t/4}.
\]
Both $J_0$ and $L_0$ are strictly increasing in $t$: indeed $s_*=2-t/(E-1)$ increases with $t$,
$J_0=\int_0^{s_*} e^{-s/2}(1-s/s_*)\,\dd s$, and both factors of $\phi v_*$ are nondecreasing in $t$ at fixed
$s$. For $0\le k<\tfrac{1}{2}$, the affine ratio $r_{1/4-k^2}(t)$ increases with $t$ and decreases with $k$ by
Lemma~\ref{flight:affine} and the strict decrease of $\xi/\sinh\xi$ for $\xi>0$.

We verify~\eqref{quart:test} on both closed intervals $[\tfrac{3}{2},9]$ and $[9,30]$ (including both table
formulas at $t=9$) by two independent exact implementations in \cert{cert_13_small_slope.py}:
\begin{enumerate}
  \item \emph{Pure-integer outward-rounded interval arithmetic} (\cert{verify_middle_bands_integer}),
  representing endpoints in integer units of $10^{-45}$, enclosing $Q_0,J_0,L_0,r_*$,
  and $r_{1/4-k^2}$ at interval endpoints via monotonicity, and enclosing $\exp(x)$ by argument halving to
  $|x|\le\tfrac{1}{4}$ with explicit geometric series tail and squaring.
  Adaptive bisection verifies~\eqref{quart:test} in $1{,}034$ terminal intervals on $[\tfrac{3}{2},9]$ and $252$
  terminal intervals on $[9,30]$.
  \item \emph{Direct $192$-bit Arb ball arithmetic}~\cite{Arb,PythonFlint} (\cert{verify_middle_bands_arb}),
  evaluating~\eqref{quart:test} directly on subinterval balls without endpoint monotonicity,
  using~\eqref{flight:affineformula} for $r_{1/4-k^2}$ and exact integration-by-parts moments $M_j(w)=\int_0^w
  s^j e^{-s/2}\,\dd s$ for $J_0,L_0$, while explicitly checking the denominator of $r_{1/4-k^2}$ and the bounds
  $1<r_*<E$ before accepting a cell ($60{,}825$ cells on $[\tfrac{3}{2},9]$ and $3{,}729$ cells on $[9,30]$).
  In computing $r_*$, the denominator $x(e^{-x}+x-1)$ is positive for $x=t/2>0$ by $e^{-x}>1-x$.
\end{enumerate}

\certref{cert_13_small_slope.py}{verify_short_and_long_analytic_bounds, verify_middle_bands_integer, verify_middle_bands_arb}%
  {The short-duration polynomial, the endpoint and tail estimates, and the scalar tests~\eqref{quart:test} with the tabulated choices of $Q_0$ and $k^2$.}%
  {The polynomial sign, endpoint and tail constants, and both scalar tests on all of $[3/2,9]$ and $[9,30]$.
  The integer intervals use the monotonicities proved here. The Arb computation encloses each function directly.}
\end{proof}

We now assemble Lemmas~\ref{quart:lower}--\ref{quart:impulse} to establish the monotonicity of the quadratic
comparison surface.

\begin{proposition}[Comparison of fits]\label{quart:comparison}
At fixed $(t,T)$ on the domain of Proposition~\ref{quart:surface},
\[
  \Lambda\le\frac{1}{4}\quad\Longrightarrow\quad \Gamma_z>0.
\]
\end{proposition}

\begin{proof}
Because all sections of a fixed quadratic flight share the same turn,
the hypothesis $\Lambda\le\tfrac{1}{4}$ holds along the entire flight once it holds at one section.
By Proposition~\ref{quart:surface}, the fixed-flight speed-asymmetry derivative $Z=\dot z$ is a smooth function
of $(t,z,T)$, and along any fixed flight the second variation $\Gamma(t,z,T)$ satisfies
\[
  \Gamma_t+Z\Gamma_z+\left(\frac{T}{2z}-B\right)\Gamma_T=\frac{\Gamma}{z}+C.
\]
Smoothness up to the affine boundary allows us to differentiate this identity with respect to $z$ at fixed
$(t,T)$ throughout the domain. Evaluating at any point where $\Gamma_z=0$ and multiplying by $z^2$ yields
\begin{equation}\label{quart:zero}
  z^2\frac{\dd}{\dd t}\Gamma_z=F-G+\left(\frac{T}{2}+A\right)\Gamma_T,
\end{equation}
where $\frac{\dd}{\dd t}=\partial_t+Z\partial_z+(T/(2z)-B)\partial_T$ is the derivative along the fixed flight.

In section coordinates $W=1+ax+cx^2$, we have $G_c=\Gamma_z z_c+\Gamma_T T_c$ at fixed $(t,a)$.
At the proposed zero of $\Gamma_z$ we have $\Gamma_T=G_c/T_c$ since $T_c<0$ (Lemma~\ref{quart:variation}).
Moreover, $T/2+A>0$ by~\eqref{flight:qbracket} in Lemma~\ref{flight:affine}.
Applying Lemma~\ref{quart:variation} together with $G=T^2 X-TN$, the right-hand side of~\eqref{quart:zero} is
bounded below by
\[
  F-(T^2 X-TN)+\left(\frac{T}{2}+A\right)2TX=F+TN+2ATX.
\]
We consider four exhaustive cases:
\begin{itemize}
  \item \emph{Case $A<0$:} Substituting the upper bound~\eqref{quart:upper}, rewritten as $TX\le T/(2z)+N-J$,
  into $2ATX$ yields
  \[
    F+TN+2ATX\ge F+T\left(\frac{A}{z}+N\right)+2A(N-J)>0
  \]
  by the second inequality of~\eqref{quart:alg}.
  \item \emph{Case $A\ge 0$ and $X\ge 0$:} The first inequality of~\eqref{quart:alg} directly gives $F+TN+2ATX\ge
  F+TN>0$. (Notice that every affine flight has $X=d_0>0$ by Lemma~\ref{quart:variation},
  so these first two cases cover the entire affine boundary.)
  \item \emph{Case $0\le A\le T/6$ and $X<0$ (positive curvature):} Using the stronger branch $-TX/2$
  of~\eqref{quart:ratio} gives
  \[
    z^2\frac{\dd}{\dd t}\Gamma_z>F+TN+2ATX+\left(\frac{T}{2}+A\right)\left(-\frac{TX}{2}\right)
    =F+TN+T\left(\frac{3A}{2}-\frac{T}{4}\right)X>0,
  \]
  since $3A/2-T/4\le 0$, $X<0$, and $F+TN>0$.
  \item \emph{Case $A>T/6$ and $X<0$ (positive curvature):} Set $b_2=(1-f^{-2})/(rD_u)>0$ and use the third
  branch $Tb_2$ of~\eqref{quart:ratio}:
  \[
    z^2\frac{\dd}{\dd t}\Gamma_z>F+TN+2ATX+\left(\frac{T}{2}+A\right)Tb_2
    =F+TN+2AT\left(X+\frac{b_2}{2}\right)+\frac{T^2 b_2}{2}>0,
  \]
  by Lemma~\ref{quart:impulse} and~\eqref{quart:alg}.
\end{itemize}
Thus $\frac{\dd}{\dd t}\Gamma_z>0$ at every zero of $\Gamma_z$ along the fixed flight.
Since $\Gamma_z>0$ for all sufficiently small partial durations by Lemma~\ref{quart:lower},
there can be no first positive zero. Hence $\Gamma_z>0$.
\end{proof}

\subsection{Matching from opposite ends}\label{quart:finish}

We are now ready to state and prove the main theorem of this section.

\begin{theorem}[Small interior slope]\label{quart:sign}
For $j\in\{i,e\}$, launch $x_{ss}+x_s+W_j(x)=0$ from height zero at the same positive speed $p$.
Suppose each flight has an ordinary turn at $x=h_j>0$ and returns to height zero with nonzero speed.
Assume each force $W_j$ is analytic on $(0,h_j)$, extends analytically across $h_j$ and is
meromorphic in $\sqrt{x}$ at $x=0$, with simple poles of opposite signs in $\sqrt{x}$, positive for $W_e$.
On $0<x\le h_e$ assume
\[
  W_e>0,\qquad W_e'<\mu<\frac{1}{4},\qquad W_e''>0,\qquad W_e'''<0.
\]
Assume there exist heights $0<b_0<\theta<h_i$ such that $W_i'\ge\mu$ on $(0,b_0]$, $W_i'(b_0)=\mu$,
$W_i'$ decreases strictly on $[b_0,\theta]$ to its minimum at $\theta$, $W_i'',W_i'''>0$ on $(\theta,h_i]$,
and $W_i'(h_i)\le\tfrac{1}{4}$. Let $M_j(y)$ denote the returned kinetic energy for launch energy $y$ near
$p^2/2$. If at $y=p^2/2$
\[
  M_e=M_i,\qquad M_e'=M_i',\qquad M_e''=M_i'',
\]
then $\mathcal D_{ei}'''<0$ there, where $\mathcal D_{ei}=M_e-M_i$.
\end{theorem}

\begin{proof}
By Lemmas~\ref{flight:energy} and~\ref{flight:regular}, $M_j'=e^{-t_j}$ holds down to the poles,
so the match yields a common full duration $t_0>0$, common launch and return speeds $p>n>0$ (by strict energy
loss), and continuous limits of $z_j,T_j,G_j$ on $[0,t_0]$. The derivative hypotheses imply the line test and
order conclusions of Lemma~\ref{flight:orders}; combining with Lemma~\ref{flight:affine} (using the constant
upper bound $W_e'(h_e)<\mu$) gives
\[
  0<T_i<T_e\quad(0<t<t_0),\qquad
  T_i(t_0)=T_e(t_0)>0,\qquad
  z_i(t_0)=z_e(t_0)<z_\mu(t_0).
\]
By~\eqref{flight:third}, $\mathcal D_{ei}'''<0$ at $y=p^2/2$ is equivalent to $G_i(t_0)<G_e(t_0)$.

\proofstep{1}{Initial quadratic fit near the turn}
For any analytic force at an ordinary turn, the regularized data
\[
  \frac{z-t/6}{t^3},\qquad \frac{T+16tz-10t^2/3+t^4/108}{t^6}
\]
extend analytically in $s=t^2$ at $s=0$. By~\eqref{quart:expansion}, their limits at $t=0$ depend only on
$(\lambda,\eta)$, with lower-triangular Jacobian having diagonal entries $(\tfrac{1}{180},-\tfrac{1}{315})$.
Applying the analytic implicit function theorem at $t^2=0$ to equality of these two regularized data between the
tested flight and the quadratic family produces fitted turn parameters $(\Lambda,\eta_c)=(\lambda,\eta)+O(t^2)$,
analytic in $t^2$.

To determine the sign of $\Lambda-\lambda$ when $\lambda=\tfrac{1}{4}$ (and the initial sign of $G-\Gamma$),
put $\zeta=W(h)^2 W'''(h)$. We claim that
\[
  \Lambda-\lambda=-\frac{\zeta}{2688}t^4+O(t^6),\qquad
  G-\Gamma=-\frac{\zeta}{2835}t^9+O(t^{11}).
\]
Indeed, normalize the turn force to $W(h)=1$ and compare the tested force with its Taylor quadratic $1+\lambda
\xi+\tfrac{1}{2}\eta \xi^2$. The omitted force is $\tfrac{1}{6}\zeta \xi^3+O(\xi^4)=O(s^6)$ at time $s$ from rest,
so the two trajectories differ by $O(s^8)$. By the divided cut equation of Lemma~\ref{quart:lower},
the cut times at duration $t$ differ by $O(t^7)$, hence the cut heights differ by $O(t^8)$.
Since the cut height itself is $-t^2/8+O(t^4)$, the sampled force difference is
$\tfrac{1}{6}\zeta(-t^2/8)^3+O(t^8)=-\tfrac{\zeta}{3072}t^6+O(t^8)$. Integrating $\dot V=W$ with $V=t+O(t^3)$
yields a difference of $(-\tfrac{1}{3072}+\tfrac{1}{7\cdot 3072})\zeta t^5+O(t^7)=-\tfrac{\zeta}{3584}t^5+O(t^7)$
in $W/V$. By~\eqref{quart:expansion}, the $z$-difference between the tested flight and its Taylor quadratic has
the form $D_* t^7+O(t^9)$; substituting into $\dot z=(1-z^2)/2-2zW/V$ gives $7D_*=-2D_*+\zeta/(3\cdot 3584)$,
whence $D_*=\zeta/96768$.

Now vary the turn parameters from the Taylor quadratic $(\lambda,\eta)$ to the fitted quadratic
$(\Lambda,\eta_c)$. Matching $z$ in~\eqref{quart:expansion} already forces $\Lambda-\lambda=O(t^4)$, so we write
\[
  \Lambda-\lambda=180a_* t^4+O(t^6),\qquad \eta_c-\eta=-3360b_* t^2+O(t^4),
\]
so that their respective contributions to the $t^7$-coefficient of $z$ are $a_*$ and $b_*$.
Applying the leading response multipliers $-16/(j-2)$ (for $T$) and $32/(j-4)$ (for $G$) from the proof of
Lemma~\ref{quart:lower} with $j=3,5,7$---using the uniform remainder bounds over compact parameter sets to
integrate along the segment from $(\lambda,\eta)$ to $(\Lambda,\eta_c)$---we match the coefficients of $t^7$ in
$z$ and of $t^8$ in $T$ to obtain
\[
  a_*+b_*=D_*,\qquad a_*+\frac{b_*}{3}=\frac{D_*}{5}.
\]
Solving gives $a_*=-D_*/5=-\zeta/483840$ (hence $\Lambda-\lambda=-\tfrac{\zeta}{2688}t^4+O(t^6)$) and
$b_*=6D_*/5$, so the $t^9$-coefficient of $G-\Gamma$ is $32(D_*/3+a_*-b_*)=-\zeta/2835$.

Because $\eta_i,\eta_e>0$, both short fits have strictly positive curvature ($\eta_c>0$). Furthermore,
$\zeta_i>0$ ensures $\Lambda_i<\tfrac{1}{4}$ even if $W_i'(h_i)=\tfrac{1}{4}$,
while $\Lambda_e<\tfrac{1}{4}$ follows directly from $W_e'(h_e)<\mu<\tfrac{1}{4}$.

\proofstep{2}{Direction of fitting}
Freeze a fitted convex quadratic $c$ at an open partial duration $t\in(0,t_0)$.
For either ordered pair $(1,2)=(e,c)$ or $(1,2)=(c,i)$, we claim that
\begin{equation}\label{quart:gap}
  \dot z_2(t)-\dot z_1(t)>0
\end{equation}
whenever $\lambda_c\le\tfrac{1}{4}$, where both dots denote fixed-flight derivatives.

First, every positive component of $d=z_2-z_1$ ending in equality must start at zero. Indeed,
along any positive-slope dilation line, $W_2'-W_1'$ is strictly convex for $(e,c)$ (as $W_e'''<0$),
and for $(c,i)$ it strictly decreases on $[b_0,\theta]$ and is strictly convex on $[\theta,h_i]$.
Since $T_1>0$ by $\lambda_1\le\tfrac{1}{4}$, Lemma~\ref{flight:component}(b) applies to $(e,c)$ directly,
and its restricted form (on $x_i\ge b_0$) applies to $(c,i)$ because $W_i'\ge\mu$ on $(0,b_0]$ and
$z_i(t_0)<z_\mu(t_0)$.

At the fit time $t$, both $d(t)=0$ and $U(t)=T_2(t)-T_1(t)=0$. The bracket in~\eqref{quart:difference} is
strictly positive on $(0,t)$ because flight~$1$ has slopes at most $\tfrac{1}{4}$. If $d\equiv 0$ on $[0,t]$,
then the two forces would be dilations of one another as in Proposition~\ref{quart:surface},
impossible since one is quadratic and the other has nonzero third derivative at the turn.
Hence $d$ takes both strict signs on $(0,t)$ by~\eqref{quart:difference}. By the component property,
the positive sign comes first. By analyticity, $d<0$ immediately to the left of $t$, giving $\dot d(t)\ge 0$.

Suppose for contradiction that $\dot d(t)=0$. Dilate the two flights to equal $V$ at their sections at time $t$;
then their speeds agree, and their section forces agree by~\eqref{quart:transport}.
We claim that $W_2'-W_1'>0$ at that section. In the pair $(c,i)$ when $x_i(t)\le b_0$,
if $W_i'\le W_c'$ at the section then $W_c'\ge W_i'\ge\mu$ at the section and at all higher (earlier) points of
flight~$c$ by convexity; comparison from the turn gives $z_c(t)\ge z_\mu(t)$ and $b_c(t)\le b_\mu(t)$ for the
companion variable $b$ of Lemma~\ref{flight:response}. Since the speeds and forces match at $t$,
$z_i(t)=z_c(t)\ge z_\mu(t)$ and $b_i(t)=b_c(t)\le b_\mu(t)$; as $W_i'\ge\mu$ for all later partial durations
$[t,t_0]$, forward cooperation would force $z_i(t_0)\ge z_\mu(t_0)$, a contradiction.
In all other cases (either $(e,c)$, or $(c,i)$ with $x_i(t)>b_0$), a nonpositive slope difference $W_2'-W_1'\le
0$ at the section can be followed toward the turns only by a single weak sign of $W_2-W_1$ or a single upward
switch from negative to positive, by convexity of the slope difference (preceded for $(c,i)$ by strict decrease
up to $\theta$ if $x_i(t)<\theta$). Since the profiles are distinct, $T_1(t)>0$, and $W_1$ is convex,
Lemma~\ref{flight:component}(a) rules out both possibilities. Thus $W_2'-W_1'>0$ at time $t$.

Differentiating the $z$-equation and using $(W/V)^{\displaystyle\cdot}=-W'(1-z^2)/4-(W/V)^2$ at the matching
point (where $z_1=z_2=z$ and $W_1/V_1=W_2/V_2$) gives
\[
  \ddot d(t)=\frac{1}{2}z(1-z^2)(W_2'-W_1')>0,
\]
so $d(t-\varepsilon)=\frac12\varepsilon^2\ddot d(t)+o(\varepsilon^2)>0$ for small $\varepsilon>0$.
This contradicts the negative sign to the left of $t$ and proves~\eqref{quart:gap}.

\proofstep{3}{Excluding affine fits}
Suppose an affine flight of slope $\lambda\le\tfrac{1}{4}$ satisfies $T_\lambda(t)\le T_e(t)$ at some
$t\in(0,t_0]$. We claim that $z_e<z_\lambda$ at $t$ and throughout $[t,t_0]$. Indeed,
$W_e'$ decreases strictly in partial time (since $W_e''>0$). If $W_e'(h_e)\le\lambda$,
forward comparison gives $z_e<z_\lambda$ for every $0<t<t_0$. If $z_e$ starts above $z_\lambda$,
its first equality can occur only after $W_e'<\lambda$, and at that equality the companion order preserves
$z_e<z_\lambda$ strictly thereafter by forward cooperation (Lemma~\ref{flight:switch}). Conversely,
if $z_e\ge z_\lambda$ on $[0,t]$, then~\eqref{quart:difference} would yield $T_e(t)<T_\lambda(t)$ (since $W_e$ is
not affine), a contradiction. Strictness at $t_0$ persists because the positive pole of $W_e$ forces $\dot
z_e\to-\infty$ (or directly by persistence in Lemma~\ref{flight:response}).

In particular, the exterior fit cannot be affine at any $t\in(0,t_0]$.
Nor can the interior fit be affine at any $t\in(0,t_0)$: if an affine slope $\lambda\le\tfrac{1}{4}$ matched
$(z_i(t),T_i(t))$, then $T_\lambda(t)=T_i(t)<T_e(t)$, so the preceding paragraph would give
$z_i(t_0)=z_e(t_0)<z_\lambda(t_0)$. Yet~\eqref{quart:gap} gives $\dot z_i(t)>\dot z_\lambda(t)$,
initiating a positive component of $z_i-z_\lambda$ at $t>0$ that must end in equality before $t_0$.
Applying Lemma~\ref{flight:component}(b) with flight~$1$ affine of slope $\lambda$ and flight~$2$ interior (using
the restricted line test via $z_i(t_0)<z_\mu(t_0)$) forces this component to begin at zero, a contradiction.

\proofstep{4}{Continuation and comparison}
Along any moving quadratic fit, Lemma~\ref{flight:surface} yields
\begin{equation}\label{quart:transfer}
  \frac{\dd\Lambda}{\dd t}=\Lambda_z(\dot z-\dot z_c),\qquad
  \frac{\dd}{\dd t}(G-\Gamma)-\frac{G-\Gamma}{z}=\Gamma_z(\dot z_c-\dot z),
\end{equation}
where $z,G$ belong to the tested flight and $\dot z_c$ is evaluated on the frozen fitted quadratic.

Starting from the short interior fit of Step~1 (which lies in $\eta_c>0$, $\Lambda<\tfrac{1}{4}$),
Lemma~\ref{quart:lower} and~\eqref{quart:gap} give $\frac{\dd\Lambda_i}{\dd t}<0$,
so $\Lambda_i$ strictly decreases along the continuation. On any compact subinterval of $(0,t_0]$,
$z_i$ is bounded away from zero. At the maximal right endpoint $t_*\in(0,t_0]$ of continuation,
the compactness assertion in Proposition~\ref{quart:surface} gives a regular subsequential limit along
every sequence tending to $t_*$. All such limits fit $(t_*,z_i(t_*),T_i(t_*))$ by continuity.
Global uniqueness in the same proposition identifies them, so the fit converges. By Step~3, the limit is nonaffine ($\eta_c>0$),
also when $t_*=t_0$ since then it fits the exterior data. By monotonicity it has $\Lambda_i(t_*)<\tfrac{1}{4}$.
If $t_*<t_0$, the smooth local inverse of Proposition~\ref{quart:surface} extends the fit past $t_*$.
Hence the interior fit continues all the way to $t_0$, where its limiting parameters lie in the open domain
$\eta_c>0$, $\Lambda<\tfrac{1}{4}$.

Since $(t_0,z_e(t_0),T_e(t_0))=(t_0,z_i(t_0),T_i(t_0))$, this terminal quadratic also fits the exterior flight at
$t_0$. Composing the smooth local inverse of Proposition~\ref{quart:surface} with the continuous exterior data
$(t,z_e(t),T_e(t))$ initiates the exterior fit \emph{backwards} from the pole $t_0$. At open times $t\in(0,t_0)$,
this backward fit is differentiable, and by~\eqref{quart:gap} (for $(e,c)$,
where $\dot z_e-\dot z_c<0$) and Lemma~\ref{quart:lower} ($\Lambda_z<0$), we have $\frac{\dd\Lambda_e}{\dd t}>0$,
meaning that $\Lambda_e$ strictly \emph{decreases} in the backward direction.
The same compactness and continuation argument excludes a positive left endpoint.
For every sufficiently small $t>0$, this fit and the short exterior fit of Step~1 have the same data
$(t,z_e(t),T_e(t))$ and turn slopes below $1/4$. Global uniqueness in Proposition~\ref{quart:surface}
identifies them there. This transfers the $O(t^9)$ estimate of Step~1 to the backward fit,
which is essential at the singular endpoint of the next integration.

Throughout $(0,t_0)$, both fits lie in $\Lambda<\tfrac{1}{4}$, so $\Gamma_z>0$ by
Proposition~\ref{quart:comparison}. Let $J_j(t)>0$ solve $\dot J_j/J_j=-1/z_j$ for $j\in\{i,e\}$; then $J_j(t)$
has order $t^{-6}$ as $t\downarrow 0$ and approaches a finite positive limit as $t\uparrow t_0$.
Multiplying the second equation of~\eqref{quart:transfer} by $J_j$ gives
\[
  \frac{\dd}{\dd t}\bigl[J_j(G_j-\Gamma_j)\bigr]=J_j\Gamma_z(\dot z_c-\dot z_j).
\]
By Step~1, $G_j-\Gamma_j=O(t^9)$, so $J_j(G_j-\Gamma_j)\to 0$ as $t\downarrow 0$.
By~\eqref{quart:gap} and $\Gamma_z>0$, the product $J_i(G_i-\Gamma_i)$ decreases strictly on $(0,t_0)$,
while $J_e(G_e-\Gamma_e)$ increases strictly on $(0,t_0)$. Passing to $t=t_0$,
where $\Gamma_i(t_0)=\Gamma_e(t_0)=:\Gamma(t_0)$, yields
\[
  G_i(t_0)<\Gamma(t_0)<G_e(t_0).
\]
By~\eqref{flight:third}, $\mathcal D_{ei}'''<0$ at $y=p^2/2$.

\certref{cert_13_small_slope.py}{verify_turn_expansions}%
  {The normalized cubic perturbation of the force and the leading transport equations at the turn.}%
  {The arithmetic leading to $-1/2688$ and $-1/2835$ from the perturbation equations in Step~1.
  The derivation of those equations and the continuation to full duration are proved above.}
\end{proof}


\section{Force and curvature estimates on the projected orbit}\label{sec:curvature}

Here $D$ is the forward return displacement. At a contact
$D=D'=D''=0$, Proposition~\ref{proj:flights} supplies the two
flights in direction $r_+$. If the interior turn slope exceeds
$1/4$, Section~\ref{sec:jacobi} uses the estimates below to prove
$\mathcal D'''<0$ for the ordered energy difference
$\mathcal D=M_e-M_i$, and hence $D'''>0$.

We establish four groups of estimates for both the lower pair and the positive upper pair
(with~\eqref{proj:remain} in the upper case).
\begin{enumerate}
\item \emph{Exterior control} (Lemmas~\ref{curv:exterior} and~\ref{curv:incoming}):
the exterior slope satisfies $W_e'<31/128$, the returning speed obeys
$n_e/W_e<5/3$, and the modified Jacobi curvature functional~\eqref{curv:expression}
is strictly negative ($C_e<0$) on both exterior legs.
\item \emph{Interior rising-branch curvature}
(Lemmas~\ref{curv:criteria}--\ref{curv:upper} and Proposition~\ref{curv:signs}):
the implication~\eqref{curv:stat} gives $C_i>0$ under a velocity
bound that Section~\ref{sec:jacobi} establishes at stationary points
of a curvature ratio. We prove the implication on the entire rising
branch of $W_i'$ in the lower pair and up to a possible transition
\eqref{curv:transition} in the upper pair. Beyond it we use
$W_i'+\tfrac{5}{9}D_i W_i>1/4$.
\item \emph{Interior speed-ratio monotonicity} (Lemma~\ref{curv:speed}):
the ratio $n_i/p_i$ of returning to outgoing speed increases strictly with
height on $(0,h_i)$, a key input to locating the switch in Section~\ref{sec:jacobi}.
\item \emph{Earlier stationary points in the lower pair} (Lemma~\ref{curv:bump}):
if $W_i'$ admits a stationary point before its global minimum~$\theta_\mu$
while $W_e'(h_e)>2/9$, we obtain rational upper bounds on the partial
duration and the slope deficit below~$\gamma$.
\end{enumerate}
The certificate \cert{cert_14_curvature.py} checks polynomial signs
after the substitutions given below. The proofs justify the substitutions,
their ranges and the passage from these signs to the flight estimates.
The Lean proof shares the exterior bounds but uses a different division
of the rising interior branch, described after Lemma~\ref{curv:upper}.

Throughout this section we take the ordinary flights of
Proposition~\ref{proj:flights} at a contact through order two, imposing
\eqref{proj:remain} in the upper pair. In the lower pair we have $h>1$,
\eqref{proj:lres}--\eqref{proj:lclip}, and the wall inequality~\eqref{proj:wall0}.
In the upper pair $\gamma>\mu>2/9$ implies $a>2$, and~\eqref{proj:remain} gives
$\max(P/7,P/(a+4))<b<P/5$ and $q<a/(3a+2)$ (for the original saddle index~$q$).
The equal-height positions used below belong to the arcs of this disk by
Proposition~\ref{proj:flights}.

\subsection{A common force formula and exterior estimates}

Retain the position variables $Z,j,s=Z-j,s_0$ of~\eqref{proj:density}.
Write $L=|\omega_Z|$, $Y=W/(ZL)$, and $\lambda=W'$, with primes denoting
differentiation in height~$\omega$. In this section $a_{\rm l},b_{\rm l}$ denote the residues
$a,b$ of~\eqref{proj:nodeforce}. The unadorned $a,b$ in the chart dictionary belong to the positive
upper pair ($\varepsilon=1$).
\[
\begin{array}{c|cccccc}
 &\sigma & \mathsf D & H & B & S & V_1\\ \hline
\text{lower} & 1 & h-1 & h & \ell & b_1 & (1+j)a_{\rm l} b_1\\
\text{positive upper} & -1 & a+2 & p & bU & \ell & bV
\end{array}
\]
Here $\ell=(1+j)b_{\rm l}b_1$ in the lower chart. The upper force is~\eqref{proj:upperW}. Set
\[
 m=j+\sigma,\qquad N=Z+\sigma,\qquad d=H-2j,\qquad w=1-Z/j.
\]
Then $H=\mathsf D+\sigma$, $P=2\mathsf D+5\sigma=2H+3\sigma$, $s_0=\mathsf D-2j$,
$\gamma=\tfrac{1}{4}-\tfrac{1}{4P^2}$, $0<j<2\mathsf D/5$, and $0<m<P/5$.
Here $H,P,\gamma$ are chart scalars, $Q$ in the proof below is the
coefficient of $x^2$, and $Z$ is a position variable. The chart scalar
$\mathsf D$ is distinct from the forward displacement $D$.
In Lemmas~\ref{curv:identities}--\ref{curv:upper}, $q=s/Z$ and $t$ are
dimensionless position variables. We write $q_s$ for the original saddle index there.
The exterior corresponds to $Z<j$, i.e., $w>0$ ($s=-jw<0$), and the interior
to $Z>j$, i.e., $s>0$.

\begin{lemma}[Exterior estimates]\label{curv:exterior}
In the two projections of Proposition~\ref{proj:flights}, with
\eqref{proj:remain} in the upper pair, define the reference quantities
\begin{equation}\label{curv:ubase}
\begin{aligned}
 B_0&=\frac{d}{P^2 j^2}, & S_0&=\frac{H-j}{H}\,B_0,\\
 \lambda_0&=\gamma-B_0 Z^2(\mathsf D-j-Z), &
 Y_0&=\frac{wN(P-2m-dw)}{P^2},
\end{aligned}
\end{equation}
corresponding to $B=B_0$, $S=S_0$, $V_1=0$ (no orbit at those parameter values
is assumed). Put
\[
 \beta=B-B_0,\qquad \nu=S-S_0,\qquad R=\beta-\nu,\qquad
 c=HS-(H-j)B=j\beta-HR.
\]
In the lower pair $c=hb_1\delta$, and in the upper pair $c=p\Delta$; both are
strictly positive. (The reference coefficient $B_0$ can be negative in the
upper pair.)

For $s\neq 0$, the force slope and normalized force satisfy the common
identities
\begin{align}
 \gamma-\lambda
   &=Z^2\left[B(\mathsf D-j-Z)-\frac{mc}{s}
                -\frac{mV_1 N\bigl[jm+(H+m)s\bigr]}{s^3}\right],
                  \label{curv:commonlambda}\\
 \sgn(w)Y
   &=Y_0+\frac{mZ^2 N}{jw}
             \left[R-\frac{\beta jw}{m}+\frac{V_1 N}{jw}\right].
                  \label{curv:commonY}
\end{align}
In both pairs,
\begin{equation}\label{curv:smooth}
 B>B_0,\qquad
 \begin{cases}
 \gamma-W_e'>B Z^2(\mathsf D-j-Z), & Z<j,\\
 \gamma-W_i'<B Z^2(\mathsf D-j-Z), & Z>j.
 \end{cases}
\end{equation}
On the exterior $w<2/5$, $t=\lambda_0-\lambda>0$, and
\begin{align}
 \lambda_0-\frac{6}{25}&\le\left(\gamma-\frac{6}{25}\right)w^2(3-2w),
    \qquad \frac{31}{128}-\lambda_0>\frac{1}{14400}, \label{curv:margin}\\
 Y&>Y_0-wt\left[1+\left(\frac{25}{6}\right)^2 t\right]. \label{curv:Y}
\end{align}
In the upper pair we have in particular
\begin{equation}\label{curv:upcoeff}
 w<\frac{b}{p+b}<\frac{2}{7},\qquad V<\frac{K\Delta}{a},\qquad
 P^2 bU>\frac{a-1-2b}{j^2}.
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{1}{Common force formula and slope comparisons}
Let $A_s=j/m$ denote the chosen damping section ($A$ in the lower chart, $K$ in
the upper chart). The coefficients of $x^2,xy,y^2$ in the first equation of the
projected field (\eqref{proj:node} or~\eqref{proj:neg}) are
\[
 Q=1+\sigma H,\qquad \sigma,\qquad C_*=\sigma(\gamma/H-S),
\]
and the linear coefficient in~$x$ is $-\sigma(1+A_s)$. Write
$R_s(y)=\dot x|_{x=A_s/(Py)}$ on the vertical nullcline $\dot y=0$. By the
residue definitions in~\eqref{proj:nodeforce} and~\eqref{proj:upperW},
\[
 R_s(A_s)=\frac{\sigma V_1}{m^2},\qquad R_s(1)=-\frac{\sigma B}{m^2}.
\]
These two evaluations uniquely determine the remaining affine part
$e_*y+j_*$ of~$\dot x$; in particular,
\[
 e_*=(1+A_s)\!\left(\frac{Q-\sigma P}{P^2}-C_*\right)-\frac{B+V_1}{m}.
\]
Set $J=(y-1)(y-A_s)=-s/(mN^2)$ at $y=Z/N$. By the directed mechanical reduction
of Proposition~\ref{proj:flights},
\[
 W=\sigma y^{1-Q}\frac{R_s(y)}{J},\qquad
 \omega_y=-\sigma J y^{-2-Q}.
\]
Evaluating $W_y/\omega_y$ and $-W/(Z\omega_Z)$ yields \eqref{curv:commonlambda}
and~\eqref{curv:commonY}; the latter quotient equals $\sgn(w)Y$ on either side
and avoids any choice of additive constant for the height primitive.

By~\eqref{proj:lclip} and~\eqref{proj:ucap},
\begin{equation}\label{curv:w0}
 0<w<w_0,\qquad
 \begin{cases}
  w_0=\dfrac{2m}{P+2j}\le\dfrac{2P}{7P-10}\le\dfrac{2}{5} & \text{(lower)},\\[8pt]
  w_0=\dfrac{m}{H+m}=\dfrac{b}{p+b}<\dfrac{2}{7} & \text{(upper)},
 \end{cases}
\end{equation}
where the lower-chart estimate uses $j<2(h-1)/5=(P-5)/5$ and $P>5$, and the
upper-chart estimate uses $b<P/5<2p/5$. In the upper pair the point~$n$ of
Lemma~\ref{proj:upper} lies in the projection of the orbit, so $n-K<K/a$ by
\eqref{proj:ucap}, giving $V<K\Delta/a$. In both pairs $w<m/(H+m)$, which is
equivalent to $jm+(H+m)s>0$ on the exterior; since $H+m>2j$, this also gives
$N>jw$ on the exterior. Together with $c>0$ and $V_1>0$, this establishes the
two slope inequalities in~\eqref{curv:smooth}.

\proofstep{2}{Coefficient comparison via the angular wall}
We establish that there exists $k_0>0$ in each pair such that
\begin{align}
 P^2\nu&=\frac{P-3m}{j}\,k_0+Hk_0^2,\qquad R+V_1>-\frac{jk_0^2}{P^2},
   \label{curv:wall}\\
 V_1&<\frac{\rho c}{H},\qquad \frac{jk_0^2}{P^2}<(1-\rho)\nu
   \label{curv:wallsize}
\end{align}
for some $\rho\in(0,1)$. These inequalities imply $B>B_0$ directly: since
$c=H\nu-(H-j)\beta$ and $R=\beta-\nu$, combining \eqref{curv:wall}
and~\eqref{curv:wallsize} yields
\[
 0<R+V_1+\frac{jk_0^2}{P^2}
  <\beta-\nu+\frac{\rho}{H}\bigl[H\nu-(H-j)\beta\bigr]+(1-\rho)\nu
  =\left(1-\rho\,\frac{H-j}{H}\right)\beta,
\]
whence $\beta=B-B_0>0$. In the upper pair this is the third inequality
of~\eqref{curv:upcoeff}.

To verify~\eqref{curv:wall}, take the angular direction $r_*=-v/H$, where
\[
 v=u_N \quad\text{(lower pair)},\qquad
 v=\frac{pq}{1+(2a+1)q} \quad\text{(upper pair)},
\]
with $q$ the original saddle index. Then $HS=\gamma-v(1-v)$ and
$C_*=(1-Q)r_*^2-\sigma r_*$. Set $k_0=\sigma(Pv/H-m/j)$.
In the lower pair, $k_0>0$ by~\eqref{proj:lwall}, and the determinant
$c_*=\sigma+(2Q-1)r_*=1-(2h+1)u_N/h$ is negative as in~\eqref{proj:wall0}.
In the upper pair, put $v_0=pb/(Pj)$; since $v(1-v)=\mu>2/9$,
$v=pb_0/[P(1+b_0)]$, and $b_0<b<P/5$, we have
$1/3<v<v_0<p/(2a+4)<1/2$. Thus $k_0=P(v_0-v)/p>0$ and
$c_*=-1+(2a+1)v/p<0$.

Substituting $v=H(m/j+\sigma k_0)/P$ into $HS=\gamma-v(1-v)$ yields the first
identity of~\eqref{curv:wall}. By the strict crossing of the section proved in
Proposition~\ref{proj:flights}, the nullcline point $(1/P,A_s)$ lies in the
interior of the periodic disk (Lemma~\ref{geom:disk}). Evaluating the wall
inequality~\eqref{proj:wall} at $(1/P,A_s)$ and using the formula for~$e_*$
from Step~1 gives
\[
 0<m\bigl[c_*(r_* A_s-1/P)+\sigma(1+A_s)r_*-e_*\bigr]
   =R+V_1+\frac{jk_0^2}{P^2},
\]
proving the second inequality of~\eqref{curv:wall}.

To verify~\eqref{curv:wallsize}, in the lower pair set $\rho=2j/P\in(0,1)$.
The first bound $V_1<\rho c/H$ is $a_{\rm l}(1+j)<2j\delta/P$, which is~\eqref{proj:lres}.
For the second, the first identity of~\eqref{curv:wall} gives
$jk_0^2/P^2<(j/h)\nu$, and $j/h+2j/P<4/5<1$ since $5j<2(h-1)$.
In the upper pair, $p\nu=(v_0-v)(1-v_0-v)$; set $\rho=j/a\in(0,1)$.
The first bound of~\eqref{curv:wallsize} follows from $V<K\Delta/a$ since
$V_1=bV$ and $bK=j$. For the second, using $v>1/3$, $v_0<p/(2a+4)$, and
$j<2(a+2)/5$, we obtain
\[
 \frac{jk_0^2}{P^2\nu}=\frac{j(v_0-v)}{p(1-v_0-v)}
 <\frac{2(a+2)(a-1)}{5(a+1)(a+5)}<1-\frac{j}{a},
\]
where the last inequality reduces to $a^3+12a^2-5a-20>0$ for $a>2$.

\proofstep{3}{Force loss relative to the reference}
On the exterior ($s=-jw<0$), \eqref{curv:commonlambda} and $B>B_0$ give
$t=\lambda_0-\lambda>mZ^2c/(jw)>0$. Adding $(Nw/m)t$ to $Y-Y_0$ in
\eqref{curv:commonY} yields a quantity strictly greater than
\[
 \frac{mZ^2 N}{jw}\!\left[\left(1-\frac{Hw}{m}\right)R+\frac{V_1 N}{jw}\right].
\]
This is positive if $R\ge 0$. If $R<0$, then the bracket exceeds
$R+V_1>-jk_0^2/P^2$ by~\eqref{curv:wall} (using $N>jw$ and $Hw/m>0$).
In that case $c=j\nu-(H-j)R>j\nu$, so \eqref{curv:wall} and the lower bound
$t>mZ^2 c/(jw)>mZ^2\nu/w$ give
\[
 \frac{mZ^2 N}{jw}\,\frac{jk_0^2}{P^2}
  <\frac{Nw}{m}\,t^2\!\left[\frac{P}{(P-3m)(1-w)}\right]^2.
\]
Since $N<m$, $m<P/5$, and $w<2/5$, we have
$P/[(P-3m)(1-w)]<1/[(2/5)(3/5)]=25/6$, proving~\eqref{curv:Y}.

\proofstep{4}{Slope margin}
At fixed $w,P$ the quantity
\[
 P^2(\gamma-\lambda_0)=(1-w)^2(s_0+\sigma)(s_0+jw)
\]
decreases with~$j$. In the lower pair both factors after $(1-w)^2$ are positive
and decreasing in~$j$. In the upper pair the derivative in~$j$ of
$(s_0-1)(s_0+jw)$ is $-\bigl[2(s_0+jw)+(2-w)(s_0-1)\bigr]<0$, since
$s_0=a-2b$ and $P=2a-1>4b$. Evaluating at the boundary $j=2\mathsf D/5$ gives
$P^2(\gamma-6/25)(1-w)^2(1+2w)$, which proves the first estimate
of~\eqref{curv:margin}.

If $\gamma\le 6/25$, the first estimate gives $\lambda_0\le 6/25$.
If $\gamma>6/25$, put $\bar w=2P/(7P-10)$ in the lower pair and $\bar w=2/7$ in
the upper pair. Then $\bar w\ge w_0$, $\bar w\ge 2/7$, and
\[
 \left(\gamma-\frac{6}{25}\right)\bar w^2\le\frac{1}{1125}.
\]
Indeed, in the lower pair this is $(P^2-25)/[25(7P-10)^2]\le 1/1125$, which
reduces to $(2P-35)^2\ge 0$; in the upper pair it follows from $\gamma<1/4$
and $(1/4-6/25)(2/7)^2=4/4900<1/1125$. Since $w^2(3-2w)$ increases on $[0,1]$
and $3-2\bar w\le 3-4/7=17/7$, we conclude that
\[
 \lambda_0\le \frac{6}{25}+\frac{17}{7875}
 =\frac{31}{128}-\frac{29}{1008000}.
\]
The last estimate treats $\bar w^2$ and $3-2\bar w$ separately.
For the lower pair we can use the dependence of both factors on $P$. Put $x=\bar w-3/10\le1/10$. Since
$10\bar w/P=7\bar w-2$, we have
\[
\begin{aligned}
 400(\gamma-6/25)\bar w^2(3-2\bar w)
 &=\big[4\bar w^2-(7\bar w-2)^2\big](3-2\bar w)\\
 &=21/25+17x/10-110x^2+90x^3\\
 &\le21/25+17x/10-101x^2\\
 &\le21/25+289/40400
   =7/8-1/36-1/14544 .
\end{aligned}
\]
Since $400(31/128-6/25)=7/8$, the lower-pair margin exceeds
$1/14400$. In the upper pair, keeping $4/4900$ above gives the
still larger margin $31/128-6/25-17/(7\cdot1225)=9/43904$.
The margin for $W_e'$ exceeds that for $\lambda_0$ since $t>0$.
In particular $\tfrac14-W_e'>1/128$ in both pairs.
\certref{cert_14_curvature.py}{verify_field_core, verify_exterior_constants}
{The two chart signs, the nullcline values at $A_s$ and $1$, the angular parametrization of $S$ and $x=\bar
w-3/10\le1/10$.}
{The common force and slope, both wall identities, the square $(2P-35)^2$, the cubic in $x$,
its quadratic majorant and the rational margins. The disk supplies the strict wall sign.}
\end{proof}

\subsection{Returning speed and exterior curvature}

\begin{lemma}[Incoming exterior]\label{curv:incoming}
Let $v=\dot\omega$ be the signed speed in unit-damping time and $n=-v$ its
magnitude on the returning leg from the turn. For any positive twice
differentiable function $\mathcal U$ of height, define
\begin{equation}\label{curv:expression}
 C[\mathcal U]=\lambda-\frac{6}{25}
   -\left(W+\frac{4}{5}v\right)\frac{\mathcal U'}{\mathcal U}
   +v^2\,\frac{\mathcal U''}{\mathcal U}.
\end{equation}
Where $W''>0$, set $\mathcal U=(W'')^{-1/5}$ and write $C_i,C_e$ for the
resulting values on the interior and exterior flights, respectively.
On the incoming exterior leg, $n/W<5/3$. On both exterior legs, $\mathcal U'>0$
and $C_e<0$.
\end{lemma}

\begin{proof}
For the Jacobi operator $\mathcal J=\partial_\tau^2+\partial_\tau+\lambda$ in
elapsed time~$\tau$, the motion equation $\ddot\omega+\dot\omega+W=0$ yields
\[
 \frac{\mathcal J\bigl[e^{-2\tau/5}\mathcal U(\omega(\tau))\bigr]}
      {e^{-2\tau/5}\mathcal U(\omega(\tau))}=C[\mathcal U].
\]

\proofstep{1}{Returning speed}
The exterior force $W_e$ is positive through the turn~$h_e$ by
Lemma~\ref{geom:mechlemma} and Proposition~\ref{proj:flights}. Since
$n'=1-W/n$ in height, the ratio $r=n/W$ starts at zero at the turn and
satisfies $\dot r=1-r+\lambda r^2$ in elapsed time. At $r=5/3$, the right-hand
side equals $\frac{25}{9}(\lambda-6/25)$, which has the sign of
$\epsilon=\lambda-6/25$. Because $W_e''>0$, the exterior slope increases with
height, so we only need a bound on the initial segment of the return where
$\epsilon\ge 0$. Assume this segment is nonempty; in particular $\gamma>6/25$.

In the notation of Lemma~\ref{curv:exterior}, write
$\omega_w=H_0 w L_0(w)$ with $H_0>0$ chosen so that $L_0(0)=1$.
By~\eqref{proj:density},
\[
 L_0(w)=
 \begin{cases}
  (1-w)^{-h-3}(1-jw/m)^{h-1} & \text{(lower)},\\
  (1-w)^{a-2}(1-jw/m)^{-a-2} & \text{(upper)}.
 \end{cases}
\]
In both cases $\log L_0$ is strictly increasing and convex on $[0,w_0)$:
in the lower case $h+3>h-1>0$ and $1>j/m$; in the upper case $a+2>a-2>0$ and
$j/m>1$, so the factor with negative exponent has both the larger absolute
exponent and the larger coefficient of~$w$. We claim $\log L_0(w_0)<8/3$ at the
bound~\eqref{curv:w0}. In the lower pair,
$(1-jw_0/m)/(1-w_0)=P/(P-2)$, whence
\[
 \log L_0(w_0)\le\frac{P-5}{P-2}+4\log\frac{7+4/(P-2)}{5}
              <1+4\log\frac{7}{5}<\frac{8}{3},
\]
using decrease of the bound in $1/(P-2)$ and $P>5$. In the upper pair,
$\gamma>6/25$ forces $P>5$ and hence $a>3$; here
\[
 \log L_0(w_0)=(a+2)\log\!\left(1+\frac{1}{a}\right)+4\log\!\left(1+\frac{b}{p}\right)
              \le 1+\frac{2}{a}+4\log\frac{7a+4}{5a+5}.
\]
The right-hand side decreases for $a\ge 3$ and is at most
$5/3+4\log(5/4)<8/3$.

By convexity of $\log L_0$, we have $1\le L_0(w)\le\exp(8w/(3w_0))$ on
$[0,w_0]$. Set $T=H_0 w_0^2/2$. Integrating $\omega_w=H_0 w L_0(w)$ gives
\[
 T(w/w_0)^2\le\omega\le h_e<8T,\qquad
 2\int_0^1 u\exp(8u/3)\,\dd u<8,
\]
where the last inequality follows from $\exp(8/3)<15$ (certified by summing
through degree~$10$ and bounding the tail geometrically).

The function $(\gamma-\lambda)^{-2/3}$ is concave on $(0,h_e]$ by
Lemma~\ref{proj:valley} (the change from $\mu$ to $\gamma$ composes
$(\mu-\lambda)^{-2/3}$ with the increasing concave map $x\mapsto x[1+(\gamma-\mu)x^{3/2}]^{-2/3}$) and tends to
zero as $\omega\downarrow 0$.
Comparing with the chord from the origin gives
$\gamma-\lambda(y)\le[\gamma-\lambda(\omega)](\omega/y)^{3/2}$ for
$0<y\le\omega$. Integrating from $\omega/9$ to~$\omega$ and using $W(\omega/9)>0$,
we find on the region $\epsilon=\lambda-6/25\ge 0$ that
\[
 \frac{W(\omega)}{\omega}>\frac{8\gamma}{9}-4(\gamma-\lambda)>\frac{9}{50},
 \qquad
 \frac{W(h_e)}{W(\omega)}\le 1+\frac{h_e-\omega}{4W(\omega)}
                         \le\frac{25h_e}{18\omega}.
\]
By~\eqref{curv:margin} and $(\gamma-6/25)w_0^2\le 1/1125$, we have
$\epsilon<\min(1,\omega/T)/375$. Consequently,
\begin{align*}
 3^{3/2}\sqrt{W(h_e)}\int_{\epsilon\ge 0}
   \frac{\epsilon(\omega)}{W(\omega)^{3/2}}\,\dd\omega
 &<\sqrt{\frac{75}{2}}\,\frac{50\sqrt{8T}}{9\cdot 375}
   \int_0^{8T}\min(1,\omega/T)\,\omega^{-3/2}\,\dd\omega\\
 &=\sqrt{\frac{75}{2}}\,\frac{50}{9\cdot 375}(4\sqrt{8}-2)
 <\sqrt{\frac{200}{243}}<1,
\end{align*}
using $\sqrt{8}<3$. Put $D_{\mathrm{sp}}=W-3n/5$ and $E_{\mathrm{sp}}=W-2n/5$. From $n'=1-W/n$ we
obtain
\[
 \left(\frac{D_{\mathrm{sp}}}{E_{\mathrm{sp}}^{3/2}}\right)'
   =\epsilon\,E_{\mathrm{sp}}^{-3/2}
    \left(1-\frac{3D_{\mathrm{sp}}}{2E_{\mathrm{sp}}}\right).
\]
The region $\epsilon\ge 0$, if nonempty, is an interval ending at~$h_e$. As long
as $D_{\mathrm{sp}}\ge 0$, we have $E_{\mathrm{sp}}\ge W/3$. Integrating
backwards from~$h_e$ to a putative first zero of~$D_{\mathrm{sp}}$ in that
region, the decrease of $D_{\mathrm{sp}}/E_{\mathrm{sp}}^{3/2}$ is strictly less
than $1/\sqrt{W(h_e)}$ by the integral bound above, whereas its value at~$h_e$
is $1/\sqrt{W(h_e)}$. On the remaining interval $\epsilon<0$, a first zero going
backwards is impossible because $D_{\mathrm{sp}}'=\epsilon<0$ at any zero.
This also settles the case $\epsilon<0$ everywhere, proving $n/W<5/3$.
The same integration gives a pointwise margin on $\epsilon\ge0$,
\[
 1-\frac{3n}{5W}=\frac{D_{\mathrm{sp}}}{W}>
 \frac{1-\sqrt{200/243}}{3^{3/2}}\sqrt{\frac{W}{W(h_e)}}.
\]
On the remaining interval the elapsed-time equation gives
$\dot r\le(1-3r/5)(1-2r/5)\le 1-3r/5$. Hence $5/3-r$
stays at least its value at the start of that interval times
$e^{-3\tau/5}$ after elapsed time $\tau$ there.

\proofstep{2}{Positive integer-polynomial bounds for the three exterior profiles}
The slope deficit $\gamma-\lambda$ is a positive linear combination of three
profiles: $f_1,f_2,f_3$ of~\eqref{proj:f123} in the lower pair, and
$D_0,T,paT+jM$ of~\eqref{proj:highG} in the upper pair. (The upper combination
is positive by $V<K\Delta/a$ from~\eqref{curv:upcoeff}, and $paT+jM=N+pbT$ has
positive $Z$-derivative, where $N$ denotes the profile in~\eqref{proj:highG}.)
Hence $W''$ is the same positive combination of $g_f=f_Z/L$. For each profile
set
\[
 \mathcal U_f=g_f^{-1/5},\qquad
 d_f=ZL\,\frac{\mathcal U_f'}{\mathcal U_f},\qquad
 F_f=-ZL\,\frac{\mathcal U_f''}{\mathcal U_f'}.
\]
With $\mathcal A=Z\partial_Z=-(1-w)\partial_w$ and $G=-\mathcal A\log(ZL)$,
we have
\[
 d_f=\frac{G+\mathcal A^2 f/\mathcal A f}{5},\qquad
 F_f=G-d_f+\frac{\mathcal A d_f}{d_f},
\]
where $G=3+(1-w)/w+\mathsf D/N$. For each of the three profiles we require
\begin{equation}\label{curv:dF}
 0<d_f<\frac{2}{w},\qquad d_f<2F_f,\qquad
 3\left(\frac{6}{25}-\lambda_0\right)F_f
   +d_f\left(Y_0 F_f-\frac{3}{25}\right)>0.
\end{equation}

Number the three profiles $i=0,1,2$ in the order above and divide them by the
positive constants $j^2/(H-j),mj,jm/(HP)$ in the lower pair and $j^2,j,j/2$ in
the upper pair; call the scaled profile~$f$ (positive constant factors cancel
from $d_f,F_f$). Write $y=1-w$ and form the integer polynomials
\[
\begin{aligned}
 B_i&=w^{2i}\frac{\mathcal A f}{y^2},\qquad b_i=wN B_i,\\
 U&=b_i\!\left(G-y\,\frac{(\mathcal A f)_w}{\mathcal A f}\right)=5b_i d_f,\\
 V&=U(5b_i G-U)+5y(U b_{i,w}-b_i U_w)=5b_i U F_f,
\end{aligned}
\]
where the last identity follows by differentiating $d_f=U/(5b_i)$.
The five expressions
\[
 B_i,\quad U,\quad 10NB_i-U,\quad 2V-U^2,\quad
 500 P^2 B_i b_i U\!\left[3\left(\frac{6}{25}-\lambda_0\right)F_f
   +d_f\left(Y_0 F_f-\frac{3}{25}\right)\right]
\]
are integer polynomials in $(H,j,w)$. Positivity of $B_i$ and~$U$ justifies the
divisions by $\mathcal A f$ and~$d_f$, and the last three inequalities are
respectively $wd_f<2$, $d_f<2F_f$, and the final inequality of~\eqref{curv:dF}.

Parametrize the open admissible ranges by three positive variables $t,s,r>0$:
\[
\begin{array}{c|ccc}
 \text{lower} & h=1+t & j=\dfrac{2(h-1)s}{5(1+s)} & w=\dfrac{w_0 r}{1+r}\\[8pt]
 \text{upper} & a=2+t & b=\dfrac{P[5+(a+4)s]}{5(a+4)(1+s)} & w=\dfrac{w_0 r}{1+r}.
\end{array}
\]
(In the upper pair $b>P/(a+4)$ follows from $v_0>1/3$ in the proof of
Lemma~\ref{curv:exterior}.) For each rational substitution $p_1/p_2$ into an
axis of degree~$n$, multiplying the polynomial by $p_2^n>0$ via Horner's rule
produces a pure integer polynomial in $(t,s,r)$ without relying on any
reduced-denominator sign convention. Every resulting polynomial across all six
profiles ($i=0,1,2$ on both charts) is nonzero with strictly positive integer
coefficients on its support, establishing~\eqref{curv:dF}.

\proofstep{3}{From the profile signs to the exterior curvature}
On either exterior leg put $r=-v/W\le 5/3$ (using Step~1 on the returning leg
and $r<0$ on the outgoing leg) and $x=YF_f>0$. Then
\[
 C[\mathcal U_f]=\lambda-\frac{6}{25}-\frac{d_f}{F_f}\,x(1-4r/5+r^2 x).
\]
Completing the square gives $x(1-4r/5+r^2 x)=x-4/25+(xr-2/5)^2$.
For $x\le 6/25$ the vertex $r=2/(5x)$ lies at or above $5/3$, so the bracket is
minimized on $r\le 5/3$ at $r=5/3$, where the product equals
$25x^2/9-x/3$; the identities
\[
 \frac{25}{9}x^2-\frac{1}{3}x+\frac{1}{100}
   =\frac{25}{9}\left(x-\frac{3}{50}\right)^2,\qquad
 \frac{25}{9}x^2-\frac{1}{3}x-\frac{x-3/25}{3}
   =\frac{25}{9}\left(x-\frac{3}{25}\right)^2
\]
show that it is bounded below by both $-1/100$ and $(x-3/25)/3$.
For $x>6/25$, the unconstrained minimum is $x-4/25>(x-3/25)/3>-1/100$.
Thus, for all $r\le 5/3$ and $x>0$,
\[
 x(1-4r/5+r^2 x)\ge\max\!\left\{-\frac{1}{100},\,\frac{x-3/25}{3}\right\}.
\]

If $\lambda\le 11/50$, the first bound together with $d_f<2F_f$ yields
$C[\mathcal U_f]<11/50-6/25+2/100=0$.
If $\lambda>11/50$, then by~\eqref{curv:margin} we have
$t=\lambda_0-\lambda<31/128-11/50<23/1000$. Using~\eqref{curv:Y} and
$wd_f<2$, we obtain
\[
 d_f(Y_0-Y)<2t\!\left[1+\left(\frac{25}{6}\right)^2 t\right]<3t.
\]
Hence~\eqref{curv:dF} implies
$3(6/25-\lambda)+d_f[Y-3/(25F_f)]>0$, and the second bound gives
$C[\mathcal U_f]<0$.

Finally, average over the three profiles with weights equal to their positive
proportions in $W''=\sum c_f g_f$. Differentiating $\mathcal U=(W'')^{-1/5}$
twice gives
\[
 \frac{\mathcal U'}{\mathcal U}
   =\overline{\frac{\mathcal U_f'}{\mathcal U_f}},\qquad
 \frac{\mathcal U''}{\mathcal U}
   =\overline{\frac{\mathcal U_f''}{\mathcal U_f}}
    -6\,\overline{\left(\frac{\mathcal U_f'}{\mathcal U_f}
                       -\frac{\mathcal U'}{\mathcal U}\right)^2},
\]
where bars denote weighted means. Because the variance term is nonpositive and
each $d_f>0$, we conclude $\mathcal U'>0$. More precisely,
\[
 -C_e\ \begin{cases}
 \displaystyle\ge \frac{2-\max_f(d_f/F_f)}{100}>0,
                       &\lambda\le 11/50,\\[5pt]
 \displaystyle> \frac{29}{432}(\lambda_0-\lambda)>0,
                       &\lambda>11/50 .
 \end{cases}
\]
Indeed in the second range the lower bound for $-C[\mathcal U_f]$
exceeds $t[1-2(25/6)^2(23/1000)]/3=29t/432$ for each profile.
These margins depend on the point of the flight.
\certref{cert_14_curvature.py}{verify_exterior_constants, verify_exterior_profiles}
{The six profiles on the larger open ranges of Step~2 and the numerical bounds of Step~1.}
{The check proves the five polynomial signs for each profile and verifies the square and variance identities,
the bound on $e^{8/3}$ and the two rational estimates for speed and force loss.}
\end{proof}

\subsection{Interior derivative tests and rising-branch identities}

\begin{lemma}[Two interior tests]\label{curv:criteria}
At any height where $W_i,W_i'',W_i'''>0$, set $\lambda=W_i'$ and
\[
 D_i=\frac{W_i'''}{5W_i''},\qquad
 S_i=6-5\,\frac{W_i'' W_i''''}{(W_i''')^2}.
\]
Consider the two conditions
\begin{equation}\label{curv:stat}
 D_i v^2<W_i+\frac{3}{5}v\quad\Longrightarrow\quad C_i>0
\end{equation}
and
\begin{equation}\label{curv:late}
 \lambda+\frac{5}{9}D_i W_i>\frac{1}{4}.
\end{equation}
Condition~\eqref{curv:stat} holds for every signed velocity~$v$ if there exists
a real number $\alpha<1$ such that
\begin{equation}\label{curv:discr}
 S_i+1-\alpha>0,\qquad
 \left(\lambda-\frac{6}{25}+\alpha D_i W_i\right)(S_i+1-\alpha)
   >\frac{(1+3\alpha)^2}{100}.
\end{equation}
Condition~\eqref{curv:late} is equivalent to
$D_i W_i>\tfrac{9}{5}\max(0,1/4-\lambda)$.
\end{lemma}

\begin{proof}
For $\mathcal U=(W_i'')^{-1/5}$ we have $\mathcal U'/\mathcal U=-D_i$ and
$\mathcal U''/\mathcal U=S_i D_i^2$. Put $x=D_i v$. By~\eqref{curv:expression},
$C_i=\lambda-6/25+D_i W_i+\tfrac{4}{5}x+S_i x^2$.
Whenever $D_i v^2<W_i+\tfrac{3}{5}v$, multiplying by $D_i>0$ and $1-\alpha>0$
gives $(1-\alpha)(D_i W_i+\tfrac{3}{5}x-x^2)>0$. Subtracting this positive
quantity from $C_i$ leaves
\[
 \lambda-\frac{6}{25}+\alpha D_i W_i+\frac{1+3\alpha}{5}\,x
 +(S_i+1-\alpha)x^2,
\]
which is strictly positive for all $x\in\R$ because its leading coefficient is
positive and its discriminant is negative by~\eqref{curv:discr}. The
equivalence for~\eqref{curv:late} follows immediately from $D_i W_i>0$.
\certref{cert_14_curvature.py}{verify_pole_chain}
{The expression for $C_i$ in $x=D_i v$.}
{The check expands the difference after subtracting $(1-\alpha)(D_iW_i+3x/5-x^2)$.
The discriminant argument is given above.}
\end{proof}

\begin{lemma}[Interior force and height derivatives]\label{curv:identities}
In either projected pair of Lemma~\ref{curv:exterior} with the matched
positions of Lemma~\ref{proj:lower} or~\ref{proj:upper}, take $s=Z-j>0$ and
$q=s/Z$ (denoting the original saddle index by~$q_s$ whenever both appear).
With the chart meanings of $H,c,B$ from Lemma~\ref{curv:exterior}, the pole
sum $\mathcal R=\sum_{d=1}^3 c_d/s^d$ and the normalized force satisfy
\begin{align}
 \mathcal R&=\frac{m}{B}\left[\frac{c}{s}
                   +\frac{V_1 N\bigl[jm+(H+m)s\bigr]}{s^3}\right],
                  \label{curv:lR}\\
 Y&=-Y_0+\frac{NZ^2}{H}\bigl[\beta(H+jm/s)-B\mathcal R\bigr]
                   +\frac{m^2 V_1 N^2 Z^3}{Hs^3}. \label{curv:uR}
\end{align}
The slope is
\begin{equation}\label{curv:B}
 \lambda=\gamma+B\mathcal B,\qquad \mathcal B=Z^2(s-s_0+\mathcal R).
\end{equation}
On the rising branch, at every point where $\lambda\ge\gamma$,
\begin{equation}\label{curv:Rbnd}
 \mathcal R<\min(1,s_0/s)(s_0-j/2),\qquad
 s\mathcal R<\frac{s_0^2}{4},\qquad
 \frac{\mathcal R}{s}\le -\mathcal R_Z<1.
\end{equation}

For the derivative formulas and both rising-branch estimates, set
\[
 t=1+\frac{2(s-s_0+\mathcal R)}{Z},\qquad
 p_d=\frac{d c_d}{t s^{d+1}},\qquad
 p_*=\sum_{d=1}^3 p_d,\qquad
 \bar c=\sum_{d=1}^3 \frac{p_d}{d}.
\]
Everywhere on the rising branch we have $0<t<3$, $0<\bar c\le p_*<1$, and $t\bar c<1$; if
in addition $\lambda\ge\gamma$, then $t<3q$. Write $V_*=1/q$ and
\[
 Q_1=\sum_{d=1}^3(d+1)p_d,\qquad
 Q_2=\sum_{d=1}^3(d+1)(d+2)p_d,\qquad
 G=\frac{Z\mathcal B_{ZZ}}{\mathcal B_Z},\qquad
 G_3=\frac{Z^2\mathcal B_{ZZZ}}{\mathcal B_Z}.
\]
Then
\begin{align}
 G&=\frac{3/t+1-4p_*+V_* Q_1}{1-p_*}
  \ge G_0=\frac{3/t+1-4\bar c+2V_* \bar c}{1-\bar c},\label{curv:G}\\
 G_3&=2G-2+\frac{4V_* Q_1-V_*^2 Q_2}{1-p_*}.\notag
\end{align}
The logarithmic height-density derivatives $\widehat H=-Z(\log L)_Z$ and
$\widehat H_p=-Z^2(\log L)_{ZZ}$ are given by
\[
 M_0=4+\frac{\mathsf D}{N},\qquad \widehat H=M_0-V_*,\qquad
 \widehat H_p=-M_0-(M_0-4)\frac{Z}{N}+V_*^2.
\]
In particular,
\begin{equation}\label{curv:chain}
 f=G+\widehat H>0,\qquad D_i W_i=\frac{fY}{5},\qquad
 S_i=6-5\,\frac{G_3+3\widehat H G+2\widehat H^2+\widehat H_p}{f^2}.
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{1}{The force and equal-height comparison}
In the chart notation of Lemma~\ref{curv:exterior}, substituting $jw=-s$ and
$HR=j\beta-c$ into \eqref{curv:commonlambda}--\eqref{curv:commonY} yields
\eqref{curv:lR}, \eqref{curv:uR}, and~\eqref{curv:B}. Since $N=m+s$, expanding
$N[jm+(H+m)s]$ in powers of~$s$ shows that all three coefficients $c_d$ in
$\mathcal R=\sum_{d=1}^3 c_d/s^d$ are strictly positive. The last term of
\eqref{curv:uR} is strictly positive and is dropped when forming lower force
bounds below.

Let $X<j<Z_1$ be the equal-height pair supplied by Lemma~\ref{proj:lower}
or~\ref{proj:upper}. By~\eqref{curv:smooth}, the slope order
$\lambda_i(Z_1)\le\lambda_e(X)$ yields
\[
 Z_1^2\bigl[s_0+j-Z_1-\mathcal R(Z_1)\bigr]>X^2(s_0+j-X)>0.
\]
Rearranging gives
\[
 \mathcal R(Z_1)<\left(1-\frac{X^2}{Z_1^2}\right)
   \left[s_0+j-\frac{Z_1^2+XZ_1+X^2}{Z_1+X}\right]
  <s_0-\frac{j}{2},
\]
because $(Z_1^2+XZ_1+X^2)/(Z_1+X)\ge\tfrac{3}{4}(Z_1+X)>\tfrac{3}{2}j$ by the
equal-height position sum $X+Z_1>2j$. Setting $s_1=Z_1-j$, we also have
$\mathcal R(Z_1)<s_0-s_1$, so $s_1<s_0$ and $s_1\mathcal R(Z_1)<s_0^2/4$.
At any point~$Z$ on the rising branch where $\lambda\ge\gamma$, we have
$Z>Z_1$ since $\lambda_i(Z_1)\le\lambda_e(X)<\gamma$. Both $\mathcal R$ and $s\mathcal R$
decrease with $s$. Thus $\mathcal R(Z)<s_0-j/2$ and $s\mathcal R(Z)<s_0^2/4$.
For $s>s_0$ we also have
\[
 s\mathcal R(Z)<s_1\mathcal R(Z_1)<s_1(s_0-j/2)<s_0(s_0-j/2),
\]
giving the factor $s_0/s$ in~\eqref{curv:Rbnd}. Termwise differentiation gives
$\mathcal R/s\le-\mathcal R_Z$. Finally, $s_0-s-\mathcal R$ is strictly
concave in~$s$, positive at~$Z_1$, and nonpositive at~$Z$, so its derivative
$-1-\mathcal R_Z$ must be strictly negative at~$Z$; hence $-\mathcal R_Z<1$.

\proofstep{2}{Derivatives on the rising branch}
Since $\mathcal B_Z=Z^2(t+\mathcal R_Z)>0$ on the rising branch, we have $t>0$,
$0<\bar c\le p_*<1$, $t\bar c=\mathcal R/s$, and $tp_*=-\mathcal R_Z$. The condition
$t\ge 1$ is equivalent to $\lambda\ge\gamma$; in that case \eqref{curv:Rbnd}
yields $t=1+2(s-s_0+\mathcal R)/Z<1+2s/Z-j/Z=3q$ and $t\bar c=\mathcal R/s<1$.
When $t<1$, we still have $t\bar c<\bar c<1$. Hence $0<t<3$ everywhere on the rising
branch.

Differentiating $\mathcal B=Z^2(s-s_0+\mathcal R)$ at fixed $c_d$ gives the
identities for $G$ and~$G_3$ in~\eqref{curv:G}. For the lower bound $G\ge G_0$,
use $Q_1\ge 2p_*$ and observe that $(3/t+1-4p_*+2V_*p_*)/(1-p_*)$ increases
with~$p_*$ because $3/t-3+2V_*>0$ (since $t<3$ and $V_*>1$).
Logarithmic differentiation of~\eqref{proj:density} yields $\widehat H$ and~$\widehat H_p$.
Finally, since $W''=B\mathcal B_Z/L$ on the rising branch, applying
$L^{-1}\partial_Z$ gives $ZLW'''/W''=G+\widehat H>0$ (positive by
Lemma~\ref{proj:valley}), and a second differentiation by $L^{-1}\partial_Z$
gives~\eqref{curv:chain}.
\certref{cert_14_curvature.py}{verify_field_core, verify_pole_chain}
{The two chart formulas, the three pole powers in $\mathcal R$ and $\partial_\omega=L^{-1}\partial_Z$ on the
interior.}
{The check recovers~\eqref{curv:uR}, the logarithmic derivatives of $L$,
the identities for $G,G_3$ and the ratios in~\eqref{curv:chain}.}
\end{proof}

\subsection{The rising branch of the lower pair}

\begin{lemma}[Rising branch, lower pair]\label{curv:lower}
The discriminant condition~\eqref{curv:discr} holds throughout the rising
branch of the lower pair.
\end{lemma}

\begin{proof}
We bound the two factors in~\eqref{curv:discr}, after scaling, by polynomials in one nonnegative variable $d$.
Steps~1 and~2 establish the permitted ranges and a bound on $G_3$.
Step~3 reduces the product estimate to six polynomial signs, checked in Step~4.
We use the rising-branch variables of Lemma~\ref{curv:identities} and the
coefficient bound $P^2\ell>\ell_*=(h-2j)/j^2$ from Lemma~\ref{curv:exterior},
together with a single positive choice of~$\alpha$ valid on both sides of
$t=1$ ($\lambda=\gamma$). Write $\nu=t\bar c=\mathcal R/s$, $g=G_0+\widehat H$, and
$d=G-G_0\ge 0$. Substituting $\mathcal R=s\nu=s_0-s+(t-1)Z/2$ and $j=Z(1-q)$
into~\eqref{curv:uR} and omitting the strictly positive remainder term gives
\begin{equation}\label{curv:loforce}
 P^2 Y>Y_*+(P^2\ell-\ell_*)K,
\end{equation}
where
\[
 K=\frac{Z^2(1+Z)}{qh}\bigl[1+Z+(1-t)Zq/2\bigr],\qquad
 Y_*=\frac{(1+Z)q}{1-q}
     \left[1+h+\frac{1+s_0}{1-q}\left(1-\frac{Z\nu}{h}\right)\right].
\]

\proofstep{1}{Admissible parameter domain on both sides of $t=1$}
In the lower chart we have $j=Z(1-q)$, $s=Zq$, $s_0=s+(1-t)Z/2+s\nu$, and
$h=1+2j+s_0=1+Z[2-q+(1-t)/2+q\nu]$.
When $0<t\le 1$, the bound $5j<2(h-1)$ of~\eqref{proj:lres} rearranges to
\[
 t(1-2q\bar c)<3q.
\]
When $t>1$ (so $\lambda>\gamma$), write $t=1+2qk$ with $k>0$, so that
$s_0/s=1-k+\nu$. At the tested position~$s$, the strictly concave function
$s_0-s-\mathcal R$ equals $-ks$, while at $s_1<s$ (from Step~1 of
Lemma~\ref{curv:identities}) it is positive. Hence its secant slope from $s_1$
to~$s$ is strictly less than $-ks/(s-s_1)<-k$, and concavity forces
$-1-\mathcal R_Z<-k$. Thus $\nu=t\bar c\le tp_*=-\mathcal R_Z<1-k$, which implies
$k<1$. Moreover, $s\mathcal R<s_0^2/4$ from~\eqref{curv:Rbnd} reads
$4\nu<(1-k+\nu)^2$, so
\[
 \nu<(1-\sqrt{k})^2\le\frac{(1-k)^2}{1+3k},
\]
where the second inequality follows from
$(1-u^2)^2-(1-u)^2(1+3u^2)=2u(1-u)^3\ge 0$ at $u=\sqrt{k}\in(0,1)$.
Writing $\nu=e(1-k)^2$ with $0<e<1$, we have $s_0/s=1-k+\nu<2(1-k)$, and the
first bound of~\eqref{curv:Rbnd} gives
\[
 \frac{3-1/q}{2}-k+\nu=\frac{s_0-j/2}{s}
  >\nu\max\!\left(1,\frac{1}{2(1-k)}\right).
\]
Consequently $q>1/d_*$, where $d_*=3-2k$ for $0<k<1/2$ and
$d_*=3-2k-e(1-k)(2k-1)=3-2k-\nu(2k-1)/(1-k)$ for $1/2\le k<1$.
In particular $q>1/(3-2k)$ for all $k\in(0,1)$.

\proofstep{2}{Positivity of $K,Y_*$ and a uniform upper bound on $G_3$}
We verify $K>0$ and $Y_*>0$ everywhere on the rising branch.
If $t\le 1$, then $1-t\ge 0$ gives $K>0$, and $h\ge 1+Z(2-q)>Z>Z\nu$ gives
$Y_*>0$. If $t>1$, then $1+(1-t)q/2=1-kq^2>0$ gives $K>0$, and
$h-Z\nu=1+Z\bigl[(1-q)(5/2-\nu)+(3q-t)/2\bigr]>0$ (using $\nu<1$ and $t<3q$)
gives $Y_*>0$.

Next we show that everywhere on the rising branch (for both $t\le 1$ and
$t>1$),
\[
 G_3\le 2G-2+(4-3V_*)\,\frac{2V_* \bar c}{1-\bar c}+d.
\]
If $4-3V_*\le 0$, then $Q_2\ge 3Q_1$, $Q_1\ge 2p_*\ge 2\bar c$, and $1-p_*\le 1-\bar c$
directly yield
$(4V_* Q_1-V_*^2 Q_2)/(1-p_*)\le (4-3V_*)2V_* \bar c/(1-\bar c)\le (4-3V_*)2V_* \bar c/(1-\bar c)+d$.
If $4-3V_*>0$, then $0<4-3V_*<1$ (since $V_*>1$), and only the $p_1$ summand
of $4Q_1-V_* Q_2$ is positive, giving
$(4V_* Q_1-V_*^2 Q_2)/(1-p_*)\le (4-3V_*)2V_* p_1/(1-p_*)$. Since $p_1\le \bar c$,
\[
 2V_*\left(\frac{p_1}{1-p_*}-\frac{\bar c}{1-\bar c}\right)
  \le\frac{2V_* \bar c(p_*-\bar c)}{(1-p_*)(1-\bar c)}\le d,
\]
because subtracting $G_0$ from $G$ in~\eqref{curv:G} gives
\[
 d=\left(\frac{3}{t}-3+2V_*\right)\frac{p_*-\bar c}{(1-p_*)(1-\bar c)}
   +V_*\,\frac{Q_1-2p_*}{1-p_*},
\]
and $2V_*(1-\bar c)>3-3/t$: for $t\le 1$ we have $3-3/t\le 0<2V_*(1-\bar c)$, while for
$t=1+2qk>1$ the bound $t\bar c<1-k$ gives
\[
 2V_*(1-\bar c)-\left(3-\frac{3}{t}\right)
  >\frac{2\bigl[1+2qk-(1-k)\bigr]-6q^2 k}{qt}
  =\frac{2k(1-q)(1+3q)}{qt}>0.
\]
Multiplying by $4-3V_*\in(0,1)$ establishes the upper bound on~$G_3$.

\proofstep{3}{Reduction to six polynomial inequalities}
Choose
\[
 k_+=\max\!\left(0,\frac{t-1}{2q}\right),\qquad
 U=t+(3q-t)k_+,\qquad V=t+(3-2q)k_+,
\]
and define
\[
 \alpha=\frac{3-U}{9-U}\left(1-\frac{VZ}{4(1+Z)}\right).
\]
Since $0<U<3$ (as $t<3q<3$ when $k_+>0$) and $V$ equals either $t\in(0,1]$ or
$1+3k_+\in(1,4)$, we have $0<\alpha<1$ throughout. With $G=G_0+d$ and
$f=g+d$, define the quadratic and affine lower bounds
\[
\begin{aligned}
 I(d)&=(7-\alpha)(g+d)^2
       -5\!\left[2G-2+(4-3V_*)\frac{2V_* \bar c}{1-\bar c}+d+3\widehat H G+2\widehat H^2+\widehat H_p\right],\\
 J(d)&=\frac{P^2-25}{100}-\frac{Z^3(1-t)\ell_*}{2}
       +\frac{\alpha Y_*(g+d)}{5}.
\end{aligned}
\]
Our first strict inequality is
\[
 \frac{\alpha g K}{5}-\frac{Z^3(1-t)}{2}>0.
\]
When $t\le 1$, since $\alpha>0$, $K>0$, and $1-t\ge 0$, this forces $g>0$.
When $t>1$, we already have $g=G_0+M_0-V_*>1+M_0>5>0$, because $t<3q$ gives
$3/t-3+2V_*>3V_*-3>0$ and hence $G_0>1+3/t>1+V_*$.
Combining $\lambda=\gamma-Z^3(1-t)\ell/2$ with~\eqref{curv:loforce}
and~\eqref{curv:chain}, the coefficient of $P^2\ell-\ell_*>0$ in the lower
bound for $P^2(\lambda-6/25+\alpha D_i W_i)$ is
$\alpha(g+d)K/5-Z^3(1-t)/2\ge \alpha gK/5-Z^3(1-t)/2>0$. Using the $G_3$ bound
of Step~2 in~\eqref{curv:chain} then yields
\begin{equation}\label{curv:lobds}
 P^2\!\left(\lambda-\frac{6}{25}+\alpha D_i W_i\right)>J(d),\qquad
 f^2(S_i+1-\alpha)\ge I(d).
\end{equation}
To deduce~\eqref{curv:discr}, it suffices to verify, in addition to the control
inequality above, that $I(0)>0$, $I'(0)>0$, and that the constant, linear, and
quadratic coefficients in~$d$ of the cubic polynomial
\begin{equation}\label{curv:prod}
 J(d)I(d)-\frac{P^2(1+3\alpha)^2}{100}\,(g+d)^2
\end{equation}
are all strictly positive. Indeed, the leading coefficients $7-\alpha$ of~$I$
and $\alpha Y_*/5$ of~$J$ are strictly positive; hence $I(0),I'(0)>0$ implies
$I(d)>0$ for all $d\ge 0$, the constant coefficient test of~\eqref{curv:prod}
forces $J(0)>0$ (and hence $J(d)>0$ for all $d\ge 0$), and positivity of all
four coefficients of~\eqref{curv:prod} gives~\eqref{curv:discr}.

\proofstep{4}{Positive-orthant integer-polynomial verification}
Write $\alpha=a_{\mathrm{num}}/b_{\mathrm{den}}$ with
$b_{\mathrm{den}}=4(9-U)(1+Z)>0$, and introduce the positive scales
$\sigma=2(1+Z)qt(1-\bar c)>0$ and $L_{\mathrm{sc}}=2h(1-q)^2 t(1-\bar c)>0$.
Scaling $J(d)$ by $100 L_{\mathrm{sc}} b_{\mathrm{den}}$, $I(d)$ by
$b_{\mathrm{den}}\sigma^2$, the control expression by
$10 b_{\mathrm{den}}\sigma qh/(Z^2(1+Z))$, and using $\sigma d$ as the
polynomial variable turns all six tests into pure integer polynomials in
$(q,t,\bar c,Z)$ (for $t\le 1$) or $(q,k,\nu,Z)$ (for $t\ge 1$).

Parametrize the two regimes with $Z,x,v>0$ and $y\ge 0$ (where the closed face
$y=0$ corresponds to $t=1$ in both regimes):
\begin{itemize}
\item For $0<t\le 1$:
\[
 t=\frac{1}{1+y},\qquad \bar c=\frac{v}{1+v},\qquad
 q=\frac{t+x}{3+2t\bar c+x},
\]
which maps onto the full region $t(1-2q\bar c)<3q$, $0<\bar c<1$, $0<t\le 1$, $0<q<1$. For the actual positions at $t=1$,
we have the stronger bound $3q>1$ by Lemma~\ref{curv:identities}.
\item For $t\ge 1$:
\[
 k=\frac{y}{1+y},\qquad q=\frac{1+x}{3-2k+x},\qquad
 \nu=\frac{(1-k)^2 v}{(1+3k)(1+v)},\qquad t=1+2qk,
\]
which covers the domain of Step~1 (including $t=1$ at $y=0$, where $\bar c<1$ and
$3q>1$). Moreover, for $k\ge 1/2$ the sharper bound $1/q<d_*$ from Step~1
implies
\[
 x=\frac{3-2k-1/q}{1/q-1}>\frac{(2k-1)\nu}{2(1-k)^2}
  =\frac{(y-1)v}{2(1+4y)(1+v)}\ge\frac{(y-1)v}{8(1+4y)(1+v)},
\]
and the last lower bound also holds for $0\le y<1$ ($k<1/2$) because its
right-hand side is negative while $x>0$. The factor $1/8$ lets us use one
positive-coefficient test for $C+xL$ below on both sides of $y=1$,
including the face $y=0$.
\end{itemize}
Pulling each of the six integer polynomials back via positive-denominator
Horner expansion yields strictly positive integer coefficients on a nonempty
support, with a surviving term independent of~$y$ (certifying the face $y=0$),
for all six tests in $0<t\le 1$ and for five of the six tests in $t\ge 1$.
For the constant coefficient of~\eqref{curv:prod} in $t\ge 1$, write $p$ for the resulting polynomial and extract the
$Z$-independent terms of degrees~$0$ and~$1$ in~$x$, written $C+xL$.
The polynomial~$L$ has strictly positive integer coefficients on its nonempty
support (so $L\ge0$ even on the face $y=0$), and both the remainder $p-C-xL$ and the combination
$8(1+4y)(1+v)C+(y-1)vL$ have strictly positive integer coefficients with
surviving $y=0$ face terms. Thus $C+xL\ge C+(y-1)vL/[8(1+4y)(1+v)]>0$ by the bound on $x$.
Hence all six inequalities hold strictly throughout
the rising branch.
\certref{cert_14_curvature.py}{verify_lower_discriminant, verify_upper_identities}
{The force lower bound, the chosen $\alpha$ and both enlarged regions above, with the lower bound on $x$.}
{The six polynomial signs in each regime, including the decomposition $C+xL$ and the face $y=0$.
The program also checks the square-root inequality used to bound $\nu$.}
\end{proof}

\subsection{The rising branch of the upper pair}

\begin{lemma}[Rising branch, upper pair]\label{curv:upper}
In the positive upper pair the interior slope decreases strictly up to a unique
minimum. With $q=s/Z$, $\tau=1-2(s_0-s)/Z$, and $\vartheta=(2+5q)/7$, consider
the transition condition
\begin{equation}\label{curv:transition}
 q\ge\frac{1}{5},\qquad \tau\ge\frac{\vartheta(3-2\vartheta)}{2-\vartheta}.
\end{equation}
Once~\eqref{curv:transition} holds on the rising branch, it persists and
$W_i'>W_e'(h_e)$. Up to its first occurrence the rising branch satisfies
\eqref{curv:discr}. Everywhere~\eqref{curv:transition} holds, the rising branch
satisfies~\eqref{curv:late}.
\end{lemma}

\begin{proof}
Step~1 locates the transition relative to the minimum. For $s\le s_0$, Step~2 gives a common
force estimate. We use it for the discriminant up to the transition in Step~3 and for
\eqref{curv:late} from the transition on in Step~4. The two tests overlap at the first transition.
For $s\ge s_0$ the transition condition always holds and Step~5 proves~\eqref{curv:late} directly.

\proofstep{1}{The slope minimum and the transition}
Use the variables of Lemma~\ref{curv:identities}. By~\eqref{proj:remain},
$b>P/7$, so $a+2<7j/2-1$. The smooth part of $\mathcal B$ has strictly positive
second $Z$-derivative $6Z-2(a+2-j)>6j-2(5j/2-1)=j+2>0$, and each pole term
$Z^2/s^d$ is strictly convex on $Z>j$. Since $\mathcal B\to+\infty$ as
$Z\downarrow j$ and as $Z\to+\infty$, the slope~$\lambda_i$ decreases strictly
to a unique minimum and rises strictly thereafter.

In the variable $q=s/Z$, we have $\tau=3-2(s_0+j)(1-q)/j$, whose derivative in
$q$ equals $2(s_0+j)/j>3$ (as $s_0>j/2$). By contrast, the function
$F_*(v)=v(3-2v)/(2-v)$ satisfies $F_*'(v)=2-2/(2-v)^2\in(0,2)$ on $(0,1)$, so
$\dd F_*(\vartheta)/\dd q=\tfrac{5}{7}F_*'(\vartheta)<10/7<3$.
Thus $\tau-F_*(\vartheta)$ increases strictly with~$q$, proving persistence of
\eqref{curv:transition}.

Let $X$ be the exterior turn position. If $W_i'(\omega(Z))\le W_e'(h_e)$, comparing
smooth terms as in~\eqref{curv:Rbnd} gives $Z^2(s_0-s)>X^2(s_0-s+Z-X)$.
Dividing by $Z^2-X^2>0$ yields $s_0-s>X^2/(Z+X)$, and hence
$\tau=1-2(s_0-s)/Z<F_*(1-X/Z)$. By~\eqref{curv:upcoeff}, $X>5j/7$, so
$1-X/Z<1-\tfrac{5}{7}(1-q)=\vartheta$. Because $F_*$ is increasing,
\eqref{curv:transition} therefore implies $W_i'(\omega(Z))>W_e'(h_e)$.
To place the transition after the slope minimum we need the equal-height
pair $X_1<j<Z_1$ of the actual periodic orbit (Lemma~\ref{proj:upper}).
At its common height $\omega_1$,
\[
 W_i'(\theta_\mu)\le W_i'(\omega_1)\le W_e'(\omega_1)\le W_e'(h_e).
\]
The last inequality uses $\omega_1\le h_e$ and $W_e''>0$. Hence
\eqref{curv:transition} cannot hold at the minimum.
In fact, at and after the transition, $s_0-s\le X_0^2/(Z+X_0)$
for $X_0=5j/7$. Hence~\eqref{curv:smooth} gives the pointwise margin
\[
 W_i'(\omega(Z))-W_e'(h_e)>
 B(Z^2-X^2)\left[\frac{X^2}{Z+X}-\frac{X_0^2}{Z+X_0}\right]>0
\]
since $X>X_0$ and $x^2/(Z+x)$ increases with $x>0$.

\proofstep{2}{Force estimate and reduction on $s\le s_0$}
Set $T=P^2 bU$, $T_0=(s_0-1)/j^2$, and $u=s/j$. Since $q_s<a/(3a+2)$ by
\eqref{proj:remain}, the angular parameter $v=pq_s/[1+(2a+1)q_s]$ satisfies
$v<a/(2p)<1/2$, whence
\[
 P^2 p\ell=P^2\bigl[\gamma-v(1-v)\bigr]
  >P^2\!\left[\gamma-\frac{a}{2p}\left(1-\frac{a}{2p}\right)\right]
  =\frac{3a(a-2)}{4p^2}.
\]
We have $T>T_0$ by~\eqref{curv:upcoeff}, and
\begin{equation}\label{curv:T1}
 T>T_1=\frac{3a(a-2)b}{4p^2\bigl[b(a-b)+s^2\bigr]}.
\end{equation}
Indeed, $p\ell=b(a-b)U+p\Delta<U[b(a-b)+s\mathcal R]$ by~\eqref{curv:lR}, and
$\mathcal R/s=t\bar c<1$ on the rising branch. Equation~\eqref{curv:uR} (dropping
its positive remainder) now reads
\begin{align}
 Y_{\rm u}&=uz\bigl[P-2b+(s_0-1)u\bigr],\qquad z=Z-1,\notag\\
 P^2 Y&>Y_{\rm u}+(T-T_0)\frac{zZ^2}{p}\left(p+\frac{jb}{s}\right)
         -\frac{TzZ^2}{p}\,\mathcal R, \label{curv:upforce}
\end{align}
where $Y_{\rm u}=-P^2Y_0$ and $Y_0$ is the reference quantity of~\eqref{curv:ubase}.

Assume now $s\le s_0$, so $\tau\le 1$. Because $b>P/7$, we have
$s_0=a-2b<(3b+1)/2$, which yields $\tau>5q-2+2/Z$ and hence $q<3/5$.
Since $\tau=t(1-2q\bar c)$, we have $\tau>0$ for $q\le 1/2$, while $\tau>5q-2>0$ for
$q>1/2$. Set $k=\tau/q$; then $0<k<3$ (by $s_0>j/2$) and $qk\le 1$.
Since $V_*=1/q>5/3>4/3$ and $Q_2\ge 3Q_1$, equation~\eqref{curv:G} gives
$G_3\le 2G-2$, and we also have
\[
 f\ge 1+M_0+
 \begin{cases}
  (3/k-1)/q, & q\le 4/7,\\
  0, & q>4/7.
 \end{cases}
\]
Indeed, $G_0-1-3/\tau=\bar c\bigl[3(1-2q)/\tau+2/q-3\bigr]/(1-\bar c)$ is nonnegative
for $q\le 1/2$; for $1/2<q\le 4/7$ use $\tau>5q-2$ and $19-21q-4/q\ge 0$; for
$q>4/7$ use $G\ge 1+3/t$ and $t<3q$ (which holds automatically if $t<1$ and by
Lemma~\ref{curv:identities} if $t\ge 1$).

Recover all geometric sizes from the three independent variables $(j,q,k)$ via
$u=q/(1-q)$, $\psi=(3-k)u$, $s=ju$, $s_0=j(1+\psi)/2$, and $a=s_0+2b$ (with
$b=j-1$). For any $\alpha\in(0,1/2]$ and any $0<g\le f$ satisfying
$\alpha gz\le 5p$, define
\begin{align}
 E&=\frac{(a-3)(a+2)}{25}-T_0 Z^2(s_0-s),\notag\\
 N&=\frac{\alpha gz}{5p}\bigl[pq+(1-q)b\bigr]-\frac{qZ(1-qk)}{2},\notag\\
 A&=\frac{E+\alpha g Y_{\rm u}/5+\beta Z^2 N/q}{P^2},\qquad
    \beta\le\max(0,-T_0,T_1-T_0).\label{curv:upperA}
\end{align}
Combining~\eqref{curv:B} with~\eqref{curv:upforce} and $s-s_0=-Z(1-qk)/2$
gives
\[
 P^2\!\left(\lambda-\frac{6}{25}+\frac{\alpha gY}{5}\right)
  >E+\frac{\alpha g Y_{\rm u}}{5}+(T-T_0)\frac{Z^2 N}{q}
   +TZ^2\mathcal R\!\left(1-\frac{\alpha gz}{5p}\right).
\]
Since the last term is nonnegative and $T-T_0>\beta$, the sign $N>0$ implies
$\lambda-6/25+\alpha gY/5>A$. When $\alpha\le 1/2<5/9$, the further inequality
$A>1/100$ directly implies~\eqref{curv:late}.

For~\eqref{curv:discr}, set $\xi=f/g-1\ge 0$ and pick any
$m\in\bigl[0,\alpha gY/(5q)\bigr]$. Write
\[
\begin{aligned}
 B_*&=3M_0+2,\qquad M=2M_0+2,\qquad
 C_*=M_0^2+3M_0+2+(M_0-4)\frac{Z}{z},\\
 h&=(7-\alpha)q,\qquad h_1=h+\frac{5(3-qB_*)}{2g},\\
 h_0&=h+\frac{5}{g}\!\left[3-\frac{M}{g}+q\left(\frac{C_*}{g}-B_*\right)\right],
 \qquad L_*=\frac{(1+3\alpha)^2}{100}.
\end{aligned}
\]
Substituting $G=f-\widehat H$, $\widehat H=M_0-1/q$, and $G_3\le 2G-2$ into~\eqref{curv:chain}
yields $G_3+3\widehat H G+2\widehat H^2+\widehat H_p\le (B_*-3/q)f-C_*+M/q$, whence
$q(1+\xi)^2(S_i+1-\alpha)\ge h_0+2h_1 \xi+h\xi^2$. Since
$(\lambda-6/25+\alpha fY/5)/q>A/q+m\xi$, proving $N>0$, $A>0$, and strict
positivity of the constant, linear, and quadratic coefficients in~$\xi$ of
\begin{equation}\label{curv:uppoly}
 \left(\frac{A}{q}+m\xi\right)(h_0+2h_1 \xi+h\xi^2)-L_*(1+\xi)^2
\end{equation}
implies $S_i+1-\alpha>0$ and~\eqref{curv:discr} (the cubic coefficient $mh$ is
nonnegative).

\proofstep{3}{The discriminant through the transition}
Consider $s\le s_0$ with either $q\le 1/5$ or $\tau\le F_*(\vartheta)$.
Then $q<4/7$, because $\tau>5q-2$ and
\[
 7(12-5q)\bigl[5q-2-F_*(\vartheta)\bigr]=-125q^2+425q-202>0
 \qquad\left(\frac{4}{7}\le q<\frac{3}{5}\right),
\]
where the quadratic increases from $2/49$ at $q=4/7$. Also $j=1+b>3/2$ follows
from $b>P/(a+4)$ and $a>2$. Set
\[
\begin{aligned}
 B_{\rm u}&=\frac{b}{j},\qquad r=1-B_{\rm u}=\frac{1}{j},\qquad v=3-k,\qquad
 l=\frac{3/k-1}{q},\qquad w=\min\!\left(q,\frac{1}{5}\right),\\
 g&=1+M_0+\frac{24l}{24+l},\qquad \alpha=\frac{1-(3B_{\rm u}-1)w}{3},\\
 \eta&=\frac{3-v}{3}\bigl[r^2+2rw(v+w)+20w^3\bigr].
\end{aligned}
\]
Then $1/3<B_{\rm u}<1$, $0<r<2/3$, $0<\alpha\le 1/3$, $g\le f$ by Step~2, and
$0<\eta<193/225<1$ (using $(3-v)/3<1$ and $v(3-v)/3\le 3/4$). Choose
\[
 \beta=\max\!\bigl(0,\eta(T_1-T_0)\bigr),\qquad
 m=\frac{\alpha g}{5P^2 q}\!\left(Y_{\rm u}-T_0\,\frac{zZ^2 s}{p}\right).
\]
This choice of~$m$ is valid for all $j>3/2$, because the right-hand side of
\eqref{curv:upforce} exceeds the parenthesis by
\[
 \frac{zZ^2}{p}\!\left[(T-T_0)\!\left(p-s+\frac{jb}{s}\right)
   +T(s-\mathcal R)\right]>0,
\]
using $s\le s_0<p$ and $\mathcal R<s$.

We test eight strict inequalities: positivity of $5p-\alpha gz$, $N$, $m$,
$h_0$, $h_1$, the linear and quadratic coefficients of~\eqref{curv:uppoly}
evaluated at $\beta=0$, and the constant coefficient of~\eqref{curv:uppoly}
evaluated at $\beta=\eta(T_1-T_0)$. Because $N,h_0,h_1,h>0$, all three
coefficients of~\eqref{curv:uppoly} increase with~$\beta$, so all eight signs
hold simultaneously at $\beta=\max(0,\eta(T_1-T_0))$, and the constant test
forces $A>0$, proving~\eqref{curv:discr}.
In particular, at the chosen $\beta$ the excess of the product
in~\eqref{curv:discr} over $L_*$ is greater than
\[
  \frac{A h_0/q-L_*}{(1+\xi)^2}>0 .
\]
This follows by retaining just the constant term of~\eqref{curv:uppoly}.

Parametrize the two halves $0<u\le 1/4$ and $1/4\le u<4/3$ (as $q<4/7$ gives
$u<4/3$) with $x,y,z'\ge 0$, $B_{\rm u}=(1+3x)/(3+3x)$, and $v=3ql/(1+ql)$ via
\[
\begin{array}{c|cc}
 0<u\le 1/4 & u=\dfrac{1}{4+4y} & l=z'\\[8pt]
 1/4\le u<4/3 & u=\dfrac{1+4y}{4+3y} & ql=\dfrac{12(4u-1)+z'}{5(2+7u)}.
\end{array}
\]
The lower bound on~$ql$ for $u>1/4$ follows from $\tau\le F_*(\vartheta)$:
\[
 ql=\frac{3q}{\tau}-1
   \ge\frac{98u^2+119u-34}{(2+7u)(17+7u)}
   >\frac{12(4u-1)}{5(2+7u)},
\]
since $154u^2-137u+34>0$ (discriminant $137^2-4\cdot 154\cdot 34<0$). At
$u=1/4$, both charts cover all $l\ge 0$. The coefficient tests use this enlarged region
without imposing $a>2$, $P/7<b<P/5$ or $s\le s_0$ as separate constraints.
We used those hypotheses in reducing the orbit estimate to the tests.
Clearing positive denominators and applying Horner pullbacks in $(x,y,z')$ yields sixteen
integer polynomials, every one of which has strictly positive integer
coefficients on its support and a strictly positive constant term (certifying
all simultaneous lower faces).

\proofstep{4}{Beyond the transition with $s\le s_0$}
Here $q\ge 1/5$, so $u\ge 1/4$. Put $V=(s_0-s)/j\ge 0$. Since
$\tau=1-2V/(1+u)$, the transition condition~\eqref{curv:transition} yields
\[
 0\le V\le\frac{25}{84+49u}<\frac{1}{3}.
\]
Take $\alpha=1/2$, $\beta=0$, and $g=1+M_0$ in~\eqref{curv:upperA}. Then
\[
\begin{aligned}
 H_*&=\frac{gz}{j}=7+6u+V-\frac{5}{j}\ge\frac{31}{6},\\
 \frac{7p-gz}{j}&=5(V+1)+\frac{p-1}{j}>0,\qquad
 \frac{N}{qj}=\frac{H_*}{10}\!\left(1+\frac{b}{pu}\right)-V>0,
\end{aligned}
\]
so $\alpha gz<5p$ and $N>0$. Setting $u=1/4+x$, $V=y/[3(1+y)]$, and
$1/j=2/3-z'$ with $x,y\ge 0$ and $0\le z'<2/3$, the polynomial
\[
 28800(1+y)^2\!\left[10\left(\frac{P}{j}\right)^2\!\left(A-\frac{3}{250}\right)
   -H_* u\left(\frac{2s_0}{j}-1\right)\right]
\]
expands into $36$ strictly positive integer terms with constant term~$541$.
To infer $A>3/250$ we need the sign of the subtracted term.
Here $2s_0-j=P-5b>0$ by~\eqref{proj:remain}, and $H_*u>0$.
Thus the left side of
\eqref{curv:late} exceeds $1/4$ by more than
$3/250-1/100=1/500$.

\proofstep{5}{Beyond the transition with $s\ge s_0$}
Here $q>1/3$, $\tau\ge 1$, $\lambda>\gamma$, and~\eqref{curv:transition} holds.
By Lemma~\ref{curv:identities}, $t<3q$, so~\eqref{curv:G} gives $f>1+M_0>5$.
Regrouping the right-hand side of~\eqref{curv:upforce} yields
\[
 P^2 Y>\frac{zs(P-2b)}{j}
  +z(T-T_0)\!\left[Z^2\!\left(1+\frac{jb}{ps}\right)-s^2\right]
  +zT\!\left(s^2-\frac{Z^2\mathcal R}{p}\right).
\]
Both brackets are strictly positive for either sign of~$T_0$: the first since
$Z>s$, and the second since $4s\mathcal R<s_0^2$ by~\eqref{curv:Rbnd},
$s^3/Z^2$ increases in~$s$, and at $s=s_0$ we have
\[
 4ps_0-(j+s_0)^2=3s_0^2-4s_0+j(6s_0-j)>0,
\]
because $6j-4>5>0$ makes $3s_0^2+(6j-4)s_0-j^2$ increasing in~$s_0$, and at
$s_0=j/2$ it equals $j(11j/4-2)>0$ for $j>3/2$.
Hence $P^2 Y>zs(P-2b)/j$. Using $z=Z-1>3j/2-1$, $s\ge s_0>j/2$,
$P-2b>3b=3(j-1)$, and $j>3/2$, we obtain
\[
 P^2 Y>\frac{(3j/2-1)\,3(j-1)}{2}>\frac{15}{16}.
\]
With $f>5$ and $\lambda>\gamma=1/4-1/(4P^2)$, this gives
\[
 P^2\!\left(\lambda+\frac{5}{9}D_i W_i-\frac{1}{4}\right)
  >-\frac{1}{4}+\frac{5}{9}\cdot\frac{15}{16}=\frac{13}{48}>0,
\]
proving~\eqref{curv:late} for all $s\ge s_0$.
\certref{cert_14_curvature.py}{verify_upper_identities, verify_upper_discriminant, verify_upper_late}
{The force and orbit bounds, the choices of $g,\alpha,\beta,m$, the enlarged domains of Step~3
and the separate condition $2s_0>j$ in Step~4.}
{The transition identities, the eight coefficient tests in each chart,
the polynomial with $36$ terms and constant $541$, and the regrouping and final arithmetic in Step~5.}
\end{proof}

\medskip
\noindent\textbf{Limiting margins in the upper pair.}
The strict bounds concern finite parameters. To see why two of them
can lose their margins in a limit, first evaluate the reference
profiles at the excluded boundary
\[
 q_s=\frac{a}{3a+2},\qquad b=b_0=\frac{a(2a-1)}{5a+2},
 \qquad \Delta=V=0 .
\]
Indeed $v=v_0=a/(2p)$ in Lemma~\ref{curv:exterior}, so $k_0=\nu=0$
and $c=0$ give $B=B_0$, $S=S_0$, $V_1=0$ in that lemma.
We take limits of the force formulas here, without assuming an orbit
at these coefficients.

As $a\to\infty$, $j/a\to2/5$, $P/j\to5$, and $s_0/j\to1/2$.
First fix $0<u=s/j<1/4$, so $q=u/(1+u)$.
Substituting in~\eqref{curv:ubase} and~\eqref{curv:commonY}
with the pole terms zero gives the interior limits
\[
 \lambda\longrightarrow\frac{6}{25}+\frac{u^2(3+2u)}{100},
 \qquad Y\longrightarrow\frac{u(1+u)(3+u/2)}{25}.
\]
The limiting slope increases with $u$. Here $t=\tau\to3q$,
$k\to3$, $l\to0$, and
$T=T_0=3a(a-2)/[4p^2(a-b)]>T_1$ at the reference values,
so the $\beta$ of Step~3 is zero. By~\eqref{curv:G},
$G\to1+1/q$ and $G_3=2G-2$. Thus $f$ and $g$ have the same
limit $1+M_0$ evaluated at $M_0=4+5(1-q)/2$. In this first limit
$\xi=f/g-1$ is zero, and the product excess in~\eqref{curv:discr}
equals the constant term $A h_0/q-L_*$ of~\eqref{curv:uppoly}.
Now let $u\downarrow0$. Then $\alpha\to1/3$, $g\to15/2$,
$Y/q\to3/25$ and $(\lambda-6/25)/q\to0$. Consequently
\[
  A/q\to 3/50,\qquad h_0\to 2/3,\qquad
  A h_0/q-L_*\to(3/50)(2/3)-1/25=0.
\]
The positive constants in the sixteen polynomials of Step~3 apply
after clearing denominators. They guarantee strict signs at every
finite point in the stated charts, including their closed faces.
They give no uniform lower bound for the original rational
expressions as $1/j$ or $u$ tends to zero.

On the exterior, normalize $H_0=1$ in Lemma~\ref{curv:incoming}
by scaling height and force together. In the same limit $a\to\infty$
the reference density and slope become
\[
 L_0(w)=(1-w)^{-4}\exp\!\left(\frac{5w}{2(1-w)}\right),
 \qquad \lambda(w)=\frac{6}{25}+\frac{w^2(3-2w)}{100}.
\]
The density follows from $j/m=1+1/b$ in the upper formula for $L_0$.
With $Y_0$ as in~\eqref{curv:ubase}, the reference force
$W=ZL Y_0=(1-w)w L_0(w)Y_0$ vanishes at $w=0$. Thus
$W(\omega(w))=\int_0^w\lambda(v)v L_0(v)\,\dd v$, also in the
limit by uniform convergence of the density and slope on compact
subintervals of $[0,2/7)$. Take a turn at any fixed $0<w<2/7$.
Then $6\omega/25\le W(\omega)<\omega/4$. With $w_0=2/7$,
$\log L_0$ is convex, $\log L_0(w_0)=1+4\log(7/5)<8/3$
and $\lambda-6/25\le 3w^2/100$. These give the height and
integral bounds of Lemma~\ref{curv:incoming}, Step~1, hence
$n/W<5/3$ for every $\omega>0$. In particular $|\dot\omega|=n<5\omega/12$,
so the return cannot reach zero height in finite time.
Starting at rest, $r=n/W$ satisfies
\[
 \dot r\ge 1-r+\frac{6}{25}r^2
       =(1-3r/5)(1-2r/5).
\]
It therefore increases to $5/3$ as elapsed time tends to infinity,
since the right side stays positive on every compact subinterval of
$[0,5/3)$. This limiting profile has lost the section pole.
The strict velocity bound for a regular flight uses the pointwise
margin of Lemma~\ref{curv:incoming}.

\medskip
\noindent\textbf{Comparison with the formal proof.}
Lean proves $W_e'<31/128$, $n/W_e<5/3$ and $C_e<0$,
including the profile signs, in \texttt{JacobiTest},
\texttt{JacobiIncoming}, \texttt{JacobiProfiles} and
\texttt{JacobiOuter}. On the rising interior branch
\texttt{JacobiAscending} proves~\eqref{curv:late} already where
$\lambda\ge\gamma$. Below $\gamma$ the lower pair uses a
discriminant test. In the upper pair \texttt{JacobiUpperRise} and
\texttt{JacobiUpper} divide the two tests at
\[
 s_0-s=\frac{5j-Z}{16}.
\]
The right side is a tangent lower bound for
$(5j/7)^2/(Z+5j/7)$, with equality at $Z=15j/7$.
For the projected upper flights the formal comparison requires
$b>3P/22$ and $v<a/(2p)$ with the angular $v$ of
Lemma~\ref{curv:exterior}. The proof above uses
\eqref{proj:remain}, \eqref{curv:transition} and the polynomial
tests of Step~3. In particular we use Lemma~\ref{proj:shift}
for the intermediate strip $3P/22<b\le P/7$.

We now assemble the exterior and interior estimates into the curvature
statement used directly in Section~\ref{sec:jacobi}.

\begin{proposition}[Curvature inequalities]\label{curv:signs}
On both exterior legs $W_e'<31/128$ and $C_e<0$. On the returning exterior leg
$n_e<5W_e/3$. On the rising interior branch of the lower pair,
\eqref{curv:stat} holds throughout. On the rising interior branch of the upper
pair, \eqref{curv:stat} holds up to the transition~\eqref{curv:transition} of
Lemma~\ref{curv:upper}, if reached; at every point satisfying
\eqref{curv:transition}, the interior slope exceeds the exterior turn slope and
satisfies~\eqref{curv:late}. In the upper pair $W_i''<0$ everywhere before the
slope minimum.

In either pair, suppose $W_i'(h_i)>1/4$. Then there exists a height
$\theta_\mu<\omega_*<h_i$ with $W_i'(\omega_*)>W_e'(h_e)$ such that:
\begin{enumerate}
\item on the rising branch below~$\omega_*$, the implication~\eqref{curv:stat}
holds on both legs; and
\item from $\omega_*$ through the turn~$h_i$,
\[
 \frac{9}{5}\max(0,1/4-W_i')<D_i W_i.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
The exterior assertions are Lemmas~\ref{curv:exterior} and~\ref{curv:incoming}.
Past the slope minimum~$\theta_\mu$ we have $W_i,W_i'',W_i'''>0$ by
Lemmas~\ref{geom:mechlemma} and~\ref{proj:valley} and
Proposition~\ref{proj:flights}. Lemmas~\ref{curv:lower} and~\ref{curv:upper} give~\eqref{curv:discr} in the
indicated ranges. Hence~\eqref{curv:stat} follows from Lemma~\ref{curv:criteria}.
Lemma~\ref{curv:upper} also gives~\eqref{curv:late} at and beyond the transition,
the comparison with the exterior turn slope, and the assertion about the upper-pair minimum.

For the final assertion, let $\omega_*$ be the first height on the rising
branch at which either $W_i'(\omega_*)=1/4$ or (in the upper pair)
\eqref{curv:transition} holds. At the slope minimum~$\theta_\mu$ we have
$W_i'(\theta_\mu)<\mu<1/4$ and~\eqref{curv:transition} does not hold (by
Step~1 of Lemma~\ref{curv:upper}). Because $W_i'$ increases strictly on
$(\theta_\mu,h_i]$ with $W_i'(h_i)>1/4$ and~\eqref{curv:transition}, if
reached, persists, we obtain $\theta_\mu<\omega_*<h_i$. On the rising branch below~$\omega_*$,
\eqref{curv:stat} holds on both legs. From $\omega_*$ through~$h_i$, if
$W_i'<1/4$ then \eqref{curv:transition} holds and~\eqref{curv:late} yields
$\tfrac{9}{5}(1/4-W_i')<D_i W_i$; if $W_i'\ge 1/4$ the inequality reduces to
$0<D_i W_i$. Both alternatives also give $W_i'(\omega_*)>W_e'(h_e)$ (using
$W_e'(h_e)<31/128<1/4$ if the slope reaches $1/4$ and Lemma~\ref{curv:upper} if
the transition occurs first).
\end{proof}

\subsection{Monotonicity of the interior speed ratio}

\begin{lemma}[Interior speed ratio]\label{curv:speed}
For either interior flight of Proposition~\ref{proj:flights}, imposing
\eqref{proj:remain} in the upper pair, let $p_i,n_i$ denote the outgoing and
returning speed magnitudes. Then $(n_i/p_i)'>0$ in height on $0<\omega<h_i$.
\end{lemma}

\begin{proof}
\proofstep{1}{Reduction to the slope minimum}
Abbreviate $W_i,p_i,n_i$ by $W,p,n$ and write $\lambda=W'$. By
\eqref{flight:speeds} and~\eqref{flight:loss} we have $p>n>0$ on $(0,h_i)$, and
the height derivative of $n/p$ equals $(p+n)m_i/p^2$, which has the sign of
\[
 m_i=1-\frac{(p-n)W}{pn}.
\]
By the turn expansion of Lemma~\ref{flight:response}, $m_i\to 1/3$ as
$\omega\uparrow h_i$. Suppose for contradiction that $m_i$ vanishes on
$(0,h_i)$, and take its rightmost zero~$\omega_0$. Since $m_i(\omega_0)=0$
gives $W(\omega_0)=pn/(p-n)>0$, differentiating~$m_i$ at $\omega_0$ yields
\[
 m_i'(\omega_0)=-\frac{\lambda}{W}-\frac{W}{pn}.
\]
Because $m_i>0$ on $(\omega_0,h_i)$, we must have $m_i'(\omega_0)\ge 0$, which
forces $\lambda(\omega_0)<0$. Furthermore, $-(pn)'=2W-(p-n)m_i<2W$ on
$(\omega_0,h_i)$, so integrating from $\omega_0$ to~$h_i$ gives
$p(\omega_0)n(\omega_0)<2\int_{\omega_0}^{h_i} W(x)\,\dd x$. Substituting into
$m_i'(\omega_0)\ge 0$ shows that to rule out~$\omega_0$ it suffices to prove
\[
 V(\omega):=W(\omega)^2+2\lambda(\omega)\int_\omega^{h_i}W(x)\,\dd x>0
 \qquad\text{whenever }\lambda(\omega)<0.
\]
By Proposition~\ref{proj:flights}, the interval $\{\lambda<0\}$, if nonempty,
lies strictly past the restoring zero~$\omega_{\mathrm{focus}}$ (so $W>0$
throughout) and contains the unique slope minimum~$\theta_\mu<h_i$, with
$W''<0$ before~$\theta_\mu$ and $W''>0$ after~$\theta_\mu$. Since
$V'=2W''\int_\omega^{h_i}W$, the function~$V$ attains its minimum on
$\{\lambda<0\}$ at~$\theta_\mu$.

\proofstep{2}{The force at and beyond the minimum}
Assume $\lambda(\theta_\mu)<0$. Retain $\sigma,\mathsf D,H,B,S,V_1,m$ of
\eqref{curv:commonlambda}, with $H=\mathsf D+\sigma$ and $m=j+\sigma$. Fix~$Z$ at the
minimum~$\theta_\mu$ and set $s=Z-j$, $N=Z+\sigma$, $q=s/Z$, and $A_1=H/N$.
Define
\[
 C=s_0-s-\mathcal R(Z),\qquad
 \alpha=BZ^2 C=\gamma-\lambda(\theta_\mu)>\gamma>0,
\]
with $\mathcal R$ given by~\eqref{curv:lR}. The $Z$-derivative of
$Z^2(s_0-s-\mathcal R)$ vanishes at~$Z$. Since~\eqref{proj:R} writes
$\mathcal R$ as a positive combination of negative powers of~$s$, we obtain
\[
 0<k=\frac{C}{Z}=\frac{1+\mathcal R_Z}{2}<\frac{1}{2},\qquad
 \mathcal R\le -s\mathcal R_Z=s(1-2k).
\]
Hence $\mathsf D=Z+j+\mathcal R+C\le (2+k)Z<5Z/2$.

For a variable position $X\ge Z$, set $y=X/(X+\sigma)$ and write $W(X)$ for the
force at~$X$. Define $\Phi(X)=-F(y)$ in the lower pair (with $F$ of
\eqref{proj:node}), and $\Phi(X)=F(y)$ in the upper pair with
\[
 F(y)=y^{a+1}\!\left[\frac{1}{a+1}-\frac{1+K}{ay}+\frac{K}{(a-1)y^2}\right].
\]
(Taking $y\downarrow 0$ in~\eqref{proj:upperW} with $a>2$ shows that the
additive constant there vanishes for this choice of~$F$.) Both profiles extend
past the turn to all finite $X>Z$, satisfy $\Phi_X=L=\omega_X>0$, and have a
strictly positive limit $\Phi_\infty=\lim_{X\to\infty}\Phi(X)>0$: indeed
$-F(1)=[h(1-A)+2]/[h(h+1)(h+2)]>0$ in the lower pair, and
$F(1)=[K(a+1)-(a-1)]/[a(a-1)(a+1)]>0$ in the upper pair.
Put $\mathcal G=(W-\gamma\Phi)/\alpha$. By~\eqref{proj:nodeforce}
and~\eqref{proj:upperW}, we have
$\alpha\mathcal G(X)=B K_1(X)T(X)$ with
\[
 K_1(X)=\frac{(1+\sigma/X)^{\sigma H}}{m},\qquad
 T(X)=X+\sigma-\frac{mS}{B}-\frac{mV_1(X+\sigma)}{B(X-j)}.
\]
The function $T$ is strictly increasing and concave on $X>j$, with
$c_T=T'(Z)=1+m^2 V_1/(Bs^2)>1$. Furthermore $K_1'(Z)/K_1(Z)=-H/(ZN)$ and
$L(Z)=sK_1(Z)/(NZ^3)$ by~\eqref{proj:density}. Since
$\mathcal G_X(Z)=(\lambda(\theta_\mu)-\gamma)L(Z)/\alpha=-L(Z)$, we find
\[
 T(Z)=\frac{c_T ZN+sC}{H},\qquad
 \mathcal G(Z)=\frac{ZL(Z)}{A_1}\!\left(1+\frac{c_T N}{qC}\right)>0,
\]
and in particular $\mathcal G(X)>0$ for all $X\ge Z$.

\proofstep{3}{An integral bound from the tangent to $T$}
We prove $2\int_Z^\infty \mathcal G L\,\dd X<\mathcal G(Z)^2$.
Set $v=1-Z/X\in[0,1)$. Using $T(X)\le T(Z)+c_T(X-Z)$ and~\eqref{proj:density},
we obtain
\[
\begin{aligned}
 \frac{\mathcal G(X)}{\mathcal G(Z)}
   &\le \left(1-\frac{\sigma v}{N}\right)^{\sigma H}
        \!\left(1+\frac{A_1 v}{1-v}\right),\\
 \frac{qL(X)\,\dd X}{ZL(Z)}
   &=(1-v)\bigl[q(1-v)+v\bigr]
     \left(1-\frac{\sigma v}{N}\right)^{\sigma \mathsf D}\dd v.
\end{aligned}
\]
Setting $b_T=(\mathsf D+H)/(4N)$, the product of the two power factors satisfies
$(1-\sigma v/N)^{\sigma(\mathsf D+H)}\le(1+b_T v)^{-4}$, because
$(1-\sigma v/N)^{-\sigma(\mathsf D+H)/4}$ is convex in~$v$ (using $\mathsf D=a+2>4$ when
$\sigma=-1$) and hence lies above its tangent $1+b_T v$ at $v=0$.
Put $\eta=1/(1+b_T)$ and $x=A_1\eta$. Under the substitution
$u=(1+b_T)v/(1+b_T v)$, the integrals over $v\in[0,1]$ of $(1-v)^2$, $v(1-v)$,
and $v^2$ against $(1+b_T v)^{-4}\,\dd v$ equal $\eta/3$, $\eta^2/6$, and
$\eta^3/3$, respectively. Multiplying out gives
\[
 \frac{2A_1 q}{ZL(Z)\mathcal G(Z)}\int_Z^\infty \mathcal G L\,\dd X
  \le q\,\frac{2x+x^2}{3}+\frac{x\eta(1+2x)}{3}.
\]
By Step~2 (since $c_T>1$), it suffices to show that the right-hand side is
strictly smaller than $q+N/C$.

In the lower pair, $N=Z+1>1$, $A_1=H/N=(\mathsf D+1)/(Z+1)<5/2$ (as $\mathsf D<5Z/2$), and
$N/C>Z/C=1/k>2$. Since $b_T=(2H-1)/(4N)>A_1/2-1/4$, we have
$x=A_1/(1+b_T)<4A_1/(3+2A_1)<5/4$. With $\eta,q<1$, the right-hand side is
less than $q+29/16<q+2<q+N/C$.
In the upper pair, $j=1+b>3/2$ by~\eqref{proj:remain} and $a>2$, so
$N=Z-1>1/2$, $A_1=(\mathsf D-1)/N<(5Z/2-1)/N=5/2+3/(2N)<11/2$, and
$N/C=(Z-1)/C>2(1-1/Z)>2/3+4q/3$ (using $1/Z=(1-q)/j<2(1-q)/3$). Here
$b_T=(2H+1)/(4N)>A_1/2$, giving $x<4A_1/(4+2A_1)<3/2$ and $\eta<1-x/2$.
Because $x(1-x/2)\le 1/2$, the right-hand side is strictly less than
$7q/4+2/3<q+2/3+4q/3<q+N/C$. This proves the claim in both pairs.

\proofstep{4}{Restoring the affine part of the force}
By Lemma~\ref{proj:valley}, $\lambda$ increases from~$\theta_\mu$ to the other
damping zero, so $\dd\mathcal G/\dd\Phi=(\lambda-\gamma)/\alpha\ge -1$ for all
$X\ge Z$. If $\Phi_\infty-\Phi(Z)\ge\mathcal G(Z)$, integrating
$\mathcal G(X)\ge\mathcal G(Z)-[\Phi(X)-\Phi(Z)]$ over the first $\mathcal G(Z)$
units of~$\Phi$ (noting $\mathcal G>0$ everywhere) would yield
$\int_Z^\infty \mathcal G L\,\dd X\ge\mathcal G(Z)^2/2$, contradicting Step~3.
Hence $\mathcal G(Z)+\Phi(Z)>\Phi_\infty$. With $\rho=\gamma/\alpha\in(0,1)$,
it follows that for all $X\ge Z$,
\[
 \frac{W(X)}{\alpha}=\mathcal G(X)+\rho\Phi(X)
  \ge\mathcal G(Z)+\Phi(Z)-(1-\rho)\Phi(X)>\rho\Phi_\infty>0.
\]
We may therefore enlarge the upper limit of the integral in~$V(\theta_\mu)$ to
the other damping zero ($X\to\infty$). Using Step~3 and $\Phi_X=L$ yields
\[
\begin{aligned}
 \frac{V(\theta_\mu)}{\alpha^2}
  &\ge\bigl[\mathcal G(Z)+\rho\Phi(Z)\bigr]^2
      -2(1-\rho)\int_Z^\infty(\mathcal G+\rho\Phi)L\,\dd X\\
  &>\bigl[\mathcal G(Z)+\rho\Phi(Z)\bigr]^2
    -(1-\rho)\bigl[\mathcal G(Z)^2+\rho(\Phi_\infty^2-\Phi(Z)^2)\bigr]\\
  &=\rho\Bigl(\bigl[\mathcal G(Z)+\Phi(Z)\bigr]^2
              -(1-\rho)\Phi_\infty^2\Bigr)>0.
\end{aligned}
\]
This contradicts Step~1 and proves $(n_i/p_i)'>0$ on $(0,h_i)$.
\certref{cert_14_curvature.py}{verify_interior_speed}
{The two force profiles, the speed equations and the tangent estimate at the slope minimum.}
{The check verifies the first-zero identities, the formulas at the minimum,
the three transformed integrals and scalar bounds, and the identity restoring the affine force.}
\end{proof}

\subsection{Additional stationary points before the lower slope minimum}

In the lower pair, the residue inequalities~\eqref{proj:lres} do not rule out
additional stationary points of $W_i'$ before its global minimum~$\theta_\mu$.
When the exterior turn slope exceeds~$2/9$, the next lemma bounds both the
parameters and the partial duration spent above any low-slope interior cut.

\begin{lemma}[Additional stationary points]\label{curv:bump}
In the lower pair, suppose $W_i'$ has a stationary point before $\theta_\mu$
and $W_e'(h_e)>2/9$. Set $d=h-1$. Then
\[
 0<d<\frac{2}{25},\qquad j<\frac{d}{29},\qquad W_e'(h_e)<\frac{6}{25}-\frac{d}{10}.
\]
For $0<\omega<h_i$, let $t$ be the time between the two passages of the
interior flight at height~$\omega$, and set $\lambda=W_i'(\omega)$. Then
\begin{equation}\label{curv:deficit}
\begin{aligned}
 \lambda<\gamma+\frac{16d}{P^2}&\ \Longrightarrow\ t<2.2,\\
 \lambda<\gamma&\ \Longrightarrow\ t^2(\gamma-\lambda)<d(5-1.4t-0.6t^2).
\end{aligned}
\end{equation}
All finite decimals in these bounds denote exact rationals.
\end{lemma}

\begin{proof}
\proofstep{1}{Restrictions from stationarity}
Recall $a_{\rm l},b_{\rm l}$ from the lower chart dictionary, $A=j/(1+j)$,
$\ell=(1+j)b_{\rm l}b_1$, and $\delta=1-b_{\rm l}(1+j)(h-j)/h$.
Write $\mathcal H=-\mathcal B$ for the profile in~\eqref{proj:R}, with $s_0=d-2j$. Because $\mathcal H$ is a
nonconstant rational function, its stationary points are isolated and finite in
number. At the last stationary point before the positive maximum of~$\mathcal H$ (the
global minimum of $W_i'$), we have $\mathcal H_s=0$ and $\mathcal H_{ss}\ge 0$, since $\mathcal H_s>0$
between this point and the maximum. In $\mathcal H=Z^2(s_0-s-\sum_{k=1}^3 c_k/s^k)$, the
terms with $k=2,3$ contribute positively to $\mathcal H_s$ and negatively to $\mathcal H_{ss}$.
Dropping them therefore gives at this stationary point
\[
 c_1\!\left(1-\frac{j^2}{s^2}\right)>(s+j)(2s_0-j-3s),\qquad
 \frac{c_1 j^2}{s^3}<s_0-2j-3s.
\]
The second inequality shows that $2s_0-j-3s>2(s_0-2j-3s)>0$, so the first
forces $u=s/j>1$; eliminating~$c_1$ then yields
$2s_0-j-3s<u(u-1)(s_0-2j-3s)$, whence $u(u-1)>2$ and thus $u>2$. Solving for
$s_0=d-2j$ and setting $r=j/d$ gives
\[
 \frac{1}{r}>D_u:=3u+4+\frac{3}{u-2}=16+\frac{3(u-3)^2}{u-2}\ge 16,
 \qquad
 \frac{c_1}{jd}>\frac{u^2}{u-1}\bigl[2-(5+3u)r\bigr]\ge 8-47r.
\]
The last inequality holds because both sides are affine in~$r$, with their
difference equal to $2(u-2)^2/(u-1)>0$ at $r=0$ and $3(u-3)^2/D_u\ge 0$ at
$r=1/D_u$. Since $\mathcal H>0$ somewhere, we have $c_1<s_0^2/4=(1-2r)^2 d^2/4$, which
combined with $c_1/(jd)>8-47r$ yields $36r-192r^2<1$. The quadratic
$36r-192r^2$ increases on $[0,1/16]$ and exceeds~$1$ at $r=1/29$; hence
$r<1/29$ and $c_1/(jd)>8-47/29=185/29$.

By~\eqref{curv:lR} and~\eqref{proj:lres},
\[
 b_{\rm l}c_1=h\delta+a_{\rm l}(1+j)(h+1+j)
     <h\delta\!\left[1+\frac{2j(h+1+j)}{hP}\right]
     <\frac{26}{25}\,h\delta,
\]
since $j<d/29<h/29$ gives $(h+1+j)/P<(30h/29+1)/(2h+3)<15/29$, and hence
$2j(h+1+j)/(hP)<30/29^2<1/25$. On the exterior, retaining only the $\delta$
term in~\eqref{curv:commonlambda} yields
\[
 \gamma-W_e'>\ell j^2(1-w)^2\!\left[d-2j+jw+\frac{h\delta}{b_{\rm l}jw}\right].
\]
Using $w<2/5$, $P^2\ell j^2>h-2j>1+\tfrac{27}{29}d$ from
Lemma~\ref{curv:exterior}, and $h\delta/(b_{\rm l}jw)>\tfrac{5}{2}\cdot\tfrac{25}{26}
\cdot\tfrac{185}{29}\,d$, we obtain
\[
 P^2(\gamma-W_e')
  >\frac{9}{25}\!\left(1+\frac{27d}{29}\right)d
   \left(\frac{27}{29}+\frac{5}{2}\cdot\frac{25}{26}\cdot\frac{185}{29}\right)
  >\frac{29}{5}\,d\!\left(1+\frac{27d}{29}\right).
\]
At the exterior turn this is strictly less than
$P^2(\gamma-2/9)=(4+5d+d^2)/9$, which forces $d<2/25$. Moreover, since
$P=5+2d$ and $P^2(\gamma-6/25)=d(5+d)/25$, the same lower bound gives
$W_e'(h_e)<6/25-d/10$.

\proofstep{2}{Position of the interior cut}
Now let $u=s/j$ at the interior cut of height~$\omega$. From~\eqref{proj:R}
and Step~1,
\[
 \frac{\lambda-\gamma}{\ell j^2 d}
  >(1+u)^2\!\left[\frac{8-47r}{u}-1+(2+u)r\right].
\]
We claim that the right-hand side exceeds~$16$ for all $0<u\le 6$. By
affineness in~$r$, it suffices to check the endpoints $r=0$ and $r=1/29$.
At $r=0$, $u$ times the excess equals $8-u+u^2(6-u)>0$.
At $r=1/29$, $29u$ times the excess equals
$185-121u+u^2(132-25u+u^2)$; bounding the quadratic $132-25u+u^2$ below by $32$
on $(0,5]$ and by $18$ on $[5,6]$ gives two quadratics in~$u$ that are strictly
positive on their respective intervals.

Assume $\lambda<\gamma+16d/P^2$. Since $P^2\ell j^2>h-2j>1$, we must have
$u>6$, and~\eqref{proj:R} gives
\[
 \frac{c_1}{s}+Z<d-j+\frac{16d}{P^2\ell Z^2}<\frac{4d}{3},
\]
using $Z=(1+u)j>7j$, so $16/(P^2\ell Z^2)<16/49<1/3$. Set $x=Z/(1+Z)$ and
$v=j/x=j+1/(1+u)<2/(25\cdot 29)+1/7<0.15$. Since $4d/3<1-v$, we get
\[
 \frac{c_1}{x}=\frac{c_1}{s}(1+Z-v)
              <\left(\frac{4d}{3}-Z\right)(1+Z-v)<\frac{4d(1-v)}{3}.
\]
In addition, \eqref{curv:smooth} and $b_{\rm l}<1$ (from~\eqref{proj:lres}) yield
\[
 \frac{1}{x\sqrt{b_1}}<Pv\sqrt{\frac{1+j}{h-2j}}<5v,
\]
because $(5+2d)^2(29+d)<25(29+27d)$ for $0<d<2/25$.

\proofstep{3}{Partial duration and deficit bound}
For every ordinate $X$ from $x$ to the turn, we have $A<X<1$ and
\[
 W_i(\omega(X))>b_1 D_{\rm b} X^{-d},\qquad D_{\rm b}=1-1.4d-3.2v^2>0.816.
\]
Indeed, $1-b_{\rm l}<\delta+dj$ by the definition of~$\delta$, and $\delta<c_1$ by
Step~1; using $a_{\rm l}<2A\delta/P$ and $X-A>(1-v)X$, we obtain
\[
 \frac{1-b_{\rm l}}{X}+\frac{a_{\rm l}}{X(X-A)}
  <dv+\frac{c_1}{x}\!\left(1+\frac{2v}{5(1-v)}\right)
  <d\!\left[v+\frac{4(1-0.6v)}{3}\right]<1.4d.
\]
In particular $1-b_{\rm l}<X$, so $[-1+b_{\rm l}/(1-X)]/X\ge 1-(1-b_{\rm l})/X$. In
\eqref{proj:nodeforce}, using $F(X)<(1+A)X^{-h-1}/(h+1)$ gives
$\gamma F(X)/(b_1 X^{-d})<25\gamma(1+A)v^2/(h+1)<3.2v^2$, establishing the
force bound.

Put $y=h_i-\omega(X)$, so that $(h+1)y<X^{-h-1}$ by integrating
$\omega_X<X^{-h-2}$. We claim that the outgoing and returning speed magnitudes
satisfy the lower bounds
\[
 c_\pm\sqrt{b_1}\bigl[(h+1)y\bigr]^{h/(h+1)},\qquad
 h c_+^2=D_{\rm b},\qquad h c_-^2+5v c_-=D_{\rm b},\qquad c_\pm>0.
\]
The turn is ordinary by Proposition~\ref{proj:flights}, so both speeds have
order $\sqrt{y}$ near $y=0$ by Lemmas~\ref{flight:area}
and~\ref{flight:response}; since $h/(h+1)>1/2$, both proposed bounds start
strictly below the actual speeds. At any putative first equality as $y$
increases, substituting into~\eqref{flight:speeds} with height reversed
($p p_y=W_i+p$ and $n n_y=W_i-n$) and using
$W_i>b_1 D_{\rm b}[(h+1)y]^{d/(h+1)}$ together with
$[(h+1)y]^{1/(h+1)}/\sqrt{b_1}<(x\sqrt{b_1})^{-1}<5v$ yields strict derivative
order, proving both speed bounds.

Integrating the reciprocal speed bounds from $y=0$ to $y(x)$ and using
$\sqrt{1+\xi}\le 1+\xi/2$ for $\xi\ge 0$ gives
\[
 tx\sqrt{b_1}<\frac{1}{c_+}+\frac{1}{c_-}
  \le 2\sqrt{\frac{h}{D_{\rm b}}}+\frac{5v}{2D_{\rm b}}+\frac{25v^2}{8\sqrt{h}\,D_{\rm b}^{3/2}}
  <2.21+4.4v.
\]
Here $2\sqrt{h/D_{\rm b}}<2.21+4.6v^2$ by differentiating in $v^2$ (with $D_{\rm b}\ge 0.816$
and $h<1.08$), while the other two terms are bounded by $3.07v+4.25v^2$; their
sum is bounded by $2.21+4.4v$ for $v\le 0.15<(4.4-3.07)/(4.6+4.25)=133/885$.
Combining with $(x\sqrt{b_1})^{-1}<5v$ gives $t<5v(2.21+4.4v)<2.2$, proving the
first implication of~\eqref{curv:deficit}.

Finally, suppose $\lambda<\gamma$. Since $2+u-47/u>0$ for $u>6$, Step~2 forces
$8/u<1$, i.e., $u>8$, whence $v<2/(25\cdot 29)+1/9<0.12$ and
$t<5v(2.21+4.4\cdot 0.12)<14v$. Moreover, $2+u-47/u>\tfrac{2}{5}(1+u)$ for $u>8$, so $d<2/25$ gives
$(2+u-47/u)r>\tfrac{2}{5}(1+u)j/d=\tfrac{2}{5}Z/d>5Z$, while
$1/u>v/(1+Z)$ (since $Z=(1+u)j$ gives $v=j(1+Z)/Z=(1+Z)/(1+u)<(1+Z)/u$).
Hence
\[
 (1+Z)^2\!\left[1-\frac{8}{u}-\left(2+u-\frac{47}{u}\right)r\right]
  <(1+Z)^2(1-5Z)-8v(1+Z)<1-8v,
\]
using $(1+Z)^2(1-5Z)=1-Z(3+9Z+5Z^2)<1$ for $Z>0$.
Combining Step~2 with $Z=x(1+Z)$ and $\ell/b_1=(1+j)b_{\rm l}<1+j<1.01$ gives
\[
 \frac{t^2(\gamma-\lambda)}{d}
  <1.01(2.21+4.4v)^2(1-8v)<5-1.4(14v)-0.6(14v)^2,
\]
where the last inequality holds coefficient by coefficient in powers of~$v$.
Since $t<14v$, this proves the second implication of~\eqref{curv:deficit}.
\certref{cert_14_curvature.py}{verify_additional_stationary}
{The stationary-point inequalities and the cut and duration estimates in the proof.}
{The check verifies the rational comparisons for $j/d$ and $d$, both polynomial bounds on $0<u\le6$,
and the scalar and coefficient inequalities used in~\eqref{curv:deficit}.}
\end{proof}


\section{Interior turn slopes above one quarter via Jacobi coordinates}\label{sec:jacobi}

Section~\ref{sec:quarter} gives $\mathcal D'''<0$ at the
second-order match of the two flights when the interior turn slope
$\lambda_i=W_i'(H_i)$ is at most $1/4$. Here we prove that sign
when $\lambda_i>1/4$ (Theorem~\ref{jac:sign}). This completes the
two $r_+$ cases used in Theorem~\ref{intro:single}. Throughout this
section $\mathcal D=M_e-M_i$ is the ordered difference of the
returned energies. The forward displacement in launch energy is
$D=M_e^{-1}\circ M_i-\id$. At the match
$D'''=-\mathcal D'''/M_e'$ with $M_e'>0$.

The central tool is a projective Jacobi coordinate $r \in [0,1]$ defined on each flight with $t_{0,E} > 0$.
Two solutions $U$ and $V$ of the Jacobi equation $u_{ss} + u_s + W'(\omega)u = 0$,
vanishing at return and launch respectively, stay positive on the open flight.
Their projective ratio $r = V/(U+V)$ increases strictly from $0$ at launch to $c = 1/2$ at the turn and $1$ at
return. Writing $J=\dd r/\dd s$ as a function of $r$ gives the classical Schwarzian relation
for the ratio of two solutions~\cite{OvsienkoTabachnikov},
\[
 \{r,s\}=\frac{r_{sss}}{r_s}-\frac32\left(\frac{r_{ss}}{r_s}\right)^2
        =JJ''-\tfrac12(J')^2=2\left(W'-\tfrac14\right).
\]
Thus $W'=\Lambda[J]:=\tfrac14+\tfrac12 JJ''-\tfrac14(J')^2$.
For related return-map and period derivatives see~\cite{Lloyd,Chicone,Freire}.
At a second-order match of exterior and interior flights,
subtracting the central Taylor quadratic $P$ of $f = J_i - J_e$ at $c$ reduces $\mathcal D''' < 0$ to the
positivity of
\[
 \tfrac32\beta + 4d_0 + \tfrac34 \int_0^1 \frac{P(r) - f(r)}{(r-c)^4}\,\dd r,
\]
where $d_0 = f(c)$, $d_1 = f'(c)$, and $\beta = f''(c)$ (Lemma~\ref{jac:integral}).
The integral converges absolutely because $f'''(c)=0$ and $f$ is analytic near $c$.

The proof divides according to the sign of $d_0 = f(c)$ and the locations of the maxima of $R = J_i/J_e$ on the
two halves of $[0,1]$. When $d_0 \le 0$, positivity of $f$ somewhere on each open half (Lemma~\ref{jac:positive})
places an interior maximum of $R$ above $1$ on both legs. Combined with the curvature order near the turn
(Lemma~\ref{jac:curvature}), the projective envelope (Lemma~\ref{jac:envelope}) yields $P \ge f$ on $[0,1]$ and
$\tfrac32\beta + 4d_0 \ge 0$, with $P>f$ in a punctured neighborhood of $c$.

When $d_0 > 0$, we must allow for an outgoing maximum of $R$ at the turn $c$.
We therefore compare the flights across moving equal-height cuts in partial duration $t$ using logarithmic turn
derivatives $(a,h)$ and constant-slope affine benchmarks (Lemmas~\ref{jac:clocks}, \ref{jac:columns},
and~\ref{jac:affinebounds}). Monotonicity of the interior speed ratio (Lemma~\ref{curv:speed}) and the
returning-derivative test (Lemma~\ref{jac:late}) force an early switch with $\lambda_e > 2/9$ and an interior
maximum of $R$ on the returning half (Lemma~\ref{jac:earlymax}), settling $P \ge f$ on $[c,1]$.
On the outgoing half $[0,c]$, subtracting the affine excess at slope $2/9$ gives $P(0) > 0$ at both short and
long durations (Lemmas~\ref{jac:earlyexcess}--\ref{jac:earlyendpoint}),
while any earlier stationary points of $W_i'$ in the lower pair are ruled out for $d_0 \ge 0$ by a cooperative
comparison with a $C^1$ change of time at $t=6$ (Lemmas~\ref{jac:monotone}--\ref{jac:bumpgap}).
Lemma~\ref{jac:coefficient} then gives $\tfrac32\beta + 4d_0 > 0$, completing Theorem~\ref{jac:sign}.

\begin{convention}[Standing hypotheses and notation for Section~\ref{sec:jacobi}]\label{conv:jacobi}
Unless a lemma explicitly states more general hypotheses, we work throughout with the exterior ($j=e$) and
interior ($j=i$) ordinary flights of Proposition~\ref{proj:flights} (using the lower section of
Lemma~\ref{proj:lower} for $c_+>0$, and the upper section of Lemma~\ref{proj:upper} with $\varepsilon=1$ together
with \eqref{proj:remain} for $c_+<0$), matched through order two in launch energy $E$,
with interior turn slope exceeding $1/4$. In unit-damping elapsed time $s$,
each height solves $\omega_{ss}+\omega_s+W(\omega)=0$. We write $H_j$ for the turn height denoted by $h_j$ in the
preceding sections and $\lambda_j=W_j'(H_j)$ for the turn slope ($j=i,e$),
and use $\Delta$ for interior minus exterior. By Proposition~\ref{proj:flights} and Lemma~\ref{curv:exterior},
the section poles have opposite signs (positive for the exterior). The exterior satisfies
\[
 W_e>0,\qquad W_e''>0,\qquad W_e'''<0,\qquad
 W_e'<\mu<\tfrac14,\qquad \lambda_e<\tfrac{31}{128},\qquad
 \bigl((\mu-W_e')^{-2/3}\bigr)''<0,
\]
and on the interior $W_i'\ge\mu$ up to $b_\mu$ (past the restoring zero),
after which $W_i'$ decreases to its global minimum at $\theta_\mu$ and then increases strictly with
$W_i'',W_i'''>0$ up to $H_i$; additional stationary points of $W_i'$ before $b_\mu$ are allowed in the lower
pair. Matching through order two also supplies the speed and slope orders of Lemma~\ref{flight:orders}.
All finite decimals appearing in rational estimates denote exact rational numbers.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
$s,t,t_0$ & elapsed time, partial duration and full duration \\
$\Delta,\mathcal D$ & interior minus exterior, with $\mathcal D=-\Delta M$ \\
$f,R,P$ & $J_i-J_e$, $J_i/J_e$ and the Taylor quadratic of $f$ at $c$ \\
$Z,Q$ & rescaled curvature and inverse fifth root in Lemma~\ref{jac:curvature} \\
$\ast,b,[\nu]$ & affine subscripts for slopes $31/128$, $2/9$ and $1/4-\nu$
\end{tabular}
\end{center}
In particular the critical affine slope $1/4$ has subscript $[0]$ here.
The certificate checks identities and scalar bounds. Where we use monotonicity
to extend an endpoint bound to an interval, the proof below supplies that step.
\end{convention}

The indicated algebraic identities, projective transformations, and rational exponential and square-root bounds
in this section are checked in exact arithmetic by \cert{cert_15_jacobi.py}.

\subsection{A Taylor integral for the cubic return derivative}

We first parametrize launches at a fixed section by the total duration $t_0(E)$; derivatives in $t_0$ vary the
entire trajectory. Later subsections move the section along one fixed trajectory using partial duration $t$.

\begin{lemma}[Jacobi coordinate]\label{jac:coordinates}
Take an ordinary flight with positive launch and return speeds $p=\sqrt{2E}$ and $n=\sqrt{2M(E)}$.
Assume the force is analytic through the turn and on the open legs, and regular or meromorphic in $\sqrt\omega$
with at most a simple pole at the section. If the total duration $t_0=t_0(E)$ satisfies $t_{0,E}>0$,
set $\rho=1/t_{0,E}$ and
\[
 v=\omega_s,\quad V=\partial_{t_0}\omega\big|_s,\quad U=V+v,\quad
 Y=U+V,\quad r=V/Y,\quad J=\frac{\dd r}{\dd s},\quad c=\frac12.
\]
The columns $U,V$ are positive on the open flight. The coordinate $r$ increases strictly from $0$ to $1$ and
equals $c$ at the turn. Moreover,
\begin{equation}\label{jac:basic}
 J=\frac{\rho e^{-s}}{Y^2},\qquad v=(1-2r)Y,\qquad
 J(0)=\frac{\rho}{p^2},\qquad J(1)=\frac{\rho e^{-t_0}}{n^2}.
\end{equation}
On the open flight, taking derivatives of $W$ with respect to height and of $J$ with respect to $r$,
\begin{equation}\label{jac:slope}
 W'=\Lambda[J],\qquad
 \Lambda[K]=\frac14+\frac12 KK''-\frac14(K')^2,\qquad
 J'''=(1-2r)Z,\qquad Z=\frac{2W''Y}{J^2}.
\end{equation}
After truncating both legs at height $\varepsilon\downarrow 0$, the functions $Y$ and $J$ remain uniformly
bounded above and away from zero, and the first two duration derivatives with respect to the truncated launch
energy converge to those at the original section. For two such flights matched through order two in launch energy
with $W_e'<1/4$, both derivatives $t_{0,E}$ are positive and the endpoint values of $J$ agree at each end.
\end{lemma}

\begin{proof}
\proofstep{1}{Regular sections}
By Lemmas~\ref{flight:energy} and~\ref{flight:regular}, $M'(E)=\exp(-t_0(E))$,
also in the presence of a section pole. At a match through order two,
both flights therefore share the same values of $p,n,t_0,t_{0,E}$. When $W_e'<1/4$,
Lemma~\ref{flight:dirichlet} gives $t_{0,E}>0$.

For a single flight with $t_{0,E}>0$, use $t_0$ as a local parameter of the launches.
Differentiating $\omega_{ss}+\omega_s+W(\omega)=0$ with respect to $s$ and $t_0$ shows that both columns $U,V$
solve the Jacobi equation $u_{ss}+u_s+W'(\omega)u=0$, with endpoint values
\[
 (U,V)(0)=(p,0),\qquad (U,V)(t_0)=(0,n).
\]
At a regular section, Abel's identity yields the constant weighted Wronskian
\[
 e^s(UV_s-U_sV)=\rho,\qquad
 \rho=p\,p_{t_0}=e^{t_0}n\,n_{t_0}=\frac{1}{t_{0,E}}>0.
\]
Off the turn, differentiating the quotients $V/v$ and $U/v$ gives $(V/v)_s=(U/v)_s=\rho e^{-s}/v^2>0$.
Before the turn $v>0$ and $V/v$ starts at $0$, so $V>0$ and $U=V+v>0$; after the turn $v<0$ and $U/v$ ends at
$0$, so $U>0$ and $V=U-v>0$. At the turn $v=0$, so $U=V>0$ by the nonzero Wronskian.
Consequently $Y=U+V>0$ on $[0,t_0]$, and $r=V/Y$ increases strictly from $0$ to $1$,
taking the value $c=1/2$ at the turn (Figure~\ref{fig:turn}). Applying the quotient rule to $r=V/Y$ and
evaluating at the endpoints gives \eqref{jac:basic}.

Differentiating $\log J=\log\rho-s-2\log Y$ in $s$ yields $Y_s/Y=-(1+J')/2$.
Substituting $Y$ into the Jacobi equation $Y_{ss}+Y_s+W'(\omega)Y=0$ gives $W'=\Lambda[J]$.
Differentiating this relation in $r$ and using $\dd\omega/\dd r = v/J = (1-2r)Y/J$ yields $W''(1-2r)Y/J=\tfrac12
JJ'''$, establishing \eqref{jac:slope}.

\proofstep{2}{Passage to a section pole}
Near a singular section, $W$ is meromorphic in $\sqrt\omega$ with at most a simple pole at $\omega=0$.
Truncate both legs at height $\omega=\varepsilon>0$ and restart elapsed time at the outgoing crossing of height
$\varepsilon$. Writing $p(x;E)$ and $n(x;E)$ for the outgoing and returning speed magnitudes at height $x$ from
launch energy $E$ at $\omega=0$, the truncated launch energy and duration are
\[
 E_\varepsilon=\frac{p(\varepsilon;E)^2}{2},\qquad
 t_\varepsilon=t_0(E)-\int_0^\varepsilon\!\left(\frac{1}{p(x;E)}+\frac{1}{n(x;E)}\right)\dd x.
\]
By Lemma~\ref{flight:regular}, the speeds are analytic in $(\sqrt x,E)$ near both ends,
with the two branches joined through an ordinary turn. Choose a compact energy interval around the given
launch and $x_*>0$ so that both speeds are bounded below by a common positive constant for $0\le x\le x_*$.
On this rectangle in $(\sqrt x,E)$, the speeds, their reciprocals, and their derivatives of order at most
two in $E$ and one in $\sqrt x$ are bounded. Applying the mean value theorem in $\sqrt x$ to $p^2/2$
and integrating the reciprocals in $x$ gives $E_\varepsilon-E=O(\sqrt\varepsilon)$ and
$t_\varepsilon-t_0=O(\varepsilon)$, both uniformly with two $E$-derivatives. Therefore
\[
 \partial_{E_\varepsilon}t_\varepsilon
   =\frac{\partial_E t_\varepsilon}{\partial_E E_\varepsilon},
 \qquad
 \partial^2_{E_\varepsilon}t_\varepsilon
   =\frac{\partial_E^2t_\varepsilon}{(\partial_E E_\varepsilon)^2}
     -\frac{(\partial_E t_\varepsilon)(\partial_E^2 E_\varepsilon)}
            {(\partial_E E_\varepsilon)^3}
\]
converge as $\varepsilon\downarrow 0$ to $t_{0,E}$ and $t_{0,EE}$, respectively.
In particular $\partial_{E_\varepsilon}t_\varepsilon$ stays strictly positive and bounded away from zero for
small $\varepsilon$. The outgoing truncation shifts the time origin by $s_\varepsilon=\int_0^\varepsilon \dd
x/p(x;E)$, which is $O(\varepsilon)$ together with its first $E$-derivative.
At corresponding points of the original and truncated arcs,
\[
 V_\varepsilon(s-s_\varepsilon)=
 \frac{\omega_E(s;E)+v(s;E)\,\partial_E s_\varepsilon}{\partial_E t_\varepsilon}.
\]
Hence on every compact subinterval of $(0,t_0)$, including a neighborhood of the turn,
the columns converge with all time derivatives as $\varepsilon\downarrow 0$.
The limiting columns $U,V$ are nonnegative and cannot vanish in $(0,t_0)$: a zero of a nonnegative solution would
also be a zero of its derivative, contradicting the positive weighted Wronskian $\rho>0$.

For uniform bounds near the endpoints, let $s_+(\omega)$ be the outgoing passage time to height $\omega$ on the
truncated flight. Integrating the $E$-derivative of $1/p(x;E)$ from $\varepsilon$ to $\omega$ shows that
$\partial_E s_+(\omega)=O(\omega-\varepsilon)$ uniformly in small $\varepsilon$,
since both speeds are bounded away from zero near the section and have bounded $E$-derivatives.
With $t_0$ momentarily denoting the truncated duration $t_\varepsilon$,
implicit differentiation of $\omega(s_+(\omega),t_0)=\omega$ gives
$V=-v\,\partial_{t_0}s_+=O(\omega-\varepsilon)$. On the returning leg the same estimate gives
$U=v\,\partial_{t_0}(t_0-s_-)=O(\omega-\varepsilon)$, where $s_-$ is the returning passage time.
Passing to the limit recovers the endpoint data $(U,V)(0)=(p,0)$ and $(U,V)(t_0)=(0,n)$.

On compact interior arcs $Y$ is bounded above and away from zero uniformly for small $\varepsilon$; near the
endpoints the small-column bounds together with $U-V=v$ yield the same uniform control. By \eqref{jac:basic},
$J=\rho e^{-s}/Y^2$ is also uniformly bounded above and away from zero on the truncated flights.
\certref{cert_15_jacobi.py}{verify_coordinates_and_taylor}
{The Jacobi equations for $U,V$, the definitions of $r,Y$ and the change of launch energy at a truncated section.}
{The constant weighted Wronskian, the formulas for $J$, $W'$ and $J'''$,
and the derivative rule for that change of energy. The pole limits are proved above.}
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex,font=\small]
  \draw[accent,line width=0.9pt,->] (0,0) -- (5.5,0);
  \draw[accent,line width=0.9pt,->] (5.5,0) -- (11.0,0);
  \foreach \x in {0,5.5,11.0} {
    \draw[accent,line width=0.8pt] (\x,-0.22) -- (\x,0.22);
  }
  \draw[ink,line width=0.7pt] (2.4,-0.16) -- (2.4,0.16);
  \draw[ink,line width=0.7pt] (8.8,-0.16) -- (8.8,0.16);
  \node[ink,above=0.85cm] at (0,0) {Launch};
  \node[ink,above=0.85cm] at (5.5,0) {Turn};
  \node[ink,above=0.85cm] at (11.0,0) {Return};
  \node[muted,above=0.28cm] at (0,0) {$r=0$};
  \node[muted,above=0.28cm] at (5.5,0) {$r=c=\tfrac12$};
  \node[muted,above=0.28cm] at (11.0,0) {$r=1$};
  \node[ink,below=0.22cm] at (2.4,0) {$\omega_i=\theta_\mu$};
  \node[ink,below=0.22cm] at (8.8,0) {$\omega_i=\theta_\mu$};
  \node[ink,below=0.75cm] at (0,0) {$f(0)=0$};
  \node[ink,below=0.75cm] at (5.5,0) {$P-f=O\bigl((r-c)^4\bigr)$};
  \node[ink,below=0.75cm] at (11.0,0) {$f(1)=0$};
\end{tikzpicture}
\caption{Pairing of the exterior and interior flights in the Jacobi coordinate $r\in[0,1]$.
Elapsed time increases from left to right on both flights, although equal $r$ need not correspond to equal
elapsed times or heights. The inner ticks mark the two passages of the interior slope minimum
$\omega_i=\theta_\mu$ schematically. The envelope bound $P\ge f$ is proved on each half by working outwards from
the turn $r=c=1/2$.}\label{fig:turn}
\end{figure}

\begin{lemma}[Integral for the cubic term]\label{jac:integral}
Set $f=J_i-J_e$, $d_0=f(c)$, $d_1=f'(c)$, $\beta=f''(c)$, and $P(r)=d_0+d_1(r-c)+\beta(r-c)^2/2$. Then
\begin{equation}\label{jac:taylor}
 -\frac{4e^{t_0}\mathcal D'''}{t_{0,E}^2}
 =\frac32\beta+4d_0+
       \frac34\int_0^1\frac{P(r)-f(r)}{(r-c)^4}\,\dd r.
\end{equation}
The integral is absolutely convergent.
\end{lemma}

\begin{proof}
\proofstep{1}{A single regular flight}
Take first a single flight at a regular section with $t_{0,E}>0$ and use the columns of
Lemma~\ref{jac:coordinates}. Differentiating the Jacobi equation for $V=\partial_{t_0}\omega|_s$ once more with
respect to $t_0$ at fixed $s$ gives
\[
 -(\partial_s^2+\partial_s+W')V_{t_0}=W''V^2.
\]
Because the return endpoint $s=t_0$ moves with $t_0$, differentiating $\omega(t_0,t_0)=0$ and
$\omega_s(t_0,t_0)=-n(t_0)$ gives $V_{t_0}(t_0)=n_{t_0}-V_s(t_0)$ and $U_s(t_0)=-n_{t_0}$,
while at $s=0$ we have $V_{t_0}(0)=0$, $V_{t_0,s}(0)=p_{t_0 t_0}$, and $U(0)=p$.
Integrating against $e^s U$ over $[0,t_0]$ and integrating by parts using $(\partial_s^2+\partial_s+W')U=0$ gives
\[
 p\,p_{t_0t_0}-e^{t_0}n_{t_0}\bigl[n_{t_0}-V_s(t_0)\bigr]
       =\int_0^{t_0} e^s U W'' V^2\,\dd s.
\]
Define $\mathcal A=\tfrac12+t_{0,EE}/t_{0,E}^2=\tfrac12-\partial_{t_0}\log\rho$.
Differentiating $p\,p_{t_0}=\rho$ yields $p\,p_{t_0t_0}/\rho=\tfrac12-\mathcal A-J(0)$. At $s=t_0$,
$V(t_0)=Y(t_0)=n$ and $V_s/Y=J+r Y_s/Y$, so $V_s(t_0)=n[J(1)-(1+J'(1))/2]$; hence the subtracted return term
divided by $\rho=e^{t_0}n\,n_{t_0}$ equals $(1+J'(1))/2$. By \eqref{jac:basic} and \eqref{jac:slope},
the integral divided by $\rho$ transforms to $\tfrac12\int_0^1 r^2(1-r)Z\,\dd r$. Rearranging gives
\[
 2\mathcal A=-2J(0)-J'(1)-\int_0^1 r^2(1-r)Z\,\dd r.
\]
Writing $J'(1)=J(1)-J(0)+\int_0^1 r J''(r)\,\dd r$, expressing $J''(r)=J''(c)+\int_c^r J'''(u)\,\dd u$,
and interchanging the order of integration yields
\[
 2\int_0^1 rJ''(r)\,\dd r
 =J''(c)-\int_0^c r^2 J'''(r)\,\dd r+\int_c^1(1-r^2)J'''(r)\,\dd r.
\]
Substituting $J'''(r)=(1-2r)Z(r)$ and combining the weights of $Z$ on $[0,c]$ and $[c,1]$ gives
\begin{equation}\label{jac:one}
 4\mathcal A=-2\bigl[J(0)+J(1)\bigr]-J''(c)-\int_0^1 m(r)^2 Z(r)\,\dd r,
 \qquad m(r)=\min(r,1-r).
\end{equation}

\proofstep{2}{Convergence of the curvature integral}
At a section pole, apply \eqref{jac:one} to the flight truncated at height $\omega=\varepsilon>0$ from
Lemma~\ref{jac:coordinates}. By Step~2 of that lemma, the first two duration derivatives with respect to the
truncated launch energy converge to $t_{0,E}$ and $t_{0,EE}$, so $\mathcal A_\varepsilon\to\mathcal A$,
while $Y_\varepsilon$ and $J_\varepsilon$ stay uniformly bounded above and away from zero.
On each leg, integrate $|\dd r/\dd\omega|=J_\varepsilon/|v|$ from $\varepsilon$ to $\omega\le x_*$
with $x_*$ as in the preceding proof. This gives
$c_1(\omega-\varepsilon)\le m(r)\le c_2(\omega-\varepsilon)$ with fixed $0<c_1<c_2$.
For $\varepsilon<x_*/2$ these bounds cover the fixed end intervals $m(r)\le c_1x_*/2$.
Near a simple pole of $W$ in $\sqrt\omega$ we have $W''(\omega)=O(\omega^{-5/2})$, so
\[
 |m(r)^2 Z_\varepsilon(r)|\le C\,m(r)^2\bigl(\varepsilon+m(r)\bigr)^{-5/2}\le C\,m(r)^{-1/2}
\]
near either end, uniformly in $\varepsilon$. On compact subintervals of $(0,1)$ the inverse time changes converge
smoothly by the uniform lower bound on $J_\varepsilon$; in particular $J_\varepsilon''(c)\to J''(c)$.
By dominated convergence, both sides of \eqref{jac:one} pass to the limit $\varepsilon\downarrow 0$.
We take this limit separately for each flight before invoking the matching conditions.

\proofstep{3}{Subtracting the Taylor polynomial}
By Lemma~\ref{flight:energy}, $M'''=e^{-t_0}(t_{0,E}^2-t_{0,EE})$. At a match through order two,
$t_0$ and $t_{0,E}$ agree on both flights, so $\mathcal D'''=M_e'''-M_i'''=e^{-t_0}\Delta
t_{0,EE}=e^{-t_0}t_{0,E}^2\Delta\mathcal A$, while $f(0)=f(1)=0$ by Lemma~\ref{jac:coordinates}.
Subtracting \eqref{jac:one} for the exterior from \eqref{jac:one} for the interior gives
\[
 -\frac{4e^{t_0}\mathcal D'''}{t_{0,E}^2}
 =\beta+\int_0^1 \frac{m(r)^2}{1-2r}(f-P)'''(r)\,\dd r,
\]
since $P'''\equiv 0$ and $\Delta Z=f'''/(1-2r)$. Set $\varpi(r)=m(r)^2/(1-2r)$ on $(0,c)$ and on $(c,1)$.
On either open half, $\varpi'''(r)=12/(1-2r)^4=\tfrac34(r-c)^{-4}$. Integrate by parts three times on each half.
At $r=c$, \eqref{jac:slope} implies $f'''(c)=0$, so $(f-P)^{(j)}(r)=O(|r-c|^{4-j})$ for $j=0,1,2$ by Taylor's
theorem. Hence the boundary combination $\varpi(f-P)''-\varpi'(f-P)'+\varpi''(f-P)$ tends to zero as $r\to
c^\pm$. At the endpoints $r\in\{0,1\}$, integrating $|J'''(r)|=O(m(r)^{-5/2})$ from \eqref{jac:slope} gives
$J''(r)=O(m(r)^{-3/2})$ and $J'(r)=O(m(r)^{-1/2})$, so $\varpi(f-P)''$ and $\varpi'(f-P)'$ vanish as $r\to 0^+$
and $r\to 1^-$, while $\varpi''(0)=2$ and $\varpi''(1)=-2$ leave $2[P(0)+P(1)]=4d_0+\beta/2$.
Adding $\beta$ produces \eqref{jac:taylor}.

The Taylor subtraction is motivated by Hadamard's finite-part
method~\cite{Hadamard}. Here the integrand extends continuously
across $c$ with value $-f^{(4)}(c)/24$ by analyticity and
$f'''(c)=0$. At $0$ and $1$, $f$ is continuous and the denominator
is bounded away from zero. Thus~\eqref{jac:taylor} is an ordinary
absolutely convergent integral.
\certref{cert_15_jacobi.py}{verify_coordinates_and_taylor}
{$M'=e^{-t_0}$, the moving endpoint data and the Jacobi equations.}
{The return gap's third derivative, the Green identity terms, the transformed weights,
$\varpi'''$ and the Taylor boundary terms. Convergence is proved in Steps~2 and~3.}
\end{proof}

The formal proof obtains~\eqref{jac:one} for the physical flights
by splitting the Green identity at the turn. It measures time
forwards on the outgoing leg and backwards on the returning leg.
Each Wronskian then has a finite limit at its own section
(\texttt{JacobiSplit} and \texttt{JacobiGreen}). This gives the
same integral without taking a limit of truncated flights.

\subsection{Partial durations and the two turn columns}

Two complementary ways of pairing the exterior and interior flights are needed: at equal partial duration $t$ (to
track the turn ratio $R(c)=J_i(c)/J_e(c)$ via the speed order), and at equal coordinate $r$ (to locate a point
where $J_i>J_e$ on each open half). We now link these two pairings.

\begin{lemma}[Clocks and the turn ratio]\label{jac:clocks}
Suppose the two flights in Lemma~\ref{jac:coordinates} have $t_{0,E}>0$ and match through second order in launch energy.
On each fixed flight, cut both legs at a common height $\omega\in(0,H)$.
Write $s_+,s_-$ for the elapsed times at the outgoing and returning crossings,
$p,n$ for the corresponding speed magnitudes, and $\tau_+,\tau_-$ for the distances in time to the turn at height
$H$. Use a dot for differentiation in the partial duration $t=s_--s_+=\tau_++\tau_-$. Set $L=p+n$, $z=(p-n)/L$,
$\mathcal R=p/n$, and
\[
 F=\frac{W(H)^2 e^{\tau_+}}{L^2z},\qquad
 w=\frac{1}{\mathcal R-1},\qquad
 g(t)=\frac{F_i(t)}{F_e(t)},\qquad
 R(r)=\frac{J_i(r)}{J_e(r)}.
\]
Then, with initial values at $t=0$ understood as limits,
\begin{equation}\label{jac:g}
 \dot F=-wF,\qquad F\sim\frac{6}{t^3},\qquad
 \dot g=g(w_e-w_i),\qquad g(0)=1,\qquad g(t_0)=R(c)=:g_0.
\end{equation}
For every $0<t\le t_0$,
\begin{equation}\label{jac:clock}
 \log\frac{(e^{s_+}L^2z)_i}{(e^{s_+}L^2z)_e}
   =\int_t^{t_0}\frac{\Delta z}{2z_i z_e}\,\dd u
   =\log\frac{g_0}{g(t)}.
\end{equation}
Suppose $z_i>z_e$ on $(0,t_1)$ and $z_i\le z_e$ on $[t_1,t_0]$, strictly just before $t_0$, for some $0<t_1<t_0$.
Then $g$ increases strictly on $[0,t_1]$ and is nonincreasing on $[t_1,t_0]$. In particular,
if $d_0=J_i(c)-J_e(c)\ge 0$, then $g(t)>1$ for all $0<t<t_0$. This switch hypothesis holds for the projected pair
of Convention~\ref{conv:jacobi}.
\end{lemma}

\begin{proof}
In Section~\ref{sec:quarter}, the sum $L=p+n$ was denoted $V$; here we reserve $U,V$ for the Jacobi columns.
By Lemma~\ref{flight:response} and the speed equations along the two legs ($\dot\omega=-pn/L$, $\dot p=(p+W)n/L$,
$\dot n=(W-n)p/L$),
\[
 \dot\tau_\pm=\frac{1\mp z}{2},\qquad
 s_+(t)=\int_t^{t_0}\frac{1-z(u)}{2}\,\dd u,\qquad
 \bigl(\log(L^2z)\bigr)^{\!\cdot}=\frac{1-z^2}{2z}.
\]
Hence $\dot F/F=\dot\tau_+-(1-z^2)/(2z)=-(1-z)/(2z)=-w$ and $\dot g/g=w_e-w_i=\Delta z/(2z_i z_e)$.
As $t\downarrow 0$, the ordinary turn expansion gives $L\sim W(H)t$ and $z=t/6+O(t^3)$, so $F\sim 6/t^3$,
$w=3/t-1/2+O(t)$, $\dot g=O(t)$, and $g(t)=1+O(t^2)$.

At the turn, $v_s=-W(H)$, so differentiating $v=(1-2r)Y$ in \eqref{jac:basic} gives $W(H)=2J(c)Y(c)$ and hence
$4\rho J(c)=e^{s_+(0)}W(H)^2$. Since $\tau_+(t)=s_+(0)-s_+(t)$, it follows that $F(t)e^{s_+(t)}L^2z=4\rho J(c)$
identically for $0<t\le t_0$. At $t=t_0$ both flights share $\rho,L,z$ and $s_+=0$,
so taking ratios gives $g(t_0)=R(c)=g_0$. Dividing the same identity at $t$ by its value at $t_0$ and integrating
$\dot g/g$ over $[t,t_0]$ yields \eqref{jac:clock}.

Under the switch hypothesis, $\dot g$ has the sign of $\Delta z$, so $g$ increases strictly from $g(0)=1$ on
$[0,t_1]$ and is nonincreasing on $[t_1,t_0]$ with strict decrease immediately before $t_0$.
Thus $g(t)>1$ on $(0,t_1]$ and $g(t)>g_0$ on $[t_1,t_0)$. When $d_0\ge 0$, we have $g_0=R(c)\ge 1$,
so $g(t)>1$ on $(0,t_0)$. For the projected pair of Convention~\ref{conv:jacobi},
Proposition~\ref{proj:flights} and Lemma~\ref{flight:orders} provide this single switch.
\certref{cert_15_jacobi.py}{verify_clocks_and_columns}
{The speed equations at a moving cut and the definitions of $z,w,F$.}
{The check gives $\dot L=W$, $\dot F/F=-w$ and $w_e-w_i=\Delta z/(2z_i z_e)$.
The switch order comes from the flight comparison.}
\end{proof}

\begin{lemma}[Positivity on both halves]\label{jac:positive}
The difference $f=J_i-J_e$ is strictly positive somewhere on each open half $(0,c)$ and $(c,1)$.
\end{lemma}

\begin{proof}
Suppose first for contradiction that $J_i\le J_e$ throughout the outgoing half $[0,c]$.
Passing to $u=r/(1-2r)\in[0,\infty)$, \eqref{jac:basic} gives
\[
 \frac{\dd s}{\dd u}=\frac{(1-2r)^2}{J}=\frac{e^s v^2}{\rho}.
\]
At equal $u$, this derivative is at least as large for the interior as for the exterior,
while along the exterior outgoing leg $e^s v^2$ decreases strictly because $(e^s v^2)_s = e^s v(v+2v_s) = -e^s
v(v+2W_e) < 0$. Integrating from $u=0$ shows that $u_i(s)\le u_e(s)$ at equal elapsed time $s$,
and hence $v_i(s)\ge v_e(s)$ up to the exterior turn. Therefore the interior turns no earlier than the exterior
and attains $H_i\ge H_e$. At every height $\omega\in(0,H_e)$, the interior outgoing passage occurs no later than
the exterior one; since $p_e$ decreases in elapsed time, comparing at the earlier time yields $p_i(\omega)\ge
p_e(\omega)$. Integrating the outgoing speed equation $-p\,p_\omega=W+p$ from $0$ to $\omega$ with
$p_i(0)=p_e(0)$ gives
\[
 -\int_0^\omega \Delta W(x)\,\dd x
 =\Delta(p^2/2)(\omega)+\int_0^\omega \Delta p(x)\,\dd x \ge 0.
\]
The incoming speed equation $n\,n_\omega=n-W$ similarly gives
\[
 \Delta(n^2/2)(\omega)=-\int_0^\omega \Delta W(x)\,\dd x+\int_0^\omega \Delta n(x)\,\dd x.
\]
Rewriting this as a linear Volterra inequality for $\Delta n$ with positive kernel $2/(n_i+n_e)$ yields $\Delta
n\ge 0$ on $(0,H_e)$. Indeed, $A(x)=\int_0^x\Delta n\,\dd\omega$ satisfies $A'\ge 2A/(n_i+n_e)$ and $A(0)=0$,
so an integrating factor gives $A\ge0$ and hence $A'\ge0$. By Lemma~\ref{flight:area},
the integrals $\int_0^{H_j}(p_j+n_j)\,\dd\omega$ are equal for $j=i,e$ (both equal the common energy difference
$E-M(E)$), forcing $H_i=H_e$ and $(p_i,n_i)\equiv(p_e,n_e)$, which contradicts the strict switch of
Lemma~\ref{jac:clocks}.

On the returning half, let $r_1$ be the interior coordinate at the switch duration $t_1$ of
Lemma~\ref{jac:clocks}. Pass to $u=(1-r)/(2r-1)\in[0,\infty)$, so that
\[
 \frac{\dd(t_0-s)}{\dd u}=\frac{(2r-1)^2}{J}=\frac{e^s n^2}{\rho}.
\]
Along the returning exterior leg, $(e^s n^2)_s = e^s n(2W_e-n) > 0$ because $n_e < 5W_e/3 < 2W_e$ by
Proposition~\ref{curv:signs}; hence $e^s n^2/\rho$ decreases strictly as $u$ increases (i.e.,
as $t_0-s$ increases). Suppose $J_i\le J_e$ on $[r_1,1]$. Then $\dd(t_0-s_i)/\dd u \ge \dd(t_0-s_e)/\dd u$ for
$0\le u\le u_1:=u(r_1)$. At the switch duration $t_1$, the strict speed order $z_i<z_e$ immediately before $t_0$
gives $s_{+,i}(t_1) > s_{+,e}(t_1)$ by integrating $(1-z)/2$ over $[t_1,t_0]$,
and hence $s_{-,i}(t_1)=t_1+s_{+,i}(t_1) > s_{-,e}(t_1)$. Thus the exterior is already on its returning leg at
the later elapsed time $s_{-,i}(t_1)$. Integrating the remaining-time derivatives from $u=0$ shows that the
exterior coordinate $u_e$ at elapsed time $s_{-,i}(t_1)$ is at least $u_1$. Consequently,
the interior value of $e^s n^2/\rho$ at $u_1$ (time $s_{-,i}(t_1)$) is at least the exterior value at $u_1$,
which is at least the exterior value at time $s_{-,i}(t_1)$, and therefore strictly exceeds the exterior value at
the earlier time $s_{-,e}(t_1)$. However, at $t=t_1$ both flights have the same $z$ and $\rho$, so
\[
 \frac{e^{s_-}n^2}{\rho}=\bigl(e^{s_+}L^2z\bigr)\frac{e^{t_1}(1-z)^2}{4\rho z}.
\]
The strict inequality $(e^{s_+}L^2z)_i > (e^{s_+}L^2z)_e$ at $t_1$ contradicts \eqref{jac:clock},
since $\Delta z\le 0$ on $[t_1,t_0]$ with strict inequality near $t_0$ forces
$\log\bigl((e^{s_+}L^2z)_i/(e^{s_+}L^2z)_e\bigr) < 0$.
\certref{cert_15_jacobi.py}{verify_clocks_and_columns}
{The two projective ratios on the open legs and the speed asymmetry $z$.}
{The check differentiates $r/(1-2r)$ and $(1-r)/(2r-1)$ and rewrites $n^2/(L^2z)$ in terms of $z$.
The positivity argument uses the clock and height orders above.}
\end{proof}

\begin{lemma}[Logarithmic derivatives at the turn]\label{jac:columns}
On a single ordinary flight with the regularity of Lemma~\ref{jac:coordinates},
take the moving equal-height cuts of Lemma~\ref{jac:clocks}. On each leg let $u\ge 0$ be outward time from the
turn, and let $C_\pm,S_\pm$ solve the conjugated Jacobi equation
\[
 y_{uu}=\bigl(\tfrac14-W'\bigr)y,\qquad
 (C_\pm,C_{\pm,u})(0)=(1,0),\qquad (S_\pm,S_{\pm,u})(0)=(0,1).
\]
At $u=\tau_\pm(t)$ set $a=C_+/S_+$, $h=C_-/S_-$, $\mathcal M=a+h$, and $N=a-h$.
The inward logarithmic derivatives $a,h$ decrease according to
\begin{equation}\label{jac:ah}
 \dot a=-F\,\theta(w),\qquad \dot h=-F e^{-t}\eta(w),\qquad
 \theta(w)=\frac{w}{(1+w)^2},\qquad \eta(w)=\frac{1+w}{w^2}.
\end{equation}
All four quantities $a,h,\mathcal M,N$ have finite limits as $t\uparrow t_0$.
Now take two such flights with $t_{0,E}>0$ matched through order two. Using the terminal values at $t=t_0$,
$\lambda=W'(H)$, and the Taylor quadratic $P$ of Lemma~\ref{jac:integral},
\begin{equation}\label{jac:turn}
 4J(c)=\mathcal M,\qquad J'(c)=-N,\qquad
 P(0)=\Delta\frac{a^2+\lambda-1/4}{\mathcal M},\qquad
 P(1)=\Delta\frac{h^2+\lambda-1/4}{\mathcal M},
\end{equation}
and
\begin{equation}\label{jac:incoming}
 J_e(c)R'(c)=g_0N_e-N_i
             =2(h_i-g_0h_e)=-2(a_i-g_0a_e).
\end{equation}
\end{lemma}

\begin{proof}
Multiplying any solution of $u_{ss}+u_s+W'(\omega)u=0$ by $e^{s/2}$ yields $y_{ss}=(\tfrac14-W')y$.
Applied to the signed velocity $v=\omega_s$ (which vanishes at the turn with $v_s(s_+(0))=-W(H)$),
this identifies the sine solutions at $u=\tau_\pm(t)$ as
\[
 S_+(\tau_+)=\frac{e^{-\tau_+/2}p}{W(H)},\qquad
 S_-(\tau_-)=\frac{e^{\tau_-/2}n}{W(H)}.
\]
The conjugated column of value $1$ at the turn that vanishes at the cut $u=\tau$ is $C(u)-[C(\tau)/S(\tau)]S(u)$,
whose inward logarithmic derivative at the turn is $C(\tau)/S(\tau)$. By the unit Wronskian $C S_u - C_u S = 1$,
we have $(C/S)_u=-1/S^2$. Multiplying by $\dot\tau_\pm=(1\mp z)/2$ and expressing $p,n$ via $L,z,w$ gives
\eqref{jac:ah}. Near the turn $W'$ is bounded, so $C(u)=1+O(u^2)$, $S(u)=u+O(u^3)$, and $C(u)/S(u)=1/u+O(u)$.
Integrating $\dot\tau_\pm=(1\mp z)/2$ with $z=t/6+O(t^3)$ yields $\tau_\pm=t/2\mp t^2/24+O(t^4)$, whence
\[
 a(t)=\frac{2}{t}+\frac{1}{6}+O(t),\qquad h(t)=\frac{2}{t}-\frac{1}{6}+O(t).
\]
Consequently $N(0)=1/3$ in the limit and $\Delta a(t),\Delta h(t)=O(t)$ as $t\downarrow 0$.

At full duration $t_0$, the conjugated columns $e^{s/2}V$ and $e^{s/2}U$ take equal values at the turn $s=s_+(0)$
and have elapsed-time logarithmic derivatives $a$ and $-h$ there. Differentiating $r=V/(U+V)$ at the turn gives
$4J(c)=a+h=\mathcal M$, and $Y_s/Y=-(1+J')/2$ gives $J'(c)=h-a=-N$. Eliminating $J''(c)$ from \eqref{jac:slope}
via $2J(c)J''(c)=4\lambda-1+J'(c)^2$ and evaluating $P(0)=d_0-\tfrac12 d_1+\tfrac18\beta$ and $P(1)=d_0+\tfrac12
d_1+\tfrac18\beta$ yields \eqref{jac:turn}. Differentiating $R=J_i/J_e$ at $c$ using $g_0=\mathcal M_i/\mathcal
M_e$ yields \eqref{jac:incoming}.

Finally, to pass to the original section when a pole is present, note that $p>n>0$ at $\omega=0$ by strict energy
loss \eqref{flight:loss}. Hence $F$ and $w$ have finite positive limits as $t\uparrow t_0$,
and \eqref{jac:ah} bounds $\dot a,\dot h$, ensuring finite limits for $a,h,\mathcal M,N$.
The velocity formulas give positive finite limits for $S_\pm$, and hence finite limits for $C_\pm$.
By Lemma~\ref{flight:regular}, the speeds and their ratios are smooth functions of $\sqrt\omega$ near $\omega=0$.
Since $-\dot\omega=pn/(p+n)$ has a positive limit as $t\uparrow t_0$, $\omega$ is comparable to $t_0-t$,
so the $t$-derivatives of the speed ratios are $O((t_0-t)^{-1/2})$ and therefore integrable up to $t_0$.
\certref{cert_15_jacobi.py}{verify_clocks_and_columns}
{The cut speeds, the conjugated column values and the slope identity at the turn.}
{The factors in~\eqref{jac:ah}, the two endpoint values of $P$ and the identities~\eqref{jac:incoming}.}
\end{proof}

\subsection{Curvature order and the quadratic envelope}

In outward distance from the turn $c=1/2$, the third derivative of $P-f$ equals $|1-2r|\Delta Z$.
We first prove that $\Delta Z(c)>0$ and that $\Delta Z$ crosses from positive to negative at most once along each
rising-slope segment up to the interior slope minimum $\theta_\mu$. At the turn,
\[
 \frac{Z_i(c)}{Z_e(c)}
 =\frac{W_i(H_i)W_i''(H_i)}{W_e(H_e)W_e''(H_e)}\,R(c)^{-3},
\]
and the product comparison of Lemma~\ref{flight:orders} alone does not control $R(c)^{-3}$.
We resolve this by enlarging $\mathcal U_i=(W_i'')^{-1/5}$ above the transition height $\omega_*$ of
Proposition~\ref{curv:signs} so that the modified ratio of inverse fifth roots of $Z$ has no local maximum
anywhere between the two passages of $\theta_\mu$; if the maximum of $R$ on a half occurs in its interior,
the modified ratio falls below $1$ somewhere on that half. A maximum of $R$ at $c$ with the modified ratio at
least $1$ there and its initial outward derivative nonnegative on that half is excluded by an outgoing
descent-time contradiction.

\begin{lemma}[Curvature order]\label{jac:curvature}
At the turn $r=c$, $\Delta Z(c)>0$. On either leg, moving outwards from $c$ up to the interior slope minimum
$\theta_\mu$, $\Delta Z$ changes sign at most once, and only from positive to negative.
The same sign order persists up to any farther point on the leg such that $W_i''\le 0$ throughout the segment
between that point and $\theta_\mu$.
\end{lemma}

\begin{proof}
\proofstep{1}{The stationary-point test}
Where $W''>0$, set $\mathcal U=(W'')^{-1/5}$ and $Q=e^{s/10}\sqrt J\,\mathcal U$. By \eqref{jac:basic},
$Q_i/Q_e=(Z_e/Z_i)^{1/5}$. Let $\mathcal J=\partial_s^2+\partial_s+W'$ be the Jacobi operator.
Since $\mathcal J Y=0$ and $e^s Y^2 J=\rho$, any smooth function $q(r)$ satisfies $\mathcal J[Yq]=YJ^2 q''(r)$.
Because $YQ=\sqrt\rho\,e^{-2s/5}\mathcal U(\omega)$, the operator identity \eqref{curv:expression} gives,
for any positive $C^2$ function $\mathcal U(\omega)$,
\begin{equation}\label{jac:root}
 \frac{J^2 Q''}{Q}=W'-\frac{6}{25}-\left(W+\frac{4}{5}v\right)\frac{\mathcal U_\omega}{\mathcal U}
                      +v^2\frac{\mathcal U_{\omega\omega}}{\mathcal U}.
\end{equation}
On the exterior, the right-hand side is strictly negative on both legs by Proposition~\ref{curv:signs}.
On the rising interior branch put $D_i=W_i'''/(5W_i'')>0$, and on the exterior put $D_e=-W_e'''/(5W_e'')>0$.
Differentiating $v=(1-2r)Y$ in $s$ off the turn gives $J'=1+2W/v-4J/(1-2r)$. Consequently,
at any stationary point of $Q_i/Q_e$ away from the turn, equating the logarithmic $r$-derivatives of $Q_i$ and
$Q_e$ yields
\[
 \frac{\tfrac35+W_i/v_i-D_i v_i}{J_i}
       =\frac{\tfrac35+W_e/v_e+D_e v_e}{J_e}.
\]
The two velocities $v_i,v_e$ have the same sign. Multiplying the exterior numerator by $v_e$ gives $W_e+\tfrac35
v_e+D_e v_e^2>0$, because $n_e<5W_e/3$ on the returning leg by Proposition~\ref{curv:signs}.
Hence the interior numerator times $v_i$ is also positive, i.e., $D_i v_i^2 < W_i+\tfrac35 v_i$.

\proofstep{2}{Modifying the interior comparison function}
Since $\lambda_i>1/4$, the last assertion of Proposition~\ref{curv:signs} supplies a height
$\theta_\mu<\omega_*<H_i$ with $W_i'(\omega_*)>\lambda_e$ such that the stationary-point implication
\eqref{curv:stat} holds on the rising branch below $\omega_*$, while $0\le \xi < D_i W_i$ on $[\omega_*,H_i]$,
where $\xi=\tfrac95\max(0,\tfrac14-W_i')$. Define $\bar{\mathcal U}_i(\omega)=\mathcal U_i(\omega)$ for
$\theta_\mu<\omega\le\omega_*$, and for $\omega_*\le\omega\le H_i$ set
\[
 \bar{\mathcal U}_i(\omega)=\mathcal U_i(\omega_*)
  \exp\!\left(-\int_{\omega_*}^\omega \frac{\xi(x)}{W_i(x)}\,\dd x\right).
\]
Since $W_i>0$ on the rising branch, $\bar{\mathcal U}_i$ is nonincreasing and strictly exceeds $\mathcal U_i$ on
$(\omega_*,H_i]$ because $-\xi/W_i > -D_i = \mathcal U_{i,\omega}/\mathcal U_i$. Keeping both flights unchanged,
put $\bar Q_i=e^{s_i/10}\sqrt{J_i}\,\bar{\mathcal U}_i$ and $\bar Z_i=2Y_i\bar{\mathcal U}_i^{-5}/J_i^2$.

On the replaced interval $(\omega_*,H_i]$, the right-hand side of \eqref{jac:root} for $\bar{\mathcal U}_i$ is
strictly positive. Indeed, where $\xi>0$, put $l=W_i'<1/4$ and $x=\xi v_i/W_i$; then \eqref{jac:root} becomes
\[
 l-\frac{6}{25}+\xi+\frac{4}{5}x+\left(1+\frac{l}{\xi}-\frac{W_i\xi_\omega}{\xi^2}\right)x^2.
\]
Setting $s_\xi = l+\xi = \tfrac14 + \tfrac45(\tfrac14-l)$, completing the square gives $s_\xi \ge \tfrac15 +
\tfrac25\sqrt{\tfrac14-l}$, which implies $(l-\tfrac{6}{25}+\xi)(l+\xi)-\tfrac{4}{25}\xi = s_\xi^2-\tfrac25
s_\xi+\tfrac{4}{25}l \ge 0$. Since $l-\tfrac{6}{25}+\xi>0$, dropping the strictly positive coefficient
$-W_i\xi_\omega/\xi^2 = \tfrac95 W_i W_i''/\xi^2 > 0$ already leaves a nonnegative quadratic in $x$ with positive
constant term. Where $\xi=0$, we have $l\ge 1/4 > 6/25$, so \eqref{jac:root} reduces to $l-6/25>0$.
The first derivative joins continuously if $\xi$ reaches zero strictly above $\omega_*$,
while at $\omega_*$ the height derivative jumps strictly upwards since $-\xi(\omega_*)/W_i(\omega_*) >
-D_i(\omega_*)$; in increasing $r$ on either leg this jump is multiplied by $|\dd\omega_i/\dd r|>0$ and remains
strictly positive.

It follows that the modified ratio
\[
 \mathcal H=\frac{\bar Q_i}{Q_e}=\left(\frac{Z_e}{\bar Z_i}\right)^{1/5}
\]
has no local maximum between the two passages of $\theta_\mu$. At any smooth stationary point,
$\mathcal H''/\mathcal H = \bar Q_i''/\bar Q_i - Q_e''/Q_e > 0$ by Step~1 and \eqref{jac:root} (including at the
turn $c$, where $\xi=0$, and on both sides of a $C^1$ join where $\xi$ vanishes).
At the corner $\omega_i=\omega_*$, the outward derivative jumps strictly upwards in whichever direction one
traverses the corner. Consequently, once the derivative of $\mathcal H$ in either direction of travel is
nonnegative, $\mathcal H$ increases strictly until the next passage of $\theta_\mu$.

\proofstep{3}{Comparing $\mathcal H$ and $R$}
Put $B=\sqrt R$, $B_0=B(c)$, and $\delta_j=\tfrac14-W_j'$ at common $r$.
Let $s_e$ denote exterior elapsed time and $u=|s_e-s_e(c)|$ outward exterior time from the turn.
Using $(\sqrt J)''/\sqrt J=-\delta/J^2$ from \eqref{jac:slope}, we obtain
\begin{equation}\label{jac:B}
 B_{uu}=\delta_e B-\frac{\delta_i}{B^3},\qquad
 \frac{\dd(s_i-s_e)}{\dd s_e}=\frac{1}{R}-1.
\end{equation}
Suppose the maximum of $R$ over one closed half is attained at an interior point $r_*$ with $R_*=R(r_*)>1$.
At $r_*$, $B_{uu}\le 0$ gives $\delta_i(r_*)\ge R_*^2\delta_e(r_*)$, so $W_i'(\omega_i(r_*)) <
W_e'(\omega_e(r_*))\le \lambda_e < W_i'(\omega_*)$ and hence $\omega_i(r_*)<\omega_*$.

We claim that on the rising-slope segment between $r_*$ and the passage of $\omega_*$ there is a point with
$\mathcal H<1$. Travel towards the turn starting at $r_*$ (or starting at the passage of $\theta_\mu$ if
$\theta_\mu$ lies between $r_*$ and the turn). The gain in $W_i'$ up to $\omega_*$ exceeds
\[
 \delta_i(r_*)-\delta_e(c) \ge R_*^2\delta_e(r_*)-\delta_e(c) > R_*\bigl[\delta_e(r_*)-\delta_e(c)\bigr].
\]
On the other hand, if $Z_i=\bar Z_i\le Z_e$ throughout this segment, then $|(W')_r|=\tfrac12|1-2r|J|Z|$ bounds
the interior slope gain by $R_*$ times the exterior slope gain over the same $r$-interval,
which is at most $R_*[\delta_e(r_*)-\delta_e(c)]$, a contradiction.

\proofstep{4}{Strict inequality at the turn}
Suppose for contradiction that $\mathcal H(c)\ge 1$. On at least one of the two halves the initial outward
derivative of $\mathcal H$ at $c$ is nonnegative, so by Step~2, $\mathcal H$ increases strictly out to
$\theta_\mu$ and stays strictly above $1$ throughout that rising segment. By Step~3,
$R$ cannot attain its maximum over that closed half at an interior point; since $\max R > 1$ by
Lemma~\ref{jac:positive} and $R=1$ at the section, the maximum must be attained at $c$, giving $B_0>1$.

Because $\lambda_i>1/4$, \eqref{jac:B} gives $B_{uu}(c)>0$. Hence on any half where $B$ attains its maximum at
$c$, its initial outward derivative $B_u(c)$ must be strictly negative. Put $a_0=B_{s_e}(c)$.
At $c$ the time derivatives of both heights vanish, so \eqref{jac:B} yields
\[
 (\log\mathcal H)_{s_e}(c)=\frac{a_0}{B_0}-\frac{1-B_0^{-2}}{10}.
\]
On the returning half, $B_u(c)<0$ means $a_0<0$, which makes $(\log\mathcal H)_{s_e}(c)<0$,
so the half in question cannot be the returning half. It must therefore be the outgoing half,
where $B_u(c)=-a_0<0$ and $(\log\mathcal H)_u(c)=-(\log\mathcal H)_{s_e}(c)\ge 0$, yielding
\begin{equation}\label{jac:small}
 0<a_0\le \frac{B_0-B_0^{-1}}{10}.
\end{equation}
On the outgoing half we have $B\le B_0$ everywhere and
\[
 \delta_i\le \delta_e(c)+B_0^2\bigl[\delta_e-\delta_e(c)\bigr].
\]
Indeed, between $c$ and the passage of $\omega_*$ we have $W_i'\ge W_i'(\omega_*)>\lambda_e$,
so $\delta_i<\delta_e(c)$; from $\omega_*$ to $\theta_\mu$, integrating $|(W')_r|=\tfrac12|1-2r|J|Z|$ with
$Z_i=\bar Z_i\le Z_e$ and $J_i\le B_0^2 J_e$ gives the stated bound; and beyond $\theta_\mu$,
Lemma~\ref{proj:valley} implies that $\theta_\mu$ is the global minimum of $W_i'$ (since $W_i'\ge\mu$ outside the
single sublevel interval), so $\delta_i$ never exceeds its value at $\theta_\mu$ even if earlier stationary
points exist, whereas $\delta_e$ increases strictly outwards.

Since $B=1$ at the outgoing section $r=0$, $B$ must descend from $B_0$ to $\sqrt{B_0}$.
Until the first passage of $\sqrt{B_0}$, we have $B\ge\sqrt{B_0}$, so $(\delta_e-\delta_e(c))(B-B_0^2/B^3)\ge 0$
and \eqref{jac:B} gives
\[
 B_{uu}\ge \delta_e(c)\bigl(B-B^{-3}\bigr)>0.
\]
Hence $B_u$ stays strictly negative (and increases strictly) before this first passage.
Integrating against $-2B_u$ from $B=B_0$ to $B=\sqrt{B_0}$ gives
\[
 a_0^2\ge \delta_e(c)\bigl(B_0^2+B_0^{-2}-B_0-B_0^{-1}\bigr)
 >\tfrac34\,\delta_e(c)\bigl(B_0-B_0^{-1}\bigr)^2,
\]
because the difference between the two right-hand sides is $\tfrac14\delta_e(c)(B_0+B_0^{-1}-2)^2>0$ for $B_0>1$.
Combining this with \eqref{jac:small} forces $\delta_e(c)<1/75$.

We now bound the outgoing exterior duration. The function $(\mu-W_e')^{-2/3}$ is concave on $(0,H_e]$ and
vanishes at $0$; comparing with its chord from the origin gives, independently of the assumption on $\mathcal H(c)$,
\begin{equation}\label{jac:chord}
 \mu-W_e'(x)\le (\mu-\lambda_e)\left(\frac{H_e}{x}\right)^{3/2},\qquad 0<x\le H_e.
\end{equation}
Integrating \eqref{jac:chord} over $[H_e/9,H_e]$ and using $W_e(H_e/9)>0$ yields
\[
 \frac{W_e(H_e)}{H_e} > \frac{8}{9}\mu - 4(\mu-\lambda_e)
 > \frac{2}{9}-\frac{4}{75} > \frac{1}{4+e^{5/4}},
\]
where the middle step replaces $\mu<1/4$ by $1/4$ (since $\tfrac89\mu-4(\mu-\lambda_e)$ decreases in $\mu$) and
applies $\delta_e(c)<1/75$. In outward exterior time $u$, the drop $y(u)=H_e-\omega_e$ satisfies $y(0)=y_u(0)=0$
and $y_{uu}-y_u+y/4 \ge W_e(H_e)$ (since $W_e(H_e)-W_e(\omega_e)\le y/4$).
Convolving with the positive Green kernel $u e^{u/2}$ gives $y(u)\ge W_e(H_e)[4+(2u-4)e^{u/2}]$.
At $u=5/2$ this exceeds $H_e$, so the outgoing exterior duration is strictly less than $5/2$.
Because $B_{uu}>0$ up to the descent to $\sqrt{B_0}$, the drop in $B$ up to this first passage is strictly less
than $\tfrac52 a_0 \le \tfrac14(B_0-B_0^{-1})$. Writing $X=\sqrt{B_0}>1$, we have
\[
 4X^2(X^2-X)-(X^4-1)=(X-1)^2(3X^2+2X+1)>0,
\]
so $\tfrac14(B_0-B_0^{-1}) < B_0-\sqrt{B_0}$, contradicting the descent to $\sqrt{B_0}$. Thus $\mathcal H(c)<1$.

\proofstep{5}{Returning to the original ratio}
Step~4 yields $Q_i(c)/Q_e(c)\le \mathcal H(c)<1$, so $\Delta Z(c)>0$.
We claim that the unmodified ratio $Q_i/Q_e$ cannot have a local maximum of value at least $1$ on either open
rising-slope leg. Below $\omega_*$ this is ruled out by Step~1 and \eqref{curv:stat}.
At a putative local maximum at height $\omega_a\in[\omega_*,H_i)$, repeat the replacement of Step~2 starting at
$\omega_a$ instead of $\omega_*$. The resulting ratio $\mathcal H_a$ equals $Q_i/Q_e\ge 1$ at $\omega_a$,
has strictly positive initial derivative towards the turn (by the strict upward corner jump at $\omega_a$),
and has no local maximum between $\omega_a$ and the turn. Hence $\mathcal H_a(c)>1$.
Yet $\mathcal H_a(c)=\mathcal H(c)\,\mathcal U_i(\omega_a)/\bar{\mathcal U}_i(\omega_a)\le \mathcal H(c)<1$
because the exponential integral from $\omega_a$ to $H_i$ is shared by both replacements, a contradiction.

Since $Q_i/Q_e$ starts strictly below $1$ at $c$ and diverges to $+\infty$ as $\omega_i\downarrow\theta_\mu$
(where $W_i''\to 0^+$), its sublevel $\{Q_i/Q_e<1\}$ on each rising leg is a single open interval extending from
$c$ to a unique crossing point. On any farther segment where $W_i''\le 0$,
we have $Z_i\le 0 < Z_e$ and hence $\Delta Z<0$ throughout.
\certref{cert_15_jacobi.py}{verify_curvature_and_envelope}
{The Jacobi operator, the modified logarithmic derivative, $B=\sqrt{J_i/J_e}$ and the outgoing time kernel.}
{The transformed curvature and ratio equations, the square estimates,
the kernel identities and the rational comparison using $e^{5/4}$.}
\end{proof}

\begin{lemma}[Quadratic envelope]\label{jac:envelope}
On either half ($[0,c]$ or $[c,1]$), we have $P\ge f$ under either of the following two conditions:
\begin{enumerate}
 \item The curvature sign order of Lemma~\ref{jac:curvature} holds all the way to the section endpoint of that
 half, and $P$ is nonnegative at that endpoint.
 \item The maximum of $R=J_i/J_e$ on the closed half is strictly greater than $1$ and is attained in the open half.
\end{enumerate}
Under either condition, $P>f$ strictly off the turn near $c$. In particular, if $d_0\le 0$,
then $P\ge f$ on both halves and $\tfrac32\beta+4d_0\ge 0$.
\end{lemma}

\begin{proof}
In outward distance from $c$, the third derivative of $P-f$ equals $|1-2r|\Delta Z$,
while $P-f$ and its first two derivatives vanish at $c$. Under condition~(1),
$\Delta Z$ is positive near $c$ and changes sign at most once, from positive to negative.
Successive integration shows that $P-f$ initially increases strictly from $0$,
and if it ever decreases it must continue to decrease to the endpoint. Since $f=0$ at the section endpoint,
$P\ge 0$ there forces $P-f\ge 0$ throughout the half.

Under condition~(2), let $r_*$ be an interior maximizer of $R$ on the half with $R(r_*)>1$. By \eqref{jac:B},
$\Lambda[J_i](r_*)<\Lambda[J_e](r_*)<\mu$, so $\omega_i(r_*)$ lies in the sublevel $\{W_i'<\mu\}$ and therefore
strictly above $b_\mu$. Hence if $\theta_\mu$ lies between $r_*$ and $c$,
then $W_i''\le 0$ throughout the segment between $r_*$ and $\theta_\mu$.
Lemma~\ref{jac:curvature} therefore gives the single-crossing sign order of $\Delta Z$ on the entire segment
between $c$ and $r_*$.

By \eqref{jac:slope} and $W_e'<1/4$, $\sqrt{J_e}$ is strictly positive and strictly concave on $[0,1]$,
so its tangent line at $c$ stays strictly positive on $[0,1]$. Normalize this tangent to value $1$ at $c$ and
introduce the projective coordinate change
\[
 L(r)=1+\frac{J_e'(c)}{2J_e(c)}(r-c),\qquad
 y=\frac{r-c}{L(r)},\qquad
 \widetilde A(y)=\frac{A(r)}{L(r)^2}.
\]
Since $\dd y/\dd r=L^{-2}$, direct differentiation gives
\[
 \widetilde A_y=A'-\frac{2L'}{L}A,\qquad
 \widetilde A_{yy}=L^2A''-2LL'A'+2(L')^2A,
\]
so $\Lambda[\widetilde A](y)=\Lambda[A](r)$ and $\partial_y^3\widetilde A=L^4 A'''$.
For $A=J$ the first equality is M\"obius invariance of the Schwarzian under $r\mapsto y$.
At $y=0$, $\widetilde J_{e,y}(0)=0$ and $\widetilde
J_{e,yy}(0)=2(\lambda_e-\tfrac14)/J_e(c)<0$. Because $\partial_y^3\widetilde J_e=L^4(1-2r)Z_e$ is positive on the
outgoing half and negative on the returning half, $\widetilde J_{e,yy}$ achieves its maximum on the half at
$y=0$; hence $\widetilde J_e$ is strictly concave on the transformed interval $[y(0),y(1)]$. Moreover,
$\lambda_i>1/4$ implies
\[
 \widetilde J_{i,yy}(0)=\frac{2(\lambda_i-1/4)+\widetilde J_{i,y}(0)^2/2}{J_i(c)}>0,
\]
so $\widetilde f_{yy}(0)>0$. At the interior maximizer $y_*=y(r_*)$ of $\widetilde f/\widetilde J_e=R-1>0$,
concavity of $\widetilde J_e$ forces $\widetilde f_{yy}(y_*)\le (R(r_*)-1)\widetilde J_{e,yy}(y_*)<0$.
Moving outwards from $y=0$ to $y_*$, the third derivative of $\widetilde f$ in outward distance equals
$-L^4|1-2r|\Delta Z$, so $\widetilde f_{yy}$ initially decreases and then may increase; its maximum on the closed
segment between $0$ and $y_*$ is therefore attained at $y=0$. (This applies equally on the outgoing half,
where reversing the sign of $y$ negates the third derivative while preserving the second derivative.)

Consequently, the central Taylor quadratic $\widetilde P(y)$ of $\widetilde f$ at $y=0$ satisfies $\widetilde
P\ge\widetilde f$ on the segment between $0$ and $y_*$, and its outward derivative at $y_*$ is at least that of
$\widetilde f$. Farther out (beyond $y_*$ up to the section), $\widetilde f\le (R(r_*)-1)\widetilde J_e$,
and concavity of $\widetilde J_e$ bounds the right-hand side above by the tangent line to $\widetilde f$ at
$y_*$. Since $\widetilde P$ is strictly convex ($\widetilde P_{yy}=\widetilde f_{yy}(0)>0$),
it stays strictly above that tangent line beyond $y_*$. Multiplying $\widetilde P(y)\ge\widetilde f(y)$ by
$L(r)^2$ yields a quadratic in $r$ matching the Taylor data of $f$ at $c$, namely $P(r)$,
proving $P\ge f$ on the full half.

If $d_0\le 0$, Lemma~\ref{jac:positive} places a maximum as in condition~(2) on both open halves,
yielding $P\ge f$ on $[0,1]$. Since $f(0)=f(1)=0$, it follows that $P(0),P(1)\ge 0$ and hence
\[
 \tfrac32\beta+4d_0=6\bigl[P(0)+P(1)\bigr]-8d_0\ge 0.
\]
Under either test, Lemma~\ref{jac:curvature} gives $\Delta Z(c)>0$ and therefore $P-f>0$ strictly off $c$ near $c$.
\certref{cert_15_jacobi.py}{verify_curvature_and_envelope}
{$y=(r-c)/L$ and $\widetilde K=K/L^2$ with $L$ affine and $L(c)=1$.}
{The check gives $\dd y/\dd r=L^{-2}$, invariance of $\Lambda$ and $\widetilde K_{yyy}=L^4 K'''$.
The maximum and tangent arguments are given above.}
\end{proof}

\subsection{Constant-slope comparison and the switch dichotomy}

To treat the remaining case $d_0>0$, we collect explicit formulas for constant-slope (affine) flights,
compare the exterior against the fixed reference slopes $31/128$ and $2/9$,
and establish the returning-derivative test that forces the switch to be early.

\begin{lemma}[Affine and exterior estimates]\label{jac:affinebounds}
Use the moving cuts and turn columns of Lemmas~\ref{jac:clocks} and~\ref{jac:columns}.
For a constant-slope flight with slope $1/4-\delta$ ($0\le\delta<1/4$), put $E_t=e^{t/2}$,
$C=\cosh(t\sqrt\delta)$, and $S=\sinh(t\sqrt\delta)/\sqrt\delta$ (with $S=t$ when $\delta=0$). For every $t>0$,
the affine cut quantities are
\begin{equation}\label{jac:affine}
\begin{aligned}
 a&=\frac{(E_t-C)/2-\delta S}{E_t-C-S/2},&
 h&=\frac{(C-E_t^{-1})/2-\delta S}{E_t^{-1}-C+S/2},\\
 F&=\left[\frac{1}{a^2-\delta}-\frac{e^{-t}}{h^2-\delta}\right]^{-1},&
 \mathcal R&=\left[1-\frac{a^2-\delta}{F}\right]^{-1/2}.
\end{aligned}
\end{equation}
Use a subscript $[\nu]$ for affine slope $1/4-\nu$. In this section denote by a star subscript the affine values
at slope $31/128$, with $\delta_*=\kappa^2=1/128$ ($\kappa>0$), and by subscript $b$ the affine values at slope
$2/9$ ($\delta=1/36$). Then the projected exterior satisfies, for all $0<t\le t_0$,
\begin{equation}\label{jac:N}
 0<N_e(t)\le N_*(t)<\frac12-\kappa,\qquad h_e(t)\ge h_*(t)>\kappa.
\end{equation}
On any ordinary flight with the regularity of Lemma~\ref{jac:coordinates},
define $m=(\log\mathcal R)^{\!\cdot}$ and $\sigma=W/[L(1-z^2)]$. For all $0<t<t_0$,
\begin{equation}\label{jac:Ndot}
 \dot N=(-\dot h)\bigl(1-e^t\mathcal R^{-3}\bigr),
\end{equation}
\begin{equation}\label{jac:m}
 m=1-4z\sigma,\qquad \dot z=\frac{(1-z^2)m}{2},\qquad
 4z\dot m=(4W'-1+m^2)z^2+(1-m)(1-3m).
\end{equation}
For each affine slope in $(0,1/4]$, $z_e$ can cross its affine comparator only downwards.
On $0<t<t_0$ we have $m_e<1/2$, and $m_e\le 1/3$ wherever $z_e\le z_b=\tanh(t/6)$. Finally,
with $\delta=1/4-\lambda_e$, the full-duration outgoing column satisfies
\begin{equation}\label{jac:amax}
 a_e<\frac12+\frac{2}{t_0}+\delta,\qquad
 a_e<\frac{11}{20}+\delta\quad(t_0\ge 8).
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{1}{Constant slopes}
On the constant-slope arc of Lemma~\ref{flight:affine}, the force takes equal values at the two cuts of a common
height, so $W_+(\tau_+)=W_-(\tau_-)$. Writing the conjugated speeds via $C_\pm=\cosh(\tau_\pm\sqrt\delta)$ and
$S_\pm=\sinh(\tau_\pm\sqrt\delta)/\sqrt\delta$ gives $E_t(C_+-S_+/2)=C_-+S_-/2$.
Applying the hyperbolic addition formulas at $\tau_++\tau_-=t$ yields the first two formulas in
\eqref{jac:affine}, and the identity $C_\pm^2-\delta S_\pm^2=1$ combined with $S_+^2=(a^2-\delta)^{-1}$ and
$S_-^2=(h^2-\delta)^{-1}$ yields the expressions for $F$ and $\mathcal R$.

Both denominators in the first line of \eqref{jac:affine} are strictly positive for $t>0$: indeed
$D_+(t)=E_t-C-S/2$ satisfies $D_+(0)=0$ and $\dot D_+-\tfrac12 D_+=(\tfrac14-\delta)S$,
so $D_+(t)=(\tfrac14-\delta)e^{t/2}\int_0^t e^{-v/2}S(v)\,\dd v>0$, and replacing $1/2$ by $-1/2$ yields
positivity of $E_t^{-1}-C+S/2$. The denominators in the second line are positive because $S_\pm>0$ and $p>n>0$.
For $0<\delta<1/4$, letting $t\to\infty$ gives
\[
 a\to\frac12,\qquad h\to\sqrt\delta,\qquad F\to\frac14-\delta,
\]
since $E_t/C\to\infty$ and $C/S\to\sqrt\delta$ give the first two limits.
As $a=\sqrt\delta\coth(\tau_+\sqrt\delta)\to 1/2>\sqrt\delta$, $\tau_+$ stays bounded, $\tau_-\to\infty$,
and $e^{-\tau_-/2}S_-\to0$. This proves the limit of $F$ and gives $\mathcal R\to\infty$.
Specializing \eqref{jac:affine} to slope $2/9$ ($\delta=1/36$) yields
\[
 \mathcal R_b=e^{t/3},\qquad z_b=\tanh(t/6),\qquad
 F_b=\frac{2}{9}\bigl(1-e^{-t/3}\bigr)^{-3}.
\]

\proofstep{2}{Order of the exterior response}
In the cooperative comparison system of Lemma~\ref{flight:response} (cf.~\cite{Smith}),
the input is the force slope $W'$ at the sampled cut. In the cooperative coordinates
$\bigl(z,-\sigma-j(z)\bigr)$, the derivative of the right-hand side of $\dot z$ with respect to the second
coordinate is $2z(1-z^2)>0$. Since $W_e'<31/128$ by Lemma~\ref{curv:exterior},
forward comparison from the turn gives $z_e\le z_*$ and hence $(\log(F_e/F_*))^{\!\cdot}=w_*-w_e\le 0$ with
initial ratio $1$, so $F_e\le F_*$.

For any constant slope $\lambda\in(0,1/4]$, the sampled exterior slope $W_e'$ decreases strictly as $t$
increases. If $\lambda_e\le\lambda$, forward comparison from the turn gives $z_e<z_\lambda$ for all $t>0$.
If $\lambda_e>\lambda$, then both cooperative coordinates of the exterior start strictly above their affine
counterparts; hence $z_e$ can meet $z_\lambda$ only after $W_e'$ has already dropped strictly below $\lambda$.
If the first meeting precedes the section, then at that meeting $\dot z_e\le\dot z_\lambda$,
so the positive coupling derivative $2z(1-z^2)>0$ forces the second coordinate of the exterior weakly below its
affine value. From that time onward, the strict input order $W_e'<\lambda$ maintains $z_e<z_\lambda$ at all later
durations, up through the section pole by the persistence property in Lemma~\ref{flight:response}.

\proofstep{3}{Bounds on the exterior columns}
At equal outward time $u>0$ up to the end of the shorter leg, $p_e>n_e$ at equal height places the outgoing
exterior height strictly below the returning one. Hence the outgoing leg is shorter and its potential $1/4-W_e'$
is strictly larger at equal outward time. Since $C/S$ decreases in $u$ (as $(C/S)_u=-1/S^2<0$) and increases with
a positive potential at fixed $u$ (by Sturm comparison~\cite{Sturm} applied to $S$,
with common initial asymptote $1/u$), we obtain $a_e>h_e$, i.e., $N_e>0$.

By \eqref{jac:ah}, $F_e\le F_*$, and $z_e\le z_*$ (so $w_e\ge w_*$ and $\eta(w_e)\le\eta(w_*)$),
we have $0<-\dot h_e\le -\dot h_*$. Integrating from $0$ with $h_e-h_*\to0$ as $t\downarrow0$ gives $h_e(t)\ge
h_*(t)>\kappa$ (since $h_*$ decreases strictly to $\sqrt{\delta_*}=\kappa$). Moreover,
\eqref{jac:ah} gives $\dot a/\dot h=e^t\theta(w)/\eta(w)=e^t\mathcal R^{-3}$, which yields \eqref{jac:Ndot}.
For the star comparator, $\lambda_*=31/128>2/9$ implies $\mathcal R_*>\mathcal R_b=e^{t/3}$,
so $1-e^t\mathcal R_*^{-3}>0$. Whenever $1-e^t\mathcal R_e^{-3}>0$, both factors on the right-hand side of
\eqref{jac:Ndot} are bounded above by their star values; elsewhere $\dot N_e\le 0 < \dot N_*$.
Integrating from $N_e(0)=N_*(0)=1/3$ and taking the limit $N_*(\infty)=\tfrac12-\kappa$ proves \eqref{jac:N}.

\proofstep{4}{Evolution of the logarithmic speed ratio}
From Lemma~\ref{flight:response}, $\dot\omega=-pn/L=-L(1-z^2)/4$ and $\dot L=W$.
Differentiating $\log(p/n)$ and $z=(p-n)/(p+n)$ using the speed equations yields $m=1-4z\sigma$ and $\dot
z=(1-z^2)m/2$; differentiating $m$ once more gives \eqref{jac:m}. Since $m(0)=1/3$ and at $m=1/2$ the right-hand
side of \eqref{jac:m} is $(4W'-3/4)z^2-1/4 < (z^2-1)/4 < 0$ for $W'<1/4$ and $0<z<1$,
we have $m_e<1/2$ on $(0,t_0)$. Furthermore, \eqref{jac:m} rearranges identically to
\[
 (m-\tfrac13)^{\!\cdot}
 +\left[\frac{3(1-m)}{4z}-\frac{z(m+1/3)}{4}\right](m-\tfrac13)
 =z\bigl(W'-\tfrac29\bigr).
\]
As $t\downarrow 0$, the coefficient of $m-\tfrac13$ is $3/t+O(t)$ by the turn expansions,
so the integrating factor is asymptotic to a positive constant multiple of $t^3$. On the exterior,
$W_e'-\tfrac29$ changes sign at most once, from positive to negative; hence the same holds for $m_e-\tfrac13$ and
therefore for $\log\mathcal R_e - t/3$. In particular, wherever $z_e\le z_b$ (equivalently $\log\mathcal R_e\le
t/3$), $m_e-\tfrac13$ cannot be positive, so $m_e\le 1/3$. For the star comparator,
$W_*'=31/128>2/9$ makes $\mathcal R_* e^{-t/3}$ strictly increasing.

\proofstep{5}{A Dirichlet trial bound for $a_e$}
Set $\delta=1/4-\lambda_e\ge\delta_*$ and $\tau_e=\tau_{+,e}(t_0)$. In outward time $u\in[0,\tau_e]$,
the outgoing drop $y=H_e-\omega_e$ satisfies $y(0)=y_u(0)=0$, $y_{uu}=y_u+W_e$, and $y_{uuu}=(1-W_e')y_u+W_e>0$.
Double integration from $0$ shows that $y/u^2$ increases on $(0,\tau_e]$,
so $\omega_e(u)/H_e = 1 - y(u)/H_e \ge 1 - (u/\tau_e)^2$. By \eqref{jac:chord} and $(H_e/x)^{3/2}\ge 1$ (which
allows replacing $\mu$ by $1/4>\mu$),
\[
 \delta_e(u)=\frac14-W_e'(\omega_e(u))
 \le \delta\bigl[1-(u/\tau_e)^2\bigr]^{-3/2}.
\]
Truncate the leg at any $\tau'\in(0,\tau_e)$. The conjugated column \[
b_*(u)=C_+(u)-[C_+(\tau')/S_+(\tau')]S_+(u) \] satisfies $b_*(0)=1$, $b_*(\tau')=0$,
and minimizes the Dirichlet energy \[ \int_0^{\tau'}(b_u^2+\delta_e b^2)\,\dd u \] over all continuous,
piecewise $C^1$ functions with the same boundary values (cf.~\cite[Ch.~V]{GelfandFomin}),
since subtracting $b_*$ and integrating by parts leaves a nonnegative quadratic form on the difference; the
minimum value is precisely $C_+(\tau')/S_+(\tau')$.

For any $0<d<\tau_e$ and $\tau'\in[d,\tau_e)$, test the piecewise linear function $b(u)=\max(1-u/d,0)$ and bound
$\delta_e(u)\le\delta[1-(u/d)^2]^{-3/2}$ on $[0,d)$. Letting $\tau'\uparrow\tau_e$ and then extending to
$d=\tau_e$ by continuity gives
\[
 a_e\le \frac{1}{d}+(2-\tfrac{\pi}{2})d\delta,
\]
using the exact integral $\int_0^1(1-x)^2(1-x^2)^{-3/2}\,\dd x=2-\pi/2$ (evaluated via $x=(1-y^2)/(1+y^2)$).
For the affine comparator at slope $1/4$ ($\delta=0$), \eqref{jac:affine} gives the outgoing duration
\[
 \tau(t)=\frac{1}{a_{[0]}(t)}=2-\frac{t}{e^{t/2}-1}.
\]
Because $z_e\le z_{[0]}$, integrating $\dot\tau_+=(1-z)/2$ gives $\tau_e\ge\tau(t_0)$.
Choose $d=\tau(t_0)<2$ in the trial bound. Putting $x=t/2>0$, we have $\dd\tau/\dd x =
2[(x-1)e^x+1]/(e^x-1)^2>0$, so $\tau$ is strictly increasing; the bound $1/\tau(t)\le 1/2+2/t$ reduces to $e^x\ge
1+x+x^2/2$; and $e^4>45$ gives $\tau(8)>2-8/44=20/11$, hence $1/\tau(t_0)<11/20$ for $t_0\ge 8$.
Since $\pi/4>3/4$ implies $(2-\pi/2)d<1$, these estimates prove \eqref{jac:amax}.
\certref{cert_15_jacobi.py}{verify_affine_and_exterior}
{The affine column formulas, the moving-cut speed laws and the linear trial function.}
{The affine identities at slopes $2/9$ and $1/4$, the equation for $m$,
the trial integral $2-\pi/2<1/2$ and the time bound using $e^4>45$.}
\end{proof}

\begin{lemma}[Two tests for the returning derivative]\label{jac:late}
Suppose $d_0\ge 0$ and set $k=g_0-1\ge 0$. Call the switch of Lemma~\ref{jac:clocks} \emph{late} if $z_e(t_1)\le
z_b(t_1)=\tanh(t_1/6)$, and \emph{early} otherwise. Either of the following conditions implies $h_i<h_e$ at full
duration $t_0$:
\begin{enumerate}
 \item The switch is late.
 \item For every $0<t<t_0$, $m_e(t)<\dfrac{1+w_e(t)}{3+w_e(t)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{jac:clocks}, $g(t)>1$ on $(0,t_0)$. Put $w_c(t)=\max(w_b(t),w_e(t))$ in case~(1),
and $w_c(t)=w_e(t)$ in case~(2). In either case define $C(t)=F_e(t)e^{-t}\eta'(w_c(t))<0$.
Because $\eta''(w)=2(w+3)/w^4>0$, \eqref{jac:ah} and $\dot g=g(w_e-w_i)$ give
\[
 \Delta\dot h
 =F_e e^{-t}\bigl[\eta(w_e)-g\eta(w_i)\bigr]
 \le F_e e^{-t}\bigl[-(g-1)\eta(w_e)+\dot g\,\eta'(w_c)\bigr].
\]
Indeed, convexity of $\eta$ gives $\eta(w_i)\ge\eta(w_e)+(w_i-w_e)\eta'(w_e)$,
which establishes the inequality directly in case~(2) and whenever $w_c=w_e$. In case~(1),
the downward crossing direction of Lemma~\ref{jac:affinebounds} permits $w_b>w_e$ (i.e.\ $z_e>z_b$) only before
the late switch $t_1$, where $\dot g>0$; replacing $\eta'(w_e)$ by the larger value $\eta'(w_b)$ therefore
preserves the inequality. Rewriting yields
\[
 \bigl[\Delta h-(g-1)C\bigr]^{\!\cdot}\le (g-1)(\dot h_e-\dot C)<0.
\]
To verify the strict sign $\dot C-\dot h_e>0$, compute on each smooth piece of $w_c$ (where $\dot
w_c=-w_c(1+w_c)m_c$):
\[
 \frac{e^t(\dot C-\dot h_e)}{F_e}
 =\eta(w_e)-(1+w_e)\eta'(w_c)+\eta''(w_c)\dot w_c.
\]
Applying $\eta(w_e)\ge \eta(w_c)+(w_e-w_c)\eta'(w_c)$ cancels all terms in $w_e$ and bounds the right-hand side
from below by
\[
 \eta(w_c)-(1+w_c)\eta'(w_c)-w_c(1+w_c)m_c\eta''(w_c)
 =\frac{2(1+w_c)}{w_c^3}\bigl[1+w_c-(3+w_c)m_c\bigr]>0.
\]
In case~(1), $m_c\le 1/3$ by Lemma~\ref{jac:affinebounds} when $z_e\le z_b$ (so $w_c=w_e$),
and $m_c=m_b=1/3$ otherwise (so $w_c=w_b$), making $1+w_c-(3+w_c)m_c\ge \tfrac23 w_c>0$. In case~(2),
the hypothesis gives $1+w_e-(3+w_e)m_e>0$ directly.

The function $\Delta h-(g-1)C$ is continuous and piecewise differentiable across any switch in $w_c$.
Its initial limit as $t\downarrow 0$ is $0$, because $\Delta h=O(t)$, $g-1=O(t^2)$, $F_e=O(t^{-3})$,
and $\eta'(w_c)=O(t^2)$. Integrating separately on each smooth piece gives $\Delta h(t_0) < k C(t_0)\le 0$,
so $h_i<h_e$ at $t_0$.
\certref{cert_15_jacobi.py}{verify_switch_and_excess}
{$\eta(w)=(1+w)/w^2$ and the two bounds on $m_e$.}
{The check factors the derivative estimate using $1+w-(3+w)m_e$ and verifies the specialization at $m_e=1/3$.}
\end{proof}

\begin{lemma}[Switch location and returning maximum]\label{jac:earlymax}
If $d_0\ge 0$, then the switch is early and $\lambda_e>2/9$. At full duration $t_0$,
\begin{equation}\label{jac:Alower}
 a_i<g_0 a_e,\qquad h_i>g_0 h_e\ge h_e.
\end{equation}
Furthermore, on the returning half $[c,1]$, the ratio $R=J_i/J_e$ attains an interior maximum strictly greater
than $g_0$, and $P\ge f$ on $[c,1]$.
\end{lemma}

\begin{proof}
\proofstep{1}{A secant bound for $\theta$}
By Lemma~\ref{jac:clocks}, $G_0=F_i-F_e>0$ on $(0,t_0)$. Set $k=g_0-1\ge 0$, $u=n/p\in(0,1)$,
so that $w=u/(1-u)$, and define
\[
 \chi(u)=\theta'(w)=(1-u)^2(1-2u),\qquad \chi'(u)=-2(1-u)(2-3u).
\]
Define $\chi_0(t)$ to be the maximum of $\chi$ on the closed interval $[u_i,u_e]$ when $u_i\le u_e$,
and the minimum of $\chi$ on $[u_e,u_i]$ when $u_e<u_i$. Then $\chi_0$ is continuous and locally Lipschitz on
$(0,t_0)$, and by the mean value theorem the remainder $E_0=\theta(w_e)-\theta(w_i)-\chi_0(w_e-w_i)$ satisfies
$E_0\le 0$ everywhere (since $w$ increases strictly with $u$). For either choice $j\in\{i,e\}$,
writing $l$ for the opposite index, \eqref{jac:g} and \eqref{jac:ah} yield the exact identity
\[
 (\Delta a-\chi_0 G_0)^{\!\cdot}
 =-G_0\bigl[\theta(w_j)-\chi_0 w_j+\dot\chi_0\bigr]+F_l E_0
\]
almost everywhere on $(0,t_0)$.

Because $\chi$ decreases strictly on $(0,2/3]$ and increases strictly on $[2/3,1)$,
the active extremum $\chi_0(t)$ is one of three expressions: $\chi(u_i)$ with $u_i\le 2/3$,
$\chi(u_e)$ with $u_e\ge 2/3$, or the constant minimum $-1/27$ when $u_e\le 2/3\le u_i$.
At any tie between two of these locally Lipschitz branches, their derivatives agree almost everywhere on the set
of ties, so we may evaluate $\dot\chi_0$ using whichever active branch holds. In the first two cases,
choosing $j$ to match the active branch simplifies the bracket to
\[
 \theta(w_j)-\chi(u_j)w_j+\chi'(u_j)\dot u_j
 =2(1-u_j)\bigl[u_j^2+(3u_j-2)\dot u_j\bigr].
\]
For the interior ($u_i\le 2/3$), Lemma~\ref{curv:speed} gives $(n_i/p_i)'>0$ in height; since the cut height
decreases strictly with partial duration $t$, $\dot u_i<0$, whence $(3u_i-2)\dot u_i\ge 0$ and the bracket is
strictly positive. For the exterior ($u_e\ge 2/3$), \eqref{jac:m} gives $\dot u_e=-m_e u_e > -u_e$ (since
$m_e<1/2$), so $u_e^2+(3u_e-2)\dot u_e \ge u_e^2-(3u_e-2)u_e = 2u_e(1-u_e) > 0$.
On the constant piece $\chi_0=-1/27$, choosing $j=e$ (with $u_e\le 2/3$) gives $\theta(w_e)+\tfrac{1}{27}w_e>0$.

Hence $\Delta a-\chi_0 G_0$ decreases strictly on every compact subinterval of $(0,t_0)$. As $t\downarrow 0$,
we have $u=1-O(t)$, $\chi_0=O(t^2)$, $G_0=F_e(g-1)=O(t^{-1})$, and $\Delta a=O(t)$,
so $\Delta a-\chi_0 G_0\to 0$. At $t=t_0$, $u_i=u_e$ gives $\chi_0=\chi(u_e)$ and $G_0=k F_e$.
Passing to the endpoints yields $\Delta a(t_0) < k F_e(t_0)\chi(u_e(t_0))$.

\proofstep{2}{Consequences at full duration}
On the outgoing exterior leg, the positive potential $1/4-W_e'$ gives $C_+\ge 1$ and $S_+\ge\tau_+$.
By the velocity formula in Lemma~\ref{jac:columns}, $F_e(1-u_e)^2 = z_e/S_+^2$.
Since $m_e<1/2$ by Lemma~\ref{jac:affinebounds}, $\mathcal R_e<e^{t/2}$ and $z_e<\tanh(t/4)$.
Integrating $\dot\tau_+=(1-z_e)/2$ yields
\[
 \tau_+ > \int_0^t \frac{1-\tanh(v/4)}{2}\,\dd v = 2\log\bigl(1+\tanh(t/4)\bigr) > \tanh(t/4) > z_e,
\]
where $2\log(1+z)>z$ on $(0,1)$ follows from $\dd[2\log(1+z)-z]/\dd z=(1-z)/(1+z)>0$. Therefore, at $t_0$,
\[
 F_e\chi(u_e) \le F_e(1-u_e)^2 = \frac{z_e}{S_+^2} < \frac{1}{S_+} \le \frac{C_+}{S_+} = a_e.
\]
Combining this with Step~1 gives $a_i-a_e < k a_e$, i.e., $a_i<g_0 a_e$.
Since $a_i+h_i=\mathcal M_i=g_0\mathcal M_e=g_0(a_e+h_e)$ and $h_e>0$ by \eqref{jac:N},
it follows that $h_i>g_0 h_e\ge h_e$, proving \eqref{jac:Alower}.

Lemma~\ref{jac:late}(1) now excludes a late switch, so the switch is early ($z_e(t_1)>z_b(t_1)$),
and affine comparison (Lemma~\ref{jac:affinebounds}) forces $\lambda_e>2/9$. Finally,
\eqref{jac:incoming} and \eqref{jac:Alower} give $J_e(c)R'(c)=2(h_i-g_0 h_e)>0$.
Since $R(c)=g_0\ge 1=R(1)$ and $R'(c)>0$, $R$ attains an interior maximum strictly greater than $g_0$ on $(c,1)$,
and Lemma~\ref{jac:envelope}(2) yields $P\ge f$ on $[c,1]$.
\certref{cert_15_jacobi.py}{verify_switch_and_excess}
{The outgoing column equation and the secant of $\theta(w)$.}
{The secant decomposition, the derivative of $\chi$ and its value $-1/27$ at $2/3$.
The location of the maximum follows from the comparisons above.}
\end{proof}

\subsection{The outgoing endpoint at an early switch}

By Lemma~\ref{jac:earlymax}, $d_0<0$ whenever $\lambda_e\le 2/9$. Throughout this subsection we assume $d_0>0$;
then $k=g_0-1>0$, the switch is early, and the exterior turn deficit $\delta=1/4-\lambda_e$ lies in
$(\delta_*,1/36)=(1/128,1/36)$. The bounds below also allow the lower endpoint $1/128$,
and use $1/36$ as an affine comparison value. The pivotal quantity for both the outgoing endpoint $P(0)$ and the central
coefficient $\tfrac32\beta+4d_0$ is $d_1=-\Delta N=N_e-N_i$.

\begin{lemma}[Subtracting the affine contribution]\label{jac:earlyexcess}
Suppose $d_0>0$. Let subscript $[\nu]$ denote constant-slope affine data at slope $1/4-\nu$,
and subscript $b$ the affine slope $2/9$ ($\nu=1/36$). Put $\delta=1/4-\lambda_e$ and
\[
 \psi(w,t)=\theta(w)-e^{-t}\eta(w),\qquad
 \mathcal E=N-\frac13-\frac23\left(\frac{F}{F_b}-1\right).
\]
Then
\begin{equation}\label{jac:excess}
 \mathcal E(0)=0,\qquad \dot{\mathcal E}=F\Phi,\qquad
 \Phi(w,t)=\psi_w(w_b,t)(w-w_b)-\psi(w,t).
\end{equation}
At full duration $t_0$,
\begin{equation}\label{jac:excessbound}
 d_1<\mathcal E_e(t_0)-\mathcal E_i(t_0)
 \le \mathcal E_{[\delta]}(t_0)
 <\mathcal E_{[\delta]}(\infty)=3\bigl(\tfrac16-\sqrt\delta\bigr)^2.
\end{equation}
Moreover, for $0\le\nu_1<\nu_2<1/36$, $\dot{\mathcal E}_{[\nu_1]}\ge\dot{\mathcal E}_{[\nu_2]}\ge 0$ at every
positive duration.
\end{lemma}

\begin{proof}
At slope $2/9$, $\mathcal R_b=e^{t/3}$, so $w_b=(e^{t/3}-1)^{-1}$, $e^{-t}=w_b^3/(1+w_b)^3$,
and $F_b=\tfrac29(1+w_b)^3$. Direct evaluation yields $\psi(w_b,t)=0$ and $F_b\psi_w(w_b,t)=2/3$.
Using $\dot N=\dot a-\dot h=-F\psi(w,t)$ and $\dot F=-wF$ (together with $\dot F_b=-w_b F_b$) gives
$\dot{\mathcal E}=F\Phi$. Since $N(0)=1/3$ by Lemma~\ref{jac:columns} and $F/F_b\to 1$ as $t\downarrow 0$,
$\mathcal E(0)=0$, proving \eqref{jac:excess}.

We claim that $\Phi(w,t)$ decreases strictly to $0$ on $(0,w_b]$ and increases strictly on $[w_b,\infty)$:
equivalently, $\Phi_w(w,t)=\psi_w(w_b,t)-\psi_w(w,t)$ is negative for $w<w_b$ and positive for $w>w_b$. Indeed,
for $w\le w_b$ we have $e^{-t}=w_b^3/(1+w_b)^3\ge w^3/(1+w)^3$, so
\[
 \psi_{ww}(w,t)=\frac{2(w-2)}{(1+w)^4}-\frac{2e^{-t}(w+3)}{w^4}
 \le -\frac{6(1+2w)}{w(1+w)^4}<0,
\]
showing $\psi_w(w,t)>\psi_w(w_b,t)$ for $w<w_b$. For $w\ge w_b$, the reverse inequality $e^{-t}\le w^3/(1+w)^3$ yields
\[
 \psi_w(w,t)=\frac{1-w}{(1+w)^3}+\frac{e^{-t}(w+2)}{w^3}
 \le \frac{3}{(1+w)^3}\le \frac{3}{(1+w_b)^3}=\psi_w(w_b,t).
\]

On $(0,t_0]$, $d_0>0$ gives $F_i>F_e$ by Lemma~\ref{jac:clocks}, and the switch is early by
Lemma~\ref{jac:earlymax}. By the downward crossing direction of $z_e$ across $z_b$
(Lemma~\ref{jac:affinebounds}), whenever $w_e>w_b$ we are strictly past the early switch $t_1$,
so $w_i\ge w_e>w_b$; monotonicity of $\Phi$ on $[w_b,\infty)$ together with $F_i>F_e$ then implies $\dot{\mathcal
E}_e-\dot{\mathcal E}_i = F_e\Phi(w_e,t)-F_i\Phi(w_i,t)\le 0$. Where $w_e\le w_b$,
comparison from the turn with constant slope $\lambda_e=1/4-\delta$ gives $w_{[\delta]}\le w_e\le w_b$ and
$F_e\le F_{[\delta]}$, whence $\dot{\mathcal E}_e-\dot{\mathcal E}_i \le F_e\Phi(w_e,t) \le
F_{[\delta]}\Phi(w_{[\delta]},t)=\dot{\mathcal E}_{[\delta]}$ (since $\Phi\ge 0$ everywhere).
Thus $\dot{\mathcal E}_e-\dot{\mathcal E}_i\le\dot{\mathcal E}_{[\delta]}$ throughout $(0,t_0)$.
Integrating from $0$ to $t_0$ and using $d_1=N_e(t_0)-N_i(t_0)$ together with $F_i(t_0)>F_e(t_0)$ yields the
first two inequalities of \eqref{jac:excessbound}. Since $\delta<1/36$,
we have $w_{[\delta]}<w_b$ and $\dot{\mathcal E}_{[\delta]}>0$ for all $t>0$; the affine limits in
Lemma~\ref{jac:affinebounds} yield $\mathcal
E_{[\delta]}(\infty)=\tfrac12-\sqrt\delta-\tfrac13-\tfrac23\bigl(\tfrac{1/4-\delta}{2/9}-1\bigr)=3(\tfrac16-\sqrt\delta)^2$.
For $0\le\nu_1<\nu_2<1/36$, $w_{[\nu_1]}<w_{[\nu_2]}<w_b$ and $F_{[\nu_1]}>F_{[\nu_2]}$ give $\dot{\mathcal
E}_{[\nu_1]}\ge\dot{\mathcal E}_{[\nu_2]}\ge 0$.
\certref{cert_15_jacobi.py}{verify_switch_and_excess}
{$\psi$, the affine values at slope $2/9$ and the limiting column formulas.}
{The derivatives of $\psi$, $F_b\psi_w(w_b,t)=2/3$ and the limiting excess $3(1/6-\sqrt\delta)^2$.}
\end{proof}

\begin{lemma}[Short early switch]\label{jac:short}
If $d_0>0$ and $t_0\le 8$, then $a_e d_1<\delta$.
\end{lemma}

\begin{proof}
By Lemma~\ref{jac:earlymax} the switch is early and $\delta<1/36$, while Lemma~\ref{curv:exterior} gives
$\delta\ge 1/128$. By Lemma~\ref{jac:earlyexcess}, $d_1<\mathcal E_{[\delta]}(t_0)\le\mathcal E_{[0]}(t_0)$.
Setting $x=t/2$ at affine slope $1/4$ ($\delta=0$) in \eqref{jac:affine} yields
\[
 N_{[0]}(t)-\frac13
 =\frac{x\sinh x-4(\cosh x-1)+x^2}{3\bigl[2x\sinh x-2(\cosh x-1)-x^2\bigr]},\qquad
 \frac{F_{[0]}(t)}{F_b(t)}=\frac{9\sinh^3(x/3)}{2(\sinh x-x)}\ge 1.
\]
Expanding the numerator and $x^2$ times the denominator of $N_{[0]}-\tfrac13$ in even powers $x^{2j}$ ($j\ge 3$),
the ratio of the $x^{2j}$-coefficient in the numerator to the $x^{2j}$-coefficient of $x^2$ times the denominator is
\[
 \frac{2j-4}{3(2j)(2j-1)(4j-6)}\le \frac{1}{270}\qquad(j\ge 3),
\]
with equality at $j=3$. Hence $N_{[0]}(t)-\tfrac13\le x^2/270=t^2/1080$,
and since $F_{[0]}\ge F_b$ we have $\mathcal E_{[0]}(t)\le t^2/1080$ for all $t>0$. At $t=8$ ($x=4$),
the exact rational Taylor enclosure $3.7936<e^{4/3}<3.7937$ (degree~$12$ with geometric tail) bounds $\mathcal
E_{[0]}(8)<1/250$. By monotonicity of $\mathcal E_{[0]}$, $\mathcal E_{[0]}(t_0)\le\min(t_0^2/1080,1/250)$ for
$0<t_0\le 8$. Substituting this into \eqref{jac:amax} and bounding the minimum by the geometric mean in the
$2/t_0$ term gives
\[
 a_e d_1
 <\left(\frac12+\frac{2}{t_0}+\frac{1}{36}\right)\min\!\left(\frac{t_0^2}{1080},\frac{1}{250}\right)
 \le \frac{1/2+1/36}{250}+\frac{2}{\sqrt{250\cdot 1080}}
 <\frac{5961}{10^6}<\frac{1}{128}\le\delta.
\]
\certref{cert_15_jacobi.py}{verify_short_early_and_central}
{The affine series at slope $1/4$ and the short-duration bound on $a_e$.}
{The coefficient inequality, the bound $1/250$ at $t=8$ using an enclosure of $e^{4/3}$,
and the final rational margin. Monotonicity gives the bound for $0<t\le8$ in the proof.}
\end{proof}

\begin{lemma}[Early endpoint]\label{jac:earlyendpoint}
If $d_0>0$, then $a_e d_1<\delta$ and $P(0)>0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{jac:earlymax}, the switch is early and $\delta\in[1/128,1/36)$. Put $\epsilon=\lambda_i-1/4>0$.
By \eqref{jac:turn} and $\mathcal M_i=(1+k)\mathcal M_e$,
\begin{equation}\label{jac:gap}
 \mathcal M_i P(0)
 =\delta+\epsilon-a_e d_1+k(a_e h_e+\delta)+(\Delta a)^2.
\end{equation}
Since $k,a_e,h_e,\delta,\epsilon>0$, proving $a_e d_1<\delta$ immediately forces $P(0)>0$.
By Lemma~\ref{jac:short}, we may assume $t_0>8$, so \eqref{jac:amax} gives $a_e<11/20+\delta$.

\proofstep{1}{The range $\delta\ge 9/1000$}
By \eqref{jac:amax} and \eqref{jac:excessbound},
\begin{equation}\label{jac:firstbound}
 \frac{a_e d_1}{\delta}
 <\left(\frac{11}{20\delta}+1\right)3\bigl(\tfrac16-\sqrt\delta\bigr)^2 < 1.
\end{equation}
Both factors are positive and strictly decreasing on $[9/1000,1/36)$,
and at $\delta=9/1000$ the strict inequality already follows from $\sqrt{9/1000}>47/500$ (a tighter rational
square-root bound certifies the value below $0.9606$).

\proofstep{2}{The range $1/128\le\delta<9/1000$}
We first establish the uniform interior slope bound
\begin{equation}\label{jac:Gbound}
 \frac14-W_i'(\omega)<2\delta\qquad(0<\omega\le H_i).
\end{equation}
We use~\eqref{curv:smooth} from Lemma~\ref{curv:exterior}, writing $\zeta,j_s,D_s,P_s,B_s$ for $Z,j,\mathsf D,P,B$ and
$h_{\mathrm{ang}},a_{\mathrm{ang}}$ for $h,a$. Thus $D_s=h_{\mathrm{ang}}-1,\ \sigma_s=1$ in the lower pair and
$D_s=a_{\mathrm{ang}}+2,\ \sigma_s=-1$ in the upper pair, with $P_s=2D_s+5\sigma_s$,
$\gamma=\tfrac14-\tfrac{1}{4P_s^2}$, and $0<j_s<2D_s/5$. Because $\delta<9/1000$ implies
$\gamma>\lambda_e>1/4-9/1000>6/25$, we have $P_s>5$ and hence $D_s>5$ in the upper pair as well as $D_s>0$ in the
lower pair. With the common constant $B_s>(D_s+\sigma_s-2j_s)/(P_s^2 j_s^2)>0$,
\eqref{curv:smooth} states that the cubic $B_s\zeta^2(D_s-j_s-\zeta)$ bounds $\gamma-W_e'$ from below (for
$\zeta<j_s$) and $\gamma-W_i'$ from above (for $\zeta>j_s$).

At the exterior turn write $\zeta_e=j_s(1-w_s)$ with $0<w_s<2/5$. If $j_s/D_s\le 5/14$, the exterior lower bound gives
\[
\begin{aligned}
 P_s^2\delta &= \tfrac14 + P_s^2(\gamma-\lambda_e)
  \ge \tfrac14 + (1-w_s)^2(D_s+\sigma_s-2j_s)\bigl[D_s-(2-w_s)j_s\bigr]\\
 &\ge \tfrac14 + \tfrac{27}{175}D_s\bigl(\tfrac27 D_s+\sigma_s\bigr)
  > \tfrac{9}{1000}(2D_s+5\sigma_s)^2,
\end{aligned}
\]
because the product decreases in $j_s\in(0,5D_s/14]$ and $w_s\in(0,2/5)$,
and the final difference equals $(396D_s^2-1260\sigma_s D_s+1225)/49000$,
whose discriminant is negative for both signs $\sigma_s=\pm 1$. This contradicts $\delta<9/1000$,
so $j_s/D_s>5/14$. Together with $j_s/D_s<2/5$ and $0<w_s<2/5$, this places $u_s=\zeta_e/(D_s-j_s)$ strictly inside
$(1/3,2/3)$: indeed, $u_s > \tfrac35\cdot\tfrac{5/14}{9/14}=\tfrac13$ and $u_s < \tfrac{2/5}{3/5}=\tfrac23$.
On $(1/3,2/3)$ we have $u^2(1-u)>2/27$, where $2/27$ is exactly half of the global maximum $4/27$ of $u^2(1-u)$
on $u\ge 0$. Consequently $\gamma-W_i'<2(\gamma-\lambda_e)$ everywhere on $(0,H_i]$,
and adding $1/4-\gamma>0$ yields $1/4-W_i'<2\delta$, proving \eqref{jac:Gbound}.

Now $2\delta<18/1000<1/36$. By \eqref{jac:Gbound} and cooperative comparison (Lemma~\ref{flight:response}),
$z_i\ge z_{[2\delta]}>z_b$ on $(0,t_0]$, including at the section. Hence $w_i\le w_{[2\delta]}<w_b$.
Integrating $(\log(F_i/F_{[2\delta]}))^{\!\cdot}=w_{[2\delta]}-w_i\ge 0$ from $0$ gives $F_i\ge F_{[2\delta]}$.
Since $\Phi$ decreases on $(0,w_b]$, we deduce $\dot{\mathcal E}_i\ge \dot{\mathcal E}_{[2\delta]}$ on $(0,t_0)$.
At the section $w_e(t_0)=w_i(t_0)<w_b$, so the downward crossing direction of $z_e$ across $z_b$
(Lemma~\ref{jac:affinebounds}) keeps $w_e<w_b$ on $(0,t_0]$, whence $\dot{\mathcal E}_e\le\dot{\mathcal
E}_{[\delta]}$. Because $\dot{\mathcal E}_{[\delta]}-\dot{\mathcal E}_{[2\delta]}\ge 0$ by
Lemma~\ref{jac:earlyexcess}, integrating out to $\infty$ yields
\begin{equation}\label{jac:secondbound}
 d_1<\mathcal E_{[\delta]}(\infty)-\mathcal E_{[2\delta]}(\infty)
 =(\sqrt 2-1)\sqrt\delta-3\delta.
\end{equation}
Since $\delta\ge\kappa^2=1/128$ (so $1/\sqrt\delta\le 1/\kappa=8\sqrt 2$) and $\delta<9/1000$,
\eqref{jac:amax} and \eqref{jac:secondbound} give
\[
 \frac{a_e d_1}{\delta}
 <\left(\frac{11}{20}+\frac{9}{1000}\right)\bigl(8\sqrt 2(\sqrt 2-1)-3\bigr)
 =\left(\frac{11}{20}+\frac{9}{1000}\right)(13-8\sqrt 2)<1,
\]
using $\sqrt 2>141/100$ (a tighter rational square-root bound certifies the value below $0.9427$).
\certref{cert_15_jacobi.py}{verify_short_early_and_central}
{The turn data and the scalar bounds derived above for $t_0\ge8$ on either side of $\delta=9/1000$.}
{The check expands $\mathcal M_i P(0)$ and verifies the cubic bounds,
the two negative discriminants and the comparisons involving square roots.}
\end{proof}

\subsection{Additional stationary points and the central coefficient}

To apply Lemma~\ref{jac:envelope}(1) on the outgoing half when $d_0>0$,
we need the curvature order of Lemma~\ref{jac:curvature} to extend all the way to the outgoing section $r=0$.
This holds automatically whenever $W_i''\le 0$ everywhere before the slope minimum $\theta_\mu$,
which Proposition~\ref{curv:signs} guarantees in the upper pair. In the lower pair we now show that any earlier
stationary point of $W_i'$ forces $d_0<0$ (reducing to the $d_0\le 0$ case already settled by
Lemma~\ref{jac:envelope}). Throughout this subsection a subscript $\circ$ denotes constant-slope affine data at
slope $6/25$ ($\delta=1/100$).

\begin{lemma}[Comparison of logarithmic derivatives of speed ratios]\label{jac:monotone}
On an ordinary flight with $W$ analytic and $W'<6/25$ at all positive heights through the turn,
we have $m(t)<m_\circ(t)$ for all $0<t<t_0$. In particular, on this open interval,
\[
 m<0.34\quad(t\le 3),\qquad
 m<0.36\quad\text{and}\quad \frac{n}{p}>\frac18\quad(t\le 6).
\]
\end{lemma}

\begin{proof}
At affine slope $6/25$ ($\delta=1/100$, $\sqrt\delta=1/10$), setting $v=e^{-t/5}\in(0,1)$ in \eqref{jac:affine} yields
\[
 \mathcal R_\circ=\frac{1+2v}{v^2(2+v)},\qquad
 m_\circ=\frac25-\frac{3v}{5(2+v)(1+2v)}.
\]
Differentiating gives $\dd m_\circ/\dd v = 6(v^2-1)/[5(2+v)^2(1+2v)^2]<0$ for $0<v<1$,
so $m_\circ$ increases strictly from $1/3$ to $2/5$ as $t$ increases,
and $\mathcal R_\circ$ increases strictly as well. Using $e^{3/5}<2$ (giving $v>1/2$ for $t\le 3$) and
$e^{6/5}<10/3$ (giving $v>3/10$ for $t\le 6$) yields $m_\circ(3) < m_\circ\big|_{v=1/2} = 0.34$,
$m_\circ(6) < m_\circ\big|_{v=3/10} < 0.36$, and $1/\mathcal R_\circ(6) > 1/\mathcal R_\circ\big|_{v=3/10} > 1/8$.

By Lemma~\ref{flight:response}, $W'<6/25$ implies $z\le z_\circ$ and hence $n/p\ge 1/\mathcal R_\circ$.
Expanding \eqref{jac:m} at the turn gives $m(t)=\tfrac13+(W'(H)-\tfrac29)t^2/30+O(t^4)$,
so $m<m_\circ$ for small $t>0$. At any first positive time where $m=m_\circ$, \eqref{jac:m} and $W'<6/25$ yield
\[
 4\dot m < \bigl(m_\circ^2-\tfrac{1}{25}\bigr)z+\frac{(1-m_\circ)(1-3m_\circ)}{z}.
\]
Because $1/3<m_\circ<2/5$, we have $m_\circ^2-1/25>0$ and $(1-m_\circ)(1-3m_\circ)<0$,
so the right-hand side is strictly increasing in $z>0$. Replacing $z\le z_\circ$ yields $\dot m<\dot m_\circ$,
preserving $m<m_\circ$ on all of $(0,t_0)$.
\certref{cert_15_jacobi.py}{verify_additional_stationary}
{The affine column formulas at slope $6/25$ and $v=e^{-t/5}$.}
{The affine speed ratio, $m_\circ$ and its derivative, and the exponential bounds used at durations $3$ and $6$.}
\end{proof}

\begin{lemma}[Turn sign with additional stationary points]\label{jac:bumpgap}
If $W_i'$ in the lower pair has a stationary point before $\theta_\mu$, then $d_0<0$.
If in addition $\lambda_e>2/9$, then the common duration satisfies $t_0\le 6$.
\end{lemma}

\begin{proof}
If $\lambda_e\le 2/9$, Lemma~\ref{jac:earlymax} immediately gives $d_0<0$.
Assume therefore $\lambda_e>2/9$ and invoke Lemma~\ref{curv:bump}. Write $d_h=h_{\mathrm{ang}}-1$ for the excess
of the lower-chart exponent over $1$, $P_h=5+2d_h$, and $\gamma=\tfrac14-\tfrac{1}{4P_h^2}$.
Lemma~\ref{curv:bump} gives $0<d_h<2/25$ and
\[
 \lambda_e<\lambda_d:=\frac{6}{25}-\frac{d_h}{10},\qquad
 \frac{2}{9}<\lambda_d<\frac{6}{25}<\gamma.
\]

\proofstep{1}{Sign for durations up to six}
Suppose $t_0\le 6$ and $d_0\ge 0$. By Lemma~\ref{jac:earlymax} and \eqref{jac:Alower}, $h_i>h_e$ at $t_0$.
On the other hand, $W_e'\le\lambda_e<6/25$, so for $0<t<t_0\le 6$, Lemma~\ref{jac:monotone} gives $n_e/p_e>1/8$
and $m_e<0.36$, whence
\[
 \frac{1+w_e}{3+w_e}=\frac{1}{3-2n_e/p_e}>\frac{4}{11}>0.36>m_e.
\]
Lemma~\ref{jac:late}(2) then forces $h_i<h_e$, a contradiction.

\proofstep{2}{A $C^1$ time-warped comparison excluding durations above six}
Now suppose $t_0>6$ (with any sign of $d_0$). Let $z_d,m_d$ be the affine cut functions of
Lemma~\ref{jac:affinebounds} at constant slope $\lambda_d$. Define the $C^1$, strictly increasing warped duration
\[
 T_d(t)=
 \begin{cases}
  t-d_h t(1-t/6),& 0\le t\le 6,\\
  6+(1+d_h)(t-6),& t\ge 6.
 \end{cases}
\]
Note that $T_d(t)<t$ for $0<t<6$, $T_d(6)=6$, and $T_d(t)>t$ for $t>6$. Write $\widehat z(t)=z_d(T_d(t))$,
$\widehat m(t)=m_d(T_d(t))$, and $B(t)=\dot T_d(t)$. The logarithmic derivative of $\mathcal R_d(T_d(t))$ is
$B\widehat m$. Substituting $(\widehat z,B\widehat m)$ into \eqref{jac:m} on either side of $t=6$ yields the
corresponding effective slope input
\begin{equation}\label{jac:cost}
 I=\lambda_d+(1-B^2)\bigl(\tfrac14-\lambda_d\bigr)
   +\frac{\ddot T_d\,\widehat m}{\widehat z}
   -\frac{(1-B)(1+B-4B\widehat m)}{4\widehat z^2}.
\end{equation}
At $t=6$ the estimate for $t\le6$ uses the left limit of $I$. We prove $I(t)<W_i'(\omega_i(t))$ at the interior
cut of partial duration $t$, across all four regimes $0<t\le 11/5$, $11/5\le t\le 3$, $3\le t\le 6$, and $t>6$.

Since $2/9<\lambda_d<6/25$, Step~4 of Lemma~\ref{jac:affinebounds} gives $m_d>1/3$,
and comparison with slopes $2/9$ and $1/4$ gives $\tanh(T_d/6)\le\widehat z\le T_d/6$ (using $3(\sinh x-x)\le
x(\cosh x-1)$ at $x=T_d/2$). Because $0<d_h<2/25$, on $0<t\le 6$ we have $0.92t < (1-d_h)t \le T_d \le t$,
and $\coth x\le 1/x+x/3$ ($x>0$) yields
\[
 \frac{6}{t}\le \frac{1}{\widehat z}\le \frac{6.6}{t}+\frac{t}{18}\qquad(0<t\le 6),
\]
using $6/(1-2/25)=750/115<6.6$. Moreover, on $(0,6)$, $1-B=d_h(1-t/3)$ and $\ddot T_d=d_h/3$,
while $2(\tfrac14-\lambda_d)<0.04$.

\emph{Regime~1 ($0<t\le 2.2$).} Here $T_d\le t\le 2.2<3$, so Lemma~\ref{jac:monotone} gives $\widehat m<0.34$.
Because $B\le 1$ and $\widehat m\in(1/3,0.34)$, we have $1-B^2=(1-B)(1+B)\le 2d_h$, $1-B=d_h(1-t/3)>0$,
and $1+B-4B\widehat m = 1-(4\widehat m-1)B \ge 2-4\widehat m > 2-4(0.34)=0.64$,
whence $9(1+B-4B\widehat m)>5.76$. Substituting $1/\widehat z\ge 6/t$ into the negative last term of
\eqref{jac:cost} and the upper bound for $1/\widehat z$ into the third term yields
\[
 \frac{t^2(I-\lambda_d)}{d_h}
 \le -5.76\left(1-\frac{t}{3}\right)+0.04t^2+\frac{0.34}{3}\left(6.6+\frac{t^2}{18}\right)t
 <-5.76+2.8t.
\]
Since $\gamma-\lambda_d>d_h/10$, we obtain $t^2(I-\gamma)/d_h < -5.76+2.8t-0.1t^2 < 0$ (the quadratic increases
on $[0,2.2]$ and is negative at $2.2$). This gives $I<W_i'$ whenever $W_i'\ge\gamma$. If instead $W_i'<\gamma$,
adding the deficit bound $t^2(\gamma-W_i')/d_h < 5-1.4t-0.6t^2$ from \eqref{curv:deficit} yields
\[
 \frac{t^2(I-W_i')}{d_h} < -5.76+2.8t-0.1t^2+5-1.4t-0.6t^2 = -0.06-0.7(t-1)^2 < 0.
\]

\emph{Regimes~2--4 ($t\ge 2.2$).} For every $t\ge 2.2$, the contrapositive of the first bound in
\eqref{curv:deficit} gives $W_i'\ge \gamma+16d_h/P_h^2$. Inserting the exact value
$\gamma=\tfrac14-\tfrac{1}{4(5+2d_h)^2}$ yields
\[
 \frac{W_i'-\lambda_d}{d_h}
 \ge \frac{\gamma-\lambda_d}{d_h}+\frac{16}{P_h^2}
 =\frac{1}{10}+\frac{405+d_h}{25(5+2d_h)^2}
 >\frac{117911}{166410}>\frac{7}{10}.
\]
Indeed, the derivative of the middle rational function with respect to $d_h$ is $-(1615+2d_h)/[25(5+2d_h)^3]<0$,
so it decreases strictly on $(0,2/25]$ to its endpoint value $117911/166410$.
(Using only $\gamma-\lambda_d>d_h/10$ would already give the coarser bound $116641/166410>7/10$.) It remains to
show $(I-\lambda_d)/d_h < 0.7$ on each of $[2.2,3]$, $[3,6]$, and $(6,\infty)$.

On $[2.2,3]$, we have $B\le 1$, $\widehat m<0.34$, and $1+B-4B\widehat m>0$,
so dropping the nonpositive last term of \eqref{jac:cost} gives
\[
 \frac{I-\lambda_d}{d_h}
 < 0.04+\frac{0.34}{3}\left(\frac{6.6}{2.2}+\frac{3}{18}\right)<0.7.
\]
On $[3,6]$, we have $B=1+d_h(t/3-1)\ge 1$, so $(1-B^2)(\tfrac14-\lambda_d)\le 0$; also $B\ge 1$ and $\widehat
m>1/3$ give $1+B-4B\widehat m = 1-(4\widehat m-1)B < 1-\tfrac13 B \le \tfrac23$,
whence $-(1-B)(1+B-4B\widehat m)/(4\widehat z^2)\le d_h(t-3)/(18\widehat z^2)$.
Using $\widehat m<0.36$ from Lemma~\ref{jac:monotone}, $(t-3)/t^2\le 1/12$,
and the decrease of $6.6/t+t/18$ on $(0,6]$ (so $t/\widehat z\le 6.6+6^2/18=8.6$ and $1/\widehat z\le 6.6/3+3/18$
on $[3,6]$), we obtain
\[
 \frac{I-\lambda_d}{d_h}
 \le \frac{t-3}{18\widehat z^2}+\frac{0.36}{3\widehat z}
 \le \frac{8.6^2}{216}+\frac{0.36}{3}\left(\frac{6.6}{3}+\frac{3}{18}\right)<0.7.
\]
Finally, for $t>6$, we have $B=1+d_h>1$, $\ddot T_d=0$, $(1-B^2)(\tfrac14-\lambda_d)<0$,
and $1+B-4B\widehat m\le 2/3$ (as $\widehat m>1/3$). Since $z_d$ increases strictly and $T_d(t)>6$,
we have $1/\widehat z < 1/z_d(6) \le 6.6/6+6/18$, whence
\[
 \frac{I-\lambda_d}{d_h}
 \le \frac{1}{6\widehat z^2}
 < \frac{(6.6/6+6/18)^2}{6} < 0.7.
\]
Thus $I(t)<W_i'(\omega_i(t))$ holds for all $t\in(0,t_0)$ on both sides of $t=6$.

\proofstep{3}{Cooperative comparison at the common section}
We apply comparison to the differential system of Lemma~\ref{flight:response}.
No mechanical flight realizing the changed time is needed. By construction
$2\dot{\widehat z}/(1-\widehat z^2)=B\widehat m$, and~\eqref{jac:cost} gives the second equation
with input $I$ on either side of $6$. Thus the comparison solution in cooperative coordinates is
\[
 \widehat z,\qquad -\frac{1-B\widehat m}{4\widehat z}-\frac{\widehat z}{4}+\frac{\widehat z\log\widehat z}{6}.
\]
As $t\downarrow 0$, $\widehat z\sim(1-d_h)t/6$ and $B\widehat m\to(1-d_h)/3$,
so $t$ times the second coordinate tends to $-(2+d_h)/[2(1-d_h)]<-1$,
whereas for the interior flight $z_i\sim t/6$ and $t$ times the second coordinate tends to $-1$.
Hence at any sufficiently small $t>0$, both coordinates of the interior strictly exceed those of the comparison.
Since $I<W_i'$ on $(0,6)$ and on $(6,t_0)$ and both comparison coordinates are continuous across $t=6$ (because
$T_d$ is $C^1$), cooperative comparison on compact regular intervals preserves the order all the way to the
section. Passing to the limit $t\uparrow t_0$ yields
\begin{equation}\label{jac:slower}
 z_i(t_0)\ge z_d(T_d(t_0))>z_d(t_0)\ge z_e(t_0)\qquad(t_0>6),
\end{equation}
where the middle inequality uses $T_d(t_0)>t_0$ and strict increase of $z_d$,
and the last inequality uses $W_e'\le\lambda_e<\lambda_d$. This contradicts $z_i(t_0)=z_e(t_0)$ at the matched
section. Therefore $t_0\le 6$, and Step~1 forces $d_0<0$.
\certref{cert_15_jacobi.py}{verify_additional_stationary}
{The deficit estimates, the affine comparison and the piecewise change of time $T_d$.}
{The input formula~\eqref{jac:cost}, agreement of $T_d$ and its first derivative at $6$,
and the scalar inequalities used in the four ranges. The reductions to these bounds and
the cooperative comparison are proved above.}
\end{proof}

\begin{lemma}[Central coefficient]\label{jac:coefficient}
If $d_0>0$, then $\tfrac32\beta+4d_0>5/(144\mathcal M_i)>0$.
\end{lemma}

\begin{proof}
Write $k=g_0-1>0$, $N=N_e$, $\mathcal M=\mathcal M_e$, $\delta=1/4-\lambda_e$, and $\epsilon=\lambda_i-1/4>0$.
By Lemma~\ref{jac:earlymax} the switch is early, and by Lemma~\ref{curv:exterior} we have
$\delta\ge\kappa^2=1/128$ with $\kappa>1/12$. Hence \eqref{jac:excessbound} gives
$d_1<3(1/6-\kappa)^2<3(1/6-1/12)^2=1/48$.

Using $2J(c)J''(c)=4\lambda-1+J'(c)^2$ from \eqref{jac:slope}, the turn relations \eqref{jac:turn},
$\mathcal M_i=(1+k)\mathcal M$, and $4d_0=k\mathcal M$, we obtain the identity
\[
 \frac{\mathcal M_i}{3}\left(\frac32\beta+4d_0\right)
 =4(\delta+\epsilon)-2Nd_1+d_1^2-k\left(N^2-\frac{\mathcal M^2}{3}-4\delta\right)+\frac{k^2\mathcal M^2}{3}.
\]
By \eqref{jac:N}, $0<N<\tfrac12-\kappa<\tfrac{5}{12}$ and $\mathcal M=N+2h_e>N+2\kappa$. Since $\delta\ge\kappa^2$,
\[
 N^2-\frac{\mathcal M^2}{3}-4\delta
 \le N^2-\frac{(N+2\kappa)^2}{3}-4\kappa^2
 =\frac23(N-4\kappa)(N+2\kappa)
 \le \frac{\mathcal M}{18},
\]
using $N-4\kappa<\tfrac12-5\kappa<\tfrac{1}{12}$ and $N+2\kappa<\mathcal M$.
Completing the square in $k\mathcal M$ gives
\[
 \frac{k^2\mathcal M^2}{3}-\frac{k\mathcal M}{18}
 =\frac{1}{3}\left(k\mathcal M-\frac{1}{12}\right)^2-\frac{1}{432}
 \ge -\frac{1}{432}.
\]
Dropping $4\epsilon+d_1^2>0$ and substituting $\delta\ge 1/128$, $N<5/12$,
and $d_1<1/48$ bounds the displayed identity strictly from below by
\[
 4\kappa^2-2\cdot\frac{5}{12}\cdot\frac{1}{48}-\frac{1}{432}
 =\frac{4}{128}-\frac{5}{288}-\frac{1}{432}=\frac{5}{432}>0.
\]
Division by $\mathcal M_i/3>0$ gives the stated margin.
\certref{cert_15_jacobi.py}{verify_short_early_and_central}
{The turn identities and the bounds on $N$, $d_1$ and $\kappa$.}
{The check expands the central coefficient, factors the linear bound in $k$,
completes the square and verifies the margin $5/432$.}
\end{proof}

\subsection{Proof of the large-slope sign theorem}

We now combine the Taylor-integral representation, the curvature order, the quadratic envelope,
the switch dichotomy, and the central-coefficient bound to establish the strict cubic sign whenever the interior
turn slope exceeds $1/4$.

\begin{theorem}[Turn slope above one quarter]\label{jac:sign}
Take a regular periodic orbit of \eqref{proj:saddle} in $y>0$ around a strong attracting focus of ordinate
$0<m_o<A_o$. Assume \eqref{ext:angular}, \eqref{ext:strict}, and $C\ne q/(1-2q)^2$.
In Lemma~\ref{proj:units} take $r_+$ to be the larger root of $(1-q)r^2-r=C$ and set $c_+=1-(1-2q)r_+$.
In this chart assume the orbit crosses the lower damping zero $y=A$ if $c_+>0$, or the upper zero
$y=K$ if $c_+<0$. In the latter case take $\varepsilon=1$ and assume~\eqref{proj:remain}.
From the crossing directed toward the focus, follow the interior arc forward in physical time and the
exterior arc backward. Assume each arc gives an ordinary mechanical flight to the other crossing,
with nonzero section speeds and a turn strictly before any other damping zero.
Let $M_i(E)$ and $M_e(E)$ be the respective return energies for nearby launch energies $E$,
and set $\mathcal D=M_e-M_i$.
If at the orbit $\mathcal D=\mathcal D'=\mathcal D''=0$ in $E$ and the interior turn slope satisfies
$W_i'(H_i)>1/4$, then $\mathcal D'''<0$.
\end{theorem}

\begin{proof}
\proofstep{1}{Data supplied by the orbit}
Near the given match, the forward physical return map in launch energy is $M_e^{-1}\circ M_i$ by the orientation
calculation in Step~1 of the proof of Proposition~\ref{proj:flights} for the two ordinary flights assumed here,
and the local inverse is regular by Lemmas~\ref{flight:energy} and~\ref{flight:regular}
(Convention~\ref{conv:return}). Thus $\mathcal D=\mathcal D'=\mathcal D''=0$ is equivalent to $D=D'=D''=0$ for
the physical displacement $D$. The part of Proposition~\ref{proj:flights} depending only on contact through order
two supplies the coefficient, position, and equal-height bounds of Lemmas~\ref{proj:lower}, \ref{proj:plus},
and~\ref{proj:upper} in the respective projections. Both arcs lie on one convex periodic disk by
Lemma~\ref{geom:disk}, whose transverse chords supply the wall inequality of Lemma~\ref{curv:exterior}.
Together with \eqref{proj:remain} in the upper pair, these facts yield the curvature inequalities of
Proposition~\ref{curv:signs}, the interior speed monotonicity of Lemma~\ref{curv:speed},
and (whenever $\lambda_e>2/9$ and earlier stationary points occur in the lower pair) the duration and deficit
bounds of Lemma~\ref{curv:bump}. The pole, response, and matched-order properties follow from
Lemmas~\ref{flight:area}, \ref{flight:response}, \ref{flight:dirichlet}, \ref{flight:affine},
\ref{flight:orders}, and~\ref{flight:regular}, placing the flights within Convention~\ref{conv:jacobi}.

\proofstep{2}{Strict positivity of the Taylor integral}
By Lemma~\ref{jac:integral}, showing $\mathcal D'''<0$ is equivalent to proving strict positivity of
\[
 \frac32\beta+4d_0+\frac34\int_0^1\frac{P(r)-f(r)}{(r-c)^4}\,\dd r.
\]
We consider the two signs of $d_0=f(c)$ separately.

If $d_0\le 0$, Lemma~\ref{jac:envelope} directly yields $P\ge f$ on both halves $[0,c]$ and $[c,1]$ together with
$\tfrac32\beta+4d_0\ge 0$.

If $d_0>0$, then Lemma~\ref{jac:earlymax} (using Lemma~\ref{curv:speed} and Lemma~\ref{jac:late}) forces an early
switch and establishes $P\ge f$ on the returning half $[c,1]$. On the outgoing half $[0,c]$,
we have $W_i''\le 0$ everywhere before the slope minimum $\theta_\mu$: directly by Proposition~\ref{curv:signs}
in the upper pair, and by Lemma~\ref{jac:bumpgap} in the lower pair (since any stationary point before
$\theta_\mu$ would force $d_0<0$). Hence the curvature sign order of Lemma~\ref{jac:curvature} extends all the
way to the outgoing section $r=0$. Since Lemma~\ref{jac:earlyendpoint} gives $P(0)>0$,
Lemma~\ref{jac:envelope}(1) yields $P\ge f$ on $[0,c]$. Furthermore, Lemma~\ref{jac:coefficient} gives
$\tfrac32\beta+4d_0>0$.

In both cases, $P\ge f$ on $[0,1]$, $\tfrac32\beta+4d_0\ge 0$, and Lemma~\ref{jac:curvature} ensures $P>f$
strictly on a punctured neighborhood of $c$. Therefore the right-hand side of \eqref{jac:taylor} is strictly
positive, and hence $\mathcal D'''<0$.
\end{proof}


\section{Proofs of the main results and verification}\label{sec:assembly}

We first transfer a comparison of two flights to the physical return. Then we apply the
resulting sign test to the orbit selected in Section~\ref{sec:extremal}.

\subsection{The Single-Orbit Sign Theorem}\label{sec:single_orbit}

\begin{theorem}[Single-orbit sign theorem]\label{intro:single}
Consider the normalized quadratic vector field~\eqref{ext:eq} with $A > 0$,
satisfying the angular hypotheses~\eqref{ext:angular}, the strict coefficient inequalities~\eqref{ext:strict},
and the non-critical condition $C \ne q/(1-2q)^2$. Let $\Gamma$ be any regular periodic orbit in $y > 0$
surrounding a strong attracting focus, and let $\Gamma$ meet a smooth transverse section at $r_0$.
For the forward physical Poincar\'e return map $P$ expressed in a smooth section coordinate,
\begin{equation}\label{intro:test}
  P(r_0) = r_0, \qquad P'(r_0) = 1, \qquad P''(r_0) = 0
  \qquad \Longrightarrow \qquad
  P'''(r_0) > 0.
\end{equation}
\end{theorem}

\renewcommand{\proofstep}[2]{\par\smallskip\noindent
  {\bfseries\color{ink}Step~#1.\enspace #2.}\enspace\ignorespaces}
\begin{proof}
Assume $D=D'=D''=0$ at $r_0$, where $D=P-\id$. Keep the field and orbit fixed.

\proofstep{1}{Use the five cases in Table~\ref{tab:single_cases}}
In~\eqref{proj:saddle} take $A_o=A$ and $j_o=j$. By~\eqref{ext:div} the attracting focus has
ordinate $0<m_o<A_o$. Let $r_+>r_-$ solve $(1-q)r^2-r=C$ and put $c_+=1-(1-2q)r_+$.
Then $c_+>0$ below $C_{\rm crit}=q/(1-2q)^2$ and $c_+<0$ above it.

In cases 2--4 the proof of Proposition~\ref{proj:flights} already gives $D'''(r_0)>0$ by
Theorems~\ref{cub:ordinary} and~\ref{cub:mirror} and Lemma~\ref{proj:shift}.
Cases 1 and 5 remain. Both use ordinary flights in the $r_+$ direction.

\proofstep{2}{Transfer the sign}
Let $E=\chi(r)$ be the launch energy and $E_0=\chi(r_0)$. The section change
is smooth with $\chi'(r_0)\ne0$. A forward circuit follows the interior flight
and undoes the exterior one, so
\[
  M_i\circ\chi=M_e\circ\chi\circ P .
\]
For $\mathcal D=M_e-M_i$, Step~2 of Proposition~\ref{proj:flights} gives
$\mathcal D=\mathcal D'=\mathcal D''=0$ at $E_0$.
The duration $t_j$ satisfies $M_j'=e^{-t_j}>0$
(Lemmas~\ref{flight:energy}, \ref{flight:regular}), so $t_i=t_e$ and
$t_i'=t_e'$ at $E_0$. The third-order change of section there reads
\begin{equation}\label{intro:sign}
 P'''(r_0)=D'''(r_0)
 =-\frac{\chi'(r_0)^2}{M_e'(E_0)}\,\mathcal D'''(E_0)
 =\chi'(r_0)^2\bigl(t_e''(E_0)-t_i''(E_0)\bigr).
\end{equation}
The square makes the sign independent of the orientation of the section.
The identity still applies if $D$ vanishes to order greater than three.

\proofstep{3}{Compare the flights}
Proposition~\ref{proj:flights} gives the regularity and pole signs of both forces, the
exterior derivative bounds and the interior slope profile. Both flights have nonzero
launch and return speeds and turn before any second damping zero.
Step~2 gives the required agreement of the two energy maps through second order.
Let $\lambda_i=W_i'(h_i)$ be the slope at the interior turn.

If $\lambda_i\le1/4$, take $p=\sqrt{2E_0}$, $b_0=b_\mu$ and $\theta=\theta_\mu$ in
Theorem~\ref{quart:sign}. Comparison with a common quadratic fit gives
$\mathcal D'''(E_0)<0$, including at $\lambda_i=1/4$.

If $\lambda_i>1/4$, apply Theorem~\ref{jac:sign} on this disk. Case 5 supplies its extra
bounds~\eqref{proj:remain} for the upper chart. The comparison in the Jacobi coordinate
via~\eqref{jac:taylor} again gives $\mathcal D'''(E_0)<0$.

In both cases~\eqref{intro:sign} gives $P'''(r_0)>0$, as required.
\end{proof}
\newpage

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}r>{\raggedright\arraybackslash}p{48mm}>{\raggedright\arraybackslash}p{34mm}>{\raggedright\arraybackslash}p{52mm}@{}}
\toprule
Case & Condition \textup{(}tested in order\textup{)} & Direction and section & Sign comparison yielding $D'''>0$ \\
\midrule
1 & $C < C_{\rm crit}$ \textup{(}$c_+ > 0$\textup{)} & $r_+$, lower zero $y=A$ & Thm.~\ref{quart:sign}
($\lambda_i\le\tfrac{1}{4}$) or Thm.~\ref{jac:sign} ($\lambda_i>\tfrac{1}{4}$) \\
\midrule
2 & $C > C_{\rm crit}$, $\mu \le \tfrac{2}{9}$ & $r_+$, upper zero $y=K$ & Thm.~\ref{cub:ordinary} with
$\gamma=\mu$ \\
3 & $C > C_{\rm crit}$, $\mu > \tfrac{2}{9}$, $b \le P_+/7$ & $r_+$, upper zero $y=K$ & Lem.~\ref{proj:shift} and
Thm.~\ref{cub:ordinary} with $\gamma=\tfrac{2}{9}$ \\
4 & $C > C_{\rm crit}$, $\mu > \tfrac{2}{9}$, $b > P_+/7$, $a_- q \ge 1 - 2q$ & $r_-$,
upper zero $y=K$ & Thm.~\ref{cub:mirror} with $\gamma=\tfrac{2}{9}$ \\
5 & $C > C_{\rm crit}$,\; remaining range~\eqref{proj:remain} & $r_+$,
upper zero $y=K$ & Thm.~\ref{quart:sign} ($\lambda_i\le\tfrac{1}{4}$) or Thm.~\ref{jac:sign}
($\lambda_i>\tfrac{1}{4}$) \\
\bottomrule
\end{tabular}
\caption{The five cases of Theorem~\ref{intro:single}. Here $C_{\rm crit}=q/(1-2q)^2$.
In the tests, $P_+=2a_+-1$, $b$ and $\mu$ belong to the $r_+$ chart, and $a_-$ to the
$r_-$ chart. The ordinates $A,K$ are in the indicated chart.}
\label{tab:single_cases}
\end{table}

\subsection{Proofs of Theorem~\ref{intro:main} and Corollary~\ref{intro:three}}\label{sec:main_proofs}

Four simple zeros of the displacement do not by themselves give a zero of order at least three.
To apply Theorem~\ref{intro:single}, we vary the field. We give the coefficient conditions
below and the proofs of both results on page~\pageref{sec:shortproof}.

\paragraph{The normalized field.}
In the coordinates and time of~\eqref{ext:eq}, the system is
\begin{equation}\label{intro:chart}
  \dot x = q x^2 + (1 - A + y)x + C y^2 + e y + j, \qquad
  \dot y = x y + \frac{A}{1 + 2q}.
\end{equation}
All returns below are forward in this time. The quadratic part depends only on $q,C$.
Write $R(y)$ for $\dot x$ on the nullcline $\dot y=0$ and set
\[
 k=1-q,\qquad p=\frac{A}{1+A},\qquad
 \theta=C+\frac{q(1+q)}{k(1+2q)^2},\qquad
 \alpha=-\frac{R(A)}{1+A},\qquad \beta=\frac{R(-1)}{1+A}.
\]
Call the coefficients \emph{admissible} if $A>0$ and~\eqref{ext:angular}--\eqref{ext:strict} hold.
In full, the conditions are
\[
\begin{gathered}
 0<q<\tfrac13,\qquad C\ne0,\qquad \theta>0,\\[4pt]
 A>0,\qquad \alpha>0,\qquad \beta>\theta,\qquad
 p>\frac{2(1+k)}{5},\qquad \frac{\theta}{\beta}>\frac{(1-p)(k-p)}{k}.
\end{gathered}
\]

\paragraph{Why the order matters.}
The sign test also requires $C\ne q/(1-2q)^2$. We can avoid this value while the four
cycles are hyperbolic. Changing $C$ after selection could destroy the contact.

\paragraph{Where the fourth cycle enters.}
With $q,C$ fixed, Section~\ref{sec:extremal} takes the supremum of $e$ over admissible
fields with at least four hyperbolic cycles around a strong attracting focus in $y>0$.
The outward displacement starts negative. At its fourth sign change it goes from
positive to negative, so the multiplier there is at most one.

By Lemma~\ref{ext:boundary}, along a maximizing subsequence the orbit at this fourth sign
change has a regular limit. Zeros can merge, but their total multiplicity up to and including
that limit is at least four. Unless one of them satisfies~\eqref{intro:bad}, we can restore
four simple zeros without lowering $e$, then increase $e$ past the supremum
(proof of Theorem~\ref{ext:contact}).

\newpage
\phantomsection\label{sec:shortproof}
\renewcommand{\proofstep}[2]{\par\medskip\noindent
  {\bfseries\color{ink}Step~#1.\enspace #2}\par\nobreak\noindent\ignorespaces}
\begin{proof}[Proof of Theorem~\ref{intro:main}]
Suppose four distinct limit cycles surround one equilibrium.

\proofstep{1}{Reduce to the normalized field}
By Lemmas~\ref{geom:generic} and~\ref{geom:density}, a nearby field has at least four
hyperbolic cycles around a strong focus. Its homogeneous quadratic part $Q$ may be chosen so
that $T(z)=\det(z,Q(z))$ and $H(z)=\det DQ(z)$ have nonzero discriminants.
The following cases exhaust the possibilities.
\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}clll@{}}
\toprule
Real directions of $T=0$ & Signature of $H$ & Outcome & Result \\
\midrule
One   & Any & Excluded & Proposition~\ref{one:count} \\
Three & Negative definite & Excluded & Proposition~\ref{neg:witness} \\
Three & Indefinite & \eqref{intro:chart}, $C>0$ & Proposition~\ref{neg:witness} \\
Three & Positive definite & \eqref{intro:chart}, $C<0$ & Proposition~\ref{pos:witness} \\
\bottomrule
\end{tabular}
\end{center}
In the last row the proof of Proposition~\ref{pos:witness} explains how to meet the
additional genericity conditions in both saddle charts without losing the four cycles.
Both surviving cases give admissible coefficients by~\eqref{neg:required} and~\eqref{pos:targetineq},
respectively. In the time of~\eqref{intro:chart}, at least four hyperbolic cycles in $y>0$
surround a strong attracting focus. If $C=q/(1-2q)^2$, vary $C$ slightly. Hyperbolicity
and the strict inequalities preserve all these properties.

\proofstep{2}{Select a single orbit}
Fix $q,C$. By Theorem~\ref{ext:contact}, for some admissible choice of $A,e,j$ there is
a regular periodic orbit in $y>0$ around a strong attracting focus. Let $r_0$ mark this orbit
in an outward section coordinate. The forward return $P$ has displacement $D=P-\id$ satisfying
\begin{equation}\label{intro:bad}
 D(r_0)=D'(r_0)=D''(r_0)=0,\qquad D'''(r_0)\le0 .
\end{equation}

\proofstep{3}{Apply the sign test at the same orbit}
The exclusion on $C$ still holds because $q,C$ have stayed fixed.
The three equalities in~\eqref{intro:bad} say that $P(r_0)=r_0$, $P'(r_0)=1$ and $P''(r_0)=0$.
Theorem~\ref{intro:single} now gives $D'''(r_0)=P'''(r_0)>0$, contradicting~\eqref{intro:bad}.
Thus each nest contains at most three cycles, proving~(i).

\proofstep{4}{Count cycles in the plane}
Each cycle surrounds a unique equilibrium and there are at most two occupied nests
(Lemmas~\ref{geom:disk} and~\ref{geom:nests}). If both are occupied, one contains just
one cycle by Proposition~\ref{intro:dist}. Hence there are at most $3+1=4$ cycles,
with equality only for the distribution $(3,1)$. This proves~(ii).

Chen and Wang~\cite{ChenWang} and Shi~\cite{Shi} gave four-cycle examples.
In particular, Galias and Tucker~\cite[Theorem~1]{GaliasTucker} proved that a specified member of Shi's family has
exactly four limit cycles. Thus $H(2)=4$, proving~(iii).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{intro:three}]
Suppose $H=\det DQ$ is not positive definite. With at most one occupied nest,
Theorem~\ref{intro:main}(i) gives at most three cycles. With two, Proposition~\ref{intro:dist}
gives exactly one in each. These cases exhaust the possibilities by Lemma~\ref{geom:nests}.
\end{proof}

\newpage
\noindent\textbf{Following the proof in Lean.}
The declarations below are in the namespace \cert{FourCycles}. They give the implications
used above. Section~\ref{sec:lean} describes how their proofs differ from the arguments
in the article.
\begin{center}
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}ll@{}}
\toprule
Conclusion used & Lean declaration \\
\midrule
Step 1. Admissible field with $C\ne q/(1-2q)^2$ & \cert{reduction_by_discriminant} \\
Step 2. Orbit satisfying~\eqref{intro:bad} at fixed $q,C$ & \cert{selection} \\
Step 3. Positive third derivative at the same contact & \cert{single_orbit} \\
Step 4. Distribution when two nests are occupied & \cert{two_nest_distribution} \\
Existence of a field with four cycles & \cert{attainment} \\
\bottomrule
\end{tabular}
\end{center}
Both proofs keep track of multiple return zeros when cycles coalesce in Step~2.
Theorem~\ref{ext:contact} also gives a count up to the particular orbit selected.
Step~3 does not require this additional count.

\phantomsection\label{sec:fourfields}
To compare the examples, write the field in the form
\[
 \dot x=y(y-1)+\bigl(\nu+(5+\delta)y\bigr)x-10x^2,\qquad
 \dot y=x\bigl(1+x+(-25+8\epsilon-9\delta)y\bigr)+S(y).
\]
\begin{center}\small
\begin{tabular}{@{}lcccc@{}}
\toprule
System & $\nu$ & $\epsilon$ & $\delta$ & $S(y)$\\
\midrule
Shi~\cite[1979, eq.~(1)]{Shi} & $-10^{-250}$ & $-10^{-70}$ & $-10^{-18}$ & $0$\\
Galias and Tucker~\cite[eq.~(1)]{GaliasTucker} & $-10^{-200}$ & $-10^{-52}$ & $-10^{-13}$ & $0$\\
Lean & $-10^{-336}$ & $-10^{-168}$ & $-10^{-56}$ & $-\nu y(y-1)$\\
\bottomrule
\end{tabular}
\end{center}
Lean establishes existence directly for the last row.
Four nested ovals about $(0,0)$ bound three annuli, each containing an isolated periodic orbit.
A fourth such orbit lies between an ellipse and a polygon about $(0,1)$.
The file \cert{Shi.lean} uses the coordinate order $(y,x)$.

\subsection{Arithmetic checks}\label{sec:certificates}

The calculation for Lemma~\ref{pos:transfer}, for example, applies two supplied
affine maps with time reversed. It checks the transformed fields, determinants
and polynomial identities. The printed proof shows why the disk lies on the
positive side of the new chart.

\paragraph{Arithmetic and domains.}
Most tests use polynomial expansion over the integers or rationals. Examples of
Bernstein coefficient tests occur in Sections~4, 7 and~12. Section~13 uses both
integer intervals and Arb balls. The \emph{Given} and \emph{Checked} lines
separate the supplied expressions and domain from the tested claims. Orbit
location, the passage from endpoint bounds to intervals and any untested
denominator signs still require proof in the text.

\paragraph{Reproduction.}
With the packages listed in \cert{requirements.txt} installed, run
\[
  \texttt{python -I -B verify.py}
\]
in the directory containing the article. The driver runs the eleven programs offline and compares their outputs
and domain records with \cert{record.json} and \cert{domains.json}. Each program rejects execution with
assertions disabled. Add \texttt{--domains} to print the records. Table~\ref{tab:certificates} locates the
calculations.

\begin{table}[htbp]
\centering
\small
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{53mm}c>{\raggedright\arraybackslash}p{30mm}>{\raggedright\arraybackslash}p{54mm}@{}}
\toprule
Program & Sec. & Related results & Computations \\
\midrule
\cert{cert_04_cubic.py} & 4 & \ref{cub:affinebracket}--\ref{cub:polebracket}, \ref{cub:velocitypoly},
\ref{cub:surface}, \ref{cub:mirrorsurface}, \ref{cub:initial}, \ref{cub:mirror},
\ref{cub:constant} & Moving sections, turn expansions, the velocity polynomial and both cubic surfaces. \\
\addlinespace[3pt]
\cert{cert_05_extremal.py} & 5 & \ref{ext:fold}, \ref{ext:coefflimit}, \ref{ext:compact}, \ref{ext:variation},
\ref{ext:rescale} & Field and excursion identities, coefficients at the equator, variations and rescaling. \\
\addlinespace[3pt]
\cert{cert_07_one_direction.py} & 7 & \ref{one:oppslopes}, \ref{one:opp}, \ref{one:shift}, \ref{one:domain},
\ref{one:leftpower}, \ref{one:rightpower}, \ref{one:negres}, \ref{one:aboveres} & Rational identities,
polynomial signs and Taylor bounds for slopes, shell means and the domain cutoff. \\
\addlinespace[3pt]
\cert{cert_08_posdef_middle.py} & 8 & \ref{pos:chartlemma}, \ref{pos:transfer}, \ref{pos:walllemma},
\ref{pos:midpowers}, \ref{pos:midgate} & Chart identities, weights and shifts for both transfers,
wall coefficients, middle thresholds and curvature inequalities. \\
\addlinespace[3pt]
\cert{cert_09_posdef_ratios.py} & 9 & \ref{pos:weakpower}, \ref{pos:tilt}, \ref{pos:signs},
\ref{pos:large1}--\ref{pos:large3}, \ref{pos:witness} & Power and rate inequalities,
shifted column and work estimates, node cutoffs and factorization of the wall expression. \\
\addlinespace[3pt]
\cert{cert_10_indef_sinks.py} & 10 & \ref{neg:unit}, \ref{neg:sink}, \ref{neg:sinkind} & Chart identities,
bounds on the reference slope and exterior powers. \\
\addlinespace[3pt]
\cert{cert_11_indef_sources.py} & 11 & \ref{neg:highnonpositive}, \ref{neg:highpositive}, \ref{neg:highlarge},
\ref{neg:lowsources} & Curvature signs, bounds for two potentials, and source inequalities at low and high index. \\
\addlinespace[3pt]
\cert{cert_12_oblique.py} & 12 & \ref{proj:units}, \ref{proj:lower}, \ref{proj:plus}, \ref{proj:upper},
\ref{proj:valley}, \ref{proj:shift}, \ref{proj:flights} & Residues, the chord integral, slope tests,
the shift to $2/9$ and the bound on the height of the turn. \\
\addlinespace[3pt]
\cert{cert_13_small_slope.py} & 13 & \ref{quart:surface}, \ref{quart:lower}, \ref{quart:algebra},
\ref{quart:adjoint}, \ref{quart:impulse}, \ref{quart:sign} & Rational identities,
endpoint estimates and two interval calculations for the impulse bound. \\
\addlinespace[3pt]
\cert{cert_14_curvature.py} & 14 & \ref{curv:exterior}--\ref{curv:upper}, \ref{curv:speed},
\ref{curv:bump} & Exterior slope margins, curvature inequalities, speed ratios and bounds at a stationary point. \\
\addlinespace[3pt]
\cert{cert_15_jacobi.py} & 15 & \ref{jac:coordinates}--\ref{jac:coefficient} & Jacobi identities,
curvature and clock comparisons, and rational bounds for the turn, endpoints and Taylor coefficients. \\
\bottomrule
\end{tabular}
\caption{Python programs run by \texttt{python -I -B verify.py}.}
\label{tab:certificates}
\end{table}

\clearpage
\subsection{The formal proof in Lean}\label{sec:lean}

In \cert{FourCycles/Conclusion.lean}, \cert{QuadraticODE.bound} proves Theorem~\ref{intro:main} for pairs of real
polynomials of total degree at most two. The theorem \cert{QuadraticODE.hilbert_number_eq_four} evaluates the
supremum. The function \cert{Set.encard} counts distinct orbit images, assigning $+\infty$ to an infinite family.
For Corollary~\ref{intro:three} we use coefficients in the basis $1,x,y,x^2,xy,y^2$.
See \cert{PolynomialField.lean} for equivalence with the polynomial definition.
The optional file \cert{Coefficients.lean} gives both bounds and attainment in terms
of twelve real coefficients. For the corollary it exhibits the determinant explicitly
and assumes it is nonpositive at some nonzero point.

\paragraph{Routes through the proof.}
The two proofs use the same contradiction at a single orbit. The index \cert{lean/Correspondence.html} gives the
scope of the Lean declarations corresponding to each numbered result.

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em,itemsep=4pt,parsep=0pt]
\item \emph{Comparison and continuation.}
Lean uses kinetic variations in several slope and second-zero tests and bounds short-duration errors directly.
For a source with one real direction it slides the section, keeping two nonpositive values of the comparison gap
separated by a positive value. This rules out four hyperbolic cycles.
Theorem~\ref{cub:continuation} counts matches with multiplicity.

\item \emph{Extremal selection.}
Lemma~\ref{ext:compact} bounds length and rescaled period on the Poincar\'e hemisphere.
Lean bounds diameter and period directly in the plane using a modified divergence and a bounded primitive.
At the supremum both arguments exclude a weak focus by decreasing $j$ to split neutral minima of the displacement
and create a small cycle (Lemma~\ref{ext:boundary}). Lean uses the one-dimensional
Sard theorem to obtain simple zeros. Both arguments track multiplicity on a whole interval.
The additional count in Theorem~\ref{ext:contact} stops at the selected orbit.

\item \emph{Reduction to the saddle chart.}
In several cases with two damping zeros Lean rotates or expands the quadratic field.
The comparison arguments in Part~II allow piecewise changes to the damping.
The two proofs also order the positive-definite saddle charts differently. For a strong source in the indefinite chart at low index,
Lean shows that more than two cycles would imply four hyperbolic cycles about a sink at the same index.
Lemma~\ref{neg:allsources} bounds the number at the source itself by two.

\item \emph{The shifted upper chart.}
For $\mu>2/9$ we use Lemma~\ref{proj:shift} through $b=P_+/7$. In $3P_+/22<b\le P_+/7$,
with $a_+\ge10$ and $q>3/16$, the proof here rests on Steps~3--6 of that lemma.
Lean uses the shifted comparison only through $b=3P_+/22$. On the intervening strip,
$qP_+/(1+2q)<b\le P_+/7$ gives $q<1/5$. Lean supplies the slope and curvature estimates needed to apply the
small- and large-slope arguments there. The upper-chart application of these arguments in the text is restricted
to~\eqref{proj:remain}.

\item \emph{Slope and curvature.}
For small slopes Lean combines analytic estimates with its own rational bounds on subintervals of $1\le t\le30$
to prove the impulse inequality. For large slopes it proves $W_e'<31/128$, $n_e/W_e<5/3$ and $C_e<0$.
Lemma~\ref{curv:exterior} also quantifies the gap below $31/128$. Below $\gamma$ in the upper interior
comparison, Lean splits the interval using $s_0-s\le(5j-Z)/16$ in the notation of Lemma~\ref{curv:upper}.
In Lemma~\ref{jac:integral} we take a limit of truncated flights. Lean works inwards from each section and
combines the boundary terms at the turn.

\item \emph{Attainment.}
The printed proof invokes Galias and Tucker~\cite{GaliasTucker}. Section~\ref{sec:main_proofs}
gives both their field and the perturbation used in Lean. Lean proves isolation and makes
no assertion of hyperbolicity.
\end{enumerate}

\clearpage
\pdfbookmark[2]{Definitions of the formal statement}{leanstatement}
\noindent{\large\bfseries The statement in \texttt{QuadraticODE}}\par\medskip
\noindent Lean checks proof terms, including those imported from mathlib, against the stated propositions.
A fresh replay relies on Lean's type theory, its kernel and the computing environment.
The only axioms used are propositional extensionality (\cert{propext}),
classical choice (\cert{Classical.choice}) and the equality rule for quotients (\cert{Quot.sound}).
See \cert{lean/README.md} for the commands.

Lean uses no Python outputs or cited existence theorems. The derivations in the article,
including the application of numerical bounds to an orbit, require separate scrutiny.

Below are the imports and definitions from \cert{Statement.lean}. A closed orbit is the image of a nonconstant
solution of $\dot z=v(z)$ with a positive period. For isolation, some open neighborhood must meet no other such
orbit. By \cert{CycleIsolation.lean}, it suffices to exclude other closed orbits wholly contained in that
neighborhood. Enclosure means belonging to a bounded component of the complement of the orbit.\par\medskip
\begingroup
\fontsize{9.1pt}{11.4pt}\selectfont\ttfamily\color{ink}
\parindent=0pt \parskip=0pt
\noindent\mbox{import\ Mathlib.Data.ENat.Lattice}\par
\noindent\mbox{import\ Mathlib.Algebra.MvPolynomial.Degrees}\par
\noindent\mbox{import\ Mathlib.Algebra.MvPolynomial.Eval}\par
\noindent\mbox{import\ Mathlib.Analysis.Calculus.Deriv.Prod}\par
\noindent\mbox{import\ Mathlib.Algebra.Ring.Periodic}\par
\noindent\mbox{import\ Mathlib.Topology.Connected.Basic}\par
\noindent\mbox{import\ Mathlib.Data.Set.Card}\par
\vspace{6pt}
\noindent\mbox{namespace\ QuadraticODE}\par
\vspace{6pt}
\noindent\mbox{open\ Set}\par
\vspace{6pt}
\noindent\mbox{abbrev\ Point\ :=\ $\mathbb{R}$\ $\times$\ $\mathbb{R}$}\par
\noindent\mbox{abbrev\ Polynomial\ :=\ MvPolynomial\ (Fin\ 2)\ $\mathbb{R}$}\par
\vspace{6pt}
\noindent\mbox{def\ quadratic\ (v\ :\ Point\ $\to$\ Point)\ :\ Prop\ :=}\par
\noindent\mbox{\ \ $\exists$\ P\ Q\ :\ Polynomial,\ P.totalDegree\ $\leq$\ 2\ $\wedge$\ Q.totalDegree\ $\leq$\ 2\ $\wedge$}\par
\noindent\mbox{\ \ \ \ $\forall$\ z,\ v\ z\ =\ (MvPolynomial.eval\ ![z.1,z.2]\ P,\ MvPolynomial.eval\ ![z.1,z.2]\ Q)}\par
\vspace{6pt}
\noindent\mbox{def\ closedOrbit\ (v\ :\ Point\ $\to$\ Point)\ ($\Gamma$\ :\ Set\ Point)\ :\ Prop\ :=}\par
\noindent\mbox{\ \ $\exists$\ z\ :\ $\mathbb{R}$\ $\to$\ Point,\ ($\forall$\ t,\ HasDerivAt\ z\ (v\ (z\ t))\ t)\ $\wedge$\ ($\exists$\ s\ t,\ z\ s\ $\neq$\ z\ t)\ $\wedge$}\par
\noindent\mbox{\ \ \ \ ($\exists$\ T\ :\ $\mathbb{R}$,\ 0\ <\ T\ $\wedge$\ Function.Periodic\ z\ T)\ $\wedge$\ range\ z\ =\ $\Gamma$}\par
\vspace{6pt}
\noindent\mbox{def\ cycles\ (v\ :\ Point\ $\to$\ Point)\ :\ Set\ (Set\ Point)\ :=}\par
\noindent\mbox{\ \ \{$\Gamma$\ |\ closedOrbit\ v\ $\Gamma$\ $\wedge$\ $\exists$\ U\ :\ Set\ Point,\ IsOpen\ U\ $\wedge$\ $\Gamma$\ $\subseteq$\ U\ $\wedge$}\par
\noindent\mbox{\ \ \ \ $\forall$\ $\Gamma$\textquotesingle{},\ closedOrbit\ v\ $\Gamma$\textquotesingle{}\ $\to$\ ($\Gamma$\textquotesingle{}\ $\cap$\ U).Nonempty\ $\to$\ $\Gamma$\textquotesingle{}\ =\ $\Gamma$\}}\par
\vspace{6pt}
\noindent\mbox{def\ nest\ (v\ :\ Point\ $\to$\ Point)\ (a\ :\ Point)\ :\ Set\ (Set\ Point)\ :=}\par
\noindent\mbox{\ \ \{$\Gamma$\ |\ $\Gamma$\ $\in$\ cycles\ v\ $\wedge$\ v\ a\ =\ 0\ $\wedge$\ a\ $\notin$\ $\Gamma$\ $\wedge$\ Bornology.IsBounded\ (connectedComponentIn\ $\Gamma$${}^c$\ a)\}}\par
\vspace{6pt}
\noindent\mbox{def\ distribution\ (v\ :\ Point\ $\to$\ Point)\ :\ Prop\ :=}\par
\noindent\mbox{\ \ $\exists$\ a\ b,\ a\ $\neq$\ b\ $\wedge$\ \{z\ |\ (nest\ v\ z).Nonempty\}\ =\ \{a,b\}\ $\wedge$\ Disjoint\ (nest\ v\ a)\ (nest\ v\ b)\ $\wedge$}\par
\noindent\mbox{\ \ \ \ cycles\ v\ =\ nest\ v\ a\ $\cup$\ nest\ v\ b\ $\wedge$\ (nest\ v\ a).encard\ =\ 3\ $\wedge$\ (nest\ v\ b).encard\ =\ 1}\par
\vspace{6pt}
\noindent\mbox{def\ upper\ (v\ :\ Point\ $\to$\ Point)\ :\ Prop\ :=}\par
\noindent\mbox{\ \ ($\forall$\ a,\ (nest\ v\ a).encard\ $\leq$\ 3)\ $\wedge$\ (cycles\ v).encard\ $\leq$\ 4\ $\wedge$}\par
\noindent\mbox{\ \ \ \ ((cycles\ v).encard\ =\ 4\ $\to$\ distribution\ v)}\par
\vspace{6pt}
\noindent\mbox{def\ Claim\ :\ Prop\ :=}\par
\noindent\mbox{\ \ ($\forall$\ v,\ quadratic\ v\ $\to$\ upper\ v)\ $\wedge$\ $\exists$\ v,\ quadratic\ v\ $\wedge$\ (cycles\ v).encard\ =\ 4}\par
\vspace{6pt}
\noindent\mbox{noncomputable\ def\ H2\ :\ $\mathbb{N}$$\infty$\ :=\ $\bigsqcup$\ v\ :\ \{v\ //\ quadratic\ v\},\ (cycles\ v.val).encard}\par
\vspace{6pt}
\noindent\mbox{end\ QuadraticODE}\par
\endgroup


\clearpage

\phantomsection

\end{document}